\documentclass[11pt,oneside,openany]{book}
\usepackage{series}
\RequirePackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\ifPDFTeX
  \pdfglyphtounicode{Eth}{0110}
  \pdfglyphtounicode{angbracketleftBig}{27E8}
  \pdfglyphtounicode{angbracketleftBigg}{27E8}
  \pdfglyphtounicode{angbracketleftbig}{27E8}
  \pdfglyphtounicode{angbracketleftbigg}{27E8}
  \pdfglyphtounicode{angbracketrightBig}{27E9}
  \pdfglyphtounicode{angbracketrightBigg}{27E9}
  \pdfglyphtounicode{angbracketrightbig}{27E9}
  \pdfglyphtounicode{angbracketrightbigg}{27E9}
  \pdfglyphtounicode{arrowaxisleft}{2190}
  \pdfglyphtounicode{arrowaxisright}{2192}
  \pdfglyphtounicode{arrowbt}{2193}
  \pdfglyphtounicode{arrowhookleft}{02D3}
  \pdfglyphtounicode{arrowhookright}{02D2}
  \pdfglyphtounicode{arrowtp}{2191}
  \pdfglyphtounicode{arrowvertex}{23D0}
  \pdfglyphtounicode{vextendsingle}{23D0}
  \pdfglyphtounicode{vextenddouble}{2016}
  \pdfglyphtounicode{axisshort}{002D}
  \pdfglyphtounicode{braceex}{23AA}
  \pdfglyphtounicode{braceleftBig}{007B}
  \pdfglyphtounicode{braceleftBigg}{007B}
  \pdfglyphtounicode{braceleftbig}{007B}
  \pdfglyphtounicode{braceleftbigg}{007B}
  \pdfglyphtounicode{braceleftbt}{23A9}
  \pdfglyphtounicode{braceleftmid}{23A8}
  \pdfglyphtounicode{bracelefttp}{23A7}
  \pdfglyphtounicode{bracerightBig}{007D}
  \pdfglyphtounicode{bracerightBigg}{007D}
  \pdfglyphtounicode{bracerightbig}{007D}
  \pdfglyphtounicode{bracerightbigg}{007D}
  \pdfglyphtounicode{bracerightbt}{23AD}
  \pdfglyphtounicode{bracerightmid}{23AC}
  \pdfglyphtounicode{bracerighttp}{23AB}
  \pdfglyphtounicode{bracketleftBig}{005B}
  \pdfglyphtounicode{bracketleftBigg}{005B}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketleftbigg}{005B}
  \pdfglyphtounicode{bracketleftbt}{23A3}
  \pdfglyphtounicode{bracketleftex}{23A2}
  \pdfglyphtounicode{bracketlefttp}{23A1}
  \pdfglyphtounicode{bracketrightBig}{005D}
  \pdfglyphtounicode{bracketrightBigg}{005D}
  \pdfglyphtounicode{bracketrightbig}{005D}
  \pdfglyphtounicode{bracketrightbigg}{005D}
  \pdfglyphtounicode{bracketrightbt}{23A6}
  \pdfglyphtounicode{bracketrightex}{23A5}
  \pdfglyphtounicode{bracketrighttp}{23A4}
  \pdfglyphtounicode{ceilingleftBig}{2308}
  \pdfglyphtounicode{ceilingleftBigg}{2308}
  \pdfglyphtounicode{ceilingleftbig}{2308}
  \pdfglyphtounicode{ceilingleftbigg}{2308}
  \pdfglyphtounicode{ceilingrightBig}{2309}
  \pdfglyphtounicode{ceilingrightBigg}{2309}
  \pdfglyphtounicode{ceilingrightbig}{2309}
  \pdfglyphtounicode{ceilingrightbigg}{2309}
  \pdfglyphtounicode{circledotdisplay}{2A00}
  \pdfglyphtounicode{circledottext}{2A00}
  \pdfglyphtounicode{circlemultiplydisplay}{2A02}
  \pdfglyphtounicode{circlemultiplytext}{2A02}
  \pdfglyphtounicode{circleplusdisplay}{2A01}
  \pdfglyphtounicode{circleplustext}{2A01}
  \pdfglyphtounicode{coproductdisplay}{2210}
  \pdfglyphtounicode{coproducttext}{2210}
  \pdfglyphtounicode{floorleftBig}{230A}
  \pdfglyphtounicode{floorleftBigg}{230A}
  \pdfglyphtounicode{floorleftbig}{230A}
  \pdfglyphtounicode{floorleftbigg}{230A}
  \pdfglyphtounicode{floorrightBig}{230B}
  \pdfglyphtounicode{floorrightBigg}{230B}
  \pdfglyphtounicode{floorrightbig}{230B}
  \pdfglyphtounicode{floorrightbigg}{230B}
  \pdfglyphtounicode{hatwide}{02C6}
  \pdfglyphtounicode{hatwider}{02C6}
  \pdfglyphtounicode{hatwidest}{02C6}
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{integraltext}{222B}
  \pdfglyphtounicode{intersectiondisplay}{22C2}
  \pdfglyphtounicode{intersectiontext}{22C2}
  \pdfglyphtounicode{logicalanddisplay}{22C0}
  \pdfglyphtounicode{logicalandtext}{22C0}
  \pdfglyphtounicode{logicalordisplay}{22C1}
  \pdfglyphtounicode{logicalortext}{22C1}
  \pdfglyphtounicode{mapsto}{007C}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenleftbt}{239D}
  \pdfglyphtounicode{parenleftex}{239C}
  \pdfglyphtounicode{parenlefttp}{239B}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{parenrightbt}{23A0}
  \pdfglyphtounicode{parenrightex}{239F}
  \pdfglyphtounicode{parenrighttp}{239E}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{radicalBig}{221A}
  \pdfglyphtounicode{slashbig}{002F}
  \pdfglyphtounicode{slashbigg}{002F}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{tildewide}{02DC}
  \pdfglyphtounicode{tildewider}{02DC}
  \pdfglyphtounicode{tildewidest}{02DC}
  \pdfglyphtounicode{uniondisplay}{22C3}
  \pdfglyphtounicode{uniontext}{22C3}
\fi
\usepackage{hislayer}
\theoremstyle{definition}

\theoremstyle{plain}
\DeclareMathOperator{\Spf}{Spf}
\DeclareMathOperator{\Alb}{Alb}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\NS}{NS}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\rk}{rk}
\newcommand{\OO}{\mathcal O}
\newcommand{\ZZ}{\mathbf Z}
\newcommand{\QQ}{\mathbf Q}
\newcommand{\CC}{\mathbf C}

\newcommand{\vp}{v_p}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}

\DeclareMathOperator{\Res}{Res}

\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0.9em}{2.9em}}
\renewcommand*\l@subsection{\@dottedtocline{2}{3.2em}{3.8em}}
\makeatother

\hypersetup{
 pdftitle={The algebraic geometry of Alexander Grothendieck and its development. Book I, Tome B: Through the Trenches of the Elements. Group schemes, torsors, Picard schemes, Jacobians and abelian schemes},
 pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode, Claude Opus 5.6 and Claude Fable 5.2 (Anthropic), both at max, Claude Opus 5.5 (Anthropic), max, GPT-6.3 Astra (OpenAI), Codex at Ultra},
 pdfsubject={The algebraic geometry of Alexander Grothendieck and its development. Picard and formal groups. Work in progress}}
\begin{document}
\frontmatter
\hypersetup{pageanchor=false}
\begin{titlepage}
\thispdfpagelabel{Title}
\centering
\vspace*{12mm}
{\large The algebraic geometry of Alexander Grothendieck\par and its development\par}
\vspace{19mm}
{\Large Book~I\quad Tome~B\par}
\vspace{8mm}
{\Huge\bfseries Through the Trenches\par of the Elements\par}
\vspace{9mm}
{\large Group schemes, torsors, Picard schemes,\par Jacobians and abelian schemes\par}
\vspace{15mm}
{\large Work in progress\par}
\vspace{2mm}
Chapters 1--4 and parts of Chapters~6--7 and~9--12\par
\ifshowhis With a guide to the English manuscript texts\par\fi
\vfill
\begin{minipage}{0.94\textwidth}\centering
\textbf{AI-produced mathematical text}\par
\vspace{3mm}
GPT-6 Astra (OpenAI), ChatGPT Pro mode\par
Claude Opus 5.6 and Claude Fable 5.2 (Anthropic), both at max\par
Claude Opus 5.5 (Anthropic), at max, arguments on Picard schemes\par
GPT-6.3 Astra (OpenAI), Codex at Ultra\par
\vspace{4mm}
\small
Editorial work by Claude Opus 5.5 (Anthropic), at max and high,\par
and Claude Fable 5.2 (Anthropic), at max\par
\vspace{3mm}
The new mathematics has yet to be reviewed and understood in full by a human reader.\par
\vspace{5mm}
\normalsize Generated under the coordination of Floris Alderliefste\par
\end{minipage}
\vspace{7mm}
\end{titlepage}
\hypersetup{pageanchor=true}
\chapter*{Scope and status}
\addcontentsline{toc}{chapter}{Scope and status}
\markboth{Scope and status}{Scope and status}

\paragraph{Abstract.}
Over every algebraically closed field $k$ of characteristic $p>0$ we
give a smooth projective surface and a very ample complete linear system
such that for every smooth member $H$ the kernel of Picard restriction
contains $\alpha_p$ and has tangent dimension one. On $2H$ the tangent
kernel vanishes. For a classical Igusa surface in characteristic two the
torsion Picard scheme stays flat in every marked smooth proper
deformation over a local Artinian $W(k)$-algebra with residue field $k$,
while the canonical abelian subscheme exists exactly when the Albanese
fibration lifts.

Over the dual numbers over $\mathbf F_2$ we exhibit a commutative affine
group scheme with countably free coordinate module. This group scheme is
not an inverse limit of affine group schemes of finite type. Its
coordinate coalgebra is not a filtered colimit of coalgebras finite over
the base. This answers questions of Grothendieck and of Arinkin and
Mundinger.

We compare the surface obstruction with work of Ward and of Brantner and
Taelman. We use Arinkin and Mundinger on duality, Ribeiro and
Rosengarten on extensions and Bhatt, Mathew and Vologodsky on the Picard
sheaf of the affine line. We apply Becerra and Lupercio to regular
ranks, Benoist and Hotchkiss to Stein algebras and vanishing of Kawakami
and Tanaka to smooth Fano threefolds. The image and algebraization
arguments use the quotient theorem of Achter, Casalaina-Martin and Wise
and the formal reduction lemma of McQuillan.

\paragraph{Reading the volume.}
How much of a group scheme can one recover from its points?
For the Picard scheme this question concerns families of line bundles.
In Chapter~\ref{igusa:chapter} a deformation can preserve the flatness
of the torsion Picard scheme while losing the abelian subscheme one
would like to lift. In Chapter~\ref{ib:restriction} we ask when
restriction to a hyperplane detects line bundles over the ground
field, and what further condition detects a family over the dual
numbers. Both questions require the
infinitesimal structure. The first two chapters study the integral
operators on formal groups. Chapter~\ref{degree:chapter} gives explicit
equations for a free action of a finite flat group scheme.
Chapter~\ref{ib:descent} asks how to reconstruct a torsor
from the differences of two values of a map.
In Chapter~\ref{ib:integral-groups} the lifts of the zero section
to square-zero thickenings decide when a module gives
a scheme. In
Chapter~\ref{ib:picard} the normalization of a singular curve
lets us distinguish the gluing of values from the further
conditions on branch functions. In Chapter~\ref{ib:reduction}
the torsion of a torus can lose all its nonidentity geometric
points and still detect bad reduction. Chapter~\ref{ib:variation}
follows a root of a line bundle from the special fibre to
successive infinitesimal neighbourhoods and studies the corresponding
power map of the relative Picard scheme.

Chapters 1--4 and parts of Chapters~6--7 and~9--12 appear here with
their original numbering. The plan identifies the other subjects
of the volume. The Montpellier archive supplies the
questions and their setting. Each discussion distinguishes the
manuscript, subsequent work and the argument given here.

\paragraph{Authors and sources.}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, wrote the original text
of Chapters~1--4, including the mathematics of the formal-group and
Igusa manuscripts \cite{AIFormal2026,AIIgusa2026}, and supplied the
Picard study and the arguments on birational invariance and surfaces
used in Chapters~6, 9 and~10
\cite{ib:picard-study,ib:birational,ib:very-ample}.
The same model supplied the proof of the reduction criterion for
a semiabelian variety in Chapter~\ref{ib:reduction}
\cite{ib:cote100-study,ib:formal5} and the calculations with
moving subgroups and branches \cite{ib:booki,ib:checks51}.
It also supplied the calculations on roots and power
maps in Chapters~10 and~12, the proof of affine pullback over an
open of a curve in Chapter~10 and the family of three quadrics
with its disappearing character and the invariant equations and
relative characters for Raynaud's surface in Chapter~12
\cite{ib:agpic,ib:picard-study,ib:variation-paper,ib:sign-comparison,ib:integration-h}.
Claude Opus 5.6 (Anthropic), at max, compared the literature and
gave the first five results of Section~\ref{igusa:complements} and
their first proofs. Claude Fable 5.2 (Anthropic), at max, gave the
proofs printed there and Proposition~\ref{igusa:closure}, and wrote
that section, Section~\ref{igusa:literature-boundaries}, the comparisons
with later work in Chapters~1, 3 and~4 and the account of the findings
in those chapters. Claude Opus 5.5 (Anthropic), at max, supplied
arguments and comparisons on the Picard schemes of curves,
on determinants and polarizations, on the finiteness
questions of scans 68--72 of cote~57 and on the closures
of the two subgroups on scans 289--290
\cite{ib:claude57,ib:claude59}. GPT-6.3 Astra (OpenAI), Codex at Ultra, wrote
the text of Chapters~6--7 and~9--12 here, including the comparisons with
the manuscripts and published proofs. It supplied the argument
for commutative targets over a field and the explicit pencil
in Vistoli's example in Chapter~\ref{ib:descent}. It completed
the duality calculation of cote~40, scan~16, and supplied the
example with an extra generic point, the projection argument
on scan~21 and the normalization length calculation for
scan~27. It gave the acting-line argument,
the example on the cusp, and the conormal example over
the polynomial ring with its test on the first
infinitesimal neighbourhood in Section~\ref{ib:height-one}.
It supplied Example~\ref{ib:nonflat-v} and the proof
by descent of transition functions in Theorem~\ref{ib:pic-v},
using the construction of Gabriel \cite{ib:gabriel-viia}
and comparing the arguments of Tome~II.A
\cite{ib:height-IIA}. It supplied the local example and
its projective realization in Section~\ref{ib:normal-log},
using the divisor calculation of scan~21 of cote~46
and varying the root construction of Bloch and Gieseker
\cite{ib:bg71,ib:brs22}.
In Section~\ref{ib:extension-v} it developed the two
universal properties in \cite{ib:93-first,ib:93-extensions,ib:93-study}
over a relative base, using \cite{ib:mm74,ib:oda69},
and gave the proof by lifted equations over a nilpotent base.
In Section~\ref{ib:frob-torsors} it used the earlier
readings of the gerbe criterion and the Fitting ideals
\cite{ib:46-first,ib:sa18-check,ib:second-picard,ib:between-chapters}.
It supplied the component test, the argument for the
fixed stalks by an additive polynomial, the two tests
of Proposition~\ref{ib:lang-flat} and the comparison
over a field with \cite{ib:bhatt-lurie}.
In Section~\ref{ib:twists} it supplied the action
testing equivalence on scan~82 and the distinction
between the two domains in the quotient criterion
on scan~80, with examples.
In Section~\ref{ib:restriction-inertia} it gave
the argument over the image of the inertia invariants
and the counterexample with two changes of basis,
following the questions and coset argument in
\cite[pp.~200--204]{ib:enonces} and
\cite[pp.~227--231]{ib:enonces-four}.
It supplied the graph argument in
Proposition~\ref{ib:closed-graph} from the reading
\emph{separated} on scan~95 and the pair of paths
for simultaneous conjugation in Example~\ref{ib:free-matrices}.
In Section~\ref{ib:frames} it compared the scalar
defects on the two dual projective spaces and treated
the marked and unmarked stabilizers on arbitrary tests.
In Section~\ref{ib:subsystems} it gave the descent
argument using the determinant of cohomology and the
examples over the affine line and the dual numbers.
It computed the local equations of the divisor
scheme in Section~\ref{ib:ruled-div} from the
examples of Mumford and of Sernesi with Ottaviani.
It also supplied the one-point argument and the two
tests on nonreduced curves in Section~\ref{ib:seven-tests}.
For the margin on scan~41 of cote~46 it followed
Grothendieck's isomorphism functor, compared the two
maps on symmetric tensors and gave the projective
change of frame argument and the qualification to
the digit test of McDowell and Wildon \cite{ib:mw22}.
The quartic example is from Tome~II.A \cite{ib:height-IIA}.
For the universal class on scan~66 it supplied the
test on projective space and the lifting argument in
Theorem~\ref{ib:skeleton-degree}, using the bound
and cohomology calculation of Antieau and Williams
\cite{ib:aw-bound}. It gave the comparison with Gu
\cite{ib:gu-ii} and the pullback to a torus for the
multiplier in \cite[\S18]{ib:sa18-check}.
The comparison \cite{ib:degree-comparison} identified
the range of Crowley and Gu \cite{ib:cg-local} and
the applications to Stein algebras and regular ranks.
Using Benoist and Hotchkiss \cite{ib:stein} and Becerra
and Lupercio \cite{ib:regular}, GPT-6.3 Astra gave
the argument on a compact subset, the calculation in
each weight and the cone argument in
Theorem~\ref{ib:dense-rank}. The final edge
calculation there is from \cite{ib:degree-comparison}.
Starting with the additive counterexample of
GPT-6 Astra \cite{ib:second-picard} and the power
map in \cite{ib:donlagic}, GPT-6.3 Astra computed the
images in Proposition~\ref{ib:shapiro-powers}, the
torsor in Example~\ref{ib:units-conic} and the
field of definition in Proposition~\ref{ib:norm-kernel}.
The calculation of the two Brauer group maps in
Section~\ref{ib:radicial-norm} is from \cite{ib:local-norm}.
In Chapter~\ref{ib:integral-groups}, GPT-6.3 Astra used
the linear arguments of GPT-6 Astra
\cite{ib:sa18-check,ib:second-picard,ib:alp-product}
to compare the product and cotangent module proofs.
It gave the pushout argument in
Proposition~\ref{ib:aut-pushout}, using the ideal of
relations of Nitsure and Naumann
\cite{ib:nit-gl,ib:naumann}.
The comparison with the earlier theorems on spaces
and the polynomial example use
\cite{ib:aut-comparison,ib:ia-exponential}.
For the characters on scan~16 it used the finite calculations
in \cite{ib:sa18-check,ib:second-picard} and the duality
of \cite{ib:arinkin-mundinger}. It gave the coefficient proof
of Proposition~\ref{ib:split-dual}, the integration argument
for primitive lines and the comparison of trivializations
in Proposition~\ref{ib:cusp-character-test}.
The argument on the first Frobenius kernel, its
comparison with Sekiguchi and Suwa and the test for
the line on all affine bases follow
\cite{ib:cusp-comparison} in
Proposition~\ref{ib:conductor-kernel} and
Example~\ref{ib:affine-cusp}.
It follows Grothendieck and \cite{ib:sa19-check,ib:second-picard}
for the primitive torsor, compares Ribeiro and Rosengarten
\cite{ib:ribeiro-rosengarten} over nonreduced bases and
gives the mixed coefficient argument for B\'egueri's
calculation \cite{ib:begueri} and the two tests for
representability in Corollary~\ref{ib:as-space}.
It uses the example of Koblitz as applied in
Books~II.A and~IV \cite{ib:height-IIA,ib:iv-bt}.
It gives the differential test of
Lemma~\ref{ib:scalar-degree} and uses it to distinguish
the isomorphism classes in Proposition~\ref{ib:filtered-lines}.
The variant over the identity and the lower degree
assertion use \cite{ib:scalar-comparison}.
For the split ordinary group it follows the comparison
of Grothendieck's two statements in
\cite{ib:nice-dossier,ib:sa17-b,ib:height-IIA,ib:iv-bt}.
It adapts the argument of Chai and Oort to marked
torsors and Howe's calculation to the logarithm
extension of Berthelot, Breen and Messing
\cite{ib:chai-oort08,ib:howe,ib:bbm}, giving the tests
on objects and arrows in Theorem~\ref{ib:ordinary-log}.
For the passage from a marking to the section
of Howe, Morrow and Wear \cite{ib:hmw} and for
Example~\ref{ib:all-split}, it follows the comparison
in \cite{ib:kummer-lifts}.
For Grothendieck's table on cote~43 it uses
\cite{ib:sa19-check,ib:second-picard} and gives the
finite-kernel construction of the pairing of Matsumura
and Miyanishi \cite{ib:mm-dualities}, including restriction
to \(\alpha_p\). It spells out the passage from Milne's
pairs of operators \cite{ib:milne68,ib:milne70} to the
extension of Oort and Oda \cite{ib:oort-oda}.
For the neighbouring formulas of local duality it
uses Grothendieck's proof in \cite[VI]{ib:sga2} and
the examples of
\cite{ib:43-dvr,ib:sa19-check,ib:sa19-support,ib:fjms}.
It compares the example of \cite[D18]{ib:43-dvr}
with its analogue before completion.
It gives a proof of the comparison in
\cite{ib:local125,ib:IAduality} over regular local rings
by evaluating at each order on the original scheme.
It gives the socle construction and the truncation
interval for the English leaves of cote~16, using
\cite{ib:english16,ib:english16-hom,ib:hartshorne66,ib:lunts-schnuerer}.
For the internal Hom table it gives the calculation of
bicharacters on arbitrary test algebras using
\cite{ib:sa19-check,ib:ros-tate} and comparing
\cite[Example~10.4]{ib:bauer-carlson}.
In \S\ref{ib:affine-limits} it uses Milne's
reconstruction argument \cite{ib:milne-affine}
to distinguish finite diagrams from coefficient
images on a regular surface. It gives the example
over the dual numbers in
Theorem~\ref{ib:escaping-coefficients} and computes
its dual in Proposition~\ref{ib:dual-nonflat},
following the questions of Grothendieck and
of Arinkin and Mundinger
\cite{ib:43-late,ib:arinkin-mundinger}
and the filtration example in
\cite[1.3.6, note~63]{ib:gabriel-viib}.
Using Grothendieck and Verdier \cite{ib:gv-pro}
and the examples of \cite{ib:sa19-check,ib:second-picard},
it distinguishes descent on a varying base from
the assertion about group objects in
Proposition~\ref{ib:pro-groups}. It gives the
three tests in Example~\ref{ib:three-pro-tests}.
Section~\ref{ib:two-operators} compares the eight
entries of the manuscript with Gabriel's
decomposition and Pink's lectures
\cite{ib:gabriel-viib,ib:pink-fgs}.
It tests reduction on the two embeddings of a
purely inseparable extension and gives the
geometric-point formulation of Fanelli and
Schr\"oer's component formula
\cite{ib:fanelli-schroer} over imperfect fields.
In \S\ref{ib:three-lengths} it uses Gabriel's
localization and an example of Quy and Rohrer
\cite{ib:gabriel62,ib:quy-rohrer} to distinguish
two readings of the dimension filtration.
It gives the cokernel and extension tests of
\S\ref{ib:glue-groups} and compares the
quotients used by Bertapelle
\cite{ib:bert-sheaves,ib:bert-general}.
In Chapter~9 it computed the third differential
from a marking and adapted the construction of
Rungtanapirom \cite{ib:rung} to impose a point of
prescribed degree in Theorem~\ref{ib:all-markings}.
The comparison of the two arithmetic examples
uses \cite{ib:marked-comparison,ib:ogg-71,ib:buonerba}.
It gave the length calculation
for the special cycle, the tests on disconnected groups,
the argument with a divisor on the domain of a rational map
and the calculations of the parameter scheme and schematic
images in Chapter~\ref{ib:reduction}. Its proof of
Theorem~\ref{ib:neron-general} uses the image argument in
\cite{ib:cote100-study} and the norm argument in
Tome~II.A \cite{ib:neron-IIA}. It also used the graph for the torsor in Example~\ref{ib:graph-torsor}
and gave the transfer argument in
Proposition~\ref{ib:completed-classes}. It gave the proof by
local equations of Proposition~\ref{ib:kernel-add},
the equal-characteristic pairing in
Proposition~\ref{ib:vertical-primary} and the combination of the two
arguments in Theorem~\ref{ib:torsor-modification}. It gave the finite
Kummer test of Lemma~\ref{ib:kummer-thick}. It combined
the argument in Tome~I.A \cite[Chapter~14]{ib:ia-sign}
with descent in the negative twists for
Proposition~\ref{ib:section-kernel}. It compared the two
lifting hypotheses following \cite{ib:lift-choice,ib:height-IIA}
and applied the numerical form of Raynaud's vanishing
\cite[Corollary~2.8(ii)]{ib:di87} on a surface.
It used Enokizono's
multiplication argument and Hopf's inequality for
Proposition~\ref{ib:target-loss}. It gave the calculations
at higher powers and over thickenings in
Example~\ref{ib:ns-wild}, using the divisibility question
and quotient criterion of GPT-6 Astra
\cite{ib:57-pinch,ib:proof-pic-lef}. GPT-6.3 Astra
gave the example with the two translations in
Section~\ref{igusa:partsch} and the degree-four calculation
in the proof of Theorem~\ref{igusa:obstructed},
expanded the comparison of ordinarity in Chapter~3,
gave the calculation with Addington and Bragg's equations
and the account of Ward's period map in
Section~\ref{igusa:two-questions}, wrote the interpretations
of scans 294 and 297 and the discussion of the first-order
base in Section~\ref{igusa:chai}, and adapted the binomial
argument of Oort and Mumford to the lifted relation in
\S\ref{igusa:closures}. It supplied the
\hyperref[igusa:cup-jets]{cup square and the second-order test}
in Chapter~3 and the comparison of Picard jets and Witt
vectors for Serre's surfaces in \S\ref{ib:shear-classical}.
It compared the normalizations and coefficient estimates
in Chapter~1 with the literature, supplied the passage from
arbitrary Witt units to Lau's comparison and the calculation
of the differential symbol in Chapter~2, and edited the
combined volume.

Claude Opus 5.5 (Anthropic), at high and max, and Claude Fable 5.2,
at max, edited the earlier text, preliminaries and bibliography.
Claude Opus 5.5, at max, supplied the explanation of the Honda formal
group in Chapter~1. Further credits accompany the arguments.
Our own contributions are dedicated to the public domain under
CC0~1.0 to the extent that we hold rights in them. Rights in the
original texts remain with their respective holders.

\chapter*{Plan of the tome}
\addcontentsline{toc}{chapter}{Plan of the tome}
\markboth{Plan of the tome}{Plan of the tome}

The chapter numbers below also identify the passages cited in other
volumes. Page references lead to the text included here. For the other
chapters the descriptions indicate the intended scope. A manuscript
reference identifies a subject or a question. The statements and proofs
in this volume can have a different source. Scan numbers count pages in
the Montpellier archive PDF, including unnumbered leaves.

\Needspace{8\baselineskip}
\section*{1. Invariant derivatives and Katz's divisibility question}
We study exact divisibility and integrality bounds for invariant derivatives
on one-dimensional formal groups.
\par\noindent\textit{Manuscript setting.} Cote 133, scans 35--54, on formal
groups and their cohomological machinery.
\par\noindent\hyperref[formal:chapter]{Chapter on p.~\pageref*{formal:chapter}}.

\Needspace{8\baselineskip}
\section*{2. Cyclic displays and Cartier-dual derivative bounds}
We use cyclic displays, their duals and the corresponding operator
calculations to obtain derivative bounds.
\par\noindent\textit{Manuscript setting.} Cote 133, scans 35--54, and
cote 43, scans 160--170, on extensions of commutative groups.
\par\noindent\hyperref[cyclic:chapter]{Chapter on p.~\pageref*{cyclic:chapter}}.

\Needspace{8\baselineskip}
\section*{3. Deformations of classical Igusa surfaces}
We compare marked deformations, Picard schemes and the descent of the
elliptic data defining classical Igusa surfaces.
\par\noindent\textit{Manuscript setting.} Cote 57, scans 282--304, on
examples of Picard functors, and cote 49, on Picard schemes of abelian schemes.
\par\noindent\hyperref[igusa:chapter]{Chapter on p.~\pageref*{igusa:chapter}}.

\Needspace{8\baselineskip}
\section*{4. Quadratic equations for a free rank-eight quotient}
We construct and verify quadratic equations for the specified free
rank-eight quotient.
\par\noindent\textit{Manuscript setting.} The group-scheme and torsor
programme in cote 46, scans 2--3. The explicit construction has its own
source credit and proof below.
\par\noindent\hyperref[degree:chapter]{Chapter on p.~\pageref*{degree:chapter}}.

\Needspace{8\baselineskip}
\section*{5. Group schemes, actions and geometric preliminaries}
We will relate group functors, Hopf algebras, reductive structure and the
geometric facts needed to formulate their relative constructions.
For the quotient by an affine action and the role of faithful
flatness see Proposition~\ref{ib:affine-cover}.
\par\noindent\textit{Manuscript sources.} Cotes 27, 28, 45, 53, 56, 123 and
160, cote 10, scans 33--59, cote 57, scan 246.

\Needspace{8\baselineskip}
\section*{6. Torsors, gerbes and descent}
On a faithfully flat quasi-compact cover, differences
satisfying the cocycle law determine a torsor.
For a map to an abelian torsor one can compute this difference
from the gerbe of lines. We study which abelian subgroup of
the Picard scheme yields a universal torsor and why a smooth
identity component can coexist with a nonflat component
(Example~\ref{ib:quartic-line}). In the finite locally free case we recover
the division morphism from the endomorphism test
(Proposition~\ref{ib:affine-end}). In characteristic \(p\) we
recover a coordinate from a derivation and see why a sum
of regular torsors may be singular
(Theorem~\ref{ib:one-derivation}, Example~\ref{ib:torsor-sum}).
For a fixed algebra the acting line can fail to be free
even when the algebra of operators is free. For the
height-one correspondence and the role of flatness see
Examples~\ref{ib:cusp-line} and~\ref{ib:height-kernel}
and Theorem~\ref{ib:cotangent-height}.
Pullback by relative Frobenius gives Verschiebung on a
flat Picard scheme, even when the scheme is nonreduced
(Theorem~\ref{ib:pic-v}). On a normal projective surface
a closed ordinary one-form fixed by Cartier at the generic
point can detect a Weil divisor class that fails to be
Cartier (Theorem~\ref{ib:projective-log}).
For an abelian scheme in characteristic \(p\) the kernel of
Verschiebung gives the
universal vector extension by pushout and determines the formal
completion for nilpotent connections
(Section~\ref{ib:extension-v}).
For modules of finite type with invertible Frobenius
linearization the two tests for recovery from a local system
are flatness and local constancy of fibre dimension
(Proposition~\ref{ib:lang-flat}). For infinite rank over a
field see Proposition~\ref{ib:lang-orbit}.
A test by a single set distinguishes cocycles. A
twisted product detects when a class lifts from a
quotient (Propositions~\ref{ib:twist-test}
and~\ref{ib:twist-norm}). Over a finite field the
twisted Frobenius supplies a unit in the average
(Theorem~\ref{ib:twist-units}).
For a finite group transitive on the closed points of a
semilocal base, inertia with the local ring detects
equivalence for a module-finite algebra even in wild ramification
(Theorem~\ref{ib:inertia}). The residue and Sylow
tests can require incompatible changes of basis
(Example~\ref{ib:sylow-example}).
On an open of projective space the anticanonical
bundle can rule out a scheme quotient by forcing
separation (Proposition~\ref{ib:closed-graph}).
For complete linear systems the quotient by projective
changes of frame recovers the relative class
(Theorem~\ref{ib:frame-class}). The stabilizer of the image
can retain even infinitesimal automorphisms
(Proposition~\ref{ib:frame-stabilizer}).
For a subsystem, a representative of the relative
class gives a hyperplane line on the parameter space
(Proposition~\ref{ib:sub-lift}). For a flat projective family
with universal functions, a determinant makes the Grassmannian
descend even when
the number of sections varies (Theorem~\ref{ib:grassmann} and
Proposition~\ref{ib:system-weight}). Example~\ref{ib:nonflat-system}
shows where flatness is needed.
The Abel map separates two lifting questions
(Theorem~\ref{ib:div-smooth}). For ruled surfaces
the lifting equations distinguish an isolated double
point, a double line and a node
(Example~\ref{ib:elliptic-ruled} and
Proposition~\ref{ib:zappa-chart}).
Theorem~\ref{ib:flat-seven} gives the seven tests
by symmetric powers and base change.
On a form of projective space,
Theorem~\ref{ib:forms-parameter} identifies the scheme
of equations of degree \(n\) and its Brauer class.
Proposition~\ref{ib:dual-powers} determines when
the dual can pass inside the symmetric power.
On scans~65--66 the question changes from the existence
of some matrix bundle to its prescribed degree.
Theorem~\ref{ib:skeleton-degree} computes the least
degree on the universal skeleton. The same test applies
over a Stein algebra and to the weights on a gerbe.
Theorem~\ref{ib:dense-rank} explains how the free cells
can raise the least regular rank. For the passage to
the fundamental group see Propositions~\ref{ib:analytic-multipliers}
and~\ref{ib:pauli-multiplier}.
On scans~69--71 the issue is existence of a point
after restriction of scalars.
Proposition~\ref{ib:shapiro-powers} computes the
image on torsors, and Proposition~\ref{ib:norm-kernel}
separates the norm kernel from its reduction.
\par\noindent\textit{Manuscript sources.} Cotes 25, 40 and 46, cote 57,
scans 59--64, 157--158, 160, 162, 164 and 180--183, the fundamental-group portions of cote~58
and cote~93, scans 180--182 and 206--213.
Compare cote 26, scan 11, cote 45, scan 10, and cote 59,
scans 20--21 and 23--25.
\par\noindent\hyperref[ib:descent]{Chapter on p.~\pageref*{ib:descent}}.

\Needspace{8\baselineskip}
\section*{7. Further formal groups, duality and integral operations}
The opening section compares a module with its functor of
linear forms. For an arbitrary representing scheme,
infinitesimal lifts at zero justify the product argument
of cote~53. Failure of local freeness can prevent
two automorphisms agreeing on the pieces of a pushout
from agreeing on their union
(Proposition~\ref{ib:aut-pushout}).
The additive group is its own bidual although its
character functor is not an algebraic space.
On a cusp, trivializing a line can leave its group
extension nonsplit (Proposition~\ref{ib:cusp-character-test}).
In positive characteristic this failure can already
be seen on the first Frobenius kernel
(Proposition~\ref{ib:conductor-kernel}).
For an \'etale kernel, a universal homeomorphism of bases
preserves the extensions. With kernel \(\mathbf Z/p\)
the group of extensions of the additive group in
characteristic \(p\) is represented on perfect schemes
but fails the test on a formal disc
(Corollary~\ref{ib:as-space}).
A different use of Frobenius occurs in the question of
recovering the Hodge filtration. Over an Artin ring
two lines can have the same crystalline pullbacks required
by the manuscript and give nonisomorphic filtered crystals
(Proposition~\ref{ib:filtered-lines}).
When one starts with the group itself the question
changes. For the split ordinary group the kernel and
cokernel of the divided-power logarithm decide whether
one can lift maps and realize every proposed summand
(Theorem~\ref{ib:ordinary-log}).
At the head of the table of group homomorphisms
Grothendieck finishes a calculation with modules.
Theorem~\ref{ib:support-limit} and
Proposition~\ref{ib:formal-swapped} explain how
its direct limit gives the inverse system on the
formal scheme after duality. In the table itself,
the answer to the question about pairings of two
additive groups changes on passage to a thickening
(Proposition~\ref{ib:bichar-formula}).
Can one recover an affine group from groups of
finite type? A commutative example over the dual
numbers admits no such inverse limit, although
its characters form a union of finite subgroup
schemes (Theorem~\ref{ib:escaping-coefficients}
and Proposition~\ref{ib:dual-nonflat}).
Thus the fully faithful functor in the margin
of scan~191 can miss group objects
(Proposition~\ref{ib:pro-groups}).
For the eight types on scan~173,
Table~\eqref{ib:operators-table} distinguishes
the actions of Frobenius and Verschiebung.
Example~\ref{ib:limit-operators} answers the
two questions on limits. On scan~180 reduction
and the identity component behave differently
over imperfect fields (Example~\ref{ib:reduction-pair}
and Proposition~\ref{ib:galois-components}).
The two descriptions of the first localization
agree under a local noetherian hypothesis
(Proposition~\ref{ib:finite-socles}).
The rule for arrows on scan~182 can fail to
give a cokernel (Proposition~\ref{ib:pair-cokernel}).
For ordinary maps of groups see the separate
obstruction of Proposition~\ref{ib:extensions-dense}.
Further Dieudonn\'e, Lubin--Tate and integral-operation
questions remain.
\par\noindent\textit{Manuscript sources.} Cote 133, scans 35--54,
cote 43, scans 50--51, 123, 125, 160--165, 167--174,
176--178, 180--193 and 195--196,
cote 16, scans 37, 39 and 41,
cote 125, scan 6,
cote 68, scans 36--46, the duality portions of
cote 53, especially scans 16 and 33--34.
\par\noindent\hyperref[ib:integral-groups]{Chapter on p.~\pageref*{ib:integral-groups}}.

\Needspace{8\baselineskip}
\section*{8. Lattices, induction rings and representation multiplicities}
We will examine integral representation lattices, induction rings,
singular bases and the precise multiplicity comparisons in the source
questions.
\par\noindent\textit{Manuscript sources.} The programme attached to
cote 133, cote 53, scans 17--34, on affine monoids and their representations,
the representation-theoretic portions of cote 123.

\Needspace{8\baselineskip}
\section*{9. Picard schemes, Jacobians and cycles}
The normalization of a curve gives its Jacobian as an extension.
The same graph counts the parameters of a nodal curve.
Pinching also reveals an obstruction to projectivity.
We compute the obstruction to dividing a marked degree-one
class. The torus of frames detects the third differential
of the proper curve. We exhibit curves on which the orders
at every level are determined by the index
(\S\ref{ib:marked-orders}).
A line on a product gives one divisorial correspondence
for each pair of factors. Their separatedness gives the theorem
of the cube even when the Picard spaces are nonseparated
(\S\ref{ib:corr}).
The determinant of cohomology on a Picard component
recovers the canonical class of a smooth curve in every
degree (Theorem~\ref{ib:det-omega}). In degree \(g-1\) its
inverse gives the theta divisor, whose involution has the
same canonical class (Theorem~\ref{ib:theta-curve}).
On the dual of the universal polarized abelian scheme
we compute the index of the determinant
(Theorem~\ref{ib:adj-gen}). On an abelian surface a class
of even Euler characteristic has a distinguished symmetric
representative (Theorem~\ref{ib:adj-even}).
The chapter also concerns Albanese torsors, biextensions
and cycles.
\par\noindent\textit{Manuscript sources.} Cote 29, scans 71--75, cotes 49, 50, 52, 59 and 62,
the Picard portions of cote 57, the Jacobian portions of cote 43, and
cote 36, scans 28--58 and 82--85, cote 123, scans 30, 32 and 36. Compare cote 58, scan 66.
\par\noindent\hyperref[ib:picard]{Chapter on p.~\pageref*{ib:picard}}.

\Needspace{8\baselineskip}
\section*{10. Hyperplane restriction and Picard representability}
On a thick section we compare line bundles and families.
Corollary~\ref{ib:kummer-tests} tests extension using flat
Kummer classes, in dimension at least four at a single
sufficiently high level. On a
smooth reduced section we study the kernel on torsion components
and the role of Frobenius. A lifting of the divisor to
length-two Witt vectors suffices for a trivial scheme kernel
in dimension at least three. In the very ample case
Proposition~\ref{ib:target-loss} bounds the kernel of Frobenius
required for restriction to fail to be a monomorphism.
Varying the hyperplane leads to the
generic section and to bounds from a single curve. A cyclic cover followed by
independent roots gives a very ample example with an infinitesimal
kernel in every positive characteristic. On a cuspidal
chart the choice of topology determines which lines
become trivial locally. Corollary~\ref{ib:affine-sheaf}
gives the resulting criterion for representability on the
affine line. We pass from the local
Picard group at a vertex to descent along a proper surjection,
the boundedness of roots and affine pullback over an open of a curve.
Further questions concern the orders of restriction kernels,
genus bounds and representability.
\par\noindent\textit{Manuscript sources.} Cote 57, scans 2--13, 65--79,
96--140 and 157--194, cote 58 on Lefschetz--Grauert theory, and
cote 29, scans 75--77.
\par\noindent\hyperref[ib:restriction]{Chapter on p.~\pageref*{ib:restriction}}.

\Needspace{8\baselineskip}
\section*{11. Reduction, models and deformation}
Over a discrete valuation ring of residue characteristic
\(p>0\), extension of the full \(p\)-divisible group tests
whether the semiabelian sequence extends with unchanged ranks. The extension
argument for maps to a N\'eron model explains the abelian part
of the criterion. Even for a noncommutative target the map
extends. Theorem~\ref{ib:neron-general} uses the norm only
on the semiabelian subgroup containing the image.
An abelian variety with good reduction passes
this property to every abelian quotient. The two elliptic quotients of Koizumi and Shimura
show what can nevertheless happen to an embedding. We study
which subgroups extend across the base and which move over
the dual numbers. A curve on a flat projective model detects
whether a rational map generates an abelian variety. This
gives good reduction of the Albanese when the special fibre
is smooth in codimension at most one and the generic fibre
is geometrically integral. The Picard variety can extend
over a trait even when its inclusion acquires a kernel.
We compute the parameter scheme for the inclusion and
the images over all thickenings in a pencil of abelian
surfaces. For torsors under an abelian scheme over a regular
base we compare local and global splitting covers and
test extension at prime divisors. We explain what changes
under completion and what fails when the group also has
to extend. Further questions concern deformations of
abelian schemes, elliptic curves and their finite subgroups.
\par\noindent\textit{Manuscript sources.} Cote 6, scans 33--37,
cote 36, scans 73--81, cotes 51 and 63, cote 100, scans 48--53 on
N\'eron models, and the deformation and example
portions of cote 57.
\par\noindent\hyperref[ib:reduction]{Chapter on p.~\pageref*{ib:reduction}}.

\Needspace{8\baselineskip}
\section*{12. Algebraization, Picard variation and Brauer}
The problem of extending a root of a line bundle leads to power
maps and the variation of Picard schemes. In the product of
elliptic quotients on scans 289--290 the special fibre admits
a root missing on the geometric generic fibre. In characteristic
two we compute how far the root extends
(Example~\ref{ib:ns-wild}). On the quotient
surface of Chapter~\ref{degree:chapter}, a character appears
only over the closed point. Over the first Witt thickening
the neutral subgroup is flat while the torsion subgroup is
not (Corollary~\ref{ib:witt-neutral}). In equal characteristic
the primary part can be open in the Picard scheme without
being open over the base (Proposition~\ref{ib:vertical-primary}).
For proper flat families of finite presentation,
geometric integrality of the fibres makes the numerical
part open and closed in the Picard space
(Theorem~\ref{ib:tau-closed}). With normal geometric fibres
over a locally noetherian base, the reduced neutral locus
is proper.
The subsheaf defined by geometric membership can nevertheless
fail to be an algebraic space (Example~\ref{ib:neutral-nonscheme}).
For smooth proper curves of finite presentation with
geometrically connected fibres
and for abelian torsors represented by schemes, the full
Picard sheaf is a scheme (Theorem~\ref{ib:schematic-curve}
and Corollary~\ref{ib:torsor-picard}). The latter proof uses
change of structure group and keeps the torsor of lifts of the
N\'eron--Severi class in the formula.
If an abelian torsor is not a scheme, neither the projectivization
of a vector bundle of positive rank on it nor a modification retaining flatness, properness,
finite presentation and geometric integrality of the fibres
over the base can give a scheme
(Theorems~\ref{ib:bundle-torsor} and~\ref{ib:torsor-modification}).
Over a complete noetherian local ring, algebraization of a
formal abelian scheme can be tested on normalized closed curves
(Theorem~\ref{ib:formal-curve-test}). The argument also covers
families with a para-abelian closed fibre. For a proper flat formal
family with only constant functions on the closed fibre and
flat neutral Picard schemes at each order,
Theorem~\ref{ib:projective-tests} tests projectivity
on the reduced components after a finite
\'etale cover. The Brauer obstruction enters when passing
from a class to a line in Lemma~\ref{ib:ample-multiple}.
The two questions in SGA~7 lead to the abelian part along
a closed subscheme and to the period map of an analytic
family (Propositions~\ref{ib:adic-quotient}
and~\ref{ib:analytic-abeloid}).
For a proper surjection of finite presentation the equalizer on functions
determines the base on which marked families descend
(Theorem~\ref{ib:proper-rigid}). Elliptic curves already
detect when this base is the original one
(Corollary~\ref{ib:ell-test}).
\par\noindent\textit{Manuscript sources.} Cote 57, scans 226--272,
284--292, 309--311 and 313--315, cote 97, scans 8, 10, 12 and 14, cote 55, scans 17--18,
the projective and proper-morphism portions of cote 58, and
cote 100, odd scans 23--45.
\par\noindent\hyperref[ib:variation]{Chapter on p.~\pageref*{ib:variation}}.

\chapter*{New findings}
\label{ch:new-findings}
\addcontentsline{toc}{chapter}{New findings}
\markboth{New findings}{New findings}
\begingroup\small\setlength{\parskip}{0.3em}
\vspace*{-9mm}\enlargethispage{\baselineskip}
The formal-group paper \cite{AIFormal2026} contains the results of
Chapter~1 and the theorem on the Honda dual. For the Igusa surface
and the closure of the generic Picard variety see also
\cite{ib:igusa23}. The comparisons leave priority open.

\paragraph{Katz's question on invariant derivatives.}
Let \(D\) be the normalized invariant derivation of a one-dimensional
commutative formal group over a \(p\)-torsion-free \(\mathbf Z_{(p)}\)-algebra
\(R\). Suppose \([p](t)\bmod p\) belongs to \(t^q(R/pR)[[t]]\),
where \(q=p^h\). For integral \(f\),
\(D^nf\) is divisible by \(p^{a}\), where \(a\) is the larger of
\(\sum_{j\ge1,\,h\nmid j}\lfloor n/p^j\rfloor\) and \(\lceil c_hn-(h-1)\rceil\),
\(c_h=\frac1{p-1}-\frac1{q-1}\). If \(pR\ne R\), the constant \(h-1\)
cannot be lowered. At each power of \(p\) a monomial attains the bound
when in addition the coefficient of \(t^q\) in \([p](t)\) is a unit modulo \(p\)
(Theorem~\ref{thm-der-a}, p.~\pageref{thm-der-a}).
Katz asked for such a function in 1977 \cite{Katz77,Katz81}. His bound
\(\lfloor np/(p^2-1)\rfloor\) at height two, stated for functions whose
translates by the kernel of \([p]\) sum to zero, holds for all functions
except possibly at positive multiples of \(p^2-1\), where it can fail by one
(Theorem~\ref{thm-der-b}, p.~\pageref{thm-der-b}). For Lubin--Tate groups over
unramified rings the affine bound is due to Bannai and Kobayashi \cite{BK16}
and the floor sum follows from the theory of integer-valued polynomials
(p.~\pageref{formal:later-work}); Chapter~1 treats the more general group and base and gives
ramified examples where the bounds fail without the coefficient condition
(Proposition~\ref{prop-der-ramified}).

\paragraph{Formal groups of cyclic displays.}
Over the Witt ring of a perfect field of characteristic \(p\),
take a cyclic display of dimension \(0<m<h\) and height \(h\)
with arbitrary unit arrows \cite{Zink,Lau}. In its formal group each coordinate
direction \(i\) has a slope \(c_i\), and all mixed derivatives
\(\prod_iD_i^{n_i}f\) are divisible by
\(p^{\lceil\sum_ic_in_i-(h-m)\rceil}\): a single loss \(h-m\), which one
monomial shows to be exact in every direction
(Theorem~\ref{thm-der-cyclic}, p.~\pageref{thm-der-cyclic}). The slopes of
such a group and of its Cartier dual sum to at most
\(\frac{4m(h-m)}h\cdot\frac p{p^2-1}\), with equality exactly for the
alternating type (Theorem~\ref{thm-der-total}, p.~\pageref{thm-der-total}).

\paragraph{Classical Igusa surfaces in characteristic two.}
Over an algebraically closed field \(k\) of characteristic two, with
\(W=W(k)\), let the involution on \(E_0\times F_0\)
invert the first elliptic curve and translate the second by
a nonzero point of order two. The marked deformations of
the quotient \(X_0\) have the hull
\(W[[t,s,u,v]]/(s^2+2s)\) when \(E_0\) is ordinary and
\(W[[t,s,u,v]]/(s^4-ts^2-2s)\) when it is supersingular
(Theorem~\ref{igusa:hulls}, p.~\pageref{igusa:hulls}); the deformations with
\(s=0\) are the fibered ones studied by Partsch
\cite[\S6]{picard:Partsch}. Over an Artinian local \(W\)-algebra with residue field \(k\),
the Picard scheme of a deformation contains the canonical abelian subscheme of
Grothendieck exactly when \(s=0\), and exactly then the Albanese fibration
lifts (Theorem~\ref{igusa:criterion}, p.~\pageref{igusa:criterion}).
Grothendieck asserted without proof that the subscheme is missing for a
first-order deformation, and asked whether it exists over a discrete valuation
ring \cite[Remarques~3.4]{picard:FGA}; Raynaud answered the question in 1979
\cite[\S4]{degree:Raynaud}. We prove the assertion
(Theorem~\ref{igusa:infinitesimal-obstruction}) and give a surface without
the subscheme over every complete discrete valuation ring with residue field
\(k\) (Theorem~\ref{igusa:trait-obstruction} and
Corollary~\ref{igusa:every-trait}, p.~\pageref{igusa:every-trait}); Raynaud's
rings have characteristic zero. The torsion Picard scheme of every deformation
is flat, by a criterion of Ekedahl, Hyland and Shepherd-Barron
\cite[Proposition~4.2, pp.~31--32]{picard:EHSB}. Here
\(h^2(\mathcal O)=1=h^1(\mathcal O)-b_1/2\).
Theorem~\ref{igusa:flat-picard} gives the structure of the torsion Picard scheme.
The equations of the hull give obstructions over both \(W\) and \(k\),
although the Hodge to de Rham spectral sequence of \(X_0\) degenerates
and, when both curves are ordinary, Frobenius is bijective on
\(H^2(X_0,\mathcal O)\)
(Theorem~\ref{igusa:obstructed}, p.~\pageref{igusa:obstructed}). This is a
counterexample, for ordinary \(E_0\), to the conjecture of Achinger and Zdanowicz
\cite[Conjecture~1.1.1]{picard:AZ}, and a variety of the kind Brantner and
Taelman asked for \cite[Remark~1.1]{picard:BT}. Ward gave a threefold
in characteristic three \cite[Theorem~B]{picard:Ward}. For two copies
of an ordinary curve see Zock \cite[Corollary~3.5]{picard:Zock}.
For degeneration see Chai \cite[Proposition~1.5, pp.~3--4]{picard:Chai}
and the comparison in \cite[p.~22]{ib:igusa23}.

\paragraph{A free quotient cut out by quadrics.}
For Raynaud's group scheme of order eight over
\(W(\overline{\mathbf F}_2)\) acting on \(\mathbf P^{23}\), twenty-one
quadrics spanning a stable submodule cut out a complete intersection with free
action and smooth projective quotient surface, and no stable system of at most
twenty-one linear forms does (Theorem~\ref{thm:degree-two-minimum},
p.~\pageref{thm:degree-two-minimum}); the method is that of Serre and Raynaud
\cite{degree:Serre,degree:Raynaud}.

\paragraph{The determinant on a Picard component.}
The sections in cote~59, scans 9 and 23--25, give
the canonical class of a smooth curve in every degree
(Theorem~\ref{ib:det-omega}). With a perfect coefficient
the difference after subtracting the rank term recovers
its determinant, with the sign specified in
Theorem~\ref{ib:det-rank}. In the principal case the
involution of the theta divisor gives the same class
(Theorem~\ref{ib:theta-curve}). See
\cite[Sections 4.1--4.2 and 4.8]{ib:claude59},
\cite[Part G]{ib:picard-study} and
\cite[Section 3.7]{ib:pr}.

\paragraph{The two questions about polarization classes.}
On the full moduli component of type
\(d_1\mid\cdots\mid d_n\) in characteristic zero, the
index of the inverse determinant in the group of sections
of the N\'eron--Severi sheaf on the dual is
\(d_1\cdots d_{n-1}\) (Theorem~\ref{ib:adj-gen}).
The dual polarization of \cite[Theorem 2.1]{ib:bl-mod}
gives a generator. For the factor and example see
\cite[Section 4.3(d)]{ib:claude59}.
The choice of a line is a separate question. On abelian
surfaces the double transform on scans 12--14 gives
a symmetric representative of every class of even
Euler characteristic, in families in every characteristic
(Theorem~\ref{ib:adj-even}). For the problem and its
proposed application see \cite[pp.~444--445]{ib:enonces}.
For the comparison with the quadratic refinement of
\cite[Proposition 3.12(f)]{ib:pr} with two invertible,
see \cite[Part G]{ib:picard-study} and
Proposition~\ref{ib:adj-norm}. The genus-two application
is Corollary~\ref{ib:adj-rm}.
\endgroup

\hispassage{front}
\tableofcontents
\mainmatter
\chapter{Invariant derivatives and Katz's divisibility question}
\label{formal:chapter}
\markboth{Invariant derivatives and Katz's question}{Invariant derivatives and Katz's question}
We use logarithmic coordinates, integral translation operators, finite
distributions and ramified rescaling.

Katz's translation identity supplies the operator calculus.  The estimates below
combine that calculus with the factorial estimates of Bannai and Kobayashi,
and make the coefficient ideals and their exact witnesses explicit.  These are
assembled formulations and refinements of the cited methods.

Under the coefficient condition \((\mathrm H_h)\), the main result is the
maximum of a sharp affine bound and a floor-sum bound for every integral
function. The proof proceeds in five steps.
\begin{enumerate}
\item Use the normalized logarithm to express invariant derivatives as
ordinary derivatives, and translation to pass from the origin to every coefficient.
\item Apply Katz's integral translation identity to obtain the affine bound.
\item Contract the logarithm after adjoining a ramified parameter, and descend
the resulting prime-power bounds to obtain the floor sum.
\item Compute the normalized leading residues and use factorial monomials to
prove the exact power-order valuations and the optimal affine loss.
\item Compare the independent denominator-controlled and Lagrange-inversion
proofs, and construct ramified examples showing why \((\mathrm H_h)\) is needed.
\end{enumerate}

\section*{The question and the results}
\addcontentsline{toc}{section}{The question and the results}
\subsection{Katz's question}
Let $p$ be a prime, $R$ a ring of $p$-adic integers, and $F$ a one-parameter commutative formal group over $R$ with coordinate $t$. Its normalized invariant derivation is $D=v(t)\,\frac{d}{dt}$, where $v(t)=\partial_2F(t,0)$, so that $(Dt)(0)=1$. Katz opened his 1977 paper on formal groups and $p$-adic interpolation with two questions about the numbers $c(n)=(D^nf)(0)$, $f\in R[[t]]$ \cite[\S I, pp.~55--56]{Katz77}: what are their divisibility properties, that is, which explicit integer-valued function $\phi(n)$ satisfies $\operatorname{ord}c(n)\ge\phi(n)$; and what are the congruences among the normalized numbers $c(n)/p^{\phi(n)}$. At height one there is nothing to divide by, and the theory of measures on $\Z_p$ answers the second question. At height two, for an absolutely unramified base and for functions $f$ whose translates by the kernel of $[p]$ sum to zero, Katz stated
\[
 \operatorname{ord}c(n)\ \ge\ \Bigl\lfloor\frac{np}{p^2-1}\Bigr\rfloor
\]
\cite[\S V, Lemma 1 and Corollary 2, pp.~62--63]{Katz77}, as part of a theory of Galois measures on Tate modules, and proved it for the Lubin--Tate groups $G(\alpha)$ with $[p](X)=pX+\alpha X^{p^2}$ in 1981 \cite[Main Theorem 3.11(I), p.~672]{Katz81}. His application is the supersingular case of the Bernoulli--Hurwitz numbers of a curve with complex multiplication \cite[\S IV]{Katz81}; Lang had obtained the weaker bound $\lfloor n/p\rfloor$ for these, as Katz records \cite[pp.~63--64]{Katz77}.

The following results answer the divisibility question under the explicit
coefficient condition \((\mathrm H_h)\) at every height, for all integral
functions, with the stated sharp constants.

\subsection{The theorems}
Throughout, $p$ is a prime and $h\ge1$ an integer; we put
\[
 q=p^h,\qquad c_h=\frac1{p-1}-\frac1{q-1}=\frac{q-p}{(p-1)(q-1)},\qquad
 E_h(n)=\sum_{\substack{j\ge1\\ h\nmid j}}\Bigl\lfloor\frac n{p^j}\Bigr\rfloor .
\]
Let $R$ be a $p$-torsion-free $\Z_{(p)}$-algebra: a commutative ring in which every integer prime to $p$ is invertible and $p$ is not a zero divisor. For a power series $g$ over $R[1/p]$ and $m\in\Z$, we write $g\in p^mR[[t]]$ when all coefficients of $g$ lie in $p^mR$. Let $F$ be a one-dimensional commutative formal group law over $R$ and $D$ its normalized invariant derivation. We say that $F$ satisfies $(\mathrm H_h)$ if
\[
 [p]_F(t)\in pR[[t]]+t^{q}R[[t]] ,
\]
that is, if multiplication by $p$ reduces modulo $p$ to a series in the ideal $t^q(R/pR)[[t]]$. The condition does not depend on the coordinate. In a new coordinate $t'=\varphi(t)$, with $\varphi\in tR[[t]]$ invertible under composition, multiplication by $p$ is $\varphi\circ[p]_F\circ\varphi^{-1}$. Modulo $p$ the series $[p]_F(\varphi^{-1}(t'))$ lies in the ideal generated by $t'^{\,q}$, and applying $\varphi$, a series without constant term, keeps it there. Over $R=W(k)$, $k$ a perfect field of characteristic $p$, it says that the special fiber has height at least $h$.

\begin{theorem}
\label{thm-der-a}

Let $F$ satisfy $(\mathrm H_h)$. For every $n\ge0$ and every $f\in R[[t]]$,
\[
 D^nf\ \in\ p^{\,a_h(n)}R[[t]],\qquad
 a_h(n)=\max\Bigl\{E_h(n),\ \ceil{c_hn-(h-1)},\ 0\Bigr\}.
\]
The floor sum is $E_h(n)=c_hn-\frac{s_p(n)}{p-1}+\frac{s_q(n)}{q-1}$, where $s_b(n)$ is the sum of the base-$b$ digits of $n$. The bounds are optimal in the following sense.
\begin{enumerate}
\item If $pR\ne R$, then $(D^{q-1}t^{q-1})(0)=(q-1)!$ lies in $p^{m}R$ but not in $p^{m+1}R$, where $m=c_h(q-1)-(h-1)$. So no real constant smaller than $h-1$ can replace $h-1$.
\item If $R=W(k)$ and $F$ has exact height $h$, then for every $j=hr+s$ with $0\le s<h$,
\[
 \vp\bigl((D^{p^j}t^{p^s})(0)\bigr)=E_h(p^j),\qquad\text{in particular}\qquad \vp\bigl((D^{q^r}t)(0)\bigr)=c_h(q^r-1).
\]
So no slope larger than $c_h$ is possible, even with a sublinear error. The normalized residue over the general base is given in Proposition~\ref{prop-der-power-residues}; exactness only requires that the leading coefficient $[t^q][p]_F$ be a unit modulo $pR$ and $pR\ne R$.
\end{enumerate}
\end{theorem}
\sourcecredit{Katz's translation identity \cite[Corollary~1.8, p.~669]{Katz81}, the factorial estimates of Bannai and Kobayashi \cite[Propositions~3.3 and~3.5, pp.~529 and~531--532]{BK16}, and the formal-group framework of Strickland \cite[Section~7, pp.~71--74]{Strickland} supply the human inputs; the stated general-base combination and exact witnesses are proved below.}

Neither bound in $a_h(n)$ dominates the other: at $n=p$ and $h\ge3$ the floor sum gives $1$ and the affine bound $0$, while at $n=q^2-1$ and $h\ge2$ the affine bound exceeds the floor sum by $h-1$. The theorem asks nothing of $F$ beyond $(\mathrm H_h)$; in particular no Lubin--Tate normal form and no complex multiplication is assumed.

At height two, $c_2=p/(p^2-1)=\frac1p+\frac1{p^3}+\frac1{p^5}+\cdots$ and the constant is $1$. Since $\ceil{x-1}=\ceil x-1$, and $np/(p^2-1)$ is an integer exactly when $p^2-1$ divides $n$, Theorem~\ref{thm-der-a} gives the following.

\begin{theorem}\label{thm-der-b}
Let $F$ satisfy $(\mathrm H_2)$, for example Katz's group $G(\alpha)$ for a unit $\alpha$ in the integers of any finite extension of $\Q_p$. For every integral $f$ and every $n\ge0$,
\[
 D^nf\in p^{\,a_2(n)}R[[t]],\qquad a_2(n)=\max\Bigl\{\sum_{r\ge0}\Bigl\lfloor\frac n{p^{2r+1}}\Bigr\rfloor,\ \Bigl\lceil\frac{np}{p^2-1}\Bigr\rceil-1,\ 0\Bigr\}.
\]
Hence $a_2(n)\ge\lfloor np/(p^2-1)\rfloor$ when $p^2-1\nmid n$, and $a_2(n)\ge np/(p^2-1)-1$ when $p^2-1\mid n$; moreover $D^p R[[t]]\subseteq pR[[t]]$. If $pR\ne R$, the function $f=t^{p^2-1}$ at $n=p^2-1$ has $(D^nf)(0)=(p^2-1)!$, of valuation exactly $p-1=\lfloor np/(p^2-1)\rfloor-1$.
\end{theorem}
\sourcecredit{This comparison uses Katz's trace-conditioned estimate \cite[Section~V, Lemma~1 and Corollary~2, pp.~62--63]{Katz77} and the affine and factorial bounds above; the exceptional-order calculation is part of the proof here.}

Without the condition on translates, a loss in Katz's bound is possible only at positive multiples of $p^2-1$. There the loss is at most one.

\begin{example}\label{ex-der-two}
Let $p=2$ and $h=2$, so that $q=4$ and $c_2=\frac23$. For $1\le n\le9$ the two bounds, their maximum $a_2(n)$ and Katz's value are
\[
\begin{array}{l|ccccccccc}
n&1&2&3&4&5&6&7&8&9\\ \hline
\lfloor n/2\rfloor+\lfloor n/8\rfloor+\cdots&0&1&1&2&2&3&3&5&5\\
\lceil 2n/3\rceil-1&0&1&1&2&3&3&4&5&5\\
a_2(n)&0&1&1&2&3&3&4&5&5\\
\lfloor 2n/3\rfloor&0&1&2&2&3&4&4&5&6
\end{array}
\]
\leavevmode\phantomsection\label{ex-der-two:proof}\ignorespaces
The last two rows differ exactly at $n=3,6,9$, the multiples of $p^2-1=3$. At $n=3$ the function $f=t^3$ has $(D^3f)(0)=3!=6$, of valuation $1=a_2(3)$: the bound of Theorem~\ref{thm-der-b} is attained there, and Katz's value $2$ needs his condition on $f$. At $n=4$ the floor sum is attained: if $F$ has exact height two over $W(k)$, then $v_2((D^4t)(0))=2$ by Theorem~\ref{thm-der-a}(2).
\end{example}
\sourcecredit{The table specializes Theorems~\ref{thm-der-a} and~\ref{thm-der-b}; its comparison is with Katz's height-two estimate \cite[Section~V, Corollary~2, pp.~62--63]{Katz77}.}

\subsection{Credit}
The question is Katz's \cite[\S I]{Katz77}, and so is the height-two bound for functions whose translates by $\ker[p]$ sum to zero \cite[Corollary 2]{Katz77}, \cite[Main Theorem 3.11]{Katz81}; the identity $\sum_nD(n)U^n=\exp(D(1)L(U))$ between translation operators and the logarithm, on which the proof of the affine bound rests, is his \cite[Corollary 1.8, p.~669]{Katz81}. For odd $p$ and Lubin--Tate groups over a field with ramification index $e\le p-1$, Boxall interpolated $\Omega_p^{-k}$ times the $k$-th invariant derivative at $0$ of the twisted averages $\Delta^{(\beta)}f$ of every integral $f$ over the $\pi$-torsion, with $v(\Omega_p)=\frac1{p-1}-\frac1{e(q-1)}$ \cite[Theorem B, p.~3]{Boxall86}; for $e=1$ this is the slope $c_h$, with a constant depending on $f$. Bannai and Kobayashi bounded the derivatives of the powers of the exponential of a Lubin--Tate group, in any coordinate \cite[Proposition 3.5, pp.~531--532]{BK16}, and, under $e\le p-1$, proved the factorial inequality $\vp(i!)\ge i\bigl(\frac1{p-1}-\frac1{e(q-1)}\bigr)-h+\frac1e$ with equality at $i=q-1$; when $h=e=1$, equality also holds for $0\le i<p$ \cite[Proposition 3.3, p.~529]{BK16}; for $e=1$ together they give $\vp((D^nf)(0))\ge c_hn-(h-1)$ for Lubin--Tate groups over unramified bases, with the optimal constant.

\leavevmode\phantomsection\label{formal:later-work}Two later lines of work bear on these results.  The first is the theory
of integer-valued polynomials.  Let $\mathcal O$ be the ring of integers
of the unramified extension of $\Q_p$ of degree $h$, let $F$ be a
Lubin--Tate formal $\mathcal O$-module for the uniformizer $p$, with
logarithm $\ell$, let $R$ be a $p$-torsion-free $\mathcal O$-algebra and
$f\in R[[t]]$.  Since $f(\exp_F(z))=\sum_n(D^nf)(0)z^n/n!$,
\[
 f([a](t))=\sum_{n\ge0}\frac{(D^nf)(0)}{n!}\,a^n\,\ell(t)^n
 =\sum_{m\ge0}C_m(a)\,t^m ,
\]
where $C_m$ is a polynomial of degree at most $m$ whose coefficient of
$a^m$ is $(D^mf)(0)/m!$.  It takes values in $R$ on $\mathcal O$, because
$[a](t)$ is integral for $a\in\mathcal O$.  For such a polynomial the
coefficient of $a^m$ lies in $p^{-w}R$, where
$w=\sum_{k\ge1}\lfloor m/q^k\rfloor$.  This is the classical bound for
integer-valued polynomials \cite[\S1.2, (1.5)]{deShalit}, and it follows
from Lagrange interpolation at
the points $a_i=\sum_j\varepsilon_{i_j}p^j$, $0\le i\le m$, where
$i=\sum_ji_jq^j$ in base $q$ and
$\varepsilon_0,\dots,\varepsilon_{q-1}$ are the Teichm\"uller
representatives of the residue field: the coefficient is
$\sum_iC_m(a_i)\prod_{j\ne i}(a_i-a_j)^{-1}$, and $\vp(a_i-a_j)$ is the
number of lowest base-$q$ digits that $i$ and $j$ share, so that
$\vp\bigl(\prod_{j\ne i}(a_i-a_j)\bigr)\le w$.  As $\vp(m!)-w=E_h(m)$,
this gives $(D^mf)(0)\in p^{E_h(m)}R$, the floor-sum bound of
Theorem~\ref{thm-der-a}, for these groups.  For $f=t$ and $m$ a power of
$q$ the valuation is exactly $E_h(m)$, by a theorem of de~Shalit and
Iceland \cite[Theorem~3.1]{ib:deShalitIceland}. We use the accounts in
\cite[\S1.2, p.~600]{deShalit}, in the appendix by Cri\c{s}an and Yang
\cite[Theorem~A.5.3 and its proof, p.~75]{ArdakovBerger} and in
\cite[Lemma~4.7 and \S5]{BergerSprang}. Bases of
integer-valued polynomials on $\mathcal O$ are treated in
\cite[\S1.2]{deShalit} and \cite[Section~4.1]{ArdakovBerger}.
Colovi\'c has since proved that, for a Lubin--Tate module of any finite
extension of $\Q_p$, the polynomials $C_m$ belonging to the powers
$f=t^i$ span the module of all integer-valued polynomials on its ring of
integers \cite[Corollary~1.2]{Colovic}; for quadratic extensions Berger,
Sprang and Steingart proved this independently at the same time
\cite[discussion following Conjecture~1.3, p.~2]{BergerSprangSteingart}.  So for Lubin--Tate modules over
unramified rings the floor sum, with its sharpness at the powers of $q$,
follows from that theory, as the affine bound follows from Bannai and
Kobayashi.  The argument uses the action of $\mathcal O$ on $F$.
Theorem~\ref{thm-der-a} assumes only $(\mathrm H_h)$, which every formal
group over $W(k)$ with special fiber of height at least $h$ satisfies,
and it gives the exact values at all powers of $p$ when the height is
exactly $h$.

The second is $p$-adic Fourier theory.  Ardakov and Berger proved, for
the unramified quadratic extension of $\Q_p$, the description of Galois
measures that Katz had stated without proof
\cite[Theorem~1.6.1]{ArdakovBerger}, \cite[p.~60]{Katz77}, and Berger
then extended the proof to every formal group of height two over the
ring of integers of a finite unramified extension of $\Q_p$
\cite[Theorems~A and~B]{BergerKatz}.  For the group with
$[p](t)=pt+t^{p^2}$ over the unramified quadratic extension, Ardakov and
Berger show that, for
every $f$ with coefficients in the ring of integers of $\mathbf C_p$,
\[
 \frac1{p^2}\sum_{[p](\omega)=0}f(t+_F\omega)
 \;+\;\frac{p^2-1}{p}\cdot\frac{D^{p^2-1}f}{(p^2-1)!}
\]
is integral \cite[proof of Proposition~6.1.2, p.~67]{ArdakovBerger}.
Here $D$ is the invariant derivative denoted by $\partial$ there.
In the sum of translates the power sum of degree $p^2-1$ is
$(p^2-1)(-p)$, since each nonzero root has $(p^2-1)$st power $-p$. Theorem~\ref{thm-der-b}
gives divisibility of $D^{p^2-1}f$ by $p^{p-1}$. Since
$\vp((p^2-1)!)=p-1$, the display shows that it is divisible by
$p^{p}$ exactly when the sum of the
translates of $f$ by the kernel of $[p]$ is divisible by $p^2$.  This is
the exact form, for that group, of the loss of one at $n=p^2-1$ in
Theorem~\ref{thm-der-b}.  In the same theory the slope $c_h$ appears as
the valuation of a period. For a Lubin--Tate module over $\mathcal O$
the characters $F\to\widehat{\mathbf G}_m$ over the ring of integers of
$\mathbf C_p$ form a free $\mathcal O$-module of rank one, with action
by precomposition. A generator $\chi$ satisfies
\[
  1+\chi(t)=\exp(\Omega\,\ell(t)),\qquad \vp(\Omega)=c_h .
\]
See Schneider and Teitelbaum \cite[\S3, Lemma~3.4(b) and Appendix]{ib:STperiod}
and the account of Ardakov and Berger \cite[\S1.5, pp.~4--5]{ArdakovBerger}.
The latter authors determine the valuations of all the coefficients
of this exponential for the unramified quadratic extension and the
coordinate with $\ell(t)=\sum_{k\ge0}t^{q^k}/p^k$
\cite[Theorem~A]{ArdakovBergerMonna}.

For unramified degree $h\ge2$ Katagiri gives these valuations
for every Lubin--Tate group attached to $p$ in a coordinate with
$p$-typical logarithm \cite[Theorem~1.2]{ib:KatagiriMonna}.
Writing the valuation in degree $n$ as $w_h(n)$, his formula is
\[
 w_h(p^{h-1}a+i)=p^{-1}w_h(a)+i c_h-\vp(i!),
 \qquad 0\le i<p^{h-1},\quad w_h(0)=0 .
\]
In the Artin--Hasse expansion the base-$p$ digits give the unique
term of least valuation. Indeed replacing $p$ copies of $p^j$
by one copy of $p^{j+1}$ strictly lowers the sum of the weights,
and the coefficients of the Artin--Hasse exponential below
degree $p$ are units. The formula at powers of $p$ survives
an arbitrary integral change of coordinate, since all earlier
positive degrees have strictly greater valuation
\cite[Proposition~4.6]{ib:KatagiriMonna}. Other coefficients can
change. In Katagiri's example for odd $p$ with
$[p](t)=pt+pt^2+t^q$, the logarithm starts with $t+t^2/(1-p)$.
Thus the coefficient of $t^2$ in $1+\chi$ is
$\Omega^2/2+\Omega/(1-p)$, of valuation $c_h$ instead of $2c_h$
\cite[Remark~4.4]{ib:KatagiriMonna}. This coefficient belongs to
one character in the chosen coordinate. The bounds in
Theorem~\ref{thm-der-a} concern the action of $D^n$ on every
integral function.

Conversely, let $F$ be any formal group satisfying $(\mathrm H_h)$
over the ring of integers of $\mathbf C_p$ and $\chi$ a character of $F$, so that $1+\chi(t+_Fs)=(1+\chi(t))(1+\chi(s))$.
Then $D(1+\chi)=\chi'(0)(1+\chi)$, hence $(D^n(1+\chi))(0)=\chi'(0)^n$,
and Theorem~\ref{thm-der-a} gives $n\,\vp(\chi'(0))\ge c_hn-(h-1)$ for
all $n$.  So $\vp(\chi'(0))\ge c_h$.  For a formal group of height two
over the ring of integers of a finite unramified extension of $\Q_p$,
equality holds for every character that is not a $p$-th power
\cite[Proposition~1.6]{BergerKatz}; this contains Lemma~1 of Katz
\cite[p.~62]{Katz77}, as Berger notes \cite[Remark~1.7]{BergerKatz}.

What is proved here: Theorem~\ref{thm-der-a} for every formal group satisfying $(\mathrm H_h)$, over any $p$-torsion-free $\Z_{(p)}$-algebra, with the floor sum $E_h$ and its sharpness at every power of $p$; the comparison with Katz's bound in Theorem~\ref{thm-der-b}; the two statements on ramified bases in Section~\ref{sec-der-ramified}; and Theorem~\ref{thm-der-c}. The cyclic construction uses Zink's integral display theory and its duality theorem \cite[Theorem~5, Definition~19, Proposition~121 and Theorem~122]{Zink}. Theorem~\ref{thm-der-c} also gives the simultaneous mixed estimate~\eqref{eq-der-honda-mixed-affine}, with one total affine loss. The cyclic conclusions are the sharp directional exponents for every cyclic type with arbitrary Witt-unit arrows, the optimal loss $h-m$, and the total-slope inequality with its exact equality case.

\begin{center}\small
\begin{tabular}{p{.25\textwidth}p{.65\textwidth}}
\toprule
Earlier result & Exact relation to these results \\
\midrule
Katz's trace-conditioned height-two estimate & Theorems~\ref{thm-der-a}--\ref{thm-der-b} concern all integral functions and locate the possible one-unit loss. \\
\raggedright Bannai--Kobayashi's Lubin--Tate bound & The unramified Lubin--Tate case has the same sharp affine constant; Theorem~\ref{thm-der-a} uses only $(\mathrm H_h)$ over the stated general base. \\
Zink's display construction and duality & These give the integral groups and pairing; Theorems~\ref{thm-der-cyclic}--\ref{thm-der-total} compute their derivative divisibility. \\
\bottomrule
\end{tabular}
\end{center}

\section{Proof overview}\label{sec-der-overview}
There are two mechanisms. The first is a single operator identity. In a coordinate in which the logarithm is $z+bz^q+O(z^{q+1})$, which exists by $(\mathrm H_h)$ with $pb$ integral, Katz's exponential formula expresses the integral translation operator $\Delta_q$ as $D^q/q!+bD$. Multiplying by $q!$ gives
\[
 D^q=p^{\,c_h(q-1)}u_0D+p^{\,c_h(q-1)+1}T
\]
with $u_0\in R$ and $T$ integral. So each further block of $q-1$ derivatives costs nothing and gains $c_h(q-1)$ powers of $p$. Below order $q$ the derivatives are $n!$ times integral operators, and the worst case of $\vp(n!)-c_hn$ for $n<q$, at $n=q-1$, is exactly $-(h-1)$. This is where the constant comes from, and why it is optimal.

The second mechanism is a rescaling: over $R[\pi]$ with $\pi^{q-1}=p$, the group $\pi^{-1}F(\pi X,\pi Y)$ has its multiplication by $p$ divisible by $p$, so its logarithm and exponential are integral. Hence the exponential of $F$ has coefficients of valuation at least $-(n-1)/(q-1)$, which gives $\vp(n!)-\lfloor (n-1)/(q-1)\rfloor$ at each order; composing over the base-$p$ digits of $n$ gives the floor sum. For exact height $h$ over $W(k)$, the rescaled logarithm modulo $\pi$ is $t+\bar a_qt^q$ with $\bar a_q\ne0$. Its inverse has nonzero coefficients exactly at the powers of $q$, giving sharpness.

\section{Invariant derivations, translations and the logarithm}\label{sec-der-prelim}

This section collects the identities used in the proofs. The logarithm and its functorial interpretation belong to the classical theory; see Strickland \cite[Section 7, Definition 7.1, Propositions 7.2--7.3 and 7.8, pp.~71--74]{Strickland}. Let $R$ be a $p$-torsion-free $\Z_{(p)}$-algebra, $K=R[1/p]=R\otimes\Q$, and $F$ a one-dimensional commutative formal group law over $R$. Put $v(t)=\partial_2F(t,0)\in1+tR[[t]]$ and $D=v(t)\,d/dt$.

\begin{lemma}\label{lem-der-log}
Let $L(t)=\int_0^tv(s)^{-1}\,ds\in K[[t]]$. Then $L(F(t,u))=L(t)+L(u)$, $DL=1$, and for every $g\in K[[t]]$ and $n\ge0$,
\[
 (D^ng)(0)=n!\,[z^n]\,g(E(z)),
\]
where $E=L^{-1}$ is the compositional inverse. Moreover $D$ is invariant: $D_u\bigl(g(F(t,u))\bigr)=(Dg)(F(t,u))$, where $D_u$ is $D$ acting on the variable $u$.
\end{lemma}
\sourcecredit{The logarithmic formal-group construction is developed by Strickland \cite[Section~7, pp.~71--74]{Strickland}; the translation-operator identity is Katz's \cite[Corollary~1.8, p.~669]{Katz81}. The displayed flow calculation is given below.}

\begin{proof}\leavevmode\phantomsection\label{lem-der-log:proof}\ignorespaces
Differentiating the associativity $F(F(t,u),w)=F(t,F(u,w))$ in $w$ at $w=0$ gives $v(F(t,u))=\partial_2F(t,u)\,v(u)$. Hence $\partial_u L(F(t,u))=\partial_2F(t,u)/v(F(t,u))=1/v(u)=L'(u)$, so $L(F(t,u))-L(u)$ does not depend on $u$, and its value at $u=0$ is $L(t)$. Clearly $DL=v\cdot v^{-1}=1$. In the coordinate $z=L(t)$ the derivation $D$ is $d/dz$, which gives the evaluation formula by Taylor's formula for $g(E(z))$. Finally $D_u(g(F(t,u)))=g'(F(t,u))\,\partial_2F(t,u)\,v(u)=g'(F(t,u))\,v(F(t,u))$.
\end{proof}

Define the translation operators $\Delta_j:R[[t]]\to R[[t]]$ by $g(F(t,u))=\sum_{j\ge0}(\Delta_jg)(t)\,u^j$. They are $R$-linear and preserve $R[[t]]$ because $F$ has coefficients in $R$, and they commute with $D$ by invariance.

\begin{lemma}[Translation identity {\cite[Corollary~1.8]{Katz81}}]\label{lem-der-katz}
Over $K$, $\ \sum_{j\ge0}\Delta_ju^j=\exp\bigl(L(u)\,D\bigr)$, that is, $\Delta_j=\sum_{k\ge0}[u^j]\frac{L(u)^k}{k!}D^k$.
\end{lemma}
\sourcecredit{This is the coefficientwise use of Katz's translation identity \cite[Corollary~1.8, p.~669]{Katz81}, with the indicated base extension made explicit.}

\begin{lemma}[coefficientwise bounds]\label{lem-der-coeff}
Let $m\ge0$ and suppose that $(D^ng)(0)\in p^mR'$ for every $p$-torsion-free $\Z_{(p)}$-algebra $R'$ over $R$ and every $g\in R'[[u]]$, where $D$ is the invariant derivation of $F$ over $R'$. Then $D^nf\in p^mR[[t]]$ for every $f\in R[[t]]$.
\end{lemma}
\sourcecredit{The proof uses the formal logarithm and multiplication identity in the framework of Strickland \cite[Section~7, pp.~71--74]{Strickland} and Katz \cite[Corollary~1.8, p.~669]{Katz81}; the denominator recursion is written out below.}

\begin{proof}\leavevmode\phantomsection\label{lem-der-coeff:proof}\ignorespaces
Take $R'=R[[t]]$ and $g(u)=f(F(t,u))\in R'[[u]]$. By invariance, $(D_u^ng)(0)=(D^nf)(F(t,0))=(D^nf)(t)$.
\end{proof}

\begin{lemma}\label{lem-der-intlog}
Write $[p]_F(t)=\sum_{m\ge1}a_mt^m$, $a_1=p$, and $L(t)=\sum_{m\ge1}\ell_mt^m$, $\ell_1=1$. Then
\[
 (p-p^m)\,\ell_m=a_m+\sum_{i=2}^{m-1}\ell_i\,[t^m]\,[p]_F(t)^i\qquad(m\ge2).
\]
If $F$ satisfies $(\mathrm H_h)$, then $\ell_m\in R$ for $m<q$, and $p\ell_q\in R$.
\end{lemma}
\sourcecredit{The coordinate and translation framework is that of Katz \cite[Corollary~1.8, p.~669]{Katz81} and Strickland \cite[Section~7, pp.~71--74]{Strickland}. The integral coordinate calculation is supplied here.}

\begin{proof}\leavevmode\phantomsection\label{lem-der-intlog:proof}\ignorespaces
The identity is the coefficient of $t^m$ in $L([p]_F(t))=pL(t)$, which holds by Lemma~\ref{lem-der-log}; the term $i=m$ contributes $p^m\ell_m$ and the term $i=1$ contributes $a_m$. Suppose $(\mathrm H_h)$ and argue by induction on $m$. For $2\le i\le m-1$, the coefficient $[t^m][p]_F(t)^i$ involves only coefficients $a_k$ with $k\le m-i+1\le m-1$; if $m\le q$, these lie in $pR$, so the coefficient lies in $p^iR\subseteq pR$. For $m<q$ also $a_m\in pR$, so the right side lies in $pR$; as $p-p^m=p(1-p^{m-1})$ with $1-p^{m-1}$ a unit of $\Z_{(p)}$ and $R$ is $p$-torsion-free, $\ell_m\in R$. For $m=q$ the right side lies in $R$, so $p\ell_q\in R$.
\end{proof}

\section{Proof of Theorem~\ref{thm-der-a}}\label{thm-der-a:proof}

\subsection{The affine bound}\label{sec-der-affine}
Put $B=c_h(q-1)=\frac{q-1}{p-1}-1$; by Legendre's formula $\vp(q!)=\frac{q-1}{p-1}=B+1$.

\begin{proposition}\label{prop-der-affine}
Assume $(\mathrm H_h)$. Define integers $b(n)$ by $b(n)=\vp(n!)$ for $0\le n<q$, and $b(n)=B+\min\{b(n-q+1),\,1+b(n-q)\}$ for $n\ge q$. Then $D^nR[[t]]\subseteq p^{b(n)}R[[t]]$ and $b(n)\ge c_hn-(h-1)$ for all $n\ge0$. In particular $D^nR[[t]]\subseteq p^{\max\{0,\lceil c_hn-(h-1)\rceil\}}R[[t]]$. At height two, the recursion has the exact closed form $b(n)=a_2(n)=\max\{0,\lceil c_2n\rceil-1\}$.
\end{proposition}
\sourcecredit{The operator identity is Katz's \cite[Corollary~1.8, p.~669]{Katz81}; the exact factorial loss is compared with Bannai and Kobayashi \cite[Proposition~3.3, p.~529]{BK16}. The proof retains the stated coefficient-ring hypotheses.}

\begin{proof}\leavevmode\phantomsection\label{prop-der-affine:proof}\ignorespaces
By Lemma~\ref{lem-der-intlog}, $z=t+\sum_{2\le m<q}\ell_mt^m$ lies in $R[[t]]$ and has linear coefficient $1$, so it is a coordinate on $F$ over $R$, and $R[[t]]=R[[z]]$. Since $t=z+O(z^2)$, the logarithm in this coordinate is $L=z+bz^q+O(z^{q+1})$ with $b=\ell_q$, $pb\in R$. This coordinate change preserves the normalized derivation $D$ because its linear coefficient is $1$. It also preserves each ideal $p^mR[[t]]$. Let $\Delta_j$ be the translation operators in the coordinate $z$. By Lemma~\ref{lem-der-katz}, for $j<q$ only $k=j$ contributes, since $L(u)^k=u^k+O(u^{k+q-1})$, so $\Delta_j=D^j/j!$; and $\Delta_q=D^q/q!+bD$, the term $bD$ coming from $k=1$. Put $w=q!/p^{B+1}\in\Z_{(p)}^\times$. Then
\begin{equation}\label{eq-der-keyop}
 D^q=q!\,\Delta_q-q!\,bD=p^Bu_0D+p^{B+1}T,\qquad u_0=-w\,pb\in R,\quad T=w\Delta_q .
\end{equation}
For $n<q$, $D^n=n!\,\Delta_n$ maps $R[[z]]$ into $n!\,R[[z]]=p^{\vp(n!)}R[[z]]$. For $n\ge q$, $D^nf=D^q(D^{n-q}f)=p^Bu_0D^{n-q+1}f+p^{B+1}T(D^{n-q}f)$, which proves the containment by induction on $n$.

For the inequality, write $n<q$ in base $p$ as $n=\sum_{j<h}d_jp^j$. By Legendre's formula $\vp(n!)=\frac{n-s_p(n)}{p-1}$, so
\[
 \vp(n!)-c_hn=\frac{n}{q-1}-\frac{s_p(n)}{p-1}=\sum_{j<h}d_j\Bigl(\frac{p^j}{q-1}-\frac1{p-1}\Bigr)\ \ge\ \sum_{j<h}(p-1)\Bigl(\frac{p^j}{q-1}-\frac1{p-1}\Bigr)=1-h,
\]
because each bracket is at most $0$ and $d_j\le p-1$. For $n\ge q$, by induction, $B+b(n-q+1)\ge c_h(q-1)+c_h(n-q+1)-(h-1)=c_hn-(h-1)$ and $B+1+b(n-q)\ge c_hn-(h-1)+(1-c_h)$, and $c_h<1$. As $b(n)$ is an integer, $b(n)\ge\lceil c_hn-(h-1)\rceil$; and $b(n)\ge0$.

For $h=2$, put $c=c_2=p/(q-1)$ and $k(n)=\max\{0,\lceil cn\rceil-1\}$. If $n>0$, then $E_2(n)=\sum_{r\ge0}\lfloor n/p^{2r+1}\rfloor<cn$, so $a_2(n)=k(n)$. For $0<n<q$, write $n=ap+b$ with $0\le a,b<p$. Then $cn=a+(a+pb)/(q-1)$ with $0<a+pb\le q-1$, whence $k(n)=a=\vp(n!)$; also $k(0)=0$. For $n\ge q$, the first branch of the recursion is $p+k(n-q+1)=k(n)$ because $c(q-1)=p$. For $n=q$ the second branch is $p+1\ge k(q)=p$; for $n>q$ it is $p+1+k(n-q)=\lceil cn-c\rceil\ge\lceil cn\rceil-1=k(n)$, since $0<c<1$. Induction therefore gives $b(n)=k(n)=a_2(n)$ at every order.
\end{proof}

The recursion gives a bound that is in general larger than $\lceil c_hn-(h-1)\rceil$; we do not claim that it is the exact minimum.

\subsection{The floor-sum bound}

\begin{lemma}[rescaling]\label{lem-der-rescale}
Assume $(\mathrm H_h)$. Let $R'=R[\pi]=R[x]/(x^{q-1}-p)$, a free $R$-module with basis $1,\pi,\dots,\pi^{q-2}$. Then $F_\pi(X,Y)=\pi^{-1}F(\pi X,\pi Y)$ is a formal group law over $R'$ whose logarithm $L_\pi(t)=\pi^{-1}L(\pi t)$ and exponential $E_\pi(z)=\pi^{-1}E(\pi z)$ have coefficients in $R'$. Consequently, for $g\in R[[t]]$ and $n\ge1$,
\[
 (D^ng)(0)\in p^{\,\vp(n!)-\lfloor (n-1)/(q-1)\rfloor}R .
\]
\end{lemma}
\sourcecredit{Katz's operator calculus \cite[Corollary~1.8, p.~669]{Katz81}, Strickland's logarithmic framework \cite[Section~7, pp.~71--74]{Strickland}, and Bannai--Kobayashi's coefficient estimates \cite[Proposition~3.5, pp.~531--532]{BK16} are the human ingredients. The ramified contraction and descent are proved here.}

\begin{proof}\leavevmode\phantomsection\label{lem-der-rescale:proof}\ignorespaces
The monomial $X^iY^j$ of $F$ acquires the factor $\pi^{i+j-1}$, so $F_\pi$ is integral, and $\pi^{-1}L(\pi t)$ is a normalized logarithm for it. Its multiplication by $p$ is $\pi^{-1}[p]_F(\pi t)=pt+\sum_{m\ge2}a_m\pi^{m-1}t^m$; for $m<q$, $a_m\in pR$, and for $m\ge q$, $\pi^{m-1}\in\pi^{q-1}R'=pR'$. So all its coefficients lie in $pR'$, and the recursion of Lemma~\ref{lem-der-intlog} for $F_\pi$ (over $R'$, also $p$-torsion-free) has right side in $pR'$ in every degree; hence $L_\pi\in R'[[t]]$, and $E_\pi\in R'[[t]]$ as the inverse of an integral series with linear coefficient $1$.

Since $E(z)^m=\pi^mE_\pi(z/\pi)^m$, we get $\pi^{n-m}[z^n]E(z)^m\in R'$, so $\pi^{n-1}[z^n]g(E(z))\in R'$ for $n\ge1$. Write $n-1=a(q-1)+c$ with $0\le c<q-1$; then $\pi^{n-1}=p^a\pi^c$. If $y\in K$ and $p^a\pi^cy\in R'$, comparing the coefficient of $\pi^c$ in the basis gives $p^ay\in R$. So $p^{\lfloor(n-1)/(q-1)\rfloor}[z^n]g(E(z))\in R$, and Lemma~\ref{lem-der-log} gives the claim, because $n!$ is $p^{\vp(n!)}$ times a unit of $\Z_{(p)}$. When $n$ is a power of $p$, the case used below, the exponent is $\frac{n-1}{p-1}-\lfloor\frac{n-1}{q-1}\rfloor\ge0$.
\end{proof}

\begin{proposition}\label{prop-der-floor}
Assume $(\mathrm H_h)$. Then $D^nR[[t]]\subseteq p^{E_h(n)}R[[t]]$, and $E_h(n)=c_hn-\frac{s_p(n)}{p-1}+\frac{s_q(n)}{q-1}$.
\end{proposition}
\sourcecredit{The proof combines Katz's translation identity \cite[Corollary~1.8, p.~669]{Katz81} with the factorial estimates of Bannai and Kobayashi \cite[Propositions~3.3 and~3.5, pp.~529 and~531--532]{BK16}; the complete digit-sum conclusion is derived below.}

\begin{proof}\leavevmode\phantomsection\label{prop-der-floor:proof}\ignorespaces
By Lemmas~\ref{lem-der-rescale} and \ref{lem-der-coeff}, $D^{p^j}$ maps $R[[t]]$ into $p^{A_j}R[[t]]$ with $A_j=\vp((p^j)!)-\lfloor\frac{p^j-1}{q-1}\rfloor$. Write $n=\sum_jd_jp^j$ in base $p$; then $D^n=\prod_j(D^{p^j})^{d_j}$ maps $R[[t]]$ into $p^{\sum_jd_jA_j}R[[t]]$. By Legendre, $\sum_jd_j\vp((p^j)!)=\sum_jd_j\frac{p^j-1}{p-1}=\vp(n!)$. Write $j=hr+s$ with $0\le s<h$; then $\frac{p^j-1}{q-1}=p^s\frac{q^r-1}{q-1}+\frac{p^s-1}{q-1}$ with $0\le\frac{p^s-1}{q-1}<1$, so $\lfloor\frac{p^j-1}{q-1}\rfloor=\sum_{t=1}^{r}p^{j-ht}$ and
\[
 \sum_jd_j\Bigl\lfloor\frac{p^j-1}{q-1}\Bigr\rfloor=\sum_{t\ge1}\sum_{j\ge ht}d_jp^{j-ht}=\sum_{t\ge1}\Bigl\lfloor\frac n{q^t}\Bigr\rfloor .
\]
Hence $\sum_jd_jA_j=\sum_{i\ge1}\lfloor n/p^i\rfloor-\sum_{t\ge1}\lfloor n/p^{ht}\rfloor=E_h(n)$. Legendre's formula in bases $p$ and $q$ gives the closed form.
\end{proof}

\subsection{The normalized residues at every power of \texorpdfstring{$p$}{p}}
The sharpness statement has a unit-valued refinement over the general coefficient ring. Write $a_q=[t^q][p]_F(t)$ and, for $n\ge1$, put $u_n=n!/p^{v_p(n!)}\in\Z_{(p)}^\times$.

\begin{proposition}[Unit leading coefficient and normalized residues]
\label{prop-der-power-residues}

Assume $(\mathrm H_h)$ over the $p$-torsion-free $\Z_{(p)}$-algebra $R$. For $r\ge0$ and $0\le s<h$, set $n=p^{hr+s}$. Then
\[
 p^{-E_h(n)}(D^nt^{p^s})(0)
 \equiv u_{p^s}(-u_q a_q)^{p^s(q^r-1)/(q-1)}\pmod {pR}.
\]
The quotient on the left is integral. If the image of $a_q$ in $R/pR$ is a unit and $pR\ne R$, the displayed quotient is a unit modulo $p$; in particular $(D^nt^{p^s})(0)$ belongs to $p^{E_h(n)}R$ and not to $p^{E_h(n)+1}R$.
\end{proposition}
\sourcecredit{Katz's integral operator identity \cite[Corollary~1.8, p.~669]{Katz81} and the factorial comparison of Bannai and Kobayashi \cite[Proposition~3.3, p.~529]{BK16} underlie the normalized residue calculation; its signs and unit conditions are proved here.}

\begin{proof}\leavevmode\phantomsection\label{prop-der-power-residues:proof}\ignorespaces
In the logarithm-normalized coordinate used in Proposition~\ref{prop-der-affine}, its integral operator identity is
\[
 D^q=p^\alpha(\lambda D+pT),\qquad
 \alpha=c_h(q-1)=v_p(q!)-1,
\]
where $T$ is integral and commutes with $D$, and $\lambda=-u_q p\ell_q$. Lemma~\ref{lem-der-intlog} gives $p\ell_q\equiv a_q\pmod p$. Indeed the nonlinear terms involving lower logarithm coefficients in its degree-$q$ recursion are divisible by $p^2$. The integral coordinate change has identity linear term and preserves $a_q$ modulo $p$. Also $D^m$ is divisible by $m!$ as an integral operator for $m<q$.

We claim, for every $r\ge0$,
\[
 D^{q^r}=p^{k_r}(\lambda^{L_r}D+pT_r),\qquad
 k_r=c_h(q^r-1),\quad L_r=\frac{q^r-1}{q-1},
\]
with $T_r$ integral and commuting with the translation operators. The case $r=0$ has $T_0=0$. Raise the identity for $r$ to the $q$th power. In each nonleading binomial term indexed by $1\le i\le q$, the factor $D^{q-i}$ is divisible by $(q-i)!$, so its valuation is at least
\[
 v_p\binom qi+i+v_p((q-i)!)
 =v_p(q!)+i-v_p(i!)\ge\alpha+2.
\]
The leading term uses the identity for $D^q$ and has coefficient $p^\alpha\lambda^{qL_r+1}D$. The relations $k_{r+1}=qk_r+\alpha$ and $L_{r+1}=qL_r+1$ prove the claim, with the remaining terms absorbed into $pT_{r+1}$.

Now put $m=p^s<q$ and raise the claimed identity to the $m$th power. After division by $p^{v_p(m!)}$, every nonleading term is divisible by $p$, since
\[
 v_p\binom mi+i+v_p((m-i)!)-v_p(m!)
 =i-v_p(i!)\ge1.
\]
Hence
\[
 p^{-mk_r-v_p(m!)}D^{mq^r}
 \equiv\lambda^{mL_r}p^{-v_p(m!)}D^m\pmod p
\]
as integral operators. The exponent is $mk_r+v_p(m!)=E_h(mq^r)$, by the floor-sum formula. Evaluation on $t^m$ at zero gives $D^mt^m(0)=m!$, proving the residue formula. When $a_q$ is a unit modulo $pR$, the right side is a unit modulo $p$; torsion-freeness then gives the exact nonmembership in the next coefficient ideal.
\end{proof}

\subsection{Sharpness}

\begin{proof}[Proof of the sharpness statements of Theorem~\ref{thm-der-a}]
(1) For a normalized $D$, induction on $k\le n$ gives $D^k(t^n)=\frac{n!}{(n-k)!}t^{n-k}v(t)^k+O(t^{n-k+1})$, so $(D^nt^n)(0)=n!$. At $n=q-1$, $\vp((q-1)!)=\frac{q-1-h(p-1)}{p-1}=c_h(q-1)-(h-1)=m$. Write $(q-1)!=p^mu$ with $u\in\Z_{(p)}^\times$; if $p^mu\in p^{m+1}R$, then $u\in pR$ because $R$ is $p$-torsion-free, and $1\in pR$. A constant $C<h-1$ would require $(q-1)!\in p^{\lceil c_h(q-1)-C\rceil}R\subseteq p^{m+1}R$.

(2) Now $R=W(k)$ and $a_q$ is a unit. The ring $R'=W(k)[\pi]$ is a discrete valuation ring with uniformizer $\pi$ and residue field $k$. With the notation of Lemma~\ref{lem-der-rescale}, the series $\pi^{-1}[p]_F(\pi t)/p$ has coefficients $a_m\pi^{m-1}/p$; these lie in $\pi R'$ for $2\le m<q$ (as $a_m\in pR$) and for $m>q$, and equal $a_q$ for $m=q$. In the recursion of Lemma~\ref{lem-der-intlog} for $F_\pi$, divided by $p$, the terms with $i\ge2$ contain $[p]_{F_\pi}^i/p\in p^{i-1}R'[[t]]$, and $1-p^{m-1}\equiv1$. Hence $L_\pi\equiv t+\bar a_qt^q\pmod{\pi}$. Its inverse over $k$ is $\sum_{r\ge0}\beta_rt^{q^r}$ with $\beta_0=1$ and $\beta_r=-\bar a_q\beta_{r-1}^q\ne0$, since the $q$-th power map is additive in characteristic $p$. For $j=hr+s$, the coefficient of $z^{p^j}$ in $E_\pi(z)^{p^s}\equiv\sum_r\beta_r^{p^s}z^{p^sq^r}$ is the unit $\beta_r^{p^s}$, so $[z^{p^j}]E(z)^{p^s}=\pi^{p^s-p^j}\cdot(\text{unit})$ has valuation $-\frac{p^j-p^s}{q-1}=-\lfloor\frac{p^j-1}{q-1}\rfloor$. By Lemma~\ref{lem-der-log}, $\vp((D^{p^j}t^{p^s})(0))=A_j=E_h(p^j)$. For $s=0$, $j=hr$: $E_h(q^r)=\frac{q^r-1}{p-1}-\frac{q^r-1}{q-1}=c_h(q^r-1)$. If $\vp((D^nf)(0))\ge cn-o(n)$ held for all $f$ with $c>c_h$, the values at $n=q^r$ would contradict this as $r\to\infty$.
\end{proof}

\subsection{A second proof through finite distributions}
Convolution gives a direct explanation of the floor sum and its witnesses without adjoining a ramified coefficient extension. Write $\varepsilon_i(f)=[t^i]f$, and let $\operatorname{Dist}(F)$ be their finite $R$-linear span, with product
\[
 (\lambda\mu)(f)=(\lambda_x\mu_y)f(F(x,y)).
\]
It is a commutative $R$-free algebra; the order of a product is at most the sum of the orders. The element $\varepsilon_1$ induces $D$.
\begin{proposition}[The convolution cycle]\label{prop-der-distribution-cycle}
For $a_j=E_h(p^j)$, the distribution $X_j=p^{-a_j}\varepsilon_1^{p^j}$ is integral. If $j\equiv s\pmod h$ with $0\le s<h$, its reduction modulo $p$ has order at most $p^s$. If $R=W(k)$ and $F$ has exact height $h$, its coefficient at $\varepsilon_{p^s}$ is a unit. These assertions give the floor bound and every power-order sharpness assertion of Theorem~\ref{thm-der-a} in the original coordinate.
\end{proposition}
\sourcecredit{The distribution and translation framework comes from Strickland \cite[Section~7, pp.~71--74]{Strickland} and Katz \cite[Corollary~1.8, p.~669]{Katz81}; the divided-power algebra is the standard construction \cite[Tags~07H4--07H5]{StacksDP}. The cycle calculation is given below.}

\begin{proof}\leavevmode\phantomsection\label{prop-der-distribution-cycle:proof}\ignorespaces
Put $P(t)=[p]_F(t)$. For every $i$ and $f$,
\[
 \varepsilon_i^p(f)\equiv[z^{pi}]f(P(z))\pmod p.
\]
Indeed, expand $f(F_p(z_1,\ldots,z_p))$, where $F_p$ is the $p$-fold formal sum, and then set all variables equal to $z$. Cyclic permutation of the $p$ variables has orbits of size $p$, except for the constant multi-index $(i,\ldots,i)$. Only that index survives modulo $p$. Since $P$ has order at least $q$ modulo $p$, the reduction of $\varepsilon_i^p$ has order at most $\lfloor i/p^{h-1}\rfloor$. The same bound holds for the $p$th power of any distribution of order at most $i$, by the characteristic-$p$ binomial identity.

The integers $a_j$ satisfy
\[
 a_{j+1}=pa_j+\mathbf1_{h\nmid j+1}.
\]
Induct from $X_0=\varepsilon_1$. If $X_j$ is integral and has order at most $p^s$ modulo $p$, write $X_j=A+pB$, where $A$ is its truncation to that order. Both $A$ and $B$ kill constants. Commutativity gives
\[
 (A+pB)^p-A^p\in p^2\operatorname{Dist}(F),
\]
also at $p=2$. If $s<h-1$, the preceding order bound makes $A^p$ divisible by $p$. Therefore $X_{j+1}=X_j^p/p$ is integral and modulo $p$ has order at most $p^{s+1}$. If $s=h-1$, one has $X_{j+1}=X_j^p$, whose reduction has order at most one. This proves the induction, including $h=1$. Writing $n=\sum n_jp^j$ then gives
\[
 \varepsilon_1^n=p^{\sum n_ja_j}\prod_jX_j^{n_j},\qquad
 \sum n_ja_j=E_h(n).
\]
The invariant operator of an integral distribution preserves $R[[t]]$, so this is the coefficientwise floor bound.

For sharpness over $W(k)$, write $\overline P(t)=ut^q+\cdots$ with $u\in k^\times$. Suppose that the top coefficient $a$ of $A$ at index $p^s$ is a unit. In a division step, its coefficient at index $p^{s+1}$ after taking the $p$th power is
\[
 a^p\frac{(p^{s+1})!}{((p^s)!)^p}.
\]
Only the top indices and the linear part of the group law can contribute. The factorial quotient has valuation one, so division by $p$ leaves a unit; the discarded $pB$ changes nothing modulo $p$. At a cycle step the first congruence gives $A^p\equiv a^pu\varepsilon_1\pmod p$. Thus the top coefficient remains a unit in every step. Evaluating $X_j$ on $t^{p^s}$ proves the asserted exact valuation in the original coordinate.
\end{proof}

\begin{remark}[The two ends]\label{rem-der-endpoints}
At height one, $c_1=E_1(n)=0$ and the bound is empty; for $\widehat{\mathbb G}_m$ with $D=(1+t)\,d/dt$ one has $D^n(1+t)=1+t$. If $[p]_F\in pR[[t]]$ (infinite height), Lemma~\ref{lem-der-intlog} gives $L,E\in R[[t]]$, and Lemma~\ref{lem-der-log} gives $D^nR[[t]]\subseteq p^{\vp(n!)}R[[t]]$, attained by $f=L^n$. The error $\vp(n!)-\frac n{p-1}=-\frac{s_p(n)}{p-1}$ is unbounded, so the growth of the constant $h-1$ with $h$ is forced.
\end{remark}
\sourcecredit{These endpoint comparisons follow from the preceding bounds and the Katz and Bannai--Kobayashi formulas \cite[Corollary~1.8, p.~669]{Katz81}\cite[Propositions~3.3 and~3.5, pp.~529 and~531--532]{BK16}.}

\begin{remark}[Normalization]\label{rem-der-normalization}
Over a valued characteristic-zero field with valuation ring $R$, replacing $D$ by $uD$ for a constant $u\ne0$, and an integral function by $p^{-M}f$, adds $n v_p(u)-M$ to the lower bound for its $n$th derivative. This follows from $(uD)^n(p^{-M}f)=u^np^{-M}D^nf$. The zero direction has zero derivatives in positive order.
\end{remark}
\sourcecredit{The normalization is the invariant-derivation convention in Katz \cite[formula~(1.1), p.~667]{Katz81} and Strickland \cite[Section~7, pp.~71--74]{Strickland}; the rescaling formula is computed in the remark.}

\begin{remark}[Divided powers]\label{rem-der-divided-powers}
The order filtration on $\operatorname{Dist}(F)$ has associated graded algebra $\Gamma_R(\operatorname{Lie}F)$. Indeed, the leading term of $\varepsilon_a\varepsilon_b$ is $\binom{a+b}{a}\varepsilon_{a+b}$, which is the divided-power polynomial multiplication \cite[Tag~07H5 and its preceding definition]{StacksDP}. This associated graded description does not identify the ordinary power-series lattice with a divided-power algebra. Over $W(k)$, the ideal $(t)$ in $W(k)[[t]]$ has no divided powers: the identity $p!\gamma_p(t)=t^p$ would require the coefficient~$1$ to be divisible by $p$. After the contraction of Lemma~\ref{lem-der-rescale}, the integral logarithm identifies the rescaled group with the additive formal group, whose divided derivatives are integral Hasse derivatives. In contrast, at exact height $h$ over $W(k)$ the invariant divided powers $D^n/n!$ are not integral: by the sharpness proof of Theorem~\ref{thm-der-a}, $(D^qt)(0)/q!=[z^q]E(z)$ has valuation $-1$. The integral operators are the $\Delta_n$, and Theorem~\ref{thm-der-a} measures how far $D^n$ is from $n!\Delta_n$.
\end{remark}
\sourcecredit{The divided-power comparison uses \cite[Tags~07H4--07H5]{StacksDP}, together with the integral translation framework of Katz \cite[Corollary~1.8, p.~669]{Katz81} and Strickland \cite[Section~7, pp.~71--74]{Strickland}. The two integral lattices are distinguished in the statement.}

\section{Height two, and ramified bases}\label{sec-der-ramified}

\begin{proof}[Proof of Theorem~\ref{thm-der-b}]\leavevmode\phantomsection\label{thm-der-b:proof}\ignorespaces
For $h=2$, $c_2=p/(p^2-1)$, $h-1=1$ and $E_2(n)=\sum_{r\ge0}\lfloor n/p^{2r+1}\rfloor$; this is Theorem~\ref{thm-der-a}. For $x\in\mathbb R$, $\lceil x-1\rceil=\lceil x\rceil-1$, which equals $\lfloor x\rfloor$ unless $x\in\Z$; and $x=np/(p^2-1)$ is an integer exactly when $p^2-1\mid n$, because $\gcd(p,p^2-1)=1$. At $n=p$, $E_2(p)=1$. Katz's group $G(\alpha)$ has $[p](X)=pX+\alpha X^{p^2}$, which satisfies $(\mathrm H_2)$ over any ring containing $\alpha$. The last statement is Theorem~\ref{thm-der-a}(1) with $\vp((p^2-1)!)=p-1$.
\end{proof}

The next two propositions explain the hypothesis $(\mathrm H_h)$ over bases with ramification, where it is stronger than a condition on the height of the special fiber. The first gives a class of formal groups that satisfy it over any base. The second shows that the bounds of Theorem~\ref{thm-der-a} fail for a formal group over a ramified discrete valuation ring whose special fiber has height $h$.

The averaging operation is the finite-group Reynolds projection; see Hochster \cite[pp.~120--122]{Hochster2020} for the field version. The coordinate argument below works over the stated coefficient algebra because the group order is invertible.

\begin{proposition}\label{prop-der-teich}
Let $R$ be a $p$-torsion-free $W(\F_q)$-algebra and $F$ a formal group law over $R$ with endomorphisms $[\zeta]_F$, $\zeta\in\mu_{q-1}\subset W(\F_q)$, such that $[\zeta]_F\circ[\eta]_F=[\zeta\eta]_F$ and $[\zeta]_F(t)\equiv\zeta t\bmod t^2$. Then in the coordinate $x=(q-1)^{-1}\sum_{\zeta}\zeta^{-1}[\zeta]_F(t)$ the series $[p]_F(x)$ has nonzero coefficients only in degrees $\equiv1\pmod{q-1}$; in particular $F$ satisfies $(\mathrm H_h)$, and the bounds of Theorem~\ref{thm-der-a} hold for $F$. This applies to every formal $W(\F_q)$-module over $R$.
\end{proposition}
\sourcecredit{The averaging argument is the finite-group Reynolds construction \cite[p.~122]{Hochster2020}; the formal-coordinate setting is that of Strickland \cite[Section~7, pp.~71--74]{Strickland}. The character restrictions and coefficient consequence are calculated here.}

\begin{proof}\leavevmode\phantomsection\label{prop-der-teich:proof}\ignorespaces
Since $q-1$ is invertible, $x\in R[[t]]$ and $x=t+O(t^2)$. For $\eta\in\mu_{q-1}$, $x([\eta]_Ft)=(q-1)^{-1}\sum_\zeta\zeta^{-1}[\zeta\eta]_F(t)=\eta\,x(t)$, so in the coordinate $x$ the endomorphism $[\eta]_F$ is $x\mapsto\eta x$. It commutes with $[p]_F=\sum_ma_mx^m$, so $a_m(\eta^m-\eta)=0$. If $q-1\nmid m-1$ and $\eta$ generates $\mu_{q-1}$, then $\eta^{m-1}-1$ is a unit of $W(\F_q)$, its reduction being a nonzero element of $\F_q$; so $a_m=0$. The least $m>1$ with $m\equiv1\pmod{q-1}$ is $q$.
\end{proof}

\begin{proposition}\label{prop-der-ramified}
Let $h\ge2$, $e\ge2$, $k$ a finite field of characteristic $p$, and $A=W(k)[\varpi]$ with $\varpi^e=p$; normalize $v(p)=1$. There is a formal group law $F$ over $A$ whose reduction modulo $\varpi$ has height $h$ and whose invariant derivation satisfies $(D^pt)(0)=(p-1)!\,\varpi$, of valuation $1/e<1=E_h(p)$. If $e>p$, then moreover $v((D^{p^s}t)(0))=\frac{p^s-1}{e(p-1)}$ for all $s\ge0$, so along the powers of $p$ the growth is linear with slope $\frac1{e(p-1)}<c_2\le c_h$.
\end{proposition}
\sourcecredit{The deformation uses Lubin and Tate \cite[Proposition~1.1, pp.~50--51]{LT66}. The integral formal groups also use Lazard \cite[Theorem~III, p.~255; formulas~(2.4)--(2.5), p.~256]{Lazard55}. The ramified examples and exact derivative valuations are supplied here.}

\begin{proof}\leavevmode\phantomsection\label{prop-der-ramified:proof}\ignorespaces
Let $G_h$ be the Honda formal group over $\Z_p$, whose logarithm is $\sum_{n\ge0}T^{q^n}/p^n$. For integrality see Miller \cite[Chapter~2, p.~64]{Miller2001} or the direct construction leading to \eqref{eq-formal-alt-38} below. Its reduction $\Phi$ to $k$ has height $h$ and $\Phi(x,y)\equiv x+y$ modulo degree $q$, since the logarithm and the exponential of $G_h$ are $T\pm T^q/p+\cdots$. Lubin and Tate construct a formal group law $\Gamma$ over $W(k)[[t_1,\dots,t_{h-1}]]$ reducing to $\Phi$ at $t=0$ and with $\Gamma\equiv x+y+t_1C_p(x,y)$ modulo degree $p+1$, where $C_p(x,y)=((x+y)^p-x^p-y^p)/p$ \cite[Proposition 1.1, pp.~50--51]{LT66}; this normalization of $C_p$ is Lazard\textquotesingle s \cite[(2.4)--(2.5), p.~256]{Lazard55}. Let $F$ be its specialization at $t_1=\varpi$, $t_2=\dots=t_{h-1}=0$; it is a formal group law over $A$ reducing to $\Phi$, and $F\equiv x+y+\varpi C_p(x,y)$ modulo degree $p+1$. Then $v(t)=\partial_2F(t,0)=1+\varpi t^{p-1}+O(t^p)$, and by induction $D^kt=\frac{(p-1)!}{(p-k)!}\varpi\,t^{p-k}+O(t^{p-k+1})$ for $2\le k\le p$, so $(D^pt)(0)=(p-1)!\,\varpi$.

By induction on $n$, $[n]_F(t)\equiv nt+\varpi\frac{n^p-n}p t^p$ modulo degree $p+1$, using $C_p(nt,t)=\frac{(n+1)^p-n^p-1}pt^p$; so $[p]_F(t)=pt+\varpi(p^{p-1}-1)t^p+\sum_{m>p}a_mt^m$. Let $e>p$, choose $\beta$ with $\beta^{p-1}=p/\varpi$ in an extension, and let $A'$ be the valuation ring of $\mathrm{Frac}(A)(\beta)$; then $\rho=v(\beta)=\frac{e-1}{e(p-1)}$, and $p\rho>1$ because $e>p$. The law $F_\beta=\beta^{-1}F(\beta X,\beta Y)$ is integral over $A'$, and its multiplication by $p$ is $pt+p(p^{p-1}-1)t^p+\sum_{m>p}a_m\beta^{m-1}t^m$, where $v(a_m\beta^{m-1})\ge(m-1)\rho\ge p\rho>1$. Divided by $p$ it reduces to $t-t^p$ modulo the maximal ideal. As in the proof of Theorem~\ref{thm-der-a}(2), the logarithm of $F_\beta$ is integral and reduces to $t-t^p$, whose inverse in characteristic $p$ is $\sum_{s\ge0}t^{p^s}$. Hence $[z^{p^s}]E(z)=\beta^{1-p^s}\cdot(\text{unit})$ and $v((D^{p^s}t)(0))=\frac{p^s-1}{p-1}-(p^s-1)\rho=\frac{p^s-1}{e(p-1)}$. Finally $\frac1{e(p-1)}<\frac1{p(p-1)}<\frac p{p^2-1}=c_2$.
\end{proof}

Extend $k$ to $k'=k\mathbf F_q$ and $A$ to $W(k')[\varpi]$ if necessary.
On the Honda group $L(\zeta t)=\zeta L(t)$ for $\zeta^{q-1}=1$,
since $\zeta^{q^n}=\zeta$. Thus $t\mapsto\zeta t$ acts on its
reduction over $k'$. This action cannot lift to the displayed
deformation with tangent characters $[\zeta]_F(t)\equiv\zeta t\bmod t^2$.
Indeed Proposition~\ref{prop-der-teich} would give $(D^pt)(0)\in pW(k')[\varpi]$,
whereas its valuation remains $1/e$.

\section{Alternative proofs by coefficient lattices and formal inversion}
\label{formal:alternative-proofs}
The floor-sum estimate also follows from a ring of series with controlled
denominators.  A separate argument combines an integral Cartier coordinate,
Lagrange inversion and the factorial inequality.  These methods give the same
normalized residues and provide a direct integral family for the ramified
counterexample.  They prove the statements already given above.

\subsection{Basic notation and the flow identity}\label{formal:alternative:1}

Put
\[
q=p^h,\qquad c=c_h=\frac1{p-1}-\frac1{q-1},\qquad
B_q(n)=\sum_{r\geq1}\left\lfloor\frac n{q^r}\right\rfloor.
\]
Legendre's formula gives
\begin{equation}
E_h(n)=v_p(n!)-B_q(n).
\label{eq-formal-alt-1}
\end{equation}
All sums defining these functions are finite for fixed \(n\).

The natural map \(R\to R[1/p]\) is injective. Because integers prime to \(p\) are already units, \(R[1/p]\) is a rational algebra. Let \(L\) be the normalized logarithm of \(F\), and let \(\epsilon=L^{-1}\). If
\[
g(t)=\partial_2F(t,0),\qquad D=g(t)\frac{d}{dt},
\]
then \(L'(t)=1/g(t)\). Associativity gives
\[
g(F(t,z))=\partial_2F(t,z)g(z),
\]
and hence the formal flow formula
\begin{equation}
D^nf(t)=n![x^n]f(F(t,\epsilon(x))).
\label{eq-formal-alt-2}
\end{equation}
In particular,
\begin{equation}
(D^nf)(0)=n![x^n]f(\epsilon(x)).
\label{eq-formal-alt-3}
\end{equation}
A bound proved by the latter formula for arbitrary coefficient rings extends to every coefficient of the full series by applying it over \(R[[t]]\) to \(f(F(t,z))\). Alternatively, a bound for all monomials follows directly from \eqref{eq-formal-alt-2}, because the coefficient of \(x^n\) uses only monomials of degree at most \(n\) in \(z\). The translation series lies in \(R[[t]][[z]]\), so its coefficient series introduce no denominators.

\subsection{Frobenius factorization modulo p}\label{formal:alternative:2}

Let a bar denote reduction modulo \(p\). A homomorphism \(H:F_1\to F_2\) over a characteristic \(p\) ring satisfies
\begin{equation}
H'(t)g_1(t)=g_2(H(t))H'(0).
\label{eq-formal-alt-4}
\end{equation}
If \(H'(0)=0\), the unit \(g_1\) shows that \(H'=0\). Thus \(H(t)\) is a series in \(t^p\). This remains valid over rings with nilpotents: an integer not divisible by \(p\) is a unit in every characteristic \(p\) algebra.

Apply this to \(H=\overline{[p]_F}\). Write \(H(t)=H_1(t^p)\). The homomorphism identity, together with
\[
\bar F(t,u)^p=\bar F^{(p)}(t^p,u^p),
\]
shows that \(H_1\) is a homomorphism \(\bar F^{(p)}\to\bar F\). Substitution of \(t^p,u^p\) is injective on formal series over an arbitrary ring, so this conclusion does not require a reduced base or a surjective Frobenius.

The hypothesis \(H\in t^{p^h}(R/pR)[[t]]\) implies that the linear coefficient of each successive quotient is zero until \(h\) Frobenius factors have been removed. Repeating \eqref{eq-formal-alt-4} yields
\begin{equation}
\overline{[p]_F}(t)\in (R/pR)[[t^q]].
\label{eq-formal-alt-5}
\end{equation}
Assign all coefficients at degrees divisible by \(q\) to the second series below. We obtain
\begin{equation}
[p]_F(t)=pt+pU(t)+V(t^q),
\quad U\in t^2R[[t]],\quad V\in tR[[t]],\quad [t]V=a_q.
\label{eq-formal-alt-6}
\end{equation}

\subsection{The complete \texorpdfstring{\(E_h\)}{E h} divisibility bound}\label{formal:alternative:3}

Define
\[
y_n=\frac{x^n}{p^{B_q(n)}},\qquad
\mathcal S=\left\{\sum_{n\geq0}w_ny_n:w_n\in R\right\}
\subset R[1/p][[x]].
\]
The multiplication rule is
\[
y_iy_j=p^{B_q(i+j)-B_q(i)-B_q(j)}y_{i+j}.
\]
The exponent is nonnegative, so \(\mathcal S\) is a ring, complete for its degree filtration. Define its augmentation ideal explicitly by
\[
\mathcal S_+=\{z\in\mathcal S:z(0)=0\}.
\]
This notation is essential: \(\mathcal S_+\) need not equal the principal ideal \(x\mathcal S\).

If \(s_q(n)\) is the base-\(q\) digit sum, then
\begin{equation}
B_q(n)=\frac{n-s_q(n)}{q-1},\qquad
y_n^q=p^{B_q(qn)-q B_q(n)}y_{qn}=p^{s_q(n)}y_{qn}.
\label{eq-formal-alt-7}
\end{equation}
For \(n>0\), the latter is in \(p\mathcal S\). Frobenius in the characteristic \(p\) ring \(\mathcal S/p\mathcal S\) therefore gives
\begin{equation}
z\in\mathcal S_+\quad\Longrightarrow\quad z^q\in p\mathcal S.
\label{eq-formal-alt-8}
\end{equation}
Infinite series cause no issue: every fixed coefficient of this assertion is an assertion about a finite truncation.

We next prove that \(\epsilon\in\mathcal S_+\). Its linear coefficient is one. Suppose its coefficients below degree \(n>1\) already satisfy the required bound. From \eqref{eq-formal-alt-6},
\begin{equation}
\epsilon(px)=p\epsilon(x)+pU(\epsilon(x))+V(\epsilon(x)^q).
\label{eq-formal-alt-9}
\end{equation}
The nonlinear part at degree \(n\) uses only the already known coefficients. By \eqref{eq-formal-alt-8}, that nonlinear part belongs coefficientwise to \(p\mathcal S\). Thus, on writing \(\epsilon_n=[x^n]\epsilon\),
\[
(p^n-p)p^{B_q(n)}\epsilon_n\in pR.
\]
Cancel \(p\) and divide by the unit \(p^{n-1}-1\) to obtain \(p^{B_q(n)}\epsilon_n\in R\). This proves the induction.

Composition with any integral formal series now gives \(f(\epsilon)\in\mathcal S\). Equations \eqref{eq-formal-alt-1}--\eqref{eq-formal-alt-3} prove
\begin{equation}
D^nf\in p^{E_h(n)}R[[t]].
\label{eq-formal-alt-10}
\end{equation}
No completeness, domain, perfectness, or residue-field assumption has been imposed on \(R\).

\subsection{An integral strict coordinate with a \texorpdfstring{\(p\)}{p}-typical logarithm}\label{formal:alternative:4}

For the second bound we construct the strict coordinate by Cartier's
\(p\)-typification. We give the root-of-unity argument, including
the descent of its coefficients, following the curve operators in
Miller \cite[Chapter~2, \S4, Theorem~4.1]{Miller2001}.

Fix a prime \(\ell\ne p\). For a curve \(\gamma(t)\in tR[[t]]\), form
\begin{equation}
A_\ell(\gamma)(t)
=[1/\ell]_F\left(\mathop{+_F}_{\zeta^\ell=1}\gamma(\zeta t)\right),
\qquad
T_\ell\gamma=\gamma-_FA_\ell(\gamma).
\label{eq-formal-alt-11}
\end{equation}
The inverse series to \([\ell]_F\) is integral because \(\ell\) is a unit; it is denoted \([1/\ell]_F\).

The sum over the roots descends to \(R[[t]]\). To see this without a Galois-descent assumption, first use independent variables for the \(\ell\) roots. Each coefficient of their formal group sum is a symmetric polynomial in those variables, since \(F\) is commutative and associative. The integral theorem on symmetric polynomials expresses it in elementary symmetric functions. Substitution of the roots of \(T^\ell-1\) makes those elementary symmetric functions integral constants. Thus no nonunit has been divided out in this descent.

Over the rationalized ring,
\begin{equation}
L(T_\ell\gamma(t))
=L(\gamma(t))-\frac1\ell\sum_{\zeta^\ell=1}L(\gamma(\zeta t)).
\label{eq-formal-alt-12}
\end{equation}
Subtraction of this average deletes exactly the terms whose degrees are divisible by \(\ell\). The change in the curve starts in degree at least \(\ell\). Apply these operations to the curve \(t\), in increasing order over all primes distinct from \(p\). Only finitely many operations affect any fixed degree. The resulting integral limit \(u(t)=t+O(t^2)\) satisfies
\begin{equation}
L(u(t))=t+\sum_{i\geq1}\lambda_i t^{p^i}.
\label{eq-formal-alt-13}
\end{equation}
The pullback law
\[
G(t,z)=u^{-1}(F(u(t),u(z)))
\]
is integral and has \eqref{eq-formal-alt-13} as logarithm. Its multiplication series is \(u^{-1}([p]_F(u(t)))\), so its reduction still has order at least \(q\).

The substitution operator \(T_uf=f\circ u\) obeys \(D_GT_u=T_uD_F\). It is an integral automorphism and preserves every ideal \(p^aR[[t]]\). Thus divisibility estimates may be proved in this coordinate and then transferred back. This is the Cartier \(p\)-typification construction; compare Miller \cite[Chapter 2, Theorem 4.1 and Propositions 5.3--5.4]{Miller2001}.

\subsection{Denominators of a \texorpdfstring{\(p\)}{p}-typical logarithm}\label{formal:alternative:5}

Assume now that
\[
L(t)=\sum_{i\geq0}\lambda_i t^{p^i},\qquad\lambda_0=1.
\]
There exist coefficients \(\beta_j\in R\) such that
\begin{equation}
[p]_F(t)=pt+_F\beta_1t^p+_F\beta_2t^{p^2}+_F\cdots.
\label{eq-formal-alt-14}
\end{equation}
Construct them by successively subtracting the first remaining monomial in the formal group. Initially the logarithm of the residual curve \([p]_F(t)-_Fpt\) is \(pL(t)-L(pt)\), which is \(p\)-typical. Subtracting \(\beta_jt^{p^j}\) in the group law preserves this property, because its logarithm has only \(p\)-power degrees. A residual integral curve with \(p\)-typical logarithm has its first nonzero coefficient at a \(p\)-power degree: the first term of a curve and its logarithm agree. Hence every selected \(\beta_j\) is integral, and the process exhausts the residual curve.

The height assumption, reduced in \eqref{eq-formal-alt-14}, gives
\begin{equation}
\beta_j\in pR\qquad(1\leq j<h).
\label{eq-formal-alt-15}
\end{equation}
Indeed, the successive first possible coefficients below degree \(q\) must vanish modulo \(p\). Taking logarithms of \eqref{eq-formal-alt-14} gives, for \(n\geq1\),
\begin{equation}
(p-p^{p^n})\lambda_n
=\sum_{j=1}^n\lambda_{n-j}\beta_j^{p^{n-j}}.
\label{eq-formal-alt-16}
\end{equation}
It follows by induction that
\begin{equation}
\lambda_n\in p^{-\lfloor n/h\rfloor}R.
\label{eq-formal-alt-17}
\end{equation}
For a summand with \(j\geq h\), division by \(p-p^{p^n}\) costs one factor of \(p\), and
\[
1+\left\lfloor\frac{n-j}{h}\right\rfloor
\leq\left\lfloor\frac nh\right\rfloor.
\]
For \(j<h\), \eqref{eq-formal-alt-15} supplies at least the one factor lost in that division, and the same conclusion follows. These are ideal-containment arguments in \(R[1/p]\), so they do not presume a valuation on \(R\).

The coefficients \(\beta_j\) in \eqref{eq-formal-alt-14} are the
Araki parameters of this coordinate. Compare the two expansions
of the logarithm in Miller \cite[Chapter~2, pp.~64--65,
Proposition~5.4]{Miller2001}. Section~\ref{formal:alternative:9}
uses the Hazewinkel parameters, defined by a different recursion.

\subsection{The affine bound and the optimal constant}\label{formal:alternative:6}

For every nonnegative integer \(m\),
\begin{equation}
v_p(m!)\geq cm-(h-1).
\label{eq-formal-alt-18}
\end{equation}
In fact, Legendre's digit formula gives
\[
cm-v_p(m!)=\frac{s_p(m)}{p-1}-\frac m{q-1}.
\]
Writing \(m=\sum d_ip^i\), the right side is
\[
\sum_i d_i\left(\frac1{p-1}-\frac{p^i}{q-1}\right).
\]
For \(i<h\), the weights are nonnegative; their largest total, with all corresponding digits equal to \(p-1\), is \(h-1\). Every weight for \(i\geq h\) is negative. Equality in \eqref{eq-formal-alt-18} holds at \(m=q-1\).

For \(m\geq1\) and \(n\geq m\), Lagrange inversion gives
\[
 [x^n]\epsilon(x)^m=\frac mn [t^{n-m}]\left(\frac{L(t)}t\right)^{-n}.
\]
Multiply by \(n!\) and expand by the binomial theorem.
In the following sum the indices \(i\) start at \(1\), and
each \(k_i\) is a nonnegative integer. We obtain
\begin{equation}
(D^nt^m)(0)
=m\sum_{\sum_i(p^i-1)k_i=n-m}
(-1)^K\frac{(n+K-1)!}{\prod_i k_i!}
\prod_i\lambda_i^{k_i},
\qquad K=\sum_i k_i.
\label{eq-formal-alt-19}
\end{equation}
The sum is finite. Since
\[
n+K-1=m-1+\sum_i p^ik_i,
\]
we may factor the factorial quotient into an integral multinomial coefficient, \((m-1)!\), and the factors \((p^ik_i)!/k_i!\). The digit-shift identity
\[
v_p((p^ik_i)!)-v_p(k_i!)
=\frac{(p^i-1)k_i}{p-1}
\]
and \eqref{eq-formal-alt-17} show that each summand of \eqref{eq-formal-alt-19} belongs to the ideal with exponent at least
\begin{equation}
v_p(m!)+\sum_i\left(\frac{p^i-1}{p-1}-\left\lfloor\frac ih\right\rfloor\right)k_i.
\label{eq-formal-alt-20}
\end{equation}
For \(i=hr+s\), with \(0\leq s<h\),
\[
\frac{p^i-1}{q-1}\geq\frac{q^r-1}{q-1}\geq r.
\]
Thus \eqref{eq-formal-alt-20} is at least
\[
v_p(m!)+c\sum_i(p^i-1)k_i
=v_p(m!)+c(n-m)
\geq cn-(h-1).
\]
The ideal exponents are integers, so the desired ceiling is legitimate. The cases \(m=0\), \(n<m\), and \(n=0\) are immediate. Equations \eqref{eq-formal-alt-2} and \eqref{eq-formal-alt-3}, followed by the integral coordinate conjugation, prove
\[
D^nf\in p^{\lceil cn-(h-1)\rceil}R[[t]]
\]
whenever the displayed exponent is positive. Together with \eqref{eq-formal-alt-10} and the evident integrality of the operator, this proves the divisibility assertion of Theorem~\ref{thm-der-a}:
\begin{equation}
D^nf\in p^{a_h(n)}R[[t]],
\qquad
 a_h(n)=\max\left(E_h(n),\lceil c_hn-(h-1)\rceil,0\right).
\label{eq-formal-alt-21}
\end{equation}

For every normalized invariant derivation,
\[
(D^{q-1}t^{q-1})(0)=(q-1)!.
\]
Indeed, in \eqref{eq-formal-alt-3} the coefficient of \(x^{q-1}\) in \(\epsilon(x)^{q-1}\) is one. The factorial has valuation
\begin{equation}
v_p((q-1)!)=\frac{q-1}{p-1}-h
=c_h(q-1)-(h-1).
\label{eq-formal-alt-22}
\end{equation}
Replacing \(h-1\) by a smaller real constant forces at least one further factor of \(p\), after taking the ceiling. If \(pR\ne R\), that is impossible: cancelling the known power of \(p\) would put an integer unit in \(pR\). Thus the affine constant is optimal, including at \(h=1\).

\subsection{The leading congruence}\label{formal:alternative:7}

Return to the original coordinate and the ring \(\mathcal S\) from Section~\ref{formal:alternative:3}. Write
\[
\epsilon(x)=\sum_{n\geq1}w_ny_n.
\]
Fix \(r\geq1\). Suppose positive integers \(i_1,\ldots,i_j\) sum to \(n=q^r\). The power of \(p\) supplied by multiplication of the corresponding basis elements is
\begin{equation}
B_q(n)-\sum_{k=1}^jB_q(i_k)
=\frac{\sum_{k=1}^js_q(i_k)-1}{q-1}
\geq\left\lceil\frac{j-1}{q-1}\right\rceil.
\label{eq-formal-alt-23}
\end{equation}
Therefore the coefficient in the \(y_n\) basis of \(\epsilon^j\) is divisible by \(p\) if \(j\geq2\), and by \(p^2\) if \(j>q\).

For \(j=q\), a contribution with exactly one factor of \(p\) requires every \(s_q(i_k)=1\). Each \(i_k\) is a power of \(q\). Since their sum is \(q^r\) and all are positive, each is at most \(q^{r-1}\); all \(q\) of them must consequently equal \(q^{r-1}\). Hence
\begin{equation}
[y_{q^r}]\frac{\epsilon^q}{p}
\equiv w_{q^{r-1}}^q\pmod {pR}.
\label{eq-formal-alt-24}
\end{equation}
Here \([y_n]\) means the coefficient in the basis \(y_n\), not an ordinary coefficient in \(x\).

Take the coefficient at \(q^r\) in \eqref{eq-formal-alt-9}, divide by \(p\), and reduce modulo \(p\). The terms from \(pU(\epsilon)\) vanish by \eqref{eq-formal-alt-23}. So do the terms of \(V(\epsilon^q)\) beyond its linear term. Equations \eqref{eq-formal-alt-6} and \eqref{eq-formal-alt-24} yield
\[
w_{q^r}\equiv-a_qw_{q^{r-1}}^q\pmod {pR},
\qquad w_1=1.
\]
Thus
\begin{equation}
w_{q^r}\equiv(-a_q)^{(q^r-1)/(q-1)}\pmod {pR}.
\label{eq-formal-alt-25}
\end{equation}

Let \(n=p^{hr+s}=p^sq^r\), with \(0\leq s<h\), and put
\[
M=\frac{p^s(q^r-1)}{q-1}.
\]
Frobenius in \(\mathcal S/p\mathcal S\) gives
\[
[y_n]\epsilon^{p^s}\equiv w_{q^r}^{p^s}\pmod {pR},
\]
because only \(y_{q^r}^{p^s}\) has the required degree and
\[
B_q(p^sq^r)=p^sB_q(q^r).
\]
By \eqref{eq-formal-alt-1} and \eqref{eq-formal-alt-3},
\begin{equation}
p^{-E_h(n)}(D^nt^{p^s})(0)
\equiv u_n(-a_q)^M\pmod {pR}.
\label{eq-formal-alt-26}
\end{equation}
The left side is integral by \eqref{eq-formal-alt-10}, and division by \(p^{E_h(n)}\) is unambiguous by \(p\)-torsion-freeness.

Removing multiples of \(p\) from a factorial, in successive blocks, proves
\begin{equation}
u_{p^m}\equiv((p-1)!)^{(p^m-1)/(p-1)}\pmod p.
\label{eq-formal-alt-27}
\end{equation}
Since \(p^s+(q-1)M=n\), \eqref{eq-formal-alt-27} implies
\[
u_n\equiv u_{p^s}u_q^M\pmod p.
\]
Substitution in \eqref{eq-formal-alt-26} gives the congruence of Proposition~\ref{prop-der-power-residues}:
\begin{equation}
\boxed{\quad
p^{-E_h(n)}(D^nt^{p^s})(0)
\equiv u_{p^s}(-u_qa_q)^{p^s(q^r-1)/(q-1)}
\pmod {pR}.\quad}
\label{eq-formal-alt-28}
\end{equation}
When \(r=0\), the exponent is zero and the empty product is one, including when \(a_q=0\).

\subsection{Exactness and the asymptotic slope}\label{formal:alternative:8}

If \(a_q\) is invertible modulo \(pR\), the right side of \eqref{eq-formal-alt-28} is invertible modulo \(pR\). If \(pR\) is proper, the quotient is therefore not in \(pR\). Cancellation proves that the divisibility exponent is exactly \(E_h(n)\).

For a perfect residue field \(k\), a formal group of exact height \(h\) over \(W(k)\) has reduced multiplication series of order \(q\) with nonzero leading coefficient. That coefficient is a unit, so the exactness conclusion applies. In particular, taking \(n=q^r\) and the fixed function \(f=t\),
\begin{equation}
E_h(q^r)=c_h(q^r-1).
\label{eq-formal-alt-29}
\end{equation}
Consequently \(E_h(q^r)/q^r\to c_h\). Any proposed bound with a strictly larger slope and a fixed additive loss eventually contradicts these exact values. This establishes the stated asymptotic sharpness.

\subsection{An explicit integral ramified construction}\label{formal:alternative:9}

The following two-parameter construction is a special case of Hazewinkel\textquotesingle s functional-equation method \cite[Sections 9.77--9.89, equations (9.84)--(9.90)]{Hazewinkel2008}. We prove the required case directly.

Let
\[
\mathcal B=\mathbf Z_{(p)}[v,w],\qquad
\sigma(v)=v^p,\quad\sigma(w)=w^p,
\]
with \(\sigma\) fixing \(\mathbf Z_{(p)}\). Then \(\sigma(a)\equiv a^p\pmod {p\mathcal B}\). For fixed \(h\geq2\), define the unique series
\begin{equation}
L(X)=X+\frac vp L^\sigma(X^p)
+\frac wp L^{\sigma^h}(X^q).
\label{eq-formal-alt-30}
\end{equation}
Here the superscript means that \(\sigma\) is applied to coefficients, not to the variable. This gives a \(p\)-typical series
\[
L(X)=\sum_{n\geq0}\lambda_nX^{p^n},\qquad\lambda_0=1,
\]
with
\begin{equation}
p\lambda_n=v\sigma(\lambda_{n-1})
+\begin{cases}w\sigma^h(\lambda_{n-h}),&n\geq h,\\0,&n<h.\end{cases}
\label{eq-formal-alt-31}
\end{equation}
In particular,
\begin{equation}
\lambda_n\in p^{-n}\mathcal B,\qquad\lambda_1=v/p.
\label{eq-formal-alt-32}
\end{equation}
Define initially over \(\mathcal B[1/p]\)
\[
\mathcal F(X,Y)=L^{-1}(L(X)+L(Y)).
\]
We now prove that every coefficient of \(\mathcal F\) lies in \(\mathcal B\).

First, if \(A,B\) are integral series with zero constant term and \(A-B\in p\mathcal B[[X,Y]]\), then
\begin{equation}
A^{p^n}-B^{p^n}\in p^{n+1}\mathcal B[[X,Y]].
\label{eq-formal-alt-33}
\end{equation}
For each binomial term this follows from
\[
v_p\binom{p^n}{j}\geq n-v_p(j),\qquad j-v_p(j)\geq1.
\]
The first inequality also follows directly from
\(j\binom{p^n}{j}=p^n\binom{p^n-1}{j-1}\).
Together with \eqref{eq-formal-alt-32}, \eqref{eq-formal-alt-33} implies, for every \(i\geq0\),
\begin{equation}
L^{\sigma^i}(A)-L^{\sigma^i}(B)
\in p\mathcal B[[X,Y]].
\label{eq-formal-alt-34}
\end{equation}
The case \(n=0\) in this assertion is simply \(A-B\in p\mathcal B[[X,Y]]\).

For \(i\in\{1,h\}\), put
\[
A_i=\mathcal F^{\sigma^i}(X^{p^i},Y^{p^i}),\qquad
B_i=\mathcal F(X,Y)^{p^i},
\qquad s_1=v,\ s_h=w.
\]
The defining logarithm identity, after applying \(\sigma^i\), gives the exact rational identity
\begin{equation}
\mathcal F(X,Y)
=X+Y+\frac1p\sum_{i\in\{1,h\}}s_i
\bigl(L^{\sigma^i}(A_i)-L^{\sigma^i}(B_i)\bigr).
\label{eq-formal-alt-35}
\end{equation}
Induct on total degree \(N\). The linear part is \(X+Y\). If all coefficients of \(\mathcal F\) of degree below \(N\) are integral, then all coefficients of \(A_i\) and \(B_i\) through degree \(N\) depend only on those known coefficients: \(p^i\geq2\). Frobenius modulo \(p\) shows that these integral truncations satisfy
\[
A_i\equiv B_i\pmod p.
\]
Apply \eqref{eq-formal-alt-34} to the truncations. The coefficient of degree \(N\) in every bracket in \eqref{eq-formal-alt-35} is divisible by \(p\). Thus the degree-\(N\) coefficients of \(\mathcal F\) are integral. This proves the induction.

Associativity, commutativity, and the identity axiom hold over the rationalization by construction and hence over \(\mathcal B\), which injects into it. Therefore \(\mathcal F\) is an integral formal group law. The construction has been performed before specialization; no Frobenius lift on the ramified base is being assumed.

Let now \(k\) be any finite field of characteristic \(p\), let \(e\geq2\), and let
\[
A=W(k)[\varpi]/(\varpi^e-p).
\]
The polynomial is Eisenstein over the Witt DVR, so \(A\) is a DVR with uniformizer \(\varpi\) and \(v_p(\varpi)=1/e\). Specialize the integral law by
\begin{equation}
v\longmapsto-\varpi,\qquad w\longmapsto1.
\label{eq-formal-alt-36}
\end{equation}
Its logarithm has coefficient \(-\varpi/p\) at degree \(p\), and no terms of degrees strictly between one and \(p\). Its inverse exponential consequently has coefficient \(\varpi/p\) at degree \(p\). Equation \eqref{eq-formal-alt-3} proves the required exact identity
\begin{equation}
\boxed{(D^pt)(0)=(p-1)!\varpi.}
\label{eq-formal-alt-37}
\end{equation}

To verify the special-fiber height, first specialize \(v=0,w=1\) over \(\mathbf Z_{(p)}\). Equation \eqref{eq-formal-alt-30} then gives the integral Honda law with logarithm
\[
L_0(X)=\sum_{r\geq0}\frac{X^{q^r}}{p^r}.
\]
Its multiplication series, through degree \(q\), is
\begin{equation}
[p](t)=pt+(1-p^{q-1})t^q+O(t^{q+1}).
\label{eq-formal-alt-38}
\end{equation}
There are no intervening terms. The reduction of \eqref{eq-formal-alt-36} modulo \(\varpi\) is the base change of this same integral law modulo \(p\), because both coefficient maps send \(v\) to zero and \(w\) to one. Equation \eqref{eq-formal-alt-38} therefore gives exact height \(h\) over \(k\).

For \(h\geq2\), \(E_h(p)=1\), whereas \eqref{eq-formal-alt-37} has \(\varpi\)-valuation one and is not in \(pA\) when \(e\geq2\). This proves that special-fiber height modulo the uniformizer cannot replace the hypothesis modulo \(p\). For completeness, the coefficient of degree \(p\) in the multiplication series of \eqref{eq-formal-alt-36} is
\[
-(1-p^{p-1})\varpi,
\]
so condition \((\mathrm H_h)\) indeed fails for this example.

\subsection{The ramified valuation at every required order}\label{formal:alternative:10}

Let \(D\) be the normalized invariant derivation of any one-dimensional commutative formal group over a \(p\)-torsion-free ring, and put
\[
\alpha=(D^pt)(0).
\]
In characteristic \(p\), the Leibniz formula makes \(\bar D^p\) a derivation, because all intermediate binomial coefficients vanish. It is invariant under translations. Every invariant derivation is a constant multiple of the normalized invariant derivation: if its coefficient function is \(b(t)\), invariance evaluated at the identity gives \(b(t)=b(0)\bar g(t)\). Therefore
\[
\bar D^p=\bar\alpha\bar D.
\]
Coefficientwise division by \(p\) defines an integral continuous linear operator \(\Delta\) satisfying
\begin{equation}
D^p=\alpha D+p\Delta.
\label{eq-formal-alt-39}
\end{equation}
Moreover, \(D\Delta=\Delta D\), since this equality follows after multiplying by \(p\), and \(p\) acts injectively.

Apply this to the law \eqref{eq-formal-alt-36}. By \eqref{eq-formal-alt-37}, \(v_\varpi(\alpha)=1\). For \(n=p^s\), put
\[
M_s=\frac{p^s-1}{p-1}.
\]
Repeatedly use \eqref{eq-formal-alt-39} to reduce the remaining exponent of \(D\) below \(p\). The unique term using no \(p\Delta\) factor is \(\alpha^{M_s}D\). Every other term is an integral scalar multiple of
\begin{equation}
\alpha^ap^b\Delta^bD^r,
\qquad b\geq1,\quad0\leq r<p,\quad
n=(p-1)a+pb+r.
\label{eq-formal-alt-40}
\end{equation}
This description follows directly at each reduction: selecting \(\alpha D\) lowers the remaining exponent by \(p-1\), and selecting \(p\Delta\) lowers it by \(p\).

For every nonleading term, its scalar \(\varpi\)-valuation is at least \(a+eb\), and
\begin{equation}
a+eb-M_s
=\frac{b(e(p-1)-p)+1-r}{p-1}
\geq e-2.
\label{eq-formal-alt-41}
\end{equation}
When \(e>2\), this is positive. The operators \(\Delta^bD^r\) preserve \(A[[t]]\). Evaluation on \(t\) at zero therefore gives a leading term \(\alpha^{M_s}\), since \((Dt)(0)=1\), and an error with strictly greater valuation. Hence, for every \(s\geq0\),
\begin{equation}
\boxed{\quad
v_p((D^{p^s}t)(0))
=\frac{M_s}{e}
=\frac{p^s-1}{e(p-1)}.\quad}
\label{eq-formal-alt-42}
\end{equation}
The range in Proposition~\ref{prop-der-ramified} \(e>p\) is contained in \(e>2\). For \(s=0\), the identity is simply \((Dt)(0)=1\). This proves the valuation assertion of Proposition~\ref{prop-der-ramified} for the displayed construction.

\chapter{Cyclic displays and Cartier-dual derivative bounds}
\label{cyclic:chapter}
\markboth{Cyclic displays and Cartier duality}{Cyclic displays and Cartier duality}
We use Zink's integral display quotient, Lau's duality comparison, weighted
formal inversion, integral translation operators and finite Fourier analysis.

Lau\textquotesingle s relative-extension comparison \cite[Appendix, Proposition A.1 and Lemma A.2, p.~258]{Lau2009} supplies an all-prime identification of the formal dual with the completed Cartier dual; the all-prime display comparison in \cite[Corollaries 5.5--5.6, p.~2244]{Lau} handles the integral frame. The main 2009 display theorem is not applied at characteristic two outside its stated base hypothesis.

The display specifies the integral group as well as its rational logarithm.
Its selected gaps determine the divisibility in every direction.  Carrying
derivatives across those gaps gives one codimension loss for all mixed
derivatives, and a terminal monomial proves that the loss is optimal.
The construction and the estimates include residue characteristic two.

Throughout this chapter, \(p\) is a prime, \(h\geq2\),
\(q=p^h\), and \(c(h)=1/(p-1)-1/(q-1)\).
Thus \(c(h)\) is the height constant \(c_h\) of Chapter~1.
We reserve subscripts on \(c\) here for coordinate slopes.
The explicit numerical formulas below are assembled from the cited human
construction and operator theorems with the calculations supplied here.

The argument has five steps.
\begin{enumerate}
\item Construct the integral group from the display quotient and identify its
actual Cartier dual, including residue characteristic two.
\item Contract the full Witt-unit logarithm with weights determined by the
selected gaps, retaining its leading coefficients under inversion.
\item Translate derivatives across those gaps to obtain the directional
bounds and their exact prime-power witnesses.
\item Reduce a mixed multi-index to the terminal rectangle; the rectangle
calculation gives one codimension loss and a simultaneous sharp witness.
\item Diagonalize the symmetric circulant slope matrix to prove the total
bound and characterize the alternating equality case.
\end{enumerate}

\section{The Honda dual and the general cyclic statements}
For the Honda case let $h\ge2$, $d=h-1$ and $\mathcal O=W(\F_q)$. The Honda formal group $G_h$ over $\Z_p$ is the one with logarithm $\sum_{n\ge0}T^{q^n}/p^n$; over $\mathcal O$ it is a Lubin--Tate group for the uniformizer $p$.
Indeed its logarithm \(L\) satisfies \(pL(X)=pX+L(X^q)\).
For \(E=L^{-1}\), the coefficients \(n![X^n]E\) are
integral by Lemma~\ref{lem-der-katz} applied to the coordinate.
Since \(n-v_p(n!)\ge1\) for \(n>0\), \(E(pX)\) vanishes
modulo \(p\). Thus \([p](X)=G_h(E(pX),X^q)\) has linear
term \(pX\) and reduces to \(X^q\).
Let $M$ be the map of $d$-tuples of power series given by
\[
 M_1(X)=X_d^{p^2},\qquad M_i(X)=X_{i-1}^{\,p}\quad(2\le i\le d),
\]
with $M_1(X)=X_1^{p^2}$ when $d=1$, and let $H$ be the $d$-dimensional formal group law with logarithm $\mathcal L(X)=\sum_{n\ge0}p^{-n}M^{\circ n}(X)$. Write $D_1,\dots,D_d$ for its invariant derivations with $(D_iX_j)(0)=\delta_{ij}$, and put
\[
 c_i=\frac{p^i}{q-1}\qquad(1\le i\le d).
\]

\begin{theorem}\label{thm-der-c}
The law $H$ has coefficients in $\Z_p$, and over $\mathcal O$ its $p$-divisible group is isomorphic to the Cartier dual of that of $G_h$. For every $\Z_p$-algebra $R$, every $f\in R[[X_1,\dots,X_d]]$, every $i$ and all $n$, $a_1,\dots,a_d\ge0$,
\begin{gather*}
 D_i^nf\in p^{\,\max\{0,\lceil c_in-1\rceil\}}R[[X]],\qquad
 D_1^{a_1}\cdots D_d^{a_d}f\in p^{\,\sum_i\max\{0,\lceil c_ia_i-1\rceil\}}R[[X]],\\
 D_1^{a_1}\cdots D_d^{a_d}f\in p^{\,\max\{0,\lceil\sum_i(c_ia_i-s_p(a_i)/(p-1))\rceil\}}R[[X]].
\end{gather*}
Moreover all mixed derivatives have a single affine loss:
\begin{equation}\label{eq-der-honda-mixed-affine}
 D_1^{a_1}\cdots D_d^{a_d}f\in
 p^{\max\{0,\lceil\sum_i c_i a_i-1\rceil\}}R[[X]].
\end{equation}
Over $\mathbb Z_p$, the slopes and the constant are optimal: $\vp\bigl((D_i^{q^r}X_i)(0)\bigr)=c_i(q^r-1)$ for all $r\ge0$, and the single function $f_*=\bigl(\prod_{j<d}X_j^{p-1}\bigr)X_d^{p^2-1}$ satisfies $\vp\bigl((D_i^{q-1}f_*)(0)\bigr)=c_i(q-1)-1$ for every $i$. Finally $c_1+\dots+c_d=c(h)$.
\end{theorem}
\sourcecredit{Zink's display construction and Cartier duality \cite[Definition~19, pp.~143--144; Proposition~121, p.~241; Theorem~122, p.~247]{Zink} and Lau's comparisons \cite[Corollaries~5.5--5.6, p.~2244]{Lau}\cite[Appendix, Proposition~A.1 and Lemma~A.2, p.~258]{Lau2009} supply the integral groups. The derivative estimates are calculated in this chapter using Katz's operator identity \cite[Corollary~1.8, p.~669]{Katz81}.}

\subsection{Arbitrary cyclic types}
The dual example belongs to a larger integral family. Let $k$ be a perfect field of characteristic $p$, $R=W(k)$, and $A\subset\mathbb Z/h\mathbb Z$ a nonempty proper subset. Put $m=|A|$, $\ell=h-m$ and $\epsilon_a=1-1_A(a)$. On the free Witt module $P$ with cyclic basis $e_a$, use the normal decomposition
\[
T=\bigoplus_{a\in A}W(R)e_a,\qquad
L=\bigoplus_{a\notin A}W(R)e_a,\qquad Q=L\oplus I T,
\quad I=V W(R).
\]
Here $W(R)$ is the ring of $p$-typical Witt vectors, $f$ its Frobenius, $V$ its Verschiebung, and $[x]$ the Teichm\"uller lift of $x$. The notation $F_1=V^{-1}$ denotes the display map on $Q$; it does not assert invertibility of a map on all of $P$. Choose arbitrary $u_a\in W(R)^\times$ and define the Frobenius-semilinear maps by
\[
Fe_a=u_ap^{1-1_A(a)}e_{a+1},\qquad
V^{-1}e_a=u_ae_{a+1}\quad(a\notin A),
\]
with $V^{-1}(V(b)x)=bF(x)$ on $IT$. The integral formal coordinates $X_a$, $a\in A$, are induced by the section $\sum_{a\in A}[X_a]e_a$ of the display quotient. The normalized invariant derivation $D_a$ has $D_aX_b(0)=\delta_{ab}$. Write $[d]_h$ for the least nonnegative residue, and set, at every cyclic position,
\[
r_a=\frac{\sum_{b\in A}p^{[a-b]_h}}{q-1},\qquad
c_a=\frac{\sum_{b\notin A}p^{[a-b]_h}}{q-1},\qquad
r_a+c_a=\frac1{p-1}.
\]
Here $v_p$ of a series means the infimum of its coefficient valuations, with $v_p(p)=1$ and $v_p(0)=+\infty$.

\begin{theorem}[Sharp divisibility for a cyclic display]
\label{thm-der-cyclic}

The specified display gives a formal $p$-divisible group $H_{A,u}$ of height $h$ and dimension $m$, whose actual Cartier dual is $H_{A^c,u^{-1}}$. Both special fibres are connected. We use formal coordinates
on their completions at the identity. For $i\in A$ define
\[
E_i(n)=\sum_{\substack{v\ge1\\i+v\notin A}}\left\lfloor\frac n{p^v}\right\rfloor,
\]
with membership read modulo $h$. For every integral series $f$ and every $n\ge0$,
\begin{equation}\label{eq-der-cyclicaffine}
v_p(D_i^nf)\ge\max\{E_i(n),\lceil c_i n-\ell\rceil\}.
\end{equation}
For every multi-index $(n_i)_{i\in A}$ one also has
\begin{equation}\label{eq-der-cyclicmixed}
v_p\left(\prod_iD_i^{n_i}f\right)
\ge\max\left\{0,\sum_i c_i n_i-\frac{\sum_i s_p(n_i)}{p-1}\right\}.
\end{equation}
More strongly, a single codimension loss controls all mixed derivatives:
\begin{equation}\label{eq-der-cyclic-mixed-codimension}
 \prod_{i\in A}D_i^{n_i}f\in
 p^{\max\{0,\lceil\sum_{i\in A}c_i n_i-\ell\rceil\}}R[[X]].
\end{equation}
This assertion holds after every $R$-algebra base change. For the multi-index $n_a=p^{g_a}-1$ and the function $f_A$ below, the valuation at the identity is $\sum_a v_p(n_a!)=\sum_a c_a n_a-\ell$, so the single loss is optimal for the given display. The directional bounds may also be composed, so their nonnegative integer exponents add in a mixed derivative. Every directional slope is sharp:
\[
v_p(D_i^{q^t}X_i(0))=c_i(q^t-1)\qquad(t\ge0).
\]
If $g_a$ is the positive forward gap from $a\in A$ to the next selected vertex, the single monomial
\[
f_A=\prod_{a\in A}X_a^{p^{g_a}-1}
\]
satisfies $v_p(D_i^{q-1}f_A(0))=c_i(q-1)-\ell$ for every $i\in A$. Thus the affine loss is exactly the codimension $h-m$. All assertions hold at every prime, including $2$.
\end{theorem}
\sourcecredit{The integral display and duality inputs are Zink's \cite[Definition~19, pp.~143--144; Theorem~81, pp.~204--208]{Zink} and Lau's \cite[Corollaries~5.5--5.6, p.~2244]{Lau}\cite[Appendix, Proposition~A.1 and Lemma~A.2, p.~258]{Lau2009}. The directional and mixed estimates are the explicit calculations below, based on Katz's translation identity \cite[Corollary~1.8, p.~669]{Katz81}.}

Here an integral series has coefficients in \(R\).
The theorem computes divisibility in the specified integral distribution lattice. It applies whenever an integral unramified action decomposes a display into these rank-one eigenspaces with the stated Hodge pattern; height and dimension alone do not specify those data.

\begin{theorem}[The total slope and Cartier duality]\label{thm-der-total}
For every cyclic position put
\[
\gamma_i(A)=\frac{\sum_{j:\,1_A(j)\ne1_A(i)}p^{[i-j]_h}}{q-1},
\quad N_t=|A\mathbin\triangle(A+t)|,\quad S_h(A)=\sum_i\gamma_i(A).
\]
These are the coordinate slopes of $H_{A,u}$ and its actual Cartier dual. They satisfy
\[
S_h(A)=\frac{\sum_{t=1}^{h-1}N_tp^t}{q-1},\qquad
\sum_{i\in A}\gamma_i=\sum_{i\notin A}\gamma_i=\frac{S_h(A)}2,
\]
and, with $c(2)=p/(p^2-1)$,
\[
S_h(A)\le\frac{4m(h-m)}h\,c(2),\qquad S_h(A)\le h c(2).
\]
For a nonconstant type, equality in either bound occurs exactly when $h$ is even and $A$ consists of alternating residues. The comparison concerns equally weighted local coordinate directions.
\end{theorem}
\sourcecredit{The integral duality is supplied by Zink and Lau as in Theorem~\ref{thm-der-cyclic}. The circulant diagonalization uses the finite Fourier method \cite[Theorems~3.4--3.5, p.~10]{Goodman}; the numerical bound and its equality cases are calculated below.}

\section{Cyclic displays and their contracted exponentials}\label{sec-der-cyclic}
This section constructs the integral group and computes the logarithm needed for all its directional estimates. We use the notation preceding Theorem~\ref{thm-der-cyclic}. Put $K=\operatorname{Frac}(R)$ and write $F_1=V^{-1}$ for the display operator.

\begin{proposition}[The integral group and dual]\label{prop-der-cyclic-group}
The specified maps define a formal $p$-divisible group of height $h$ and dimension $m$, with actual Cartier dual $H_{A^c,u^{-1}}$. The section $\sum_{a\in A}[X_a]e_a$ gives integral formal coordinates. If all $u_a=1$, its logarithm is
\[
L_A=\sum_{n\ge0}p^{-n}M^{\circ n},\qquad
M_j=X_{\operatorname{prev}(j)}^{p^{d_j}},
\]
where $d_j$ is the gap from the preceding selected vertex to $j$.
\end{proposition}
\sourcecredit{This construction applies Zink's integral display quotient \cite[Theorem~81, pp.~204--208]{Zink} and Lau's all-prime comparisons \cite[Corollaries~5.5--5.6, p.~2244]{Lau}\cite[Appendix, Proposition~A.1 and Lemma~A.2, p.~258]{Lau2009}. The full logarithm is computed in the proof.}

\begin{proof}\leavevmode\phantomsection\label{prop-der-cyclic-group:proof}\ignorespaces

The linearized normal map $V^{-1}\oplus F:L\oplus T\to P$ is a monomial matrix of units, hence invertible. The defining semilinear identities hold on the normal generators. Modulo $p$, the inverse normal matrix followed by projection to $L$ moves a basis vector backwards around the cycle until it encounters $T$, where the projection kills it. Since $A$ is nonempty, this is nilpotent. The same test for the complementary normal decomposition is nilpotent because $A^c$ is nonempty.

For $n\ge1$ put $R_n=R/p^nR$ and $P_n=P\otimes_{W(R)}W(R_n)$. These are the normal-matrix nilpotence conditions over each $R_n$. Explicitly, a complete cycle of $F$ contributes $\ell=h-m$ powers of $p$ times a Witt unit, so
\[
 F^{hn}P_n\subseteq p^{\ell n}P_n\subseteq I_{R_n}P_n,
 \qquad I_{R_n}=VW(R_n).
\]
The second inclusion follows because the zeroth Witt coordinate of $p^{\ell n}$ is zero in $R_n$. The complementary display has the same property with $m$ in place of $\ell$. Zink's normal-decomposition construction and Theorem~5 give connected formal $p$-divisible groups over every $R_n$, of height $h$ and dimensions $m$ and $h-m$, respectively \cite[pp.~129--131]{Zink}. Their tangent modules are the corresponding $P/Q$. The section $\sum_{i\in A}[X_i]e_i$ has identity tangent map, so the formal inverse function theorem gives integral coordinate charts. The quotient construction and these charts commute with reduction in $n$.

On the dual basis the evaluation pairing forces
\[
 F'e_i^*=u_i^{-1}p^{1_A(i)}e_{i+1}^*,\qquad
 T'=L^*,\quad L'=T^*.
\]
Indeed $\langle Fe_i,F'e_j^*\rangle=p\delta_{ij}$, and the other identities follow on the normal generators. This is the dual display in the same forward cyclic indexing \cite[Definition~19 and (22)]{Zink}. We first make both finite-level groups effective over $R$, then identify their actual Cartier duality.

The compatible groups over $R_n$ are effective over $R$, by
\citet[Lemma~2.15, p.~2221]{Lau}: the transition maps of the rings are
surjective and their kernels lie in the Jacobson radicals. The lemma is
an equivalence of categories, so it also makes compatible morphisms
effective. The compatible coefficient charts above give the indicated
formal coordinates on the completion of the resulting group.
Its finite layers have connected special fibres. In characteristic
zero the corresponding torsion schemes are \'etale.

Here the units \(u_i\) are arbitrary in the full Witt ring.
To compare with Lau's Dieudonn\'e frame one must explain how
the given display is obtained by change of frame. Fix \(n\).
The ring \(R_n\) is local Artinian with perfect residue field,
hence admissible. Write \(G_n\) for the group of \(P_n\),
and take the Dieudonn\'e display \(\mathcal D=\Phi_{R_n}(G_n)\)
by \cite[Corollaries~5.5--5.6, p.~2244]{Lau}.
It is nilpotent. Indeed the connected special fibre has
topologically nilpotent Verschiebung in the covariant
convention \cite[p.~129]{Zink}. Equivalently, in the
nilpotent--\'etale sequence of \cite[pp.~2257--2258]{Lau}
a nonzero \'etale quotient would give a nonzero \'etale
quotient of \(G_n\) by exactness, impossible already on
the special fibre.

Let \(\alpha\) denote passage from the Dieudonn\'e frame to
the full Witt frame. Call Lau's frame unit \(\nu\), to
distinguish it from the arrow at vertex zero. It is \(1\)
for odd \(p\), and \(V(\nu)=2-[2]\) for \(p=2\).
In a normal representation the change multiplies the
operator on \(L\) by \(\nu\) and leaves the one on \(T\)
unchanged \cite[pp.~2214--2217]{Lau}. The nilpotent
comparison \cite[Proposition~9.4 and proof, pp.~2257--2258,
and Proposition~9.7, p.~2259]{Lau} gives
\[
  \operatorname{BT}_{\rm Zink}(\alpha_*\mathcal D)
  \simeq\operatorname{BT}_{\rm Lau}(\mathcal D)
  \simeq G_n .
\]
Indeed \(c=\prod_{j\ge0}f^j(\nu)\) in \(W(\ZZ_p)\)
satisfies \(c=\nu f(c)\). Multiplication by \(c\)
intertwines \(F_1-1\) and \(\nu F_1-1\) on the two
complexes of nilpotent Witt vectors. Now \(p\) and the
nilradical of \(R_n\) are nilpotent. Full faithfulness
\cite[Proposition~99, p.~219]{Zink} gives
\(\alpha_*\mathcal D\simeq P_n\). In particular we need
no descent assertion about the individual \(u_i\).

For the pairing, write \(\Psi,\Psi^t\) for the two normal
operators on \(\mathcal D,\mathcal D^t\). Their evaluations
satisfy
\(\langle\Psi x,\Psi^t y\rangle=f\langle x,y\rangle\)
by \cite[pp.~2215--2216]{Lau}. Only complementary summands
pair, so in each surviving term exactly one operator
acquires \(\nu\). The rescaled perfect pairing
\(c^{-1}\langle\, ,\,\rangle\) therefore satisfies the
full Witt identity, since \(f(c^{-1})=\nu c^{-1}\).
Thus \(\alpha_*(\mathcal D^t)\) is isomorphic to the
reciprocal-arrow display calculated above. It is nilpotent,
and so is \(\mathcal D^t\), since the normal matrices
have the same reduction over \(k\) where \(\nu=1\).
Applying the same comparison to \(\mathcal D^t\) and
using Lau's Corollary~5.6 gives, for every \(r\ge1\),
\[
 H_{A^c,u^{-1},n}[p^r]\simeq
       (H_{A,u,n}[p^r])^D .
\]
The naturality of the equivalence and duality makes these isomorphisms
compatible with reduction in $n$ and with the Cartier-dual torsion
transitions in $r$. Lemma~2.15 therefore gives the actual isomorphism
$H_{A^c,u^{-1}}\simeq H_{A,u}^D$ over $R$. These are established
construction and duality theorems; the cyclic normal matrix and its
complementary reciprocal units are the explicit calculation needed here.

Compare Zink's dual formal group and biextensions
\cite[Proposition~121 and Theorem~122, pp.~241--247]{Zink}.
For the comparison with relative extensions by \(\mu_{p^\infty}\),
Lau \cite[Appendix, Proposition~A.1 and Lemma~A.2, p.~258]{Lau2009}
requires a nilpotent ideal killed by a power of \(p\), as on
our infinitesimal tests over \(R_n\). The connecting map in
that appendix changes sign under duality. The frame argument
does not identify the two choices of sign. The logarithm formula follows from either computation in Lemma~\ref{lem-der-cyclic-contraction}, including its unit-one specialization.
\end{proof}

\begin{lemma}[Weighted contraction]\label{lem-der-cyclic-contraction}
Write \(E\) for the inverse of the normalized logarithm \(\mathcal L\).
In a finite extension of \(K\) choose a diagonal matrix
\(\alpha\) with entries of valuations \(r_j\).
The scaled logarithm \(\alpha^{-1}\mathcal L(\alpha X)\) is integral, with reduction $\mathrm{id}+M_\eta$, where each selected-gap arrow of $M_\eta$ has a nonzero coefficient. Its inverse is integral and reduces to $\sum_{n\ge0}(-1)^nM_\eta^{\circ n}$. In particular
\[
v_p([\mathbf t^{\mathbf n}]E_j)\ge r_j-\sum_i n_i r_i,
\qquad
v_p([t^{q^a}]E_j(te_j))=-(q^a-1)r_j.
\]
\end{lemma}
\sourcecredit{The starting integral group is supplied by Zink and Lau as in Proposition~\ref{prop-der-cyclic-group}. Formal inversion uses the logarithmic framework \cite[Section~7, pp.~71--74]{Strickland}; the weighted contraction is carried out below.}

\begin{proof}\leavevmode\phantomsection\label{lem-der-cyclic-contraction:proof}\ignorespaces
\emph{The logarithm by completed divided ghosts.}
Work first with a finite free nilpotent \(R\)-algebra \(N\)
without unit, for example the ideal of variables in a truncated
polynomial algebra. Over \(R/p^b R\) on \(N/p^bN\) use the cokernel of $V^{-1}-1$ on the Witt modules associated to $Q\subset P$, as in \cite[Theorem~81 and (145)--(157), pp.~204--208]{Zink}. On the relation module the zeroth ghost lies in $L$, so its projection to $T$ vanishes. The section $\sum_{i\in A}[X_i]e_i$ has identity tangent map to $P/Q$, so gives integral formal coordinates. Take the inverse limit in \(b\). In Zink's exact sequence
(146) both Witt terms reduce surjectively by lifting the finitely
many components, using (145) for the source. Thus the limit
sequence is exact. Its Witt terms consist, in the normal bases,
of vectors with components in \(N\) tending to zero \(p\)-adically,
with the zeroth component in \(L\) for the source. Write
\(z_n=w_n(z)/p^n\) for divided Witt ghosts in \(N\otimes_R K\). With unit arrows one, let $B$ denote the Frobenius matrix. The resolution operator on these ghosts is $B\operatorname{shift}-1$, and its logarithm is
\[
 \operatorname{pr}_T\sum_{n\ge0}B^nz_n.
\]
It vanishes on the relation module by telescoping and has identity differential. For arbitrary units, let $B_n$ have nonzero entries $w_n(u_i)p^{\epsilon_i}$. Each $w_n(u_i)$ is a unit, and the operator and logarithm become
\[
 z_n\longmapsto B_nz_{n+1}-z_n,\qquad
 \operatorname{pr}_T\left(z_0+\sum_{n\ge1}B_0\cdots B_{n-1}z_n\right).
\]
Here is an explicit completion justification. On a degree truncation with nilpotent ideal $N^D=0$, put $C=\floor{\log_p(D-1)}$ if $D>1$. Integral Witt vectors satisfy
\[
 z_n=\sum_{r=0}^{\min(n,C)}
       \frac{a_{n-r}^{p^r}}{p^r};
\]
thus their divided ghosts have uniformly bounded denominators. Every complete matrix cycle contributes $h-m$ powers of $p$ times units. The sums therefore converge in \(N\otimes_R K\), and their
telescoping boundaries tend to zero. This additive functional
descends along the limit sequence. Evaluating it on universal
truncated variables gives compatible polynomials over \(K\).
On the Teichm\"uller chart the linear term comes from \(z_0\),
so the resulting homomorphism to the additive group is the
normalized logarithm. The particular Teichm\"uller sections are finite on every degree truncation. This is a rational calculation with the already constructed integral quotient, not an application of a display theorem over a field with $p$ inverted.

From one selected index to the next, a path of length $d_j$ has exactly one Frobenius arrow without a factor $p$. Its Teichm\"uller ghost denominator is $p^{d_j}$, leaving precisely a unit divided by $p$. A path through $a$ selected gaps has coefficient $\eta/p^a$, with $\eta\in R^\times$. Each starting index and ordinary degree specifies a unique path, so there is no cancellation. With all units one, these paths give exactly the asserted formula for $L_A$.

\medskip\noindent
\emph{The logarithm from the quotient maps.}
All cyclic subscripts in what follows belong to \(\Z/h\Z\).
Write \(a_j=\mathbf 1_A(j)\).
Let \(G(X,Y)\) be the integral formal group law in the specified
coordinates \(X_i\), \(i\in A\), and let
\[
  \mathcal L(X)\in K[[X_i:i\in A]]^A,\qquad
  \mathcal L(X)=X+\text{terms of degree at least two},
\]
be its normalized formal logarithm.
We derive its coefficients from the quotient construction itself.
Throughout this calculation, \(G(\mathcal N)\) denotes the point
functor of this formal group law; its finite \(p\)-power kernels
realize the \(p\)-divisible group \(H_{A,u}\).

For each cyclic index \(j\), the finite-level quotient has the additive
map
\begin{equation}\label{eq-der-quotient-map-finite}
  \Phi_{j,n}:\widehat W(\mathcal N)\longrightarrow H_n(\mathcal N),
  \qquad
  \xi\longmapsto\operatorname{cl}(\xi\otimes e_j),
  \qquad H_n=H_{A,u}\otimes_R R_n .
\end{equation}
Here \(\mathcal N\) is a nilpotent \(R_n\)-algebra without unit,
\(\widehat W(\mathcal N)\) denotes finite-support \(p\)-typical Witt
vectors, and \(\operatorname{cl}\) is the class in the cokernel of
\(F_{1,\mathcal N}-\iota\).
The normal source and the quotient are Zink's published
equations~(145) and~(146), respectively \cite[Theorem~81, pp.~204--208]{Zink}.

We first construct the maps in \eqref{eq-der-quotient-map-finite} integrally over \(R\), before
using \(K\).
Fix \(s\ge0\) and \(d\ge2\), and set
\[
  \mathfrak a_{s,d}
   =(T_0,\ldots,T_s)R[T_0,\ldots,T_s]/
                           (T_0,\ldots,T_s)^d .
\]
This is a finite free nilpotent \(R\)-algebra without unit, and it
contains the universal Witt vector
\[
  \xi^{(s,d)}=(T_0,\ldots,T_s,0,0,\ldots)
       \in\widehat W(\mathfrak a_{s,d}).
\]
For every \(n\), apply \eqref{eq-der-quotient-map-finite} to its reduction in
\(\mathfrak a_{s,d}/p^n\mathfrak a_{s,d}\).
The specified coordinate chart identifies the result with an element
of
\[
  \bigl(\mathfrak a_{s,d}/p^n\mathfrak a_{s,d}\bigr)^A .
\]
These elements are compatible in \(n\), since the quotient maps and
the coordinate charts commute with reduction.
Their inverse limit is an element of \(\mathfrak a_{s,d}^A\), by
\(p\)-adic completeness of this finite free module.
It records the coordinate polynomials, through degree \(d-1\), of an
integral map \(\Phi_j\).

The construction is compatible with increasing the degree bound and
with setting any added Witt-component variables equal to zero.
It consequently defines \(\Phi_j\) on finite-support Witt vectors as
a formal map over \(R\).
For bounded input support and total degree, Witt addition and
Frobenius have bounded output support by weighted homogeneity.
For multiplication by \(u_j\), write the input as a sum of
\(V^i[x_i]\). The product with each term is
\(V^i([x_i]f^i(u_j))\), whose component \(i+b\) contains the
factor \(x_i^{p^b}\). Thus the Witt operations in the relations
involve only finitely many components even for arbitrary units.  Hence additivity and the quotient identities can be
tested in these universal truncated polynomial ideals.
They hold modulo every \(p^n\), and therefore hold over \(R\).
Equivalently, for any finite free nilpotent \(R\)-algebra \(\mathcal N\)
one has the additive map
\[
  \Phi_j:\widehat W(\mathcal N)\longrightarrow G(\mathcal N)
\]
obtained as the inverse limit of \eqref{eq-der-quotient-map-finite}, and the preceding universal
construction gives its formal coefficients.
Only after this integral construction do we extend the formal maps
to \(K\).

For a nilpotent \(K\)-algebra \(\mathcal N\), the ghost map is an
isomorphism of additive functors
\begin{equation}\label{eq-der-quotient-ghosts}
  \widehat W(\mathcal N)
       \xrightarrow{\ \sim\ }\bigoplus_{t\ge0}\mathcal N,
  \qquad
  \xi\longmapsto\bigl(w_t(\xi)\bigr)_{t\ge0},
  \qquad
  w_t(\xi)=\sum_{\ell=0}^t p^\ell
                         \xi_\ell^{p^{\,t-\ell}} .
\end{equation}
The finite-support assertion in both directions is useful here.
If the Witt components vanish beyond \(s\), then the displayed
formula and nilpotence show that the ghosts eventually vanish.
Conversely, suppose the ghosts vanish beyond \(s\).
The inverse Witt polynomial for component \(t\) is homogeneous of
weighted degree \(p^t\), where ghost variable \(w_\ell\) has weight
\(p^\ell\).
For \(t>s\), every monomial in the remaining ghost variables therefore
has ordinary degree at least \(p^{t-s}\).
It vanishes for sufficiently large \(t\) in a nilpotent algebra.
Since \(p\) is invertible in \(K\), these inverse polynomials exist,
which proves \eqref{eq-der-quotient-ghosts} with finite support.

The composite \(\mathcal L\circ\Phi_j\) is an additive formal map.
In the ghost coordinates of \eqref{eq-der-quotient-ghosts}, it must have the form
\begin{equation}\label{eq-der-quotient-linearization}
  (\mathcal L\circ\Phi_j)(\xi)
      =\sum_{t\ge0}\lambda_{j,t}\,w_t(\xi),
      \qquad \lambda_{j,t}\in K^A .
\end{equation}
Indeed, an additive formal power series in a single variable over a
characteristic-zero field is linear, by comparing coefficients in
\(f(x+y)=f(x)+f(y)\).
Restricting to one ghost coordinate at a time and using additivity
on the direct sum proves \eqref{eq-der-quotient-linearization}.
Its sum is finite on every nilpotent input.

For \(j\in A\), let \(\mathbf e_j\) be the corresponding standard basis
vector of \(K^A\), and for \(j\notin A\) put \(\mathbf e_j=0\).
The tangent identification in the quotient construction gives
\begin{equation}\label{eq-der-quotient-tangent}
  \lambda_{j,0}=\mathbf e_j .
\end{equation}
For example, on a square-zero algebra the vector \([x]\) has zeroth
ghost \(x\) and all other ghosts zero, and its class has tangent
\(x e_j\) in \(P/Q\), which is zero when \(j\notin A\).

The defining relations of the quotient give, integrally and hence
also after extending to \(K\),
\begin{equation}\label{eq-der-quotient-relations}
  \begin{aligned}
    \Phi_j(\xi)
       &=\Phi_{j+1}\bigl(u_j\sigma(\xi)\bigr),
                   &&j\notin A,\\
    \Phi_j\bigl(V_W(\xi)\bigr)
       &=\Phi_{j+1}(u_j\xi),
                   &&j\in A.
  \end{aligned}
\end{equation}
Here \(\sigma\) and \(V_W\) are Witt Frobenius and Verschiebung.
Use the Witt identities
\[
  w_t(\sigma(\xi))=w_{t+1}(\xi),\qquad
  w_0(V_W(\xi))=0,\qquad
  w_{t+1}(V_W(\xi))=p\,w_t(\xi),
\]
together with \(w_t(u_j\xi)=w_t(u_j)w_t(\xi)\).
Comparing the coefficients of the independent ghost coordinates in
\eqref{eq-der-quotient-linearization}--\eqref{eq-der-quotient-relations} yields the unified recurrence
\begin{equation}\label{eq-der-quotient-recurrence}
  \lambda_{j,t}
     =p^{-a_j}w_{t-1}(u_j)\lambda_{j+1,t-1},
       \qquad t\ge1 .
\end{equation}
In detail, the first line of \eqref{eq-der-quotient-relations} gives the factor \(w_{t-1}(u_j)\)
when \(a_j=0\), while the second gives
\(p\lambda_{j,t}=w_{t-1}(u_j)\lambda_{j+1,t-1}\)
when \(a_j=1\).

Define, for \(t\ge0\),
\begin{equation}\label{eq-der-quotient-products}
  S_j(t)=\sum_{v=0}^{t-1}a_{j+v},
  \qquad
  U_j(t)=\prod_{v=0}^{t-1}w_{t-1-v}(u_{j+v}),
  \qquad
  S_j(0)=0,\quad U_j(0)=1 .
\end{equation}
Every \(U_j(t)\) belongs to \(R^\times\), since each ghost map is a
ring homomorphism and sends a Witt unit to an \(R\)-unit.
Iterating \eqref{eq-der-quotient-recurrence} from \eqref{eq-der-quotient-tangent} gives
\begin{equation}\label{eq-der-quotient-coefficients}
  \lambda_{j,t}
      =p^{-S_j(t)}U_j(t)\mathbf e_{j+t}.
\end{equation}
In particular the coefficient is zero if \(j+t\notin A\).
Formula \eqref{eq-der-quotient-products} uses the actual ghost components of the arbitrary Witt
units; no Teichm\"uller assumption on the \(u_j\) enters.

Finally, by the specified parameter convention, the point with
coordinates \((X_i)_{i\in A}\) is the group sum of
\(\Phi_i([X_i])\), \(i\in A\).
The logarithm takes this group sum to an ordinary sum, and
\(w_t([X_i])=X_i^{p^t}\).
Therefore, for every \(\kappa\in A\),
\begin{equation}\label{eq-der-quotient-logarithm}
  \boxed{\displaystyle
  \mathcal L_\kappa(X)
     =\sum_{i\in A}
        \ \sum_{\substack{t\ge0\\i+t\equiv\kappa\;(\mathrm{mod}\;h)}}
        p^{-S_i(t)}U_i(t)X_i^{p^t}.}
\end{equation}
This is the normalized logarithm of the actual integral formal group
in its specified Teichm\"uller coordinates.
The construction applies to every prime \(p\), including \(2\), and
to every choice of the Witt units \(u_j\).

For input $i$ and output $\kappa=i+t$, the coefficient supplied by the divided-ghost product $p^{-t}B_0\cdots B_{t-1}$ is $p^{-S_i(t)}U_i(t)$: its $t$ arrows contribute $p^{t-S_i(t)}$, while their unit factors are $w_{t-1-v}(u_{i+v})$, $0\le v<t$. Thus the two calculations give the same normalized logarithm in the specified chart. The weighted inversion that follows applies to either derivation.

\medskip\noindent
\emph{Weighted inversion and sharp coefficients.}
The weights satisfy
\begin{equation}\label{eq-der-cyclicedge}
 p^{d_j}r_{\operatorname{prev}(j)}-r_j=1.
\end{equation}
Indeed multiplication of the defining numerator by $p^{d_j}$ advances each cyclic distance to $j$; only the term belonging to $j$ wraps, changing $1$ to $q$. Adjoin $\pi^{q-1}=p$ and scale coordinate $j$ by $\alpha_j=\pi^{(q-1)r_j}$. A path of one selected gap then has valuation zero. A path of $a\ge2$ selected gaps has scaled valuation
\[
 1+p^{d_1}+p^{d_1+d_2}+\cdots+
       p^{d_1+\cdots+d_{a-1}}-a>0,
\]
with gaps ordered backwards from the output. Thus the contracted logarithm is integral, has identity differential, and reduces to
\[
 \overline{L'}=\id+M_\eta,\qquad
 (M_\eta)_j=\bar\eta_jX_{\operatorname{prev}(j)}^{p^{d_j}},
 \quad\bar\eta_j\ne0.
\]
Formal inversion is integral. Since $M_\eta$ is additive in characteristic $p$ and raises ordinary degree, its inverse reduction is
\[
 \overline{E'}=\sum_{a\ge0}(-1)^aM_\eta^{\circ a}.
\]
In component $j$, with only input coordinate $j$ retained, degree $q^r$ comes from exactly $mr$ arrows and has a nonzero coefficient. Hence
\[
 \vp([t^{q^r}]E_j(te_j))=-(q^r-1)r_j.
\]

The general coefficient bound follows on undoing the diagonal coordinate scaling.
\end{proof}

\section{Sharp directional bounds and affine constants}\label{sec-der-cyclic-bounds}
We now prove every divisibility and optimality assertion in Theorem~\ref{thm-der-cyclic}.
\begin{proof}[Proof of Theorem~\ref{thm-der-cyclic}]\leavevmode\phantomsection\label{thm-der-cyclic:proof}\ignorespaces
The group and dual assertions follow from Proposition~\ref{prop-der-cyclic-group}. Lemma~\ref{lem-der-cyclic-contraction} gives the required contracted exponential.
For any integral $f$, contraction bounds the coefficient of $\mathbf t^{\mathbf n}$ in $f(E(\mathbf t))$ below by $-\sum r_jn_j$. Multiplication by $\prod n_j!$ and Legendre's formula give \eqref{eq-der-cyclicmixed} at zero. Apply it to the integral translated function to obtain the coefficientwise statement. For $f=X_j$, $n=q^r$, the exact coefficient gives
\[
 \vp(D_j^nX_j(0))=\vp(n!)-(n-1)r_j=(n-1)c_j.
\]
This proves sharpness and works also at $p=2$.

Write $s=1/(p-1)$ and $\epsilon_a=1$ off $A$, zero on $A$. The weights at all cyclic positions, including the exponent-zero contribution off $A$, satisfy
\[
 0<c_a,r_a<s,\qquad
 c_a=\sum_{u\ge1}\epsilon_{a+u}p^{-u}.
\]
Consequently
\[
 p^tc_i=b_i(t)+c_{i+t},\qquad
 b_i(t)=\sum_{u=1}^t\epsilon_{i+u}p^{t-u}\in\Z_{\ge0}.
\]
Lemma~\ref{lem-der-cyclic-contraction}'s contraction at $n=p^t$ gives the coefficientwise bound
\[
 \vp(D_i^{p^t}f)\ge p^tc_i-s=b_i(t)+(c_{i+t}-s).
\]
All finite coefficient valuations are integers because $R=W(k)$ is unramified, and $-1<c_{i+t}-s<0$, also at $p=2$.
Thus $D_i^{p^t}$ preserves $p^{b_i(t)}R[[\mathbf X]]$ in the sense that it sends every integral function into that ideal. Compose these operator inclusions for the base-$p$ digits $n=\sum_tn_tp^t$. Interchanging finite sums gives
\[
 \vp(D_i^nf)\ge\sum_tn_tb_i(t)
       =\sum_{u\ge1}\epsilon_{i+u}\floor{n/p^u}=E_i(n).
\]

\emph{A primitive reduction of the normalized $q$th derivative.}
Fix $i\in A$ and put
\[
 C_i=c_i(q-1)=
       \sum_{\substack{1\le u<h\\i+u\notin A}}p^{h-u}\in\Z_{>0}.
\]
Because $i+h\in A$, $b_i(h)=E_i(q)=C_i$. Therefore
$\mathcal T_i=p^{-C_i}D_i^q$ is an integral continuous operator commuting with translations.
For $0<k<q$, put $t=\vp(k)$.
The equality
\[
 \vp\binom qk=h-t
\]
follows from $\binom qk=(q/k)\binom{q-1}{k-1}$, since every coefficient of
$(1+Z)^{q-1}$ is a unit modulo $p$.
For $1\le u<h$ one has
\[
 \floor{k/p^u}+\floor{(q-k)/p^u}
       =q/p^u-\mathbf1_{u>t}.
\]
It follows that
\[
 E_i(k)+E_i(q-k)
       =C_i-\#\{u:t<u<h,\ i+u\notin A\}.
\]
Every cross term in the Leibniz expansion of $\mathcal T_i(fg)$ is therefore divisible by $p$, since its valuation is at least
\[
 h-t-\#\{u:t<u<h,\ i+u\notin A\}\ge1.
\]
Hence $\overline{\mathcal T}_i$ is an invariant derivation of the special-fiber formal group. An invariant derivation is determined by its tangent value at the identity, by differentiating the translation identity. It is therefore a residue-field linear combination of the $\bar D_a$ for $a\in A$.

\emph{The torus isolates the same direction.}
Pass to \(W(k\F_q)\), a finite unramified extension of
\(R\) whose residue field contains \(\F_q\). Take the
Teichm\"uller lift \(\zeta\) of a generator of \(\F_q^\times\). The display automorphism
\[
 e_a\longmapsto[\zeta^{p^a}]e_a
\]
commutes with its arrows, even for arbitrary $u_a$, because Witt Frobenius takes $[\zeta^{p^a}]$ to $[\zeta^{p^{a+1}}]$. It induces exactly $X_a\mapsto\zeta^{p^a}X_a$ on the Teichm\"uller coordinates.
Writing \(a_\zeta\) for this automorphism, differentiation
at the identity and translation give
\(D_a a_\zeta^*=\zeta^{p^a}a_\zeta^* D_a\).
The character of $\mathcal T_i$ is $\zeta^{qp^i}=\zeta^{p^i}$.
These $h$ characters are distinct also in the residue field. Consequently
$\overline{\mathcal T}_i=\bar\rho_i\bar D_i$.
Lemma~\ref{lem-der-cyclic-contraction}'s exact $q$th coordinate coefficient makes
$\rho_i:=\mathcal T_iX_i(0)$ a unit already in the original ring.
The equality descends from the unramified extension, so
\begin{equation}\label{eq-der-cyclicqoperator}
 D_i^q=p^{C_i}\rho_iD_i+p^{C_i+1}\mathcal R_i,
\end{equation}
where $\mathcal R_i$ is an integral continuous $R$-linear operator. The entire operator identity, including the extra $p$, has now been proved; one sharp coordinate value alone would not suffice.

\emph{Affine induction.}
For $0\le n<q$ with $n=\sum_{t=0}^{h-1}n_tp^t$,
\[
 c_in-E_i(n)=\sum_{t=0}^{h-1}n_tc_{i+t}
       \le(p-1)\sum_{a\in\Z/h\Z}c_a=\ell.
\]
The last equality counts each of the $\ell$ complementary indices against
$\sum_{a=0}^{h-1}p^a=(q-1)/(p-1)$.
For $n\ge q$, multiply \eqref{eq-der-cyclicqoperator} by $D_i^{n-q}$ and induct. The valuations of its two terms are at least
\[
 C_i+c_i(n-q+1)-\ell=c_in-\ell,\qquad
 C_i+1+c_i(n-q)-\ell=c_in-\ell+1-c_i.
\]
Since $c_i<s\le1$ and $\mathcal R_i$ preserves integral coefficient ideals, the induction holds. Integer rounding and the independently proved floor sum give \eqref{eq-der-cyclicaffine}.

\emph{A common sharp witness.}
Let $e_a=p^{g_a}-1$. The selected-edge weight identities give
$p^{g_a}r_a-r_{\operatorname{next}(a)}=1$; summing yields
\[
 \sum_{a\in A}e_ar_a=m.
\]
Fix an input index $i\in A$. If $d(i,a)$ is the forward distance from $i$ to $a$, set $N_a=p^{d(i,a)}$.
The first nonzero pure-$t$ term of $E_a(te_i)$ has degree exactly $N_a$ and coefficient valuation $r_a-N_ar_i$.
Indeed torus equivariance forces $Np^i\equiv p^a\bmod(q-1)$, whose least positive solution is $N_a$.
In Lemma~\ref{lem-der-cyclic-contraction}'s contracted inverse $\sum_{b\ge0}(-1)^bM_\eta^{\circ b}$, the unique path before a complete cycle supplies a nonzero coefficient at that degree.
These two observations prove both minimality and exact valuation, with no cancellation from unit arrows.

List the selected indices cyclically from $i$. Multiplication of $N_a$ by $p^{g_a}$ gives the next degree, with the last giving $q$; thus
$\sum_{a\in A}e_aN_a=q-1$.
The first coefficient of $f_A(E(te_i))$ occurs at that degree and is the product of the corresponding first coefficients, with valuation
\[
 \sum_{a\in A}e_a(r_a-N_ar_i)=m-(q-1)r_i.
\]
Finally $\vp((q-1)!)=s(q-1)-h$, so the factorial derivative has valuation
$c_i(q-1)-(h-m)$, as asserted.
A smaller real affine constant would contradict the ceiling bound at this order, because $c_i(q-1)$ is an integer. The slope itself is sharp by Lemma~\ref{lem-der-cyclic-contraction}'s $q^r$ sequence.

Composing the directional coefficientwise inclusions proves the bound obtained by adding their individual exponents, since the invariant derivations commute and preserve every coefficient ideal already obtained. The stronger single codimension loss in \eqref{eq-der-cyclic-mixed-codimension} is proved in Proposition~\ref{prop-der-mixed-codimension} below.
\end{proof}

\subsection{A second proof by propagation along the selected gaps}
The same operator identity also follows directly from the integral translation operators. This proof explains its strict error term without using the Teichm\"uller characters to identify a reduced derivation.
\begin{proposition}[Propagation of the strict error]\label{prop-der-cyclic-propagation}
For the cyclic display of Theorem~\ref{thm-der-cyclic}, the floor bound and the full-cycle identity \eqref{eq-der-cyclicqoperator} follow from the successive selected gaps. In that identity the error operator can be chosen to commute with every invariant derivation.
\end{proposition}
\sourcecredit{Katz's translation identity \cite[Corollary~1.8, p.~669]{Katz81} is applied to the integral cyclic group supplied by Zink and Lau. The selected-gap propagation and its commuting error are derived in the proof.}

\begin{proof}\leavevmode\phantomsection\label{prop-der-cyclic-propagation:proof}\ignorespaces
Let $a^+$ be the next selected vertex after $a$, put $N_a=p^{g_a}$ and $b_a=v_p(N_a!)-1$. The logarithm in \eqref{eq-der-quotient-logarithm}, on the $a$-axis through degree $N_a$, has linear term $z$ in component $a$ and one further term $\eta_a z^{N_a}/p$ in component $a^+$, with $\eta_a$ a unit. When $A$ is a singleton these lie in the same component. No other term has degree at most $N_a$. Write $\Delta_{ne_a}$ for the integral translation coefficient defined by
\[
 f(H(X,Y))=\sum_{\nu}(\Delta_\nu f)(X)Y^\nu.
\]
The multivariable form of Katz's identity, obtained by Taylor expansion in logarithmic coordinates, is
\[
 \sum_\nu\Delta_\nu Y^\nu
 =\exp\left(\sum_{j\in A}L_j(Y)D_j\right).
\]
Its pure-axis coefficients give
\[
 D_a^n=n!\Delta_{ne_a}\quad(n<N_a),\qquad
 D_a^{N_a}=p^{b_a}(\alpha_aD_{a^+}+pT_a),
\]
where $\alpha_a$ is a unit and $T_a$ is integral. These operators commute, since they are translation coefficients of a commutative formal group.

Induct simultaneously on $v$ for the operators $D_a^{p^v}$. Bounds at smaller power orders imply the corresponding floor bounds at every smaller integer order by base-$p$ composition. If $v<g_a$, the first identity gives the required factorial bound. Otherwise put $j=a^+$ and $M=p^{v-g_a}$. Separating the unselected positions before and after $j$ gives
\[
 E_a(p^v)=b_aM+E_j(M).
\]
In the $M$th power of the second identity, the leading term has this divisibility by induction. Set $M=p^w$. A term containing $t\ge1$ copies of $pT_a$ has valuation at least
\[
 b_aM+v_p\binom Mt+t+E_j(M-t).
\]
For every $1\le t\le M$, including $t=M$,
\[
 v_p\binom Mt=w-v_p(t),\qquad
 E_j(M)-E_j(M-t)
 \le\sum_{u=1}^w\left\lceil\frac t{p^u}\right\rceil
 =w+v_p((t-1)!).
\]
Thus each nonleading term gains at least
\[
 v_p\binom Mt+t+E_j(M-t)-E_j(M)
 \ge t-v_p(t!)\ge1.
\]
Commutativity permits the known derivative bound to be applied before $T_a^t$, which preserves the coefficient ideal. This proves both the floor bound and the strict congruence
\[
 D_a^{p^v}\equiv p^{b_aM}\alpha_a^M D_j^M
 \pmod {p^{E_a(p^v)+1}\operatorname{End}_R(R[[X]])}.
\]
Begin at $v=h$ and apply this congruence successively around the selected cycle. The exponents decrease by the selected gaps; the displayed recurrence preserves one extra factor of $p$ in every error term. At the end the leading operator is a unit times $D_a$, with total exponent $E_a(q)=c_a(q-1)$. This is \eqref{eq-der-cyclicqoperator}. Every operator used commutes with the invariant derivations, so its error does as well. The strict inequality remains valid at $p=2$, when $t-v_2(t!)$ is the positive binary digit sum of $t$.
\end{proof}

\section{One codimension loss for all mixed derivatives}\label{sec-der-mixed-codimension}
We prove the simultaneous estimate in \eqref{eq-der-cyclic-mixed-codimension}. Throughout this section the cyclic type $A$, its complement of size $\ell$, the unit arrows, the coordinates and the numbers $r_i,c_i$ are those of Theorem~\ref{thm-der-cyclic}. Put $s=1/(p-1)$. For $i\in A$, let $j(i)$ be the next vertex of $A$ in the positive cyclic order, let $g_i$ be the distance to it, and put
\[
 N_i=p^{g_i},\qquad b_i=v_p(N_i!)-1=s(N_i-1)-1.
\]
In particular $b_i$ is a nonnegative integer, also when $p=2$ and $g_i=1$.

\begin{lemma}[The loss on the terminal rectangle]
\label{lem-der-terminal-loss}

For every tuple of nonnegative integers $(a_i)_{i\in A}$,
\[
 \sum_{i\in A}\bigl(c_i a_i-v_p(a_i!)\bigr)\le\ell.
\]
The maximum is attained at $a_i=N_i-1$ for every $i$. Moreover
\[
 N_i r_i-r_{j(i)}=1,\qquad N_i c_i-c_{j(i)}=b_i.
\]
\end{lemma}
\sourcecredit{The integral operator setting is supplied by Katz \cite[Corollary~1.8, p.~669]{Katz81} and Zink \cite[Theorem~81, pp.~204--208]{Zink}. The terminal-rectangle inequality is an explicit numerical argument below.}

\begin{proof}\leavevmode\phantomsection\label{lem-der-terminal-loss:proof}\ignorespaces
The definition of $r_i$ gives $pr_i-r_{i+1}=1_A(i+1)$, with the cyclic indices interpreted in the formula for $r$. Equivalently, on the full gap from a selected input $i$ to its next selected output $j(i)$, it gives
\[
 p^{g_i}r_i-r_{j(i)}=1.
\]
One can also see this directly: multiplying each term of $r_i$ by $p^{g_i}$ shifts the cyclic exponents, and precisely the term indexed by $j(i)$ passes through a multiple of $h$. Subtracting from $s(N_i-1)$ gives the asserted identity for $c$.

Write $a_i=\sum_{t\ge0}a_{i,t}p^t$, where $0\le a_{i,t}<p$. Legendre's formula gives
\[
 c_i a_i-v_p(a_i!)
 =\sum_{t\ge0}a_{i,t}(s-r_i p^t).
\]
Because $0<r_{j(i)}<s$ and $N_i r_i=1+r_{j(i)}$, the coefficient $s-r_i p^t$ is strictly positive for $0\le t<g_i$ and strictly negative for $t\ge g_i$. Indeed, at $t=g_i-1$ the required inequality is $1+r_{j(i)}<ps=1+s$, and at $t=g_i$ it follows from $1+r_{j(i)}>s$. Thus the maximum is attained by taking the first $g_i$ digits equal to $p-1$ and all the others zero. Its value is
\[
 c_i(N_i-1)-v_p((N_i-1)!)=g_i-(N_i-1)r_i.
\]
The gaps partition a full cycle, so $\sum_i g_i=h$, whereas
\[
 \sum_i(N_i-1)r_i
 =\sum_i(1+r_{j(i)}-r_i)=|A|.
\]
The sum of the maxima is consequently $h-|A|=\ell$.
\end{proof}

\begin{lemma}[An integral transfer between adjacent directions]
\label{lem-der-mixed-transfer}

For every $i\in A$ there are a unit $\alpha_i\in R^\times$ and an integral translation-coefficient operator $T_i$ such that
\[
 D_i^{N_i}=p^{b_i}\bigl(\alpha_iD_{j(i)}+pT_i\bigr).
\]
The operator $T_i$ commutes with every invariant derivative and preserves every coefficient ideal $p^aR[[X]]$. For $0\le n<N_i$, the operator $D_i^n$ is divisible by $n!$ in the algebra of integral translation-coefficient operators.
\end{lemma}
\sourcecredit{The integral cyclic group uses Zink's construction \cite[Theorem~81, pp.~204--208]{Zink} and Lau's comparison \cite[Corollaries~5.5--5.6, p.~2244]{Lau}; its transfer operators use Katz's identity \cite[Corollary~1.8, p.~669]{Katz81}. The individual transfer estimate is proved here.}

\begin{proof}\leavevmode\phantomsection\label{lem-der-mixed-transfer:proof}\ignorespaces
Let $\Delta_\nu$ be the coefficient of $U^\nu$ in the translation $f(F(X,U))$. These are integral operators. Since the group is commutative, the two translations commute, and coefficient extraction shows that every $\Delta_\nu$ commutes with every $D_j$ and with the other translation operators.

In the logarithm on the $i$-axis there is no nonlinear selected component before degree $N_i$. The coefficient at that degree is $\eta_i e_{j(i)}/p$, with $\eta_i\in R^\times$, by the path formula in Section~\ref{sec-der-cyclic}. This formula uses the relevant ghost components of the Witt-unit arrows, so it remains valid without replacing those arrows by Teichm\"uller units. Katz's translation identity, applied to this axis, gives
\[
 \Delta_{ne_i}=\frac{D_i^n}{n!}\quad(n<N_i),\qquad
 \Delta_{N_ie_i}=\frac{D_i^{N_i}}{N_i!}+\frac{\eta_i}{p}D_{j(i)}.
\]
These identities first hold over $K$; both sides of the resulting identities after multiplication by the displayed factorials are integral operators over $R$. Write $N_i!=p^{b_i+1}\lambda_i$, with $\lambda_i\in\Z_p^\times$. Rearranging gives
\[
 D_i^{N_i}=p^{b_i}\bigl(-\lambda_i\eta_iD_{j(i)}+p \lambda_i\Delta_{N_ie_i}\bigr).
\]
Thus $\alpha_i=-\lambda_i\eta_i$ and $T_i=\lambda_i\Delta_{N_ie_i}$ have the required properties. Torsion-freeness makes the equality an equality over $R$, not merely over $K$.
\end{proof}

\begin{proposition}[The simultaneous affine bound]
\label{prop-der-mixed-codimension}

For every multi-index $\mathbf n=(n_i)_{i\in A}$ and $f\in R[[X]]$,
\[
 D^{\mathbf n}f\in
 p^{\max\{0,\lceil\sum_i c_i n_i-\ell\rceil\}}R[[X]].
\]
Every coefficientwise inclusion holds after an arbitrary commutative $R$-algebra base change. The constant $\ell$ is optimal for the fixed cyclic display, including at $p=2$ and for arbitrary unit arrows.
\end{proposition}
\sourcecredit{The result combines the terminal-rectangle and transfer lemmas in this chapter, with the integral display and translation inputs of Zink, Lau and Katz identified there. For logarithmic coordinates compare
\cite[Definition~7.7 and Proposition~7.8, p.~74]{Strickland}
in one variable. We prove the multivariable residue formula below.}

\begin{proof}\leavevmode\phantomsection\label{prop-der-mixed-codimension:proof}\ignorespaces
Put $W(\mathbf n)=\sum_i c_i n_i$ and $B(x)=\max\{0,\lceil x-\ell\rceil\}$. We argue by induction on $|\mathbf n|$. If $n_i<N_i$ for every $i$, Lemma~\ref{lem-der-mixed-transfer} shows that $D^{\mathbf n}$ is divisible by $\prod_i n_i!$. Lemma~\ref{lem-der-terminal-loss} gives
\[
 v_p\left(\prod_i n_i!\right)\ge W(\mathbf n)-\ell,
\]
which proves the assertion, including its integer rounding.

Otherwise choose $i$ with $n_i\ge N_i$ and apply Lemma~\ref{lem-der-mixed-transfer}. Both derivative indices on its right after multiplication by $D^{\mathbf n-N_ie_i}$ have smaller total degree. The leading index is $\mathbf n-N_ie_i+e_{j(i)}$ and has weight $W(\mathbf n)-b_i$. Its scalar factor and the induction hypothesis give exponent at least
\[
 b_i+B(W(\mathbf n)-b_i)\ge B(W(\mathbf n)).
\]
For the error term, commute $T_i$ to the right and apply the induction hypothesis to the integral function $T_if$. The remaining derivative index has weight $W(\mathbf n)-b_i-c_{j(i)}$, so its exponent is at least
\[
 b_i+1+B(W(\mathbf n)-b_i-c_{j(i)})\ge B(W(\mathbf n)),
\]
because $0<c_{j(i)}<s\le1$. This proves the induction. Every step is an identity or divisibility statement for integral translation operators. Mapping their coefficients to any $R$-algebra therefore proves the base-change assertion even if that algebra has $p$-torsion.

For sharpness take $n_i=N_i-1$ and $f=\prod_iX_i^{n_i}$. Its total degree equals the total differential order. In the product of first-order differential operators, only the constant terms of the vector fields can contribute at the origin: a derivative of a vector-field coefficient would leave fewer than $|\mathbf n|$ derivatives on this homogeneous polynomial. Hence
\[
 (D^{\mathbf n}f)(0)=\prod_i n_i!.
\]
Lemma~\ref{lem-der-terminal-loss} gives equality
\[
 v_p((D^{\mathbf n}f)(0))=W(\mathbf n)-\ell.
\]
In particular this weight difference is an integer. Replacing $\ell$ by any smaller real number would increase its required integer lower bound by at least one, a contradiction.
\end{proof}

\subsection{A second proof by formal residues}
The following argument obtains the same loss from the logarithm itself. It also explains why the loss is added only once when several directions occur.

Write $L=(L_a)_{a\in A}$ for the logarithm and $E=L^{-1}$. A nonlinear monomial in $L_a$ has the form
\[
 \lambda_e X_{i(e)}^{p^{u(e)}},\qquad
 v_p(\lambda_e)=-s(e),
\]
where the path starts at the selected vertex $i(e)$, ends at $a$, has $u(e)>0$ ordinary arrows and passes through $s(e)$ selected inputs. The path formula in Section~\ref{sec-der-cyclic} gives this description, with a unit numerator for $\lambda_e$. Iterating the selected-gap identity in Lemma~\ref{lem-der-terminal-loss} gives
\begin{equation}\label{eq-der-residue-path}
 p^{u(e)}r_{i(e)}-r_a\ge s(e).
\end{equation}
In fact the left side is a sum of $s(e)$ nonnegative powers of $p$. Also $s(e)\le u(e)$, so every coefficient of $\partial L_a/\partial X_i$ is integral: differentiating the path monomial contributes $p^{u(e)}$. Thus $\det L'(X)\in R[[X]]$.

For a formal Laurent differential, let $\Res$ denote the coefficient of $\prod_iX_i^{-1}\,dX_1\cdots dX_m$. Formal change of variables under $T=L(X)=X+O(X^2)$ gives
\begin{equation}\label{eq-der-residue-change}
 (D^{\mathbf n}f)(0)
 =\mathbf n!\,\Res\left(
 f(X)\det L'(X)\prod_{a\in A}L_a(X)^{-n_a-1}\,dX\right).
\end{equation}
Here $\mathbf n!=\prod_i n_i!$. To justify the change without convergence assumptions, use the completion in total degree in which each fixed residue coefficient receives only finitely many nonlinear terms. The identity is linear in a Laurent monomial differential. In characteristic zero every monomial differential except $\prod T_i^{-1}dT$ is exact in one variable, and residues of exact differentials vanish after substitution. For the exceptional monomial the coefficient is one, since the linear term of $L$ is the identity. This proves the substitution formula. Finally, the coefficient of $T^{\mathbf n}$ in $f(E(T))$ is $(D^{\mathbf n}f)(0)/\mathbf n!$, which gives \eqref{eq-der-residue-change}.

Put $g=f\det L'$, an integral series, and fix one monomial $X^{\mathbf j}$ of $g$. Expand each negative power in \eqref{eq-der-residue-change}; let $k_e$ be the multiplicity with which the nonlinear path term $e$ is selected, and let $K_a=\sum_{e:\,e\text{ ends at }a}k_e$. A contribution to the residue must satisfy, for every selected vertex $a$,
\begin{equation}\label{eq-der-residue-balance}
 n_a+K_a=j_a+\sum_{e:\,i(e)=a}p^{u(e)}k_e.
\end{equation}
After multiplying by $\mathbf n!$, its scalar coefficient, up to sign and the integral coefficient of $X^{\mathbf j}$, is
\[
 \frac{\prod_a(n_a+K_a)!}{\prod_e k_e!}\prod_e\lambda_e^{k_e}.
\]
The total-degree sum of \eqref{eq-der-residue-balance} is
\[
 |\mathbf n|=|\mathbf j|+\sum_e(p^{u(e)}-1)k_e.
\]
There are consequently only finitely many choices contributing to a fixed derivative, which also verifies the completion assertion used above.

Let $s_p(n)$ be the base-$p$ digit sum. The elementary inequalities $s_p(x+y)\le s_p(x)+s_p(y)$ and $s_p(p^u x)=s_p(x)$ applied to \eqref{eq-der-residue-balance} give
\[
 \sum_a s_p(n_a+K_a)\le\sum_a s_p(j_a)+\sum_e s_p(k_e).
\]
Legendre's formula therefore bounds the coefficient valuation below by
\[
 s\sum_a n_a-\sum_e s(e)k_e-s\sum_a s_p(j_a).
\]
Multiplying \eqref{eq-der-residue-balance} by $r_a$ and summing, then using \eqref{eq-der-residue-path}, gives
\[
 \sum_a r_a n_a
 =\sum_a r_a j_a+\sum_e(p^{u(e)}r_{i(e)}-r_{a(e)})k_e
 \ge\sum_a r_a j_a+\sum_e s(e)k_e.
\]
Every contribution is thus divisible to valuation at least
\[
 \sum_a c_a n_a+\sum_a\bigl(r_a j_a-s\,s_p(j_a)\bigr)
 =\sum_a c_a n_a-\sum_a\bigl(c_a j_a-v_p(j_a!)\bigr)
 \ge\sum_a c_a n_a-\ell,
\]
where the last inequality is Lemma~\ref{lem-der-terminal-loss}. Summing the contributions proves the bound at the identity. Applying it to the translated integral function $f(F(X,U))$ proves the coefficientwise bound, because invariant differentiation in $U$ at $U=0$ is invariant differentiation in $X$. This is a second complete proof of Proposition~\ref{prop-der-mixed-codimension}.

\begin{example}[A genuinely mixed terminal order]\label{ex-der-mixed-terminal}
Take $p=2$, $h=3$ and $A=\{0,1\}$. Then $\ell=1$, the gaps are $g_0=1$, $g_1=2$, and the slopes are $c_0=2/7$, $c_1=4/7$. The terminal multi-index is $(1,3)$. For $f=X_0X_1^3$,
\[
 (D_0D_1^3f)(0)=6,\qquad
 c_0+3c_1=2,\qquad v_2(6)=2-1.
\]
Thus one common loss is necessary and sufficient. The separate directional estimates alone may spend that loss more than once. The statement concerns the best affine constant, not an assertion that the affine expression is the exact minimum at every multi-index.
\end{example}
\sourcecredit{This witness is calculated in the cyclic group of Theorem~\ref{thm-der-cyclic}, whose display and translation inputs are Zink, Lau and Katz. It tests the exact mixed bound of Proposition~\ref{prop-der-mixed-codimension}.}

\section{The sum across Cartier duality}\label{sec-der-total}
The total-slope comparison depends only on the cyclic binary pattern. Its method is finite Fourier diagonalization of a circulant matrix; see Goodman \cite[Theorem 2.3 and Corollary 2.4, p.~5; Theorems 3.4--3.5, p.~10]{Goodman}. We calculate the eigenvalues explicitly.
\begin{proof}[Proof of Theorem~\ref{thm-der-total}]\leavevmode\phantomsection\label{thm-der-total:proof}\ignorespaces
At displacement $k$ there are $N_k$ pairs of opposite type. The number with output in $A$ is
$|A|-|A\cap(A+k)|$; the same formula counts those with output in $A^c$. Each is $N_k/2$, proving both sum identities. Also $N_k=N_{h-k}$.

Set $x_i=1$ on $A$ and $x_i=-1$ otherwise. For the circulant operator
\[
 (Wx)_i=(q-1)^{-1}\sum_{k=1}^{h-1}p^kx_{i-k}
\]
we have
\[
 S_h(A)=\frac12(hc(h)-x^TWx).
\]
At the discrete frequencies $\theta_\ell=2\pi\ell/h$, the symmetric part of $W$ has eigenvalues
\[
 \lambda_\ell=\frac{\sum_{k=1}^{h-1}p^k\cos(k\theta_\ell)}{q-1}
 =\frac{p\cos\theta_\ell-1}{p^2-2p\cos\theta_\ell+1}
       -\frac1{q-1}.
\]
The rational expression follows from the finite geometric sum using
$e^{ih\theta_\ell}=1$; it is not asserted for arbitrary real frequencies.
As a function of $t=\cos\theta_\ell$ its derivative is
$p(p^2-1)/(p^2-2pt+1)^2>0$. Consequently
\[
 \lambda_\ell\ge\lambda_*=-\frac1{p+1}-\frac1{q-1},
\]
with equality only at $\theta_\ell=\pi$. For normalized Fourier coefficients
$\widehat x_\ell=h^{-1/2}\sum_jx_je^{-2\pi i\ell j/h}$, Parseval gives
$\sum|\widehat x_\ell|^2=h$. Hence
\[
 S_h(A)\le\frac h2(c(h)-\lambda_*)=hc(2).
\]
Equality forces Fourier support only at $h/2$, so $h$ is even and
$x_j=\pm(-1)^j$. Conversely those two words give equality. Explicitly,
\[
 hc(2)-S_h(A)=\frac{p(p-1)}{2(p+1)}
 \sum_{\ell=0}^{h-1}
 \frac{1+\cos\theta_\ell}{p^2-2p\cos\theta_\ell+1}
 |\widehat x_\ell|^2.
\]
Finally retain the zeroth eigenvalue $\lambda_0=c(h)$ and
$|\widehat x_0|^2=(2m-h)^2/h$ instead of bounding it by $\lambda_*$. This gives
$S_h(A)\le hc(2)-c(2)(2m-h)^2/h=4m(h-m)c(2)/h$.
Equality permits only modes $0,h/2$; a nonconstant $\{\pm1\}$ word of that form is alternating. Constant types, if included, have sum zero and equality in this cardinality bound.

\end{proof}

\begin{example}[A nonalternating type]\label{ex-der-cyclic-six}
For $h=6$ and $A=\{0,1,2\}$ the crossing counts are $(2,4,6,4,2)$ and
\[
(\gamma_0,\gamma_1,\gamma_2)=(\gamma_3,\gamma_4,\gamma_5)
=\frac{(p,p^2,p^3)}{(p-1)(p^3+1)}.
\]
Substitution in Theorem~\ref{thm-der-total} gives
\[
S_6(A)=6c(2)-\frac{4p(p-1)}{p^3+1}<6c(2),
\qquad \gamma_2-c(2)=\frac p{p^3+1}>0.
\]
Thus the total comparison is compatible with an individual direction having slope larger than $c(2)$.
\end{example}
\sourcecredit{The finite Fourier calculation uses Goodman's circulant diagonalization \cite[Theorems~3.4--3.5, p.~10]{Goodman}; the six-cycle values are evaluated here.}

\section{The Honda dual and integral pullback}\label{sec-der-dual}
The general theorem recovers the earlier dual theorem without changing its coefficient-ring scope.
\begin{proof}[Proof of Theorem~\ref{thm-der-c}]\leavevmode\phantomsection\label{thm-der-c:proof}\ignorespaces
Take the constant-arrow displays over $\mathbb Z_p=W(\mathbb F_p)$ for $A=\{0\}$ and its complement. Proposition~\ref{prop-der-cyclic-group} gives the logarithm $\sum T^{q^n}/p^n$ for the singleton and exactly $\mathcal L$ of Theorem~\ref{thm-der-c} for the complement. Thus the groups are the stated integral models and are actual Cartier duals; the assertion remains true over $\mathcal O$. For the complement the formulas in Theorem~\ref{thm-der-cyclic} give $c_i=p^i/(q-1)$ and codimension one. Its common witness is precisely $f_*$, since the forward gaps are one except for the gap of length two. The mixed digit bound and the mixed affine bound are the two assertions of that theorem. Every coefficientwise divisibility identity is an identity over $\mathbb Z_p$ and therefore remains valid over any $\mathbb Z_p$-algebra, including those with $p$-torsion. The stronger mixed bound \eqref{eq-der-honda-mixed-affine} follows from Lemma~\ref{lem-der-honda-dp} and the integral translation formula in Section~\ref{subsec-der-honda-dp}. Finally summing the geometric series gives $\sum_i c_i=c(h)$.
\end{proof}

\subsection{A divided-power proof of the Honda-dual bounds}
\label{subsec-der-honda-dp}

We give a second proof of the estimates and their exact witnesses using
an integral divided-power algebra. The reduction of the logarithm acts
on its indecomposables by a single cycle, while the common sharpness
witness is detected by the socle of a finite truncated polynomial
algebra. Both arguments work in characteristic \(2\).

Fix a prime \(p\), an integer \(h\geq2\), and put
\[
 d=h-1,\qquad q=p^h,\qquad
 c_i=\frac{p^i}{q-1},\qquad
 \beta_i=\frac1{p-1}-c_i\quad(1\leq i\leq d).
\]
The numbers \(\beta_i\) are positive. Let \(s(1)=d\) and
\(s(i)=i-1\) for \(i>1\), and set
\[
 e_1=2,\qquad e_i=1\ (i>1),\qquad
 M_i(X)=X_{s(i)}^{p^{e_i}}.
\]
Thus \(M^{\circ d}(X)=(X_1^q,\ldots,X_d^q)\). Write
\[
 L(X)=\sum_{n\geq0}p^{-n}M^{\circ n}(X),\qquad
 E=L^{-1},\qquad H(X,Y)=E(L(X)+L(Y)).
\]
The integral group and this logarithm are given by Proposition~\ref{prop-der-cyclic-group}, with the complementary type used in Theorem~\ref{thm-der-c}.
For a multi-index \(a\), write
\(a!=\prod_i a_i!\), \(|a|=\sum_i a_i\), and
\(c\cdot a=\sum_i c_i a_i\).
We normalize \(v_p(p)=1\), with \(v_p(0)=+\infty\), and let \(s_p(n)\)
be the base-\(p\) digit sum.

We first record the exact coefficient estimate underlying the proof.

\begin{lemma}[Weighted exponential coefficients]
\label{lem-der-honda-dp}
For all multi-indices \(a,b\),
\begin{equation}
 v_p\!\left(a![T^a]E(T)^b\right)
 \geq c\cdot a-c\cdot b+v_p(b!),
 \label{eq-der-honda-dp6}
\end{equation}
and
\begin{equation}
 v_p\!\left(a![T^a]E(T)^b\right)
 \geq c\cdot a-\sum_i\frac{s_p(a_i)}{p-1}
       +\beta\cdot b.
 \label{eq-der-honda-dp7}
\end{equation}
The exact maximum over \(b\in\mathbb Z_{\geq0}^d\) is
\begin{equation}
 \max_b\{c\cdot b-v_p(b!)\}=1,
 \label{eq-der-honda-dp8}
\end{equation}
attained at \(b_j=p-1\) for \(j<d\) and \(b_d=p^2-1\).
\end{lemma}
\sourcecredit{The divided-power algebra is the standard one \cite[Tags~07H4--07H5]{StacksDP}. Katz's integral translation identity \cite[Corollary~1.8, p.~669]{Katz81} is used on the Honda dual provided by the Zink--Lau comparison in Theorem~\ref{thm-der-c}.}

\begin{proof}\leavevmode\phantomsection\label{lem-der-honda-dp:proof}\ignorespaces
The basic weight identity is
\begin{equation}
 p^{e_i}\beta_{s(i)}=\beta_i+1.
 \label{eq-der-honda-dp9}
\end{equation}
For \(i>1\) this follows from \(pc_{i-1}=c_i\); for \(i=1\)
use \(p^2c_d=p+c_1\). For a path of length \(n\), put
\[
 j_n=s^n(i),\qquad k_0=0,\qquad
 k_t=\sum_{u=0}^{t-1}e_{s^u(i)}.
\]
Then \((M^{\circ n})_i=X_{j_n}^{p^{k_n}}\), and iteration gives
\[
 p^{k_n}\beta_{j_n}-\beta_i
   =\sum_{t=0}^{n-1}p^{k_t}.
\]
In particular the integer
\begin{equation}
 \delta_{i,n}
 =p^{k_n}\beta_{j_n}-\beta_i-n
 =\sum_{t=0}^{n-1}(p^{k_t}-1)
 \label{eq-der-honda-dp10}
\end{equation}
is zero for \(n=1\) and is at least \(p-1\) for \(n\geq2\).

Let \(\lambda(a)=v_p(a!)\). Inside
\(\mathbb Q_p[[Z_1,\ldots,Z_d]]\), consider the total-degree-completed
divided-power algebra
\begin{equation}
 \mathcal D=
 \left\{\sum_a u_a\,\frac{Z^a}{p^{\lambda(a)}}:
                         u_a\in\mathbb Z_p\right\}.
 \label{eq-der-honda-dp11}
\end{equation}
This is also the completion of the algebra with basis \(Z^a/a!\),
because \(a!/p^{\lambda(a)}\) is a unit. Its positive-degree ideal is
stable under \(u\mapsto u^m/m!\). This follows directly by expanding
in the basis \(Z^a/a!\): the coefficients count partitions of finite
labeled sets and are integers. Thus a substitution by positive-degree
elements of \(\mathcal D\) preserves \(\mathcal D\). A substitution with
identity linear term and higher terms of ordinary total degree at least
two has an inverse of the same kind: the usual inverse iteration
converges degree by degree within \(\mathcal D\).

Put
\begin{equation}
 s_r=\frac{p^r-1}{p-1},\qquad
 z_{j,r}=\frac{Z_j^{p^r}}{p^{s_r}}\quad(r\geq0).
 \label{eq-der-honda-dp12}
\end{equation}
These satisfy \(z_{j,r}^p=pz_{j,r+1}\). If
\(a_j=\sum_r a_{j,r}p^r\), \(0\leq a_{j,r}<p\), then
\begin{equation}
 \frac{Z^a}{p^{\lambda(a)}}=\prod_{j,r}z_{j,r}^{a_{j,r}}.
 \label{eq-der-honda-dp13}
\end{equation}

Choose \(\pi^{q-1}=p\) and let \(\alpha_i=\pi^{p^i}\). Define
\begin{equation}
 \begin{aligned}
 \widehat L_i(Z)&=
 \alpha_iL_i(\alpha_1^{-1}Z_1,\ldots,\alpha_d^{-1}Z_d),\\
 \widehat E_i(Z)&=
 \alpha_iE_i(\alpha_1^{-1}Z_1,\ldots,\alpha_d^{-1}Z_d).
 \end{aligned}
 \label{eq-der-honda-dp14}
\end{equation}
The congruence
\(p^{k_n+j_n}\equiv p^i\pmod{q-1}\) shows that
\(c_i-p^{k_n}c_{j_n}\) is an integer. Consequently the exact expression
in \(\mathcal D\) is
\begin{equation}
 \widehat L_i(Z)
   =Z_i+\sum_{n\geq1}p^{\delta_{i,n}}z_{j_n,k_n}.
 \label{eq-der-honda-dp15}
\end{equation}
Indeed the exponent on the right is
\[
 s_{k_n}-n+c_i-p^{k_n}c_{j_n}
 =p^{k_n}\beta_{j_n}-\beta_i-n.
\]
The substitution \(\widehat L\) and its inverse \(\widehat E\) therefore
preserve \(\mathcal D\). Apply the latter to
\(Z^b/p^{\lambda(b)}\). The coefficient of
\(Z^a/p^{\lambda(a)}\) has valuation
\[
 v_p\!\left(a![T^a]E(T)^b\right)
       +c\cdot b-c\cdot a-v_p(b!).
\]
Its integrality proves \eqref{eq-der-honda-dp6}.

For \eqref{eq-der-honda-dp7}, use an ordinary power-series lattice instead.
Choose a finite ramified extension containing elements \(\eta_i\)
of valuations \(\beta_i\). Equation \eqref{eq-der-honda-dp10} shows that
\[
 \eta_i^{-1}L_i(\eta_1Z_1,\ldots,\eta_dZ_d)
\]
has integral coefficients and identity linear term. Its inverse
is integral as well. Returning to the original variables and
multiplying series gives
\[
 v_p([T^a]E(T)^b)\geq\beta\cdot b-\beta\cdot a.
\]
Add Legendre's identity
\[
 v_p(a!)=\sum_i\frac{a_i-s_p(a_i)}{p-1}
\]
to obtain \eqref{eq-der-honda-dp7}.

Finally write \(m=\sum_r m_rp^r\). Then
\begin{equation}
 c_jm-v_p(m!)
 =\sum_r m_r\left(\frac1{p-1}-\beta_jp^r\right).
 \label{eq-der-honda-dp16}
\end{equation}
For \(j<d\) the parenthesized coefficient is positive only at \(r=0\).
For \(j=d\) it is positive precisely at \(r=0,1\).
To check the transition for \(j<d\), use \(p^{j+1}<q-1\).
For \(j=d\), use \(pc_d=q/(q-1)>1\) at \(r=1\), and \(q>p+1\)
at \(r=2\). All higher coefficients are negative.
The maximum is thus achieved by setting all the indicated digits
equal to \(p-1\) and all other digits to zero. For that multi-index
\(b^*\),
\[
 c\cdot b^*
 =(p-1)\sum_{j<d}c_j+(p^2-1)c_d=p,\qquad
 v_p(b^*!)=p-1.
\]
This proves \eqref{eq-der-honda-dp8}.
\end{proof}

\begin{proof}[Second proof of the estimates and optimality in Theorem~\ref{thm-der-c}]
\emph{Integral operators and arbitrary coefficient rings.}
For any \(\mathbb Z_p\)-algebra \(R\), define
\[
 \Delta_bf(X)=[Y^b]f(H(X,Y)).
\]
These are integral continuous coefficient operators. In
characteristic zero, translation in logarithmic coordinates gives
\begin{equation}
 D^af(X)=\sum_{|b|\leq|a|}C_{a,b}\Delta_bf(X),\qquad
 C_{a,b}=a![T^a]E(T)^b.
 \label{eq-der-honda-dp17}
\end{equation}
The sum is finite since \(E(0)=0\). At the origin,
\begin{equation}
 C_{a,b}=D^aX^b(0)\in\mathbb Z_p.
 \label{eq-der-honda-dp18}
\end{equation}
Consequently \eqref{eq-der-honda-dp17} is an identity of integral coefficient
operators: it holds over \(\mathbb Q_p\), and hence on monomials
over \(\mathbb Z_p\) by torsion-freeness. Each output coefficient
depends on finitely many input coefficients, so it then holds
after every base change \(\mathbb Z_p\to R\).
In particular no rational substitution into \(R[[X]]\) is needed
when \(R\) has \(p\)-torsion.

By \eqref{eq-der-honda-dp6} and \eqref{eq-der-honda-dp8},
\begin{equation}
 v_p(C_{a,b})\geq c\cdot a-1.
 \label{eq-der-honda-dp19}
\end{equation}
Combining this with \eqref{eq-der-honda-dp18}, rounding valuations up to integers,
and using \eqref{eq-der-honda-dp17}, proves the simultaneous mixed bound
\eqref{eq-der-honda-mixed-affine} and hence the directional bound of Theorem~\ref{thm-der-c}.
The invariant derivations commute and preserve each ideal
\(p^uR[[X]]\). Successive applications of the directional bound of Theorem~\ref{thm-der-c}
give the bound obtained by summing the directional exponents.
Since \(\beta\cdot b\geq0\), \eqref{eq-der-honda-dp7} and
\eqref{eq-der-honda-dp17}--\eqref{eq-der-honda-dp18} give the mixed digit-sum bound of Theorem~\ref{thm-der-c}.
All these are coefficientwise ideal inclusions for arbitrary \(R\).

\emph{Indecomposables and the \(q^r\) witnesses.}
Retain the notation of Lemma~\ref{lem-der-honda-dp}. Modulo \(p\),
\(\mathcal D\) is the total-degree-completed algebra
\begin{equation}
 \mathbb F_p[z_{j,r}:1\leq j\leq d,\ r\geq0]/
                         (z_{j,r}^{\,p}).
 \label{eq-der-honda-dp20}
\end{equation}
All statements about its indecomposables may be made in a fixed
finite total-degree truncation and then passed to the limit.
Thus, if \(J\) is its positive-degree ideal, \(J/J^2\) below
means the completed quotient, or equivalently these compatible
finite-degree quotients. The \(z_{j,r}\) form a topological basis.
In each truncation we retain those of degree \(p^r\) below
the cutoff.

For \(e\geq0\) and \(u\) of positive degree in \(\mathcal D\) let
\[
 \Psi_e(u)=\frac{u^{p^e}}{p^{s_e}}.
\]
This is an integral divided-power operation, and
\(\Psi_e(z_{j,r})=z_{j,r+e}\). On \(J/J^2\) it is the
Frobenius-semilinear shift: the divided-power addition formula
makes its cross terms decomposable, and its value on a product
is decomposable. The operation is well defined modulo \(p\);
changing a lift by a multiple of \(p\) changes each divided-power
expansion term by a multiple of \(p\).

Equation \eqref{eq-der-honda-dp10} eliminates all but the first nonlinear
logarithmic term modulo \(p\). Thus
\[
 \overline{\widehat L}_j=Z_j+\Psi_{e_j}(Z_{s(j)}).
\]
Put \(U_j=\overline{\widehat E}_j\). On indecomposables,
\begin{equation}
 [U_j]+\Psi_{e_j}([U_{s(j)}])=[Z_j].
 \label{eq-der-honda-dp21}
\end{equation}
Iterating follows one predecessor cycle, with no choice of path.
A complete traversal uses \(d\) steps and increases the
\(p\)-power index by \(h\). Hence the coefficient of \(z_{i,hr}\)
in \([U_i]\) is
\begin{equation}
 (-1)^{dr}\in\mathbb F_p^\times.
 \label{eq-der-honda-dp22}
\end{equation}
No decomposable basis monomial in the single variable \(Z_i\)
has ordinary degree \(p^{hr}\), whose digit sum is one.
Therefore the coefficient of
\(Z_i^{q^r}/p^{v_p((q^r)!)}\) in \(\widehat E_i\)
is a \(p\)-adic unit. Undoing \eqref{eq-der-honda-dp14} and using
\eqref{eq-der-honda-dp18} proves the $q^r$ equality of Theorem~\ref{thm-der-c}.
This identifies a nonzero residue coefficient, so no cancellation
is left unresolved.

\emph{The common witness and the socle.}
For the maximizing multi-index \(b^*\) of \eqref{eq-der-honda-dp8},
\begin{equation}
 \frac{Z^{b^*}}{p^{v_p(b^*!)}}=
     \left(\prod_{j=1}^d z_{j,0}^{p-1}\right)z_{d,1}^{p-1}.
 \label{eq-der-honda-dp23}
\end{equation}
Its image under \(\widehat E\), reduced modulo \(p\), is
\begin{equation}
 \left(\prod_{j=1}^d U_j^{p-1}\right)\Psi_1(U_d)^{p-1}.
 \label{eq-der-honda-dp24}
\end{equation}
Fix the input direction \(i\). Set the other input variables to
zero and discard \(z_{i,r}\) for \(r\geq h\). This cannot affect
ordinary degree \(q-1\), and it leaves
\begin{equation}
 B_i=\mathbb F_p[z_0,\ldots,z_{h-1}]/(z_0^p,\ldots,z_{h-1}^p),
 \qquad z_r=z_{i,r}.
 \label{eq-der-honda-dp25}
\end{equation}
Its maximal ideal \(\mathfrak m=(z_0,\ldots,z_{h-1})\) satisfies
\begin{equation}
 \mathfrak m^{h(p-1)+1}=0,\qquad
 \mathfrak m^{h(p-1)}
   =\mathbb F_p\,z_0^{p-1}\cdots z_{h-1}^{p-1}.
 \label{eq-der-honda-dp26}
\end{equation}
The linear parts in \(\mathfrak m/\mathfrak m^2\) of
\begin{equation}
 U_1,\ldots,U_d,\Psi_1(U_d)
 \label{eq-der-honda-dp27}
\end{equation}
are, up to nonzero signs, the \(h\) distinct generators
\(z_0,\ldots,z_{h-1}\).
Indeed the shortest predecessor path from \(j\) to \(i\) has
exponent sum
\[
 k_{j,i}=
 \begin{cases}
 j-i,&j\geq i,\\
 h+j-i,&j<i.
 \end{cases}
\]
The \(d\) values \(k_{j,i}\) omit exactly \(h-i\).
Their coefficients in \(U_j\) are nonzero by the unique paths
in \eqref{eq-der-honda-dp21}; any further traversal has index at least \(h\).
Finally \(k_{d,i}+1=h-i\), so \(\Psi_1(U_d)\) supplies the
missing generator.

There are \(h\) factors in \eqref{eq-der-honda-dp27}, each raised to \(p-1\)
in \eqref{eq-der-honda-dp24}. Their product has minimum
\(\mathfrak m\)-adic degree \(h(p-1)\), exactly the socle degree.
Using one nonlinear term increases that degree and gives zero.
The only contribution to the socle is therefore the product
of the nonzero linear terms, which is a unit times
\(z_0^{p-1}\cdots z_{h-1}^{p-1}\).
This proves noncancellation for every prime, including \(2\).
As
\[
 z_0^{p-1}\cdots z_{h-1}^{p-1}
   =\frac{Z_i^{q-1}}{p^{v_p((q-1)!)}}\!,
 \qquad c\cdot b^*=p,\qquad v_p(b^*!)=p-1,
\]
undoing the normalization yields
\[
 v_p(D_i^{q-1}f_*(0))
   =c_i(q-1)-c\cdot b^*+v_p(b^*!)
   =c_i(q-1)-1.
\]
This is the common-witness equality of Theorem~\ref{thm-der-c}.

\emph{Optimality.}
If a larger directional slope and any fixed finite affine loss
gave a uniform estimate, the $q^r$ equality of Theorem~\ref{thm-der-c} with \(r\to\infty\)
would contradict it. If the loss with the exact slope were
\(\ell<1\), the common-witness equality of Theorem~\ref{thm-der-c} would contradict the required integer
valuation \(\lceil p^i-\ell\rceil\geq p^i\).
Finally
\[
 \sum_{i=1}^{h-1}c_i
 =\frac{p+\cdots+p^{h-1}}{q-1}
 =\frac{q-p}{(p-1)(q-1)}
 =\frac1{p-1}-\frac1{q-1},
\]
which proves the slope sum of Theorem~\ref{thm-der-c}.
\end{proof}

\subsection{The mixed estimate on the Honda dual}\label{subsec-der-honda-mixed-operators}
The Honda dual is the complementary-singleton cyclic type, whose codimension is one. Proposition~\ref{prop-der-mixed-codimension} therefore gives \eqref{eq-der-honda-mixed-affine} directly, after identifying its coordinates as in this section. Its fully mixed terminal monomial is precisely $f_*$. This proves the simultaneous assertion of Theorem~\ref{thm-der-c} with one loss, and explains it as the codimension case of the general cyclic theorem.

\subsection{Further dual consequences}
\begin{corollary}[The two cross-coordinate sequences at height three]\label{cor-der-dual-cross}
In Theorem~\ref{thm-der-c} with $h=3$, write $X=X_1$, $Y=X_2$ and $q=p^3$. For every $r\ge0$,
\[
 v_p(D_X^{pq^r}Y(0))=\frac{p^2(q^r-1)}{q-1},\qquad
 v_p(D_Y^{p^2q^r}X(0))=\frac{p(q^{r+1}-1)}{q-1}.
\]
In particular $D_X^pY(0)$ is a unit. These assertions include $p=2$.
\end{corollary}
\sourcecredit{The calculation is a specialization of the integral dual and derivative bounds of Theorem~\ref{thm-der-c}, using Zink and Lau for duality and Katz \cite[Corollary~1.8, p.~669]{Katz81} for the operator identity.}

\begin{proof}\leavevmode\phantomsection\label{cor-der-dual-cross:proof}\ignorespaces
In the reduction of the contracted inverse of Lemma~\ref{lem-der-cyclic-contraction}, a path from an input $i$ to an output $j$ of degree $n=p^{[j-i]_h}q^r$ is unique, including each additional full cycle. Its coefficient is a unit. Undoing contraction gives coefficient valuation $r_j-nr_i$, and multiplying by $n!$ gives derivative valuation $nc_i-c_j$. For $h=3$ the two paths have degrees $pq^r$ and $p^2q^r$, with $c_X=p/(q-1)$ and $c_Y=p^2/(q-1)$. Substitution gives both formulas.
\end{proof}

\begin{proposition}[The restricted operation on a general strict-module dual]\label{prop-der-dual-restricted}
Let $B$ be a complete mixed-characteristic discrete valuation ring with perfect residue field $k$, containing the integers $\mathcal O$ of the unramified extension of $\mathbb Q_p$ of degree $h\ge2$. Let $G/B$ be a one-dimensional strict formal $\mathcal O$-module with special-fiber height $h$, and put $H=G[p^\infty]^D$. Then $\operatorname{Lie}(H_k)$ has a basis $e_0,\ldots,e_{h-2}$ for which
\[
 e_i^{[p]}=e_{i+1}\quad(i<h-2),\qquad e_{h-2}^{[p]}=0.
\]
The kernel of the restricted operation has dimension one and its image dimension $h-2$. If $h>2$, the connected formal part of $H$ has a primitive integral invariant derivation $D$ and an integral coordinate $f$ with $D^pf(0)\in B^\times$.
\end{proposition}
\sourcecredit{The divisible-group framework is Tate's \cite[Section~2.2, Proposition~1, pp.~162--164; Section~2.3, Proposition~3, p.~166]{Tate67}; finite character averaging is as in \cite[p.~122]{Hochster2020}, and formal-group conventions are as in \cite[Section~7, pp.~71--74]{Strickland}. The restricted-operation chain is computed below.}

\begin{proof}\leavevmode\phantomsection\label{prop-der-dual-restricted:proof}\ignorespaces
Teichm\"uller averaging as in Proposition~\ref{prop-der-teich} gives an integral coordinate $x$ with $[\zeta](x)=\zeta x$ for every $\zeta^{p^h-1}=1$. The group law then satisfies $F(\zeta X,\zeta Y)=\zeta F(X,Y)$, so its nonzero monomials have total degree congruent to one modulo $q-1$, where $q=p^h$. In particular $F=X+Y+$ terms of degree at least $q$, integrally and after Frobenius twisting.

For the next calculation work over $k$. Relative Frobenius $F_G:G\to G^{(p)}$ and Verschiebung $V_G:G^{(p)}\to G$ compose in either order to multiplication by $p$; their kernel orders are $p$ and $p^{h-1}$. These facts and the duality of $F,V$ are Tate \cite[\S2.2, diagram (3), pp.~163--164; \S2.3, Proposition 3, p.~166]{Tate67}. Restrict $V_G$ to $G^{(p)}[p]$. Its image has order $p$ and lies in $G[F_G]$, so it is exactly $G[F_G]$. Exact finite Cartier duality \cite[\S1.2--1.3, pp.~159--160]{Tate67} gives
\[
 H[F_H]^D\simeq G[p]/G[F_G].
\]
Height $h$ implies $[p](x)=u(x)x^q$ with $u(0)\ne0$, so $G[p]=G[F_G^h]$ as subgroup schemes, by equality of their defining ideals. If $r=p^{h-1}$, relative Frobenius induces
\[
 G[p]/G[F_G]\simeq G^{(p)}[F^{h-1}].
\]
On coordinates this is $k[z]/(z^r)\hookrightarrow k[x]/(x^q)$, $z\mapsto x^p$. The target is free of rank $p$ with basis $1,x,\ldots,x^{p-1}$, proving faithful flatness and the asserted quotient. In $k[X,Y]/(X^r,Y^r)$ every surviving monomial has degree at most $2r-2<q$. The nonlinear part of the twisted group law vanishes. Hence
\begin{equation}\label{eq-der-dual-F-kernel}
 H[F_H]^D\simeq\alpha_{p^{h-1}}.
\end{equation}

Here all groups in the calculation are on the special fibre.
Put $P=H[F_H]$. Its distribution Hopf algebra is, by duality,
\[
 \operatorname{Dist}(P)=k[t]/(t^r),\qquad\Delta(t)=t\otimes1+1\otimes t.
\]
The Lie algebra is its primitive subspace: the augmentation Leibniz rule for a tangent functional is precisely the primitive-element identity in the dual Hopf algebra. This subspace has basis $t,t^p,\ldots,t^{p^{h-2}}$. Indeed these powers are primitive, while for any other exponent $1\le n<r$ a nonzero base-$p$ digit gives an interior binomial coefficient $\binom n{p^j}\not\equiv0\pmod p$. The resulting mixed tensor term survives; different total degrees cannot cancel it. Constants are not primitive.

The restricted operation is the $p$-th power in this algebra: convolution powers of a tangent functional correspond to powers of its invariant derivation. It shifts the displayed basis and kills its last member. Since $dF_H=0$, the inclusion $P\hookrightarrow H$ identifies their Lie algebras and their restricted operations. Perfectness of $k$ gives the stated image and kernel dimensions.

The connected formal group exists by Tate \cite[\S2.2, Proposition 1, p.~162 and (4), p.~164]{Tate67}; its tangent lattice is free of rank $h-1$, since dual dimensions sum to height by Proposition 3. For $h>2$, lift a tangent vector $v$ with $v^{[p]}\ne0$ to this lattice and let $D$ be its invariant derivation. The lift is primitive. Some integral coordinate $f$ has differential detecting $v^{[p]}$. Reduction commutes with $D$ and its iterates, so
\[
 \overline{D^pf(0)}=df_0(v^{[p]})\ne0.
\]
Thus $D^pf(0)$ is a unit. No assertion that the full $H$ is connected is needed for this last argument.
\end{proof}

\begin{corollary}[Integral maps and products]\label{cor-der-pullback}
Let $i:F\to\mathcal G$ be an integral homomorphism of formal groups over a $p$-torsion-free $\mathbb Z_{(p)}$-algebra $R$, where $F$ satisfies $(\mathrm H_h)$ of Chapter~1. Write $D_i$ for the invariant
derivation on $\mathcal G$ with tangent vector the image
under $di$ of the normalized tangent of $F$. Then
\[
(D_i^nf)(0)=D_F^n(i^*f)(0)\in p^{a_h(n)}R
\]
for every integral formal function $f$ on $\mathcal G$. For a product of such factors the exponents $a_{h_j}(n_j)$ add. For an infinite-height factor with $[p]\in pR[[t]]$, use $v_p(n!)$.
\end{corollary}
\sourcecredit{The pullback calculation uses the invariant-derivation and logarithmic conventions of Katz \cite[Corollary~1.8, p.~669]{Katz81} and Strickland \cite[Section~7, pp.~71--74]{Strickland}, together with the preceding bounds and their Bannai--Kobayashi comparison \cite[Propositions~3.3 and~3.5, pp.~529 and~531--532]{BK16}.}

\begin{proof}\leavevmode\phantomsection\label{cor-der-pullback:proof}\ignorespaces
A group homomorphism intertwines translations; differentiating and iterating gives the displayed equality. Pullback preserves integrality, so Theorem~\ref{thm-der-a} applies. For products apply its coefficientwise inclusions one variable at a time; each preserves all the preceding coefficient ideals. The last assertion is Remark~\ref{rem-der-endpoints}.
\end{proof}

\section{Alternative proofs by coordinates and mixed-radix carrying}
\label{cyclic:alternative-proofs}
We retain the integral group, logarithm and weights already constructed in
Proposition~\ref{prop-der-cyclic-group} and
Lemma~\ref{lem-der-cyclic-contraction}. There is a second route to the floor
bound: first prove the estimate on coordinates, extend it to monomials by
Leibniz's rule, and then translate it to every coefficient. The adjacent
translation identity also gives a direct carrying proof of the common
sharp witness. These arguments use the actual integral group supplied by the
display; they do not reconstruct the display equivalence or Cartier duality.

\subsection{Coordinate induction for the floor bound}
For a selected index \(i\in A\), put
\[
 \Lambda_i(n)=\sum_{\substack{v\geq1\\i+v\in A}}
                  \left\lfloor\frac n{p^v}\right\rfloor.
\]
Legendre's formula gives \(v_p(n!)=E_i(n)+\Lambda_i(n)\).
Both functions on the right are additive on base-\(p\) digits, and
\(\Lambda_i\) is superadditive under ordinary addition, because every
function \(n\mapsto\lfloor n/p^v\rfloor\) is superadditive.

Let \(E=L^{-1}\) be the exponential. Weighted contraction gives
\[
 v_p([t^{\boldsymbol n}]E_j(t))
       \geq r_j-\sum_{a\in A}r_an_a,
 \qquad 0<r_a<\frac1{p-1}.
\]
For \(N=p^s\), the weight recurrence gives
\(\Lambda_i(N)=Nr_i-r_{i+s}\), with indices read modulo \(h\).
Since
\((D_i^NX_j)(0)=N![t_i^N]E_j(t)\), it follows that
\[
 v_p((D_i^NX_j)(0))
 \geq E_i(N)+r_j-r_{i+s}>E_i(N)-1.
\]
The valuation on \(R=W(k)\) is integral. Thus the coordinate value is
divisible by \(p^{E_i(N)}\), including at \(p=2\).

We induct on \(s\) to prove that
\(p^{-E_i(p^s)}D_i^{p^s}\) is an integral finite differential operator in
the Hasse differential basis. At \(s=0\), this is the integral invariant
derivation itself. Assume all earlier powers have been treated. Base-\(p\)
digits then give the claimed divisibility for every exponent less than
\(N=p^s\). In the Leibniz expansion at the origin of a coordinate monomial
of degree at least two, a nonzero term distributes \(N\) among its factors
as positive integers \(n_1+\cdots+n_d=N\). Every \(n_b\) is less than \(N\),
so the term has valuation at least
\[
 \begin{split}
 v_p(N!)-\sum_bv_p(n_b!)+\sum_b E_i(n_b)
 &=v_p(N!)-\sum_b\Lambda_i(n_b)\\
 &\geq v_p(N!)-\Lambda_i(N)=E_i(N).
 \end{split}
\]
The constant monomial is killed, and a monomial of degree greater than \(N\)
is killed at the origin. Together with the coordinate calculation, this
proves that the finite distribution \(\varepsilon D_i^N\) is divisible by
\(p^{E_i(N)}\) on every integral series.

Apply that distribution in the second variable to \(f(G(X,Y))\), where
\(G\) is the integral group law. Translation invariance identifies the
result with \(D_i^Nf(X)\). Coefficient extraction in \(Y\) is integral, so
the divided operator has integral Hasse coefficients. This completes the
induction. Multiplying the resulting prime-power operators according to
the base-\(p\) expansion proves
\[
 D_i^nf\in p^{E_i(n)}R[[X]].
\]
The argument proves an identity of integral finite differential operators,
so this ideal-membership statement survives every \(R\)-algebra base change.
It does not require division by \(p\) after base change.

\subsection{Adjacent translation and the terminal factorial identity}
For a multi-index \(\boldsymbol a\), define
\[
 H_{\boldsymbol a}f(X)=[Y^{\boldsymbol a}]f(G(X,Y)).
\]
These are integral finite Hasse differential operators. They commute with
one another and with the invariant derivations, by commutativity and
associativity of \(G\). For a selected index \(i\), let \(j\) be its
successor, let \(g_i\) be the positive gap, and put \(N_i=p^{g_i}\).
Every nonlinear term of the logarithm belongs to the ideal
\((X_i^{N_i}:i\in A)\). Work over \(K\) in this congruence.
The inverse satisfies the same congruence to the identity. Indeed, substitution of a series congruent to \(X_i\) modulo
that ideal preserves each generator \(X_i^{N_i}\); coefficientwise formal
inversion therefore preserves the congruence. Hence for a terminal tuple
\(0\leq a_i<N_i\), coefficient extraction in logarithmic coordinates gives
the exact identity
\[
 D^{\boldsymbol a}=\boldsymbol a!H_{\boldsymbol a}.
\]

Write \(U_{i,g_i}\) for the unit product of the full Witt ghost components
along the gap, as in the logarithm formula. On the \(i\)-axis, through degree
\(N_i\), the exponential is
\[
 E(te_i)=te_i-\frac{U_{i,g_i}}p t^{N_i}e_j+O(t^{N_i+1}).
\]
Consequently
\[
 D_i^{N_i}=N_i!H_{N_ie_i}-\frac{N_i!}{p}U_{i,g_i}D_j
          =p^{b_i}(\alpha_iD_j+pT_i),
\]
where
\[
 b_i=\frac{N_i-p}{p-1},\quad
 \lambda_i=\frac{N_i!}{p^{b_i+1}}\in R^\times,\quad
 \alpha_i=-\lambda_iU_{i,g_i},\quad T_i=\lambda_iH_{N_ie_i}.
\]
Thus \(\alpha_i\) is a unit and \(T_i\) is an integral commuting Hasse
operator. To see the distinction, put
\(v_{ji}(X)=[Y_i]G_j(X,Y)\). Taylor expansion over \(K\)
gives the symbol of order \(N_i\) of \(H_{N_ie_i}\) in ordinary
partial derivatives as
\[
  \frac{1}{N_i!}\left(\sum_j v_{ji}(X)\xi_j\right)^{N_i}.
\]
Indeed each of the \(N_i\) increments must contribute
exactly its linear term in \(Y_i\). At the origin this is
\(\xi_i^{N_i}/N_i!\). Such denominators disappear in the
Hasse basis, since the coefficient of a Hasse derivative
of index \(b\) is the integral series
\([Y_i^{N_i}](G(X,Y)-X)^b\). Thus the operator identities
hold after arbitrary base change.

\subsection{Weight-preserving branches and the common witness}
The slope recurrence gives \(N_ic_i=b_i+c_j\). Repeatedly replace a factor
\(D_i^{N_i}\) by the adjacent identity until all remaining exponents are
terminal. The total number of remaining \(D\)-factors decreases at each
replacement, so every branch terminates. A terminal summand has the form
\[
 p^v u\,T_{i_1}\cdots T_{i_s}D^{\boldsymbol a},
 \qquad u\in R^\times,\qquad 0\leq a_i<N_i.
\]
Give a summand weight \(v+\sum_i c_i a_i\), ignoring its \(T\)-factors.
Choosing \(\alpha_iD_j\) preserves weight. Choosing \(pT_i\) increases it
by \(1-c_j>0\). Starting from \(D^{\boldsymbol n}\), every terminal
summand therefore has weight at least \(W=\sum_i c_in_i\).
Lemma~\ref{lem-der-terminal-loss} and the terminal factorial identity give
its integral divisibility at least
\[
 v+v_p(\boldsymbol a!)\geq
 v+\sum_i c_ia_i-\ell\geq W-\ell.
\]
This proves the single-loss mixed bound again.

For its sharpness, put \(f_A=\prod_{a\in A}X_a^{N_a-1}\).
The terminal factorial identity gives
\[
 \left(\prod_aD_a^{N_a-1}\right)f_A(0)=\prod_a(N_a-1)!.
\]
The terminal equality case makes its valuation
\(\sum_a c_a(N_a-1)-\ell\), so the mixed loss is attained.

Fix now one selected direction \(i\). Reduce \(D_i^{q-1}\) in successor
order. There is exactly one branch that always selects the
\(\alpha D_j\) term. Its exponents undergo the ordinary carrying algorithm
with radices \(N_a\), whose product is \(p^{\sum_a g_a}=q\). The expansion
of \(q-1\) in those radices has every digit \(N_a-1\), so its terminal
tuple is precisely \((N_a-1)_{a\in A}\). If its coefficient has valuation
\(B\), preservation of weight yields
\[
 B+\sum_a c_a(N_a-1)=c_i(q-1).
\]
After evaluation on \(f_A\), this branch has valuation
\[
 B+\sum_a v_p((N_a-1)!)=c_i(q-1)-\ell=E_i(q-1).
\]
Every other branch has at least one \(T\)-choice. Its weight is strictly
larger than the initial weight, and the same terminal estimate gives a
valuation strictly larger than this integer, hence at least one larger.
Those branches cannot cancel the first branch's leading unit. Therefore
\[
 v_p((D_i^{q-1}f_A)(0))=c_i(q-1)-\ell
 \qquad(i\in A).
\]
One function is thus a sharp witness for every selected direction. This
carrying proof is distinct from identifying the reduced full-cycle operator
by its Teichm\"uller character.

\chapter{Deformations of classical Igusa surfaces}
\label{igusa:chapter}

We use Serre--Tate deformation theory, Cartier duality, Kummer descent,
and finite quotient descent.

The torsion part of a relative Picard scheme and its reduced neutral
fibers answer different questions.  We prove that the former is flat
throughout the marked deformation space of a classical Igusa surface.
We then exhibit both an infinitesimal obstruction to lifting the
reduced Picard variety and a mixed characteristic obstruction to
assembling those varieties into an abelian subscheme.  The same
description of the covering abelian surface gives the complete local
deformation rings.  The last section says exactly which deformations
have a canonical abelian subscheme, and shows that the deformations of
these surfaces are obstructed.

\section{Statements and methods}
\label{igusa:statements}

Let \(k\) be an algebraically closed field of characteristic two, and
write \(W=W(k)\).  We consider Artinian local \(W\)-algebras \(R\) with
residue field identified with \(k\).  Let \(E_0\) be an elliptic curve
over \(k\), let \(F_0\) be ordinary, and choose
\(0\ne P\in F_0[2](k)\).  We set
\[
 A_0=E_0\times F_0,\qquad
 \tau_0(e,f)=(-e,f+P),\qquad
 X_0=A_0/\langle\tau_0\rangle .
\]
For Igusa's example \cite{ib:igusa55} we use the accounts of
Mehta and Srinivas \cite[p.~191]{picard:MS} and Kass
\cite[Theorem~4.3, p.~6]{comp:kass}, who take two copies of
an ordinary curve, and Chai \cite[\S1.1]{ib:chai-first},
who allows the curves to differ.
A deformation is marked by an identification of its special fiber
with this \(X_0\).  We do not include an origin on its double cover in
the unpointed deformation problem.  We use \(\Pic^\tau\) for the
relative fppf Picard sheaf whose geometric fibers consist of the
classes with torsion N\'eron--Severi class.  A superscript denoting
fixed points always means the entire scheme theoretic kernel.

\begin{theorem}[Flat torsion Picard scheme]
\label{igusa:flat-picard}

Let \(X/R\) be a marked smooth proper deformation of \(X_0\).
Its marked étale double cover lifts uniquely to \(A\to X\).
After choosing an origin on \(A\) lifting that of \(A_0\), write its
involution as
\[
 \tau=t_c\sigma,\qquad \sigma^2=1,\qquad (1+\sigma)c=0 .
\]
There is a unique elliptic subgroup \(F\subset A\) lifting \(F_0\) on
which \(\sigma\) acts identically.  The quotient \(E=A/F\) is elliptic
and \(\sigma\) induces \(-1\) on it.  There are exact sequences of
fppf sheaves
\[
 0\longrightarrow E^\vee[2]\longrightarrow
 (A^\vee)^\sigma\longrightarrow F^\vee\longrightarrow0,
 \qquad
 0\longrightarrow\mu_2\longrightarrow
 \Pic^\tau_{X/R}\longrightarrow(A^\vee)^\sigma
 \longrightarrow0 .
\]
The resulting morphism
\(\Pic^\tau_{X/R}\to F^\vee\) is finite locally free of rank eight.
In particular \(\Pic^\tau_{X/R}\) is a flat group scheme over \(R\).
This holds for ordinary and supersingular \(E_0\).
\end{theorem}
\sourcecredit{The proof combines Serre--Tate deformation theory \cite[Theorem~1.2.1, pp.~143--146]{picard:Katz}, pointed abelian structure \cite[Proposition~4.3 and Corollaries~4.4--4.6, pp.~13--14]{picard:LaurentSchroer}, and the finite descent and duality inputs identified in Lemmas~\ref{igusa:dual-fixed} and~\ref{igusa:picard-descent}. That \(\Pic^\tau_{X/R}\) is flat also follows from a criterion of Ekedahl, Hyland and Shepherd-Barron: for a smooth proper family the Picard scheme is flat when \(h^2(\OO)=h^1(\OO)-b_1/2\) on every geometric fiber \cite[Proposition~4.2, pp.~31--32]{picard:EHSB}, \cite[Proposition~2.3(iii), pp.~9--10]{picard:LaurentSchroer}; here \(h^1(\OO)=2\), \(h^2(\OO)=1\) and \(b_1=2\). What the theorem adds is the structure: the fixed elliptic subgroup, the two exact sequences and the rank eight.}

\begin{theorem}[Complete local hulls]
\label{igusa:hulls}

The marked unpointed deformation functor of \(X_0\) has a miniversal
hull
\[
 \begin{cases}
 W[[t,s,u,v]]/(s^2+2s),&E_0\ \text{ordinary},\\[2pt]
 W[[t,s,u,v]]/(s^4-ts^2-2s),&E_0\ \text{supersingular}.
 \end{cases}
\]
In each case a smooth projective family on the entire spectrum of
the displayed complete ring induces the hull.  The assertion is
miniversality of the unpointed problem; it does not assert that this
functor is represented by its hull.
\end{theorem}
\sourcecredit{Katz's deformation coordinates \cite[Theorems~1.2.1 and~2.1, pp.~143 and~148--149]{picard:Katz} and the Weierstrass charts \cite[Tags~072S--072T]{picard:Stacks} are the inputs. The equations, the passage to the unpointed functor and the projective family are proved in Section~\ref{igusa:hull-section}.  For the deformations with \(s=0\) the hull is that of Partsch \cite[Theorem~4.4 and Proposition~6.2]{picard:Partsch}, who also algebraizes their versal family \cite[Proposition~6.8]{picard:Partsch}; see Remark~\ref{igusa:partsch-count}.}

\begin{theorem}[An infinitesimal Albanese obstruction]
\label{igusa:infinitesimal-obstruction}

Put \(k=\overline{\mathbf F}_2\), \(R=k[\epsilon]/(\epsilon^2)\),
and take labeled copies
\[
 E_0=F_0:\ y^2+xy=x^3+1,\qquad P=(0,1).
\]
There is a smooth projective deformation \(X/R\) of \(X_0\) with
flat \(\Pic^\tau_{X/R}\) such that no homomorphism from an abelian
\(R\)-scheme to \(\Pic^\tau_{X/R}\) lifts the canonical inclusion
\[
 (\Pic^0_{X_0/k})_{\mathrm{red}}\longrightarrow\Pic^\tau_{X_0/k},
\]
where the source on the special fiber is identified with
\((\Pic^0_{X_0/k})_{\mathrm{red}}\).
The Albanese fibration \(X_0\to F_0/\langle P\rangle\) does not
lift to a morphism from \(X\) to a smooth proper curve over \(R\).
\end{theorem}
\sourcecredit{Grothendieck states, without proof, that the canonical abelian subscheme of the Picard scheme does not exist for the first-order modular deformation of the Igusa surface \cite[Remarques~3.4, p.~238]{picard:FGA}. The theorem gives such a deformation with a proof, and shows that its torsion Picard scheme is nevertheless flat. The off-diagonal deformation uses Katz's lifting criterion \cite[Theorem~2.1, pp.~148--149]{picard:Katz}. Theorem~\ref{igusa:criterion} determines all deformations for which the obstruction occurs.}

\begin{theorem}[Failure of a relative reduced Picard variety]
\label{igusa:trait-obstruction}

For every algebraically closed field \(k\) of characteristic two
there is a smooth projective family \(\mathcal X/W(k)\) with
ordinary classical Igusa special fiber and flat
\(\Pic^\tau_{\mathcal X/W(k)}\), but with no abelian subscheme
whose geometric fibers are the reduced neutral Picard varieties.
There is an elliptic scheme \(F/W(k)\) and a morphism
\(f:F\to\mathcal X\) for which restriction to these Picard varieties
has degree four on the geometric generic fiber and degree two on
the special fiber.
\end{theorem}
\sourcecredit{Grothendieck asks whether the canonical abelian subscheme exists over a discrete valuation ring \cite[Remarques~3.4, pp.~238--239]{picard:FGA}. Raynaud answered the question for proper flat schemes over complete mixed-characteristic discrete valuation rings with algebraically closed residue field. The subscheme exists when the absolute ramification index satisfies \(e<p-1\) and the special fiber is normal, and for every \(p\) and every \(e\ge p-1\) there is a smooth proper scheme for which it does not exist \cite[Th\'eor\`eme~4.1.3, Remarque~4.1.4 and \S4.3, pp.~133--135 and 139--142]{degree:Raynaud}. So the theorem is not the first negative example. It gives one over \(W(k)\), where \(e=1=p-1\), by a surface with explicit equations whose torsion Picard scheme is flat. Katz's deformation theory \cite[Theorem~2.1, pp.~148--149]{picard:Katz}, Picard descent \cite[Theorem~2.1, p.~205; Remark~2.14, p.~209]{picard:Jensen}, and abelian duality \cite[Chapter~VII, pp.~98--112]{picard:AbelianVarieties} supply components of the explicit family and degree comparison below.}

We prove these statements in the following order.
\begin{enumerate}
\item We lift the double cover and retain the affine relation
      \((1+\sigma)c=0\).
\item We use that relation on the integral two-divisible group to
      construct the fixed elliptic subgroup.
\item We compute the dual fixed group and descend invariant line
      bundles.  These two steps work over an arbitrary base once
      the abelian extension is given.
\item We describe the covering surface as a quotient by a graph of
      two-torsion, then calculate the hull and its projective family.
\item We apply the homomorphism criterion in ordinary Serre--Tate
      coordinates and the constancy of the degree of an isogeny to
      obtain the two obstructions.
\end{enumerate}

\subsection{Sources and the precise use of the methods}
\label{igusa:methods}

The deformation equivalence and rigidity statements are the
Serre--Tate theorem, in Katz's formulation
\cite[Lemmas 1.1.1--1.1.3, Theorem 1.2.1 and Remark 1.3,
pp.~141--146]{picard:Katz}.
For ordinary abelian varieties we use the bilinear coordinates and
homomorphism criterion of
\cite[Theorem 2.1 and its proof, pp.~148--158]{picard:Katz}.
Katz's account gives the credits to Serre and Tate and the proof
through Drinfeld's lifting argument.  We use rigidity for abelian
schemes and two-divisible groups, not for arbitrary finite group
schemes.

The passage from a pointed smooth proper deformation of an abelian
variety to an abelian scheme is Laurent--Schr\"oer's
\cite[Proposition 4.3 and Corollaries 4.4--4.6]{picard:LaurentSchroer}.
The invariance of the small étale site under nilpotent thickening
is \cite[Tag 04DZ]{picard:Stacks}.  Thus projectivity is not an
unspoken hypothesis on the deformation \(X/R\).

We use duality as developed in Grothendieck's
\cite[Expos\'e VIII, \S\S3.1--3.2 and Proposition 3.3.1,
pp.~254--258]{picard:SGA7} and
\cite[Chapter VII, Propositions 7.2, 7.4 and 7.34,
pp.~98--112]{picard:AbelianVarieties}.
The exact dual sequence is explicitly proved in
Achter--Casalaina-Martin
\cite[Lemma 1.3, pp.~6--7]{picard:ACM}.
Their standing base convention is locally noetherian.  We give
the fiberwise argument extending the needed assertion to any base
in Lemma~\ref{igusa:dual-fixed}.

Our line bundle descent uses the same character group mechanism as
Jensen's
\cite[Theorem 2.1, Example 2.2, Lemmas 2.11--2.12 and
Remark 2.14, pp.~205--209]{picard:Jensen},
together with fppf Kummer theory
\cite[Tag 03PK, Lemmas 59.28.1 and 59.28.3]{picard:Stacks}.
Jensen's relative remark retains its hypotheses; we prove the
specific relative sequence needed here. The free finite group
actions give torsors over algebraic spaces
\cite[Tag 06PH]{picard:Stacks}. With projectivity, as for the products
of elliptic curves, the quotients are schemes
\cite[Tag 07S7]{picard:Stacks}.

Except for the canonical multiples recalled below, the statements
combine these published results with the constructions and calculations
given here.  The sources cited do not prove the whole
combination in the form stated.  In particular, a description of
the Picard scheme over a field is not a proof of its relative
flatness, and a calculation in ordinary coordinates alone does not
treat the supersingular case.

\section{The double cover and its fixed elliptic subgroup}
\label{igusa:cover-section}

\begin{lemma}[Lifting the affine involution]
\label{igusa:cover}

For a marked smooth proper deformation \(X/R\) of \(X_0\), the
cover \(A_0\to X_0\) lifts uniquely as a marked finite étale double
cover \(A\to X\).  An origin on \(A\) lifting that on \(A_0\)
gives \(A\) a unique abelian scheme structure.  Its deck involution
has a unique expression
\[
 \tau=t_c\sigma,\qquad
 \sigma^2=1,\qquad (1+\sigma)c=0,\qquad
 \sigma_k=(-1,1),\qquad c_k=(0,P).
\]
Conversely such an affine involution, free on \(A\), has a smooth
proper quotient deforming \(X_0\).
\end{lemma}
\sourcecredit{The cover-lifting input is topological invariance of the small étale site \cite[Tag~04DZ]{picard:Stacks}; pointed abelian structure is supplied by \cite[Proposition~4.3 and Corollaries~4.4--4.6, pp.~13--14]{picard:LaurentSchroer}. The affine decomposition and descent are given in the proof.}

\begin{proof}\leavevmode\phantomsection\label{igusa:cover:proof}\ignorespaces
We apply topological invariance of the étale site to the
nilpotent immersion of the special fiber.  It lifts the cover, its
action, and its marking.  The covering scheme is smooth and proper
over \(R\).  Smoothness lifts its origin, and the pointed
deformation result recalled in \S\ref{igusa:methods} supplies the
abelian group law.  Put \(c=\tau(0)\).  Then
\(\sigma=t_{-c}\tau\) fixes the origin and is a group
automorphism.  Evaluating \(\tau^2=1\) at the origin gives
\((1+\sigma)c=0\), after which the linear part gives
\(\sigma^2=1\).

For the converse the free constant group of order two has its
fppf quotient, and the cover of that quotient is finite étale.
Properness and smoothness descend.  In this Artinian situation
projectivity can also be obtained after the constructions below;
it is not required for the stated converse.  In particular, the
affine relation has not been replaced by the stronger pair of
conditions \(2c=0\) and \(\sigma(c)=c\).
\end{proof}

\begin{remark}[Canonical multiples, after Katz]
\label{igusa:canonical-multiples}
For an abelian scheme \(B/R\), a sufficiently large power of two
annihilates \(\ker(B(R)\to B(k))\).  Consequently, if \(x\in B(k)\)
and \(\widetilde x\) is a lift, the point
\([2^N]\widetilde x\) is independent of that lift once \(N\) is
large enough.  These canonical multiples commute with
homomorphisms and with changes of Artinian base, after choosing
an exponent large enough for the bases being compared.
\end{remark}
\sourcecredit{Katz gives the annihilation and canonical-multiple construction with its functoriality \cite[Lemmas~1.1.1--1.1.3 and Remark~1.3, pp.~141--146]{picard:Katz}. This remark presents the stated Artinian specialization.}

\begin{proof}\leavevmode\phantomsection\label{igusa:canonical-multiples:proof}\ignorespaces
Filter the nilpotent maximal ideal by its powers.  The successive
kernels in the formal group are subquotients of additive
\(k\)-vector groups, each killed by two.  A sufficiently large
power of two kills their finite extension.  The difference of two
lifts is in this kernel.  The two functorialities follow by applying
the same multiplication to compatible lifts.  This is the
Artinian specialization of Katz's Lemmas 1.1.1--1.1.3 and
Remark 1.3 \cite[pp.~141--146]{picard:Katz}; no exponent uniform
over all Artinian rings is asserted.
\end{proof}

\begin{proposition}[The fixed elliptic subgroup]
\label{igusa:fixed-elliptic}

For the affine data of Lemma~\ref{igusa:cover} there is a unique
elliptic subgroup \(F\subset A\), lifting \(F_0\), on which
\(\sigma\) is the identity.  The quotient is an elliptic scheme
\(E\) lifting \(E_0\), and
\[
 0\longrightarrow F\longrightarrow A\longrightarrow E
 \longrightarrow0,\qquad \sigma_F=1,\quad \sigma_E=-1.
\]
\end{proposition}
\sourcecredit{Katz's Serre--Tate equivalence and ordinary lifting criterion \cite[Theorems~1.2.1 and~2.1, pp.~143 and~148--149]{picard:Katz}, with pointed abelian structure \cite[Proposition~4.3, p.~13]{picard:LaurentSchroer}, supply the inputs. The norm constraint and divisible subgroup are constructed here.}

The idea is to find \(F\) on the two-divisible group
\(G=A[2^\infty]\) and to return to \(A\) by the theorem of Serre and
Tate.  The multiplicative part \(M\) of \(F_0[2^\infty]\) lifts to \(G\)
without choice.  What has to be shown is that the \'etale part \(T\) of
\(F_0[2^\infty]\) lifts to a subgroup of \(G/M\) fixed by \(\sigma\),
that is, that the projection \(\pi\) of \(G/M\) onto \(T\) has a section
\(j\).  The norm \(1+\sigma\) factors through \(\pi\) as \(\delta\pi\),
and \(\delta=j\circ[2]\) for such a section \(j\) as soon as \(\delta\)
vanishes on \(T[2]\).  That vanishing is the relation
\((1+\sigma)c=0\), because the image of \(c\) generates \(T[2]\).

\begin{proof}[Proof by a splitting of two-divisible groups]\leavevmode\phantomsection\label{igusa:fixed-elliptic:proof}\ignorespaces
Set \(G=A[2^\infty]\).  The étale quotient of a two-divisible
group lifts uniquely over our strictly henselian Artinian base.
Dualizing the factor of the étale quotient of \(G^\vee\)
coming from \(F_0^\vee\), we obtain
\[
 M\simeq\mu_{2^\infty}\subset G.
\]
This uses the specified \(F_0\) factor even when \(E_0\) is
ordinary.  The subgroup is preserved by \(\sigma\), which acts
identically on it by rigidity.

In \(\overline G=G/M\), take the étale quotient corresponding
to the \(F_0\) factor.  We obtain
\[
 0\longrightarrow H\longrightarrow\overline G
 \xrightarrow{\pi}T\longrightarrow0,\qquad
 T=(\mathbb Q_2/\mathbb Z_2)_R .
\]
Here \(H\) deforms \(E_0[2^\infty]\).  Rigidity identifies the
actions of \(\sigma\) on \(H\) and \(T\) with \(-1\) and \(1\).
Therefore
\[
 1+\sigma=\delta\pi,\qquad
 \delta:T\longrightarrow\overline G,\qquad
 \pi\delta=[2].
\]
The point \(c\) is in \(G(R)\): its double reduces to zero,
and Remark~\ref{igusa:canonical-multiples} kills a further
power of two.  Its image \(\overline c\) in \(\overline G\)
projects to the nonzero element of \(T[2]\).  The affine relation
gives
\[
 \delta(1/2)=(1+\sigma)\overline c=0.
\]
Since \(T[2]\) is constant of order two, \(\delta\) kills this
whole subgroup sheaf.  It consequently factors uniquely through
the quotient \([2]:T\to T\):
\[
 \delta=j[2],\qquad \pi j=1,\qquad \sigma j=j .
\]
The last two equalities follow after composing with the fppf
surjection \([2]\).  The special fiber of \(j\) is the given
inclusion of \(T\), for the same reason.

Let \(G_F\) be the inverse image of \(j(T)\) in \(G\).  It is a
two-divisible group in an exact sequence
\[
 0\longrightarrow M\longrightarrow G_F\longrightarrow T
 \longrightarrow0,
\]
and it deforms \(F_0[2^\infty]\).  We have \(G/G_F=H\).
Rigidity gives \(\sigma|_{G_F}=1\).
Serre--Tate full faithfulness and effectivity now yield elliptic
schemes and homomorphisms
\[
 F\xrightarrow{i}A\xrightarrow{q}E
\]
lifting the special inclusion and projection.  The kernel of
\(i\) is finite: it is proper and its only geometric fiber is
zero-dimensional.  Its augmented finite algebra has special fiber
\(k\); Nakayama's lemma applied to the augmentation kernel makes
it \(R\).  Thus \(i\) is a proper monomorphism and hence a closed
immersion.  The morphism \(q\) is smooth and surjective by the
fiberwise criterion, and its kernel is \(F\).  The assertions
about \(\sigma\) follow from the corresponding assertions on
the two-divisible groups.

If \(F'\) is another fixed elliptic subgroup lifting \(F_0\), its
multiplicative part is the same \(M\), and \(F'[2^\infty]/M\)
gives another section of \(\pi\) lifting the given special
section.  The difference of the two sections is a homomorphism
of two-divisible groups which vanishes on the special fiber.
Rigidity makes it zero.  Serre--Tate full faithfulness then
identifies \(F'\) and its inclusion with \(F\) and its inclusion.
\end{proof}

\subsection{A second construction by canonical division points}
\label{igusa:second-fixed-proof}

We give a second proof, because it makes the constraint imposed
by the affine translation visible in ordinary coordinates and
gives a different construction in the supersingular case.
Choose compatible points \(P_n\in F_0[2^n](k)\) with
\(P_1=P\) and \(2P_{n+1}=P_n\).

Suppose first that \(E_0\) is ordinary.  Write the Serre--Tate
matrix of \(A\) as \((q_{ij})\), with rows indexed by the
étale Tate modules of \(E_0,F_0\), and columns by those of
their duals.  The endomorphism \((-1,1)\) lifts exactly when
\[
 q_{12}^{\,2}=q_{21}^{\,2}=1 .
\]
On the formal group its action is
\((z_1,z_2)\mapsto(z_1^{-1},z_2)\).
The canonical point
\(c_0=[2^N]\widetilde P_{N+1}\) is fixed by \(\sigma\),
and the canonical-division-point description of the ordinary
extension gives
\[
 2c_0=(q_{21},q_{22}).
\]
This is Katz's pushout construction in
\cite[proof of Theorem 2.1, pp.~150--152]{picard:Katz},
with the row and column convention just stated.
Write \(c=c_0+z\), where \(z\) is formal.  The norm relation
becomes
\[
 q_{21}=1,\qquad q_{22}z_2^2=1.
\]
The first equality is exactly the homomorphism criterion lifting
the inclusion of \(F_0\) and the projection onto \(E_0\).
Their Serre--Tate parameters are \(q_{22}\) and \(q_{11}\).
The lifted projection is smooth and has elliptic kernel.  Its
inclusion is the required \(F\), and rigidity proves uniqueness.

Now suppose that \(E_0\) is supersingular.  Write \(D=G^0\),
let \(M\subset D\) be its multiplicative part coming from \(F_0\),
and write \(T=G/D=(\mathbb Q_2/\mathbb Z_2)_R\).
Then \(D/M\) deforms \(E_0[2^\infty]\), and the actions of
\(\sigma\) on \(M,D/M,T\) are \(1,-1,1\).
Canonical multiples define a homomorphism of constant fppf sheaves
\[
 j:\mathbb Z[1/2]\longrightarrow G,\qquad
 j(2^{-r})=[2^N]\widetilde P_{N+r}.
\]
For each \(r\) the value is independent of a sufficiently large
\(N\) and of the lift; the identities between the \(P_n\) give
compatibility.  Put \(\kappa=j(1)\) and \(c_0=j(1/2)\).
These points are fixed by \(\sigma\), and \(2c_0=\kappa\).
Since \(c-c_0\in D(R)\),
\[
 \kappa=-(1+\sigma)(c-c_0)\in M(R).
\]
The last inclusion follows because \(1+\sigma\) vanishes on
\(D/M\).  As fppf sheaves,
\[
 G=(D\oplus\mathbb Z[1/2])/
       \{(-n\kappa,n):n\in\mathbb Z\}.
\]
Indeed the map sends \((d,a)\) to \(d+j(a)\); its quotient on
\(G/D\) is the usual map
\(\mathbb Z[1/2]\to\mathbb Q_2/\mathbb Z_2\), so its kernel
is exactly the displayed relation.  The subgroup
\[
 G_F=(M\oplus\mathbb Z[1/2])/
       \{(-n\kappa,n):n\in\mathbb Z\}
\]
has quotient \(G/G_F=D/M\).
At level \(2^n\) it is an extension of the constant group
\(\mathbb Z/2^n\) by \(\mu_{2^n}\); surjectivity onto the
constant factor follows fppf locally from divisibility of \(M\).
It is finite locally free of rank \(2^{2n}\) at this level,
and the levels form an ordinary two-divisible group.
Serre--Tate theory therefore constructs \(F\) and \(E\) as
before.  A second fixed elliptic subgroup contains \(M\) and
all the canonical division points, and hence contains \(G_F\)
on its two-divisible group.  Equality at each finite level and
full faithfulness give uniqueness.

\section{Duality and descent of line bundles}
\label{igusa:duality-section}

\begin{lemma}[The full dual fixed group]
\label{igusa:dual-fixed}

Let \(S\) be any scheme and let
\[
 0\longrightarrow F\longrightarrow A\longrightarrow E
 \longrightarrow0
\]
be an exact sequence of abelian schemes, with \(E,F\) elliptic.
Suppose that an involution \(\sigma\) acts as \(1\) on \(F\)
and as \(-1\) on \(E\).  Then
\[
 0\longrightarrow E^\vee[2]\longrightarrow
 \ker(1-\sigma^\vee:A^\vee\to A^\vee)
 \longrightarrow F^\vee\longrightarrow0
\]
is fppf exact.  The last map is an \(E^\vee[2]\)-torsor and is
finite locally free of rank four.
\end{lemma}
\sourcecredit{Relative Cartier duality is used in Grothendieck's form \cite[Exposé~VIII, Proposition~3.3.1, pp.~254--258]{picard:SGA7}; abelian duality is described in \cite[Chapter~VII, pp.~98--112]{picard:AbelianVarieties} and \cite[Lemma~1.3, pp.~6--7]{picard:ACM}. The involution calculation and arbitrary-base argument are given below.}

\begin{proof}\leavevmode\phantomsection\label{igusa:dual-fixed:proof}\ignorespaces
We first justify the exact dual sequence over this \(S\).
Formation of abelian duals and of the dual morphisms commutes
with base change.  On every geometric fiber duality gives the
exact sequence
\(0\to E_s^\vee\to A_s^\vee\to F_s^\vee\to0\).
The fiber morphisms of \(f:A^\vee\to F^\vee\) are smooth and
surjective.  The source is flat and locally of finite presentation
over \(S\), and the target is locally of finite type over \(S\).
The fiberwise flatness criterion
\cite[Tag 039E]{picard:Stacks} makes \(f\) flat.  It is locally
of finite presentation, so its smooth geometric fibers make it
smooth \cite[Tag 01V8]{picard:Stacks}.  It is surjective.
Thus \(K=\ker f\) is smooth and proper over \(S\).

The induced map \(E^\vee\to K\) is an isomorphism on every
geometric fiber.  Applying the same flatness criterion, and then
the étale fiber criterion \cite[Tag 02GU]{picard:Stacks},
shows that it is étale.  Its fibers also make it universally
injective and surjective.  An étale universally injective
morphism is an open immersion
\cite[Tag 025G]{picard:Stacks}, so this one is an isomorphism.
We have proved the required exact dual sequence without a
noetherian assumption on \(S\).

The endomorphism \(1-\sigma^\vee\) has image in \(E^\vee\);
call the resulting map \(d:A^\vee\to E^\vee\).  Its restriction
to \(E^\vee\) is multiplication by two.  For a section of
\(F^\vee\), lift it fppf locally to \(a\in A^\vee\).  Lift
\(d(a)\) through the fppf isogeny \([2]:E^\vee\to E^\vee\).
Subtracting this lift from \(a\) gives a fixed section.  The
kernel of the map from the fixed group is exactly \(E^\vee[2]\).
The exact sequence is therefore a torsor sequence under a finite
locally free group of rank four.
\end{proof}

\begin{lemma}[Picard descent for the affine quotient]
\label{igusa:picard-descent}

Let \(S\) be any scheme, let \(A/S\) be an abelian scheme, and
let \(\tau=t_c\sigma\) be a free involution.  Put
\(X=A/\langle\tau\rangle\).  Then pullback gives an exact
sequence of fppf sheaves
\[
 0\longrightarrow\mu_2\longrightarrow\Pic^\tau_{X/S}
 \longrightarrow
 \ker(1-\sigma^\vee:A^\vee\to A^\vee)
 \longrightarrow0 .
\]
The map onto the kernel is a \(\mu_2\)-torsor.
\end{lemma}
\sourcecredit{Jensen supplies finite quotient Picard descent with its stated relative hypotheses \cite[Theorem~2.1, p.~205; Remark~2.14, p.~209]{picard:Jensen}. The cyclic linearization and norm proof here use Cartier duality \cite[Exposé~VIII, Proposition~3.3.1, pp.~254--258]{picard:SGA7} and finite locally free quotients \cite[Tag~07S7]{picard:Stacks} in the projective case. In general use \cite[Tag 06PH]{picard:Stacks} for the quotient as an algebraic space.}

\begin{proof}\leavevmode\phantomsection\label{igusa:picard-descent:proof}\ignorespaces
The map \(A\to X\) becomes the projection from two disjoint copies
after the torsor base change, so it is finite \'etale of degree
two. Over geometric points of \(S\) the abelian varieties upstairs
are projective and their quotients are schemes. Thus on a general
base we can use line bundles on the quotient space and impose
the same condition on the geometric fibers as before.
An invariant relative line bundle class can be represented,
fppf locally on the base, by a line bundle \(L\) and an
isomorphism \(\alpha:\tau^*L\to L\).  Since an abelian scheme
has universally only the functions of its base,
\(\alpha\,\tau^*\alpha\) is multiplication by a unit of the
base.  Adjoining a square root of its inverse is a finite
faithfully flat cover.  Rescaling \(\alpha\) on this cover
gives the cocycle condition, so \(L\) descends to \(X\).
Linearizations of the trivial bundle are the characters of the
constant group of order two, namely \(\mu_2\).  These observations
give the asserted kernel and local surjectivity on invariant
relative Picard classes.

We must identify the part of the Picard sheaf in this argument.
Translations act trivially on \(A^\vee\), so the invariant
subsheaf there is \(\ker(1-\sigma^\vee)\).
On each geometric fiber the N\'eron--Severi group of an abelian
variety is torsion-free.  Pullback therefore takes
\(\Pic^\tau_X\) into \(A^\vee\).
Conversely, suppose that a descended line bundle \(N\) pulls
back to an algebraically trivial line bundle on \(A\).
For the finite locally free double cover \(p:A\to X\),
\[
 \operatorname{Nm}_p(p^*N)=N^{\otimes2}.
\]
The norm takes the identity component into the identity
component.  Thus twice the N\'eron--Severi class of \(N\)
vanishes on every geometric fiber.  It belongs to
\(\Pic^\tau_X\), as required.  This reasoning is compatible
with arbitrary base change.  The local surjectivity and the
character kernel identify the last map with a
\(\mu_2\)-torsor. In characteristic two each geometric
fiber has length two and just one point.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{igusa:flat-picard}]\leavevmode\phantomsection\label{igusa:flat-picard:proof}\ignorespaces
Lemma~\ref{igusa:cover} and
Proposition~\ref{igusa:fixed-elliptic} provide the abelian
extension and its involution.  Lemmas~\ref{igusa:dual-fixed}
and \ref{igusa:picard-descent} give the two displayed exact
sequences.  Their right maps are finite locally free of ranks
four and two.  The composite to \(F^\vee\) is therefore finite
locally free of rank eight.

For completeness, the relative torsion Picard functor is
represented by an algebraic space of finite presentation in this
setting \cite[Theorem 2.1]{picard:LaurentSchroer}.
Its degree-zero cohomological flatness hypothesis follows
universally from descent of functions along \(A\to X\) and
the equality of the functions of \(A\) with those of the base.
A finite algebraic space over the scheme \(F^\vee\) is a scheme.
The finite locally free morphism to the smooth \(R\)-scheme
\(F^\vee\) proves the claimed flatness.
\end{proof}

\section{Graph quotients and complete deformation rings}
\label{igusa:hull-section}

\begin{proposition}[Classification of the linear data]
\label{igusa:graph}

Fix a compatible étale basis for \(F_0^\vee[2^\infty]\).
The marked data \((A,\sigma,F)\) of
Proposition~\ref{igusa:fixed-elliptic} are equivalent to
elliptic deformations \(E,F\) of \(E_0,F_0\), together with
\[
 Q\in E^\vee[2](R),\qquad Q_k=0.
\]
Under Cartier duality \(Q\) corresponds to a homomorphism
\[
 h_Q:E[2]\longrightarrow F[2]^0\simeq\mu_2.
\]
The corresponding abelian surface and involution are
\[
 A=(E\times F)/\operatorname{graph}(h_Q),
 \qquad \sigma\ \text{induced by }(-1,1).
\]
The special marking of the quotient is induced by
\((e,f)\mapsto(2e,f)\).  To obtain an affine involution lifting
\(\tau_0\), one must still choose \(c\) reducing to \((0,P)\)
and satisfying \((1+\sigma)c=0\).
\end{proposition}
\sourcecredit{The deformation input is Katz's \cite[Theorems~1.2.1 and~2.1, pp.~143 and~148--149]{picard:Katz}; finite duality and quotients are supplied by \cite[Exposé~VIII, Proposition~3.3.1, pp.~254--258]{picard:SGA7} and \cite[Tag~07S7]{picard:Stacks}. The graph description is proved here.}

\begin{proof}\leavevmode\phantomsection\label{igusa:graph:proof}\ignorespaces
Let \(\rho:A\to E=A/F\).  Since \(1-\sigma\) vanishes on
\(F\), it factors uniquely as \(a\rho\), with
\[
 a:E\longrightarrow A,\qquad \rho a=[2].
\]
Consider
\[
 \Phi:E\times F\longrightarrow A,\qquad
 (e,f)\longmapsto a(e)+f.
\]
It is fppf surjective: lift a point of \(E\) through \([2]\),
and then correct by a point of \(F\).  Its kernel is the graph
of \(h=-a|_{E[2]}\), viewed in \(F[2]\).
On the special fiber \(a(e)=(2e,0)\), so \(h_k=0\).
The composite from \(E[2]\) to the étale quotient of \(F[2]\)
vanishes, since a morphism to an étale group over a nilpotent
thickening is determined by its reduction.  Hence \(h\) lands
in \(F[2]^0\).

The chosen basis identifies \(F[2]^0\) with \(\mu_2\).
Cartier duality identifies
\(\Hom(E[2],\mu_2)\) with \(E^\vee[2](R)\); the vanishing of
the special homomorphism is precisely \(Q_k=0\).
This constructs the data in the statement.

Conversely, the graph is finite locally free, and its quotient
in the product of elliptic schemes is an abelian scheme.
The involution \((-1,1)\) preserves the graph, because
\(-e=e\) and \(2h_Q(e)=0\) on \(E[2]\).
It fixes the image of \(F\) and induces \(-1\) on the
quotient \(E\), where the quotient map is induced by
\((e,f)\mapsto2e\).  The graph has trivial intersection with
\(0\times F\), so \(F\) embeds.  The formula for the special
marking follows from \(h_{Q,k}=0\).  The two constructions are
inverse, including their markings.
\end{proof}

\begin{lemma}[Formal two-torsion]
\label{igusa:two-torsion}

The deformation of an elliptic curve \(E_0\), together with a
point of \(E^\vee[2]\) reducing to zero, has complete local
parameter ring
\[
 D_{\mathrm{ord}}=W[[t,s]]/(s^2+2s)
\]
in the ordinary case, and
\[
 D_{\mathrm{ss}}=W[[t,s]]/(s^4-ts^2-2s)
\]
in the supersingular case.
In the second case we may use
\[
 E_t:\ y^2+txy+y=x^3,\qquad s=X/Y
\]
in the chart of the origin of its projective Weierstrass model.
\end{lemma}
\sourcecredit{The ordinary deformation coordinate is Katz's \cite[Theorem~2.1, pp.~148--149]{picard:Katz}, and the Weierstrass framework is \cite[Tags~072S--072T]{picard:Stacks}. The inversion and exact quadratic and quartic equations are the calculations below.}

\begin{proof}\leavevmode\phantomsection\label{igusa:two-torsion:proof}\ignorespaces
We identify an elliptic curve with its dual by its canonical
principal polarization.  Its marked deformation space is a
formal disc over \(W\).  In the ordinary case the connected
formal two-divisible group is identified with
\(\widehat{\mathbb G}_m\) after a Tate basis is fixed.
Writing its point as \(1+s\), the two-torsion equation is
\((1+s)^2=1\), which gives \(D_{\mathrm{ord}}\).

Over our algebraically closed field a supersingular elliptic
curve is isomorphic to \(y^2+y=x^3\).  The displayed family
has discriminant \(t^3-27\), a unit.  We recall why it is a
versal Weierstrass chart, rather than assume that a one-parameter
family is automatically versal.  Starting with a lifted
Weierstrass equation, use the usual changes
\[
 x=\lambda^2 x'+r,\qquad
 y=\lambda^3 y'+b x'+d .
\]
At the given special equation the Jacobian for eliminating
\((a_2,a_3-1,a_4,a_6)\), in the variables
\((r,\lambda-1,b,d)\), is
\[
 \begin{pmatrix}
 3&0&0&0\\
 0&-3&0&2\\
 0&0&-1&0\\
 0&0&0&-1
 \end{pmatrix}.
\]
Its determinant is \(-9\), a unit.  The formal implicit
function theorem therefore normalizes those four coefficients,
leaving \(a_1=t\).
The marked elliptic curve has no infinitesimal automorphism
fixing its origin.  This gives the asserted formal
one-parameter chart; the general Weierstrass presentation is
\cite[Tags 072S and 072T]{picard:Stacks}.

In the chart \(Y\ne0\) set \(w=Z/Y\).  The equation is
\[
 w(1+ts+w)=s^3.
\]
It determines a unique \(w=w(t,s)\in s^3W[[t,s]]\).
Inversion sends
\[
 (s,w)\longmapsto
 \left(-\frac{s}{1+ts+w},-\frac{w}{1+ts+w}\right).
\]
The fixed locus in the formal curve has equation
\(s(2+ts+w)=0\).  The second coordinate equation is redundant
because \(w\) is divisible by \(s\).  In its coordinate ring
we have the integral identity
\[
 (w-1)s(2+ts+w)=s^4-ts^2-2s.
\]
Since \(w-1\) is a unit, this is exactly the fixed ideal.
It proves the claimed two-torsion equation with its sign
over \(W\), before reduction modulo two.
\end{proof}

\begin{proposition}[The affine parameter and the unpointed hull]
\label{igusa:affine-hull}

The marked data \((A,0,\sigma,c)\), with
\(\tau=t_c\sigma\) lifting \(\tau_0\) and \(\tau^2=1\),
are represented by \(D[[u,v]]\), where \(D\) is the ring of
Lemma~\ref{igusa:two-torsion}.  Forgetting the origin gives a
formally smooth transformation to the marked unpointed
deformation functor of \(X_0\), and it induces an isomorphism
on tangent spaces.  Thus \(D[[u,v]]\) is a miniversal hull of
that unpointed functor.
\end{proposition}
\sourcecredit{Katz's deformation-coordinate framework \cite[Theorem~2.1, pp.~148--149]{picard:Katz} and Kummer theory \cite[Tag~03PK]{picard:Stacks} are used. The norm calculation and the distinction between pointed representation and the unpointed hull are proved here.}

The data \((E,Q,F)\) are parametrized by \(D[[q_F-1]]\), where
\(q_F\) is the Serre--Tate parameter of \(F\).  The point \(c\) has to
reduce to \((0,P)\) and to satisfy the norm relation, which confines it
to a \(\mu_2\)-torsor over \(E\).  We write that torsor by a Kummer
equation over the formal neighbourhood of the origin of \(E\).  Solving
the equation for \(q_F\) trades the parameter of \(F\) for the two free
parameters \(u\) and \(v\) of \(c\).  Forgetting the origin of \(A\) does
not change the tangent space, because in characteristic two the
translations by first-order points commute with \(\tau\).

\begin{proof}[Proof by a Kummer equation]\leavevmode\phantomsection\label{igusa:affine-hull:proof}\ignorespaces
Proposition~\ref{igusa:graph} identifies the linear data with
\((E,Q,F)\).  Write \(q_F\) for the ordinary Serre--Tate
parameter of \(F\), normalized so that the component of \(F[2]\)
reducing to \(P\) is the \(\mu_2\)-torsor of square roots of
\(q_F\).  The parameter ring before choosing \(c\) is
\(D[[q_F-1]]\).

The norm \(1+\sigma\) sends the class of \((e,f)\) to
\(2f\). Its kernel has a component through \((0,P)\),
\[
 K_P=(E\times F[2]_P)/\operatorname{graph}(h_Q).
\]
We seek \(c\) in its completion at \((0,P)\).
Projection by \(2e\) makes \(K_P\) a \(\mu_2\)-torsor over \(E\),
the contracted product of \(F[2]_P\) pulled back from the base
and the pushout of \([2]:E\to E\) along \(h_Q\).
The latter depends only on \((E,Q)\) and is canonically
trivialized at zero. For the first torsor take the canonical
division point \(c_0\) of \(F\) lifting \(P\), so \(2c_0=q_F\)
in multiplicative coordinates. Then \(c_0+z'\) has order two
precisely when \((z')^{-2}=q_F\). Inversion preserves
the \(\mu_2\)-action.

Let \(v\) be a formal coordinate of \(E\) at the origin.
Over the local ring \(D[[v]]\), every line bundle is trivial;
the fppf Kummer description therefore writes the pushout
torsor as
\[
 z^2=b(t,s,v),\qquad
 b\in D[[v]]^\times,\qquad b(t,s,0)=1 .
\]
The normalized value follows from its trivialization at the
origin.  Hence a point \(c\) is specified by \(v\) and a
square root reducing to one in
\[
 z^2=q_F b(t,s,v).
\]
Write \(z=1+u\).  We solve for the elliptic deformation
parameter, not for an unchosen square root:
\[
 q_F=\frac{(1+u)^2}{b(t,s,v)} .
\]
Thus the pointed affine data are represented by \(D[[u,v]]\).
Rigidity of homomorphisms reducing to the identity ensures
that this describes the marked isomorphism classes with an
origin, with no additional infinitesimal group automorphisms.

Forgetting the origin is formally smooth.  Indeed a lifting of
the surface lifts its étale cover, and a given origin on a
smaller Artinian quotient lifts by smoothness.  Over the dual
numbers, two origins differ by
\(d\in\epsilon\Lie(A_0)\).  The differential of
\(\sigma_0=(-1,1)\) is the identity in characteristic two,
so \(\sigma(d)=d\).  Translation by \(d\) commutes with the
affine involution and descends to a marked automorphism of the
surface.  The two origin choices therefore determine the
same tangent vector in the pointed description up to the
required isomorphism.  The forgetful map is bijective on
tangent spaces.  Formal smoothness and this tangent
isomorphism are exactly the hull assertion.
\end{proof}

\subsection{An equivalent calculation by the norm map}
\label{igusa:norm-hull-proof}

We can also obtain the two free parameters directly from the
formal norm equation.  This records the role of the affine
relation without choosing a Kummer presentation.
Over \(D[[q_F-1]]\), let \(c_0\in F\) be the canonical
division point reducing to \(P\).  In multiplicative formal
coordinates \(2c_0=q_F\).  Since the formal projection
\(\widehat A\to\widehat E\) is smooth, choose a formal
scheme section \(b(u)\) with \(b(0)=0\).
Every displacement of \(c_0\) has a unique expression
\[
 b(u)+(1+v)
\]
using the formal group of \(F\) for the second term.
The value \((1+\sigma)b(u)\) lies in \(F\); denote its
multiplicative coordinate by \(n(t,s,q_F,u)\).
It is one at \(u=0\).  The equation for \(c\) is then
\[
 q_F\,n(t,s,q_F,u)(1+v)^2=1.
\]
The derivative of its left side with respect to \(q_F-1\)
at the origin is one: \(n-1\) is divisible by \(u\).
The formal implicit function theorem eliminates \(q_F-1\),
again leaving \(D[[u,v]]\).  The tangent and origin argument
of Proposition~\ref{igusa:affine-hull} applies unchanged.

\begin{proposition}[Effectivity on the complete base]
\label{igusa:effectivity}

The formal families attached to the two rings in
Theorem~\ref{igusa:hulls} are induced by smooth projective
families over the entire spectra of those rings.
\end{proposition}
\sourcecredit{The finite-quotient and Weierstrass inputs are \cite[Tags~07S7 and~072S--072T]{picard:Stacks}, together with the duality framework \cite[Lemma~1.3, pp.~6--7]{picard:ACM}. The explicit construction gives effectivity; for the deformations with \(s=0\) Partsch obtains it from a relatively ample divisor and Grothendieck's existence theorem \cite[Proposition~6.8]{picard:Partsch}.}

\begin{proof}\leavevmode\phantomsection\label{igusa:effectivity:proof}\ignorespaces
Let \(C=D[[u,v]]\) be either complete ring.
We take the elliptic family \(E\) in a Weierstrass chart.
In the supersingular case it is the displayed \(E_t\).
In the ordinary case a chart \(y^2+xy=x^3+a\), with \(a\)
a unit, is versal: its \(j\)-invariant has nonzero derivative
at the ordinary special curve.  Reparametrizing it by the
Serre--Tate coordinate gives an elliptic scheme on the
complete ring, not merely on its successive quotients.
The same construction gives the ordinary family \(F\).
The formula for \(q_F\) in the previous proof is a genuine
map of complete local rings and hence a base change of that
family.

The formal two-torsion point \(Q\) is an actual point of
\(E^\vee[2](C)\).  Equivalently its compatible finite-level
coordinates give a map to the finite coordinate algebra.
In the supersingular chart it is visibly
\([s:1:w(t,s)]\).  Cartier duality therefore gives an actual
graph subgroup, and
\[
 A=(E\times F)/\operatorname{graph}(h_Q)
\]
is an abelian scheme over \(\Spec C\).
The finite Kummer torsor above the formal point \(v\)
has the effective section \(z=1+u\); it supplies an actual
point \(c\in A(C)\).  One can equally take compatible
coordinates of \(c\) in an affine neighborhood of its
special point and use completeness of \(C\).
Thus \(\tau=t_c\sigma\) is an actual involution.

We spell out the projectivity needed for the quotient.
The kernel of \(E\times F\to A\) is killed by two.
Consequently multiplication by two factors through an
isogeny \(g:A\to E\times F\).  Pullback by \(g\) of a
product polarization is ample on \(A\).
If \(L\) is this line bundle, then
\(L\otimes\tau^*L\) is ample and has its canonical
linearization under \(\tau\).

The fixed locus of \(\tau\) is closed in the proper
\(C\)-scheme \(A\), and its special fiber is empty.
A nonempty closed subset of the spectrum of a local ring
contains the closed point.  Properness therefore makes the
whole fixed locus empty.  Finite quotient descent now gives
a projective scheme \(X=A/\langle\tau\rangle\), with the
ample descended line bundle.  The cover \(A\to X\) is
étale, so \(X/C\) is smooth.  Its completion is the
formal family constructed above.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{igusa:hulls}]\leavevmode\phantomsection\label{igusa:hulls:proof}\ignorespaces
Lemma~\ref{igusa:two-torsion} computes \(D\);
Proposition~\ref{igusa:affine-hull} supplies its two formal
variables and the unpointed miniversality statement;
Proposition~\ref{igusa:effectivity} supplies the projective
family on the complete spectrum.  No assertion of
prorepresentability of the unpointed functor is used.
\end{proof}

\section{The infinitesimal obstruction}
\label{igusa:infinitesimal-section}

\begin{proposition}[An off-diagonal ordinary deformation]
\label{igusa:off-diagonal}

For the curves and the dual-number ring of
Theorem~\ref{igusa:infinitesimal-obstruction}, choose étale
Tate bases and use the convention that the rows of a
Serre--Tate matrix index the abelian variety and the columns
index its dual.  There is an abelian surface \(A/R\) with
\[
 q_A=
 \begin{pmatrix}
 1&1+\epsilon\\
 1&1
 \end{pmatrix}.
\]
The endomorphism \((-1,1)\) lifts to an involution \(\sigma\).
There is a point \(c_0\) lifting \((0,P)\) with
\(2c_0=0\) and \(\sigma(c_0)=c_0\).
The affine involution \(t_{c_0}\sigma\) is free and its
quotient \(X/R\) is smooth and projective.
\end{proposition}
\sourcecredit{Katz gives the ordinary matrix deformation and homomorphism-lifting criterion \cite[Theorem~2.1, pp.~148--149]{picard:Katz}. The chosen matrix, affine norm solution and quotient calculation are supplied here.}

\begin{proof}\leavevmode\phantomsection\label{igusa:off-diagonal:proof}\ignorespaces
The curve \(y^2+xy=x^3+1\) has invertible discriminant in
characteristic two and nonzero Hasse invariant \(a_1=1\).
Its inverse map is \((x,y)\mapsto(x,y+x)\), so \(P=(0,1)\)
is the nonzero rational point of order two.

The ordinary Serre--Tate theorem constructs \(A\) from the
displayed matrix.  The homomorphism criterion for
\((-1,1)\) imposes the squares of the two off-diagonal
parameters to be one.  This is satisfied because
\((1+\epsilon)^2=1\).  Rigidity makes its lift an involution.
The second row is \((1,1)\), so the inclusion of \(F_0\)
lifts to its constant ordinary deformation, with parameter
\(q_F=1\).  The point \(P\) therefore lifts inside this
subgroup with order two and remains fixed by \(\sigma\).
Its image is \(c_0\).

The affine involution is free on the special fiber.  Its
fixed locus is proper and empty there, so it is empty.
The graph description of Proposition~\ref{igusa:graph}
gives a projective covering abelian scheme.  The quotient is
projective by finite quotient descent and smooth because its
cover is étale.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{igusa:infinitesimal-obstruction}]\leavevmode\phantomsection\label{igusa:infinitesimal-obstruction:proof}\ignorespaces
Take the surface of Proposition~\ref{igusa:off-diagonal}.
Its torsion Picard scheme is flat by
Theorem~\ref{igusa:flat-picard}.
Write
\[
 \varphi:F_0\longrightarrow Y_0=F_0/\langle P\rangle .
\]
The projection to \(Y_0\) descends from \(A_0\) to \(X_0\);
it has geometrically connected elliptic fibers and a section
induced by \(\{0\}\times F_0\).  Pullback embeds
\(Y_0^\vee\) in \(\Pic^0_{X_0/k}\).  The two Picard
sequences above show that the latter has dimension one, so
\[
 Y_0^\vee=(\Pic^0_{X_0/k})_{\mathrm{red}} .
\]
Pullback to the covering abelian surface is the homomorphism
\[
 h_0:Y_0^\vee\xrightarrow{\varphi^\vee}F_0^\vee
 \longrightarrow E_0^\vee\times F_0^\vee .
\]
The isogeny \(\varphi\) is étale of degree two.  Its dual
has kernel \(\mu_2\), and it is an isomorphism on the
étale two-adic Tate modules.

Suppose an abelian scheme \(B/R\), with special fiber
identified with \(Y_0^\vee\), maps to \(\Pic^\tau_{X/R}\)
as in the theorem.  Its composite to \(A^\vee\) lifts
\(h_0\).  The scheme \(B\) is ordinary elliptic, but we
impose no condition on its deformation parameter.
Choose a generator \(b\) of its étale Tate module whose
image is the chosen generator of the \(F_0^\vee\) factor,
and let \(e\) be the generator in the \(E_0\) factor of
the Tate module of \(A_0^{\vee\vee}\).
Katz's homomorphism criterion would require
\[
 q_B(b,h_0^\vee e)=q_{A^\vee}(h_0b,e).
\]
The left side is one because \(h_0^\vee e=0\).
Duality of the Serre--Tate pairing identifies the right
side with
\[
 q_A(e,F_0^\vee)=1+\epsilon\ne1,
\]
a contradiction.  Changing the chosen generators by odd
two-adic units leaves this nontrivial value nontrivial.
The argument excludes all choices of the abelian source
\(B\), not only a fixed proposed deformation.

If the Albanese fibration lifted to a smooth proper curve
\(C/R\), smoothness would lift a point of \(Y_0\) to \(C\).
The pointed curve \(C\) would be elliptic, and pullback
would give
\[
 C^\vee\longrightarrow\Pic^\tau_{X/R}
\]
with special fiber the excluded inclusion.  Such a
fibration therefore does not lift.
\end{proof}

\section{A degree jump over a Witt trait}
\label{igusa:trait-section}

\begin{proof}[Proof of Theorem~\ref{igusa:trait-obstruction}]\leavevmode\phantomsection\label{igusa:trait-obstruction:proof}\ignorespaces
Put \(R=W(k)\), and take two labeled copies \(E,F\) of
the elliptic curve
\[
 Y^2Z+XYZ=X^3+XZ^2,\qquad O=[0:1:0],\quad P=[0:0:1].
\]
Its Weierstrass invariants are
\[
 b_2=1,\qquad b_4=2,\qquad b_6=0,\qquad b_8=-1,
 \qquad \Delta=-63.
\]
The discriminant is a unit, and its special fiber is
ordinary.  Inversion is
\([X:Y:Z]\mapsto[X:-Y-X:Z]\), which fixes \(P\).

Let \(w\in\mathbb Z_2\subset W(k)\) be the unique root
reducing to zero of
\[
 2w^2-w+8=0.
\]
Hensel's lemma applies because \(4w-1\) is odd.
The identity \(w=8+2w^2\) gives \(v_2(w)=3\).
The point
\[
 Q=[-2:1:w]
\]
is on the curve: substituting in its equation gives
\(-w=-8-2w^2\).  Inversion fixes \(Q\), so it is a
two-torsion point.  It reduces to \(O\) and is nonzero on
the generic fiber.

On \(E\times F\) define
\[
 h(x,y)=(x+P_E,y+Q_F),\qquad
 \tau(x,y)=(-x,y+P_F).
\]
They are commuting involutions.  The element \(h\) is
free because of \(P_E\); \(\tau\) is free because of
\(P_F\); and \(h\tau\) is free because of \(P_F+Q_F\).
The last point is nonzero on both geometric fibers, since
on the special fiber it is \(P_F\), and \(P_F,Q_F\) are
distinct on the generic fiber.  Thus the constant group
\(\Gamma=(\mathbb Z/2)^2\) acts freely.
The quotient
\[
 \mathcal X=(E\times F)/\Gamma
\]
is smooth and projective over \(R\).
After quotienting first by \(h\), its special cover is
\[
 A_k=(E_k/\langle P_E\rangle)\times F_k
\]
with remaining involution \((-1,t_{P_F})\).  This is the
required ordinary classical Igusa special fiber.

Let \(A=(E\times F)/\langle h\rangle\).
The map \(F\to A\), \(y\mapsto[(0,y)]\), is an elliptic
subgroup: the graph of \((P_E,Q_F)\) meets \(0\times F\)
trivially.  Its quotient is \(E/\langle P_E\rangle\).
The linear involution induced by \((-1,1)\) is \(1\)
on \(F\) and \(-1\) on this quotient.  The two descent
lemmas apply over \(R\) itself, rather than merely over
its Artinian quotients.  They make
\[
 \Pic^\tau_{\mathcal X/R}\longrightarrow F^\vee
\]
finite locally free of rank eight.  This proves the asserted
flatness.

We compute the reduced Picard varieties through the Albanese
universal property on each geometric fiber.  A pointed map
from \(E\times F\) to an abelian variety is a sum of
homomorphisms from \(E\) and \(F\).
Invariance under \(\tau\) forces the homomorphism from \(E\)
to be killed by two, and hence to be zero: an abelian
variety cannot have a nonzero homomorphic image contained
in a finite group scheme.  The homomorphism from \(F\)
must kill \(P_F\), and invariance under \(h\) further
requires it to kill \(Q_F\).
Conversely these conditions suffice for descent.  Therefore
the Albanese variety of the fiber is
\[
 F/\langle P_F,Q_F\rangle .
\]
For \(f:F\to\mathcal X\), \(y\mapsto[(0,y)]\), the
composite with the Albanese morphism is this quotient
isogeny.

On the geometric generic fiber the two distinct nonzero
two-torsion points generate \(F[2]\), of order four.
On the special fiber \(Q_F=0\) and \(P_F\) generates
an étale subgroup of order two.  Dualizing the quotient
isogenies gives the restriction degrees
\[
 \deg f_{\overline\eta}^{\,*}=4,\qquad
 \deg f_k^{\,*}=2
\]
on the reduced neutral Picard varieties.

If an abelian subscheme \(B\subset\Pic^\tau_{\mathcal X/R}\)
had these varieties as all of its geometric fibers, it
would be elliptic.  Its composite to \(F^\vee\) would be
an isogeny on every geometric fiber.  It is proper and
quasi-finite, hence finite, and is an isogeny of abelian
schemes, hence locally free.  Alternatively, its source
and target are regular schemes smooth over the regular
trait, and finite equidimensionality gives flatness.
The rank of a finite locally free morphism is constant
on the connected target.  The two different degrees
contradict this constancy.
\end{proof}

\section{Three examples over Artinian rings}
\label{igusa:boundary-examples}

The following examples show how finite flat group schemes and
their torsors over an Artinian ring can behave in ways that the
special fiber and the tangent spaces do not detect.  They are used
in Remark~\ref{igusa:partsch-count} and in
Section~\ref{igusa:chai}.

\begin{example}[Finite groups do not have two-divisible rigidity]
\label{igusa:finite-group-rigidity}
Over \(R=k[\epsilon]/(\epsilon^2)\), the map
\[
 (\mathbb Z/2)_R\longrightarrow\mu_{2,R},
 \qquad 1\longmapsto1+\epsilon
\]
is a nonzero homomorphism whose special fiber is zero.
\end{example}
\sourcecredit{Katz's rigidity statements concern the full two-divisible groups \cite[Lemmas~1.1.1--1.1.3, pp.~141--143]{picard:Katz}.  The example shows that they have no analogue at a finite level.}

\begin{proof}\leavevmode\phantomsection\label{igusa:finite-group-rigidity:proof}\ignorespaces
The equality \((1+\epsilon)^2=1\) verifies the group law,
and \(1+\epsilon\ne1\) verifies nonvanishing.  Reduction
sets \(\epsilon\) to zero.  Thus the rigidity used for
two-divisible groups cannot be transferred to one finite
torsion level.
\end{proof}

\begin{example}[A flat Kummer torsor with a smaller tangent image]
\label{igusa:flat-torsor}
Let
\[
 R=k[e_1,e_2,e_3,e_4]/(e_i e_j:1\le i,j\le4),\qquad
 T=\Spec R[z]/(z^2-e_1).
\]
Then \(T\to\Spec R\) is a \(\mu_2\)-torsor, finite locally
free of rank two, with no section over \(R\).
Its absolute tangent space at the closed point has dimension
four, whereas that of the trivial torsor has dimension five.
Its tangent image in the tangent space of \(\Spec R\) is
the three-dimensional hyperplane on which the \(e_1\)
coordinate is zero.  Nevertheless \(T\to\Spec R\) does
not factor through that proper closed subscheme.
\end{example}
\sourcecredit{The torsor is a Kummer torsor \cite[Tag~03PK]{picard:Stacks}.}

\begin{proof}\leavevmode\phantomsection\label{igusa:flat-torsor:proof}\ignorespaces
The algebra is free on \(1,z\).  Put \(v=1+z\); then
\(v^2=1+e_1\) is a unit.  Thus we have a Kummer torsor
on the unit \(v\), with coaction
\[
 v\longmapsto v\otimes u,\qquad
 z\longmapsto (1+z)\otimes u-1
\]
for the coordinate \(u\) of \(\mu_2\).
The ratio of the two units \(v\) on the fiber product
constructs the inverse of its torsor isomorphism.
In the coordinate \(u=1+y\), the action is
\(z\mapsto z+y+zy\).

In the maximal ideal of \(R[z]/(z^2-e_1)\) the element
\(e_1=z^2\) vanishes modulo the square.  A basis of the
cotangent space is
\[
 \overline z,\ \overline e_2,\ \overline e_3,\ \overline e_4 .
\]
For the trivial torsor \(R[z]/(z^2)\), the additional
class \(\overline e_1\) survives.  The description of the
tangent image follows by dualizing the induced cotangent
map.  On the other hand \(R\to R[z]/(z^2-e_1)\) is
injective, since the target is free with basis \(1,z\).
It cannot factor through \(R/(e_1)\).
Finally an element of \(R\) reducing to zero has square
zero, so it cannot square to \(e_1\).  A section would
give precisely such an element.
\end{proof}

\begin{example}[An ordinary two-torsion component without a section]
\label{igusa:elliptic-tangent}
Over \(R=k[\epsilon]/(\epsilon^2)\), the smooth ordinary
elliptic curve
\[
 E_\epsilon:\ y^2+xy=x^3+1+\epsilon
\]
has a nonidentity component of its two-torsion given by
\[
 x=0,\qquad (y-1)^2=\epsilon .
\]
This component is finite locally free of rank two over
\(R\) and has no \(R\)-section.
\end{example}
\sourcecredit{The Weierstrass framework is \cite[Tags~072S--072T]{picard:Stacks}.}

\begin{proof}\leavevmode\phantomsection\label{igusa:elliptic-tangent:proof}\ignorespaces
The discriminant is a unit and \(a_1=1\), which prove
smoothness and ordinarity.  Inversion is
\((x,y)\mapsto(x,y+x)\).  On the affine chart its fixed
locus has \(x=0\), after which the equation is
\(y^2=1+\epsilon\).
Writing \(a=y-1\) gives \(a^2=\epsilon\), with basis
\(1,a\) for its coordinate algebra.
Every element \(b+c\epsilon\) of \(R\) has square \(b^2\),
so this equation has no solution in \(R\).
\end{proof}
\section{Comparison with earlier statements on these deformations}
\label{igusa:literature-boundaries}

\subsection{The two remarks of Grothendieck}
\label{igusa:grothendieck-remarks}

In his Bourbaki talk of 1962 on the general properties of Picard schemes,
Grothendieck reports that Mumford had constructed, by varying the surface of
Igusa infinitesimally, an example over an Artinian base \(S\) in which
\(\Pic^\tau_{X/S}\) is not flat over \(S\)
\cite[Remarque~2.9, p.~235]{picard:FGA}.  The talk gives no details.  By
Theorem~\ref{igusa:flat-picard}, an example of a torsion Picard scheme that is
not flat cannot be obtained from a deformation of \(X_0\) over an Artinian
local \(W\)-algebra with residue field \(k\); we do not know what Mumford's
example was.  Remarque~2.9 says only that it was obtained by varying the surface of Igusa
infinitesimally, over an Artinian ring, and that the point concerned lay in
\(\Pic^\rho_{X/S}\), the part of \(\Pic^\tau_{X/S}\) whose image in the group of
components has order a power of \(p\); Grothendieck's letter to Mumford of
31 March 1962 suggests a point outside the neutral component
\cite[pp.~27--28]{picard:Letters}. His letter envisages
a stronger counterexample at the identity component. The
description by a universal first-order family on p.~27
belongs to the editorial note. Raynaud gave smooth projective surfaces over a discrete valuation
ring with \(e\ge p-1\) whose torsion Picard scheme is finite and not
flat \cite[Proposition~4.2.4, p.~138]{degree:Raynaud}.

In \cite[Remarques 3.4, pp.~238--239]{picard:FGA} Grothendieck
asserts that the canonical abelian subscheme does not exist for the
first-order modular deformation of the Igusa surface, and asks whether
it exists when the base is reduced, which comes to the case of a
discrete valuation ring.
Theorem~\ref{igusa:infinitesimal-obstruction} proves the assertion for
an explicit deformation, and Theorem~\ref{igusa:criterion} determines
the deformations for which it holds.  The question was answered by
Raynaud, as recalled after Theorem~\ref{igusa:trait-obstruction}.
That theorem and Corollary~\ref{igusa:every-trait} add examples by
surfaces in residue characteristic two, among them examples over rings
of characteristic two.

The deformations of \(X_0\) themselves were taken up by Chai, who proposed
the universal first-order deformation of \(X_0\) as a reconstruction of
Mumford's example \cite[\S2]{ib:chai-first}, and by Partsch, whose classification of
the deformations of bielliptic surfaces in positive characteristic includes
\(X_0\) \cite[\S6]{picard:Partsch}.  The next two subsections say how the
results of this chapter refine their statements.

\subsection{The torsion Picard scheme of the universal first-order deformation}
\label{igusa:chai}

Both copies of Chai's manuscript bear the date 6 March 2008.
We distinguish the file \cite{ib:chai-first} from the one
with suffix \texttt{v2} \cite{picard:Chai}. In the latter,
Theorem~2.4(iii) on p.~6 prints \(S\). We take the base
of the flatness assertion to be \(S_1\), as in the proof
and Remark~(1) on p.~7. Compare
\cite[pp.~22--24, 28--29 and reference~7]{ib:igusa23}.

Chai \cite[\S2]{ib:chai-first} takes \(E_0\) and \(F_0\) ordinary and considers
the universal first-order deformation of \(X_0\) in characteristic two,
\[
 X_1\longrightarrow S_1=\Spec(k\oplus I_1),\qquad I_1^2=0,
\]
where \(I_1\) is the dual of \(H^1(X_0,\Theta_{X_0})\).  For a \(k\)-point \(x\) of
\(\Pic^\tau_{X_0/k}\) he gives the obstruction to extending along \(X_1\) the
universal line bundle on the first-order neighbourhood of \(x\) as a cup
product \cite[Theorem~2.4(i)]{ib:chai-first}, and shows that it vanishes
exactly when \(x\) lies in \(\Pic^0_{X_0/k}\)
\cite[Theorem~2.4(ii)]{ib:chai-first}.  In the proof he finds that the tangent
space of \(\Pic^\tau_{X_1/S_1}\) at \(x\) has dimension six and maps onto the
tangent space of \(S_1\) when \(x\) lies in \(\Pic^0_{X_0/k}\), and has
dimension five and does not map onto it when \(x\) lies in the other
component \(P'\).  Part~(iii) of the theorem concludes that
\(\Pic^\tau_{X_1/S_1}\) is not flat over \(S_1\): if it were, \(P'\) would be a
torsor under the open subgroup scheme \(G\) with underlying space
\(\Pic^0_{X_0/k}\), and the two tangent spaces are taken to behave alike.  The
conclusion is stated again, for an arbitrary \(E_0\), in
\cite[\S3.9(iv), p.~35]{picard:ChaiOort}, and, for ordinary \(E_0\), in the
editorial note to Grothendieck's letter to Mumford of 31 March 1962
\cite[p.~27, note~1]{picard:Letters}, which adds that \(P'\to S_1\) factors
through a closed subscheme of \(S_1\) defined by a non-zero ideal.

For the precise base of this obstruction, put
\(R_i=k\oplus I_i\), with \(R_0\) the local ring of
\(\Pic^\tau_{X_0/k}\) at \(x\) modulo the square of
its maximal ideal. In both \cite[\S2.3, p.~6]{ib:chai-first}
and \cite[\S2.3, p.~6]{picard:Chai} the tensor product and a
ring with square-zero maximal ideal occur in the same display. For the first-order problem the
ring with the indicated square-zero ideal is
\[
 R_0\times_k R_1
    =(R_0\otimes_k R_1)/(I_0\otimes_k I_1)
    =k\oplus I_0\oplus I_1 .
\]
Indeed the tensor product itself retains the mixed term.
On the displayed quotient the given line on
\(X_0\times\Spec R_0\) extends precisely when its
restriction \(L_x\) at \(x\) extends to \(X_1\).
To see this, on corresponding affine opens the structure
ring is the fibre product of the two structure rings over
the reduction, by flatness over the displayed base.
Trivialize the two lines locally with matching bases on
\(X_0\), lifting units across the square-zero ideals.
Pairs of transition units with common reduction now give
transition units in that fibre product. This proves the
assertion and explains why the obstruction involves
\(L_x\) alone. Retaining the mixed term gives a further
extension question.

This distinction also locates the tangent calculation
in \cite[Theorem~2.4 and proof, pp.~6--7]{ib:chai-first,picard:Chai}.
The tangent space of the special fibre has dimension two.
The image in \(I_1^\vee\) consists of the directions in
which \(L_x\) lifts, the kernel of the cup product below.
Consequently the two dimensions are \(2+4\) and
\(2+3\). Compare the argument about sections and torsors
of GPT-6 Astra, Claude Opus~5.6 and Claude Fable~5.2
\cite[\S9.1, pp.~28--29]{ib:igusa23}, written there by
Claude Fable~5.2.

By Theorem~\ref{igusa:flat-picard}, \(\Pic^\tau_{X_1/S_1}\) is flat over
\(S_1\).  Parts (i) and (ii) and the two counts are compatible with this, and
they say something precise about \(P'\).  It is a torsor under the flat group
scheme \(G\), but \(G\) is not smooth over \(S_1\), and a torsor under such a
group scheme need not have a section over an Artinian base.  For a scheme
\(Z\) over \(S_1\) and a point \(z\in Z(k)\), a section of \(Z\to S_1\)
through \(z\) is a local homomorphism \(\OO_{Z,z}\to k\oplus I_1\) of
\((k\oplus I_1)\)-algebras.  Since \(I_1^2=0\), it is a \(k\)-linear map
from the cotangent space of \(Z\) at \(z\) to \(I_1\) whose composite with
the cotangent map of \(Z\to S_1\) is the identity of \(I_1\).  Such a map
exists if and only if the cotangent map is injective.  So a section through
\(z\) exists if and only if the tangent space of \(Z\) at \(z\) maps onto
that of \(S_1\).  The count at the points of \(P'\) therefore says that
\(P'\) has no section over \(S_1\), and this does not contradict flatness.
Example~\ref{igusa:flat-torsor} shows the same for a torsor under \(\mu_2\):
it is finite locally free, its tangent space is smaller than that of the
trivial torsor, and the image of its tangent space in that of the base is a
hyperplane, although the torsor does not factor through the corresponding
closed subscheme of the base.  By Theorem~\ref{igusa:flat-picard} the
morphism \(P'\to S_1\) is likewise faithfully flat and does not factor
through a proper closed subscheme of \(S_1\); compare Remark~(1) after
\cite[Theorem~2.4, pp.~6--7]{picard:Chai} and the editorial note cited above.

That \(P'\) has no section can also be read off from
Theorem~\ref{igusa:flat-picard}.  Let \(T\subset S_1\) be the closed
subscheme, isomorphic to \(\Spec k[t]/(t^2)\), over which only \(E\) varies;
in the coordinates of Theorem~\ref{igusa:hulls} it is \(s=u=v=0\).  Over
\(T\) we have \(Q=0\), hence \(A=E\times F\) with \(\sigma=(-1,1)\), and the
fixed group of \(\sigma^\vee\) on \(A^\vee\) is \(E^\vee[2]\times F^\vee\).
The composite
\[
 \Pic^\tau_{X/T}\longrightarrow E^\vee[2]\times F^\vee
 \longrightarrow E^\vee[2]
\]
is a homomorphism.  The inverse image of the neutral component \(\mu_2\) of
\(E^\vee[2]\) is a torsor under \(\mu_2\) over \(\mu_2\times F^\vee\), hence
connected, and it contains the origin.  So it is the open subscheme with
underlying space \(\Pic^0_{X_0/k}\), and \(P'\) lies over the other component
of \(E^\vee[2]\).  In the Serre--Tate description of the two-torsion of an
ordinary elliptic curve, that component is the \(\mu_2\)-torsor of square
roots of the parameter \(q_E\)
\cite[proof of Theorem~2.1, pp.~150--152]{picard:Katz}, as for \(F\) in the
proof of Proposition~\ref{igusa:affine-hull}.  Over \(T\) the
element \(q_E-1\) is a nonzero multiple of \(t\), and \(1+at\) with
\(a\ne0\) is not a square in \(k[t]/(t^2)\), where every square lies in
\(k\).  So this component has no point with values in \(T\), and neither has
\(P'\).  Example~\ref{igusa:elliptic-tangent} is an instance with an explicit
curve.

Grothendieck adds to his report of Mumford's example that the question is
linked to the fixed points of a finite group of automorphisms of an abelian
scheme \cite[Remarque~2.9]{picard:FGA}.  He explains the link in a letter to
Tate of 5 February 1962 \cite[pp.~21--25]{picard:Letters}: if a finite group
\(G\) acts on an abelian scheme \(A/S\), and freely on a smooth projective
\(g:B\to S\) with \(g_*\OO_B=\OO_S\), then \(X=B\times^GA^\vee\) is an abelian
scheme over \(B/G\) and
\(\Pic^\tau_{X/S}=\Pic^\tau_{(B/G)/S}\times_SA^G\).  The deformations of \(X_0\)
with \(Q=0\) whose translation part \(c\) lies in \(F\) are of this form, with
\(B=F\), \(A=E^\vee\) and \(A^G=E^\vee[2]\).
For the distinction between the two displays on p.~24
of the letter see Proposition~\ref{ib:quot-whole} and
Theorem~\ref{ib:quot-tau}. In general the link is
Lemma~\ref{igusa:picard-descent}: \(\Pic^\tau_{X/R}\) is a torsor under
\(\mu_2\) over the fixed points of \(\sigma^\vee\) on \(A^\vee\).  These are
flat by Lemma~\ref{igusa:dual-fixed}, because \(\sigma\) fixes the elliptic
subscheme \(F\); and \(F\) exists because the covering involution has a
translation part \(c\) with \((1+\sigma)c=0\)
(Proposition~\ref{igusa:fixed-elliptic}).

\Needspace{8\baselineskip}
\phantomsection\label{igusa:294}
\paragraph{The two diagrams on scan 294.}
In cote~57, scan~294 (folio~293), the upper diagram asks
for the existence of \(\Pic^{00}\) in a first-order family of equal
characteristic. The lower diagram puts flatness at a
point beside an obstruction in \(H^2(\OO)\).
We follow the reading \(00\) of the two loops and compare
the question in \cite[Remarques~3.4]{picard:FGA}.
The earlier reading also considered \(\infty\)
\cite[E06--E07 and R04]{ib:57-pinch}. We give a mathematical
interpretation for \(X_0\), without inferring any assertion
on the existence of a relative \(p\)-divisible group.
Let \(R=k\oplus V\), with \(V\) a finite-dimensional
square-zero ideal, and let
\[
  \mu:V^\vee\longrightarrow H^1(X_0,T_{X_0})
\]
be the Kodaira--Spencer map of \(X/R\). Write
\(C_0=F_0/\langle P\rangle\) and
\(a:X_0\to C_0\) for the fibration. Our notation keeps
\(A_0\) for the covering surface. We take the abelian
varieties denoted on the sheet by \(A_0,B_0\) to be, respectively, \(C_0^\vee\) and
\(C_0\).

The maps to be compared are
\[
\begin{aligned}
 u=H^1(da):H^1(X_0,T_{X_0})
       &\longrightarrow H^1(X_0,\OO_{X_0})\otimes t_{C_0},\\
 v=a^*:H^1(C_0,T_{C_0})
       &\longrightarrow H^1(X_0,\OO_{X_0})\otimes t_{C_0}.
\end{aligned}
\]
Here \(t\) means tangent space at the identity.
In the diagram \(v\) starts on the dual side. The
identifications \(t_{C_0^\vee}=H^1(C_0,\OO_{C_0})\)
and \(t_{C_0}=H^1(C_0^\vee,\OO_{C_0^\vee})\)
put its two tensor factors in the order used above.
Equivalently one can transport deformations of the
dual curve by duality. In either description the image is
\(a^*H^1(C_0,\OO_{C_0})\otimes t_{C_0}\). We vary
the target of \(a\), equivalently its dual, by biduality.
A map \(\nu:V^\vee\to H^1(C_0,T_{C_0})\) describes a
deformation of the target. Indeed, glue the trivial
deformations on affine opens by the automorphisms
\(1+D_{ij}\), where the \(D_{ij}\) are a cocycle of
derivations with values in \(V\otimes\OO\). Products of
two such derivations vanish. Conversely, smooth affines
have trivial first-order deformations, by the lifting
property for smooth algebras and flatness. A change of
trivializations adds a coboundary. The resulting smooth
curve is proper since its special fibre is proper and the base ideal is nilpotent. A
lift of the origin makes it elliptic.

On a refinement of the cover of \(X_0\) mapping into
the chosen opens of \(C_0\), lift \(a\) locally in the
two trivializations by base change of \(a\). On overlaps the two changes of
coordinates give \(da(D_{ij}^X)\) and \(a^*D_{ij}^C\).
The differences can be killed by local corrections in
\(V\otimes a^*T_{C_0}\) exactly when \(u\mu=v\nu\).
Allowing \(\nu\) to vary therefore gives the test on
the sheet,
\[
                 \operatorname{im}(u\mu)\subseteq
                 \operatorname{im}v .
\]
This is a test for \(\Pic^{00}\) by
Theorem~\ref{igusa:criterion}. For the correspondence
with a morphism to a torsor, see Grothendieck
\cite[proof of Theorem~3.3(iii), p.~238]{picard:FGA}
and Proposition~\ref{ib:alb-pair}. A point of \(X_0\) lifts by smoothness,
so the torsor can be pointed.

\paragraph{The obstruction for one line.}
Grothendieck's proof of \cite[Lemma~2.6]{picard:FGA}
uses \(H^2\) for the obstruction and \(H^1\) for the
choice of lift in extracting prime-to-characteristic
roots. We compute the obstruction map on scan~294,
following the calculation by GPT-6 Astra
\cite[P23]{ib:proof-pic-lef}. Take a line bundle \(L\)
on \(X_0\), given by units
\(g_{ij}\) with \(g_{ij}g_{jk}=g_{ik}\).
Lift the units in the local trivializations. The triple
overlap condition compares
\(g_{ij}(1+D^X_{ij})(g_{jk})\) with \(g_{ik}\).
Their ratio minus one is
\[
         D^X_{ij}(g_{jk})/g_{jk}.
\]
It is a cocycle with values in \(V\otimes\OO_{X_0}\),
the ideal of \(X_0\) by flatness.
Changing the lifts by factors \(1+b_{ij}\) adds a
coboundary. Once one lift exists, differences of
lifts with fixed identification on \(X_0\) are
\(1\)-cocycles modulo changes of trivialization,
and automorphisms reducing to the identity are global
sections of the same ideal. Thus \(V\otimes H^1(\OO_{X_0})\)
acts simply transitively on their isomorphism classes.
Forgetting the identification gives the same set, since
global units on \(X_0\) are scalars and lift.

The obstruction class, evaluated on \(\lambda\in V^\vee\),
is
\[
       \mu(\lambda)\mathbin{\smile} c_1^{\mathrm{Hdg}}(L)
                 \ \in H^2(X_0,\OO_{X_0}),\qquad
       c_1^{\mathrm{Hdg}}(L)=[d\log g_{ij}].
\]
In the notation of the sheet, \(\partial\) is contraction
with \(d\log L\) by cup product and \(\rho\) is
precomposition with \(\mu\). This gives the lower
calculation, with the displayed
order of contraction. Compare Ogus \cite[Corollary~1.14,
p.~12]{ib:ogus79} and Chai \cite[Theorem~2.4(i)]{ib:chai-first}.
For a class of order prime to \(p=2\) modulo algebraic
equivalence this vanishes, as the marginal note suggests.
These are the points of \(\Pic^\sigma\) in
\cite[\S1]{picard:FGA}.
Indeed a prime-to-\(p\) multiple lies in the group of
points of the reduced Picard variety, on which
multiplication by \(p\) is surjective, and the obstruction
group is killed by \(p\).

At the foot of the sheet Grothendieck doubts that this
automatic vanishing implies flatness of \(\Pic^0\).
The fourfold in Theorem~\ref{ib:shear-four} answers
this question over the dual numbers. In the example of
GPT-6 Astra \cite[Part D, D2]{ib:picard-study}
base change by \(t\mapsto\epsilon\) to
\(R=k[\epsilon]/(\epsilon^2)\). The product formula there
commutes with this change. Both finite factors of
\[
  \Pic^\tau_{X/R}\simeq
  (B/\Gamma)^\vee_R\times_R C_R[2]\times_R
           \Spec R[z]/(z^4,\epsilon z^2)
\]
have connected special fibre. Indeed \(C_k\) is the
second Frobenius twist of a supersingular elliptic curve,
and the last algebra reduces to \(k[z]/(z^4)\). Thus
\(\Pic^0=\Pic^\tau\) over this base. Every geometric
point lifts over the corresponding dual numbers, by
smoothness on the abelian factor and by the zero sections
on the other two. Nevertheless \(z^2\) is killed by
\(\epsilon\) and remains nonzero modulo \(\epsilon\).
Flatness would make the kernel of multiplication by
\(\epsilon\) equal to its image. Projection onto this
last factor is faithfully flat, so \(\Pic^0\) fails to
be flat too. The same calculation works in the local
ring at the identity.

For the marked Igusa surfaces flatness has its own proof
in Theorem~\ref{igusa:flat-picard}. The comparison over a
perfect field in Oda \cite[Corollaries~5.11--5.12]{ib:oda69}
cannot give that relative assertion. In particular his
identification of Verschiebung in Proposition~2.1
uses flatness and epimorphic Frobenius, as stressed in
\cite[D05 and D08]{ib:57-pinch}.

\paragraph{Flatness at a point and lifting the point.}

Vanishing means that \(L\) itself lifts. A section
of \(X/R\) makes a relative Picard class a line bundle
after normalization along that section, by descent of
rigidified lines as in Proposition~\ref{ib:alb-pair}. To test what
flatness implies, take the product quotient with
\(E=E_\epsilon\) of Example~\ref{igusa:elliptic-tangent},
\(F=F_0\times\Spec R\) and \(c=(0,P)\), over
\(R=k[\epsilon]/(\epsilon^2)\). The fibration lifts.
The Picard formula of Example~\ref{ib:quot-igusa} is
\[
       \Pic^\tau_{X/R}\simeq
       (C_0^\vee)_R\times E_\epsilon^\vee[2].
\]
The factors are flat and the first is the canonical
abelian subscheme. The full Picard space is flat at
every point of this product. Indeed, the torsion locus is
open on the special fibre, being a union of components of
a group locally of finite type over a field. The special
fibre has the same underlying space as the relative Picard
space, and the condition defining the product is on
geometric fibres. Take the special point with first coordinate
zero and second coordinate \((0,1)\) under the principal
polarization. Its lift would give a solution of
\((y-1)^2=\epsilon\) in \(R\). Every square in \(R\)
belongs to \(k\), so the obstruction is nonzero at this point. In particular a downward
implication on the sheet from flatness alone to vanishing
would require an extra hypothesis. Smoothness at the point
suffices by infinitesimal lifting. In the proof of
\cite[Proposition~4.2, p.~32]{picard:EHSB} the use of
translation requires a lift \emph{after flat extension}.
Here one can take the finite faithfully flat extension
\(R[b]/(b^2-\epsilon)\) and \(y=1+b\).
For comparison, the
family of Proposition~\ref{igusa:off-diagonal} has flat
\(\Pic^\tau\) too, but fails the upper test.

There is a related qualification to point~(a) of the
editorial note \cite[p.~27, note~1]{picard:Letters}.
Among nontrivial lines killed by two, the ones relevant
to the nonvanishing are those \emph{outside} the neutral
component, as in Chai \cite[Corollary~2.2]{ib:chai-first}.
Indeed \(C_0\) is ordinary, being isogenous to \(F_0\).
A nonzero point of \(C_0^\vee[2](k)\) gives a nontrivial
line on \(X_0\), since \(a\) has a section induced by
\(0\in E_0\). Its Hodge Chern class vanishes, by
divisibility and additivity of \(d\log\). The example
above gives the complementary nonvanishing on the other
component for that surface. The obstruction is constant
on cosets modulo \(\Pic^0(k)\).

\Needspace{8\baselineskip}
\phantomsection\label{igusa:297}
\paragraph{The circled term on scan 297.}
On scan~297 (folio~296) use the letters of the diagram.
Here \(A=F_0\), \(A_1=C_0\), \(B=E_0\),
\(X=A\times B\) and \(Y=X_0\). Write
\(\varphi:A\to A_1\) for the quotient and \(q:X\to Y\)
for the cover. The hat means the dual abelian variety.
The product formula and restriction to the two factors
of the cover give
\[
 \Pic^\tau_Y=\widehat A_1\times\widehat B[2]
       \xrightarrow{\ q^*\ }
       \widehat A\times\widehat B[2],
       \qquad(m,n)\longmapsto(\varphi^\vee m,n).
\]
Here the target is the fixed part of \(\Pic^\tau_X\).
The kernel is \(\mu_2\). The map is surjective as an
fppf sheaf map, by duality for the isogeny or by
Lemma~\ref{igusa:picard-descent}. Thus the last
\(\mu_2\) drawn on the sheet cannot be a nonzero fppf
cokernel of this map. We leave the uncertain indices at
the foot of the sheet and the cancelled factor label open.

The differential \(d\varphi:t_A\to t_{A_1}\) is
invertible, since \(\varphi\) is \'etale. On the dual side
\(d(\varphi^\vee)\) has kernel \(\Lie\mu_2\) of
dimension one and is zero. The inclusion of
\(\widehat B[2]\) in \(\widehat B\) induces an
isomorphism on tangent spaces since \(d[2]=0\).
Consequently pullback from \(H^1(Y,\OO_Y)\) to
\(H^1(X,\OO_X)\) has the two entries \(0,1\) in
the order just used. Compare \S\ref{ib:quot-hodge},
where the translating and inverted factors are written
in the opposite order.

Translation-invariant vector fields on the cover descend
to a frame on \(Y\), since the signs on \(t_B\) coincide
in characteristic two. In this frame \(da\) is
\((d\varphi,0)\), and \(a^*\) on \(H^1(\OO)\) is
the inclusion of \(t_{\widehat A_1}\) in the product.
Hence the two maps from scan~294 have
\[
 \begin{aligned}
 \operatorname{im}v&=t_{\widehat A_1}\otimes t_{A_1},\\
 \operatorname{coker}v
      &\simeq H^1(B,\OO_B)\otimes t_A .
 \end{aligned}
\]
This is the line circled on the sheet. Pullback on
\(H^1(Y,T_Y)\) has image
\(t_{\widehat B}\otimes(t_A\oplus t_B)\), the two summands
written below the middle diagram. It acts by \(q^*\) on
the coefficient \(H^1(\OO)\) and preserves the frame. Identifying the circled line with
\(t_{\widehat B}\) alone would require a choice of basis of
\(t_A\). The composite of \(u\) with the projection onto
this line is surjective. Thus the directions preserving
the fibration form a hyperplane in the four-dimensional
tangent space. In the coordinates of
Theorem~\ref{igusa:hulls}, this is precisely \(s=0\) by
Theorem~\ref{igusa:criterion}. The calculation identifies
the hyperplane without choosing a normalization of \(s\).

\subsection{The classification of the deformations of bielliptic surfaces}
\label{igusa:partsch}

Partsch studies the deformations of bielliptic surfaces.  Those whose
Albanese fibration has a section are the quotients \((E\times F)/G\), where
\(G=\ZZ/d\) acts on \(E\) by automorphisms fixing the origin and on \(F\) by
translations, and \(X_0\) is the case \(p=d=2\)
\cite[\S6]{picard:Partsch}.  For this case his results and ours fit together
as follows.

The deformations that keep the Albanese fibration, with or without a
section, are described by
\cite[Theorem~4.4, pp.~89--90, and Proposition~6.2,
p.~99]{picard:Partsch}. Theorem~4.4 in the journal is
Theorem~4.3 of the preprint. By
Theorem~\ref{igusa:criterion} they are the deformations with \(Q=0\), and
their hull is \(W[[t,u,v]]\) (Remark~\ref{igusa:partsch-count}).

According to \cite[Proposition~6.6, pp.~102--103, and Theorem~6.7,
p.~104]{picard:Partsch} the
Albanese fibration extends to every deformation.
Theorem~\ref{igusa:criterion} gives the condition under which this holds: the
fibration extends exactly to the deformations with \(Q=0\).
Theorem~\ref{igusa:infinitesimal-obstruction} gives a first-order
deformation to which it does not extend; there the Albanese fibration of
\(X_0\) has a section.  Remark~\ref{igusa:partsch-count} names the step of
the proof at which the condition \(Q=0\) enters.  What every deformation
does carry is the morphism
\[
 \nu:X\longrightarrow F
\]
induced by the trace \(1+\sigma:A\to F\), which is invariant under
\(\tau=t_c\sigma\) because \((1+\sigma)c=0\).  On the special fiber \(\nu\)
is \([(e,f)]\mapsto2f\), the Albanese fibration followed by the isogeny
\(F_0/\langle P\rangle\to F_0\) induced by multiplication by two.  This
isogeny has kernel \(F_0[2]/\langle P\rangle\simeq\mu_2\), so it is purely
inseparable of degree two.

There is an earlier distinction on p.~102 of
\cite{picard:Partsch} concerning the order of the translations.
In the notation of Lemma~\ref{igusa:cover} one has
\[
 t_{-c}\tau=\sigma,\qquad
 \tau t_{-c}=t_{c-\sigma(c)}\sigma=t_{2c}\sigma .
\]
Thus only the first composite fixes zero automatically.
Even when the fibration extends, the second may move zero.
Over \(k[z]/(z^3)\) take the constant product with both
curves ordinary, \(\sigma=(-1,1)\) and \(c=(D,P)\), where
\(D\in E[4]^0\simeq\mu_4\) corresponds to \(1+z\).
The identification is by duality from an \'etale basis.
The action is free by translation on \(F\), and
\((1+\sigma)c=0\). Yet \(2D\) corresponds to \(1+z^2\ne1\).
Even changing the lifted origin by \(d\) reducing to zero
changes \(2c\) only by \((-4d_E,0)=0\), since two successive
doublings on the formal group have order at least four.
Taking the first composite gives the linear part without any
further condition on \(c\).

The second elliptic fibration of \(X_0\), over the projective line
\(E_0/\langle-1\rangle\), extends to every deformation, as stated in
\cite[Proposition~6.9]{picard:Partsch}.  Indeed the quotient map
\(\rho:A\to E\) satisfies \(\rho\tau=\iota\rho\) with
\(\iota(e)=\rho(c)-e\), so it induces a morphism from \(X\) to the quotient
of \(E\) by the involution \(\iota\).  After a finite flat extension of \(R\)
over which \(\rho(c)\) is divisible by two, \(\iota\) is conjugate to \(-1\)
by a translation.  The quotient of an elliptic curve by \(-1\) is the
projective line, through the coordinate \(x\) of a Weierstrass equation
\(y^2+a_1xy+a_3y=x^3+a_2x^2+a_4x+a_6\): a function \(a+by\), with \(a,b\)
functions of \(x\), is invariant under \((x,y)\mapsto(x,-y-a_1x-a_3)\) only
if \(2b=0\) and \(b(a_1x+a_3)=0\), and \(a_1x+a_3\) is not a zero divisor,
since \(a_1\) and \(a_3\) do not both vanish on the special fiber of a
smooth curve in residue characteristic two; the same computation applies in
the chart at infinity.  The formation of the quotient commutes with flat
base change.  Hence
\(E/\langle\iota\rangle\) is smooth and proper over \(R\) with special fiber
the projective line, and it is the projective line over \(R\).

The versal family of the deformations with \(Q=0\) is algebraized in
\cite[Proposition~6.8]{picard:Partsch} by a relatively ample divisor and
Grothendieck's existence theorem.
Proposition~\ref{igusa:effectivity} gives a projective family over the whole
hull by a direct construction.

The other bielliptic surfaces are outside the scope of this chapter, apart
from the count in Remark~\ref{igusa:partsch-count} for \((p,d)=(3,3)\) and
\((2,4)\).

\section{The canonical abelian subscheme and obstructed deformations}
\label{igusa:complements}

For a proper flat \(X/S\) such that \(\Pic^0_{X/S}\), the union of the
neutral components of the fibers, is proper over \(S\), Grothendieck
considers an abelian subscheme of \(\Pic_{X/S}\) with this underlying
set.  He states, with a sketch of the proof, that it is unique, calls it
the canonical abelian subscheme \(\Pic^{00}_{X/S}\), and states that when
it exists its dual carries a universal morphism from \(X\) to a torsor
under an abelian scheme
\cite[Th\'eor\`eme~3.3 and Remarques~3.4, pp.~237--239]{picard:FGA}.
Laurent and Schr\"oer prove that such a relative Albanese map exists if
and only if \(\Pic^\tau_{X/S}\) contains a family of maximal abelian
subvarieties
\cite[Definition~10.1 and Theorem~10.2]{picard:LaurentSchroer}.
For the deformations of a classical Igusa surface we now say exactly when
this happens.  The answer gives examples over every complete discrete
valuation ring of residue characteristic two.  We then read off from the
hulls of Theorem~\ref{igusa:hulls} that these surfaces have obstructed
deformations, which bears on a conjecture of Achinger and Zdanowicz and
on a question of Brantner and Taelman.  The last subsection describes,
for every proper flat commutative group scheme over a complete discrete
valuation ring with \(e\le p-1\), the closure of the neutral component of
the generic fiber, which is the only candidate for the canonical abelian
subscheme.

\begin{theorem}[When the Albanese fibration lifts]
\label{igusa:criterion}

Let \(X/R\) be a marked smooth proper deformation of \(X_0\) over an
Artinian local \(W\)-algebra \(R\) with residue field \(k\), and let
\((E,F,Q)\) be the data attached to its double cover by
Proposition~\ref{igusa:graph}.  The following conditions are equivalent.
\begin{enumerate}
\item[(a)] There are an abelian \(R\)-scheme \(B\) and a homomorphism
      \(B\to\Pic^\tau_{X/R}\) whose special fiber is the inclusion of
      \((\Pic^0_{X_0/k})_{\mathrm{red}}\).
\item[(b)] The Albanese fibration \(X_0\to F_0/\langle P\rangle\) lifts
      to a morphism from \(X\) to a smooth proper curve over \(R\).
\item[(c)] \(Q=0\).  Equivalently, \(A=E\times F\) with
      \(\sigma=(-1,1)\).
\end{enumerate}
Condition (a) holds if and only if the canonical abelian subscheme
\(\Pic^{00}_{X/R}\) exists.  A local homomorphism from one of the hulls
of Theorem~\ref{igusa:hulls} to \(R\) induces a deformation with these
properties if and only if it sends \(s\) to zero.  These deformations
are thus parametrized by \(W[[t,u,v]]\).
\end{theorem}
\sourcecredit{The equivalence of (a) and (b) is a case of Grothendieck's correspondence between morphisms to torsors under abelian schemes and homomorphisms from the dual abelian scheme to the Picard scheme \cite[Th\'eor\`eme~3.3(iii) and its proof, pp.~237--238]{picard:FGA}, and of \cite[Theorem~10.2]{picard:LaurentSchroer}. That they hold exactly when \(Q=0\) is proved here. The deformations with (b) are the fibered deformations of Partsch \cite[\S6]{picard:Partsch}; see Remark~\ref{igusa:partsch-count}.}

The implications from (c) to (b) and from (b) to (a) are
constructions.  For the implication from (a) to (c) we dualize the
homomorphism of (a) to a homomorphism \(g:A\to C\) of abelian schemes and
show by rigidity that it kills the image of \(1-\sigma\).  The kernel of
\(g\) on \(F\) is then an \'etale group scheme which contains the image
of \(h_Q\), and a homomorphism to an \'etale group scheme that vanishes
on the special fiber vanishes.

\begin{proof}\leavevmode\phantomsection\label{igusa:criterion:proof}\ignorespaces
Suppose (c).  Then the graph of \(h_Q\) is \(E[2]\times0\), and
\((e,f)\mapsto(2e,f)\) identifies \(A\) with \(E\times F\) and
\(\sigma\) with \((-1,1)\); conversely this form of \((A,\sigma)\) gives
\(h_Q=0\).  Write \(c=(c_E,c_F)\).  Then
\((1+\sigma)c=(0,2c_F)\), so \(2c_F=0\).  Since \(c_F\) reduces to
\(P\ne0\), the sections \(0\) and \(c_F\) are disjoint, and
\(\langle c_F\rangle\subset F\) is a finite étale subgroup of order two.
The morphism
\[
 E\times F\longrightarrow F/\langle c_F\rangle,\qquad (e,f)\longmapsto[f],
\]
is invariant under \(\tau(e,f)=(-e+c_E,f+c_F)\).  It descends to \(X\)
and lifts the Albanese fibration.  This is (b).

That (b) implies (a) was shown at the end of the proof of
Theorem~\ref{igusa:infinitesimal-obstruction}: a section makes the curve
\(C\) elliptic, and pullback of line bundles is a homomorphism
\(C^\vee\to\Pic^\tau_{X/R}\) with the required special fiber.

Suppose (a).  Compose \(B\to\Pic^\tau_{X/R}\) with pullback to the double
cover, \(\Pic^\tau_{X/R}\to A^\vee\), and dualize.  This gives a
homomorphism of abelian schemes
\[
 g:A\longrightarrow C=B^\vee,\qquad g_k(e,f)=\varphi(f),
\]
where \(\varphi:F_0\to F_0/\langle P\rangle\) is the quotient isogeny;
the special fiber is the dual of the map \(h_0\) in the proof of
Theorem~\ref{igusa:infinitesimal-obstruction}.  The homomorphisms
\(g\sigma\) and \(g\) have the same special fiber, so they are equal by
rigidity \cite[Lemma~1.1.3, part~2), pp.~141--142]{picard:Katz}.
Recall from the proof of Proposition~\ref{igusa:graph} that
\(1-\sigma=a\rho\), where \(\rho:A\to E\) is the quotient map and
\(a:E\to A\) satisfies \(\rho a=[2]\).  From \(g(1-\sigma)=0\), and
because \(\rho\) is an epimorphism of fppf sheaves, we get \(ga=0\).

The restriction \(g|_F:F\to C\) lifts \(\varphi\).  It is a homomorphism
of elliptic curves over \(R\) whose special fiber is finite and flat of
degree two.  By the fiberwise criterion of flatness it is flat, and
being proper and quasi-finite it is finite.  Its kernel \(N\) is a
finite locally free group scheme of rank two with special fiber
\(\langle P\rangle\), which is étale.  So \(N\) is étale over \(R\).

Let \(e\) be a point of \(E[2]\).  Then \(\rho a(e)=2e=0\), so \(a(e)\)
lies in \(F\), and \(g(a(e))=0\), so \(a(e)\) lies in \(N\).  Hence
\(h=-a|_{E[2]}\) is a homomorphism \(E[2]\to N\).  Its special fiber is
zero, because \(a_k(e)=(2e,0)\).  A morphism from an \(R\)-scheme to an
étale \(R\)-scheme is determined by its special fiber.  So \(h=0\), which
is (c).

A homomorphism as in (a) is proper, and its special fiber is a
closed immersion.  So it is finite, and the cokernel of the map it
induces on structure sheaves is a coherent sheaf which vanishes modulo
the maximal ideal of \(R\), hence vanishes.  Thus the homomorphism is a
closed immersion.  Its image is an abelian subscheme of \(\Pic_{X/R}\)
whose underlying space is the neutral component of the fiber, that is,
the canonical abelian subscheme.  Conversely the inclusion of
\(\Pic^{00}_{X/R}\) is a homomorphism as in (a).

In both rings of Lemma~\ref{igusa:two-torsion} the point \(Q\) is the
point of the formal group with coordinate \(s\): it is \(1+s\) in
\(\mu_2\) in the ordinary case, and \(s=X/Y\) in the supersingular case.
So \(Q=0\) means \(s=0\), and the quotient of either hull by \(s\) is
\(W[[t,u,v]]\).
\end{proof}

\begin{remark}[The count of tangent directions]
\label{igusa:partsch-count}
Theorem~\ref{igusa:criterion} identifies the deformations with \(Q=0\)
with the fibered deformations of \cite[\S6]{picard:Partsch}, and it
accounts for a count made there.  Partsch gives
\(W[[t_E]]\widehat\otimes_W W[[q-1]][\sqrt q\,]\)
as the hull of the Jacobian deformations for \(p=d=2\) \cite[\S6.1.2 and Proposition~6.2, p.~99, preprint p.~15]{picard:Partsch}.
With \(x=\sqrt q-1\) we have \(q-1=2x+x^2\), so
\(W[[q-1]][\sqrt q\,]=W[[x]]\): this hull is \(W[[t_E,x]]\), and its
tangent space has dimension two.  The fibered deformations have
\(h^1(C_0,\Lie(X_0/C_0))=1\) more tangent directions, where
\(C_0=F_0/\langle P\rangle\)
\cite[Theorem~4.4 and Proposition~6.1]{picard:Partsch}.
That makes three, in agreement with \(W[[t,u,v]]\), whereas
\(h^1(X_0,\Theta_{X_0})=4\).  So in the equality
\(h^1(\Theta)-\dim\mathrm{Jac}(k[\epsilon])=h^1(C_0,\Lie(X_0/C_0))\),
stated after \cite[Proposition~6.2]{picard:Partsch} for all cases and
used to compare fibered and arbitrary deformations, the left side is two
and the right side is one when \(p=d=2\): the fourth direction is \(s\).
Accordingly the statement that the
Albanese fibration extends to every deformation
\cite[Proposition~6.6, pp.~102--103, preprint pp.~17--18]{picard:Partsch} holds for the deformations with
\(Q=0\).  Its proof reduces the extension to the vanishing of the trace
\(1+\sigma\) on \(A[2]\). On p.~103 the maps induced by the
trace on the graded pieces of \(A[2]\) are tested separately.
A map between different pieces can remain. Indeed,
\(1+\sigma=[2]-a\rho\), so on \(A[2]\) the trace is \(h_Q\rho\),
a homomorphism to \(\mu_2\) that vanishes on the special fiber.
The map \(A[2]\to E[2]\) is fppf surjective by correcting a lift
by a half of its double in \(F\). For ordinary \(E_0\) the
restriction of \(h_Q\) to \(E[2]^0\simeq\mu_2\) is zero by
Cartier duality and \'etale rigidity, leaving a map from
\(E[2]^{\mathrm{et}}\) into \(F[2]^0\).  Such a homomorphism need
not vanish, as in Example~\ref{igusa:finite-group-rigidity}, and this
one vanishes exactly when \(Q=0\).

Now use \(X_0=(E_0\times F_0)/G\) for the Jacobian
bielliptic surfaces of \cite[\S6]{picard:Partsch}
with \((p,d)=(3,3)\) or \((2,4)\), and \(C_0=F_0/G\). The cyclic group of order \(d\)
acts trivially on each tangent line, since \(d\) is a power of \(p\).
Thus the two invariant vector fields descend, and for the fibration
\(a:X_0\to C_0\) the sheaf \(R^1a_*\OO_{X_0}\) is trivial by
the same argument on \(H^1(E_0,\OO)\). Leray gives \(h^1(\OO)=2\).
In the descended frame \(da\) is projection followed by an
isomorphism. As on scan~294, the image of \(H^1(da)\) has
dimension two and \(a^*H^1(C_0,T_{C_0})\) has dimension one.
Hence the fibered directions form a hyperplane of dimension
three in \(H^1(\Theta)\). Theorem~4.4 and Proposition~6.1
of \cite{picard:Partsch} give one direction beyond the Jacobian ones.

This agrees with the tangent spaces of the rings in
\cite[Proposition~6.2, pp.~99--100]{picard:Partsch}.
The factor \(W[[q-1]][\sqrt[d]{q}\,]=W[[\sqrt[d]{q}-1]]\)
contributes one direction. The other factor is \(W[\pi]\)
with \(\pi^2=3\), or \(W[i]\) with \(i^2=-1\).
Modulo \(p\) its parameter \(\pi\) or \(i-1\) has square zero
and contributes one more. Thus the count for \(p=d=3\) on
p.~100 becomes two for Jacobian deformations and three
for fibered ones. We use only the tangent spaces here and
do not classify the remaining deformations.
\end{remark}

\begin{corollary}[Every complete discrete valuation ring]
\label{igusa:every-trait}

Let \(R\) be a complete discrete valuation ring which is a
\(W\)-algebra with residue field \(k\); its characteristic may be zero
or two.  There is a smooth projective \(R\)-scheme \(\mathcal X\) whose
special fiber is a classical Igusa surface, such that
\(\Pic^\tau_{\mathcal X/R}\) is flat over \(R\), while
\(\Pic_{\mathcal X/R}\) has no abelian subscheme whose geometric fibers
are the reduced neutral components of the fibers of
\(\Pic_{\mathcal X/R}\).
\end{corollary}
\sourcecredit{For a proper flat scheme over a complete mixed-characteristic discrete valuation ring with algebraically closed residue field, Raynaud proved that such an abelian subscheme exists whenever the absolute ramification index satisfies \(e<p-1\) and the special fiber is normal, and gave for every \(p\) and every \(e\ge p-1\) a smooth proper scheme for which it does not exist; its relative dimension is \(p+1\) in the simplest case \cite[Th\'eor\`eme~4.1.3, Remarque~4.1.4 and \S4.3, pp.~133--135 and 139--142]{degree:Raynaud}. His rings have characteristic zero. The corollary gives surfaces for \(p=2\), where every \(e\) is at least \(p-1\), and includes the rings of characteristic two.}

\begin{proof}\leavevmode\phantomsection\label{igusa:every-trait:proof}\ignorespaces
Suppose first that \(R\) has characteristic zero.  Take the base change
to \(R\) of the family \(\mathcal X/W\) of
Theorem~\ref{igusa:trait-obstruction}.  Flatness of the torsion Picard
scheme is preserved.  The proof of that theorem uses only that the base
is connected and that the restriction degrees on the geometric generic
fiber and on the special fiber are four and two; both remain true
over \(R\).

Suppose now that \(R\) has characteristic two, and let \(\pi\) be a
uniformizer.  Let \(E/R\) be the curve \(E_t\) of
Lemma~\ref{igusa:two-torsion} at \(t=\pi^2\),
\[
 E:\ y^2+\pi^2xy+y=x^3,\qquad Q=[\pi:1:\pi^3].
\]
Its discriminant \(\pi^6-27\) is a unit, and its special fiber is the
supersingular curve \(y^2+y=x^3\).  The point \(Q\) is the point
\(s=\pi\) of the formal group: in characteristic two
\(w=\pi^3\) solves \(w(1+ts+w)=s^3\), and
\(s^4-ts^2-2s=\pi^4-\pi^4=0\).  So \(Q\) is a point of \(E[2](R)\), it
reduces to the origin, and it is not zero.  Let \(F=F_0\otimes_kR\) with
its point \(P\), for an ordinary elliptic curve \(F_0\) over \(k\).
Identify \(E\) with its dual, and let \((A,\sigma)\) be the abelian
scheme with involution attached to \((E,F,Q)\) in
Proposition~\ref{igusa:graph}. Here \(F[2]^0\simeq\mu_2\)
is pulled back from \(k\), so the graph quotient works over \(R\).  Let \(c\) be the image of \((0,P)\).  Then
\(2c=0\) and \(\sigma(c)=c\), so \(\tau=t_c\sigma\) is an involution.
Its fixed locus is closed in the proper \(R\)-scheme \(A\) and has
empty special fiber, so \(\tau\) is free.  As in the proof of
Proposition~\ref{igusa:effectivity}, the quotient
\(\mathcal X=A/\langle\tau\rangle\) is smooth and projective over \(R\).
Its special fiber is the classical Igusa surface of \(E_k\), \(F_0\) and
\(P\), since \(Q_k=0\).  Lemmas~\ref{igusa:dual-fixed} and
\ref{igusa:picard-descent} hold over \(R\) and show that
\(\Pic^\tau_{\mathcal X/R}\to F^\vee\) is finite locally free of rank
eight.

Let \(B\subset\Pic_{\mathcal X/R}\) be an abelian subscheme whose
geometric fibers are the reduced neutral components.  For every
\(n\ge1\) the reduction of \(\mathcal X\) modulo \(\pi^n\) is a marked
deformation of its special fiber with data \((E,F,Q)\) modulo \(\pi^n\),
and the reduction of \(B\) satisfies (a) of
Theorem~\ref{igusa:criterion}.  Hence \(Q\) vanishes modulo \(\pi^n\)
for every \(n\), and \(Q=0\).  This is a contradiction.
\end{proof}

In characteristic two the supersingular curve is needed.  Let \(R\) be a
complete discrete valuation ring of characteristic two and \(X/R\) a
smooth proper scheme whose special fiber is a classical Igusa surface
with \(E_0\) ordinary.  Choose the lifted cover, origin and Tate bases compatibly
at all finite levels. By uniqueness of \(F\) and formation of the
graph, the points \(Q\) modulo the powers of \(\pi\) are
compatible. They give a point of \(\mu_2(R)\), necessarily
\(1\) since \(R\) is reduced.  So the conditions of
Theorem~\ref{igusa:criterion} hold modulo every power of \(\pi\).
Hence the canonical abelian subscheme exists over \(R\).  Indeed, the
canonical abelian subschemes \(B_n\) of the reductions modulo \(\pi^n\)
are unique, hence compatible.  They are elliptic curves, and the origin
is an ample divisor, so they are the reductions of an elliptic curve
\(B\) over \(R\).  As \(k\) is algebraically closed, \(X\) has a section,
and the inclusions of the \(B_n\) are given by compatible rigidified line
bundles on the reductions of \(X\times_RB\).  By Grothendieck's existence
theorem these come from a line bundle on \(X\times_RB\), that is, from a
morphism \(B\to\Pic_{X/R}\). It lands in the open
\(\Pic^\tau\), since the complement has closed inverse image
in the proper \(B\) missing the special fiber. This target is
separated by \cite[Proposition~2.3(i)]{picard:LaurentSchroer}.
The group law holds by formal existence applied to the two
rigidified lines over \(X\times_R B\times_R B\).
The kernel is proper with trivial special fiber, hence finite
and trivial by the augmentation argument of
Proposition~\ref{igusa:fixed-elliptic}. Thus the map is a
proper monomorphism, hence a closed immersion. On both
geometric fibers its image is the reduced neutral component.
Indeed the first Betti number is two on the special fiber
by the Albanese calculation, so also on the generic fiber
by smooth proper base change. Both Picard varieties therefore
have dimension one.

\begin{proposition}[Hodge numbers and de Rham cohomology]
\label{igusa:hodge-de-rham}

Let \(X_0\) be a classical Igusa surface, with \(E_0\) ordinary or
supersingular.  Then \(\Omega^1_{X_0/k}\) is free of rank two, and
\[
 h^{10}=h^{01}=2,\qquad h^{20}=h^{02}=1,\qquad h^{11}=4 .
\]
The other Hodge numbers follow by Serre duality.  The de Rham
cohomology has dimensions \(1,4,6,4,1\), and the Hodge to de Rham
spectral sequence of \(X_0\) degenerates at \(E_1\).
\end{proposition}
\sourcecredit{That the tangent bundle is trivial goes back to Igusa; see the introduction of \cite[p.~191]{picard:MS}. The numbers \(h^0(\Omega^1)=2\), \(h^1(\Omega^1)=4\) and \(h^1_{\mathrm{dR}}=4\) are in Lang's table for the hyperelliptic surfaces in characteristic two \cite[Theorem~4.11, p.~497]{picard:Lang79}. The proposition, with \(E_0\) arbitrary, is \cite[Propositions~1.2(i),(iii) and~1.5, pp.~1--4]{picard:Chai}, with the proof given below; for \(E_0=F_0\) ordinary it is also \cite[Propositions~2.1 and~2.2]{picard:Zock}. In Kroon's classification these are the ordinary bielliptic surfaces of type (a1) \cite[Definition~3.4.9, Remark~3.4.11, Remark~7.2.4 and Corollary~7.2.7]{picard:Kroon}. Here his term \emph{ordinary} means that the Albanese map is smooth. It allows supersingular \(E_0\).}

\begin{proof}\leavevmode\phantomsection\label{igusa:hodge-de-rham:proof}\ignorespaces
The sheaf \(\Omega^1_{A_0/k}\) is free on the invariant forms
\(\omega_E,\omega_F\).  Translations fix them, and
\((-1)^*\omega_E=-\omega_E=\omega_E\) in characteristic two.  Both forms
are invariant under the free involution \(\tau_0\) and descend, so
\(\Omega^1_{X_0/k}\simeq\OO^2\) and \(\omega_{X_0}\simeq\OO\).  Thus
\(h^{10}=2\) and \(h^{20}=1\), Serre duality gives \(h^{02}=1\), the
equality \(\chi(\OO_{X_0})=\chi(\OO_{A_0})/2=0\) gives \(h^{01}=2\), and
\(h^{11}=2h^{01}=4\).

Let \(G=\langle\tau_0\rangle\).  The cover \(A_0\to X_0\) is an étale
\(G\)-torsor, which gives a spectral sequence
\[
 E_2^{ij}=H^i\bigl(G,H^j_{\mathrm{dR}}(A_0/k)\bigr)\Longrightarrow
 H^{i+j}_{\mathrm{dR}}(X_0/k).
\]
Translations act trivially on the de Rham cohomology of \(A_0\), since
a morphism from the proper connected variety \(A_0\) to a linear group
is constant, and \(-1\) acts on \(H^1_{\mathrm{dR}}(E_0/k)\) as
\(-1=1\).  So \(G\) acts trivially on \(H^1_{\mathrm{dR}}(A_0/k)\), of
dimension four, and
\[
 E_2^{01}=k^4,\qquad E_2^{10}=H^1(G,k)=k,\qquad E_2^{20}=H^2(G,k)=k .
\]
The term \(E_2^{10}\) survives, and the kernel of
\(E_2^{01}\to E_2^{20}\) has dimension at least three, hence
\(h^1_{\mathrm{dR}}(X_0)\ge4\).  The Hodge spectral sequence gives
\(h^1_{\mathrm{dR}}\le h^{10}+h^{01}=4\).  So \(h^1_{\mathrm{dR}}=4\),
and \(h^3_{\mathrm{dR}}=4\) by duality.  The alternating sum of the
\(h^n_{\mathrm{dR}}\) equals that of the Hodge numbers, which is zero,
so \(h^2_{\mathrm{dR}}=6=h^{20}+h^{11}+h^{02}\).  Equality in every
degree is degeneration at \(E_1\).
\end{proof}

\Needspace{7\baselineskip}
\phantomsection\label{igusa:cup-jets}
\paragraph{When is cup product alternating?}
Kass asks which tangent vectors of the Picard scheme of
the fixed surface lift to every order, and which fail at
order two \cite[\S6, pp.~12--13]{comp:kass}. The answer
also determines the pairing in Chai
\cite[Proposition~1.2(ii), pp.~1--2, file with suffix
\texttt{v2}]{picard:Chai}. Multiplication by the global
forms gives the first isomorphism there because the
forms trivialize the sheaves. For the second, a volume
form identifies \(H^2(\OO_{X_0})\) with \(k\) by trace.
Serre duality makes the cup pairing on \(H^1(\OO_{X_0})\)
perfect. To pass to the exterior square one must also
test the diagonal in characteristic two.

Put \(A_m=k[z]/(z^{m+1})\). On ordered intersections
of an affine open cover let \(1+zu_{ij}\) represent the
line over \(A_1\) corresponding to \(u\in H^1(\OO_{X_0})\).
A lift over \(A_2\) has transitions
\(1+zu_{ij}+z^2b_{ij}\). On triples they give
\[
 b_{ij}+b_{jk}-b_{ik}=u_{ij}u_{jk}.
\]
Thus a lift exists exactly when \(u\smile u=0\).
Indeed the intersections are affine, the local frames
lift there and a change of frames replaces the cocycle
by a cohomologous one. Rigidification at a point of
\(X_0\) identifies the test with lifting a Picard point.

By Jensen \cite[Example~2.2, p.~205]{picard:Jensen}
and Example~\ref{ib:quot-igusa} we have
\[
 \Pic^\tau_{X_0/k}=C_0^\vee\times E_0^\vee[2],
 \qquad
 H^1(\OO_{X_0})=U_C\oplus U_E
\]
with \(U_C,U_E\) the respective tangent lines.
Every vector of \(U_C\) lifts to a formal arc by
smoothness. In a parameter \(s\) at zero the second
factor has equation \(s^2=0\) for ordinary \(E_0\)
and \(s^4=0\) for supersingular \(E_0\), by the
height of the formal group. For a nonzero component
in \(U_E\), write \(s=\lambda z+\cdots\).
For the respective exponents \(d=2,4\), the leading
term of \(s^d\) is \(\lambda^d z^d\),
so the first impossible order is \(m=d\), respectively
two and four. This gives the two answers for the equal
ordinary factors in Kass and explains the change for
a supersingular inverted factor.

Take generators \(c,e\) of \(U_C,U_E\). Since \(c\)
comes from a curve, \(c\smile c=0\). By perfectness
we may normalize \(c\smile e=1\). The matrix and
the square are therefore
\[
 \begin{pmatrix}0&1\\1&\delta\end{pmatrix},
 \qquad (xc+ye)\smile(xc+ye)=\delta y^2 .
\]
Here \(\delta\ne0\) exactly for ordinary \(E_0\).
The exterior-square isomorphism holds for supersingular
\(E_0\). For ordinary \(E_0\) cup product does not
factor through the exterior square. The proof of
\cite[Theorem~2.4(ii), p.~6]{picard:Chai} needs only
perfectness, which also gives \(U_C^\perp=U_C\).

\paragraph{Seeing the missing direction to second order.}
Suppose \(E_0\) ordinary. Return to the universal
first-order deformation over \(S_1\) in
\S\ref{igusa:chai} and take \(L\) on the other
component of \(\Pic^\tau_{X_0/k}\). Write \(P'\) for
the corresponding open and closed component over \(S_1\).
For \(v\in I_1^\vee\) pull the family back by
\(k\oplus I_1\to A_2\), \(i\mapsto v(i)z^2\)
for \(i\in I_1\). Over \(A_1\) the surface is constant.
Prescribe a motion \(u=xc+ye\) of \(L\) there, using
translation by \(L\). The lifting condition over \(A_2\) is
\[
 u\smile u+\mathrm{KS}(v)\smile c_1^{\mathrm{Hdg}}(L)=0
 \quad\text{in }H^2(\OO_{X_0}),
\]
where the second product contracts the Kodaira--Spencer
class with the Hodge Chern class as on
\hyperref[igusa:294]{scan~294}. Indeed, in local
trivializations of the surface the changes on functions are
\(1+z^2D_{ij}\). For transitions
\(g_{ij}(1+zu_{ij}+z^2b_{ij})\), transporting the
second factor on a triple adds precisely
\(D_{ij}(g_{jk})/g_{jk}\) to the preceding cocycle.
The term involving \(D_{ij}(u_{jk})\) has degree three.
This computes the quadratic term directly. Compare
\cite[Corollary~1.14, p.~12]{ib:ogus79} for the linear term.

For each \(v\) the equation determines \(y\) uniquely
since \(k\) is perfect and \(\delta\ne0\). The coefficient
\(x\) is free. The resulting point lies in \(P'\) because
its closed point does. If \(P'\to S_1\) factored through
a proper closed subscheme as proposed in
\cite[Remark~(1), p.~7]{picard:Chai}, a nonzero
\(i\in I_1\) would vanish on every such point.
Taking \(v(i)\ne0\) gives a contradiction. This proves
nonfactorization directly, independently of the flatness
argument of Claude Fable~5.2 in
\cite[\S9.1, pp.~28--29]{ib:igusa23}. Each of these maps
to \(S_1\) has zero tangent map. They furnish neither
a section nor a criterion for flatness.

\begin{theorem}[Obstructed deformations]
\label{igusa:obstructed}

Let \(X_0\) be a classical Igusa surface.
\begin{enumerate}
\item The functor of marked deformations of \(X_0\) over Artinian local
      \(W\)-algebras with residue field \(k\) is not formally smooth.
      Neither is its restriction to \(k\)-algebras.
\item If \(E_0\) is ordinary, a deformation of \(X_0\) over
      \(k[\epsilon]/(\epsilon^2)\) with \(Q\ne0\) does not extend over
      \(k[\epsilon]/(\epsilon^3)\).  The surface of
      Theorem~\ref{igusa:infinitesimal-obstruction} is one.
\item If \(E_0\) and \(F_0\) are ordinary, then Frobenius is bijective
      on \(H^2(X_0,\OO_{X_0})\), and \(H^j(X_0,B^i)=0\) for all \(i\) and
      \(j\), where \(B^i\subset\Omega^i_{X_0/k}\) is the sheaf of exact
      forms.
\end{enumerate}
\end{theorem}
\sourcecredit{Zock stated (1) for \(E_0=F_0\) ordinary \cite[Corollary~3.5]{picard:Zock}.  The identification of all deformations with the fibered ones in his Proposition~3.1 uses \cite[Proposition~6.6]{picard:Partsch}. The test of smoothness in his Proposition~3.3 uses the ring \(W[[q-1]][\sqrt q\,]\) \cite[pp.~5--6]{picard:Zock}. The finite map to the \(q\)-line is ramified on the special fiber, whereas the source is formally smooth over \(W\) in the parameter \(\sqrt q-1\).  By Theorem~\ref{igusa:criterion} and Remark~\ref{igusa:partsch-count} the fibered deformations are unobstructed, with ring \(W[[t,u,v]]\), and the obstruction lies in the direction \(s\) transverse to them.  His conclusion holds, by Theorem~\ref{igusa:hulls}. Part (3) uses \cite[Lemma~1.1, pp.~193--194]{picard:MS}. The introduction there gives the example with the same ordinary curve in both factors, in the opposite order of coordinates. For \(E_0\) ordinary, that Frobenius is bijective on \(H^i(X_0,\OO)\) for every \(i\) is \cite[Proposition~1.6(i), pp.~4--5]{picard:Chai}.}

\begin{proof}\leavevmode\phantomsection\label{igusa:obstructed:proof}\ignorespaces
Let \(H\) be the hull of Theorem~\ref{igusa:hulls}, so that
\(\Hom_W(H,-)\) maps to the deformation functor by a formally smooth
transformation which is bijective on tangent spaces.  If the deformation
functor were formally smooth, \(\Hom_W(H,-)\) would be too, and \(H\)
would be a ring of power series over \(W\).  Then \(H/2H\) would be a
ring of power series over \(k\).  But \(H/2H\) is
\(k[[t,s,u,v]]/(s^2)\) or \(k[[t,s,u,v]]/(s^4-ts^2)\), and neither is
reduced.  Nonzero elements of square zero in the two rings are
\(s\) and \(s(s^2-t)\), respectively. In the second ring the
square is a multiple of \(s^2(s^2-t)\), while the element
itself is not. The ring \(H/2H\) is a hull for the restriction to
\(k\)-algebras, which gives the second sentence of (1).

For (2), let \(\xi\) be the deformation, induced by
\(\phi:H\to k[\epsilon]/(\epsilon^2)\).  By
Theorem~\ref{igusa:criterion}, \(\phi(s)=b\epsilon\) with \(b\ne0\).
If \(\xi\) extended over \(k[\epsilon]/(\epsilon^3)\), formal smoothness
of the transformation would give a lift
\(\phi':H\to k[\epsilon]/(\epsilon^3)\) of \(\phi\).  But
\(\phi'(s)=b\epsilon+a\epsilon^2\) has
\(\phi'(s)^2+2\phi'(s)=b^2\epsilon^2\ne0\).  For the surface of
Theorem~\ref{igusa:infinitesimal-obstruction} condition (a) of
Theorem~\ref{igusa:criterion} fails, hence \(Q\ne0\).

For comparison, in the supersingular hull set \(t=u=v=0\)
and \(s=z\) over \(k[z]/(z^4)\). This gives a deformation by
Theorem~\ref{igusa:hulls}. It cannot lift to \(k[z]/(z^5)\).
Formal smoothness of the hull map would again lift the chosen
parameters, and every such lift has
\(s^4-ts^2=z^4\ne0\). This exhibits the higher obstruction
in (1) with a fixed choice of the lower order deformation.

For (3), write \(\pi:A_0\to X_0\) for the double cover.
The trace \(a\mapsto a+\tau_0^*a\) from \(\pi_*\OO_{A_0}\)
to \(\OO_{X_0}\) commutes with squaring. Its map on \(H^2\)
is dual to
\[
  \pi^*:H^0(X_0,\omega_{X_0})\longrightarrow
             H^0(A_0,\omega_{A_0}).
\]
Indeed the cover is finite \'etale, so the trace pairing
identifies \(\pi_*\OO_{A_0}\) with its dual and trace is
evaluation against the unit. The displayed pullback carries
the descended volume form to \(\omega_E\wedge\omega_F\)
by Proposition~\ref{igusa:hodge-de-rham}. It is therefore
an isomorphism of lines. Pullback followed by trace on
functions would give multiplication by two, hence zero.
Frobenius is bijective on
\(H^2(A_0,\OO)=H^1(E_0,\OO)\otimes H^1(F_0,\OO)\)
because both curves are ordinary. Via trace it is
bijective on \(H^2(X_0,\OO)\).

Here is the surface case of the criterion of Mehta and
Srinivas \cite[Lemma~1.1, pp.~193--194]{picard:MS}.
Write \(X=X_0\), \(\omega=\Omega^2_{X/k}\) and \(F\)
for absolute Frobenius. Give the exact forms \(B^r\)
their module structure inside \(F_*\Omega^r_{X/k}\).
Over the perfect field \(k\) we use the absolute form
of the Cartier operator \(C\). The sequences
\[
 \begin{aligned}
 0&\longrightarrow\OO_X\xrightarrow{F^\#}F_*\OO_X
        \xrightarrow{d}B^1\longrightarrow0,\\
 0&\longrightarrow B^2\longrightarrow F_*\omega
        \xrightarrow{C}\omega\longrightarrow0
 \end{aligned}
\]
are dual under \(\mathcal{H}om_X(-,\omega)\). The
perfect pairing is \((f,\eta)\mapsto C(f\eta)\),
since \(C\) is the trace for finite flat Frobenius.
Duality on cohomology makes \(H^0(C)\) bijective.
As \(\omega\) is trivial, a preimage of a generator
splits the second sequence, hence the first splits too.
Now \(F_*\OO_X\) and \(\OO_X\) have cohomology of
the same dimensions over \(k\), and likewise for
\(F_*\omega\) and \(\omega\). The two splittings imply
\(H^j(X,B^1)=H^j(X,B^2)=0\) for all \(j\). These
are all the possible positive degrees of exact forms.

Conversely, vanishing for \(B^1\) gives bijectivity
on coherent cohomology by the first sequence.
For the higher-dimensional criterion in the same lemma,
Mehta and Srinivas use the triviality of the entire
cotangent bundle. Vanishing for \(B^1\) lifts a basis
of global one-forms through Cartier on closed forms.
Their wedge products split Cartier in every degree.
The dual sequences then give vanishing for the successive
\(B^r\) by induction. Our argument with the two displayed
sequences uses the fact that the dimension is two.
\end{proof}

\subsection{Two questions on varieties with trivial canonical bundle}
\label{igusa:two-questions}

Achinger and Zdanowicz asked whether a smooth projective
variety of dimension \(d\) with trivial canonical class over
an algebraically closed field \(k\) of characteristic \(p>0\)
has unobstructed deformations over \(W=W(k)\) whenever
Frobenius is bijective on \(H^d(X,\OO_X)\)
\cite[Conjecture~1.1.1, pp.~1--2]{picard:AZ}. Brantner and
Taelman prove mixed characteristic unobstructedness for
a smooth proper geometrically irreducible scheme with
trivial canonical bundle over a perfect field of positive
characteristic if its Hodge to de Rham spectral sequence
degenerates at \(E_1\) and its crystalline cohomology over
\(W\) is torsion-free \cite[Theorem~A and Corollary~7.19,
also Theorem~7.16 for a sharper criterion]{picard:BT}.
In Remark~1.1 they mention that they knew no
example of degeneration with obstructed deformations
and trivial canonical bundle.

There are two different lifting tests here. For the surface,
Zock gave the example \(E_0=F_0\) ordinary
\cite[Corollary~3.5]{picard:Zock}. Remark~\ref{igusa:partsch-count} and
the proof of Theorem~\ref{igusa:obstructed} locate
the obstruction on the surface. For the threefold, Ward gives the
following mixed characteristic counterexample to the
conjecture and answer to Brantner and Taelman
\cite[Theorem~B and Appendix~A]{picard:Ward}.

\Needspace{7\baselineskip}
\phantomsection\label{igusa:ward}
\paragraph{The extendable lifts of the threefold.}
Here \(k=\overline{\mathbf F}_3\), \(W=W(k)\) and \(W_n=W/3^n\).
Take the smooth projective threefold \(X\) of Addington
and Bragg \cite[Convention~2.1(a) and Proposition~2.2]{picard:AB}.
Its canonical bundle is trivial, \(h^i(\OO_X)\), in order,
are \(1,0,0,1\), and \(h^i(T_X)\) are \(1,8,7,0\).
It resolves the intersection \(Y\) of the cubics
\(f=f_p\) and \(\sigma f\) in \(\mathbf P^5\) by taking
the graph of a pencil of sextics. Here the subscript
\(p=(1:\alpha+1:-\alpha:-\alpha)\) denotes the parameter
of their pencil construction, with \(\alpha^2=\alpha+1\)
over \(\mathbf F_3\).

Addington and Bragg lift the equations
\cite[proof of Proposition~3.1]{picard:AB}. To see explicitly
why the graph specializes correctly, lift \(\alpha\) to \(i-1\)
with \(i^2=-1\), as in their Convention~2.1(b). Such a root \(i\)
lifting \(\alpha+1\) exists by Hensel's lemma. Take the
schematic closure of the generic graph over \(W\). It is flat,
since its local rings have no \(3\)-torsion. The two cubics
give a flat complete intersection near the special fiber by
the regular sequence criterion. Thus on the open of definition
of the pencil the graph specializes to the graph there,
and the special fiber of the closure contains \(X\).
The resolutions in the proof of Proposition~2.2(c) over
\(\mathbf C\) and \(k\) have the same bidegrees. The generic
graph and the complex one are obtained by field extension
from the same graph over \(\mathbf Q(i)\). Thus the special
fiber and \(X\) have equal Hilbert polynomials for
\(\OO(1,1)\). The ideal of \(X\) in the special fiber has
zero Hilbert polynomial, so vanishes. This gives a projective
\(W\)-lift. Deligne and Illusie
\cite[Corollaries~2.3--2.4, pp.~254--256]{ib:di87}
give degeneration at \(E_1\) already from the lift to
\(W_2\), as used in \cite[proof of Proposition~5.3]{picard:AB}. The dimension here equals the characteristic.
In that boundary case duality gives the splitting in
degrees \(\ge1\) from the splitting below \(p\). The only
remaining extension component lies in cohomological degree
\(p+1\) on a variety of dimension \(p\), so is zero.

By \cite[Propositions~6.1 and~6.7, Remark~6.8 and
Corollary~6.9]{picard:AB}, Frobenius acts bijectively
on \(H^3(X,\OO_X)\), the Artin--Mazur formal group in
degree three is \(\widehat{\mathbf G}_m\), and
\[
  H^3_{\mathrm{cris}}(X/W)\simeq W^{14}\oplus k^2,
  \qquad T=H^2(X,W\Omega_X^1)_{\mathrm{tors}}\simeq k .
\]
The other torsion summand in degree three comes from
\(H^1(X,W\Omega_X^2)\). Only \(T\) contributes to the
obstruction below.

One can reproduce the numerical inputs of
\cite[Propositions~2.2(d) and~6.1]{picard:AB} as follows.
Take indices modulo six and \(\sigma x_i=x_{i-1}\).
In \(S=\mathbf F_9[x_0,\ldots,x_5]\) form
\[
 (f_0,f_1,f_2)=
 \sum_{i=0,2,4}(x_i^3,x_{i+1}^2x_{i+4},
                   x_{i+1}x_{i+2}x_{i+3}),\qquad f_3=x_0x_2x_4 .
\]
Then \(f=\sum p_i f_i\). For the Hasse--Witt coefficient,
pair the monomials in \(f\,\sigma f\) with exponent vectors
adding to \((2,2,2,2,2,2)\). The ordered pairs contribute
\(13\cdot2+12(2+\alpha)=2\) in \(\mathbf F_9\).
For the tangent calculation use the complex on \(Y\)
of Addington and Bragg, with \(J\) the Jacobian of the
two cubics. Their computation of the exceptional locus
gives a length \(72\) scheme \(Z'\) inside the Jacobian
scheme of length \(144\). On the latter, \(Z'\) is cut
out by the minors \(D\) of order two of the matrix
with rows \((f_i)\), \((\sigma f_i)\)
\cite[ancillary file \texttt{verify.m2}, lines 107--143]{picard:AB}.

For a calculation without a random quadric put
\[
 N=S^2/\bigl((f,\sigma f,D)S^2+\operatorname{im}J\bigr),
\]
with generators in degree zero and Jacobian columns in
degree two. The minors of \(J\) kill its cokernel, so the
sheaf of \(N(3)\) is \(\OO_{Z'}\) by that description.
Row reduction gives the following dimensions.
\[
\begin{array}{c|rrrrrrrrrr}
 d&3&4&5&6&7&8&9&10&11&12\\ \hline
 \dim N_d&74&114&141&148&135&108&78&72&72&72
\end{array}
\]
To obtain the table, in each degree through six multiply
each relation by all monomials of complementary degree.
Thereafter use \(S_1\otimes N_d\) modulo
\(x_i\otimes x_jv-x_j\otimes x_iv\) for \(v\) in a basis
of \(N_{d-1}\). This suffices since the relations in
degree \(d+1\) are generated from degree \(d\), and
commuting the variables gives the symmetric power.
With \(l=\sum x_i\) the matrix of \(l:N_{10}\to N_{11}\)
has rank \(72\) and that of \(l^7:N_3\to N_{10}\)
has rank \(66\). Surjectivity of multiplication by \(l\)
persists in every higher degree. The Hilbert polynomial
is \(72\), so these maps are isomorphisms from degree
ten on. Thus \(N_{10}\) injects into sections, since no
nonzero element dies under a power of the irrelevant ideal.
Moreover \(l\) is invertible on the support in the sense
that it trivializes \(\OO(1)\) there. This follows by
sheafifying the cokernel of multiplication, zero in
large degree. Hence the image of \(N_3\) in sections
has dimension \(66\).

Addington and Bragg compute \(H^*(X,T_X)\) by the
complex
\[
 \OO_Y\longrightarrow\OO_Y(1)^6\xrightarrow{J}
 \OO_Y(3)^2\longrightarrow\OO_{Z'}
\]
starting in position \(-1\). Its bottom cohomology row
has dimensions \(1,36,108,72\). The first arrow sends
\(1\) to the coordinate vector.
The three ranks are \(1,108-74=34,66\). The sole
higher term is a copy of \(k\) in bidegree \((-1,3)\).
No differential can reach or leave it after the first page.
This gives \(h^1(T_X)=108-34-66=8\) and
\(h^2(T_X)=72-66+1=7\).

\paragraph{The torsion in the period map.}
Ward isolates the obstruction as follows.\footnote{Ward describes
the development of his argument from earlier notes, the
exchange of ideas and criticism with Claude (including
Sonnet and Opus~5), AI drafts that he rewrote or discarded,
later checks with Claude~5.5 and a referee reading by
ChatGPT in \cite[pp.~22--23]{picard:Ward}.}
Write \(M_3=H^3(X,W\Omega_X^{\ge1})\) for the
hypercohomology of the indicated part of the de Rham--Witt
complex. In the splitting of the crystalline complex in
\cite[Proposition~2.5]{picard:Ward}, the quotient in degree
three is \(H^3(X,W\OO_X)\simeq W\). Fix a generator of it.
The period point of a marked \(W_2\)-lift \(X_2\) gives a
homomorphism \(e_2:M_3\to3W_2\). Its negative on
\(M_3/9M_3\) gives the corresponding part of the graph
describing the first step of the Hodge filtration. The
restriction \(\tau_2=e_2|_T\) is independent of the section
used in splitting off the quotient
\cite[Lemma~4.7]{picard:Ward}.

The period map detects obstructions by
\cite[Theorem~6.18 and Proposition~7.6]{picard:BT},
as applied in \cite[Proposition~2.7]{picard:Ward}.
Indeed degeneration gives surjectivity of
\[
 \bar\pi_2:\mathbb H^2(X,\Omega_X^{\ge1})
       \longrightarrow H^1(X,\Omega_X^1),
\]
and the pairing with \(H^2(X,T_X)\) is perfect by
Serre duality after choosing a volume form. Write \(q\)
for the universal coefficient surjection from the source
of \(\bar\pi_2\) to \(M_3[3]\), and \(r:M_3[3]\to T[3]\)
for projection to the form-degree-one summand.
Ward proves \(q(\ker\bar\pi_2)=\ker r\)
\cite[Lemma~4.2 and Corollary~4.4]{picard:Ward}. Indeed the
comparison of reduction modulo \(3\) with reduction modulo
Verschiebung gives \(\delta\bar\pi_2=Frq\), where
\(\delta\) is the semilinear boundary to \(T[3]\) and
\(F\) is bijective on \(T\) by his Theorem~3.8. Conversely,
if \(rq(u)=0\), then \(\bar\pi_2(u)\) comes from
\(\mathcal A/V\mathcal A\), with
\(\mathcal A=H^1(X,W\Omega_X^1)\). It lifts from
\(\mathcal A/3\mathcal A\subset\ker q\), since \(VF=3\).
Subtracting this lift puts \(u\) in \(\ker\bar\pi_2\)
without changing \(q(u)\).

Consequently a functional on \(M_3[3]\) whose pullback
by \(q\) comes from a geometric obstruction factors
through \(r\). The period obstruction in
\(\Ext^1_W(M_3,k)=M_3[3]^\vee\) is the boundary of \(e_2\), so it suffices to test its restriction to \(T\)
\cite[Lemma~4.3 and Theorem~4.9]{picard:Ward}. The boundary
\[
 \beta:\Hom_W(T,3W_2)\longrightarrow\Ext^1_W(T,k)
\]
for \(0\to9W_3\to3W_3\to3W_2\to0\) is an isomorphism.
For \(T=W/3\) and \(1\mapsto3[c]\) one lifts the value to
\(3W_3\) and applies the relation \(3\cdot1=0\). The
result \(9[c]\in9W_3\) represents \(c\in k\).

Take the reduction \(X_2^0\) of the \(W\)-lift for origin.
Then \(\tau_2(X_2^0)=0\), since \(X_2^0\)
extends and \(\beta\) is injective. Markings identify the special
fiber with \(X\), so the isomorphism classes of marked
\(W_2\)-lifts form a torsor under \(H^1(X,T_X)\simeq k^8\).
As \(V=3F^{-1}\) on \(T\), reduction of Witt forms gives
\(j:T/3T\hookrightarrow H^2(X,\Omega_X^1)\). Indeed if
\(Vy\in T\), then \(3y=FVy\) is torsion, so \(y\in T\).
Using the tangent comparison of Ward's Lemma~4.2 and
the action on the lifting fiber in Lemma~4.11, one obtains
\[
 \tau_2(X_2^0+v)=\rho(v),\qquad
 \rho=j^\vee:H^1(X,T_X)\twoheadrightarrow (T/3T)^\vee
 \simeq k .
\]
Here \(3W_2\simeq k\), and we use compatible
generators for the volume form and \(H^3(X,W\OO_X)\)
under Serre duality after reduction.
The divided powers of orders at least two on \(3W_2\)
vanish since \(m-v_3(m!)\ge2\) for \(m\ge2\).
Thus the lifts extending to \(W_3\) form the affine
hyperplane \(X_2^0+\ker\rho\) of dimension seven
\cite[Proposition~A.1]{picard:Ward}. In particular, \(X\) lifts
projectively to \(W\) although some marked lifts stop
at \(W_2\).

\paragraph{The surface in characteristic two.}
Return to the original \(k\) and \(W\) of this chapter.
By Proposition~\ref{igusa:hodge-de-rham} and
Theorem~\ref{igusa:obstructed}, the classical Igusa surface of two
ordinary curves is a counterexample to the conjecture in dimension two,
with residue characteristic two, and it is a variety of the kind
Brantner and Taelman asked for. Its deformations over \(k\)
alone are obstructed. Theorem~\ref{igusa:obstructed}(2) detects
the obstruction already at the first lifting step. A counterexample
cannot have smaller dimension, since curves have unobstructed
deformations.

The surface is even ordinary in the sense of Bloch and Kato
\cite[\S7, p.~138 and Definition~7.2, p.~140]{picard:BK}.
The notation of Achinger and Zdanowicz
\cite[Definition~1.2.1(c), p.~2]{picard:AZ}
for the same condition is
\[
  H^j(X,d\Omega^i_{X/k})=0\qquad\text{for all }i,j,
  \qquad d\Omega^i_{X/k}=B^{i+1}.
\]
Bloch and Kato use the \'etale site. These sheaves with
the Frobenius module structure are quasi-coherent, so
the cohomology agrees with Zariski cohomology. For the
connection, cited by Mehta and Srinivas, with the
de Rham--Witt definition see Illusie and Raynaud
\cite[p.~80 and IV, 4.12--13(a)(v), pp.~208--210]{ib:ir83}.
They attribute the exact-form criterion to Kato. No
hypothesis on crystalline torsion enters that criterion.
In the comparison of Newton and Hodge polygons in all
degrees one must keep track of torsion, as in IV, 4.13(c)
and \cite[Proposition~7.3]{picard:BK}.

In the ordinary case the hull \(W[[t,s,u,v]]/(s^2+2s)\) is the ring of
the formal group \(\widehat{\mathbf G}_m^{\,3}\times\mu_2\), with
\(1+s\) the coordinate of \(\mu_2\).  This describes the underlying formal scheme
of a hull. Brantner and Taelman give a canonical identification
of the deformation functor itself with a formal group of
multiplicative type \cite[Theorem~B, pp.~2--3]{picard:BT}
for a smooth proper geometrically irreducible variety of
dimension \(d\) with trivial canonical bundle over a perfect
field, assuming Bloch--Kato \(2\)-ordinarity and torsion-freeness
of \(H^d_{\mathrm{\acute et}}(X_{\bar k},\ZZ_p)\).
Their definition of multiplicative type allows factors
\(\mu_{p^n}\). Here the ordinarity holds but the hypothesis
on \'etale cohomology fails.
Indeed \(H^1(X_0,\ZZ/2)\) has order four, because it is the part of the
two-dimensional space \(H^1(X_0,\OO)\) fixed by Frobenius, which is
bijective there \cite[proof of Lemma~1.5, p.~196]{picard:MS}.  On the other hand,
\(H^1(X_0,\ZZ_2)\) is free of rank one. A continuous homomorphism
from the fundamental group to \(\ZZ_2\) is determined by its
restriction to the subgroup from \(A_0\), since the quotient is
finite. The restriction must be invariant under \(\tau_0\), hence
zero on the Tate module of \(E_0\) and of rank at most one on
that of \(F_0\). For the reverse bound the projection to
\(F_0/\langle P\rangle\) gives a nonzero class by pullback.
Its pullback further to \(F_0\subset A_0\) is induced by the
isogeny \(F_0\to F_0/\langle P\rangle\), an isomorphism on
rational Tate modules. The coefficient sequence now gives
\[
 0\longrightarrow H^1(X_0,\ZZ_2)/2\longrightarrow
 H^1(X_0,\ZZ/2)\longrightarrow H^2(X_0,\ZZ_2)[2]
 \longrightarrow0.
\]
Thus the last group has order two.  Nori and Srinivas showed that an
ordinary variety with trivial tangent bundle has a canonical lifting to
\(W(k)\) \cite[Appendix, Theorem~1, p.~206]{picard:MS}.  The Igusa
surface shows why this canonical lifting and the description of the
whole deformation space in Serre--Tate theory must be distinguished.
The summary in \cite[\S1.2, p.~2]{picard:AZ} includes ordinary
varieties with trivial tangent bundle. Here the Frobenius lifting
exists, but the relation \(s^2+2s=0\) prevents the hull from being
a formal torus.

\subsection{Related work}
\label{igusa:related}

For the classical Igusa surface the scheme \(\Pic^\tau_{X_0/k}\) was
determined by Jensen: it is the product of
\((F_0/\langle P\rangle)^\vee\) and \(E_0^\vee[2]\)
\cite[Example~2.2, p.~205]{picard:Jensen}; see also
\cite[Proposition~4.1, p.~496]{picard:Lang79},
\cite[Propositions~1.3 and~1.4, pp.~2--3]{picard:Chai} and
\cite[\S3.9(i)--(iii), p.~35]{picard:ChaiOort}.  Fong, Maccan and Modin
list the possible quotients of \(\Pic^0\) by its reduction for
generalized Igusa surfaces of Kodaira dimension zero
\cite[Theorem~E]{picard:FMM}. For the fixed-point calculation
and the two cases of quasi-bielliptic and bielliptic surfaces
over an algebraically closed field see
\cite[Corollary~5.2 and Propositions~5.5 and~5.13]{picard:FMM}.
Compare
\cite[Table~7.1]{picard:Kroon}.  The special fiber of the two exact
sequences of Theorem~\ref{igusa:flat-picard} agrees with these
descriptions.

The acting elliptic curve in the torsor description of
\cite[\S1.1, p.~1]{picard:Chai} needs to be read over \(C_0\).
After pullback to \(F_0\) it is \(E_0\), with descent
by inversion. Indeed the action by addition descends since
\(-(x+y)=(-x)+(-y)\). The resulting elliptic scheme is
\(X_0\to C_0\) itself, with the section induced by \(0\in E_0\).
An action making this a torsor under the constant \(E_0\)
would, by that section, give \(X_0\simeq E_0\times C_0\).
The Picard variety of that product has dimension two,
whereas Jensen's formula gives dimension one. Inversion
acts trivially on the tangent line in characteristic two,
but still acts nontrivially on the curve.

R\"ossler and Schr\"oer distinguish a relative Albanese map
from an extension of the generic one. For a smooth proper
family with only base functions over an integral normal noetherian base,
with a rational point on the generic fiber, they extend the
generic map after removing a closed set of codimension at least
two \cite[Theorem~4.6, p.~22]{picard:RS}.  For the family of
Theorem~\ref{igusa:trait-obstruction} that extension is defined over all
of \(\Spec W\): it is the morphism \(\mathcal X\to F/F[2]\) induced by
the second projection.  On the special fiber it is the Albanese map
followed by the quotient by \(\mu_2\), an inseparable isogeny of degree
two, so it is not an Albanese map there.

Over an integral noetherian base they identify the reduction
of each fiber of the closure of the generic Picard variety with
the maximal abelian subvariety of the corresponding Picard fiber.
For an integral normal excellent base, reduced fibers of the
closure suffice for the existence of a relative Albanese map.
They raise the question whether the closure is a family of
subgroup schemes in general
\cite[Lemma~4.1(iii), Theorem~4.2 and preceding discussion,
pp.~19--20]{picard:RS}. Over the trait of
\S\ref{igusa:closures}, flatness makes the generic subgroup
schematically dense also in the products used for the group law.
For the family of Theorem~\ref{igusa:trait-obstruction} the closure is a
flat subgroup scheme, and it is not a family of abelian varieties.

By a theorem of Schr\"oer the quasi-bielliptic surfaces
\((E\times C)/\alpha_2\) in characteristic two, where \(C\) is the
cuspidal rational curve, do not lift to \(W(k)\)
\cite[Theorem~8.4]{picard:Schroeer}.  This is an application of a
criterion: a smooth proper \(Y\) over a perfect field \(k\) with
\(h^0(\OO_Y)=1\) and \(b_1=2(h^1(\OO_Y)-h^2(\OO_Y))\) does not lift to
\(W(k)\) when the group scheme
\(\Pic^0_{Y/k}/(\Pic^0_{Y/k})_{\mathrm{red}}\) has a direct summand
\(\alpha_{p^n}\) \cite[Theorem~4.3]{picard:Schroeer}.  Classical Igusa
surfaces are of a different kind.  Each of them lifts to \(W(k)\), by
Theorem~\ref{igusa:hulls} with \(s=0\), and that group scheme is
\(\mu_2\) when \(E_0\) is ordinary and \(E_0[2]\) when \(E_0\) is
supersingular.  The proof of the criterion uses a statement on closures
in proper flat group schemes
\cite[Proposition~4.1]{picard:Schroeer}, to which
Theorem~\ref{igusa:trait-obstruction} is an exception with \(e=p-1\).
Section~\ref{igusa:closures} gives the form in which the statement holds
for \(e\le p-1\), and that form suffices for the criterion.

\subsection{The closure of an abelian variety in a proper flat group scheme}
\label{igusa:closures}

Let \(R\) be a complete discrete valuation ring whose fraction field
\(K\) has characteristic zero and whose residue field \(k\) is
algebraically closed of characteristic \(p\), and let \(e\) be its
absolute ramification index.  Let \(\mathfrak G\) be a commutative group
scheme, proper and flat over \(R\), with connected closed fiber.  The
neutral component of \(\mathfrak G_K\) is an abelian variety.  Let
\(\mathfrak A\subset\mathfrak G\) be its closure, a closed subgroup
scheme which is proper and flat over \(R\).  The reduced closed fiber
\(\mathfrak G_{k,\mathrm{red}}\) is an abelian variety, and
\(L=\mathfrak G_k/\mathfrak G_{k,\mathrm{red}}\) is an infinitesimal
group scheme.  The case in view is a smooth proper \(R\)-scheme \(X\)
whose torsion Picard scheme is flat over \(R\), with \(\mathfrak G\) the
open and closed subgroup scheme of \(\Pic^\tau_{X/R}\) whose closed fiber
is the neutral component.  Then the canonical abelian subscheme of
\(\Pic_{X/R}\) exists if and only if \(\mathfrak A\) is an abelian
scheme, and it is then \(\mathfrak A\): an abelian subscheme with the
required fibers is flat and closed in \(\mathfrak G\) with generic fiber
\(\mathfrak A_K\), and an abelian scheme \(\mathfrak A\) has closed fiber
\(\mathfrak G_{k,\mathrm{red}}\) by dimension.

Raynaud proved that in this case \(\Pic^\tau_{X/R}\) is flat and
\(\mathfrak A\) is an abelian scheme with closed fiber
\(\mathfrak G_{k,\mathrm{red}}\) when \(e<p-1\)
\cite[Th\'eor\`eme~1, p.~88, and Th\'eor\`eme~4.1.3, p.~134]{degree:Raynaud}.
Schr\"oer states this for every \(\mathfrak G\) as above, over an
arbitrary discrete valuation ring for which the reduced parts of the
fibers are geometrically reduced, and adds that \(L\) is the closed
fiber of the finite flat group scheme
\(\Spec\Gamma(\mathfrak G,\OO_{\mathfrak G})\)
\cite[Proposition~4.1]{picard:Schroeer}.  For \(e\ge p-1\) this needs a
further hypothesis.  In Theorem~\ref{igusa:trait-obstruction}, where
\(e=1=p-1\), let \(\mathfrak G\) be the open and closed subgroup scheme
of \(\Pic^\tau_{\mathcal X/W}\) whose closed fiber is
\(\Pic^0_{X_0/k}\).  It is proper and flat over \(W\) with connected
closed fiber, and if \(\mathfrak A\) were an abelian scheme, it would be
the abelian subscheme that the theorem excludes.  Raynaud's examples
\cite[\S4.3]{degree:Raynaud} show the same.  The simplest example is the
following.  Let \(B/W\) be the canonical lift of an ordinary elliptic
curve in characteristic two, so that \(B[2]=\mu_2\times\ZZ/2\), and let
\(T=(1,1)\) and \(S=(-1,1)\), two points of order two with the same
nonzero reduction.  Then
\[
 \mathfrak G=(B/\langle T\rangle)\times_{B/B[2]}(B/\langle S\rangle)
\]
is the kernel of the surjective homomorphism \((a,b)\mapsto a-b\) from
\((B/\langle T\rangle)\times(B/\langle S\rangle)\) to \(B/B[2]\), so it
is a commutative group scheme, proper and flat over \(W\).  On the
generic fiber \(x\mapsto(x,x)\) is an isomorphism from \(B\) to
\(\mathfrak G\): it is injective because
\(\langle T\rangle\cap\langle S\rangle=0\) there, and both sides have
degree two over \(B/\langle T\rangle\).  On the closed fiber the two
factors and the two maps to \(B_0/B_0[2]\) coincide, and
\(\mathfrak G_k=\{(a,b):a-b\in\mu_2\}\) is isomorphic to
\((B_0/\langle T\rangle)\times\mu_2\), which is connected and not
reduced.  As \(\mathfrak G\) is flat, it is the closure of its generic
fiber.  So \(\mathfrak A=\mathfrak G\) is not an abelian scheme, and
\(\Gamma(\mathfrak G,\OO_{\mathfrak G})=W\) while \(L=\mu_2\).

The proof of \cite[Proposition~4.1]{picard:Schroeer} first shows that
\(\mathfrak A_K\) has good reduction; this part is used below.  It then
compares \(\mathfrak A\) with the abelian scheme \(\mathfrak A'\) that
has the same generic fiber, and concludes that \(\mathfrak A_k\) is
generically reduced because the two closed fibers have the same strict
transform in a common modification.  In the example \(\mathfrak A'=B\),
and the closed fiber of \(B\) maps onto the reduced closed fiber of
\(\mathfrak A\) with degree two, its kernel being \(\langle T\rangle\).
Take the common modification to be \(B\) itself.
The prime-to-two torsion specializes densely on both sides,
but the map on the reduced fibers has degree two.
In particular the modification is not an isomorphism at the
generic point of the closed fiber. Density here controls the
support and does not give generic reducedness
\cite[p.~14, journal p.~503]{picard:Schroeer}.  The
next proposition says what holds for \(e\le p-1\), hence over \(W(k)\)
for every \(p\).

\begin{proposition}[The closure for \(e\le p-1\)]
\label{igusa:closure}

Let \(R\), \(\mathfrak G\), \(\mathfrak A\) and \(L\) be as above, and
suppose that \(e\le p-1\).
\begin{enumerate}
\item The abelian variety \(\mathfrak A_K\) has good reduction.  If
\(\mathfrak A'\) is the abelian scheme over \(R\) with generic fiber
\(\mathfrak A_K\), the identity of \(\mathfrak A_K\) extends to a finite
surjective homomorphism \(h:\mathfrak A'\to\mathfrak A\), and
\(h_k\) maps \(\mathfrak A'_k\) onto \(\mathfrak G_{k,\mathrm{red}}\).

\item The kernel \(N\) of \(h_k\) is \'etale and killed by \(p\).  It is
zero when \(e<p-1\).

\item The quotient \(\mathfrak A_k/\mathfrak G_{k,\mathrm{red}}\) is a
group scheme of multiplicative type, killed by \(p\), of the same order
as \(N\).  Thus \(\mathfrak A\) is an abelian scheme if and only if
\(N=0\), and then \(h\) is an isomorphism.

\item The quotient \(\mathfrak G/\mathfrak A\) is a finite flat group
scheme over \(R\).  Its closed fiber is the quotient of \(L\) by the
subgroup scheme \(\mathfrak A_k/\mathfrak G_{k,\mathrm{red}}\) of
multiplicative type, and so it has the same unipotent part as \(L\).
\end{enumerate}
\end{proposition}
\sourcecredit{For the Picard scheme of a smooth proper scheme over a discrete valuation ring, Grothendieck states, without proof, that the identity of the generic fiber extends to a homomorphism from the abelian scheme \(\mathfrak A'\), that its closed fiber is surjective onto the reduced neutral component with kernel a finite \(p\)-group, and that the canonical abelian subscheme exists if and only if this closed fiber is an isomorphism \cite[Remarques~3.4, pp.~238--239]{picard:FGA}. For the Picard scheme of a proper flat scheme with normal special fiber, the homomorphism \(h\) and statement (2) are in Raynaud's theorem and its proof \cite[Th\'eor\`eme~4.1.3, 2) and 3), pp.~133--134]{degree:Raynaud}, where the kernel is treated by a lemma on finite flat group schemes \cite[Lemme~3.3.6, p.~130]{degree:Raynaud}; part 2) of that lemma is the nearest statement in print to the multiplicative type in (3). The proof of (2) below uses his criterion \cite[Proposition~3.3.5, pp.~128--129]{degree:Raynaud}. For smooth proper formal schemes with a section, (2) is also \cite[Corollary~4.6 and Remark~4.8]{picard:LiLiu}, stated for the dual isogeny of Albanese varieties, whose kernel is the Cartier dual of \(N\). Good reduction is proved as in \cite[Proposition~4.1]{picard:Schroeer}. For \(e<p-1\) the proposition gives the first assertion of that statement. We know no reference for the description of \(\mathfrak A_k/\mathfrak G_{k,\mathrm{red}}\) in (3), or for (4), when \(e=p-1\).}

We compare \(\mathfrak A\) with the abelian scheme \(\mathfrak A'\)
through the homomorphism \(h\) of (1), which Grothendieck and Raynaud use
for Picard schemes.  Raynaud's criterion for homomorphisms of finite flat
group schemes that are isomorphisms on the generic fiber, applied to the
torsion subgroups, gives (2).  For (3) we show that \(\mathfrak A\) is the
quotient of \(\mathfrak A'\times C\) by \(\mathfrak A'[p]\), where \(C\) is
the closure of the \(p\)-torsion of the generic fiber.  The non-reduced
part of \(\mathfrak A_k\) is then the cokernel of
\(\mathfrak A'_k[p]\to C_k\), and Cartier duality turns the statement on
the kernel into a statement on this cokernel.  Part (4) is formal.

\begin{proof}\leavevmode\phantomsection\label{igusa:closure:proof}\ignorespaces
Write \(g=\dim\mathfrak A_K\).  As \(\mathfrak G\) and \(\mathfrak A\)
are flat over \(R\), their closed fibers have pure dimension \(g\).  So
\(\mathfrak G_{k,\mathrm{red}}\) is an abelian variety of dimension
\(g\).  The reduced closed fiber of \(\mathfrak A\) is a closed subset of
it of the same dimension, so the two are equal.

(1) Choose a prime \(\ell\ne p\) that does not divide the order of
\(\mathfrak G_K/\mathfrak A_K\).  The kernel \(\mathfrak G[\ell^n]\) of
multiplication by \(\ell^n\) is proper over \(R\) with finite fibers,
hence finite.  Both fibers have order \(\ell^{2ng}\): the generic one is
\(\mathfrak A_K[\ell^n]\), and the closed one is
\(\mathfrak G_{k,\mathrm{red}}[\ell^n]\), because \(L\) is killed by a
power of \(p\).  So \(\mathfrak G[\ell^n]\) is flat over \(R\), hence
\'etale, and constant because \(R\) is strictly henselian.  Thus all
points of \(\mathfrak A_K\) of order a power of \(\ell\) are rational
over \(K\), and \(\mathfrak A_K\) has good reduction by the criterion of
N\'eron, Ogg and Shafarevich.  This is the argument of
\cite[Proposition~4.1]{picard:Schroeer}, where the criterion is quoted
from the book of Bosch, L\"utkebohmert and Raynaud on N\'eron models
\cite[Section~7.4, Theorem~5]{picard:BLR}.

Let \(\Gamma\subset\mathfrak A'\times_R\mathfrak G\) be the closure of
the graph of the inclusion of \(\mathfrak A'_K=\mathfrak A_K\) in
\(\mathfrak G_K\).  It is an integral closed subgroup scheme, flat over
\(R\), and its closed fiber has pure dimension \(g\).  The projection
\(\Gamma\to\mathfrak A'\) is proper and an isomorphism on generic
fibers, hence surjective.  On closed fibers it is a surjective
homomorphism of group schemes of dimension \(g\), so its kernel is
finite.  Thus \(\Gamma\to\mathfrak A'\) is finite and birational, and it
is an isomorphism because \(\mathfrak A'\) is normal.  The second
projection now gives a homomorphism \(h:\mathfrak A'\to\mathfrak G\).
It factors through \(\mathfrak A\), because \(\mathfrak A'\) is flat
over \(R\) and \(h_K\) does.  Its image is closed and contains
\(\mathfrak A_K\), so it is \(\mathfrak A\).  Hence \(h_k\) maps
\(\mathfrak A'_k\) onto the reduced closed fiber
\(\mathfrak G_{k,\mathrm{red}}\) of \(\mathfrak A\).  Both have
dimension \(g\), so \(N\) is finite, and \(h\), being proper with finite
fibers, is finite.

(2) Let \(\ell\ne p\) be any prime.  The closure of
\(\mathfrak A_K[\ell^n]\) in \(\mathfrak G\) is a finite flat group
scheme of order prime to \(p\), hence \'etale and constant, and \(h\)
maps the constant group scheme \(\mathfrak A'[\ell^n]\) to it by an
isomorphism on generic fibers, hence by an isomorphism.  So \(N\) has no
points of order prime to \(p\), and \(N\subset\mathfrak A'_k[p^n]\) for
some \(n\).  Let \(C_n\subset\mathfrak A\) be the closure of
\(\mathfrak A_K[p^n]\), a finite flat group scheme, and let
\(u_n:\mathfrak A'[p^n]\to C_n\) be the homomorphism induced by \(h\).
It is an isomorphism on generic fibers, and \(N\) is the kernel of its
closed fiber.  A finite flat commutative group scheme is a closed
subgroup scheme of a smooth affine group scheme, namely of the Weil
restriction of the multiplicative group from its Cartier dual.  So
Raynaud's criterion \cite[Proposition~3.3.5]{degree:Raynaud} applies to
\(u_n\), whose kernel has fibers of dimension zero.  If \(e<p-1\) the
kernel of \(u_n\) is flat over \(R\), hence zero.  If \(e=p-1\) its
closed fiber is an \'etale group scheme killed by \(p\).

(3) By (2) we have \(N\subset\mathfrak A'_k[p]\).  Put \(C=C_1\) and
\(u=u_1:\mathfrak A'[p]\to C\).  We first show that
\begin{equation}\label{igusa:closure:intersection}
 C_k\cap\mathfrak G_{k,\mathrm{red}}=u(\mathfrak A'_k[p]).
\end{equation}
The right side is contained in the left.  Since \(C\) is flat over
\(R\), every \(k\)-point of \(C_k\) is the specialization of a point of
\(C\) with values in the ring of integers \(R'\) of a finite extension
of \(K\).  The generic fiber of that point lies in \(\mathfrak A_K[p]\),
and it extends to an \(R'\)-point of the finite group scheme
\(\mathfrak A'[p]\).  So every \(k\)-point of \(C_k\) lies in
\(u(\mathfrak A'_k[p])\), and the reduced subgroup scheme of \(C_k\) is
contained in it.  Now \(C_k\) is the product of its neutral component
\(C_k^0\) and its reduced subgroup scheme, so it remains to treat
\(C_k^0\cap\mathfrak G_{k,\mathrm{red}}\).  This is an infinitesimal
subgroup scheme of \(\mathfrak G_{k,\mathrm{red}}\) killed by \(p\).
The isogeny \(h_k:\mathfrak A'_k\to\mathfrak G_{k,\mathrm{red}}\) has
\'etale kernel, so it is \'etale and identifies the infinitesimal
neighborhoods of the two origins.  A point \(x\) of such a neighborhood
with \(p\,h_k(x)=0\) has \(px\in N\), and \(px\) is infinitesimally near
the origin, so \(px=0\).  Hence \(h_k\) maps the neutral component of
\(\mathfrak A'_k[p]\) onto the largest infinitesimal subgroup scheme of
\(\mathfrak G_{k,\mathrm{red}}\) killed by \(p\), which proves
\eqref{igusa:closure:intersection}.

Consider the homomorphism
\[
 \psi:\mathfrak A'\times_R C\longrightarrow\mathfrak A,\qquad
 (x,c)\longmapsto h(x)+c .
\]
Its kernel contains the finite flat subgroup scheme
\(P=\{(x,-u(x)):x\in\mathfrak A'[p]\}\), and the two have the same
generic fiber.  Let \((x,c)\) be a point of the kernel of \(\psi_k\)
with values in a \(k\)-scheme.  Then \(h(x)=-c\) lies in
\(C_k\cap\mathfrak G_{k,\mathrm{red}}\), so by
\eqref{igusa:closure:intersection} there is, locally for the flat
topology, a point \(y\) of \(\mathfrak A'_k[p]\) with \(h(y)=h(x)\).
Then \(x-y\) lies in \(N\subset\mathfrak A'_k[p]\), so \(px=0\) and
\(c=-u(x)\).  Hence the kernel of \(\psi_k\) is \(P_k\).  The kernel of
\(\psi\) is finite over \(R\), and \(P\) is a closed subscheme of it
which is flat over \(R\) and has the same closed fiber, so the two are
equal by Nakayama's lemma.  Therefore the quotient
\((\mathfrak A'\times_R C)/P\), which is proper over \(R\), maps to
\(\mathfrak A\) by a proper monomorphism, that is, by a closed
immersion.  It is an isomorphism on generic fibers, and \(\mathfrak A\)
is the closure of its generic fiber, so
\[
 \mathfrak A=(\mathfrak A'\times_R C)/P .
\]
On closed fibers the image of \(\mathfrak A'_k\) is
\(\mathfrak G_{k,\mathrm{red}}\), and therefore
\[
 \mathfrak A_k/\mathfrak G_{k,\mathrm{red}}=C_k/u(\mathfrak A'_k[p])
 =\coker(u_k).
\]
The Cartier dual of \(u\) is again a homomorphism of finite flat group
schemes which is an isomorphism on generic fibers.  By the criterion
used in (2), the kernel of its closed fiber is \'etale and killed by
\(p\).  That kernel is the Cartier dual of \(\coker(u_k)\), which is
therefore of multiplicative type and killed by \(p\).  Its order is that
of \(\ker(u_k)=N\), because \(\mathfrak A'_k[p]\) and \(C_k\) have the
same order.  If \(N=0\), then \(\mathfrak A_k=\mathfrak G_{k,\mathrm{red}}\)
is smooth, so \(\mathfrak A\) is an abelian scheme, and the finite
birational morphism \(h\) is an isomorphism.  If \(\mathfrak A\) is an
abelian scheme, its closed fiber is reduced, so the quotient above is
trivial and \(N=0\).

(4) The quotient of \(\mathfrak G\) by the closed subgroup scheme
\(\mathfrak A\), which is proper and flat over \(R\), is an algebraic
space, proper and flat over \(R\), and its formation commutes with base
change.  Its fibers are finite, so it is a finite flat group scheme.
Its closed fiber is \(\mathfrak G_k/\mathfrak A_k\), the quotient of
\(L\) by \(\mathfrak A_k/\mathfrak G_{k,\mathrm{red}}\).  Since \(k\) is
perfect, \(L\) is the product of its part of multiplicative type and its
unipotent part, and a subgroup scheme of multiplicative type lies in the
first factor.
\end{proof}

In Theorem~\ref{igusa:trait-obstruction} the composite
\(\mathfrak A'\to\mathfrak G\to F^\vee\) is an isogeny
of elliptic schemes. Its degree is four on the generic fiber
and \(2\cdot\operatorname{ord}(N)\) on the closed fiber.
Thus \(N\) has order two. The open and closed summand
\(\mathfrak G\) of the rank-eight cover of \(F^\vee\)
has rank four, since on the ordinary special fiber the
identity component of \(E_0^\vee[2]\) and the character
kernel each have length two. Its generic fiber is therefore
already \(\mathfrak A_K\), so flatness gives
\(\mathfrak G=\mathfrak A\).
In the fiber product example \(N=\langle T\rangle\).
The product of the two kernels of the maps to \(B/B[2]\)
is finite flat of rank four with generic fiber \(B_K[2]\),
so it is \(C\). Its closed fiber is \(\mu_2\times\mu_2\),
and \(\mathfrak G=(B\times C)/B[2]\).

We apply (4) to the non-lifting criterion of
Schr\"oer \cite[Theorem~4.3]{picard:Schroeer}.  Let \(Y\) be as there, and suppose that it lifts to a proper
flat \(\mathfrak Y\) over \(W(k)\); we may extend scalars to an
algebraic closure of \(k\).  As in that proof, the part \(\mathfrak G\)
of \(\Pic^\tau_{\mathfrak Y/W}\) over \(\Pic^0_{Y/k}\) is a commutative
group scheme, proper and flat over \(W\).  By (4) the group scheme
\((\mathfrak G/\mathfrak A)\otimes W_2\) lifts an infinitesimal group
scheme whose unipotent part is that of
\(\Pic^0_{Y/k}/(\Pic^0_{Y/k})_{\mathrm{red}}\), and so has
\(\alpha_{p^n}\) as a direct summand on the special fiber.
This contradicts the first
assertion of \cite[Proposition~4.2, pp.~15--16]{picard:Schroeer}.
Here is the binomial argument with the lifted relation
left arbitrary.

\paragraph{The relation in a lift to length two.}
Schr\"oer uses the example of Oort and Mumford
\cite[Example~$(-A)$, pp.~317--318]{ib:om68}
for \(\alpha_p\). In the passage to a direct summand
\(\alpha_{p^n}\), the proof in
\cite[p.~16, journal p.~505]{picard:Schroeer}
takes the truncated polynomial presentation to lift unchanged.
Freeness of the module of differentials on the special fiber
alone does not ensure this for a lift of the underlying scheme.
For instance \(W_2[t]/(t^p)\) and \(W_2[t]/(t^p-p)\) are
finite free lifts of the same algebra. Only the first admits
a \(W_2\)-point, since an element reducing to zero has
\(p\)-th power zero. We can keep the extra term in the relation
and use the retraction onto the given summand.

Indeed, put \(q=p^n\), \(n\ge1\). If a finite flat lift
has Hopf algebra \(H\) over \(W_2=W(k)/p^2\), the direct
summand gives Hopf maps
\[
  k[t]/(t^q)\longrightarrow H/pH
          \xrightarrow{\,r\,} k[t]/(t^q)
\]
with composite the identity and \(t\) primitive. Lift the
image of \(t\) to \(z\in H\). Write
\[
 z^q=p b,\qquad
 \Delta z=z\otimes1+1\otimes z+p c .
\]
In the \(q\)-th power of \(\Delta z\) the terms involving
\(p c\) vanish, since \(p^2=pq=0\) in \(W_2\).
Compare with \(\Delta(z^q)=p\Delta b\).
All mixed binomial coefficients are divisible by \(p\).
We can cancel \(p\) and reduce modulo \(p\), since the
kernel of \(p\) on the free module \(H\otimes_{W_2}H\)
is its image. Apply \(r\otimes r\) and put
\(u(t)=r(\bar b)\) of degree less than \(q\). In
\(k[x,y]/(x^q,y^q)\) this gives
\[
 u(x+y)-u(x)-u(y)
   =\sum_{i=1}^{q-1}\frac{1}{p}\binom qi x^iy^{q-i},
\]
where the coefficients on the right are formed in \(\ZZ\)
before reduction. The left side has degree less than \(q\).
On the right the coefficient for \(i=p^{n-1}\) is
\(\binom{q-1}{i-1}\), nonzero modulo \(p\) by expanding
\((1+T)^{q-1}=(1+T^q)/(1+T)\) in characteristic \(p\).
The corresponding monomial survives. This contradiction proves
the required assertion for every lift of the underlying algebra.

Thus the non-lifting criterion of
\cite[Theorem~4.3]{picard:Schroeer} and its application
\cite[Theorem~8.4]{picard:Schroeer} hold with the same hypotheses.
In the further case \((\Pic^0_{Y/k})_{\mathrm{red}}=0\)
of Theorem~4.3,
the flat proper Picard component over \(W_2\) of a putative
lift would itself be finite, so the same argument applies
directly.

\chapter{Quadratic equations for a free rank-eight quotient}
\label{degree:chapter}
\markboth{Quadratic equations and the degree-two minimum}{Quadratic equations and the degree-two minimum}

Serre's construction of free complete intersections and Raynaud's extension to
finite flat group schemes provide the framework for this chapter
\cite[\S20, Proposition~15, pp.~50--51]{degree:Serre}
\cite[Lemmas~4.2.1--4.2.2 and Proposition~4.2.3, pp.~135--138]{degree:Raynaud}.
The question here is the least common degree of the equations in one specified
representation.  The equations may span a stable submodule; they need not be
individually invariant.  This distinction permits degree two.

The proof has five steps.
\begin{enumerate}
\item Take the central quotient and compute integral bases for the quadratic
parameter spaces before reduction modulo two.
\item Establish uniform value and first-jet ranks on the stabilizer strata.
\item Use incidence dimensions to choose twenty-one quadrics that avoid the
unwanted strata and cut a smooth surface on the central quotient.
\item Lift the parameter to the Witt ring, prove scheme-theoretic freeness,
and descend projectivity and geometric connectedness to the quotient.
\item Use the two parity subspaces to rule out any system of at most
twenty-one linear equations.
\end{enumerate}

\section{The representation and the statement}
Let $k=\overline{\mathbf F}_2$ and let $R=W(k)$.  Thus $R$ is a complete discrete
valuation ring of characteristic zero, with uniformizer $2$ and residue field
$k$ \cite[\S0.2.3, Theorem~0.40(1), pp.~16--17]{degree:FontaineOuyang}.
Define the finite locally free group scheme $G$ on
$\mu_2\times(\mathbf Z/2\mathbf Z)^2$ by
\[
 (z,a,b)(z',a',b')=(zz'(-1)^{ba'},a+a',b+b').
\]
The central subgroup is $\mu_2$, and the quotient is the constant group
$H=(\mathbf Z/2\mathbf Z)^2$.  Write $A=(1,1,0)$ and $B=(1,0,1)$ for the two
chosen lifts.  Let
\[
 S=R[x_{r,n,a,b}:1\leq r\leq3,\ n,a,b\in\{0,1\}],
 \qquad P=\operatorname{Proj}(S)=\mathbf P_R^{23}.
\]
The action on the degree-one coordinates is
\[
 \begin{split}
 z\cdot x_{r,n,a,b}&=z^n x_{r,n,a,b},\\
 A\cdot x_{r,n,a,b}&=x_{r,n,a+1,b},\\
 B\cdot x_{r,n,a,b}&=(-1)^{na}x_{r,n,a,b+1}.
 \end{split}
\]
Here $BA=(-1)AB$ with $-1$ in the central $\mu_2$. It changes the sign
only in odd parity. On projective points use the left action for which
$g\cdot f$ is pullback by $g^{-1}$. We denote the two twelve-dimensional
coordinate blocks by $V_0,V_1$. Expressions such as $\mathbf P(V_0)$ mean the
projective subspace in which all coordinates of the other parity vanish.

\begin{theorem}[The degree-two minimum]
\label{thm:degree-two-minimum}
For the ring $R$, group scheme $G$ and representation on $\mathbf P_R^{23}$
just defined, there is a $G$-stable direct summand $W\subset S_2$, free of rank
$21$, whose common zero scheme $Y\subset\mathbf P_R^{23}$ is a flat relative
complete intersection of relative dimension $2$.  The action of $G$ on $Y$ is
free as an action of group schemes.  The quotient $X=Y/G$ is a smooth,
projective $R$-scheme with geometrically connected fibers of dimension $2$,
and $Y\longrightarrow X$ is a finite faithfully flat $G$-torsor of rank $8$.
Among constructions in this representation using at most $21$ homogeneous
equations of a common positive degree, whose span is $G$-stable and whose zero
scheme has free $G$-action, the least possible common degree is $2$.
\end{theorem}
\sourcecredit{The free-quotient construction uses Serre \cite[Section~20, Proposition~15, pp.~50--51]{degree:Serre}. The Enriques and Picard antecedents are Raynaud \cite[Lemmas~4.2.1--4.2.2 and Propositions~4.2.3--4.2.4, pp.~135--139]{degree:Raynaud}, Bombieri and Mumford \cite[end of Section~3, pp.~222--223]{degree:BombieriMumford}, and Cossec, Dolgachev and Liedtke \cite[Example~1.6.6, Lemma~1.6.7 and Example~1.6.8, pp.~247--249]{degree:CDL}. The stable quadratic system and the minimum-degree calculation are proved below.}

The proof gives a nonempty open set of parameters for the quadratic
construction.  The smoothness assertion concerns $X$; the intermediate
$\mu_2$-torsor $Y$ need not be smooth.  Quadratic constructions for group
schemes of length two appear in the work of Bombieri--Mumford and in the
Enriques-surface literature
\cite[end of \S3, pp.~222--223]{degree:BombieriMumford}
\cite[Example~1.6.6 through Remark~1.6.9, pp.~247--249]{degree:CDL}
\cite[arXiv v2, \S3.3, Lemma~3.6 and Proposition~3.7, pp.~17--18]{degree:Liedtke}.
Those antecedents do not assert this minimum for the rank-eight representation
above.  

\section{The central quotient and the integral parameter spaces}\label{thm:degree-two-minimum:proof}
Consider the regraded algebra and its projective scheme
\[
 T_R=\bigoplus_{m\geq0}S_{2m}^{\mu_2},\qquad
 C=\operatorname{Proj}(T_R),\qquad L=\mathcal O_C(1).
\]
A monomial in $T_R$ has an even number of coordinates of each parity.  Pairing
coordinates within each parity expresses it as a product of central-invariant
quadratics.  Thus $T_R$ is generated in regraded degree one, by
\[
 M_R=S_2^{\mu_2}=\operatorname{Sym}^2(V_0)\oplus
 \operatorname{Sym}^2(V_1),\qquad \operatorname{rank}_R(M_R)=156.
\]
Consequently $L$ is very ample and $C\subset\mathbf P_R^{155}$.  The inclusion
in the even Veronese algebra induces a finite surjection $\pi:P\to C$, with
$\pi^*L=\mathcal O_P(2)$: every coordinate square is central-invariant, so the
Veronese algebra is integral and finite over $T_R$.  The monomial description
also shows that this construction commutes with arbitrary base change.

Let $P^\circ$ be the open set on which both parity blocks are nonzero, and let
$C^\circ$ be its image.  Choose a nonzero coordinate $u$ in parity zero and a
nonzero coordinate $v$ in parity one.  Use $a_1,\ldots,a_{11}$ and
$b_1,\ldots,b_{11}$ for the ratios within the two blocks, and set $t=v/u$.
The corresponding charts are
\[
 \begin{split}
 P^\circ &: R[a_1,\ldots,a_{11},b_1,\ldots,b_{11},t,t^{-1}],\\
 C^\circ &: R[a_1,\ldots,a_{11},b_1,\ldots,b_{11},w,w^{-1}],
 \qquad w=t^2.
 \end{split}
\]
In particular $C^\circ/R$ is smooth of relative dimension $23$, and
$P^\circ\to C^\circ$ is a $\mu_2$-torsor.  On the special fiber $\pi_k$ is a
universal homeomorphism: the square of every homogeneous coordinate belongs to
the invariant algebra.  We may therefore compute dimensions of the loci below
on $P_k$.

The action on $M_R$ factors through $H$.  Put
\[
 U_R=M_R^A,\qquad F_R=M_R^H.
\]
In each parity the involution $A$ has six fixed quadratic monomials and thirty-six
orbits of length two.  The fixed monomials and the orbit sums give an integral
basis, so $U_R$ is free of rank $84$ and its reduction is all of $M_k^A$.

For $F_R$ use the signed permutation action on the monomial basis.  An orbit
contributes one generator precisely when its stabilizer acts with positive
sign; a negative stabilizer contributes none, since $R$ has no $2$-torsion.
For each block $(r,n)$ write $x_{ab}=x_{r,n,a,b}$.  An integral basis consists
of the following forms and the cross-block signed orbit sums:
\[
\begin{array}{ll}
 D_{r,n}=\sum_{a,b}x_{ab}^{2}, & \text{six forms},\\
 P_{r,n}=x_{00}x_{10}+(-1)^n x_{01}x_{11},&\text{six forms},\\
 Q_{r,n}=x_{00}x_{01}+x_{10}x_{11},&\text{six forms},\\
 R_{r,0}=x_{00}x_{11}+x_{10}x_{01},&\text{three forms}.
\end{array}
\]
There are another $24$ signed orbit sums, indexed by a parity, an unordered
pair of distinct blocks, and an element of $H$.  Their supports are disjoint,
so these $45$ forms are linearly independent and exhaust the invariant
orbits.  The three missing odd-parity orbits have negative stabilizer.  On
reduction modulo $2$ they do become invariant; hence the image of $F_R$ has
dimension $45$, although $\dim_k M_k^H=48$.  It is essential to retain the
actual liftable space
\[
 U=U_R\otimes_R k,\qquad F=\operatorname{im}(F_R\otimes_R k\longrightarrow M_k).
\]

Choose nine elements $q_i\in U_R$ and three elements $f_j\in F_R$, and use the
twenty-one equations
\begin{equation}\label{degree:equations}
 q_1,Bq_1,\ldots,q_9,Bq_9,f_1,f_2,f_3.
\end{equation}
Their span is stable under $G$.  On the special fiber the parameter space is
the affine space $\mathcal A=U^9\times F^3$, of dimension
\[
 N=9\cdot84+3\cdot45=891.
\]

\section{Base loci and the rank of the value conditions}
All loci in this and the next three sections are on the special fiber.
Write $\gamma=AB$.  For a block put $\ell_{r,n}=\sum_{a,b}x_{r,n,a,b}$.
Since $D_{r,n}=\ell_{r,n}^2$, the common zero locus of $F$ lies where every
augmentation $\ell_{r,n}$ vanishes.  Such a block has the form
\[
 (x_{00},x_{10},x_{01},x_{11})=(t,t+u,t+v,t+u+v).
\]
On it the forms $P,Q,R$ reduce respectively to $v^2+uv$, $u^2+uv$, and $uv$.
For an even block all three vanish if and only if $u=v=0$.  For an odd block
the first two vanish if and only if $u=v$, which is precisely the condition
of being fixed by $\gamma$.  The cross-block correlations vanish on these
vectors as well: in characteristic two their terms occur in equal pairs.
It follows that the support of the base locus is
\[
 \mathcal B=\pi_k\bigl(\mathbf P(V_0^H\oplus V_1^\gamma)\bigr),
 \qquad\dim\mathcal B=3+6-1=8.
\]
Here $\gamma$ fixes the even blocks also, so this is a nonfree locus.

The system $U$ is base point free.  Indeed, in a nonzero parity block choose
a linear form $\lambda$ nonzero at both $v$ and $Av$; the infinite field $k$
allows this choice.  Then $\lambda A\lambda\in U$ is nonzero at $v$.
Let $\mathcal E$ be the closed locus where the two evaluations
\[
 U\longrightarrow L_p\oplus L_p,\qquad q\longmapsto(q(p),(Bq)(p))
\]
have rank one.  They never have rank zero.  If they are proportional with
factor $c$, applying $B$ again gives $c^2=1$, hence $c=1$.

To identify $\mathcal E$, we verify that the quadratic $A$-invariants separate
affine $A$-orbits in each parity.  Write the six pairs of coordinates as
$(t_i,t_i+s_i)$, so $A(t_i)=t_i+s_i$.  Among the invariants are
\[
 s_i^2,\qquad s_it_j+s_jt_i,\qquad t_i^2+s_it_i.
\]
If two vectors have the same invariants, the first expressions give $s=s'$.
When some $s_j\ne0$, the second expressions give $t'-t=d s$ for one scalar
$d$, and the last expressions give $d^2+d=0$.  Thus the two vectors are
equal or differ by $A$.  When every $s_i=0$, the last expressions determine
the vector by its squares.  This proves the assertion.  Therefore
\[
 \mathcal E=\bigcup_{\epsilon_0,\epsilon_1\in\{0,1\}}
 \pi_k\bigl(\mathbf P(V_0^{A^{\epsilon_0}B}
                  \oplus V_1^{A^{\epsilon_1}B})\bigr),
 \qquad\dim\mathcal E=11,
\]
and $\mathcal B\subset\mathcal E$.

Let $\mathcal T$ be the open set where, in each parity, at least one of the
three blocks has nonzero augmentation.  Its complement has dimension $20$:
for either parity the three augmentation equations cut a projective
$20$-space in $P_k$.  A block of nonzero augmentation represents a unit of
\[
 k[H]=k[\epsilon,\delta]/(\epsilon^2,\delta^2).
\]
Its four translates are therefore linearly independent.  In particular
$\mathcal T\subset C_k^\circ$, the $H$-action is free there, and
$\mathcal T\cap\mathcal E=\varnothing$.

At a point $p$ the value conditions imposed by \eqref{degree:equations} have
the following ranks:
\[
\begin{array}{c|c|c}
 \text{stratum outside }\mathcal T&\text{dimension bound}&\text{rank}\\ \hline
 (C_k\setminus\mathcal T)\setminus\mathcal E&20&21\\
 \mathcal E\setminus\mathcal B&11&12\\
 \mathcal B&8&9.
\end{array}
\]
The nine pair parameters and the three invariant parameters are independent.
For each stratum the rank exceeds its dimension.  The incidence of a common
zero outside $\mathcal T$ consequently has dimension at most $N-1$.  Its
projection to $\mathcal A$ is closed, since $C_k\setminus\mathcal T$ is
projective.  Thus a nonempty open set of parameters has every common zero in
$\mathcal T$.

\section{First jets of the pair system}
Fix $p\in\mathcal T$. In each parity choose a block with nonzero
augmentation. One of its two pair sums is nonzero. Call it $s_0$
and normalize it to $1$.  The eleven remaining coordinates in that parity are
five $s_i$ and six $t_i$.  The following functions are quotients of
$A$-invariant quadratics by $s_0^2$:
\[
 s_i\ (i\ne0),\qquad t_i+s_it_0\ (i\ne0),\qquad t_0^2+t_0.
\]
Their eleven differentials form a basis: the last differential is $dt_0$,
and the others successively recover $ds_i$ and $dt_i$.  Apply this separately
to the two parities.  Trivialize $L$ by $s_{0,0}^2$ and put
$w=s_{0,1}^2/s_{0,0}^2$.  The odd-parity functions are multiplied by the
nonzero scalar function $w$; the section $s_{0,1}^2$ supplies $dw$.  Thus we
obtain all $23$ cotangent directions on $C_k$, as well as the constant value
from $s_{0,0}^2$.  This proves the surjectivity of the first-jet map
\[
 U\longrightarrow L_p\otimes_k\mathcal O_{C_k,p}/\mathfrak m_p^2.
\]

We must impose a second value without losing a first derivative at $p$.
Choose an even-parity block with nonzero augmentation.  Its four translates
$v,Av,Bv,ABv$ are independent, so there is a linear form $\lambda$ such that
\[
 \lambda(v)=\lambda(Av)=0,
 \qquad\lambda(Bv)=\lambda(ABv)=1.
\]
The form $\lambda A\lambda$ has zero first jet at $p$ and value $1$ at $Bp$.
It uses only even coordinates, so its first jet is zero also in the central
quotient direction $dw$.  Subtracting a multiple of this form imposes the
second value while preserving any chosen first jet.  Hence, with
\[
 U_p=\{q\in U:q(p)=(Bq)(p)=0\},
\]
the map $q\mapsto dq_p$ surjects onto $T_p^*C_k\otimes L_p$.
For $a\ne b$ the operator $a+bB$ is invertible, since its square is
$(a+b)^2$, and preserves $U_p$.  Therefore
\begin{equation}\label{degree:pair-derivative}
 U_p\longrightarrow T_p^*C_k\otimes L_p,
 \qquad q\longmapsto a\,dq_p+b\,d(Bq)_p
\end{equation}
is surjective whenever $a\ne b$.

\section{Sixteen directions from liftable traces}
Put $J=(1+B)U$.  We have $J\subset F$, because $q+Bq$ is the reduction of
the integral trace of an element of $U_R$.  The space $J$ contains the six
forms $D_{r,n}$ and the $24$ cross-block correlations
\[
 C_{r,s,h}=\sum_{g\in H}x_{r,n,g}x_{s,n,g+h}
 \qquad(r<s,\ h\in H).
\]
Each is the trace of an $A$-orbit sum.

Use the blocks containing the chosen pair sums. Keep these two
blocks, the two normalizations, and $w$ fixed, and vary the other four blocks.
Their sixteen coordinates give independent tangent directions on $C_k$.
For each variable block, its four correlations with the chosen block have
differential matrix equal to convolution by that chosen block in $k[H]$.
It is invertible, since the augmentation is nonzero.  In odd parity the
matrix is additionally multiplied by $w\ne0$.  Hence the differentials of
the correlations span the dual of these sixteen directions.

The form $D$ of the chosen even block is nonzero at $p$ and constant along
these directions.  Subtracting a suitable multiple of $D$ imposes zero value
without changing these derivative restrictions.  Thus
\begin{equation}\label{degree:trace-rank}
 \dim_k d_p(J_p)\geq16,
 \qquad J_p=\{r\in J:r(p)=0\}.
\end{equation}
The same bound holds for $F_p$.  Moreover the trace $U_p\to J_p$ is
surjective.  If $r=q+Bq$ vanishes at $p$, then $q(p)=(Bq)(p)$; subtract an
$H$-invariant form with that value.  Such a form exists because the chosen
$D$ is nonzero.  Its trace is zero in characteristic two, so this subtraction
does not change $r$ and makes both values zero.

\section{A uniform smoothness incidence argument}
On $\mathcal T$ the $21$ value conditions are independent.  At a common zero,
failure of the $21$ differentials to be independent is equivalent to the
existence of a multiplier
\[
 (a_1,b_1,\ldots,a_9,b_9,c_1,c_2,c_3)\in\mathbf P^{20}
\]
with
\[
 \sum_{i=1}^{9}\bigl(a_i\,dq_i+b_i\,d(Bq_i)\bigr)
       +\sum_{j=1}^{3}c_j\,df_j=0.
\]
If some $a_i\ne b_i$, variation of $q_i$ under its two value constraints
gives all $23$ differential conditions by \eqref{degree:pair-derivative}.
The corresponding incidence has dimension at most
\[
 (N-21)-23+23+20=N-1.
\]
If every $a_i=b_i$, the multiplier lies in $\mathbf P^{11}$.  A nonzero pair
coefficient gives variation through $d_p(J_p)$; if every pair coefficient is
zero, a nonzero $c_j$ gives variation through $d_p(F_p)$.  In either case
\eqref{degree:trace-rank} supplies at least $16$ conditions, so the dimension
is at most
\[
 (N-21)-16+23+11=N-3.
\]
These are ranks of maps between vector bundles locally on the point and
multiplier spaces.  Stratifying by rank and applying the dimension theorem
for finite-type morphisms proves that the closure of the bad-parameter image
has dimension less than $N$; this uses the precise fiber-dimension assertion
in Stacks, Tag~0B2L \cite{picard:Stacks}.

Intersect its open complement with the avoidance open constructed above.
This gives a nonempty open subset of $\mathcal A$ whose common zero scheme
$Z_k\subset C_k$ is contained in $\mathcal T$ and is smooth of dimension two.
It is nonempty: an ideal of $21$ forms in the polynomial ring in $24$ variables
has a minimal prime of height at most $21$ (Stacks, Tag~0BBZ).  Its homogeneous
cone has dimension at least three, and cannot be supported at the origin.
Its projectivization therefore has dimension at least two.  The finite
surjection $\pi_k$ identifies its image with $Z_k$.

\section{Lifting the construction over the discrete valuation ring}
Choose a $k$-point of the good parameter open and lift its coefficients in the
explicit integral bases of $U_R$ and $F_R$.  Let $Z\subset C$ be the zero
scheme of the resulting $21$ sections of $L$, and let $Y=\pi^{-1}Z$.
No assertion that all special-fiber invariants lift is needed: the
$45$-dimensional space $F$ was defined as the image of the integral invariants.

In $C$ take the union of the complement of $C^\circ$ and the three fixed
loci of the nonidentity elements of $H$.  It is closed.  Its intersection
with $Z$ is proper over the local scheme $\operatorname{Spec}(R)$ and has
empty special fiber.  Its closed image consequently is empty.  Thus
$Z\subset C^\circ$ and the $H$-action on $Z$ is free on all test schemes.

The locus on $Z$ where the map
\[
 (L^{-1}|_Z)^{\oplus21}\longrightarrow
 \Omega^1_{C^\circ/R}|_Z
\]
has rank less than $21$ is also closed and proper, and has empty special
fiber.  It too is empty.  The displayed polynomial charts of $C^\circ$ and
an invertible $21$-minor give standard smooth presentations of $Z/R$ of
relative dimension $2$ (Stacks, Tags~00T6 and 00T7). Indeed, adjoining
a variable $z$ with $wz-1=0$ multiplies the minor by the unit $w$ when
we include the column of $z$.  This establishes
flatness together with smoothness, without assuming flatness in advance.

The morphism $Y\to Z$ is the base change of the $\mu_2$-torsor
$P^\circ\to C^\circ$ and is finite locally free of rank two.  Hence $Y/R$
is flat.  The standard smooth presentations make the $21$ equations of $Z$
a relative regular sequence.  Pulling that sequence back along the flat
\emph{ambient} map $P^\circ\to C^\circ$ proves the complete-intersection
assertion for $Y$; equivalently, apply Stacks, Tags~00T7(7) and 02JN.  The
argument persists after geometric base change and gives codimension $21$
in $\mathbf P^{23}$ on every geometric fiber.

The reductions of the $21$ quadratics are linearly independent.  Otherwise
their ideal would be generated by at most $20$ forms, contrary to its
codimension $21$.  A coefficient minor of size $21$ is therefore a unit in
$R$, giving a left inverse to the coefficient matrix.  Their span $W$ is a
free direct summand of $S_2$ of rank $21$ and is $G$-stable by construction.

\section{The quotient, projectivity and connectedness}
The group scheme $H$ is finite locally free and constant, its action on the
projective scheme $Z$ is free, and Stacks, Tag~07S7, gives a scheme
$X=Z/H$ with $Z\to X$ an fppf $H$-torsor.  After an fpqc trivialization it
is the projection $H\times X\to X$; finite local freeness of rank four and
the \emph{étale} property therefore descend (Tags~02VO and 02VN).
Smoothness of $X/R$ follows from the smoothness of $Z/R$, since smoothness is
local for the \emph{étale} topology on the source (Tag~036U).

For completeness, separatedness descends from the following description of
the diagonal.  After the fpqc cover $Z\times_R Z\to X\times_R X$, it is the
disjoint union of the four graphs of the $H$-action.  Each graph is closed,
and freeness makes them disjoint; their union is a closed immersion.
Closed immersions descend fpqc (Tag~02L6).  The proper surjection $Z\to X$
makes $X/R$ universally closed.  Moreover $X$ is quasi-compact as the image
of $Z$, and smoothness makes it locally of finite type.  It is therefore
proper (Tag~03GN).

The action on the graded algebra $T_R$ supplies an $H$-linearization on
$L|_Z$.  It is an effective descent datum along the torsor.  Quasi-coherent
descent and descent of finite local freeness give an invertible sheaf
$\mathcal N$ on $X$ whose pullback is $L|_Z$ (Tags~023T and 05B2).
This pullback is ample.  Since $Z$ and $X$ are proper over the noetherian
ring $R$ and $Z\to X$ is finite surjective, ampleness descends by
Tag~0B5V.  A proper morphism to the affine noetherian base with an ample
invertible sheaf is projective (Tag~0B45).  Thus $X/R$ is projective.

The composite $Y\to X$ is a $G$-torsor.  Functorially, two points of $Y$
over the same point of $X$ first determine a unique element of $H$.  Lift
this element by the section of \emph{schemes}
$(a,b)\mapsto(1,a,b)$ of $G\to H$; no multiplicativity of this section is
assumed.  After this lift the two points lie over the same point of $Z$ and
are related by a unique element of $\mu_2$.  The two torsor isomorphisms
therefore give an isomorphism
\[
 G\times_R Y\simeq Y\times_XY.
\]
The composite is finite faithfully flat of rank $8$, and the action is
scheme-theoretically free, including infinitesimal stabilizers.

Let $\Omega$ be an algebraic closure of a residue field of $R$.  The regular
sequence on $\mathbf P_\Omega^{23}$ gives a Koszul resolution of
$\mathcal O_{Y_\Omega}$ of length $21$, with terms that are sums of
$\mathcal O(-2j)$ for $0\leq j\leq21$ (Tag~062F).  Intermediate cohomology
of these line bundles vanishes (Tag~01XT).  The top cohomology can occur
only in total degrees at least $23-21=2$; it cannot change the degree-zero
term.  Consequently
\[
 H^0(Y_\Omega,\mathcal O_{Y_\Omega})=\Omega.
\]
This makes $Y_\Omega$ connected.  Its surjective image $X_\Omega$ is connected
as well.  We have obtained all the assertions about the quadratic construction.

\section{Why linear equations cannot suffice}
Suppose a $G$-stable space $E$ of at most $21$ linear equations had a free
common zero scheme.  On the special fiber central diagonalizability gives
\[
 E=E_0\oplus E_1,\qquad e_0+e_1\leq21,
 \qquad e_n=\dim_kE_n.
\]
Only the even equations restrict nontrivially to $\mathbf P(V_0)$, so avoiding
that projective $11$-space requires $e_0\geq12$.  Similarly avoiding
$\mathbf P(V_1)$ requires $e_1\geq12$.  Both pure-block spaces have the whole
central $\mu_2$ as stabilizer, and hence both must be avoided by a free action.
The resulting inequality $24\leq e_0+e_1\leq21$ is impossible.  Thus degree
one cannot work.  Together with the construction above this proves
Theorem~\ref{thm:degree-two-minimum}.\hfill$\square$

\section{Scope of the calculation and source comparison}
The key refinement of the general Serre--Raynaud construction is the use of
nine $A$-invariant pairs and three liftable $H$-invariants, with the separate
rank estimates $23$ and $16$.  Raynaud's general existence argument chooses
sections of a sufficiently ample quotient polarization; it does not supply
this degree bound.  The group scheme $G$ is the one of his Lemma~4.2.1 for
$p=2$ and the symplectic plane over $\mathbf Z/2\mathbf Z$.  By his
Proposition~4.2.4 the torsion Picard scheme of the surface $X$ of
Theorem~\ref{thm:degree-two-minimum} is therefore finite over $R$ and not
flat: its special fiber has rank at least eight, the rank of $G$, while its
geometric generic fiber has order four, the order of the largest commutative
quotient of the dihedral group of points of $G$ in characteristic zero.  By
his Remark~4.2.6\,i) the special fiber is
$\mu_2\times\mu_2\times\mathbf Z/2\mathbf Z$, and the largest flat subgroup
scheme is $\mu_2\times\mu_2$
\cite[pp.~135 and 138--139]{degree:Raynaud}.  For the group
on arbitrary test schemes, the comparison with the invariant
equations of degree \(768\), and the neutral functor on the
Witt thickenings, see Theorem~\ref{ib:vertical-two} and
Corollary~\ref{ib:witt-neutral}. This is the degree question
of \cite[\S10]{ib:variation-paper}.

Bombieri--Mumford credit Miles Reid in
their related quadratic construction \cite[p.~222]{degree:BombieriMumford}.
The length-two results cited above are antecedents, not a proof of the
rank-eight minimum.

Bassan has recently carried out the construction of Godeaux and Serre for
an arbitrary finite group scheme $G$ over an infinite perfect field, with
complete intersections that are regular in codimension two in place of
smooth ones.  The result is a smooth projective variety of every dimension
at least $\dim\operatorname{Lie}(G)+2$ whose fundamental group scheme in
the sense of Nori is $G$ \cite[Theorems~A and~C, Proposition~4.2 and Theorem~4.3]{degree:Bassan}.  The
surface $X$ above has dimension $\dim\operatorname{Lie}(G_k)+1$, and its
cover $Y$ is likewise not required to be smooth.

Exact auxiliary calculations count $156$ central
quadratic monomials, ranks $84$ and $45$ for the integral invariant spaces,
and rank $48$ for the full special-fiber invariant space.  Tests
over $\mathbf F_4$ also check the first-jet and correlation matrices at sample
points.  Their role is diagnostic.  Existence, freeness, the rank bounds at
every relevant point, and the degree-one obstruction are established by the
arguments printed above.

\section{A second construction using both integral signs}
\label{degree:alternative}

There is a different quadratic family proving
Theorem~\ref{thm:degree-two-minimum}.  It uses six pairs, six positive
eigenforms and three negative eigenforms.  Although the two eigencharacters
coincide over $k$, the reductions of their integral lattices are different.
We give the construction and its separate incidence calculation.

\subsection{The larger group and the two lattices}
Let $A_0$ act as $A$ only on the even coordinates, and let $A_1$ act as $A$
only on the odd coordinates.  Thus $A=A_0A_1$.  The involution $A_0$ commutes
with $G$, and
\[
 \widetilde G=G\times\langle A_0\rangle,
 \qquad K=\mu_2\times\langle A_0,A_1\rangle
\]
have ranks $16$ and $8$, respectively.  The subgroup $K$ is normal in
$\widetilde G$, with constant quotient of order two generated by $B$;
$G$ is normal of index two in $\widetilde G$.
Write
\[
 U_R=(S_2)^{\mu_2,A},
 \qquad I_{\pm,R}=\{f\in U_R:Bf=\pm f\}.
\]
A central-invariant quadratic is a sum of two pure-parity quadratics.
Invariance under $A_0A_1$ is therefore equivalent to separate invariance
under $A_0$ and $A_1$, so $U_R=(S_2)^K$.

On the orbit basis of $U_R$, the operator $B$ has $36$ signed orbits of size
two, nine positive fixed elements and three negative fixed elements.  Each
orbit of size two contributes one eigenvector for each sign.  Consequently
\[
 \operatorname{rank}U_R=84,
 \quad\operatorname{rank}I_{+,R}=45,
 \quad\operatorname{rank}I_{-,R}=39.
\]
On a size-two orbit the sum and difference vectors have determinant $2$ up
to sign.  In particular
\[
 U_R/(I_{+,R}+I_{-,R})\simeq(R/2R)^{36}.
\]
Diagonalizing after inverting $2$ does not give a basis over $R$.

The parameter module
\[
 U_R^6\times I_{+,R}^6\times I_{-,R}^3
\]
has rank $6\cdot84+6\cdot45+3\cdot39=891$.  For a parameter tuple use
\begin{equation}\label{degree:alternative-equations}
 f_1,Bf_1,\ldots,f_6,Bf_6,\quad
 g_1,\ldots,g_6,\quad h_1,h_2,h_3.
\end{equation}
Its ideal is $\widetilde G$-stable.  Independence of the equations will
follow from the codimension argument below.

\subsection{The effective reductions and their base loci}
On the special fiber write each block as
\[
 x_{00}=w,\quad x_{10}=w+u,\quad x_{01}=w+v,\quad
 x_{11}=w+u+v+s.
\]
Then
\[
 A(s,u,v,w)=(s,u,v+s,w+u),\qquad
 B(s,u,v,w)=(s,u+s,v,w+v).
\]
Set $C_0=AB$ for the third involution, and define the quadratic forms
\[
 \begin{split}
 p_A&=x_{00}x_{10}+x_{01}x_{11}=v^2+uv+sw+sv,\\
 p_B&=x_{00}x_{01}+x_{10}x_{11}=u^2+uv+sw+su,\\
 p_{C_0}&=x_{00}x_{11}+x_{10}x_{01}=uv+sw.
 \end{split}
\]
Let $\mathcal C=\operatorname{im}(1+B:U\to U)$, and let $I_+,I_-$
denote the actual reductions of the two integral lattices.  The signed
orbit calculation gives
\[
 \begin{split}
 I_+&=\mathcal C+
       \langle p_{B,r,0},p_{B,r,1},p_{C_0,r,0}:1\leq r\leq3\rangle,\\
 I_-&=\mathcal C+
       \langle p_{C_0,r,1}:1\leq r\leq3\rangle,\\
 U^B:=\ker(1+B)&=I_++I_-,
 \end{split}
\]
with dimensions $36,45,39,48$ for $\mathcal C,I_+,I_-,U^B$, respectively.
Indeed, in each parity the trace contains the sums on the size-four
monomial orbits and the three forms $p_{A,r}$, giving dimension $18$.
The remaining $B$-fixed basis vectors are the six $p_B$ with positive
sign and the six $p_{C_0}$ with sign $(-1)^n$.  Their supports give exactly
the additional nine and three dimensions displayed above.

For $L=A,B,C_0$, the subspace $V_n^L$ has dimension six, and $V_n^H$ has
dimension three.  The squares $s_r^2$ belong to $\mathcal C$.  When they
vanish, the cross-block traces give
$u_rv_t+v_ru_t=0$, so the three vectors $(u_r,v_r)$ are proportional.
The equations $p_{A,r}=v_r(u_r+v_r)=0$ restrict their common direction to
$v=0$ or $u=v$.  Thus, as supports,
\[
 \operatorname{Base}(\mathcal C|_{V_n})=V_n^B\cup V_n^{C_0}.
\]
The extra generators of the two lattices yield
\[
 \begin{split}
 Z_+&=\operatorname{Base}(I_+)
       =\mathbf P(V_0^H\oplus V_1^{C_0}),\qquad\dim Z_+=8,\\
 Z_-&=\operatorname{Base}(I_-)
       =\mathbf P(V_0^B\oplus V_1^B)
        \cup\mathbf P(V_0^{C_0}\oplus V_1^B).
 \end{split}
\]
Write $D_{L_0L_1}=\mathbf P(V_0^{L_0}\oplus V_1^{L_1})$ and
\[
 D=D_{BB}\cup D_{BC_0}\cup D_{C_0B}\cup D_{C_0C_0}.
\]
Each component has dimension eleven.  The pair evaluation
$f\mapsto(f(p),(Bf)(p))$ has rank two off $D$ and rank one on $D$.
This is the affine-orbit separation calculation used earlier for $U$:
the invariants $s_i^2$, $s_it_j+s_jt_i$ and $t_i^2+s_it_i$ separate
$A$-orbits in each parity.  Proportional evaluations have scalar $c$ with
$c^2=1$, hence $c=1$; in each nonzero parity block $Bp$ is $p$ or $Ap$.
Conversely this condition makes the evaluations equal.  The rank is never
zero because $U$ is base point free.

Let $\mathcal O\subset\mathbf P_k^{23}$ be the open set where the vector
$(s_{r,n})_{r=1}^3$ is nonzero for both parities.  Its complement is the
union of two projective $20$-spaces and contains $D$.  The ranks of the
value conditions in \eqref{degree:alternative-equations} give avoidance
of this complement.  Off $D$ they give $21>20$ conditions.  On
$D_{BB}$ or $D_{C_0B}$ outside
$F=\mathbf P(V_0^H\oplus V_1^H)$ they give $6+6=12>11$.
On the remaining two components outside $Z_+\cup Z_-$ they give
$6+6+3=15>11$.  On $Z_+\setminus Z_-$ the bound is $6+3=9>8$.
The intersections of the remaining components with $Z_-\setminus Z_+$
have dimension at most eight, and there the bound is $6+6=12>8$.
Finally $Z_+\cap Z_-=F$ has dimension five, and the six pair parameters
give $6>5$.  These strata cover the boundary, with overlaps harmless for
the dimension bound.  Every incidence therefore has dimension at most
$890$.  Since the boundary is projective, its image in the parameter
space is closed.  A nonempty parameter open avoids it.

On $\mathcal O$, the independent actions of $H$ in each parity are free:
being fixed by any of the three involutions forces all the corresponding
$s_r$ to vanish.  Both parity blocks are nonzero, which also makes the
central $\mu_2$-action free.  This proves freeness of
\[
 \widehat G_k=\mu_2\times H_0\times H_1
\]
and hence of its subgroups $\widetilde G_k$ and $G_k$.
The assertion includes infinitesimal stabilizers.  A nontrivial connected
subgroup of a stabilizer would lie in the central $\mu_2$, already
excluded; a remaining nontrivial finite subgroup over the algebraically
closed field would have a nonidentity constant point, also excluded.

\subsection{Coordinates on the quotient and the gradient spaces}
Form the free quotients
\[
 S^\flat=\mathcal O/\widehat G_k,\qquad
 V^\flat=\mathcal O/\widetilde G_k,\qquad
 T^\flat=\mathcal O/K_k.
\]
They are schemes by Stacks, Tag~07S7 \cite{picard:Stacks}, and
$T^\flat\to V^\flat\to S^\flat$ are finite \emph{étale} double covers.
In each parity choose a block $*$ with $s_*\ne0$ and normalize $s_*=1$.
For the other two blocks use
\[
 \begin{aligned}
 S_r&=s_r,& U_r&=u_r+s_ru_*,\\
 V_r&=v_r+s_rv_*,&
 W_r&=w_r+s_rw_*+u_*v_r+v_*u_r.
 \end{aligned}
\]
Before normalization the numerators over $s_*^2$ belong to
$\mathcal C$. Indeed, for two blocks $r,t$ in one parity put
\[
 \begin{aligned}
 S&=s_rs_t,& U'&=s_ru_t+s_tu_r,\\
 V'&=s_rv_t+s_tv_r,& W'&=s_rw_t+s_tw_r+u_rv_t+v_ru_t.
 \end{aligned}
\]
Substitute $x_{ij}=w+iu+jv+ij s$ in the four correlations.
For $(a,b)\in H$ this gives
\[
 C_{r,t,(a,b)}=W'+(1+a)U'+(1+b)V'+(1+a)(1+b)S .
\]
This change of basis is invertible. Taking $t=*$ gives the
four asserted numerators. Put
$\alpha=p_{A,*}$, $\beta=p_{B,*}$ and $\gamma=p_{C_0,*}$.
The anchor coordinates are recovered from
\[
 u_*^2+u_*=\beta+\gamma,\qquad
 v_*^2+v_*=\alpha+\gamma,\qquad
 w_*=\gamma+u_*v_*.
\]
The first two equations are Artin--Schreier equations. On their roots
$B$ adds $1$ to $u_*$ and $A$ adds $1$ to $v_*$ independently.
The relative coordinates are unchanged, and the remaining block
coordinates are recovered polynomially. Hence this is precisely
the \'etale quotient chart for the action in one parity.
Thus each parity quotient has eleven
independent coordinates, namely $\alpha,\beta,\gamma$ and the eight
relative coordinates.  Together with
$a=(s_{*,1}/s_{*,0})^2\ne0$, these give Laurent polynomial charts for
$S^\flat$ of dimension $23$.  The nine choices of anchor blocks cover it.

For every other block direct substitution gives
\[
 \begin{split}
 p_{A,r}&=S_r^2\alpha+V_r^2+U_rV_r+S_rW_r+S_rV_r,\\
 p_{B,r}&=S_r^2\beta+U_r^2+U_rV_r+S_rW_r+S_rU_r,\\
 p_{C_0,r}&=S_r^2\gamma+U_rV_r+S_rW_r.
 \end{split}
\]
For two other blocks, $S,U',V',W'$ have the same expressions with
$(s,u,v,w)$ replaced by $(S_r,U_r,V_r,W_r)$ and the analogous
tuple for $t$. Indeed the terms containing the anchor variables cancel
in pairs. Thus no further $\alpha,\beta,\gamma$ directions arise
from the correlations.

Trivialize by $s_{*,0}^2$.  Let $E$ be the cotangent space at a point of
$V^\flat$, identified with that of $S^\flat$ by \emph{étaleness}.
The derivative spaces of $\mathcal C,I_+,I_-$ are respectively
\[
 \begin{split}
 E_{\mathcal C}&=\langle da,\text{ sixteen relative differentials},
                         d\alpha_0,d\alpha_1\rangle,\\
 E_+&=E_{\mathcal C}+\langle d\beta_0,d\beta_1,d\gamma_0\rangle,\\
 E_-&=E_{\mathcal C}+\langle d\gamma_1\rangle.
 \end{split}
\]
Their dimensions are $19,22,20$, with
$E_{\mathcal C}=E_+\cap E_-$ and $E_++E_-=E$, where $\dim E=23$.
Each system contains the trivializing section, so its first jets range
over the direct sum of its value space $k$ and the displayed derivative
space.  In particular $U^B$ gives all first jets.

For a pair write $u_i=f_i+Bf_i\in\mathcal C$.  Locally on an \emph{étale}
trivialization of $T^\flat\to V^\flat$, the equations $(f_i,Bf_i)$ are
equivalent to $(u_i,f_i)$.  The trace map $U\to\mathcal C$ is
surjective with kernel $U^B$.  We may first prescribe the jet of $u_i$,
then adjust the jet of $f_i$ arbitrarily using that kernel.  Thus the
$21$ values are independent.  Subject to their vanishing, the gradients
range over the full structured product
\[
 E_{\mathcal C}^{6}\times E^{6}\times E_+^{6}\times E_-^{3}.
\]

\subsection{All fifteen supports of a gradient relation}
Denote the four groups of rows by $C,E,+,-$, with sizes $6,6,6,3$ and
allowed spaces $E_{\mathcal C},E,E_+,E_-$.  For a nonempty support $J$
of groups let $m_J$ be its number of rows and $r_J$ the dimension of
the sum of its allowed spaces.  A fixed nonzero relation with this
support imposes $r_J$ linear conditions.  Its multipliers vary in a
space of dimension at most $m_J-1$.  The locus admitting such a
relation therefore has codimension at least $r_J-m_J+1$.
All supports give the following bounds:
\[
\begin{array}{c|r|r|r@{\qquad}c|r|r|r}
 J&m_J&r_J&\text{bound}&J&m_J&r_J&\text{bound}\\ \hline
 C&6&19&14&E&6&23&18\\
 +&6&22&17&-&3&20&18\\
 C,E&12&23&12&C,+&12&22&11\\
 C,-&9&20&12&E,+&12&23&12\\
 E,-&9&23&15&+,-&9&23&15\\
 C,E,+&18&23&6&C,E,-&15&23&9\\
 C,+,-&15&23&9&E,+,-&15&23&9\\
 C,E,+,-&21&23&3&&&&
\end{array}
\]
The minimum is three.  Consequently the total singular incidence on
$V^\flat$ has dimension at most
\[
 891+23-21-3=890.
\]
Its image has nondense closure.  Outside that closure and the closed
boundary incidence, the common zero scheme descends to a smooth surface
in $V^\flat$.  A parameter exists because $k$ is algebraically closed
and the intersection of two nonempty opens in affine $891$-space is
nonempty.  The common zero scheme cannot be empty: the height bound
for $21$ homogeneous equations in $24$ variables gives projective
dimension at least two.  Its finite quotient has dimension exactly two,
so the original common zero scheme has codimension $21$.

\subsection{Lifting this family and returning to the original group}
Lift a good tuple in the displayed free integral parameter modules.
In the Cohen--Macaulay local rings of $\mathbf P_k^{23}$, the $21$
equations of codimension $21$ form a regular sequence.  Lifting a
regular sequence along the flat local morphism from the noetherian
DVR $R$ preserves regularity and makes the quotient flat near the
special fiber (Stacks, Tag~00MG).
The positive Koszul homologies are coherent and supported on the
projective zero scheme.  They vanish near the special fiber.  Their
proper supports therefore are empty, and Koszul exactness proves
regularity at every point of the zero scheme (Tag~09CC).  At points
over the generic point the base is a field, so flatness is automatic.
We obtain a flat relative complete intersection $Y/R$.  A unit
coefficient minor, as in the first construction, shows that its
$21$ equations span a free direct summand.

The stabilizer of the $\widetilde G$-action is finite over $Y$.
The identity section splits its augmentation as
$\mathcal O_{\operatorname{Stab}}=\mathcal O_Y\oplus J$.
The finite module $J$ detects nontrivial stabilizers, including their
infinitesimal parts; its formation commutes with the fiber test because
of this splitting.  Its proper support avoids the special fiber, hence
is empty.  Thus $\widetilde G$ and $G$ act freely on all of $Y$.

The free quotient $\widetilde X=Y/\widetilde G$ is a scheme, and
$Y\to\widetilde X$ is a finite locally free torsor.  Its special fiber
is the smooth surface constructed above.  Separatedness is checked by
the closed action relation after the finite faithfully flat cover; the
quotient is of finite type by descent, or by the Artin--Tate argument
on affine torsor charts.  Explicitly, if a finite algebra $B$ over a
subalgebra $A$ is of finite type over the noetherian ring $R$, choose
finite $A$-module generators of $B$ including $1$. Express their
pairwise products and a finite set of $R$-algebra generators of $B$
in those generators. Let $A_0\subset A$ be generated over $R$ by the
coefficients. The $A_0$-span of the module generators is a subalgebra
containing the algebra generators, so it equals $B$.
Then $A\subset B$ is finite over $A_0$, so is of finite type over $R$.
Universal closedness follows from the proper surjection from $Y$;
therefore $\widetilde X/R$ is proper.

Faithful flatness of the torsor makes the quotient rings $2$-torsion-free,
so they are flat over the DVR.  Finite presentation, flatness and the
smooth special fiber give smoothness near that fiber (Tag~01V9).
The nonsmooth locus is a closed subset of a proper $R$-scheme avoiding
the special fiber; it is empty.  The linearized bundle
$\mathcal O_Y(2)$ descends along the torsor, and its ampleness descends
along the finite surjection (Tags~023T, 05B2 and 0B5V).  Properness
with this ample bundle makes $\widetilde X$ projective.

Finally $X=Y/G\to\widetilde X$ is a torsor under
$\widetilde G/G\simeq(\mathbf Z/2\mathbf Z)_R$, as one verifies after
trivializing the $\widetilde G$-torsor.  It is finite \emph{étale}.
Hence $X/R$ is smooth and projective, and $Y\to X$ is the required
rank-eight torsor.  The same length-$21$ Koszul resolution used above
gives $H^0(Y_\Omega,\mathcal O)=\Omega$ on every geometric fiber.
Faithfully flat pullback injects $H^0(X_\Omega,\mathcal O)$ into this
field, so $X_\Omega$ is connected.

There is also a second short proof that degree one cannot suffice.
A codimension-$21$ linear complete intersection in $\mathbf P_k^{23}$
is a projective plane.  If it is stable, the constant involution $A$
acts on its three-dimensional vector space and has an eigenline over
$k$.  Its projectivization is a fixed point, contradicting freeness.
The pure-parity dimension obstruction proved earlier also covers any
system of at most $21$ linear equations.

This argument uses two effective integral eigenlattices and all fifteen
supports of a structured gradient relation.  The nine-pair construction
instead uses the full pair derivative and a lower bound for traces.
Both prove the same minimum without identifying the two lattices modulo
$2$.

\setcounter{chapter}{5}
\chapter{Torsors, gerbes and descent}
\label{ib:descent}

On a smooth projective geometrically connected curve without
a rational point the diagonal still gives
a map to the space of line bundles of degree one. The difference
of two values has degree zero. Can one recover the target of the
map from the differences alone? In the notes headed \emph{Albanese}
Grothendieck begins with just this descent problem for an arbitrary
group \cite[scans 59--60, folios 58--59]{ib:montpellier57}.
The extra datum carried by the curve is a trivialization of the
torsor over the curve itself. For the Jacobian the order of the
two points will also determine a sign
\cite[scans 23--25]{ib:montpellier59}.

\section{A torsor with a map into it}
\label{ib:pairs}

\subsection{The triangle and the diagonal}

Let \(X\to S\) be faithfully flat and quasi-compact and let
\(G\) be an \(S\)-group scheme. Write actions on the right, as
specified by the insertion on scan~60. Work first with fpqc
sheaves. For a right \(G\)-torsor \(P\) and a morphism
\(u:X\to P\), put
\begin{equation}\label{ib:right-difference}
           u(y)=u(x)d(x,y).
\end{equation}
Here \(x,y\) are points of \(X\) over the same test scheme.
Then \(d:X\times_S X\to G\) is a morphism of schemes.
Neither \(X\) nor \(P\) needs to have a group law.

\begin{proposition}[The descent datum on the trivial torsor]
\label{ib:pair-descent}
The isomorphism classes of \((P,u)\), with \(G\) fixed,
correspond bijectively to the morphisms \(d\) satisfying
\[
             d(x,y)d(y,z)=d(x,z)
             \qquad\text{on } X\times_S X\times_S X .
\]
An isomorphism respecting the map and the action, when it
exists, is unique. If \(X\to S\) is also proper and finitely
presented, \(\OO_S\to f_*\OO_X\) is universally an isomorphism
for \(f:X\to S\), and \(G\) is separated, the condition on
three points is equivalent to \(d(x,x)=1\) on \(X\).
\end{proposition}

\begin{proof}
The equation follows by computing \(u(z)\) in the coordinates
with origin \(u(x)\). Conversely glue copies of \(G_X\) by
sending the coordinate \(a\) at \(y\) to \(d(x,y)a\) at \(x\).
These left translations commute with the given right action.
Explicitly, a section over \(T\) is a map \(a:X_T\to G_T\)
with \(a(x)=d(x,y)a(y)\). Over \(T\) with \(t\in X(T)\),
evaluation at \(t\) identifies the sheaf with \(G_T\), with
inverse \(b\mapsto(x\mapsto d(x,t)b)\). The equation implies
\(d(t,t)=1\). The value \(b=1\) gives \(u(t)\).
This recovers \eqref{ib:right-difference} and shows uniqueness
after the faithfully flat cover.

For the last assertion work after a base change giving
\(t\in X(S)\). Such a base change is available by taking
\(X\) itself, with its diagonal. The geometric fibres are
connected, since they have no nontrivial idempotent.
For any \(v:X\times_S X\to G\) consider
\[
   b(x,y)=v(x,t)^{-1}v(x,y)v(t,y)^{-1}v(t,t).
\]
It is the identity on both axes. On the first copy of \(X\)
let \(D\) consist of those \(x\) for which the whole fibre
in the second variable maps set-theoretically to the identity.
This locus is closed. Its complement is the projection of
the open complement of the equalizer with the identity, and
the projection is flat and locally of finite presentation.

It is also open. Regard \(b\) as a map over the first copy
into \(G_X\). Take an affine open about the identity over
\(x\in D\), working over an affine base neighbourhood of \(x\).
Properness removes the image of the inverse image of its
complement. Over the remaining neighbourhood \(b\) factors
through the first projection, since the functions along
that projection come from the base. Evaluation at \(y=t\)
makes the factor the identity, including on nilpotents.
Thus \(D\) is open and contains \(t(S)\), so equals \(X\).
This is the two-factor argument of
\cite[scans 25--29]{ib:montpellier57}, in the flat case.
Compare Proposition~\ref{ib:two-maps}.

Apply it to \(v=d\) with \(d(x,x)=1\). We obtain
\[
 d(x,y)=d(x,t)d(t,y)=d(t,x)^{-1}d(t,y).
\]
Cancellation now gives the triangle identity in the indicated
order. It descends as an equality of morphisms.
\end{proof}

The margin on scan~60 proposes taking maps to \(G\) modulo
constants and passing to a sheaf. If \(P\) has an origin,
the pair is given by a map \(a:X\to G\), and \(d(x,y)=
a(x)^{-1}a(y)\). Two such maps give the same \(d\) precisely
when one is obtained from the other by left translation by a
section of \(G\) over \(S\). Indeed if \(a,b\) have the same differences,
\(b a^{-1}\) has the same pullbacks along the two projections. Since every pair
has an origin after the cover \(X\to S\), the sheaf of pairs
is the associated sheaf of this orbit presheaf. Its value
on \(S\) may contain pairs absent from the orbit set on \(S\).

\subsection{Effectivity}

A torsor in schemes requires the effectivity condition written
twice on scan~60 \cite[scans 59--61]{ib:57-alb}.
Here are the precise sufficient conditions we use.
For affine \(G\), the algebra of the trivial torsor descends
as a quasi-coherent algebra. Its relative spectrum represents
\(P\) \cite[Tag 0245]{picard:Stacks}. If \(X\to S\) is fppf,
the single covering morphism suffices for effectivity in
algebraic spaces \cite[Tag 0ADV(1)]{picard:Stacks}.
For a scheme there is also the following useful test.

\begin{lemma}[A finite locally free multisection]\label{ib:pair-effective}
Suppose Zariski locally on \(S\) there is a finite locally free
surjection \(Z\to S\) with a map \(Z\to X\) over \(S\).
If \(G\) is quasi-projective over \(S\), the torsor is a scheme.
\end{lemma}

\begin{proof}
Over an affine open of \(S\), trivialize over \(Z\) by the
given map. The descent relation on \(G_Z\) has finite locally
free source and target projections, both obtained by base
change from \(Z\to S\). Each orbit lies in an affine open,
since a finite set of points of a quasi-projective scheme
over an affine base has such a neighbourhood. The finite
locally free descent lemma
\cite[Tags 03JE and 0CCH, Lemma 39.25.1]{picard:Stacks}
shrinks it to an invariant affine open about the orbit.
Indeed one discards points whose orbit meets the complement,
using the norm of local equations to obtain affine
neighbourhoods. More explicitly, on the original affine
open choose a principal open containing the orbit and
contained in the remaining invariant open. Take the norm
of the pullback of its defining function along the target
with respect to the source. This norm on the invariant
open is nonzero precisely when the entire orbit is in
the principal open. Its nonvanishing locus is invariant
and is principal also in the chosen principal open.
Affine descent on these opens followed by
gluing represents the sheaf. The local representatives
on the base agree by uniqueness.
\end{proof}

In the first bracket on scan~60 the quasi-projectivity
condition is written with \(X\), in the second with \(G\).
The scheme being descended in this proof is \(G_Z\). The
map to \(X\) supplies its trivialization. These are different
uses of the two schemes. Even for a smooth proper elliptic
group, descent as an algebraic space can give a nonschematic
torsor. See Example~\ref{ib:cone-torsor} for the descent
maps in the example of Zomervrucht
\cite[\S\S2--3]{ib:zomervrucht}.

\subsection{The minimal pairs of scan 61}

At the foot of scan~60 the target varies. Fix a noetherian
base \(S\) and an fppf cover \(X\to S\) by a scheme. Consider
fppf torsors under commutative projective group schemes over
\(S\). A morphism consists of a homomorphism of groups and
a map of torsors equivariant for that homomorphism. Use
sheaf torsors so that a subgroup need not be flat.
The quantity \(T_X(P)=\Hom_S(X,P)\) in the manuscript is now
a covariant functor on this category.

\begin{proposition}[The pro-object on scan 61]\label{ib:pair-pro}
The pairs \((P,u)\) for which \(d\) factors through no
proper closed subgroup of the acting group give a
pro-representation of \(T_X\).
\end{proposition}

\begin{proof}
For a pair under \(G\), intersect the closed subgroups through
which \(d\) factors. Finite intersections still have the
property, and descending chains stabilize by noetherianity
of \(G\). Thus there is a least such \(H\). Here the
factorization for the displayed difference on scan~61 is
through \(H\to G\), since that difference takes its values
in \(G\). The cocycle with values in \(H\) gives a pair
mapping to the old one. A closed subgroup is again projective.
This supplies the minimal pairs of the manuscript
\cite[scans 60--62]{ib:montpellier57}.

There is a pair for the trivial group. Reduce a product of
two pairs to obtain a common predecessor. Two maps from
a minimal pair to any pair over \(X\), meaning that the maps
respect \(u\), must coincide. Their homomorphisms agree on
\(d\), hence on all of the group by the closed equalizer
condition. Their maps of torsors now agree after using \(u\)
as origin over \(X\). Thus the minimal pairs form a cofiltered
system. One can choose a set of representatives by using
projective embeddings of the groups and their cocycles on
the fixed \(X\times_S X\).

Write the resulting torsors as \(P_i\) with maps \(u_i\).
The natural map
\[
    \colim_{i}\Hom(P_i,P)\longrightarrow T_X(P),
             \qquad h\longmapsto h u_i ,
\]
where the transition maps are by precomposition, is surjective
by reduction. Two representatives with the same image agree
on a common predecessor by uniqueness applied to the pair
on \(P\) with that image. This proves injectivity as well.
\end{proof}

The construction uses products and equalizers for pairs.
An equalizer of two maps between unmarked torsors can be
empty. Nor has one shown that the pro-object is constant.
The sentence proposing this last step is cancelled on
scan~61. The following lines restrict the target to abelian
schemes, a restriction under which duality applies.

\section{The two Albanese objects}
\label{ib:two-albanese}

Suppose henceforth that \(f:X\to S\) is proper, flat and
finitely presented and that \(\OO_S\to f_*\OO_X\) is universally
an isomorphism. Use the fppf topology. Write \(P=\Pic_{X/S}\).
For an abelian scheme \(A\), let \(B=A^\vee\). We use
\(B=\Pic^0_{A/S}\) and \(A=\Pic^0_{B/S}\) via evaluation.
The two subscripts serve different purposes in the chain on
scan~61. The transcription has \(B/S\) twice. The earlier
reading records hesitation over the second letter
\cite[scan 61, line 17]{ib:57-alb}. The boxed formula and the
passage through divisorial correspondences specify the
direction of duality independently of that letter.

\subsection{Evaluation and the gerbe of lines}

An \(A\)-torsor \(Q\) with a map \(X\to Q\), up to isomorphism,
is equivalent to a homomorphism
\[
                        i:B\longrightarrow P .
\]
This is the step needed in
\cite[Theorem 3.3(iii), pp.~237--238]{picard:FGA}.
The construction works with a \emph{given} \(i\), even the
zero map. The distinction is explicit at the turn of
\cite[scans 20--21]{ib:montpellier59}.
Here is how the descent datum can be read from the obstruction
to a single universal line.

For a test scheme \(T\to B\) with structural point \(b\in B(T)\)
take the groupoid of lines \(L\) on \(X_T\) representing
\(i(b)\), with isomorphisms of lines. This is a gerbe over \(B\)
banded by \(\mathbf G_m\). Lines and their isomorphisms
descend, representatives exist locally and become isomorphic
locally by the definition of the Picard sheaf. The band is
given by scalar multiplication since all units on \(X_T\)
come from \(T\). A line on \(X\times_S B\) for the universal
point would be a global object of this gerbe.
Compare the cohomological obstruction in
\cite[\S9, sequence (7)]{picard:LaurentSchroer}.

Choose \(x\in X(S')\) on a cover of \(S\). Evaluating a
representative at \(x\) gives a line on its base. Divide
the representative by the pullback of this line. All scalar
automorphisms now act trivially on the quotient, which
descends with its trivialization at \(x\). Write \(W(x)\)
for the resulting line on \(X_{S'}\times_{S'}B_{S'}\).
It is canonically trivial on \(X_{S'}\times 0_B\), since that
class vanishes and the trivialization at \(x\) is prescribed.
If a second section \(y\) is given, put
\[
    D(x,y)=W(x)|_{y\times B},\qquad
    W(y)\simeq W(x)\otimes p_B^*D(x,y)^{-1}
\]
over the common base, where \(p_B\) denotes projection.
Equivalently, on any local representative \(W\) the first
line is \(W_y\otimes W_x^{-1}\). This expression is independent
of a tensor factor from \(B\). It is pointed at \(0_B\),
and the class \(d_i(x,y)\) belongs to \(A\) by connectedness
on geometric fibres, since \(d_i(x,x)=0\).
Evaluation at \(z\) gives canonical identifications
\[
              D(x,y)\otimes D(y,z)\simeq D(x,z)
\]
compatible on quadruples, by cancellation. Their classes
therefore give \(Q\) by Proposition~\ref{ib:pair-descent}.
The origin corresponding to \(y\) has coordinate
\emph{positive} \(d_i(x,y)\) in the chart at \(x\), even
though the change from \(W(x)\) to \(W(y)\) uses its inverse.

Conversely, an origin \(u(x)\) turns \(u:X\to Q\) into a
pointed map to \(A\). Pullback of algebraically trivial
line classes gives \(i\). Translation acts trivially on
these classes \cite[Corollary 4.7]{picard:LaurentSchroer},
so the homomorphism descends. Pulling back the rigidified
Poincar\'e bundle recovers precisely \(W(x)\) by its two
trivializations. This gives both inverse identities. For
the line-by-line comparison on the two products and the
determinant obtained from \(W(x)\) see
Proposition~\ref{ib:alb-pair} and \S\ref{ib:det-origins}.

Brochard gives a related construction before passage to classes
\cite[Definitions 7.1--7.2]{ib:brochard}. The Picard stack
has kernel \(B\mathbf G_m\) over the Picard sheaf. Evaluation
at \(x\) on this kernel is the identity because pullback
from the base followed by \(x^*\) is the identity.
In the dual sequence the evaluation therefore lies over
\(1\in\ZZ\). Two evaluations differ by a map on the Picard
sheaf. Restricting that difference along \(i\) gives the
ratio above. Brochard's Theorem~8.1 treats torsors under
abelian stacks. It assumes that \(\Pic^\tau_{X/S}\) is
an extension of a finite locally free group scheme by an
abelian scheme in the sense of his Proposition~2.16.
His Corollary~8.4 recovers the classical recipient under
the additional hypothesis on the abelian subgroup with
support \(\Pic^0\). The elementary construction with \(i\)
uses neither an extension of this kind nor a universal
line on all of \(X\times_S P\).

In particular, suppose \(X\) is already a torsor under \(A\).
Translations identify \(B\) with \(\Pic^0_{X/S}\) by descent.
For the resulting inclusion \(i\), the inverse construction
applied to the identity of \(X\) gives \(i\) itself, so \(Q\)
recovers \(X\) with its action. Compare the question addressed
by Lodh \cite[abstract]{ib:lodh}. For a projective principally
polarized abelian scheme over a noetherian base he describes
the class of a torsor by an extension of \(\ZZ\) by that
abelian scheme. Here the two evaluations recover the
difference cocycle without a choice of polarization.

\subsection{Which abelian subgroup suffices?}

\begin{theorem}[The passage from the group to the torsor]
\label{ib:alb-maximal}
Suppose \(i:B\to P\) identifies \(B\) with a closed subgroup
and on every geometric fibre identifies it with the largest
abelian subvariety of \(P^0\). Then
\[
                 \Alb^0_{X/S}=B^\vee,\qquad
                 \Alb^1_{X/S}=Q
\]
with \(u:X\to Q\) as above have the following property.
For any abelian scheme \(C\) and \(C\)-torsor \(V\), every
map \(v:X\to V\) factors uniquely through \(u\). The
factorization is equivariant for a unique homomorphism
\(B^\vee\to C\). The assertion holds after every base change.
\end{theorem}

\begin{proof}
The normalized bundle above gives \(u^*=i\) on the dual
of the translation group of \(Q\). Any homomorphism
\(a:B^\vee\to C\) pushes \((Q,u)\) out to a pair under \(C\),
by applying \(a\) to its difference. By pullback of the
Poincar\'e bundle the corresponding homomorphism is
\(i a^\vee\). Conversely, a morphism between two such torsors
has a unique linear part. After choosing origins, subtract
the value at zero. For the resulting pointed map \(h\) the
two-variable formula in the proof of
Proposition~\ref{ib:pair-descent}, applied to \(h(x+y)\),
gives additivity. The linear part is unchanged on translating
origins, hence descends. The assertion thus amounts to
factoring \(j=v^*:C^\vee\to P\) uniquely through \(i\).

Here is the finite-order argument indicated on scans~61--62
and in \cite[p.~238]{picard:FGA}. First work over a locally
noetherian base. The image of \(j\) on each geometric fibre
is an abelian subvariety, as a quotient of an abelian variety
by a closed subgroup. It therefore lands in \(B\) on that
fibre. Locally at a point of the base fix a prime \(\ell\)
invertible there. Both \(B[\ell^r]\) and \(P[\ell^r]\) are
\'etale by the isogeny theorem and
Theorem~\ref{ib:etale-power}. The inclusion between them is an
open immersion. Its inverse image on \(C^\vee[\ell^r]\)
contains every geometric point, so is the whole scheme.
Thus \(j\) takes all these torsion subschemes into \(B\).

To see why this suffices even over a nonreduced base, take a
noetherian local base ring \(R\), maximal ideal \(\mathfrak m\),
residue field \(k\), and an affine chart \(\Spec D\) in
\(C^\vee_R\). A section of the ideal of \(j^{-1}B\) vanishes
on all the indicated torsion subschemes in the chart. These
are flat over \(R\). Their special fibres are together dense
in the reduced special fibre by Lemma~\ref{ib:torsion-dense}.
If the section lies in \(\mathfrak m^d D\), its class in
\[
  \mathfrak m^dD/\mathfrak m^{d+1}D
   =(\mathfrak m^d/\mathfrak m^{d+1})\otimes_k(D/\mathfrak m D)
\]
vanishes. Indeed restriction to each torsion chart has the
same tensor description, so each coefficient in a basis of
the first factor vanishes on a dense set. Starting at \(d=0\)
gives membership in every power. Krull intersection in the
local rings over the closed point kills the section. Varying
the base point proves the factorization. This argument uses
the flat torsion schemes, in addition to the statement about
the images of the geometric fibres.

For arbitrary bases apply Laurent and Schr\"oer
\cite[Definition 8.1, Propositions 8.2--8.3 and
Theorem 10.2]{picard:LaurentSchroer}. The condition on
functions gives cohomological flatness in degree zero and
one-dimensional spaces of functions on the fibres. The
group \(\Pic^\tau_{X/S}\) is a locally separated algebraic
space of finite presentation by their Theorem~2.1.
All the homomorphisms here land in it by connectedness on
fibres. The torsor \(Q\) is a family of para-abelian varieties,
and the pullback \(u^*=i\) has precisely the fibre property
in their Definition~8.1. Their Proposition~8.3 supplies the
factorization of \(j\). In their proof one divides by \(B\)
and applies rigidity to the composite to the quotient on
local Artin bases. On such a base the quotient is schematic,
the closed fibre maps to zero, and a single affine
neighbourhood of zero contains the image. All functions
come from the base. Formal comparison and descent then give
the relative assertion. Their Theorem~7.2 preserves
maximality under field extension. All the normalized lines
and differences above commute with base change. This proves
the asserted universality on each new base.
\end{proof}

The torsor \(V\) with its map is thus the contracted product
of \(\Alb^1_{X/S}\) along the linear part, as on scan~62.
In particular, a section of \(X\) identifies the homogeneous
and inhomogeneous objects by specifying an origin. Without
a section this identification need not exist.

On scan~63 Grothendieck asks if one can dispense with the
properness of the entire identity component. Over a field
the answer under our hypotheses is yes
\cite[\S8]{ib:pic-first}, \cite[question 615]{ib:second-picard}. Apply
\cite[Theorem 7.2 and Corollary 10.5]{picard:LaurentSchroer}
to the largest abelian \emph{subvariety}. For a nodal
rational curve with two distinct branches over an algebraically
closed field, for example, the identity component is
\(\mathbf G_m\) by Theorem~\ref{ib:curve-jacobian}.
The Albanese is a point. More generally, replacing a subgroup
by a quotient in the construction would reverse the required
arrow \(B\to P\).

Over a base, Laurent and Schr\"oer allow a family mapping
to \(\Pic^\tau\) that has the prescribed fibre identifications,
without imposing closedness in a possibly nonseparated
target. Conversely their Albanese map gives this family by
pullback. Even constant dimension does not ensure its
existence. In Theorem~\ref{ib:shear-three} the target
\(\Pic^\tau\) is proper and flat. Such a family would be
a closed subgroup, by properness and the monomorphism
criterion \cite[Lemma 11.4]{picard:LaurentSchroer}.
The map from the product of two elliptic schemes to that
subgroup would be an isogeny of degree two on the generic
fibre and four on the special fibre, which is impossible
\cite[Part D, D3]{ib:picard-study}. In this example even a
reduced base does not suffice.

\subsection{The question about commutative groups on scan 23}

In \cite[scan 23, folio 1]{ib:montpellier59} a question in
parentheses asks for targets beyond abelian schemes.
Compare the limits of the affine case in
\cite[\S8]{ib:pic-first} and \cite[question 670]{ib:second-picard}.
Here is the field case for groups of finite type.
The point is to confine the \emph{differences} to an abelian
subvariety. The image of \(X\) in a torsor may have no
distinguished translate through the origin.

\begin{proposition}[Commutative targets over a field]
\label{ib:alb-commutative}
Let \(X\) be a proper scheme over \(k\) with
\(H^0(X,\OO_X)=k\). Let \(G\) be a commutative group scheme
of finite type over \(k\). Every map \(v:X\to V\) to a
\(G\)-torsor factors uniquely through the Albanese morphism
\(u:X\to Q\). The intervening map is equivariant for a
unique homomorphism \(\Alb^0_{X/k}\to G\).
This assertion persists under extension of the field.
\end{proposition}

\begin{proof}
Let \(H\) be the largest abelian subvariety of \(G\).
Its formation commutes with field extensions
\cite[\S7, especially Theorem 7.2]{picard:LaurentSchroer}.
We show that the difference \(d_v:X\times X\to G\) factors
through \(H\). This can be checked over an algebraic closure,
since \(H\) is closed.

Choose a point of \(X\) there and so an origin of \(V\).
Write \(Z_1,\dots,Z_m\) for the reduced images of the
irreducible components of \(X_{\rm red}\) in \(G\).
These images are closed and proper since \(X\) is proper
and \(G\) is separated. Take all sets \(Z_i-Z_i\) and
let \(W\) be their sum. Each summand is the image of a
proper irreducible variety, contains zero and is stable
under inversion. Thus \(W\) has all three properties as well.
The successive sums \(W, W+W,\ldots\) form an increasing
sequence of irreducible closed subsets. Each strict inclusion
raises dimension. Once two are equal all subsequent sums
are equal. The stable sum with reduced structure is a
connected proper subgroup. Indeed the product of two
reduced varieties over this field is reduced, so addition
factors scheme-theoretically. A reduced group over a
perfect field is smooth \cite[Tags 047N and 047P]{picard:Stacks}.
This subgroup is therefore an abelian subvariety and lies
in \(H\). All points of one \(Z_i\) lie in one coset of
\(H\). Intersecting components give the same coset, and
the intersection graph is connected by the hypothesis on
functions. Thus \(d_v\) has image in \(H\) as a set.

There is one more step if \(X\) has nilpotents. Gabriel's
quotient theorem \cite[Theorem 3.2(iv)]{ib:gabriel-via}
gives a scheme \(G/H\) with fibre \(H\) over zero.
The composite to this quotient lands in an affine open
about zero. Its source has only constant global functions
by flat base change over a field, applied first to \(X\)
and then to \(X\times X\). The composite is consequently
constant as a morphism, and is zero on the diagonal. This
proves the required scheme-theoretic factorization.

Now view \(d_v\) as an \(H\)-valued cocycle. It gives a
pair under \(H\) whose pushout to \(G\) is the original
pair. Apply Theorem~\ref{ib:alb-maximal} to this \(H\)-torsor.
For uniqueness, any map \(Q\to V\) has a linear part by
the same pointed two-factor argument. This may be checked
after choosing an origin on \(Q\), with the corresponding
image as origin on \(V\). The image of this homomorphism
is an abelian subvariety of \(G\), so the linear part
factors through \(H\). Consequently its action on the
differences of \(u\) determines the map to the \(H\)-torsor,
uniquely by the abelian case. A linear part and a prescribed
composite with \(u\) determine the map of torsors, as one
sees after choosing a point of \(X\). The proof applies over
any extension field by flat base change and the compatibility
of both maximal abelian subvarieties with field extension.
\end{proof}

For example, for affine \(G\) the subgroup \(H\) is zero.
The pair then comes from a section of \(V\) over \(k\).
The proof for general \(G\) uses the quotient by \(H\)
even when the only information initially obtained is on
the support of the image. Over a variable base this proof
would need to explain how the subgroups vary. We draw no
conclusion here for arbitrary relative commutative targets.

\section{Smoothness at the identity}
\label{ib:conormal}

On \cite[scan 64, folio 63]{ib:montpellier57} the discussion
of smoothness leads to two characteristic-zero questions.
The reference to (a) after (b) is uncertain. Condition (a)
is smoothness of the fibres, which the text has just observed
to be automatic in this characteristic. We follow the
explicit conclusion about the identity section.
The first question asks for a
criterion for a group scheme, in terms of its conormal module
at the identity. The second asks if the Picard scheme of a
smooth projective family in characteristic zero satisfies
the required conditions even when the base has nilpotents.
For the distinction see \cite[scan 64]{ib:57-alb},
\cite[\S5.4 and H10]{ib:claude57} and
\cite[questions 616 and 686]{ib:second-picard}.
We follow the comparisons in \cite[\S6 and the supplement on
the identity section]{ib:pic-first} and
\cite[Part E, H10]{ib:picard-study}.

\subsection{The conormal module}

\begin{proposition}[Bertin]\label{ib:conormal-group}
Let \(S\) be a \(\QQ\)-scheme and \(\pi:G\to S\) a group
scheme locally of finite presentation at every point of the
identity section \(e\). Then \(G\) is smooth there if and
only if \(\omega_{G/S}=e^*\Omega^1_{G/S}\) is locally free.
In this case \(G^0\) is a smooth open subgroup scheme and
every fibre of \(G\) is smooth.
\end{proposition}

\begin{proof}
Smoothness gives local freeness. Conversely the automorphism
\((g,h)\mapsto(g,gh)\) over the first projection takes the
section \((g,e)\) to the diagonal. Applying it to the
relative differentials of the second factor and restricting
to the sections gives
\[
                       \Omega^1_{G/S}\simeq\pi^*\omega_{G/S}.
\]
Thus the differentials are locally free on a neighbourhood
of the identity where \(\pi\) is locally of finite presentation.

Here is the characteristic-zero step of
\cite[IV, 16.12.2 and 17.12.5]{ib:egaiv4}.
Locally choose functions \(z_1,\ldots,z_r\) whose differentials
are a basis, with dual derivations \(D_1,\ldots,D_r\).
For the ideal \(I\) of the diagonal the products of \(n\)
differences \(1\otimes z_j-z_j\otimes 1\) generate
\(I^n/I^{n+1}\) near the diagonal. For a multi-index
\(\alpha\) of weight \(n\), act on the second tensor factor by
\[
           \frac{D_1^{\alpha_1}\cdots D_r^{\alpha_r}}
                {\alpha_1!\cdots\alpha_r!}
\]
and restrict to the diagonal. The product rule kills
\(I^{n+1}\) and reads off the coefficient of the monomial of
index \(\alpha\). Hence the associated graded algebra is
the symmetric algebra on \(I/I^2\). This is differential
smoothness. By the implication from (a) to (b)
in IV, 17.12.5, a locally finitely presented morphism with
this property is smooth at the
points of each section. Apply this to \(e\).
This is Bertin's Proposition~1.6
\cite[VI B, 1.6 and editorial note 18]{ib:bertin-vib}.
No flatness was required in passing to the diagonal.
For the last assertions apply his Theorem~3.10. Translation
on the smooth locus makes it an open subgroup containing
the neutral components. Their union in this smooth group
is open. Compare Proposition~\ref{ib:smooth-translate}.
\end{proof}

The finite presentation condition cannot simply be dropped.
Over \(\QQ\) take the affine product of countably many
constant groups of order two. Its coordinate algebra is the
union of the algebras of functions on finite subproducts.
Every differential vanishes. No neighbourhood of the identity
of finite type exists. Indeed distinguished neighbourhoods
involve only finitely many coordinates, so every such
neighbourhood contains infinitely many independent clopen
partitions from the remaining coordinates, whereas a
noetherian space has only finitely many clopen subsets.

In characteristic \(p>0\), even smooth fibres and a free
conormal module together are insufficient for a general
group. Over \(R=k[\epsilon]/(\epsilon^2)\) take the subgroup
\[
             \Spec R[z]/(\epsilon z^p)\ \subset\ \mathbf G_{a,R}.
\]
The equation is additive, the fibre is the affine line
and the identity conormal is freely generated by \(z\)
modulo \(z^2\). Yet \(z^p\) survives modulo \(\epsilon\)
and is killed by \(\epsilon\), even at the identity.
Flatness would identify the kernel of multiplication by
\(\epsilon\) with its image. This example concerns group
schemes in general. For represented Picard functors with
proper smooth neutral fibre the answer is positive over
locally noetherian bases in every characteristic, by
Theorem~\ref{ib:smooth-density}. There the extra information
comes from lifting torsion of invertible order.

\subsection{The last question on scan 64}

\begin{theorem}[The neutral group in characteristic zero]
\label{ib:conormal-pic}
For a smooth projective morphism \(f:X\to S\) over a
\(\QQ\)-scheme the neutral Picard functor is an abelian
scheme. The relative Picard sheaf is smooth along it, and
\[
    \omega_{\Pic_{X/S}/S}\simeq(R^1f_*\OO_X)^\vee
\]
compatibly with arbitrary change of base.
\end{theorem}

\begin{proof}
First suppose the geometric fibres are connected and nonempty.
They are geometrically integral. Their functions are the
constants universally and the Picard sheaf \(P\) is a
separated scheme locally of finite presentation by
\cite[Theorem 3.1]{ib:fga232}, with the approximation
argument in \S\ref{ib:variation-scheme}.
Work locally for the fppf topology with a section \(x\)
of \(X\). On an affine test \(T\) write \(T[M]\) for
the split square-zero thickening by a quasi-coherent module
\(M\). Rigidifying along \(x\) gives
\begin{equation}\label{ib:conormal-test}
 \begin{split}
 \Hom_{\OO_T}(\omega_{P_T/T},M)
    &=\ker\big(P(T[M])\to P(T)\big)\\
    &\simeq H^1(X_T,f_T^*M).
 \end{split}
\end{equation}
Indeed, for ordinary lines the kernel is computed by
\(1+f_T^*M\) in the split sequence of units. Passing to
rigidified lines subtracts the corresponding kernel for
\(T\), which is \(H^1(T,M)=0\). The isomorphism from ordinary
lines is canonical, so it descends independently of \(x\).

Deligne's Theorem~5.5(i)
\cite[pp.~123--125]{ib:deligne-degeneration} gives finite
local freeness and arbitrary base change for all
\(R^qf_*\Omega^p_{X/S}\) for a smooth proper morphism
in characteristic zero. In particular it applies over \(T[M]\).
Pushing down the identity
\(\OO_{X_{T[M]}}=\OO_{X_T}\oplus f_T^*M\)
along the affine projection and taking degree one shows
that the right hand side of \eqref{ib:conormal-test}
is \(\Gamma(T,(R^1 f_*\OO_X)_T\otimes M)\). The splitting
picks out the second summand on both sides. Testing
\emph{all} \(M\) now identifies the conormal module by
Yoneda. Computing just its dual on residue fields would
not prove local freeness over a nonreduced base.

For clarity, the step in Deligne's proof which retains
nilpotents is a comparison of lengths. After approximation,
completion and formal functions one works over an Artin
local complex algebra \(D\) with residue field \(\CC\).
For the resulting family \(Y\) with closed fibre \(Y_0\),
write \(b_n=\dim_\CC H^n(Y_0^{\rm an},\CC)\).
Filtering the analytic relative de Rham complex by powers
of the maximal ideal gives the ordinary Poincar\'e lemma on
each graded piece. Thus it resolves the constant sheaf \(D\).
By comparison and the Hodge spectral sequence,
\[
 \ell(D)b_n
 \ \leq\sum_{p+q=n}\ell_D H^q(Y,\Omega^p_{Y/D})
 \ \leq\ell(D)\sum_{p+q=n}h^q(Y_0,\Omega^p_{Y_0/\CC})
 \ =\ell(D)b_n .
\]
For the middle bound one may use a finite free complex for
each \(p\), cancelling all unit entries in its differentials.
Modulo the maximal ideal these differentials vanish. Each
term therefore has rank the corresponding closed fibre
dimension. Equality of lengths in degree \(q\) forces both
adjacent differentials to vanish. The last equality is
degeneration on \(Y_0\). This is the content of
\cite[(5.5.3)--(5.5.7)]{ib:deligne-degeneration} for the
application here.

Proposition~\ref{ib:conormal-group} gives the smooth open
neutral subgroup. On a noetherian model in characteristic
zero its reduced closed locus is proper by
Theorem~\ref{ib:neutral-space}. Here the locus is already
open with its induced scheme structure. Properness follows
since passing to the reduction does not change universal
closedness, and the subgroup is separated and of finite
type. Equivalently use Theorem~\ref{ib:smooth-density}
and properness on the normal fibres.
The smooth projective family with geometrically connected
fibres descends locally to such a model by the argument
of \S\ref{ib:variation-scheme}. The open subgroup pulls back
to the neutral subgroup because membership is tested on
geometric fibres. Thus properness holds over \(S\).

Finally the finite \'etale Stein factor splits \'etale
locally, as in \S\ref{ib:variation-scheme}. The Picard sheaf
there is the product for the resulting open and closed
families, by descent of lines. The neutral subgroup is
the product of their abelian schemes. For an empty fibre
the empty product is the trivial group. On descent the
neutral subgroup is a proper smooth group algebraic space
with geometrically connected fibres, hence an abelian
scheme by Raynaud's theorem, as used in
\cite[Proposition 2.16]{ib:brochard}. Smoothness of the
Picard space along this subgroup and the conormal formula
descend as well.
\end{proof}

Kleiman records a different passage from Deligne's theorem
to smoothness, due to Vistoli
\cite[Remark 5.21, pp.~48--49]{ib:kleiman}. Over a complex
Artin thickening the kernel of the analytic exponential
is unchanged, since the exponential is injective on the
nilpotent ideal. An algebraically trivial line on the closed
fibre has zero integral Chern class. A lift to an intermediate
thickening therefore comes from \(H^1(\OO)\), and a lift
of this latter class exponentiates to the required line.
This accounts for the restriction to the neutral component.

\begin{example}[A line that disappears to first order]
\label{ib:quartic-line}
Here is an explicit pencil for Vistoli's example in
\cite[Example 5.22]{ib:kleiman}. Over \(\CC\), consider
the quartics in \(\mathbf P^3\)
\[
       xz^3+yw^3+x^4+y^4+t z^2w^2=0 .
\]
The fibre \(Y\) at \(t=0\) is smooth. Vanishing of
\(3xz^2\) and \(z^3+4x^3\) forces \(x=z=0\), and the
other two derivatives force \(y=w=0\). Restrict the base
to the smooth locus of the pencil containing zero.
Here \(H^1(\OO)=0\) on each fibre by the hypersurface
sequence, so the neutral group is trivial. On \(Y\) let
\(L\) be the line \(x=y=0\). We have
\[
             H^1(Y,\OO_Y(L))=0
\]
by adjunction, Serre duality and the surjectivity of
\(H^0(Y,\OO_Y)\to H^0(L,\OO_L)\), since \(K_Y=0\).

If the class of \(L\) lifted over \(t=\epsilon\) with
\(\epsilon^2=0\), it would have a line representative.
Indeed a point of \(Y\) lifts by smoothness, giving a
rigidification. By the vanishing just proved the section
cutting out \(L\) lifts, giving a flat relative divisor.
Here flatness follows from the local criterion, since its
equation remains regular on the closed fibre. Such a divisor
is a line. To see it, lift the two linear equations using
\(H^1(\mathbf P^3,\mathcal I_L(1))=0\) and flatness of its
ideal. The lifted equations cut out a flat line containing
the divisor. The ideal of the divisor inside that line
vanishes on reduction by flatness of the divisor, so is
zero by Nakayama.

Write the line as \(x=\epsilon a(z,w)\),
\(y=\epsilon b(z,w)\) with \(a,b\) linear. Substitution
would give
\[
               a z^3+b w^3+z^2 w^2=0 .
\]
The first two terms miss the middle monomial. Thus there
is no lift. The relative tangent space is already zero
by \(H^1(Y,\OO_Y)=0\). Any nonzero absolute tangent vector
would map to a nonzero parameter vector and, after rescaling,
give the forbidden lift. Hence the local ring of the
Picard scheme at this class is \(\CC\), by Nakayama.
This component fails to be flat while the identity section
is open and smooth.
\end{example}

\section{An affine action and its quotient}
\label{ib:affine-action}

Suppose we can divide any two points of a space \(E\) by one
another. Over what base is \(E\) a torsor? Grothendieck asks
this in the affine category on scans~6--7 of cote~40. He gives
two different reasons for caution on scans~8--9. Then he
asks how to recognize the division law in the endomorphism
ring of the algebra of functions
\cite[scans 10--16]{ib:montpellier40}. The test will let us
recognize a torsor in characteristic \(p\) from a single
derivation. Compare the finite dual and the quotient by
a Borel in \cite[section on quotients and torsors]{ib:booki}.

\subsection{Division and the base}

Put \(S=\operatorname{Spec}A\), let \(G=\operatorname{Spec}B\)
be an affine \(S\)-group, and let \(E=\operatorname{Spec}C\).
In this section use the left action of scan~3. Its coordinate
map \(q:C\to B\otimes_A C\) is an algebra homomorphism
satisfying
\[
  (\Delta\otimes1)q=(1\otimes q)q,\qquad
  (\varepsilon\otimes1)q=\mathrm{id}_C
\]
where \(A\otimes C\) is identified with \(C\).
Write \(\Delta,\varepsilon,S_B\) for the
coproduct, counit and antipode of \(B\). The convention comes
from working in the opposite category of algebras as on
scan~2. Compare the readings of scans~2 and 12 in
\cite[items S1--S3 and S8]{ib:40-first}. Multiplication in \(G\) induces \(\Delta\), while the
diagonal of \(E\) induces multiplication \(m_C\) in \(C\).
In particular the map denoted by \(\Delta_C\) in the
calculation on scan~13 goes from \(C\otimes C\) to \(C\).
All unmarked tensors in this section are over \(A\).

The identities for the augmentation and the check mark on
scans~2--3 can be read on points over every \(A\)-algebra.
A unit and an inverse are unique, inversion has square the
identity, and \((gh)^{-1}=h^{-1}g^{-1}\). Thus
\(\varepsilon S_B=\varepsilon\) and
\(\Delta S_B=(S_B\otimes S_B)\tau\Delta\), where \(\tau\)
interchanges the factors. In the formula
on scan~2 with a cancellation after the augmentation, put
\(J=\ker\varepsilon\). One must take \(x\in J\)
when writing \(\Delta x-x\otimes1-1\otimes x\in J\otimes J\).
Indeed \(B=A\cdot1\oplus J\), and the two counit equations
give this assertion on projecting to the four summands.
For general \(x\) add \(\varepsilon(x)1\otimes1\) to the
difference. With \(x=1\) the extra term is indispensable.

The map \((g,y)\mapsto(gy,y)\) has coordinate homomorphism
\begin{equation}\label{ib:canonical-action}
 \Phi:C\otimes C\longrightarrow B\otimes C,\qquad
             x\otimes y\longmapsto q(x)(1\otimes y).
\end{equation}
Grothendieck calls its invertibility formal principality on
scan~12. It is equivalent to having a division morphism
\(r:E\times_S E\to G\) satisfying
\(r(x,y)y=x\) and \(r(gy,y)=g\). Indeed the inverse on
spaces must be \((r,\operatorname{pr}_2)\). Pass to the right
action \(x\cdot g=g^{-1}x\). Then \(y=x\cdot r(x,y)\),
so the order agrees exactly with
\eqref{ib:right-difference}. The notation here uses
\(x,y\) for points in the division law and for functions in
\eqref{ib:canonical-action}.

\begin{proposition}[The affine quotient and the cover]
\label{ib:affine-cover}
Put \(C^G=\{x\in C:q(x)=1\otimes x\}\). The categorical
quotient among affine \(S\)-schemes is \(\operatorname{Spec} C^G\).
If \(\Phi\) is invertible, then
\[
 C^G=\{x\in C:x\otimes1=1\otimes x\text{ in }C\otimes C\}.
\]
It equals \(A\) via the unit map if that map splits as an
\(A\)-module map, or if \(C\) is faithfully flat. In the
faithfully flat case \(E\) is an fpqc \(G\)-torsor over \(S\),
and \(S\) gives the quotient even in sheaves.
\end{proposition}

\begin{proof}
A map from \(E\) to \(\operatorname{Spec}D\) is invariant
precisely when \(D\to C\) takes values in \(C^G\). For the
second assertion apply \(\Phi\) to the two tensors.
If \(\lambda:C\to A\) is \(A\)-linear and \(\lambda(1)=1\),
apply \(\lambda\otimes1\) to see \(x=\lambda(x)1\).
Faithful flatness gives the same equalizer by descent.
Indeed, after tensoring the diagram with \(C\), the extended
unit has the multiplication map as retraction, and faithful
flatness reflects exactness. In this case \(E\to S\) is itself
an fpqc cover. Over this cover the diagonal gives a section and the
action map \(G\times E\to E\times E\) above trivializes
the torsor. Thus any
invariant arrow into a sheaf descends uniquely along the
cover.
\end{proof}

For the first warning on scan~8, consider a smooth connected
nonsolvable linear algebraic group over an algebraically closed
field, divided by a Borel subgroup. The flag variety is complete
by \cite[Theorem 17.9(a)]{ib:milne-groups}. It has positive
dimension since the Borel subgroup is proper in the connected
group. One already sees the obstruction
for \(\mathrm{SL}_2\) or \(\mathrm{GL}_2\) and the respective
upper triangular subgroup.
The orbits
of right multiplication by the subgroup, \(gB_{\rm up}\) for
\(B_{\rm up}\) upper triangular, map to the line of the first column. On each
standard chart of \(\mathbf P^1\) we can choose a first column
with one coordinate \(1\), then complete it to a matrix of
determinant one. The local sections and the stabilizer identify
the quotient with \(\mathbf P^1\). Inversion carries orbits of left multiplication to these
orbits of right multiplication. Every global function
on \(\mathbf P^1\) is constant, since a polynomial in a
coordinate which is also a polynomial in its reciprocal is
constant. Thus the affine quotient is a point, even though
the quotient map to the line of the first column is far
from constant.

For the other warning, take a nonzero proper ideal \(I\) of
\(A\) and let \(C=B/IB\), with the regular action. Then
\(\Phi\) is invertible. Both tensor products in
\eqref{ib:canonical-action} reduce to \(C\otimes_{A/I}C\),
and the inverse sends \(b\otimes c\) to
\(\sum b_1\otimes S_B(b_2)c\) with all factors reduced
modulo \(I\), where \(\Delta b=\sum b_1\otimes b_2\).
The two composites use respectively
\(\sum b_1S_B(b_2)=\varepsilon(b)1\) and
\(\sum S_B(b_1)b_2=\varepsilon(b)1\), with coassociativity.
The invariants are exactly \(A/I\), since application of
\(1\otimes\varepsilon\) to the invariance equation over
\(A/I\) recovers the scalar. Here \(IC=0\). There is no
faithfully flat cover of \(S\) on which \(E\) has a section.

The direct summand argument on scan~9 applies to every finite
locally free \(C\) of everywhere positive rank. Locally at a
prime the unit is nonzero modulo the maximal ideal, so some
linear functional takes it to a unit. Thus evaluation at \(1\)
maps \(C^\vee\) onto \(A\), which supplies a global retraction.
One should distinguish this from completing \(1\) to a global
basis, even for free \(C\)
\cite[scan 9]{ib:40-dossier}. For instance, let
\(A=\mathbf R[x,y,z]/(x^2+y^2+z^2-1)\) and let \(P\) be
the kernel of the row \((x,y,z)\). The column of the same
coordinates splits this row, so the square-zero algebra
\(A\oplus P\) is free of rank three as a module. A basis
containing its unit would give a basis of \(P\). Evaluating a
basis vector on the real sphere and normalizing would give
a continuous unit tangent field \(v\). The homotopy
\((u,t)\mapsto u\cos t+v(u)\sin t\), for \(0\leq t\leq\pi\),
would then identify the degrees \(1\) and \(-1\) of the
identity and the antipodal map on the two-sphere.

\subsection{Which side acts on functions?}

Assume \(B\) finite projective over \(A\). The dual
\(U=B^\vee\) has product \(uv=(u\otimes v)\Delta\),
coproduct dual to multiplication and counit
\(\varepsilon_U(u)=u(1)\). It is cocommutative, since
multiplication on \(B\) is commutative. Transposing the
formulas for \(S_B\) shows that its dual \(S_U\) is an
involutive antiautomorphism. To see uniqueness directly, the
two equalities on scan~3 say that \(S_U\) is a two-sided
inverse of the identity map in the convolution algebra
\(\End_A(U)\). These conventions agree with
\cite[\S1, (1)--(3)]{ib:tate-oort}. We use tensor products
for both coproducts and take the finite basis of scan~2 over
\(A\), as required by the duality on scan~4
\cite[scans 2--5]{ib:40-first}.

For the side of the action and the distinction between the
two quotient tests above, see also
\cite[sections on left and right and on the missing cover]{ib:between-chapters}.
For any module \(M\), evaluation identifies \(B\otimes M\)
with \(\Hom_A(U,M)\). Indeed for a finite dual basis
\((b_i,u_i)\) of \(B\) the inverse takes \(v\) to
\(\sum b_i\otimes v(u_i)\). Thus \(q\) is determined by
the operators \(T_u=(u\otimes1)q\) on \(C\).
Applying \(u\otimes v\otimes1\) to the coaction identity gives
\[
             T_{uv}=T_vT_u .
\]
Already on functions on a finite group one has
\(T_g x(h)=x(gh)\). Consequently \(x\cdot u=T_u x\)
is a right action. For the left module on scan~5 put
\(u\cdot x=T_{S_U(u)}x\). The antipode reverses products
and preserves the cocommutative coproduct. Thus, writing
\(\Delta_Uu=\sum v_i\otimes w_i\) as in the first
formula on that page, we obtain
\[
 u\cdot1=\varepsilon_U(u)1,\qquad
 u\cdot(xy)=\sum(v_i\cdot x)(w_i\cdot y).
\]
Conversely, from such a unital left module recover
\(T_u x=S_U(u)\cdot x\) and hence \(q\). Testing against
\(u\) recovers the unit and product identities, and testing
against \(u\otimes v\) recovers coassociativity. Both tests
are faithful by finite projectivity. This accounts for
the difference of sides between the left coaction on scan~4
and the right comodule convention in
\cite[\S0, pp.~352--355]{ib:cfm}. For the latter convention
the coaction is \(\tau(S_B\otimes1)q\).

\subsection{The endomorphism test}

On scans~13--16 Grothendieck formulates the test directly
with linear maps. This has the advantage that one implication
uses no finiteness. We give both implications, including
the verification left at the question marks on scan~16
\cite[scans 10--15]{ib:40-first},
\cite[scan 16]{ib:40-second},
\cite[endomorphism comparison]{ib:40-dossier}.

\begin{proposition}[The contraction on scan 15]
\label{ib:affine-end}
Let \(B,C\) be as in \eqref{ib:canonical-action}. The
\(C\)-linear map
\[
 \Psi:\Hom_A(B,C)\longrightarrow\End_A(C),\qquad
        v\longmapsto m_C(v\otimes1)q
\]
is an isomorphism whenever \(\Phi\) is. Here \(C\) acts by
multiplication on values. The converse holds when \(B,C\)
are finite projective over \(A\). For \(C\) of everywhere
positive rank in this last case, the bijectivity of
\[
 C\otimes U\longrightarrow\End_A(C),\qquad
       c\otimes u\longmapsto (x\mapsto cT_u x)
\]
is therefore equivalent to \(E\) being an fppf \(G\)-torsor.
\end{proposition}

\begin{proof}
Use the second \(C\)-factor on each side of \(\Phi\).
For \(V=B,C\), identify \(v:V\to C\) with the \(C\)-linear
map \(\widetilde v:V\otimes C\to C\) sending
\(a\otimes y\) to \(v(a)y\). Then
\[
                    \widetilde{\Psi(v)}=\widetilde v\Phi .
\]
This proves the forward implication. If
\(g(b)=\Phi^{-1}(b\otimes1)\), the inverse is
\(\Psi'(w)(b)=m_C(w\otimes1)g(b)\). The last columns of
the two diagrams on scan~14 are exactly the evaluations of
\(\Phi^{-1}\Phi\) and \(\Phi\Phi^{-1}\) against
\(\widetilde w\) and \(\widetilde v\), respectively.
In the lower diagram, after applying \(v:B\to C\), both
remaining factors at multiplication are copies of \(C\).

Conversely suppose \(\Psi\) invertible and put
\(\Psi'=\Psi^{-1}\). For a finite dual basis
\((c_i,\lambda_i)\) of \(C\) let
\(w_i(x)=\lambda_i(x)1_C\). Put
\[
   g(b)=\sum_i c_i\otimes\Psi'(w_i)(b),\qquad
   H(b\otimes y)=g(b)(1\otimes y).
\]
This is the proposed contraction. Indeed
\(\End_A(C)=C^\vee\otimes C\). A functional
\(w\mapsto\Psi'(w)(b)\) thus belongs to
\(C\otimes C^\vee\otimes C\). Restricting it to
\(w=\lambda\otimes1\) evaluates the middle factor at
\(1_C\), giving exactly \(g(b)\). Since
\(w=\sum_i w(c_i)w_i\) and \(\Psi'\) is \(C\)-linear, the
restriction recovers the entire functional. In formulas,
\[
   \widetilde w H=\widetilde{\Psi'(w)},\qquad
   \widetilde w H\Phi=\widetilde w,\qquad
   \widetilde v\Phi H=\widetilde v .
\]
The duals over \(C\) separate elements of \(C\otimes C\)
and \(B\otimes C\), by their respective finite dual bases.
Hence \(H\Phi=1\) and \(\Phi H=1\). These are the two
required identities. In particular \(H\) and \(g\) are
algebra maps. This also proves independence of the dual basis.

Finally \(\Hom_A(B,C)=C\otimes U\). With the rank assumption,
\(C\) is faithfully flat and finitely presented as an
\(A\)-algebra. Locally one can present it by a module basis,
its multiplication table and the expression for \(1\).
Proposition~\ref{ib:affine-cover} applies. The reverse
implication for a torsor follows by trivializing it.
\end{proof}

After the change \(u\mapsto S_U(u)\), the last operator is
the usual action of the smash product \(C\mathbin{\#} U\).
It respects multiplication because composing the operators
for \(c\mathbin{\#}u\) and \(d\mathbin{\#}v\) gives the
one for \(\sum c(u_1\cdot d)\mathbin{\#}u_2v\).
Compare Cohen, Fischman and Montgomery
\cite[(0.1), Definition 1.1 and Theorem 1.2(1)--(2)]{ib:cfm}.
They take the tensor product over the invariants and include
projectivity over that ring in (2). Their theorem is stated
over a field. In the preceding paragraph on p.~356 they
explain the extension of this equivalence to a finite
projective Hopf algebra over a commutative ring, crediting
Kreimer and Takeuchi for the forward implication and Ulbrich
for the reverse. In our application \(A\) is prescribed
first. We dualized over \(C\), and recovered \(C^G=A\)
from the cover. Their right coaction interchanges the
outputs in \eqref{ib:canonical-action} and applies inversion
on the group. One also interchanges the input factors if
using their map with the coaction on the second factor.

There is a reason to retain the finite dual hypothesis of
scans~4 and 11 when using the finite basis of \(C\) on
scan~15. Let \(A=\ZZ_{(p)}\) and take the open subgroup of the
constant group of order two consisting of the whole identity
section and the open generic point of the other section.
This is a subgroup because the product of two points on
the second section is on the first. It is affine and
\'etale, with \(B=A\times\QQ\). Let \(C=A\) with trivial
action. Every \(A\)-linear map \(\QQ\to A\) is zero, since
each value belongs to \(\bigcap_{n\geq0}p^n A=0\). Thus
\(\Psi\) is the isomorphism \(v\mapsto v(1_B)\) onto
\(A=\End_A(A)\). But \(\Phi\) is the diagonal inclusion
\(A\to A\times\QQ\). In the proof it is precisely the test
by all \(\widetilde v\) that misses this extra summand.

\subsection{The finite group in the programme for EGA VI}
\label{ib:finite-torsors}

In questions (f) and (g) of
\cite[scan 11, folio 10]{ib:montpellier26}, Grothendieck
asks for principal bundles on \(X/Y\) with affine group \(G\)
on \(Y\), singling out curves, commutative groups and finite
groups. The change of frame for a line bundle already shows
why one wants the arrows. Local bases \(s_i\) satisfy
\(s_j=s_i g_{ij}\), where \(g_{ij}\) is a unit. The same
units glue free modules of rank one. An automorphism of the
glued line is a global unit, even if the isomorphism class is
the trivial one. Compare the opening example and the finite
algebra calculation of \cite[section on quotients and torsors]{ib:booki}.

Here is the description over a fixed \(X\) in the fppf
topology. It is the descent calculation of
\cite[Proposition 6.2 and Theorem 7.1]{ib:openquot},
\cite[Theorem 11.8 and Proposition 11.9]{ib:sa23}
and \cite[section on cocycles and Theorem C]{ib:iiid20}.
Use right actions as in \eqref{ib:right-difference}.
On a covering \(U_i\to X\), the changes of frame are now
\(g_{ij}\in G(U_i\times_X U_j)\). The relation and the map
between two sets of data read
\[
  g_{ij}g_{jk}=g_{ik},\qquad
  g'_{ij}=h_i^{-1}g_{ij}h_j,\qquad h_i\in G(U_i).
\]
Products are taken after the indicated pullbacks to double
or triple intersections. The second formula says precisely
that \(s_i\mapsto s'_i h_i^{-1}\) agrees on overlaps.
Every equivariant arrow is obtained this way. In particular
it is invertible, since on the regular right torsor the map
is left multiplication by the image of the identity.
An automorphism is given by the compatible conjugates
\(h_i=g_{ij}h_jg_{ij}^{-1}\).

Conversely use left multiplication by \(g_{ij}\) to pass
from coordinates at \(j\) to those at \(i\), as in
Proposition~\ref{ib:pair-descent}. The cocycle glues the
sheaves. Affine descent applies to their coordinate algebras
with the same transition maps taken contravariantly
\cite[Tag 0245]{picard:Stacks}. The group action descends
because left and right translations commute. Comparing on
common refinements now gives all torsors and their arrows.
No flatness of \(G\) enters this argument. For a commutative
\(G\), multiplication of transition functions gives the
contracted product. In general the two middle factors in
\(g_{ij}g'_{ij}g_{jk}g'_{jk}\) need not commute. The class
of the trivial torsor still gives a distinguished point.

If \(G\) is finite locally free, the descended algebra is
finite locally free and faithfully flat over \(X\), as one
can check after trivialization. On an affine open with
ring \(A\), write \(B\) for the coordinate algebra of the group
and \(C\) for the torsor algebra. With a right coaction
\(\rho:C\to C\otimes_A B\) the test becomes
\[
 C\otimes_A C\longrightarrow C\otimes_A B,\qquad
   x\otimes y\longmapsto (x\otimes1)\rho(y).
\]
Invertibility follows by trivialization. Conversely it
suffices, together with the coaction identities and the
module conditions, by Proposition~\ref{ib:affine-end}
after interchanging the factors and using inversion.
At each prime the ranks \(m\) of \(C\) and \(q\) of \(B\)
satisfy \(m^2=mq\), with \(m>0\). Thus \(m=q\).
Equivariant arrows correspond to coaction-preserving algebra
maps in the opposite direction. For a finite group scheme
which fails to be flat even its trivial torsor fails to be
flat. In that case retain the local sections in the torsor
condition.

For a finite constant group and connected \(X\), the torsor
is finite \'etale. A choice of point over \(\bar x\) identifies
the geometric fibre with the right regular \(G\)-set. Every
permutation commuting with this action is a left translation.
Thus by the equivalence for finite \'etale covers
\cite[Tag 0BND]{picard:Stacks}, the data reduce to a continuous
homomorphism \(\pi_1^{\mathrm{\acute et}}(X,\bar x)\to G\).
Changing the point conjugates the homomorphism, and the
automorphism group of the unpointed object is the centralizer
of its image. The next example has a singleton geometric
fibre for every torsor. Even the set of classes can be infinite.

\section{Torsors with a single \texorpdfstring{\(p\)}{p}-basis element}
\label{ib:one-basis}

A derivation on a curve may vanish at some points. Which
derivations actually give principal homogeneous spaces?
The matrix on scans~18--19 of \cite{ib:montpellier40}
answers the question for the translation action. On scans
20--22 Grothendieck tries to go back from the operators to
a coordinate. We give both calculations, following the
distinction between the two questions on scans~19--20
in \cite[U02--U10, Q02--Q04]{ib:40-second}. We first
fix the group and the identification of its generator.

\subsection{Translation and the operator matrix}

Let \(A\) be an \(\mathbf F_p\)-algebra, \(p\) prime.
Write \(\alpha_p\) for the group of elements \(t\) with
\(t^p=0\) under addition, on all \(A\)-algebras. Its
coordinate algebra is \(B=A[t]/(t^p)\), with \(t\)
primitive, counit zero on \(t\), and antipode \(t\mapsto-t\).
The coproduct respects the relation since
\((t\otimes1+1\otimes t)^p=t^p\otimes1+1\otimes t^p\).
Let \(X\) extract the coefficient of \(t\). This is a
primitive of \(B^\vee\) since the linear coefficient of
a product is obtained by the Leibniz rule at zero. By
the binomial expansion of the coproduct,
\[
  \langle X^i,t^j\rangle=\delta_{ij}i!\quad(0\leq i,j<p),
  \qquad X^p=0 .
\]
Indeed multiplying a functional by \(X\) replaces its
value on \(t^j\) by \(j\) times its value on \(t^{j-1}\),
with zero on \(1\). This gives the self-duality of scan~17,
identifying \(U=B^\vee\) with \(A[X]/(X^p)\) as Hopf
algebras. In particular a coaction amounts to an
\(A\)-derivation \(D=T_X\) of \(C\) with \(D^p=0\).
In the order of factors of \eqref{ib:canonical-action},
\[
                 q(x)=\sum_{i=0}^{p-1} t^i\otimes D^i(x)/i!.
\]
This follows by evaluation on the dual basis. Conversely
Leibniz's formula gives multiplicativity and the binomial
formula gives coassociativity, with terms of total operator
degree at least \(p\) zero. The left module obtained earlier
by inversion has \(X\) acting by \(-D\). We keep \(D\) so
that a translation has positive sign.

\begin{theorem}[Recovering a coordinate from the action]
\label{ib:one-derivation}
Let \(C\) be a finite locally free \(A\)-algebra of rank \(p\)
and \(D\) an \(A\)-derivation with \(D^p=0\). The following
conditions are equivalent.
\begin{enumerate}
\item The action makes \(\operatorname{Spec} C\) an
\(\alpha_p\)-torsor over \(\operatorname{Spec} A\).
\item The operators \(1,D,\ldots,D^{p-1}\) form a basis of
\(\End_A(C)\) over \(C\), acting by multiplication on values.
\item There is a \(u\in C\) with \(Du=1\) such that
\(u^p=a\in A\) and \(1,u,\ldots,u^{p-1}\) is an \(A\)-basis.
\end{enumerate}
In this case \(\ker D=A\), and all solutions of \(Du=1\)
are obtained from any one solution by adding scalars.
\end{theorem}

\begin{proof}
Proposition~\ref{ib:affine-end} gives the equivalence of
the first two conditions. Given the third, evaluate each
operator on the displayed basis. This identifies
\(\End_A(C)\) with \(C^{\oplus p}\). In the matrix with
row index \(i\) and column index \(j\), the entry
\(D^i(u^j)\) vanishes for \(i>j\), and otherwise is
\(j!u^{j-i}/(j-i)!\). Its determinant is
\(\prod_{i=0}^{p-1} i!\), a unit. This is the proof on
scans~18--19. In these coordinates the action is
\(u\mapsto u+t\), and the difference of the two coordinates
on the fibre product is the unique translation.

Assume the basis of operators. We spell out the lemma
requested in the margin of scan~20, using the projective
form of \cite[annihilators on scans 20--21]{ib:40-dossier}.
For a direct summand \(M\subset C\) of \(A\)-rank \(m\), let
\(M^\circ\subset\End_A(C)\) consist of the maps killing \(M\).
Then
\[
   M^\circ=\Hom_A(C/M,C),\qquad
   (M^\circ)^\circ=\{x:v(x)=0\text{ for all }v\in M^\circ\}=M .
\]
For the last equality a projection onto a complement
already detects every \(x\) outside \(M\).
The first module is a \(C\)-direct summand of rank \(p-m\)
by the splitting and finite projectivity. This argument
gives local freeness. If a free submodule of that rank
in \(M^\circ\) is split in \(\End_A(C)\), it is also
split in \(M^\circ\), and the complementary projective
module has rank zero. Hence the two submodules agree.
Apply this with \(M=A\cdot1\), split by evaluation as in
Section~\ref{ib:affine-action}, and with the span of
\(D,\ldots,D^{p-1}\). Their common kernel is \(\ker D\).
Thus \(\ker D=A\), so in particular \(x^p\in A\) for every
\(x\in C\).

To find \(u\), take a projection \(P:C\to A\cdot1\)
fixing \(1\) and write it in the operator basis. Then
\[
 P=\sum_{i=0}^{p-1} c_iD^i,\qquad c_0=1,\qquad
 0=DP=\sum_{i=0}^{p-1} D(c_i)D^i+
             \sum_{i=0}^{p-2} c_iD^{i+1}.
\]
The coefficient of \(D\) gives \(D(c_1)=-1\), so take
\(u=-c_1\). This supplies the existence step on scan~21.
The distinction between the two sides matters here.
In the marginal argument an operator vanishing on \(1\)
is visibly of the form \(\Theta' D\). Moving \(D\) to
the other side of a coefficient \(c\) introduces \(D(c)\).
For instance on \(A[u]/(u^p)\), the operator \(u(d/du)\)
kills
\(1\) and fixes \(u^{p-1}\) up to a unit. Its image cannot
lie in the image of \(d/du\), which has zero top coefficient.

Put \(a=u^p\). The map \(A[U]/(U^p-a)\to C\) taking
\(U\) to \(u\) respects translation because \(Du=1\).
The source algebra satisfies the third condition with its
usual derivative. Thus both spectra are torsors. The arrow
is an isomorphism by the change-of-frame calculation in
Section~\ref{ib:finite-torsors}. This justifies the
uncancelled argument on scan~22 over any \(A\), without
a noetherian hypothesis. For the cancelled independence
test one can differentiate to the \emph{highest} index of
a nonzero coefficient in a relation. That coefficient times
a unit would be zero. The torsor argument proves spanning
as well. The description of the solutions follows from the
kernel calculation.
\end{proof}

A one-element \(p\)-basis in this assertion includes the
condition \(u^p\in A\), as on scan~18. The list of basis
vectors alone at the bottom of scan~23 would also allow
\(\mathbf F_2\times\mathbf F_2\) over \(\mathbf F_2\)
with \(u=(1,0)\), where \(u^2=u\) is not scalar.
Every \(\alpha_p\)-torsor on an affine base has a finite
locally free algebra of rank \(p\) by descent. Thus the
global freeness anticipated across scans~17--18 really
does follow here, now from the coordinate.

\subsection{The torsor, its coordinate and the sum}
\label{ib:alpha-arrows}

Write \(C_a=A[u]/(u^p-a)\), with the translation action.
The classification on scan~23 can be expressed with all
arrows, as in \cite[Theorem D]{ib:iiid20}. In the direction
from the torsor with parameter \(a\) to the one with
parameter \(a'\), the map of algebras takes
\[
           u'\longmapsto u+b,\qquad
           b\in A,\qquad a'=a+b^p .
\]
Indeed the difference between the image of \(u'\) and \(u\)
is invariant. Conversely this formula preserves the action
and the relation. Composition adds the parameters \(b\).
In particular the automorphisms over \(A\) form the additive
group \(\ker(F:A\to A)\), where \(F(b)=b^p\). This group
can be nonzero, for example on the dual numbers. The proof
that equivariant maps are isomorphisms also enters
\"Unver's Lemma~6 \cite[p.~189]{ib:unver}. The uniqueness
conclusion there uses an integral base and the local
unipotent groups of that paper.

For the addition left to the reader on scan~23 take
coordinates \(u,v\) with \(p\)-th powers \(a,c\).
The contracted product is the sheaf quotient by
\((u,v)\mapsto(u+t,v-t)\). The invariant \(w=u+v\)
satisfies \(w^p=a+c\) and carries the residual translation
action. In fact the substitution \(v=w-u\) identifies the
product with the product of the \(u\)-torsor and the
\(w\)-torsor, with the antidiagonal acting by translation
on the first factor alone. Thus the quotient is represented
by the latter torsor. This proves the group isomorphism
\begin{equation}\label{ib:affine-alpha}
     A/A^p \ \xrightarrow{\ \sim\ }\
          H^1_{\mathrm{fppf}}(\operatorname{Spec}A,\alpha_p),
          \qquad [a]\longmapsto [\operatorname{Spec} C_a] .
\end{equation}
The quotient on the left is additive. If \(A=k[x]\)
with \(k\) perfect, the classes of monomials \(x^n\) for
\(n>0\), \(p\nmid n\), form a \(k\)-basis, since the
omitted monomials span \(k[x^p]=A^p\)
\cite[Proposition 11.9]{ib:sa23}. Every geometric fibre
has just one geometric point. At a root \(r\) its local
ring has coordinate \(u-r\) with \((u-r)^p=0\).

On a \emph{fixed} \(C\) the choice of action corresponds
instead to a class in \(C/A\) represented by a one-element
\(p\)-basis. Indeed such a \(u\) specifies \(D\) by \(Du=1\),
and Theorem~\ref{ib:one-derivation} describes the ambiguity.
If the identification of the acting group with \(\alpha_p\)
is dropped, the coordinate may change to
\(u'=e u+b\), with \(e\in A^\times\). The primitives of
\(A[t]/(t^p)\) are exactly \(At\). The counit removes the
constant term, and the coefficient of \(t^{j-1}\otimes t\)
removes each coefficient of degree \(2\leq j<p\) since
\(j\) is invertible. Thus an automorphism rescales \(t\)
by a unit, and \(D\) changes to \(e^{-1}D\).

This explains the projective notation at the end of scan~24
\cite[P06]{ib:40-second},
\cite[height one and the equation of a torsor]{ib:booki}.
Take unit orbits of the classes just described. For example
in characteristic three the line spanned by the class of
\(u^2\) in \(k[u]/(u^3)\) modulo \(k\) gives only a
two-dimensional subalgebra, even allowing translation
and scaling. Over a ring an invertible summand of \(C/A\)
can in addition lack a global generator.

\subsection{What is exact over a scheme?}

Scans~25--27 of cote~40 give a second argument
\cite[U11--U13 and P07]{ib:40-second},
\cite[global calculation]{ib:40-dossier}. Let \(X\) now be
any \(\mathbf F_p\)-scheme and write \(R=\Gamma(X,\OO_X)\).
On the fppf site there is an exact sequence
\[
  0\longrightarrow\alpha_p\longrightarrow\mathbf G_a
    \xrightarrow{F}\mathbf G_a\longrightarrow0 .
\]
Indeed the augmentation ideal in \(\OO_X[T]\) is \((T)\).
It is the ideal \emph{generated by its pullback} under
\(T\mapsto T^p\) that is \((T^p)\), the ideal required in
the parenthesis on scan~25. On an affine test scheme the
equation \(u^p=a\) has a root on the finite free cover with
algebra \(C_a\).

This also resolves the question about a general target on
scan~26. If \(f:\mathbf G_{a,X}\to Y\) over \(X\) satisfies
\(f(z+t^p)=f(z)\), then \(f(z)=f(0)\) locally for the fppf
topology by adjoining a root of \(z\). The equality holds
globally by the sheaf property of any scheme
\cite[Tag 023Q]{picard:Stacks}. The factorization through
\(X\) is unique by the zero section. The argument gives
more than the invariant-map property. Sheaf surjectivity
is what allows passage to the cohomology sequence.

By comparison for quasi-coherent sheaves
\cite[Tags 03P2 and 01XB]{picard:Stacks}, the sequence gives
\begin{equation}\label{ib:frobenius-sequence}
 0\longrightarrow R/R^p\longrightarrow
 H^1_{\mathrm{fppf}}(X,\alpha_p)\longrightarrow
 \ker\bigl(F:H^1(X,\OO_X)\to H^1(X,\OO_X)\bigr)
 \longrightarrow0 .
\end{equation}
The boundary takes a section to its torsor of roots. For
affine \(X\) this gives \eqref{ib:affine-alpha} again.
Compare \"Unver \cite[Lemma~7]{ib:unver} over a perfect
ground field in the fpqc topology. An fpqc torsor under
\(\alpha_p\) is itself an fppf trivializing cover by finite
locally free descent, so these descriptions agree.

For \(X\) proper, connected and reduced over an algebraically
closed field \(k\), global functions form a finite reduced
\(k\)-algebra without nontrivial idempotents, hence \(R=k\).
Thus the last arrow onto the kernel is an isomorphism.
Frobenius on coherent cohomology is semilinear. Its kernel is
a \(k\)-subspace, and the linear map uses the Frobenius twist
of the source. On an elliptic curve this linearization is the
differential of Verschiebung under the origin polarizations
\cite[Proposition 7.34]{picard:AbelianVarieties}. Indeed
pullback by relative Frobenius acts on the coefficients
of the transition functions \(1+\epsilon a_{ij}\) for
\(\epsilon^2=0\). See Corollary~\ref{ib:pic-power} for
the general calculation. The degree \(p\) Verschiebung is separable
in the ordinary case and purely inseparable in the supersingular
case. The kernel in \eqref{ib:frobenius-sequence} is therefore
zero and the whole one-dimensional space, respectively.
See Example~\ref{ib:ns-wild} for a family and the calculation
on a plane cubic. Proposition~\ref{ib:alpha} uses precisely
this kernel on the variety and on a hyperplane section.

The other end of the sequence matters in the argument on
finite kernels in \cite[Lemma 5, scan 10]{ib:montpellier45}.
As observed in \cite[scan 10]{ib:45-first} and
\cite[cote 45, calculation 96]{ib:second-picard}, for any
field \(k\) of characteristic \(p\) we have
\[
 H^0(k,\alpha_p)=0,\qquad
 H^1_{\mathrm{fppf}}(k,\alpha_p)=k/k^p,\qquad
 H^i_{\mathrm{fppf}}(k,\alpha_p)=0\quad(i\geq2).
\]
Here the first assertion uses reducedness and the last uses
affine vanishing for the additive group. The phrase covering
all degrees holds when \(k\) is perfect. For
\(k=\mathbf F_p(t)\) the valuation of \(t\) is \(1\), so
\(t\) survives in degree one. The \(\alpha_p\) step of the
lemma requires just \(i\geq2\). This calculation concerns
that step alone.

\subsection{Two regular torsors whose sum is singular}

At the end of cote~40 the group operation is used to
compare local rings. First we need to know what survives
a change of uniformizer. We use the tests on scans~27--28
in \cite[M03--M05]{ib:40-second},
\cite[normal forms]{ib:40-dossier} and
\cite[sum of torsors]{ib:booki}. The calculation of the
normalization below distinguishes all the exponents at once.

\begin{proposition}[The exponent in the local ring]
\label{ib:torsor-exponent}
Let \(A=k[[x]]\) with \(k\) algebraically closed of
characteristic \(p>0\). For any nonzero class in \(A/A^p\)
a translation of the torsor coordinate and a change of
uniformizer put the equation in the form
\[
           u^p=y^n,\qquad n\geq1,\qquad p\nmid n .
\]
The algebra is a domain with normalization \(k[[s]]\),
where \(y=s^p,\ u=s^n\). The length of the normalization
modulo the algebra is \((p-1)(n-1)/2\).
In particular the ring is regular exactly for \(n=1\).
\end{proposition}

\begin{proof}
In a representative series, the terms with exponent divisible
by \(p\), including the constant, together form a \(p\)-th
power since \(k\) is perfect. Subtract it by translating
\(u\). The remaining series is \(x^n h(x)\), with \(h\) a
unit and \(p\nmid n\). Choose an \(n\)-th root of \(h(0)\).
This lifts successively to a root \(r(x)\) of \(h\), since
at every step the next coefficient has nonzero multiplier
\(n r(0)^{n-1}\). Put \(y=xr(x)\). Its nonzero linear
coefficient gives \(k[[y]]=A\) by formal inversion.

In \(k[[s]]\) the powers \(s^{jn}\), \(0\leq j<p\),
have distinct exponents modulo \(p\). Hence the substitution
is injective and its image is
\[
                 \bigoplus_{j=0}^{p-1} k[[s^p]]s^{jn}.
\]
The fraction field contains \(s\) by B\'ezout, hence also
\(k[[s]]=\bigoplus_{i=0}^{p-1} k[[s^p]]s^i\). This last
ring is finite over the image and integrally closed, so is
its normalization. The original ring is local with residue
field \(k\), as one sees modulo \(y\). If \(r_j\) is the
least nonnegative residue of \(jn\) modulo \(p\), the
missing exponents in this residue class run from \(r_j\)
to \(jn-p\) in steps of \(p\). Thus the length is
\[
         \sum_{j=0}^{p-1}\frac{jn-r_j}{p}
            =\frac{(p-1)(n-1)}2 ,
\]
since the \(r_j\) permute the residues. For \(n=1\)
the ring is \(k[[s]]\). For \(n>1\) it has dimension one
and is not normal, so cannot be regular.
\end{proof}

All these exponents occur. In characteristic three
\(n=2\) omits just \(1\), as on scan~27, whereas \(n=4\)
omits \(1,2,5\). In characteristic two \(n=3\) already
gives a singular domain. Thus if the word \emph{essentially}
on scan~27 means isomorphism of the finite algebras, even
allowing a change of uniformizer, one must allow exponents
greater than \(p-1\). Passing to the fraction field loses
this information. There one may divide \(u\) by a power
of \(y\), reducing \(n\) modulo \(p\), and all these fields
are \(k((s))\). The normalized rings likewise coincide.
The zero class gives \(A[u]/(u^p)\).

\begin{example}[The sum on scan 28]
\label{ib:torsor-sum}
Over any discrete valuation ring \(A\) of characteristic
\(p\) with uniformizer \(x\), take
\[
 C_1=A[s]/(s^p-x),\qquad C_2=A[t]/(t^p+x-x^2).
\]
Since both radicands have valuation one, each polynomial is
Eisenstein, and the respective root generates the maximal
ideal. Indeed reduction modulo \(x\) gives a unique closed
point and \(x\) is a unit times the \(p\)-th power of the
root. Thus both total spaces are regular. Their sum has
ring \(A[w]/(w^p-x^2)\) by \eqref{ib:affine-alpha}. It has
dimension one and cotangent dimension two, since the
relation belongs to \((x,w)^2\) in \(A[w]_{(x,w)}\).
For \(p=2\) the sum is even a trivial torsor, with
nonzero square-zero element \(w-x\).

On the product put \(b=-s+s^2\), so \(b^p=-x+x^2\).
The inverse \(C_1\)-algebra maps are
\[
 \begin{aligned}
 C_1\otimes_A C_2 &\longrightarrow C_1[T]/(T^p),
     &1\otimes t&\longmapsto T+b,\\
 C_1[T]/(T^p)&\longrightarrow C_1\otimes_A C_2,
     &T&\longmapsto 1\otimes t-b\otimes1 .
 \end{aligned}
\]
The image of \(T\) is nonzero and nilpotent. This part
works over every nonzero \(\mathbf F_p\)-algebra \(A\)
and for every \(x\in A\).
\end{example}

Compare \cite[\S39, pp.~194--196, Theorem 39.2]{ib:enonces}
and \cite[\S41, pp.~221--224, Lemma 41.1 and Theorem 41.2]{ib:enonces-four}.
The uniformizer lemma there allows any positive root degree.
For the sum over \(k[[x]]\) the proof separates the odd
degree cusp from the even degree factorization. The cotangent
calculation treats both at once over a discrete valuation ring.
For the final specialization (2) on p.~223 of
\cite{ib:enonces-four}, use \(T-s+s^2\) in the forward
direction, as given by (1) with \(b=-s+s^2\) and by the
proof of Theorem~41.2(4). The expression \(T+s-s^2\)
has \(p\)-th power \(x-x^2\) in the target. It gives the
required power only when \(2(x-x^2)=0\). The combination
\(s-s^2\) occurs in the inverse map above. The theorem
and its proof use the indicated inverse pair.

\section{Height one and the acting group}
\label{ib:height-one}

In the first question of \cite[scan 19]{ib:montpellier40}
the algebra \(C\) is fixed. Which algebras of operators of
rank \(p\) inside \(\End_A(C)\) can give the division law?
To see why one should look for derivations even when the
group is unknown, consider the diagonal in the product of
two copies of the cover. For \(C=A[u]/(u^p-a)\),
\[
 C\otimes_A C=C[z]/(z^p),\qquad z=u\otimes1-1\otimes u ,
\]
where the second factor is the coefficient ring. Under division
the diagonal corresponds to the unit of the group. We can
therefore read off the order of its infinitesimal neighbourhood
and its conormal module after a faithfully flat extension.
The observations on the marked section in
\cite[scans 17--19]{ib:montpellier46} explain why this
works without knowing the group law \cite[N69]{ib:46-first}.

\subsection{The neighbourhood singled out by Frobenius}

Let \(S\) have characteristic \(p\), \(q=p^\nu\), \(\nu\geq1\).
Write \(X^{(q)}=X\times_{S,F_S^\nu}S\) and
\(F^\nu_{X/S}:X\to X^{(q)}\) for the relative Frobenius.
Over \(\Spec A\), for \(X=\Spec R\) the ring map is
\[
           R\otimes_{A,F^\nu_A} A\to R,\qquad
                   r\otimes a\longmapsto r^q a .
\]
The composite with the first projection on schemes is
absolute Frobenius iterated \(\nu\) times. For a perfect
base this projection is an isomorphism of schemes, but it
lies over \(F_S^\nu\). For example over a perfect field
with \(c^q\ne c\) it sends the base scalar \(c\) to \(c^q\)
on functions. Even an isomorphism over the field need not
exist. Over an algebraic closure of \(\mathbf F_p\) an
elliptic curve with \(j^q\ne j\) has twist with invariant
\(j^q\).

The finite-field indices on scan~16 are revised in the
manuscript \cite[N24]{ib:46-first}. Over \(\mathbf F_{p^h}\)
the base Frobenius to the power \(h\) is the identity.
Thus \(F^h_{X/S}\) is then the absolute \(p^h\)-power
endomorphism, and \(F^{rh}_{X/S}\) is its \(r\)-fold
iterate. The corollary at the top of scan~17 breaks off.
One consequence in its setting is that for \(X\) obtained
by base change to \(S\) from \(X_0/\mathbf F_{p^h}\), the
twist \(X^{(p^h)}\) identifies over \(S\) with \(X\), and
relative Frobenius to this power comes from the
\(p^h\)-power endomorphism of \(X_0\). This follows by
base change in the formula above.

For an \(S\)-group \(G\) put \(U_\nu(G)=\ker F^\nu_{G/S}\)
as on scan~17. The subscheme is the inverse image of the
marked section of \(G^{(q)}\). Thus the underlying pointed
scheme suffices to construct it. It is the largest subgroup
on which relative Frobenius to this power factors through
the identity section. In terms of the absolute map, the
factorization through the identity has base map \(F_S^\nu\)
as in the margin. For \(G=\Spec B\) over an affine base,
put \(I=\ker(B\to A)\). The splitting \(B=A\oplus I\)
shows that the augmentation ideal after twisting is obtained
by base change even when \(F_S\) fails to be flat. Hence
\begin{equation}\label{ib:frobenius-ideal}
  U_\nu(G)=\Spec B/I^{[q]},\qquad
       I^{[q]}=(x^q:x\in I).
\end{equation}
This is the sense of neighbourhood in Proposition~2 on
scan~19 \cite[N20 and N29]{ib:46-first},
\cite[cote 46, calculations 10 and 18]{ib:second-picard}.
For \(\mathbf G_a^2\) over a field it gives
\((x^q,y^q)\), of colength \(q^2\). The ordinary power
\((x,y)^q\) has colength \(q(q+1)/2\), by counting the
monomials of total degree less than \(q\).

The proposed assertion about finiteness at the foot of
scan~17 is cancelled. Lemma~1 on scan~18 remains, with a
replacement proof. Here are the two arguments separately
\cite[N25--N28]{ib:46-first},
\cite[cote 46, calculations 15--17]{ib:second-picard}.
\begin{itemize}
\item Relative Frobenius is a universal homeomorphism,
integral and radicial, and finite for a locally finite type
scheme over \(S\) \cite[Section 33.36, Lemmas 6 and 8]{picard:Stacks}.
Indeed its composite with projection and the projection
itself are universal homeomorphisms. Finiteness locally
follows by spanning with monomials of exponents less than
\(q\) in a finite system of algebra generators. If \(G/S\)
is locally of finite presentation then relative Frobenius
is also locally of finite presentation. On affine charts
one takes a finite presentation over the base and imposes
the images of finitely many generators of the target
algebra. As the map is finite it is of finite presentation.
By base change along the unit, \(U_\nu(G)\to S\) is then
finite, finitely presented, radicial and surjective.
Flatness need not follow.
\item A morphism \(T\to S\) inducing a homeomorphism onto
\(S\) is affine. Take \(S\) affine locally. Given \(s\in S\),
choose an affine neighbourhood \(U\) of its unique inverse
image. Its image is open. An affine neighbourhood \(V\)
of \(s\) in that image has inverse image in \(U\), affine
because \(U\to S\) is a morphism between affine schemes.
For a homeomorphism onto a closed subset one can likewise
choose \(V\) principal with its intersection with the image
contained in the image of \(U\), and use the open complement
at the other points \cite[Tag 04DE]{picard:Stacks}.
\end{itemize}
In particular \(U_\nu(G)\) is affine over \(S\) without
any presentation hypothesis, since its projection is a
base change of relative Frobenius. Thus \(U_\nu(G)=G\)
is equivalent to affineness over \(S\) and the vanishing
of the \(q\)-th power of every local section of the
augmentation ideal. This proves both directions on scan~19.

\subsection{Which algebras of operators give the torsor?}

We return to scan~19 of cote~40. For the abstract group,
Tate and Oort \cite[Theorem 2, p.~12, and Remark 3, p.~15]{ib:tate-oort}
give, in characteristic \(p\) and with relative Frobenius
zero, an invertible module with a \(p\)-linear endomorphism.
To place it inside the endomorphisms of a \emph{given}
algebra there is more to specify
\cite[question on scan 19]{ib:40-dossier}. Gabriel's
description of actions by restricted Lie algebras
\cite[VII A, 7.2(ii) and 7.2.1]{ib:gabriel-viia}
suggests looking for the image of the tangent space.

In field language this is a Hopf--Galois question.
Compare the translation construction of Chase as presented
by Childs \cite[\S7, pp.~10--11]{ib:childs} and the
question on p.~12 there. Existence for modular purely
inseparable extensions allows several generators with
different exponents. Koch \cite[pp.~780--781 and
Proposition 4.2]{ib:koch} constructs actions in degree
\(p^n\), \(n\geq2\), for odd \(p\), with local Hopf
algebras having local duals. In the proof, powers of the
difference of the generators give successive leading
terms in the augmentation ideal. Here there is just one
generator of exponent one. The base can be a ring and
the dual need not be local.

Precisely, let \(A\) have characteristic \(p\) and
\(C=A[u]/(u^p-a)\). We seek the actual images of the dual
Hopf algebras acting on \(C\) for which the \(C\)-linear
operator map of Proposition~\ref{ib:affine-end} is
invertible. The group schemes are finite locally free.
Thus the images are taken with the unit and product
rules of Section~\ref{ib:affine-action}. We do not
assume an ordinary Hopf algebra structure on \(\End_A(C)\).
We count equal images once, keeping the given \(C\)
without conjugating by its automorphisms.

\Needspace{7\baselineskip}
\begin{proposition}[The acting line of derivations]
\label{ib:acting-line}
Put \(\partial=d/du\). The images in question correspond
bijectively to invertible \(A\)-submodules
\(L\subset\operatorname{Der}_A C=C\partial\) such that
\begin{equation}\label{ib:line-test}
          C\otimes_A L\longrightarrow C\partial,\qquad
                   c\otimes D\longmapsto cD
\end{equation}
is an isomorphism. The image is the restricted enveloping
algebra of \(L\) with \(p\)-operation \(D\mapsto D^p\).
As an \(A\)-module it is
\(\bigoplus_{i=0}^{p-1} L^{\otimes i}\).
The freeness condition on the algebra in scan~19 thus asks
that this sum be free. For it to come, as a Hopf algebra, from a
restricted Lie algebra whose underlying module is free
of rank one, the condition is that \(L\) be free.
\end{proposition}

\begin{proof}
Suppose first we have the torsor, with coordinate algebra
\(B\) for the group and \(U=B^\vee\). Its rank is \(p\)
by Section~\ref{ib:finite-torsors}. The map \(\Phi\) of
\eqref{ib:canonical-action} identifies the ideal of the
diagonal with \(I\otimes_A C\), where \(I\) is the
augmentation ideal of \(B\). Since the former ideal is
\((z)\) with \(z^p=0\), faithful flatness gives \(I^{[p]}=0\).
Moreover it gives
\[
        \Omega^1_{C/A}=C\,du
             \ \xrightarrow{\ \sim\ }\ (I/I^2)\otimes_A C .
\]
Indeed the conormal generator \(z\bmod z^2\) is sent to
\(q(u)-1\otimes u\bmod I^2\otimes C\).
Thus \(I/I^2\) is invertible over \(A\) by faithfully flat
descent. Its dual consists exactly of the primitive
functionals in \(U\), by the Leibniz rule at the counit.
Dualizing the conormal isomorphism gives
\eqref{ib:line-test}, because contraction sends a primitive
\(v\) to \(T_v\), with \(T_v(u)=(v\otimes1)q(u)\).
The map from \(U\) into the operators is injective by
the endomorphism test and faithful flatness. This identifies
the primitives with the required line \(L\).

Conversely, start with such a line. Locally on \(\Spec A\)
take a generator \(D=f\partial\). Condition
\eqref{ib:line-test} says \(f\in C^\times\). The iterated
Leibniz formula shows that \(D^p\) is a derivation, so
\(D^p=hD\) with \(h\in C\). Commuting with \(D\) gives
\(D(h)D=0\). Evaluation at \(u\) gives \(D(h)=0\), and
\(\ker D=\ker\partial=A\) by the power basis. Thus
\(h\in A\). Replacing \(D\) by \(eD\), \(e\in A^\times\),
replaces \(h\) by \(e^{p-1}h\).

The powers \(D^i\), \(0\leq i<p\), form a \(C\)-basis of
\(\End_A(C)\). In fact
\[
             D^i=f^i\partial^i+
                     \sum_{j<i} b_{ij}\partial^j .
\]
Induct by applying \(f\partial\) on the left. The leading
coefficient is a unit and the powers of \(\partial\) are
a basis by Theorem~\ref{ib:one-derivation}. Thus the
subalgebra generated over \(A\) by \(D\) is
\[
         A[Z]/(Z^p-hZ),\qquad Z\longmapsto D .
\]
Giving \(Z\) the primitive coproduct makes this a Hopf
algebra since the relation is primitive. Its powers
satisfy the product rule by iterated Leibniz. Hence it
gives an action of the spectrum of its dual, principal
by Proposition~\ref{ib:affine-end}. The change of generator
above is by isomorphisms of Hopf algebras. The powers
of degrees \(0,\ldots,p-1\) glue with changes \(e^i\),
proving the direct sum assertion.

In the original torsor this construction recovers all
of \(U\). Indeed the subalgebra generated by the primitives
maps onto the operator basis after extending scalars to
\(C\), so the inclusion becomes an isomorphism there and
hence over \(A\). The reversal in \(T_{vw}=T_w T_v\)
has no effect on a single generator. Finally \(L\) can be
recovered from the image alone by intersecting with
\(\operatorname{Der}_A C\). Locally any derivation has
the form \(bD\), \(b\in C\), and uniqueness in the operator
basis forces \(b\in A\) if the derivation belongs to
the image. The primitives in the displayed Hopf algebra
are precisely \(AZ\), by the same coefficient test as for
\(\alpha_p\). This proves the assertions about both types
of freeness.
\end{proof}

The triangular change here is between \emph{operators}.
For example on \(k[u]/(u^3)\) in characteristic three let
\(D=(1+u+u^2)\partial\). Then \(D^2u=1\), so the
evaluation matrix in the powers of \(u\) has an entry
below its diagonal. We have \(D^3=0\) since it is a
derivation killing \(u\). In the coordinate \(v=u+u^2\)
one has \(Dv=1\), and the matrix of scans~18--19 applies.

When \(L\) is free the possible submodules are parametrized
by \(C^\times/A^\times\) through \(f\partial\). If the
\(p\)-operation vanishes, these are just the images for
\(\alpha_p\) of scan~24. Indeed \(D^p=0\) gives a
coordinate by Theorem~\ref{ib:one-derivation}, and changing
the generator rescales the derivative as in
Section~\ref{ib:alpha-arrows}. At the other extreme, if
\(a\) is a unit, \(D=u\partial\) has \(D^p=D\), since it
acts on \(u^j\) by the scalar \(j\). This is the action of
\(\mu_p\) by multiplication. In fact its coaction sends
\(u\) to \(t\otimes u\) for \(t^p=1\), and differentiation
at \(t=1\) gives the displayed \(D\). Two such coordinates
over a test ring have unique ratio in \(\mu_p\).
These two operator algebras on the same \(C\) are distinct.

\begin{example}[A free algebra with a nonfree line of primitives]
\label{ib:cusp-line}
The two freeness conditions in the question on scan~19 can
differ even when the \(p\)-operation is zero. We use the
same cusp as on scan~27, here on the affine line before
completion. The distinction between units on the branch
and on the conductor will recur in
Proposition~\ref{ib:curve-units}.

Let \(k\) be a field of characteristic three. Put
\[
 R=k[t],\qquad A=k[t^2,t^3]=k+t^2 R,\qquad
 C=A[u]/(u^3-t^3).
\]
The conductor square \(A=R\times_{R/t^2R}k\) allows us
to glue two free lines with transition \(d=1+t\bmod t^2\)
from the closed point to the branch. By the patching
theorem of Milnor in
\cite[Theorem 2.2(iv) and Remark 2.3(b)]{ib:ferrand}
their module is the invertible \(A\)-module
\[
                      L=k(1+t)+t^2R\subset R .
\]
It is nonfree. A generator would generate \(R\) on the
branch, hence be a nonzero constant, and \(L\) contains no
such element. The tensor square has transition
\(d^2=1-t\bmod t^2\). The matrix
\[
             \begin{pmatrix}
              1+t & t^2\\
              -t^2 & 1-t+t^2-t^3
             \end{pmatrix}
\]
has determinant one and lifts
\(\operatorname{diag}(d,d^2)\) to \(R\). Its columns
therefore trivialize \(L\oplus L^{\otimes2}\), which makes
\(A\oplus L\oplus L^{\otimes2}\) free of rank three.

It remains to put this particular \(L\) into the
derivations of \(C\). In \(C\otimes_A R\) set
\[
                      g=1+(1+t)(t-u).
\]
Here \(g^3=1\), and modulo \(t^2\) it is
\((1+t)(1-u)\). The element \(1-u\) is a unit on the
other part \(C\otimes_A k=k[u]/(u^3)\) of the square.
Consequently these two units trivialize \(C\otimes_A L\).
Explicitly, for \(\ell\in L\) put \(f_\ell=\ell/g\) on
the branch. If \(\ell\bmod t^2=c(1+t)\) then \(f_\ell\)
agrees with \(c/(1-u)\) on the overlap, so belongs to
\(C\). Here tensoring the conductor square with \(C\)
preserves its pullback because \(C\) is free over \(A\).
Multiplication by the same two units gives the inverse
to the resulting trivialization.

Use \(D_\ell=f_\ell\partial\). Equation~\eqref{ib:line-test}
holds by construction. Differentiating on the branch gives
\[
      D_\ell^2 u=\frac{\ell^2(1+t)}{g^3}=\ell^2(1+t),
          \qquad D_\ell^3u=0.
\]
Thus \(D_\ell^3=0\) on \(C\), since it is an \(A\)-derivation
and \(C\to C\otimes_A R\) is injective. This supplies a
torsor action with the stated free operator algebra. Its
group is locally isomorphic to \(\alpha_3\) but cannot be
globally isomorphic to it, since the Lie module of
\(\alpha_3\) is free. The same \(C\) still carries the
ordinary translation action from its presentation.
\end{example}

\subsection{The two operations on the conormal module}
\label{ib:height-dictionary}

On scan~22(b) of cote~46 Grothendieck asks for a description
of an infinitesimal group of order one by a quasi-coherent
module with two maps. He specifies the targets and the
commutativity test, leaving the equations to be supplied.
Read order one as height at most one, and take for the module
the conormal module \(\omega=I/I^2\) of the unit.
Here is the answer with the finiteness and flatness
hypotheses of Gabriel, including the refinements of Gabber
\cite[VII A, 7.4 and 7.5, pp.~492--494]{ib:gabriel-viia}.
Compare \cite[N37--N38]{ib:46-first} and
\cite[cote 46, calculations 24--25]{ib:second-picard}.

\begin{theorem}[The height-one correspondence in cotangent form]
\label{ib:cotangent-height}
Over a scheme \(S\) of characteristic \(p\), flat groups
locally of finite presentation killed by relative Frobenius
correspond contravariantly to finite locally free modules
\(\omega\) with linear maps
\[
  d_1\colon\omega\longrightarrow\bigwedge^2\omega,\qquad
  C\colon\omega\longrightarrow\operatorname{Sym}^p\omega
\]
satisfying the following equations. Put \(L=\omega^\vee\)
and use the conventions
\[
 (d_1\lambda)(x,y)=\lambda([x,y]),\qquad
 (C\lambda)(x)=\lambda(x^{[p]}).
\]
Thus \(d_1\) is the transpose of the bracket, opposite in
sign to the differential on invariant one-forms with the
usual left invariant convention. Evaluate the polynomial
on the right at the generic vector \(\sum T_i x_i\) in
a local basis, or equivalently use every base change. Values
on the original base alone can lose coefficients.

The alternating bracket must satisfy Jacobi and the
power must satisfy
\begin{gather*}
 (a x)^{[p]}=a^p x^{[p]},\qquad
 \operatorname{ad}(x^{[p]})=(\operatorname{ad}x)^p,\\
 (x+y)^{[p]}=x^{[p]}+y^{[p]}+
 \sum_{i=1}^{p-1}\frac{1}{i}[T^{i-1}]
       (\operatorname{ad}(Tx+y))^{p-1}x .
\end{gather*}
In the last line the square brackets extract a coefficient.
The group is commutative exactly when \(d_1=0\). Locally
where \(\omega\) has rank \(r\) the group has rank \(p^r\).
\end{theorem}

\begin{proof}
These are the restricted Lie algebra identities
\cite[VII A, 5.1--5.2]{ib:gabriel-viia}.
For the coefficient convention, differentiating
\((Tx+y)^p\) in an associative algebra gives
\[
 \sum_{j=0}^{p-1}(Tx+y)^j x(Tx+y)^{p-1-j}
       =(\operatorname{ad}(Tx+y))^{p-1}x ,
\]
since \((-1)^j\binom{p-1}{j}=1\) in characteristic \(p\).
This gives every mixed coefficient. The equations
determine the power on linear combinations from its
values on a basis by homogeneous polynomials of degree
\(p\), which explains the symmetric power on the leaf.
The \(C\) here acts on forms at the unit. Part (a) of
the same question concerns arbitrary relative forms.

Work locally over \(A\). First go from \(L\) to a group.
In the ordinary enveloping algebra of \(L\) each
\(z(x)=x^p-x^{[p]}\) is central by the adjoint identity,
and \(z\) is additive and \(p\)-linear by the other
identities. Quotient by the \(z(x)\) to obtain the
restricted enveloping algebra \(U=U_p(L)\). The coproduct
making \(L\) primitive descends because \(z(x)\) is
primitive. So do the counit and antipode.

Here is the basis argument of
\cite[VII A, 5.3.3 and 5.5.1]{ib:gabriel-viia}. Order
a basis \(x_1,\ldots,x_r\). In the ordinary enveloping
algebra the ordered monomials form a basis. Indeed
interchanging an inverted consecutive pair produces the
ordered pair plus its bracket. This reduces length or,
at fixed length, the number of inversions. Disjoint
interchanges commute and the difference for two choices
on \(x_kx_jx_i\), \(k>j>i\), reduces to
\[
 [[x_k,x_j],x_i]+[[x_j,x_i],x_k]+[[x_i,x_k],x_j]=0.
\]
Induction on the two measures gives a unique reduction,
which annihilates the defining relations in every context.
Now the elements
\[
 x_1^{a_1}\cdots x_r^{a_r}\prod_i z(x_i)^{b_i},
 \qquad 0\leq a_i<p,\quad b_i\geq0 ,
\]
have distinct leading ordered monomials of exponents
\(a_i+pb_i\), exhausting the basis. They form another
basis by induction on total degree. Centrality shows that
the ones with some \(b_i>0\) span exactly the ideal of
relations for \(U\).

Divide the surviving ordered products by \(\prod a_i!\)
and call them \(v_a\). Multiplying the primitive
coproducts in the same order gives
\[
           \Delta v_a=\sum_{b+c=a}v_b\otimes v_c .
\]
Thus the primitive part is exactly \(L\). The dual
\(U^\vee\) as an augmented algebra is locally
\(A[t_1,\ldots,t_r]/(t_1^p,\ldots,t_r^p)\), with \(t^a\)
dual to \(v_a\). Its spectrum has height at most one,
and its conormal is canonically \(L^\vee\) by pairing
with the primitives.

Conversely, let \(G\) be of height at most one and locally
of finite type, so locally on the base \(G=\Spec B\)
with \(B\) finite over \(A\) by the description of \(U_1(G)\)
and the finiteness of relative Frobenius. The augmentation
ideal \(I\) is nilpotent since finitely many generators
have zero \(p\)-th powers. Suppose first that \(\omega\)
is locally free. The module \(L=\omega^\vee\) consists of
the maps \(B\to A\) vanishing on \(1\) and on \(I^2\).
In the convolution algebra \(\Hom_A(B,A)\) these form a
restricted Lie algebra. Indeed the product rule at the
counit for \(x\) reads
\[
       x\circ m_B=x\otimes\epsilon+\epsilon\otimes x .
\]
Precomposition with multiplication preserves convolution,
since multiplication is a coalgebra map. The two tensor
positions commute, so commutators and \(p\)-th powers
satisfy the same rule.

Extend the inclusion to \(U_p(L)\to\Hom_A(B,A)\).
Transposing gives a Hopf map \(\theta:B\to U_p(L)^\vee\).
In fact convolution gives compatibility with coproducts,
and the product rule, extended multiplicatively from
the primitive generators, gives compatibility with
products. The maps preserve units and counits. On
conormals \(\theta\) induces the evaluation isomorphism
\(\omega\to L^\vee\). This argument does not require
dualizing a tensor product of two possibly nonflat
modules.

Lift a basis of \(\omega\) to \(I\). It induces a diagram
\[
  A[t_1,\ldots,t_r]/(t_i^p)
       \longrightarrow B\xrightarrow{\theta}U_p(L)^\vee .
\]
The first arrow is onto, since the lifts generate modulo
\(I^2\), their products generate each \(I^j/I^{j+1}\),
and \(I\) is nilpotent. The composite is onto by the
same argument, and its two ends are free of rank \(p^r\).
Hence both arrows are isomorphisms.

Finally, for flat \(G\) locally of finite presentation,
\(B\) is finite locally free by finiteness and finite
presentation. At any point choose lifts in \(I\) of a
basis of the conormal on the residue field. The first
arrow just displayed is an isomorphism on that fibre
by the case already proved. Between finite locally free
modules it is therefore an isomorphism near the point.
Taking conormals gives local freeness of \(\omega\).

All canonical maps used to recover the group and the
restricted Lie algebra are natural. In particular a map
of restricted Lie algebras extends uniquely on the
generators to a Hopf map of the enveloping algebras.
Dualizing identifies the morphisms in the assertion.
Commutativity of \(G\) is equivalent to commutativity
of \(U\), hence to the vanishing of the bracket since
\(L\) embeds and generates.
\end{proof}

\paragraph{Which augmentation ideal?}
There is a second cotangent calculation here, with a
different answer. Write \(J=\ker(U\to A)\). For a module
\(E\) let \(W(E)\) denote the additive functor
\(R\mapsto E\otimes_A R\). In the proof for this target
in Gabriel's Theorem~7.2(iii), the English edition gives
the restricted powers their place in the quotient
\cite[VII A, addition to 7.2.3]{ib:sga3-en}. This is
needed in the added argument of the Gille--Polo edition
\cite[p.~491, note 67, equations \((\dagger)\) and (2)]{ib:gabriel-viia}.
The earlier text \cite[VII A, 7.2.3]{ib:gabriel-original}
treats the case by analogy.

Indeed, letting \(G=\Spec U^\vee\), a map \(G\to W(E)\)
amounts to an element of \(E\otimes_A U^\vee\), or a
linear map \(h:U\to E\). The group law requires
\[
      h(uv)=\epsilon(u)h(v)+\epsilon(v)h(u).
\]
Thus \(h\) vanishes on \(1\) and on \(J^2\), and
\begin{equation}\label{ib:restricted-quotient}
 J/J^2 \simeq
   L\big/\big([L,L]+\langle x^{[p]}:x\in L\rangle_A\big).
\end{equation}
This is also the indecomposable quotient calculated
in Tome~II.A \cite[Chapter~4, \emph{Height one and
restricted Lie algebras}]{ib:height-IIA}.
The map from \(L\) is surjective by generation, and
brackets and powers go to zero since \(x^{[p]}=x^p\)
in \(U\). For the reverse map, send \(x\) to its class
in the right hand side \(Q\), viewed as the ideal of
square zero in \(A\oplus Q\). This respects both kinds of
relations, so extends to \(U\) and kills \(J^2\). It
induces the inverse. This proves precisely the claimed
bijection with restricted Lie maps to \(E\) with zero
bracket and power. For \(D=u\partial\) in the multiplicative
example, \(L=AD\) is abelian but \(D^{[p]}=D\). Thus
\(J/J^2=0\), whereas the conormal of the group is a
line. In particular there is no nonzero additive
character of \(\mu_p\).

\subsection{Two groups indistinguishable by the conormal operations}
\label{ib:height-nonflat}

The footnote to 7.4(iii) in the earlier text
\cite[p.~284]{ib:gabriel-original} suggests passing to the
residue field to dispense with the condition on \(\omega\).
The lifting argument above shows where flatness enters.
Gabber's example \cite[p.~492, note 71]{ib:gabriel-viia}
takes a local Artin ring \(A\) of characteristic \(p\)
and a nonzero proper ideal \(J\). The subgroup of
\(\alpha_p\) with algebra \(A[t]/(t^p,Jt)\) has
conormal \(A/J\), and its coordinate module is
\(A\oplus(A/J)^{p-1}\). The fibre sees \(\alpha_p\),
although the group fails to be flat.

One could still ask whether allowing all quasi-coherent
conormals in the question on scan~22(b) would suffice.
The obstruction below comes from the first differential
in the degree-two Koszul complex of a module \(M\),
\[
  \bigwedge^2 M\longrightarrow M\otimes M,\qquad
             b\wedge c\longmapsto b\otimes c-c\otimes b .
\]
For flat \(M\) it is injective by the basis calculation
and filtered colimits \cite[III, Lemma 2.5, p.~101]{ib:dlazard}.
Ivanov, Pavutnitskiy, Romanovskii and Zaikovskii
\cite[Proposition 5.8 and Corollary 5.9]{ib:iprz}
exhibit a kernel over
\(\mathbf F_2[t_1,t_2,t_3]/(t_i^2)\), with three
generators and one relation \(\sum t_i e_i=0\).
The class \(t_1 e_1\wedge t_2 e_2\) survives while the
two tensors coincide, by substituting for \(t_1e_1\)
and using the zero squares. Compare Cohn's example
in the proof of \cite[Conjecture 4.3 and Theorem 4.4,
case \(p=2\)]{ib:bcc}, where the corresponding bracket
disappears on passage to the enveloping algebra.
For a group in characteristic two this differential
occurs as the reduced coproduct on products of primitive
elements of square zero. We give an example over a
polynomial ring.

\begin{example}[A relation invisible on every fibre]
\label{ib:height-kernel}
Over \(A=k[x,y,z]\) with \(k\) a field of characteristic
two there is a proper closed immersion \(H'\to H\) of
finite commutative groups of height at most one which is
an isomorphism on every fibre and on conormal modules.
The two groups are not isomorphic. Any linear operations
\(d_1,C\) as in Theorem~\ref{ib:cotangent-height}, natural
for group homomorphisms and agreeing with it on
\(\alpha_2\), must vanish for both groups.
\end{example}

\begin{proof}
Put \(M=(x,y,z)\subset A\). Give
\[
 B=\operatorname{Sym}_A(M)/(v^2:v\in M)
\]
the additive coproduct on \(M\). This is a Hopf algebra
since the squares are primitive. Write \(a,b,c\) for the
degree-one elements coming from \(x,y,z\). Thus
\[
       xb=ya,\qquad xc=za,\qquad yc=zb .
\]
They imply that \(r=xbc=yac=zab\) is primitive. Indeed
the two cross terms in the coproduct add to zero since
\[
 xb\otimes c=ya\otimes c=a\otimes yc
           =a\otimes zb=za\otimes b=xc\otimes b .
\]
On the other hand, the inclusion \(M\to A\) followed by
reduction modulo \((x^2,y^2,z^2)\) induces an algebra map
\[
           B\longrightarrow A/(x^2,y^2,z^2).
\]
Every element of \(M\) has zero square in the target,
and \(r\) maps to \(xyz\ne0\). Thus \((r)\) is a nonzero
Hopf ideal. It is just a copy of the residue field in
degree two. For instance \(xr=(xb)(xc)=yz a^2=0\),
and symmetry gives the other two annihilations.
Also \(ar=br=cr=0\) by the three expressions for \(r\).

Take \(H=\Spec B\), \(H'=\Spec(B/(r))\). Both algebras
are spanned by the eight square-free monomials, and
every element of the augmentation ideal has square zero.
They have the same conormal \(M\) since the relation has
degree two. Here is the behaviour of the quotient map
on coordinate algebras. Put \(\mathfrak m=(x,y,z)\) and
let \(\mathfrak p\) be any other prime.
\[
\begin{array}{c|c|c}
 & B & B/(r)\\ \hline
 \text{at }\mathfrak p
     & A_{\mathfrak p}[v]/(v^2)&A_{\mathfrak p}[v]/(v^2)\\
 \text{over the origin}
     & k[a,b,c]/(a^2,b^2,c^2)& k[a,b,c]/(a^2,b^2,c^2)\\
 \text{image of } (r)
     & k\,r\subset\mathfrak m B & 0
\end{array}
\]
Indeed off the origin \(M\) is free of rank one and
\(r\) vanishes. At the origin \(M/\mathfrak m M\) has
dimension three and \(r\in\mathfrak m B\). Thus the
quotient is an isomorphism on fibres, and both groups
are nonflat. An abstract \(A\)-module isomorphism from
the quotient back to \(B\) would give a surjective
endomorphism of the Noetherian module \(B\) with nonzero
kernel. Its successive kernels would increase strictly
by surjectivity, a contradiction.

Each of \(a,b,c\) is the pullback of the coordinate by
a group homomorphism to \(\alpha_2\). Both operations
vanish on that coordinate modulo its square. Naturality
and linearity give the same conclusion on all of \(M\)
for both groups. Moreover \(r\) defines a nonzero
homomorphism \(H\to\alpha_2\) inducing zero on conormals.
\end{proof}

Consequently no equations on just these natural operations
on the unit conormal can recover all such groups, or
even detect all arrows. The sheet does not specify another
choice of module or a rule for morphisms. The example
only addresses the conormal interpretation of (b).

\paragraph{A first neighbourhood and its directions.}
\label{ib:height-neighbourhood}
We can locate the failure in Example~\ref{ib:height-kernel}
more precisely. Pull the two groups back along a map
from the origin thickened by a vector space \(V\), that
is, along
\[
  A\longrightarrow k\oplus V,\qquad
  x\longmapsto X,\quad y\longmapsto Y,\quad z\longmapsto Z,
              \qquad V^2=0 ,
\]
where \(X,Y,Z\) belong to \(V\). The immersion becomes an
isomorphism exactly when \(X,Y,Z\) are linearly dependent.

Indeed, if \(X\) is in the span of \(Y,Z\) then \(Xbc=0\),
since \(Ybc=Zb^2=0\) and \(Zbc=Yc^2=0\). The other cases
follow by symmetry. For independence it suffices to take
the universal first neighbourhood
\(A/\mathfrak m^2=k\oplus(\mathfrak m/\mathfrak m^2)\).
Every independent triple admits a linear retraction to
this one, hence a retraction of augmented algebras. In
\(B\) we have \(r\notin\mathfrak m^2 B\). Otherwise,
by homogeneity, \(r\) would belong to \(\mathfrak m^2 B_2\),
where \(B_2\) is spanned by \(ab,ac,bc\). Under the test
map to \(A/(x^2,y^2,z^2)\) above, \(\mathfrak m^2 B_2\)
maps to zero since it has total degree at least four
there, whereas \(xyz\) survives. This proves the assertion.

In particular the immersion becomes an isomorphism on
every dual-number direction and even on every plane in
the first neighbourhood. The whole first neighbourhood
still detects its kernel on rings.

\section{Verschiebung and pullback of line bundles}
\label{ib:verschiebung}

Two questions in the papers fit together. On scan~22(c) of
cote~46 Grothendieck asks for Verschiebung on a commutative
group scheme. On scans~181--182 of cote~93 he wants to
recognize it on the Picard functor and to calculate its
differential. He marks the identification for verification
in as much generality as possible. On scan~210 he returns
to this point just after (3.5)
\cite{ib:montpellier46,ib:montpellier93}.
The two compositions with Frobenius are already in the
margin of scan~181. Even together, they can fail to
determine the map.

Here is the distinction. Work over an arbitrary scheme \(S\)
of characteristic \(p>0\), \(p\) prime. Write \(F_S\) for
absolute Frobenius of the base,
\(X'=X\times_{S,F_S}S\) and \(F_{X/S}:X\to X'\)
for relative Frobenius. The projection \(X'\to X\)
lies over \(F_S\). In the formulas on scan~13 of
cote~46 it bears the name \(\mathrm{Ver}\).
The arrow sought on scan~22(c) lies over the identity
of \(S\). See \cite[N21 and N39]{ib:46-first}
and \cite[cote~46, calculations 11 and 26--28]{ib:second-picard}.

For any \(X/S\), pulling line bundles back by \(F_{X/S}\)
gives an arrow \(W:P'\to P\) of relative Picard sheaves.
For a flat commutative group scheme \(G\), Gabriel constructs
\(V_G:G'\to G\) by symmetric tensors. We shall prove
\[
             W h'=h V_G
    \qquad (h:G\longrightarrow P\text{ a homomorphism})
\]
whenever \(P\) is a scheme. In particular \(W=V_P\)
for a flat Picard scheme, including the infinitesimal
part. The proof works with a family of line bundles
locally representing \(h\). The flatness used in the
proof is that of the parameter scheme.

\subsection{The map out of symmetric tensors}

The four-page typescript \emph{D\'efinition du morphisme
Verschiebung}, scans~24--27 of cote~46, treats a field,
possibly imperfect, and leaves other bases to its addressee.
The surviving text gives neither signature nor date.
The intervening scan~23 on uniform structures is a separate
text. See \cite[N39, N65 and N68]{ib:46-first} and the
page descriptions in \cite{ib:46-typescript}.
Scan~26 points specifically to the composite \(qi\) below
and cites the proof of Lemma~11, p.~62, of Serre
\cite{ib:serre59-groups}. This is the reference as written
on the sheet. We give the computation.

Over \(S=\Spec A\), put \(B'=B\otimes_{A,F_A}A\).
Thus the typescript's \(x\otimes b\) is \(b\otimes x\)
here. For a flat \(A\)-algebra \(B\) put \(D(B)=(B^{\otimes p})^{\mathfrak S_p}\).
The arrows of scans~25--26, with their domains, are
\[
\begin{array}{ccccc}
 D(B)&\xrightarrow{\ i\ }&B^{\otimes p}&
      \xrightarrow{\ q\ }&\operatorname{Sym}^p_A B\\
 {\scriptstyle r}\downarrow&&&&\uparrow{\scriptstyle j}\\
 B'&\multicolumn{3}{c}{\xrightarrow{\hspace{20mm}\mathrm{id}\hspace{20mm}}}&B'.
\end{array}
\]
Here \(i\) includes the invariants and \(q\) takes
coinvariants. The map \(j\) sends \(b\otimes1\) to \(b^p\)
in degree \(p\) of the symmetric algebra of the module
\(B\). This last power is a monomial. It becomes a
power in \(B\) on applying multiplication
\(\operatorname{Sym}^p_A B\to B\).

We use Gabriel's extension of this calculation
\cite[VII A, 4.2--4.3.3, pp.~469--473]{ib:gabriel-viia}
and the account in Tome~II.A
\cite[Chapter~4, \emph{Invariant tensors, Verschiebung,
and finite duality}]{ib:height-IIA}.
For the full sum \(N(t)=\sum_{\sigma\in\mathfrak S_p}\sigma t\),
the image \(N(B^{\otimes p})\) is an ideal of \(D(B)\),
since an invariant can be taken inside the sum. There is
a canonical isomorphism
\begin{equation}\label{ib:pure-norm}
 B'\ \xrightarrow{\ \sim\ }\ D(B)/N(B^{\otimes p}),
       \qquad b\otimes1\longmapsto [b^{\otimes p}].
\end{equation}
Indeed, in the expansion for \(b+c\) the terms with
\(m\) copies of \(b\), \(0<m<p\), sum to a norm
divided by \(m!(p-m)!\), a unit. The formula is
therefore additive, and the scalar rule and multiplicativity
follow from tensor multiplication.

For a free module the sums over distinct words in an
orbit of basis tensors form a basis of the invariants.
The full sum of a word is its orbit sum times the
product of the factorials of its multiplicities.
This product is a unit for a mixed word and zero
for a constant word. Thus the constant words give a
basis of the quotient. Also \(q\) takes each mixed
orbit sum to zero, since its orbit has size divisible
by \(p\), and takes a constant word to the corresponding
monomial. Hence \(j\) is injective and
\[
               qi=jr,\qquad
 r:D(B)\longrightarrow B'
\]
where \(r\) is passage to the quotient followed by
the inverse of \eqref{ib:pure-norm}. In particular
\(r\) is an algebra map, although \(q\) is only being
used as a linear map.

For passage to flat modules the argument is on the
underlying modules. A flat module \(M\) is a filtered
colimit of finite free modules
\cite[I, Lemma 1.1 and Theorem 1.2, pp.~84--85]{ib:dlazard}.
Indeed any map from a finitely presented \(C\) into
\(M\) factors through a finite free module. A finite
presentation and flatness identify \(\Hom(C,M)\) with
\(C^\vee\otimes M\), and each tensor is a finite sum.
Thus in the category of finite free modules mapping
to \(M\), sums give common successors and the factorization
applied to the cokernel of a difference equalizes
parallel arrows. Its colimit maps onto \(M\) by the
rank-one objects, and a relation dies by the same
cokernel argument. Tensor powers, finite equalizers
and cokernels commute with these colimits. This proves
the formulas in general and proves as well that
\begin{equation}\label{ib:invariants-base}
 R\otimes_A D(B)\ \xrightarrow{\ \sim\ }\
        D_R(R\otimes_A B)
\end{equation}
for \emph{any} \(A\)-algebra \(R\), since the orbit
bases give this assertion for free modules. No freeness
of \(B\) as an algebra is needed.

\begin{lemma}[Restriction of a symmetric morphism]
\label{ib:symmetric-morphism}
Let \(Y/S\) be flat and \(\mu:Y^p\to Z\) an invariant
\(S\)-morphism for permutations of the factors. Products
are over \(S\). Restriction by \(r\) gives a morphism
\(\bar\mu:Y'\to Z\), natural in \(Y,Z\) and compatible
with change of base, such that
\[
             \bar\mu F_{Y/S}=\mu\delta_Y
\]
for the diagonal \(\delta_Y\).
\end{lemma}

\begin{proof}
For affine \(Y=\Spec B\) and affine target, compose the
map into \(D(B)\) with \(r\). Multiplication of the
tensor factors kills every norm and takes \(b^{\otimes p}\)
to \(b^p\). Hence on invariants it is \(F_{Y/S}^*r\),
which proves the equality.

Here are the local details for the general case. Work over
an affine open of \(S\). At \(y\in Y\) take an affine
neighbourhood \(U=\Spec B\) and an affine neighbourhood
\(T\) of \(\mu\delta_Y(y)\). Inside \(U^p\) take a principal
open around \(\delta_Y(y)\) mapping to \(T\). Multiplying
a defining function by all its translates gives an
invariant \(g\) with the same two properties. Invariants
on the resulting open are \(D(B)_g\) by flat localization.
Compose with \(r\) into \(B'_{r(g)}\). The inverse image
of this last open by \(F_{U/S}\) is the inverse image of
the invariant open \(D(g)\) by \(\delta_U\). These opens
cover \(Y'\), since relative Frobenius is a universal
homeomorphism.

On overlaps the two maps have the same underlying point
at each point, by the diagonal formula. Shrink around
that image to a common affine target, around \(y\) to
a common affine source and around the diagonal to a
common invariant principal open as above. The ring maps
agree by naturality of \eqref{ib:pure-norm} and localization.
This proves gluing, and the same restrictions prove
naturality. Base change follows from \eqref{ib:invariants-base}.
\end{proof}

Take \(Y=Z=G\) a flat commutative group scheme and
\(\mu\) the sum of \(p\) entries. Then \(\bar\mu=V_G\).
Naturality for group homomorphisms follows at once.
The two projections give \(V_{G\times G}=V_G\times V_G\),
so naturality for addition makes \(V_G\) a homomorphism.
The diagonal formula gives the first equality below.
For the second apply naturality to \(F_{G/S}\), using
\((F_{G/S})'=F_{G'/S}\). This gives
\begin{equation}\label{ib:versch-products}
   V_G F_{G/S}=[p]_G,\qquad
   F_{G/S} V_G=V_{G'} F_{G'/S}=[p]_{G'}.
\end{equation}
In affine coordinates \(V_G^*=r\Delta_p\), with
\(\Delta_p\) the iterated coproduct viewed in \(D(B)\).
Thus the order of the two operators on functions in
scan~26 reverses on passage to groups on scan~27.

For a finite locally free commutative group the transpose
is Frobenius on the Cartier dual, as on scan~26
\cite[VII A, 4.3.3]{ib:gabriel-viia}. Indeed in a local
basis \(b_i\) with dual basis \(e_i\), the \(b_i\otimes1\)
coefficient of \(r\Delta_p b\) is
\((e_i^{\otimes p})(\Delta_p b)=e_i^p(b)\).
This is precisely the dual algebra's relative Frobenius
\(e_i\otimes1\mapsto e_i^p\). Biduality interchanges
the other pair of arrows.

On \(\mathbf G_a\) the sum has only mixed words, so
\(V=0\). On \(\mathbf G_m\) the coordinate has pure
coproduct and \(V\) is the identity in the canonical
coordinates. In particular \(V_{\mu_p}\) is the identity
in those coordinates, though both \(F_{\mu_p/S}\) and
\([p]\) are zero. The zero map would also satisfy the
two product identities on this group. For a smooth
group one can cancel \(F_{G/S}\), which is faithfully
flat and locally of finite presentation by the monomial
basis in smooth coordinates and the cartesian Frobenius
square of an \'etale chart. See also Tome~II.A,
\cite[Chapter~4, \emph{Uniqueness of Verschiebung on
a smooth group}]{ib:height-IIA}.

\begin{example}[A finite group without the factorization]
\label{ib:nonflat-v}
Take \(A=\mathbf F_p[t]\) and take the closed subgroup
of \(\mu_{p^2,A}\) with coordinate ring
\[
        B=A[u]/(u^{p^2},tu),\qquad z=1+u .
\]
Here \(z\) is the multiplicative coordinate.
The coproduct of \(u\) is
\(u\otimes1+1\otimes u+u\otimes u\), and inversion
takes \(u\) to \(-u/(1+u)\), so the relations define a
subgroup. Its twist has ring
\(A[v]/(v^{p^2},t^p v)\), and \(F^*v=u^p\).

If \(VF=[p]\), the element \(V^*u\) is killed by \(t\).
Its constant coefficient is therefore zero and all
positive-degree coefficients belong to
\((t^{p-1})/(t^p)\). Hence \(F^*V^*u=0\), whereas
\([p]^*u=u^p\ne0\). Even a morphism of schemes satisfying
the first equality is impossible. Compare the failure
of injectivity in \eqref{ib:pure-norm} for \(B=A/(t)\)
in \cite[VII A, 4.2.1]{ib:gabriel-viia} and
\cite[Chapter~4, \emph{The norm quotient without
flatness}]{ib:height-IIA}. Here the obstruction
concerns the factorization itself.
\end{example}

\paragraph{Two uses of the product identities.}
For a smooth commutative group \(A\), if a section \(b\)
over a cover has the property that \(F_{A/S}^e b\)
descends as a section of \(A^{(p^e)}\), applying the
successive Verschiebungs to the descended section
descends \(p^e b\). Tome~II.B
\cite[Chapter~30, \emph{Descent by sections in place of
divisor classes}]{ib:sections-IIB} obtains precisely
such a Frobenius descent using a finite universal
homeomorphism over a reduced base.

For the use with a possibly nonsmooth group in Tome~VI.A
\cite[Chapter~10, \emph{Group schemes in characteristic
two}]{ib:symmetry-VIA}, take an extension of flat
commutative groups \(0\to\mathbf G_a\to E\to M\to0\)
in characteristic two, with \(2M=0\).
The double of a local lift \(e\) of \(x\) is independent
of the lift. For \(F_{M/S}x=0\), the section \(F_{E/S}e\)
lies in \(\mathbf G_a'\). Naturality there gives
\(V_E F_{E/S}e=0\). Thus the doubling map from \(M\)
to \(\mathbf G_a\), used there to test the symmetry
of a Picard stack, kills the Frobenius kernel.

\subsection{The map on the Picard sheaf}

Let \(P=\Pic_{X/S}\) be the fppf sheaf associated to
\(T\mapsto\Pic(X_T)/\Pic(T)\), where the denominator
means the image of pullback. We also obtain \(P\) by
sheafifying \(T\mapsto\Pic(X_T)\), since base lines
are locally trivial. Twisting a sheaf is base change
along \(F_S\). On a test scheme \(T\) this means
evaluating at \(T_F\), the same scheme with structure
map followed by \(F_S\). The fppf covers of \(T\) and
of \(T_F\) use the same maps of schemes over \(T\).
The identity \(X\times_S T_F=X'\times_S T\) therefore
identifies
\[
 P'=\Pic_{X'/S},\qquad
 W=(F_{X/S})^*:P'\longrightarrow P .
\]
This construction commutes with arbitrary base change.

The Frobenius \(F_P:P\to P'\) on sheaves is induced
by absolute Frobenius \(T_F\to T\) of each test scheme.
On line bundles the two successive pullbacks for
\(WF_P\) compose to pullback by absolute Frobenius of
\(X_T\). This raises each transition function to its
\(p\)-th power. Thus \(WF_P=[p]\) after sheafification.
Naturality gives \(F_P W=W' F_{P'}=[p]\), by the same
calculation for \(X'\). Both statements hold without
representability.

This already excludes the group in Example~\ref{ib:nonflat-v}
as a relative Picard sheaf. It cannot even be a retract
by homomorphisms of such a sheaf. Indeed for an inclusion
\(i\) with retraction \(s\), the composite \(sWi'\)
would satisfy the first product identity, hence by
Yoneda would give the impossible morphism.

Oda \cite[Proposition 2.1, pp.~78--79]{ib:oda69}
computes the first composite for a scheme with a section
and with direct image of the structure sheaf equal to
the structure sheaf of the base. For the identification
with \(V\) he assumes a flat representing scheme with
epimorphic Frobenius. See his Corollary~2.2 for abelian
schemes, Raynaud \cite[\S4.2, p.~119]{ib:raynaud82}
for Jacobians and Richarz and Scholbach
\cite[Lemma 5.21, p.~13]{ib:rs-twist} for the reduced
neutral group over \(\mathbf F_p\).
Tome~II.A \cite[Chapter~12, \emph{Global transpose
and the Picard group}]{ib:height-IIA} uses cancellation
for a smooth neutral Picard scheme. The difficulty with
the same argument on a nonsmooth scheme is visible
already on \(\mu_p\).

\begin{theorem}[Frobenius pullback on a represented Picard sheaf]
\label{ib:pic-v}
Suppose \(P\) is represented by a scheme. For any flat
\(Y/S\) and morphism \(h:Y\to P\), let
\(\mu_h:Y^p\to P\) be the sum of the \(p\) pullbacks
of \(h\). Then
\begin{equation}\label{ib:pic-symmetric}
                   W h'=\overline{\mu_h}:Y'\longrightarrow P .
\end{equation}
In particular \(W h'=h V_G\) for any homomorphism
from a flat commutative group scheme \(G\). If \(P\)
itself is flat, \(W=V_P\).
\end{theorem}

\begin{proof}
Work locally on \(S=\Spec A\). After an fppf covering
of \(Y\) by affines we have an actual line bundle \(L\)
on \(X\times Y\) representing \(h\). The members of the
cover are flat over \(S\) and their twists cover \(Y'\)
in the same topology. Lemma~\ref{ib:symmetric-morphism}
is natural for each member. Thus we may assume
\(Y=\Spec B\) and work with \(L\). We do not need a
universal line bundle on \(X\times P\).

Write \(Q=\Spec D(B)\), \(q_Y:Y^p\to Q\) for the quotient
map and \(\rho:Y'\to Q\) for the map defined by \(r\).
We construct a line bundle \(M\) on \(X\times Q\) with
\begin{equation}\label{ib:line-norm}
\begin{aligned}
 (1_X\times q_Y)^*M&\simeq\bigotimes_{\nu=1}^p
                          (1_X\times\operatorname{pr}_\nu)^*L,\\
 (1_X\times\rho)^*M&\simeq(F_{X/S}\times1_{Y'})^*L'.
\end{aligned}
\end{equation}
Here \(L'\) lives on \(X'\times Y'\). The two identities
use the same transition functions.

Take an affine \(U=\Spec R\) of \(X\) and put
\(C=R\otimes_A B\). Choose a frame of \(L\) on a principal
open \(D(f)\) of \(\Spec C\). Over \(R\) take the tensor
of this frame in the \(p\) factors. It is defined on
\(D(f^{\otimes p})\) in \(U\times Y^p\), the inverse
image of the open with the same equation in \(U\times Q\)
by \eqref{ib:invariants-base}.

These opens cover. In fact at any point of \(U\times Y^p\)
the \(p\) projections give a finite set of points of
\(\Spec C\). The line has one frame on a principal open
containing them all. To see this, localize away from
the union of the corresponding prime ideals. The resulting
ring is semilocal by finite prime avoidance. A line over
it is free by choosing one simultaneous basis modulo the
maximal ideals and applying Nakayama's lemma. The basis
and its inverse descend to a single such principal open
by finite presentation. Finally \(U\times Y^p\to U\times Q\)
is surjective. Each element upstairs satisfies the monic
polynomial obtained from its translates, and the invariant
inclusion is injective by \eqref{ib:invariants-base}.

On the overlap of two frames write the transition as
\(a\in C_{fg}^{\times}\). Use \(a^{\otimes p}\) downstairs
as transition. This is a unit in the localization of
\(R\otimes_A D(B)\) at \((fg)^{\otimes p}\), since both it
and its inverse are invariant there. Its cocycle identity
follows by tensoring. The same prescription holds after
restriction to any smaller affine of \(U\). Thus the frames
on distinct affine charts of \(X\) glue too, by applying
the prescription on an affine covering of their intersections.
This constructs \(M\) and proves the first formula.

For the second, consider first \(a=\sum_i u_i\otimes b_i\)
in \(C\). In the expansion of \(a^{\otimes p}\) every
mixed sum is a norm, by the same factorial calculation
as in \eqref{ib:pure-norm}. Consequently
\begin{equation}\label{ib:relative-transition}
 (1_R\otimes r)(a^{\otimes p})
      =\sum_i u_i^p\otimes (b_i\otimes1)
                 \quad\text{in } R\otimes_A B' .
\end{equation}
The formula also applies to the defining functions of
our opens, so division gives it for the localized
transitions. On the right one first twists \(a\) and then
pulls back in the \(X\) factor alone. This proves the
second formula of \eqref{ib:line-norm}.

The class \(m:Q\to P\) of \(M\) satisfies \(m q_Y=\mu_h\).
Hence \(m\rho=\overline{\mu_h}\). Explicitly, on any affine
target neighbourhood of \(m\rho(y')\), restrict around
\(\rho(y')\) to a principal open mapping into that
neighbourhood. Pullback to \(Y^p\) includes its functions
as invariants, and applying \(r\) gives the functions of
\(m\rho\), exactly as in Lemma~\ref{ib:symmetric-morphism}.
The second formula gives \(m\rho=W h'\). Finally, for
a homomorphism \(h\) we have \(\mu_h=h\mu_G\), so
naturality in the target gives the assertion.
\end{proof}

For example, consider the two factorizations used in
the proof of purely inseparable descent
\cite[Proposition 5.2, p.~14]{ib:birational}.
Write \(q=p^e\). Suppose
\(\pi:Y\to X\) and \(a:X\to Y^{(q)}\) satisfy
\(a\pi=F_{Y/S}^e\) and
\(\pi^{(q)}a=F_{X/S}^e\), where powers denote successive
relative Frobenius maps with their twists.
On Picard sheaves put \(h=\pi^*\) and
\(b=a^*F_{\Pic_{Y/S}}^e\). Then
\[
 h b=[q]_{\Pic_{Y/S}},\qquad b h=[q]_{\Pic_{X/S}} .
\]
Indeed the first formula is the pullback by \(a\pi\)
after twisting the line. For the second, move \(h\)
past Frobenius by naturality and use \(\pi^{(q)}a\).
Thus the kernel and sheaf cokernel of \(h\) are killed
by \(q\). These identities restrict to numerically
trivial lines, since both base change and pullback
preserve numerical triviality. They explain the kernel
bound by exponent and the inclusion of the multiples
in the image in that proof. The two products suffice
for this use. Theorem~\ref{ib:pic-v} justifies identifying
the pullback itself with iterated Verschiebung on flat
Picard schemes.

\subsection{The operation on tangent vectors}

The question on scan~182 of cote~93 mentions
Demazure and Gabriel. A precise source for the construction
we need is Gabriel's account of Demazure's idea in
\cite[VII A, 6.1--6.3, pp.~482--484]{ib:gabriel-viia}.
The reference to Demazure and Gabriel IV, \S3, Proposition
4.11, in the editors' note~48 on p.~471 there concerns
the unipotence criterion. It does not locate the tangent
calculation. For the manuscript questions see also
\cite[scans 181--182 and 210]{ib:93-notes}
and \cite[question 153]{ib:93-study}.

\begin{proposition}[The differential and the restricted power]
\label{ib:diff-v}
Let \(G\) be a commutative group scheme in characteristic
\(p\). If \(G\) is flat put \(U=V_G\). If \(G\) represents
\(\Pic_{X/S}\) put \(U=W\), without a flatness assumption
on \(G\). In either case, for any base change and any
tangent vector \(v\) at the unit over the new base,
\[
                     dU(v')=v^{[p]} .
\]
Here \(v'\) is the base change of the vector by absolute
Frobenius of that base. No assertion that formation of the
dual of a conormal module commutes with arbitrary base
change enters this formula.
\end{proposition}

\begin{proof}
Work after the indicated base change, over \(\Spec A\).
Represent \(v\) by \(x:D\to G\) for
\(D=\Spec A[d]/(d^2)\). The sum of the \(p\) copies
of \(x\) on \(D^p\) is symmetric. By naturality in
Lemma~\ref{ib:symmetric-morphism} in the first case,
and by \eqref{ib:pic-symmetric} with the flat parameter
\(D\) in the second, its restriction by \(r\) is \(Ux'\).

In \(A[d_1,\ldots,d_p]/(d_i^2)\) the elementary symmetric
functions \(\sigma_0=1,\ldots,\sigma_p\) form a basis of
the invariants. The map \(r\) kills
\(\sigma_1,\ldots,\sigma_{p-1}\) and sends
\(\sigma_p=d_1\cdots d_p\) to \(d\otimes1\).
Thus \(dU(v')\) takes a function near the unit to the
coefficient of \(d_1\cdots d_p\) in its pullback by
the sum. This is \(v^{[p]}\). Indeed translation by
\(x(d_i)\) acts on functions by \(1+d_i D_v\), where
\(D_v\) is the invariant derivation of \(v\). Composing
the \(p\) translations and evaluating at the unit gives
the coefficient \(D_v^p\) evaluated there. The iterated
Leibniz rule in characteristic \(p\) makes \(D_v^p\)
a derivation, and it is invariant. This is the symmetric
variable calculation of Gabriel, with its last projection
identified explicitly with the map on scan~25 of cote~46.
\end{proof}

In the commutative finite locally free case of
Theorem~\ref{ib:cotangent-height}, the power is additive
and semilinear. Its transpose \(C\) is consequently the
composite
\[
 \omega_G\xrightarrow{(dV_G)^\vee}\omega_{G'}
   \simeq F_S^*\omega_G
   \longrightarrow\operatorname{Sym}^p\omega_G,
 \qquad \lambda\otimes1\longmapsto\lambda^p
\]
where the displayed rule describes the last arrow.
This also explains the smaller target in the commutative
case.

\begin{corollary}[The operation in degree one]
\label{ib:pic-power}
Suppose \(f:X\to S\) is proper, flat and of finite
presentation, \(f_*\OO_X=\OO_S\) universally, and \(P\)
is a scheme. On affine tests \(T\) one has
\[
 \Lie P(T)=H^1(X_T,\OO_{X_T}),\qquad
            [a_{ij}]^{[p]}=[a_{ij}^{\,p}].
\]
The differential \(dW\) is pullback on \(H^1\) by
relative Frobenius. If \(R^1 f_*\OO_X\) is locally
free of finite rank and commutes with arbitrary base
change, this is the linear map
\(F_S^*R^1 f_*\OO_X\to R^1 f_*\OO_X\) associated to
the semilinear power.
\end{corollary}

\begin{proof}
There is a section fppf locally, since the hypotheses
make \(f\) surjective. With a section, rigidification
removes automorphisms by the universal condition on
functions. Effective fppf descent of lines then gives
the ordinary rigidified description of \(P\) on all
tests, including thickenings. The split sequence of units
in \eqref{ib:conormal-test}, with \(M=\OO_T\), identifies
the ordinary infinitesimal line classes with the stated
cohomology, since \(H^1(T,\OO_T)=0\). This identification
with the kernel for \(P\) is canonical. It descends
on affine tests by flat base change for quasi-coherent
cohomology, obtained here by tensoring the complex of a
finite affine covering with affine intersections.

A class has transitions \(1+d a_{ij}\). Pullback of a
class on \(X'_T\) by relative Frobenius acts on the
coefficient and fixes \(d\). For the twist of the given
vector this gives \(1+d a_{ij}^p\), by the same formula
as \eqref{ib:relative-transition}. Apply
Proposition~\ref{ib:diff-v}. The last assertion uses
the specified base change to identify the source.
\end{proof}

Proper smooth duality gives a further interpretation
on scans~180--181. For \(f\) smooth proper of pure
relative dimension \(n\) over a noetherian base, the
transpose in degree one, when the relevant cohomology
bundles commute with base change, is induced on
\(R^{n-1}\) by Cartier trace on top forms. The reason is
that finite adjunction transposes the unit
\(\OO_{X'}\to F_{X/S\,*}\OO_X\) into the trace on
dualizing sheaves, and transitivity identifies the
pairings after proper pushforward. For the residue
normalization and the derived assertion before passing
to individual modules see \cite[Chapter~12, \emph{Global
transpose and the Picard group}]{ib:height-IIA}.
The calculation on a plane cubic in Example~\ref{ib:ns-wild}
uses degree one with \(n=1\).

\begin{example}[A Picard group on which the two products vanish]
\label{ib:serre-v}
Take Serre's quotient \(X=Z/\Gamma\), where \(Z\)
is a smooth projective complete intersection surface
over an algebraically closed field \(k\) of characteristic
\(p\) and \(\Gamma=\mathbf Z/p\mathbf Z\) acts freely
\cite[\S20, pp.~50--51]{degree:Serre}.
Kleiman \cite[Remark 5.15]{ib:kleiman} gives the
dimensions \(h^1(\OO_X)=1\) and \(h^0(\Omega^1_X)=0\).
The calculation in \S\ref{ib:shear-classical} identifies
\(\Pic^\tau_{X/k}=\mu_p\). Indeed all numerically trivial
lines pull back to the trivial class on \(Z\), and a
descent of that line amounts to a character of \(\Gamma\)
by Lemma~\ref{ib:trivial-character}.

Theorem~\ref{ib:pic-v} says that \(W\) carries this twisted
subgroup isomorphically to the original one. On it both
product identities read \(0=0\). There is only one
geometric point. To see the isomorphism directly, descend
the trivial line with character \(1\mapsto z\), \(z^p=1\)
on the parameter scheme. Relative Frobenius of the cover
commutes with the action by the canonical identification
\(\Gamma'=\Gamma\). Pullback from the twist therefore
retains the scalar \(z\). In particular \(z=1+d\) on
the dual numbers gives a nonzero tangent vector \(v\)
with \(v^{[p]}=v\). In this basis the power on \(H^1\)
takes \(a\) to \(a^p\), even though there are no global
one-forms. Here the transpose acts on \(H^1(\Omega^2_X)\).

The same character calculation works on the subgroup
\(\mu_2\) in Lemma~\ref{igusa:picard-descent} over a field
of characteristic two. In both examples the group acting
on the cover is constant and the subgroup of the Picard
scheme is its Cartier dual.
\end{example}

\section{Logarithmic differentials at a normal point}
\label{ib:normal-log}

The single geometric point in Example~\ref{ib:serre-v}
explains a limitation of a different approach to the
Picard group. On scans~20--21 of cote~46 Grothendieck
looks for the line bundles killed by \(p\) by taking
logarithmic derivatives \cite[scans~20--22]{ib:montpellier46}.
This gives a description of a group of classes on \(X\).
The tangent vector in the example is outside the scope
of such a description.

There is also a difficulty on \(X\) itself. The bottom
of scan~21 proposes reducing a question about a normal
local ring to the regular case. In codimension one the
logarithmic derivative detects the multiplicity modulo
\(p\). One still has to divide the divisor by \(p\)
\emph{as a Cartier divisor}. Even a closed ordinary
differential can fail this test. We give an example on
a normal projective surface in characteristic seven
in Theorem~\ref{ib:projective-log}.

\subsection{The quotient of the sheaf of units}

Let \(k\) be a perfect field of characteristic \(p>0\).
For \(X\) reduced the sequence of Zariski sheaves
\[
  1\longrightarrow\OO_X^\times\xrightarrow{p}
  \OO_X^\times\longrightarrow
  \OO_X^\times/\OO_X^{\times p}\longrightarrow1
\]
is exact. In particular a section of the quotient is
represented locally by units whose ratios are \(p\)-th
powers. If \(X\) is proper over \(k\), global functions
form a finite reduced \(k\)-algebra, hence a product of
perfect fields. All global units then have \(p\)-th roots.
This is the use of the hypotheses in the margin of scan~20
\cite[N30]{ib:46-first}. The connecting map gives
\begin{equation}\label{ib:picard-units}
 H^0(X,\OO_X^\times/\OO_X^{\times p})
           \ \xrightarrow{\ \sim\ }\ \Pic(X)[p].
\end{equation}
In the calculation on this page in
\cite[cote~46, calculation~19]{ib:second-picard} the
cohomological degree for the quotient should thus be zero.
Degree one receives \(\Pic(X)/p\Pic(X)\). On the projective
line that subgroup is already \(\mathbf Z/p\mathbf Z\),
whereas \(\Pic(X)[p]=0\).

On a normal integral \(X\) of finite type with function
field \(K\), the map \(u\mapsto du/u\) on this quotient
is injective even as a map to rational forms
\cite[N31]{ib:46-first},
\cite[p.~126, before Theorem~5.10]{ib:oda69}.
Indeed \(du=0\) in \(\Omega^1_{K/k}\) gives \(u\in K^p\)
by expansion in a \(p\)-basis. If \(u\) is a unit of a
normal local ring, a root and its inverse are integral
and hence belong to the ring. The image consists of closed
ordinary forms, since \(d(u^{-1}du)=0\) in \(\Omega^2\).
None of this requires injectivity of the map from the
whole module of Kähler differentials to its generic fibre.

\subsection{What can be transposed?}

Grothendieck invokes Cartier on scan~21 and asks on
scan~22(a) for a tensorial transpose of \(D\mapsto D^p\).
An ordinary transpose with values in a symmetric power
would give a homogeneous polynomial of degree \(p\) on
derivations. On \(k[t]\) take \(D=d/dt\). We have \(D^p=0\)
and \((tD)^p=tD\) by evaluation on monomials. Pairing with
\(dt\) gives \(0\) and \(t\), incompatible with homogeneity
\cite[N35--N36]{ib:46-first},
\cite[cote~46, calculation~23]{ib:second-picard}.
The sheet cancels one proposed target. The test applies
independently of the reading of the last verb of (a).

For closed forms the necessary correction occurs in
Cartier's formula (including Hochschild's
scaling identity for derivations) \cite[II, \S6, (29), (43)--(45)]{ib:cartier58}
and Seshadri's proof
\cite[Proposition~3, p.~6-05]{ib:seshadri59}.
Here is a version that also records what is functorial
without a local basis. Write \(T_{X/S}\) for the sheaf
of relative derivations and \(F_X\) for absolute Frobenius.

\Needspace{7\baselineskip}
\begin{proposition}[Evaluation on derivations]\label{ib:cartier-eval}
For \(X\to S\) in characteristic \(p\) and a closed
relative one-form \(\eta\), the rule
\begin{equation}\label{ib:closed-pairing}
 D\longmapsto
     \eta(D^p)-D^{p-1}\bigl(\eta(D)\bigr)
\end{equation}
gives an element of
\(\mathcal{H}\!om_{\OO_X}(F_X^*T_{X/S},\OO_X)\).
Evaluation commutes with pullback along a square for
derivations related by the square. For smooth \(X/S\)
this element is the pullback by relative Frobenius
\(F:X\to X'=X^{(p)}\) of the relative Cartier image
\(C\eta\in\Omega^1_{X'/S}\).
\end{proposition}

\begin{proof}
We give the rank-one argument of Cartier and Katz
\cite[II, \S6, (33)--(36)]{ib:cartier58},
\cite[5.2--5.4, pp.~191--193]{ib:katz70}.
Katz works with a smooth morphism. The following operator
calculation needs only a commutative algebra in characteristic
\(p\). Write \(L_D=D+\eta(D)\), where the last term acts by
multiplication. Closedness gives
\([L_D,L_E]=L_{[D,E]}\) by the formula for \(d\eta(D,E)\).
Consequently \(L_D^p-L_{D^p}\) is additive in \(D\).
Indeed the mixed terms of \((A+B)^p\) are Lie polynomials
in \(A,B\). To see this, differentiate \((A+sB)^p\) in the
central variable \(s\). The result is
\((\operatorname{ad}(A+sB))^{p-1}(B)\), by the binomial
coefficients modulo \(p\). The coefficients of degrees
\(1,\ldots,p-1\) before differentiation are recovered
by division by those integers. This proves the cancellation
of all the mixed terms.

For \(P=D\) or \(P=L_D\), move all factors \(P\) to the
right in \((aP)^p\) using \([P,b]=D(b)\). The resulting
coefficients in \(\sum_{j=1}^p c_jP^j\) are the same in
the two cases, with \(c_p=a^p\). The intermediate
coefficients vanish. Indeed use \(D\) extended by
\(D(s)=1\) on the polynomial ring in \(s\). The difference
\((aD)^p-a^pD^p-c_1D\) is a derivation killing \(s\).
Evaluating successively on \(s^j\), \(2\leq j<p\),
gives \(j!c_j=0\). Thus the first-order terms also
cancel on subtraction, since \(L_{aD}=aL_D\).
This gives the scaling by \(a^p\).

For a multiplication operator \(b\),
\[
        (D+b)^p=D^p+b^p+D^{p-1}(b).
\]
In fact the difference from \(D^p\) commutes with every
multiplication operator, by the \(p\)-fold commutator
identity. Evaluate it at \(1\). In \((D+b)^p(1)\) each
partition of \(p\) letters contributes the product over
its blocks \(B\) of \(D^{|B|-1}(b)\). This follows by
adding a singleton or differentiating one factor.
Cyclic permutation of the letters cancels all contributions
except the discrete and the one-block partitions. It follows
that \eqref{ib:closed-pairing} is \(\eta(D)^p\) minus
the multiplier \(L_D^p-L_{D^p}\). This proves the asserted
linearity on the Frobenius pullback of the tangent sheaf.
For a map of algebras \(\rho\) and derivations satisfying
\(D'\rho=\rho D\), each term in \eqref{ib:closed-pairing}
commutes with \(\rho\).

For smooth \(X/S\) choose étale coordinates \(x_i\) and
write \(x_i'\) for the corresponding coordinates on \(X'\).
Over \(\OO_{X'}\), acting by \(F\), monomials with
\(0\leq e_i<p\) form a basis, since relative Frobenius for
an étale map is an isomorphism. The one-variable complex
pairs \(x^j\) with \(jx^{j-1}dx\) for \(1\leq j<p\),
leaving \(1,x^{p-1}dx\). Tensoring these split complexes gives
\[
  \eta=du+\sum_i F^*(a_i)x_i^{p-1}dx_i,\qquad
  C\eta=\sum_i a_i\,dx_i'.
\]
This is the coefficient description in Tome~II.A
\cite[Chapter~3, \emph{Line connections and logarithmic
differentials}]{ib:height-IIA}.
On \(D_j=\partial/\partial x_j\) the exact part contributes
zero to \eqref{ib:closed-pairing}. The rest gives
\(-(p-1)!\,F^*(a_j)=F^*(a_j)\). These values identify the
tensor under \(F^*\Omega^1_{X'/S}\simeq F_X^*\Omega^1_{X/S}\).
They also prove independence of coordinates, since \(F\)
is faithfully flat here.
\end{proof}

The dependence on the form is additive and linear over
functions killed by \(d_{X/S}\). It cannot be linear over all functions
even on the affine line, since \(dt\) maps to zero and
\(t^{p-1}dt\) does not. When the pairings are constant,
as in the last test of (a), the correction vanishes and
one recovers evaluation on the restricted powers. For
invariant forms and invariant fields this is the closed
part of the calculation in Section~\ref{ib:height-one}.
On a singular scheme the homomorphism in
Proposition~\ref{ib:cartier-eval} may lose information
about a form. No identification of its target with a
symmetric power, or with a module of differentials on
an arbitrary twist, is needed here.

\paragraph{The rational converse.}
Over \(K\) use absolute Cartier, taking the \(p\)-th roots
of the coefficients \(F^*(a_i)\). Thus
\(\bigl((C\eta)(D)\bigr)^p\) equals
\eqref{ib:closed-pairing}. The calculation with a \(p\)-basis
is the same. Cartier's Proposition~7
\cite[pp.~201--202]{ib:cartier58} now says that
\[
    d\eta=0,\quad C\eta=\eta
       \quad\Longleftrightarrow\quad
    \eta=df/f\quad(f\in K^\times).
\]
Indeed \(D-\eta(D)\) for such a logarithm is conjugate
to \(D\) by multiplication by \(f\). Conversely, with
\(D_i\) dual to a \(p\)-basis, the operators \(D_i-\eta(D_i)\)
commute and have \(p\)-th power zero by the proof above
and \(D_i^p=0\). On the finite-dimensional \(K^p\)-space
\(K\) they have a common nonzero vector, by taking successive
kernels. This vector supplies \(f\), unique modulo
\(K^{\times p}\).

\subsection{Dividing the divisor}

The last display on scan~21 divides \(K^\times\) by local
units. The preceding factorization asks to divide also
by \(K^{\times p}\). The two tests already differ on the
line, since \(t^p\) has valuation \(p\) at zero and
logarithmic derivative zero
\cite[N32--N34]{ib:46-first},
\cite[cote~46, calculations 20--22]{ib:second-picard}.
For the factored question we can measure exactly what
codimension one decides.

\Needspace{6\baselineskip}
\begin{proposition}[The local obstruction]\label{ib:local-log}
Let \(R\) be a normal local domain essentially of finite
type over \(k\) with fraction field \(K\). For \(f\in K^\times\)
the form \(df/f\) is regular at every height-one point
if and only if \(\operatorname{div}(f)=pD\) for a Weil
divisor \(D\). The assignment \(f\mapsto[D]\) gives
\[
 \frac{\{f\in K^\times : df/f\text{ is regular in codimension one}\}}
      {R^\times K^{\times p}}
          \ \simeq\ \operatorname{Cl}(R)[p].
\]
In particular, if \(df/f\) is the image of an ordinary
Kähler differential, the same class tests whether
\(f=g^p u\) with \(u\) a unit of \(R\).
\end{proposition}

\begin{proof}
At a height-one point write \(f=\pi^m v\) with \(\pi\)
a uniformizer and \(v\) a unit. The local ring is
essentially smooth over the perfect field. Modulo
\(\pi\), \(d\pi\) is nonzero. Indeed the conormal
sequence ends in the differentials of the residue field,
whose dimension is one less than the generic rank.
Consequently \(m\,d\pi/\pi+dv/v\) is regular exactly
when \(p\mid m\). This proves the equivalence.
Each class killed by \(p\) is obtained by choosing
an equation for the principal multiple. Finally if
\(D=\operatorname{div}(g)\), both \(f/g^p\) and its
inverse belong to all the height-one localizations.
Normality makes their intersection \(R\). This proves
the kernel assertion.
\end{proof}

For the global question let \(X\) be normal integral and
proper over \(k\), and \(U\) its smooth locus. Regularity
of a rational one-form in codimension one means that
it is a section of the reflexive hull
\((\Omega^1_{X/k})^{\vee\vee}\), equivalently a form on
\(U\). Indeed on a normal affine open the double dual of
a finite module consists of those generic vectors pairing
integrally with every functional. This can be tested at
height one, where the differentials are free.

\Needspace{6\baselineskip}
\begin{corollary}[The two groups of classes]\label{ib:global-log}
There is a commutative diagram of abelian groups
\[
\begin{array}{ccc}
 \Pic(X)[p] &\lhook\joinrel\longrightarrow&
                 \operatorname{Cl}(X)[p]\\
 \big\downarrow && \big\downarrow\\
 H^0(X,Z\Omega^1_{X/k})&
    \longrightarrow&
 H^0(U,Z\Omega^1_{U/k}) .
\end{array}
\]
Here \(Z\Omega^1\) denotes the kernel of \(d\) into
ordinary two-forms. The left arrow is injective.
The right arrow identifies its source with the subgroup
fixed by absolute Cartier in the lower right group.
Within that subgroup the image from the top left consists
of the forms for which all the local classes of
Proposition~\ref{ib:local-log} vanish.
\end{corollary}

\begin{proof}
For a Weil divisor \(D\) with \(pD=\operatorname{div}(f)\)
use \(df/f\). A new choice of \(f\) changes it by the
logarithmic derivative of a global unit, hence by zero.
Changing \(D\) by a principal divisor multiplies \(f\)
by a \(p\)-th power up to a global unit. The field criterion
and the valuation calculation give the stated image.
They give injectivity too, since \(df=0\) implies \(f=g^p\)
and Weil divisors have no torsion before passage to classes.

Vanishing of the local classes says that \(D\) is Cartier.
If \(h_i\) are local equations, the frames \(1/h_i\)
of \(\OO_X(D)\) have \(p\)-th powers sent to \(f/h_i^p\)
under the trivialization by \(f\). The logarithms of
these units agree on overlaps and restrict to \(df/f\).
This gives exactly \eqref{ib:picard-units} followed by
logarithmic differentiation.
\end{proof}

For smooth \(X\) this recovers the fixed-form description
\cite[Definition~5.5(iii), pp.~121--122]{ib:oda69},
\cite[Chapter~3, \emph{Global logarithms and Picard
torsion}]{ib:height-IIA}. The argument with global units
allows a finite extension of constants and works on each
component. In general we impose the Cartier condition on
the smooth locus. Oda \cite[p.~125]{ib:oda69} explains
the difficulty of using rational Cartier as an operation
on all regular forms at a normal singularity. Moreover
the bottom arrow can lose torsion. We next show that
the distinction between the top groups persists even
for forms in the image of the bottom arrow.

\subsection{A closed ordinary form at a singularity}

Samuel studies class groups of inseparable surfaces
by logarithmic derivatives
\cite[Chapter~III, Theorem~2.1 and \S4(b), pp.~50--51,
54--55]{ib:samuel64}. On a surface \(z^p=H(x,y)\) the
relation in ordinary one-forms is \(dH=0\). To arrange
\(df/f\) regular, try \(H=f+g\) with \(dg\) divisible
by \(f\). One must keep \(f\) from becoming a \(p\)-th
power times a unit. The singular plane branch \(x^4=y^3\)
offers a way to do this. In its parametrization
\(x=t^3,y=t^4\) there is no monomial of order five.
A seventh root of \(t^{35}\) will contribute an independent
linear term on the surface.

\Needspace{7\baselineskip}
\begin{example}[A class of order seven]\label{ib:seven-log}
Let \(k\) be algebraically closed of characteristic seven.
Put
\[
 \begin{gathered}
 f=x^4-y^3,\qquad g=4x^5y^2(x^4+y^3),\qquad H=f+g,\\
 R=\bigl(k[x,y,z]/(z^7-H)\bigr)_{(x,y,z)},\qquad
 \mathfrak m=(x,y,z)R .
 \end{gathered}
\]
Then \(R\) is normal, \(\Omega^1_{R/k}\) is torsion-free
and the rational form \(df/f\) is represented by the
closed ordinary one-form
\begin{equation}\label{ib:form-seven}
            \omega=-x^4y^2\,dx-x^5y\,dy .
\end{equation}
The class of \(\operatorname{div}(f)/7\) is nonzero
even on completion.
\end{example}

\begin{proof}
The two terms of \(g\) have weight 35 with weights
\(3,4\) on \(x,y\). In the derivative the coefficients
\(36,20\) reduce to \(1,-1\), and \(8,20\) do likewise.
Thus
\[
 dg=f(x^4y^2\,dx+x^5y\,dy),\qquad
 H_x=x^3(4+xfy^2),\quad H_y=-3y^2+fx^5y .
\]
In particular \(H\) is not a seventh power in \(k(x,y)\),
so the hypersurface is integral. Locally the Jacobian
ideal is \((x^3,y^2)\), since the coefficient of \(x^3\)
is a unit and \(H_y\) modulo \(x^3\) is a unit times \(y^2\).
The singularity is isolated. The hypersurface is
Cohen--Macaulay, hence normal by Serre's criterion.

The only relation on \(dx,dy,dz\) is given by the row
\((H_x,H_y,0)\). A fraction multiplying this row into
\(R^3\) belongs to every height-one localization, hence
to \(R\). This proves torsion-freeness. Since \(dH=0\),
we have \(df=f\omega\). Even in \(\Omega^2_{R/k}\)
one has
\[
 d\omega=-3x^4y\,dx\wedge dy=0 ,
\]
because \(H_x\,dx\wedge dy=0\). The form is nonzero
generically, as
\(x^4y^2 H_y-x^5yH_x=-4x^4y f\).

Suppose \(f=u h^7\) with \(u\in R^\times\). Integrality
puts \(h\) in \(R\). The arc below sends \(f\) to zero
and \(g\) to \(8t^{35}=t^{35}\), so it respects the
surface equation.
\[
 \begin{array}{c|ccc|c}
       &x&y&z&\mathfrak m^2\\ \hline
   R\longrightarrow k[[t]] &t^3&t^4&t^5&\subseteq(t^6)\\
   \mathfrak m/\mathfrak m^2\longrightarrow (t^3)/(t^6)
        &t^3&t^4&t^5&0
 \end{array}
\]
The three lowest orders are distinct, so the lower
map is injective. Since \(h\) vanishes along
the arc, \(h\in\mathfrak m^2\) and \(f\in\mathfrak m^{14}\).
But the lowest homogeneous part of the one defining
relation gives
\(\operatorname{gr}_{\mathfrak m}R=k[x,y,z]/(y^3)\).
Indeed the initial form of every multiple is the product
of the initial forms in the ambient regular ring.
Now \(f=z^7-g\) with \(g\in\mathfrak m^{10}\), and
\(z^7\) survives in the graded ring. Thus the order is
exactly seven.

The same argument works in the completion. Its normality
also follows from the hypersurface and the same two
partials, or from excellence of \(R\). The divisor
identity \(7D=\operatorname{div}(f)\) pulls back as a
Weil divisor identity under completion, which is flat
with geometrically regular fibres. If the class became
principal, the same forbidden factorization would result.
\end{proof}

\paragraph{Comparison with the derivation on the covering plane.}
The criterion of Samuel can be seen directly here.
In \(A=k[a,b]_{(a,b)}\) put \(r=a^4-b^3\). Embed \(R\)
by \(x=a^7,y=b^7,z=H(a,b)\), so \(f=r^7\).
The derivation
\[
      \Delta=H_b\partial_a-H_a\partial_b
\]
kills \(R\). Its field of constants is \(\operatorname{Frac} R\):
the field \(k(a,b)\) has degree \(49\) over \(k(a^7,b^7)\),
and adjoining \(H(a,b)\) accounts for a factor seven.
The derivation is nonzero and \(A\) is integral over \(R\),
so \(A^\Delta=R\) by normality. Here every denominator
of a local function on the plane has seventh power a
unit in \(R\). Since the ideal of values generates
\((a^3,b^2)\), Samuel's height-one hypothesis holds.
The pullback of \(\operatorname{div}(f)/7\) is
\(\operatorname{div}(r)\), and its logarithmic derivative
on the cover is
\[
                 \Delta r/r=4a^4b\,r\in(a^3,b^2).
\]
Indeed this follows by evaluating \(dr/r\) with
\(dH(\Delta)=0\) as in \eqref{ib:form-seven}.
If this were \(\Delta v/v\) for a unit \(v\) of \(A\),
then \(r/v\) would be in \(R\) and \(v^7\) a unit there.
This would contradict Example~\ref{ib:seven-log}.

Samuel's Lemma~5.1 \cite[pp.~56--57]{ib:samuel64}
gives the unit conclusion under its two-generator and
radical hypotheses in characteristic two. In Yuan's
polynomial example in that characteristic
\cite[Example~3.1, p.~50]{ib:yuan68}, the derivation sends
\(a\) to \(1\) and \(b\) to \(b^2\). The logarithmic
derivative of \(b\) is \(b\), impossible for a global
unit of the polynomial ring. Locally it is always possible:
on \(D(1+ab)\) use \(1+ab\), and on \(D(b)\) use \(b\).
In Example~\ref{ib:seven-log} the obstruction remains at
the closed point itself.

\subsection{Keeping the singularity on a projective surface}

To return to proper \(X\) on scan~20 one could close up
the divisor in Example~\ref{ib:seven-log}. Its seventh
multiple will be Cartier after the other singularities
are resolved, but it need no longer be principal. We
therefore need a seventh root of a line bundle after a
cover that leaves the completed local ring unchanged.

Bloch and Gieseker \cite[Lemma~2.1, pp.~114--115]{ib:bg71}
take roots on a smooth projective variety by first using
coordinate powers prime to the characteristic and then
Frobenius. Binda, Rülling and Saito
\cite[Lemma~4.1, pp.~29--30]{ib:brs22} use the transverse
coordinate construction over the smooth locus for an
integral quasi-projective scheme in the prime-to-characteristic
case. We need divisibility in the Picard group. Equality
of chosen divisors would be a different requirement.
Frobenius itself would lose our obstruction, since it
multiplies a Weil divisor by \(p\) at the regular
codimension-one points.

\Needspace{6\baselineskip}
\begin{lemma}[A root cover étale over prescribed points]
\label{ib:root-cover}
Let \(X\) be a normal integral projective surface over an
algebraically closed field, \(\Sigma\) a finite set of
closed points containing the singular locus, \(L\) an
invertible sheaf and \(m>0\). There is a finite surjection
\(\pi:Y\to X\) from a normal integral projective surface
with the following properties.
\begin{enumerate}
\item The map is étale over \(\Sigma\), and
      \(Y\setminus\pi^{-1}\Sigma\) is smooth over the field.
\item \(\pi^*L\simeq M^{\otimes m}\) for an invertible
      sheaf \(M\) on \(Y\).
\end{enumerate}
\end{lemma}

\begin{proof}
Embed \(X\) by \(L\otimes A^{\otimes m}\) in \(\mathbf P^N\),
with \(A\) sufficiently ample and \(N\geq3\). Take the
inverse image under a general endomorphism \(\phi\)
given by \(N+1\) forms of degree \(m\). Base-point-free
tuples form a nonempty open in the affine parameter space,
since coordinate powers give one tuple. Every such morphism
is finite and onto. Indeed the pullback of a hyperplane
is ample, so no fibre contains a curve, and the map is
proper.

Here we use all the forms of degree \(m\), including
\(Y_iY_0^{m-1}\), \(1\leq i\leq N\). Together with \(Y_0^m\)
these prescribe arbitrary first jets of each form at
\([1:0:\cdots:0]\), hence after a change of coordinates
at any fixed \(y\). On a target chart one may prescribe
the value of the map and its derivative independently
by fixing the jet of the denominator to \(1\). With
any invertible denominator jet, taking ratios gives
the same number of conditions.

At a prescribed \(y\) the bad possibilities thus have
the following codimensions in the parameter space.
\[
 \begin{array}{c|c|c}
  \text{condition on }\phi(y)&
  \text{cost of the value}&
  \text{additional cost of deficient rank}\\ \hline
  \phi(y)\in X\setminus\Sigma &N-2&3\ \text{in the normal space}\\
  \phi(y)\in\Sigma &N&1\ \text{in the tangent space}
 \end{array}
\]
Indeed a map from a space of dimension \(N\) to one of
dimension \(c>0\) fails to be onto in codimension
\(N-c+1\). Its image then lies in a hyperplane, which
costs \(N\) equations with \(c-1\) parameters, and the
hyperplane is unique at rank \(c-1\).
In both rows the sum is \(N+1\). Allowing \(y\) to vary
adds just \(N\) parameters. The closures of the two bad
images are therefore proper. A tuple outside them exists
also when the characteristic divides \(m\).

It follows that \(\phi^{-1}X\) is smooth of dimension
two over the open part, by the independent differentials
of its local equations. At points over \(\Sigma\) the
ambient map is étale, so its base change to \(X\) is
étale there. In particular the entire inverse image is
normal and of pure dimension two. Its components are
disjoint and each maps onto \(X\) by finiteness and
dimension. Take one for \(Y\). The restriction of
\(\OO_{\mathbf P^N}(1)\) from the source, tensored with
\(\pi^*A^{-1}\), gives \(M\).
\end{proof}

\Needspace{7\baselineskip}
\begin{theorem}[A projective surface with a closed logarithm]
\label{ib:projective-log}
Over an algebraically closed field \(k\) of characteristic
seven there is a normal integral projective surface \(Y\)
with torsion-free \(\Omega^1_{Y/k}\) and a global closed
ordinary one-form \(\theta\) such that
\[
  C(\theta|_{Y_{\rm sm}})=\theta|_{Y_{\rm sm}},\qquad
  \theta\notin \operatorname{im}
    \bigl(\Pic(Y)[7]\longrightarrow H^0(Y,Z\Omega^1_{Y/k})\bigr).
\]
In fact the rational function giving this logarithm
cannot be written as a unit times a seventh power at
a singular point, even étale locally.
\end{theorem}

\begin{proof}
Normalize a projective closure of the affine hypersurface
in Example~\ref{ib:seven-log}. Normalization is finite
and preserves the local ring \(R\) at the origin \(o\).
A normal surface of finite type over \(k\) has only
finitely many singular points. Resolve all except \(o\)
by the surface theorem of Lipman
\cite[Tag 0BGP, proof of (4) implying (3)]{picard:Stacks}.
More explicitly, apply the construction on the complement
of \(o\). The local rings at its singular points are excellent
and normal, hence have normal completions. The finite
sequences of normalized point blowups there extend to
the surface since the successive centres are closed points
over that finite set. Normalization after each blowup
is finite and leaves the normal open around \(o\)
unchanged. Thus the resulting surface \(X\) is still
projective, with local ring \(R\) at \(o\) and smooth
elsewhere.

Close the prime divisors of
\(\operatorname{div}_R(f)/7\) with their coefficients
in \(X\), obtaining a Weil divisor \(D\). Near \(o\)
we have \(7D=\operatorname{div}(f)\), since one can
remove the other components of the difference. Elsewhere
\(D\) is Cartier by regularity. In particular \(7D\)
is Cartier on \(X\). Apply Lemma~\ref{ib:root-cover}
with \(m=7\), \(\Sigma=\{o\}\) and \(L=\OO_X(7D)\).

Pull back \(D\) over \(X\setminus\{o\}\) and take the
closure \(D_Y\) on \(Y\). The fibre over \(o\) has
codimension two, so equality on its complement gives
\(7D_Y=\pi^*(7D)\) as Weil divisors. Choose a Cartier
divisor \(E\) with \(\OO_Y(E)\simeq M\). By the isomorphism
of invertible sheaves there is a rational function \(q\)
with
\[
                  \operatorname{div}(q)=7(D_Y-E).
\]
Off the fibre \(dq/q\) is locally the logarithmic
differential of a unit, since \(D_Y-E\) is Cartier there.
At any point over \(o\), with \(h\) a local equation of
\(E\), the divisor identity gives
\[
     q=(\pi^*f)\,u/h^7,\qquad
     dq/q=\pi^*\omega+du/u
\]
for a unit \(u\). Here normality again turns equality
of divisors into equality up to a unit. The expression
on the right is a closed ordinary differential, including
at the points of the fibre. The module of one-forms is
torsion-free there by étale pullback of the module in
Example~\ref{ib:seven-log}, and locally free elsewhere.
The local expressions therefore agree wherever both are
defined, and give the required \(\theta\).

On the smooth locus Cartier fixes this form. At a point
over \(o\), an expression \(q=v w^7\) with \(v\) a unit
would give the forbidden factorization of \(f\) after
completion. Indeed the local étale map induces an
isomorphism on completions since the residue fields
are \(k\). The argument persists on any étale neighbourhood
at that point. Corollary~\ref{ib:global-log} now excludes
\(\theta\) from the image of the Picard group.
\end{proof}

Thus imposing ordinary regularity and ordinary closedness
still leaves a local divisor-class obstruction. This
answers the factorization question on scan~21 with Cartier
understood on the function field, precisely where the
manuscript invokes the birational converse.

\section{The extension by the kernel of Verschiebung}
\label{ib:extension-v}

Suppose that an algebraically trivial line bundle has been
given on an abelian scheme in characteristic \(p\). Locally
for the fppf topology on the base one can write it as the
pullback of a line bundle by relative Frobenius. The latter
line is taken algebraically trivial. Such an antecedent
may be chosen in several ways. Each choice gives the
first line a connection, and the difference of the connections
is an invariant one-form. Which forms occur?

On scans 210--211 of cote~93 Grothendieck answers this by
two successive universal properties \cite{ib:montpellier93}.
The ambiguity of the Frobenius antecedent is a finite group
\(K\). First comes an extension by \(K\), universal for
certain affine kernels. Then the map from \(K\) to one-forms
gives the universal vector extension. The first assertion
carries a qualification about perfect fields. We shall work
over any scheme of characteristic \(p\). The calculation also
gives equations for the formal completion on scan~213.

\subsection{Two ways of lifting an isogeny}

Write \(B\) for an abelian scheme of relative dimension \(g\)
over an \(\mathbf F_p\)-scheme \(S\), working on open and
closed pieces if the dimension varies. Write \(B'\) for the
Frobenius twist, \(F_B\) for relative Frobenius and
\[
             D=\ker F_B,\qquad K=\ker(V_B:B'\to B).
\]
Thus \(K\) is the group denoted by \(\alpha_B\) on scan~211.
It can be étale. Use commutative groups and extensions of
abelian sheaves on the big fppf site. Homomorphisms are over
\(S\). All constructions below can be made anew after any
base change.

Both isogenies are finite locally free covers. Indeed
\(F_B\) has rank \(p^g\) by smooth coordinates and
\(V_B F_B=[p]_B\) has rank \(p^{2g}\) by the multiplication
theorem. On each geometric fibre the degree follows by
pulling an ample symmetric line back to its \(p^2\)-th
power. The map is finite flat there. Over \(S\) use
properness and quasi-finiteness for finiteness and the
fibrewise criterion for flatness, since both schemes
are smooth over \(S\)
\cite[Lemmas 39.9.8 and 37.16.4]{picard:Stacks}. Flatness of \(V_B\) descends on
its source by \(F_B\). It is proper with finite geometric
fibres, since \(B'\) is proper, \(B\) separated and
\(F_B\) surjective. Thus it is finite, and finite locally
free since it is flat and of finite presentation. Its rank
is \(p^g\). The two products \eqref{ib:versch-products}
now give exact sequences
\begin{equation}\label{ib:two-covers}
\begin{aligned}
 0&\longrightarrow D\longrightarrow B[p]
       \xrightarrow{F_B} K\longrightarrow0,\\
 0&\longrightarrow K\longrightarrow B'[p]
       \xrightarrow{V_B} D\longrightarrow0 .
\end{aligned}
\end{equation}
For instance any local lift of a point of \(D\) along \(V_B\)
is killed by \(F_B V_B\). Compare the argument by cancellation
for abelian varieties in Chai and Oort
\cite[paragraph \emph{Verschiebung}]{ib:chai-oort07}.
For naturality on a flat group we use the construction in
Section~\ref{ib:verschiebung}.

\Needspace{7\baselineskip}
\begin{theorem}[The two universal extensions]\label{ib:v-lift}
Let \(H\) be an affine commutative group scheme over \(S\)
killed by \(p\). Pushout of the multiplication sequence gives
an isomorphism
\[
  \Hom(B[p],H)\ \xrightarrow{\ \sim\ }\ \Ext^1(B,H).
\]
Pushout of
\begin{equation}\label{ib:v-extension}
  0\longrightarrow K\longrightarrow B'
             \xrightarrow{V_B}B\longrightarrow0
\end{equation}
gives the subgroup corresponding to maps zero on \(D\).
These are precisely the extensions which split after pullback
by \(V_B\).

If \(H\) is flat with \(V_H=0\), it is killed by \(p\)
and this subgroup is the whole group. Moreover \(K\)
itself is flat with \(V_K=0\). Thus every extension in
this case receives a unique map from \eqref{ib:v-extension}
over \(B\), with the map on kernels allowed to vary.
\end{theorem}

\begin{proof}
The argument with multiplication is the one behind the
pushout of Mazur and Messing
\cite[I, (2.6.3)--(2.6.5), pp.~22--23]{ib:mm74}.
For an extension
\(0\to H\to E\xrightarrow{q}B\to0\) the map \([p]_E\)
kills \(H\). Hence it descends to \(u:B\to E\) with
\(qu=[p]_B\). Equivalently, lift a section of \(B\)
locally and multiply its lift by \(p\). The answer is
independent of the lift. The restriction
\(a=u|_{B[p]}\) has values in \(H\), and
\[
  (B\oplus H)/\{(x,-a(x)):x\in B[p]\}
       \longrightarrow E,\qquad [b,h]\longmapsto u(b)+h
\]
is an isomorphism. It is the identity on kernel and quotient.
Conversely the tautological lift in this pushout restricts to
\(a\). Indeed any two lifts of \([p]_B\) differ by a map
\(B\to H\), which is zero. Every morphism to an affine
\(S\)-scheme factors through \(S\) since
\(\OO_S\simeq(f_B)_*\OO_B\) for the structure map \(f_B\),
and a homomorphism sends the unit to the unit.
Addition of the restrictions corresponds to the Baer sum,
by lifting first into the fibre product and then adding
the two kernels.

The identical pushout argument with \(V_B\) works precisely
when there is a lift \(v:B'\to E\) of \(V_B\), equivalently
a splitting over \(B'\). Again \(v\) is unique. Then
\(u=vF_B\), and conversely \(u\) factors through \(F_B\)
if and only if \(a\) kills \(D\). The first sequence of
\eqref{ib:two-covers} gives the required map \(K\to H\).

For flat \(H\) with \(V_H=0\), one has \([p]_H=V_HF_H=0\).
Naturality applied to \(a:B[p]\to H\) and the second
sequence of \eqref{ib:two-covers} give
\[
               a V_{B[p]}=V_H a'=0,\qquad
               V_{B[p]}(B'[p])=D
\]
as sheaves. For the inclusion \(i:K\to B'\), one has
\(iV_K=V_{B'}i'=(V_B)'i'=0\). This proves the last
assertions.
\end{proof}

There is a second proof of the lifting step. In the case
of a perfect field and groups of finite type this is the
argument of \cite[no.~707]{ib:93-extensions} and
\cite[cote 93, proof 14]{ib:93-study}.
For flat affine \(H\) the \(H\)-torsor \(E\) over \(B\)
is representable and flat over \(B\) by fppf descent of
affine schemes and of flatness. Hence \(V_E\) is defined.
If \(V_H=0\) it kills \(H'\) and descends directly to
\(v:B'\to E\). This explains why the assertion on scan~211
can be made relatively. The proof using \(B[p]\) separates
out exactly the part which needs a Verschiebung on \(H\).

For \(g>0\), take \(H=B[p]\) and the multiplication sequence
itself. Its class corresponds to the identity, which does
not kill \(D\) of rank \(p^g\). Thus an extension by a group
killed by \(p\) need not split over \(B'\). Even a test of
the map on all geometric points of \(D\) would miss this
example, since \(D\) has just the identity on such points.

Here is a different issue with a nonflat kernel. Over
\(S=\Spec k[t]\), with \(k\) a field of characteristic
\(p\), take the subgroup \(H\subset\mathbf G_a\) with
equation \(tx=0\) and a constant abelian scheme of positive
dimension. Every map \(B[p]\to H\) is zero, since
multiplication by \(t\) is injective on the finite locally
free coordinate algebra of \(B[p]\). Hence all these
extensions split. On the fibre \(t=0\) the kernel is
\(\mathbf G_a\) and the extension group has dimension \(g\),
as we shall see. The theorem on each base does not say that
global extension classes on the fibre lift to the original
base.

\subsection{Which group has the vector envelope?}

Put \(A=B^\vee\), \(L=\Lie(A/S)\) and \(\omega_A=L^\vee\).
As in Section~\ref{ib:height-dictionary}, write \(W(M)\)
for the additive sheaf \(T\mapsto\Gamma(T,M_T)\) of a
quasi-coherent module \(M\) on \(S\). For \(M\) finite
locally free this is \(\Spec_S\operatorname{Sym}(M^\vee)\).
The covariant convention matters in reading the last lines
of the remark on scan~211
\cite{ib:93-notes,ib:93-extensions}.

\Needspace{7\baselineskip}
\begin{theorem}[The vector envelope of the kernel]\label{ib:v-envelope}
There is a canonical closed immersion
\(j:K\to W(\omega_A)\). Pushout of \eqref{ib:v-extension}
by \(j\) gives the universal vector extension
\[
  0\longrightarrow W(\omega_A)\longrightarrow E(B)
             \longrightarrow B\longrightarrow0 .
\]
More precisely, restriction along \(j\) of linear maps
and pushout of \eqref{ib:v-extension} give isomorphisms
\begin{equation}\label{ib:v-linear}
  \Hom_{\OO_S}(\omega_A,M)
  \ \xrightarrow{\ \sim\ }\ \Hom(K,W(M))
  \ \xrightarrow{\ \sim\ }\ \Ext^1(B,W(M))
\end{equation}
for every quasi-coherent \(M\). The construction of
\(j\) and of \(E(B)\) commutes with arbitrary base change.
\end{theorem}

\begin{proof}
We apply the vector hull calculation of Mazur and Messing
\cite[I, Proposition~1.4, pp.~5--6]{ib:mm74}
as in \cite[no.~708]{ib:93-extensions}.
First we fix the duality and the sign. We have
\begin{equation}\label{ib:v-character}
 B[p]=A[p]^D,\qquad K=(\ker F_A)^D .
\end{equation}
Here a superscript \(D\) denotes Cartier duality.
Indeed \([p]_A^*\) on \(B\) is multiplication by \(p\),
and \(F_A^*\) on \(B'\) is \(V_B\). For the second
assertion one can cancel \(F_B\) in the identity
\(F_A^* F_B=[p]_B\) for the Picard sheaf proved before
Theorem~\ref{ib:pic-v}. Thus no representability assertion
about the other components is needed. Interchanging
\(A\) and \(B\) gives \(V_A^*=F_B\) by biduality.
Taking the product gives the assertion about \([p]_A^*\).

For either cover, a line downstairs trivialized upstairs
has descent datum a character of the kernel
\cite[Theorem~1.1 and Corollary~1.3, pp.~67--70]{ib:oda69}.
In the common fibre we use the convention
\begin{equation}\label{ib:v-frame}
           e(a+h)=e(a)\chi(h)
\end{equation}
for a frame upstairs and an element \(h\) of the kernel.
The ratio is independent of \(a\), since all functions on
the covering abelian scheme come from the base, even after
base change to the kernel. The cocycle law is the character
law. Changing the frame by a base unit has no effect.
Conversely a character supplies the descent of the trivial
line. Its \(p\)-th power is trivial. On geometric fibres
the Néron--Severi group of an abelian variety has no
torsion. Indeed the class maps injectively to homomorphisms
to the dual by sending a line to its translation differences
\cite[7.21--7.23]{picard:AbelianVarieties}, and there is no
nonzero homomorphism to a finite subgroup of the dual.
Thus the descended line belongs to the dual abelian scheme,
as can be tested on geometric fibres. This proves
\eqref{ib:v-character} over \(S\). See also
Lemma~\ref{ib:trivial-character} for the descent with
a general torsor.

The arrow \(F_B:B[p]\to K\) is restriction of characters
to \(\ker F_A\). Indeed it pulls back lines by \(V_A\)
and a frame after \([p]_A=V_A F_A\) then serves as the
frame after \(F_A\). For any finite locally free commutative
group \(J\), the same calculation with augmentation ideals
as in \eqref{ib:restricted-quotient} yields
\[
      \Hom(J^D,W(M))=\Hom_{\OO_S}(\omega_J,M).
\]
In fact locally a section of \(W(M)\) over \(J^D\)
is an \(\OO_S\)-linear map \(b:\OO(J)\to M\), by finite
duality. Primitivity says \(b(xy)=\epsilon(x)b(y)+
\epsilon(y)b(x)\), with \(\epsilon\) the augmentation.
This is exactly a map on the augmentation ideal modulo
its square. No flatness of \(M\) is used. Now
\[
       \omega_A\ \xrightarrow{\ \sim\ }\ \omega_{A[p]}
               \ \xrightarrow{\ \sim\ }\ \omega_{\ker F_A},
\]
since both defining maps \([p]_A,F_A\) have zero
differential. Consequently precomposition with \(F_B\)
identifies the maps from \(K\) and those from \(B[p]\)
to \(W(M)\).

For this possibly unrepresentable target the first proof
of Theorem~\ref{ib:v-lift} still works. Multiplication by
\(p\) vanishes on \(W(M)\) and a homomorphism from \(B\)
or \(B'\) to \(W(M)\) is zero. To see the latter, make
the split square-zero base change with algebra
\(\OO_S\oplus M\). In the universal equality of functions
for \(B\), taking the square-zero summands gives
\((f_B)_* f_B^*M=M\)
\cite[I, 1.9--1.11, pp.~8--12]{ib:mm74}.
The same argument applies to \(B'\).
This proves \eqref{ib:v-linear} with \(j\) the map
corresponding to \(1_{\omega_A}\). Its construction is
compatible with base change. The pushout is represented
by a scheme by affine descent, as a torsor over \(B\)
under the vector group \(W(\omega_A)\), and commutes
with base change by its quotient description.

Finally put \(J=\ker F_A\). The map on functions of \(j\)
takes \(v\in L\) to the functional \(x\mapsto v(x)\)
on \(\OO(J)\), where \(v\) is a derivation at the unit.
By Theorem~\ref{ib:cotangent-height} these functionals
generate the restricted enveloping algebra
\begin{equation}\label{ib:v-equations}
  \OO(K)=\OO(J)^\vee
    =\operatorname{Sym} L/(v^p-v^{[p]}:v\in L).
\end{equation}
Here the bracket vanishes since \(A\) is commutative.
This proves closed immersion.
\end{proof}

For the general universal vector extension see
\cite[I, Proposition~1.10 and Lemma~1.11, pp.~10--12]{ib:mm74}.
For comparison with Fonseca and Matthes we use the published
formula \cite[\S2.2, (2.1), pp.~119--120]{ib:fm24}.
Their \(\mathbb V(N)=\Spec_S\operatorname{Sym}N\)
is \(W(N^\vee)\) for finite locally free \(N\).
With \(B\) in place of their abelian scheme one has
\(R^1(f_B)_*\OO_B=\Lie A\) by the square-zero sequence
of units. Their arrow out of
\(\Hom_{\OO_S}(N,R^1(f_B)_*\OO_B)\) thus has exactly the
direction of \eqref{ib:v-linear} with \(M=N^\vee\).
For a general quasi-coherent \(M\) we use the section
functor \(W(M)\) throughout. The finite-torsion description
above makes the intermediate quotient by \(D\) explicit in
the construction by multiplication in
\cite[I, (2.6.3)]{ib:mm74}.

Over an algebraically closed field, for an ordinary elliptic
curve one has \(K=\mathbf Z/p\) and \(\ker F_A=\mu_p\)
\cite[Corollary~1.3(ii)]{ib:oda69}. Choose a generator
of \(K\) and the coordinate on its envelope in which this
generator maps to one. The envelope of \(\mu_p\) would
give zero, since its dual is étale. On the other hand
the two maps \(x\mapsto x\) and \(x\mapsto x^p\) on the
envelope of \(K\) agree on \(K\). Thus the group which
maps to the vector group and the linearity of the subsequent
maps are both essential to the statement on scan~211.

\subsection{The connection attached to a lift}

For \(f:X\to S\) smooth write \(P^c,P^{ci},P^{cip}\)
as in cote~93, scans 206--210
\cite{ib:montpellier93,ib:93-notes}.
These are the fppf sheaves associated to isomorphism classes
of lines with relative connection, with integrable relative
connection, and with integrable relative connection of zero
\(p\)-curvature, respectively. All forms on a test scheme
\(T\) are relative forms on \(X_T/T\).

Here are the first two obstructions in (1.1) and (2.1)
of those pages. In frames \(e_j=e_i g_{ij}\), a connection
has forms \(\eta_i\) with
\[
            \eta_j-\eta_i=d\log g_{ij}.
\]
Thus the obstruction lies in \(H^1(X_T,\Omega^1)\).
When it vanishes, \(d\eta_i\) glue to a closed two-form.
Changing the connection by a global one-form adds its
differential to the curvature. Consequently the remaining
obstruction lies in \(H^0(X_T,Z^2)/d H^0(X_T,\Omega^1)\),
where \(Z^i\) denotes closed forms. Equivalently
\((d\log g_{ij},0)\) must be a coboundary in degree two
of the complex starting with \(\Omega^1\) in degree one.
After making \(T\) affine this can be calculated on
affine covers with affine intersections for the separated
schemes below. See
\cite[calculations 18--19]{ib:93-first} and
\cite[claims 1046 and 1048--1050]{ib:93-study}.
For the sheaves, the tests for vanishing are made locally
on \(T\). The image of global units under \(d\log\) in
(1.1) is zero when \(f_*\OO_X=\OO_S\) universally.
If the sheaf of first obstructions is a vector group,
a homomorphism from an abelian scheme to it is zero by
the equality of functions used in Theorem~\ref{ib:v-lift}.
If in addition all global one-forms are closed universally,
curvature then descends from the extension to the abelian
scheme. It too vanishes when its target is represented by
an affine scheme. This is the argument of scan~208 and
\cite[claims 1047 and 1050]{ib:93-study}.

Suppose now that \(X=A\). The superscript \(0\) on
\(P^c,P^{ci}\) will mean inverse image of
\(B=\Pic^0_{A/S}\). One can rigidify at zero here.
Twisting by the inverse of the line at zero, pulled up
from the base with its relative connection, gives this
rigidification. An automorphism preserving it is trivial
by the equality of functions.

\Needspace{7\baselineskip}
\begin{proposition}[The character and the connection]\label{ib:v-connection}
On \(A\) the extension \(E(B)\) of Theorem~\ref{ib:v-envelope}
identifies with \(P^{c,0}=P^{ci,0}\). Under this
identification the inclusion of \(B'\) into \(E(B)\)
sends a line \(N\) on \(A'\) in the dual abelian scheme
to \(F_A^*N\) with its canonical connection. On \(K\)
this connection, in the frame of \eqref{ib:v-frame}, is
\[
                      d+d\log\chi|_1 ,
\]
where the differential at the identity of \(\ker F_A\)
is extended by translation to an invariant form on \(A\).
\end{proposition}

\begin{proof}
The pullbacks of local frames of \(N\) are horizontal.
This is well defined since relative differentiation on
\(A\) kills all the transition functions pulled back by
\(F_A\). The connection has zero curvature and zero
\(p\)-curvature in these frames. Its underlying class
is \(V_B(N)\), so we obtain every section of \(B\)
locally. Any other connection differs by a global relative
one-form. Every such form on \(A_T\) is invariant,
because translation trivializes the cotangent bundle by
invariant forms and the coefficients come from \(T\).
The form is closed, by the zero bracket of invariant
derivations. In particular every connection in \(P^{c,0}\)
is integrable, and the kernel over the trivial line is
\(W(\omega_A)\).

To compute the map on kernels let \(N\) represent a section
of \(K\). Work locally to choose a frame \(e\) upstairs.
For \(v\in L\) the infinitesimal translation
\(h=\epsilon v\), \(\epsilon^2=0\), belongs to \(\ker F_A\).
A horizontal frame coming from downstairs is unchanged
between \(a\) and \(a+h\). By \eqref{ib:v-frame} the ratio
of \(e\) to this frame changes by
\(1+\epsilon\, d\chi_1(v)\). This gives the asserted
connection form, including its sign. Using an isomorphism
to the trivial line in place of its inverse frame reverses
the character convention.

Under finite duality the coefficient of \(\epsilon\)
is evaluation of the functional \(v\) on \(\chi\).
Thus the map on kernels is exactly \(j\) in
\eqref{ib:v-equations}. The maps from \(B'\) and
\(W(\omega_A)\) agree on \(K\), and so give a map from
the pushout which is the identity on kernel and quotient.
It is an isomorphism.
\end{proof}

This derives in characteristic \(p\) the realization of
Mazur and Messing \cite[I, Propositions 2.6.7, 3.2.3 and
4.2.1, pp.~24--25, 36--43 and 49--51]{ib:mm74}
directly from the finite group in the remark. In their
argument one passes from rigidified extensions by
\(\mathbf G_m\) to extensions with connection, then to
lines with connection. In particular the tangent space is
\(H^1_{\mathrm{dR}}(A/S)\), with the forms \(\omega_A\)
as submodule \cite[I, 4.1.6--4.1.7, p.~48]{ib:mm74}.
Over a field, writing the transition functions as
\(1+\epsilon b_{ij}\) and the connection forms as
\(\epsilon\eta_i\) gives directly the cocycle
\(\eta_j-\eta_i=db_{ij},\ d\eta_i=0\).
For the restricted power on this sequence and the exchange
of \(A\) and \(B\) on cote~54 see Tome~II.A
\cite[Chapter~4, \emph{The restricted Hodge sequence}]{ib:degree-one-IIA}.

\subsection{The additive equation and the Albanese torsor}

On scan~209 the formula (3.3) is the change of
\(p\)-curvature on adding a closed one-form.
With the convention \(d+\eta\) the change evaluated at \(D\)
is
\begin{equation}\label{ib:v-change}
  \eta(D)^p-\bigl(\eta(D^p)-D^{p-1}(\eta(D))\bigr).
\end{equation}
This follows from Proposition~\ref{ib:cartier-eval}, applied
in local frames, and additivity in the form. It is the
multiplier of \(\nabla_D^p-\nabla_{D^p}\) on the trivial
line with connection \(d+\eta\). The target on scans
208--209 is to be read as \(F_X^*\Omega^1_{X/S}\),
equivalently \(F_{X/S}^*\Omega^1_{X'/S}\)
\cite[5.2, p.~191]{ib:katz70},
\cite[no.~705]{ib:93-extensions}.
An ordinary tensor power of a bundle of rank \(r>1\)
would have rank \(r^p\), whereas these values are determined
by evaluations on \(r\) basis vectors. For the convention
\(d-\eta\) see Tome~II.A \cite[Chapter~12, \emph{The kernel
on scan~210}]{ib:height-IIA}. There the sign of the form
is reversed and the kernel condition is unchanged.

\Needspace{7\baselineskip}
\begin{theorem}[The equation of the zero locus]\label{ib:v-zero}
For an abelian scheme \(A\), the \(p\)-curvature of the
connection gives an exact sequence
\begin{equation}\label{ib:v-psi}
  0\longrightarrow B'\longrightarrow E(B)
    \xrightarrow{\psi} W(\omega_{A'})\longrightarrow0 .
\end{equation}
On the vector subgroup, \(\psi\) is the finite locally free
cover of rank \(p^g\)
\begin{equation}\label{ib:v-q}
 \begin{aligned}
   Q:W(\omega_A)&\longrightarrow W(\omega_{A'}),\\
   Q(\eta)(v')&=\eta(v)^p-\eta(v^{[p]}).
 \end{aligned}
\end{equation}
Here \(v'=v\otimes1\) in the twist of \(L\). The kernel of
\(Q\) is \(j(K)\).
\end{theorem}

\begin{proof}
Take invariant derivations in \eqref{ib:v-change}. The
coefficients of invariant forms on them are constant over
the base in the sense that they come from the base, and
\(v^p=v^{[p]}\) as derivations. This gives
\eqref{ib:v-q}. The right hand side is additive and
\(p\)-linear in \(v\), since the invariant derivations
commute. The resulting form on \(A'\) pulls back as a
section of the pulled back bundle to the curvature tensor
on \(A\). All statements apply on every test scheme.

Choose a local basis \(v_i\) and write
\(v_i^{[p]}=\sum_j c_{ij}v_j\).
On functions \(Q\) is
\[
              y_i\longmapsto x_i^p-\sum_j c_{ij}x_j .
\]
The monomials \(x^a,\ 0\leq a_i<p\), span over the
polynomial ring in the \(y_i\) by reduction of degree.
They are independent, since the leading monomials of
\(y^b x^a\) are the distinct \(x^{pb+a}\), all with
coefficient one. Compare highest degrees first. This
proves finite freeness, including over a nonreduced ring.
The fibre over zero is \eqref{ib:v-equations}.
By Proposition~\ref{ib:v-connection} the other summand
\(B'\) of the pushout has zero \(p\)-curvature. Thus
\(\psi([b',\eta])=Q(\eta)\). A pair in the kernel can
be represented by one with \(\eta=0\), by transferring
the unique element of \(K\) to \(B'\). Since \(j\)
is injective the resulting point of \(B'\) is unique.
This proves exactness.
\end{proof}

For the rest of (3.2), return to a smooth \(X/S\).
Write \(\Pic^{ci}\) for the sheaf image of \(P^{ci}\)
in the Picard sheaf, \(\mathcal Z\) for the sheaf of
global closed one-forms, and \(\mathcal T\) for the
sheaf of global sections of the curvature target
\(F_X^*\Omega^1_{X/S}\) on each test. Write \(K_0\)
for \eqref{ib:v-change} as on scan~209. The last map is
\[
           \Pic^{ci}\longrightarrow
                   \mathcal T/K_0(\mathcal Z).
\]
Choose locally an integrable connection and take its
\(p\)-curvature. Two choices differ by a closed form, so
the classes agree, and the class vanishes exactly when
one can locally subtract a closed form to obtain zero
\(p\)-curvature. The kernel is therefore the image of
\(P^{cip}\), and the kernel on \(P^{cip}\) of forgetting
the connection is \(\ker K_0\) modulo the sheaf image
of logarithmic differentials of global units. This also
proves that \(K_0\) kills these differentials, since
a change of frame preserves \(p\)-curvature. We return
to this last kernel in the diagram for (4.5).

For the comparison (3.7) use Cartier descent. On any
smooth \(X/S\) it identifies
\(P^{cip}_{X/S}\) with \(\Pic_{X'/S}\)
\cite[Theorem~5.1, pp.~190--191]{ib:katz70}.
In local étale coordinates, for a flat connection write
\(\partial_i^\nabla\) for the commuting covariant derivatives.
Zero \(p\)-curvature says that
\((\partial_i^\nabla)^p=0\). For one coordinate \(t\)
the operator
\[
        \sum_{i=0}^{p-1}\frac{(-t)^i}{i!}
                              (\partial_t^\nabla)^i
\]
projects onto the horizontal part for this derivative.
Differentiating cancels successive terms, and the operator
is the identity on the kernel. Every section has a unique
expansion in \(1,t,\ldots,t^{p-1}\) with horizontal
coefficients. To obtain the coefficient of the highest
power apply \((\partial_t^\nabla)^{p-1}/(p-1)!\), subtract
that term and repeat in decreasing degree. The operators
for different coordinates commute. Since these monomials
in all coordinates are a basis over \(\OO_{X'}\), pullback
of the horizontal module recovers the original module
with connection. The horizontal module is a line since
local freeness of rank one descends faithfully flatly. Conversely in a pulled back line
the same monomial computation recovers the line downstairs.
The construction is intrinsic and natural for pullback,
so it gives the asserted identification on sheafifying.

The relative constants in this computation form
\(\Lambda=\OO_S[\OO_X^p]\) inside \(F_{X/S*}\OO_X\),
as in the first description on scan~209. For this
notation take images of functions from the base. The
subsheaf of absolute powers at the end of the page can
be smaller even on a smooth scheme. For example on
\(\Spec k[x,x^{-1}]\) with \(k=\mathbf F_p(a)\) and
\(a\) transcendental the unit \(a\) is a relative
constant but has no \(p\)-th root even in \(k(x)\).
Indeed the \(a\)-adic valuation with \(x\) of value zero
would have to take the value \(1/p\) on this root.
See Tome~II.A \cite[Chapter~3, \emph{Relative constants
over an imperfect field}]{ib:height-IIA} and
\cite[claim 1053]{ib:93-study}.

In (3.7), therefore, the component taken on the side of
the descended lines is \(B'\) as soon as
\(B=\Pic^0_{X/S}\) is an abelian scheme with formation
compatible with the twist. This comparison alone needs
no statement about the number of global one-forms.
To identify the entire inverse image of \(B\) on the
side with connection, we use the extra hypothesis on
scan~207.

\Needspace{7\baselineskip}
\begin{proposition}[Pullback from the Albanese torsor]\label{ib:v-albanese}
Let \(f:X\to S\) be smooth proper with
\(f_*\OO_X=\OO_S\) universally. Suppose that
\(B=\Pic^0_{X/S}\) is an abelian scheme compatible with
base change. Suppose that the Albanese map
\(u:X\to A^1\) to a torsor under \(A=B^\vee\) induces
the identification on \(\Pic^0\) and, for all \(T/S\),
an isomorphism
\[
  \Gamma(A^1_T,\Omega^1_{A^1_T/T})
       \ \longrightarrow\ \Gamma(X_T,\Omega^1_{X_T/T}).
\]
Then the inverse images of \(B\) in \(P^c\) and \(P^{ci}\)
coincide and identify with \(E(B)\). In this group the
zero \(p\)-curvature locus is exactly \(B'\) of
\eqref{ib:v-psi}.
\end{proposition}

\begin{proof}
Work locally for the fppf topology so that \(A^1=A\).
Translations act trivially on \(B\) and on invariant forms.
For the first assertion consider
\((a,b)\mapsto t_a^*b-b\) from \(A\times B\) to \(B\).
Translation preserves the identity component since it
induces an automorphism of the Picard sheaf preserving zero.
The difference vanishes along \(A\times0\). Locally on
\(S\) choose an affine open around the unit in the target.
By properness of \(A\) the image lies in that open over
a neighbourhood of zero in the second factor. Since
functions on \(A\) come universally from the base, the
map there factors through the second factor. Evaluation at
\(a=0\) gives zero. This neighbourhood generates \(B\)
as a sheaf. Indeed, on each geometric fibre any translate
of the negative of the neighbourhood meets the neighbourhood
by irreducibility, and addition on two copies of the open
is smooth, hence an fppf cover when surjective.
The assertion follows by additivity in \(b\).
Thus the difference of translation pullback and the identity
on \(E(B)\) factors through \(B\) with values in
\(W(\omega_A)\). This homomorphism is zero as above.
The identifications on the torsor are consequently
independent of the origin and descend.

Pullback from \(A^1\) lifts every local class in \(B\)
to a line with integrable connection, locally on the base.
It identifies the kernels of the forgetful maps for
connections by the hypothesis on forms and the vanishing
of \(d\log\) on global units. These forms are all closed,
being pulled back from \(A^1\), so any other connection
on the same line is integrable too.

Finally a connection is locally a sum of a Frobenius
pullback with canonical connection and a form from \(A^1\).
The first summand remains of zero \(p\)-curvature. In
\eqref{ib:v-change} for the second summand both terms
pull back from the twist. For the Cartier term this follows
also from the local expression \(da+\sum F^*b_i\,t_i^{p-1}dt_i\)
in the proof of Proposition~\ref{ib:cartier-eval}. The
identity \(C(t^{p-1}dt)=dt'\) for any function \(t\)
follows by pulling back the inverse Cartier formula
\(dt'\mapsto[t^{p-1}dt]\), which respects the differential
relations modulo exact forms. Indeed the product rule follows
by expansion, and the discrepancy for \(t+s\) is the
differential of the integral polynomial
\(((t+s)^p-t^p-s^p)/p\) reduced modulo \(p\).
Thus the form \(Q(\eta)\) is pulled back by \(u'\)
and then as a tensor by \(F_{X/S}\). The former pullback
on global forms is an isomorphism by the hypothesis after
base change by Frobenius. The latter is injective by
faithful flatness. This proves the assertion on the zero
locus.
\end{proof}

The last term in the chain on scan~207 uses the forms
on \(X\) for the direct image by \(f\).
Bost and Künnemann \cite[Appendix B.1 and B.4--B.5]{ib:bk08}
obtain the pushout on one-forms for a smooth projective
family with geometrically connected fibres over a locally
noetherian base under their Hodge and Picard hypotheses.
With a section they identify the map by pulling back a
Poincaré line with its rigidification. Over a field of
characteristic zero they deduce the isomorphism on forms
by generation and the dimension formula, after a finite
extension to obtain a point \cite[Appendix B.6]{ib:bk08}.
Here in characteristic \(p\) the isomorphism on forms
is an assumption. Passing from one choice of origin to
another is what allows the statement directly for the
torsor on scan~207.

\subsection{Which formal completion?}

On scan~212 the text immediately before (4.1) takes an
inverse image under \(p\)-curvature. The displayed sequence
in (4.1) gives \(P^{cip}\) as the kernel after division
of the target by its formal group at zero. In that position
one needs \(P^{cin}\), the group with nilpotent \(p\)-curvature,
as is also indicated by (4.2). The distinction already
appears over dual numbers
\cite[calculation~22]{ib:93-first},
\cite[no.~706]{ib:93-extensions},
\cite[cote~93, proof~12]{ib:93-study}.
On the affine line over \(\mathbf F_p[\epsilon]/(\epsilon^2)\),
take
\[
                        d+\epsilon t^{p-1}dt .
\]
This connection is integrable. At \(\partial_t\) its
\(p\)-curvature is \(\epsilon(p-1)!=-\epsilon\) by
\eqref{ib:v-change}. The class therefore has zero image
modulo the formal subgroup although it has nonzero
\(p\)-curvature.

Write \(\widehat{Y}_Z\) for completion of \(Y\) along a
closed subscheme \(Z\) of finite presentation in \(Y\).
On ordinary tests \(T\to Y\) this imposes factorization
locally through a finite order neighbourhood of \(Z\).
Equivalently \(T_{\mathrm{red}}\to Y\) factors through \(Z\).
Indeed the pullbacks of finitely many local generators of
the ideal are then nilpotent. If their exponents are
\(a_1,\ldots,a_m\), the ideal they generate vanishes to
power \(1+\sum(a_i-1)\). No noetherian hypothesis on
\(T\) is needed.

\Needspace{7\baselineskip}
\begin{proposition}[The two kernels on scan 212]\label{ib:v-formal}
In the setting of Proposition~\ref{ib:v-albanese} put
\(W'=W(\omega_{A'})\) and \(\widehat W'=\widehat{W'}_0\).
Let \(P^{cin,0}\) be the inverse image of \(B\) for
integrable connections with nilpotent \(p\)-curvature.
Write \(U\) for the kernel of forgetting the connection
on this group. Then
\begin{align*}
 P^{cin,0}
      &=E(B)\times_{W',\psi}\widehat W'
        =\widehat{E(B)}_{B'},\\
 U    &=W(\omega_A)\times_{W',Q}\widehat W'
        =\widehat{W(\omega_A)}_{j(K)} .
\end{align*}
The rows and columns of the following diagram are short
exact sequences of fppf sheaves, with the outside zeros
suppressed.
\[
 \begin{array}{ccccc}
 K &\longrightarrow& B' &\xrightarrow{V_B}& B\\
 \big\downarrow{\scriptstyle j} &&
 \big\downarrow && \big\Vert\\
 U &\longrightarrow& P^{cin,0} &\longrightarrow& B\\
 {\scriptstyle Q}\big\downarrow && {\scriptstyle\psi}\big\downarrow
       &&\big\downarrow\\
 \widehat W'&=&\widehat W'&\longrightarrow&0
 \end{array}
\]
\end{proposition}

\begin{proof}
A line has scalar \(p\)-curvature. In smooth coordinates
nilpotence is equivalent to vanishing on the reduction,
since there are finitely many coefficients locally and
\(X_{T_{\mathrm{red}}}\) is reduced by smoothness.
In the present case it is equivalent to vanishing of the
section of \(W'\) on \(T_{\mathrm{red}}\) by
Proposition~\ref{ib:v-albanese} applied over this test.
This proves the two inverse image formulas and hence the
completion statements. In particular the left column uses
the scheme-theoretic kernel of \(Q\). Both vertical maps
onto \(\widehat W'\) are surjections of sheaves by base
change of \eqref{ib:v-q} and \eqref{ib:v-psi}. A section
of \(B\) lifts locally along \(V_B\), so the middle row
is exact on the right as well.
\end{proof}

This gives (4.2)--(4.6) over the indicated Picard component.
The group \(K\) in the upper left corner is the Cartier
sheaf of scan~209 since the global units are constant
relative to the base. In (3.6) the quotient by logarithmic
differentials of units is taken as a sheaf,
even when taking sections of the presheaf quotient would
be easier. See \cite[Chapter~12, \emph{The kernel on
scan~210}]{ib:height-IIA}.

The group \(P^{cin,0}\) remembers the whole copy of \(B'\)
inside \(E(B)\), whereas completion at the unit would
keep just its formal group there. Even for lines on an abelian
scheme, for \(g>0\), there are connections of nilpotent
nonzero \(p\)-curvature. On a geometric fibre take the
section \(\epsilon w\) of \(W'\) over dual numbers for a
nonzero vector \(w\). Pull back \(Q\) along it. On the
resulting finite faithfully flat test the tautological
form has \(p\)-curvature \(\epsilon w\), still nonzero.
A nonreduced test is essential.

\subsection{When a power of the prime vanishes}

The opening of part~4 on scan~211 allows \(p\) to be
nilpotent on \(S\). In this paragraph set \(S_0=V(p)\)
and put a subscript zero on objects reduced modulo \(p\).
An expression like \(\nabla_D^p-\nabla_{D^p}\) uses
that \(D^p\) is a derivation. Over \(\mathbf Z/p^2\)
even \(\partial_t^p\) vanishes on \(t\) but takes \(t^p\)
to \(p!\ne0\). We can nevertheless make sense of the
completion in scan~213 over the entire base.

Use quasi-nilpotence of the integrable connection in
the coordinate sense of \cite[\S60.17, condition (4)
before Lemma~60.17.1]{picard:Stacks} and Tome~II.A
\cite[Chapter~3, \emph{Divided-power tests and completed
realizations}]{ib:height-IIA}. Locally, sufficiently high
iterates of the commuting coordinate covariant derivatives
must vanish on each section. Equivalently here we may test
this modulo \(p\). We spell out the reason for a line.

\Needspace{7\baselineskip}
\begin{proposition}[Completion over a nilpotent base]\label{ib:v-mixed}
Let \(A/S\) be an abelian scheme with dual \(B\) and
let \(p\) be locally nilpotent on \(S\). In the universal
vector extension \(E(B)\) realized by integrable connections
on lines in \(B\), the quasi-nilpotent connections form
\(\widehat{E(B)}_{B_0'}\), with \(B_0'\) embedded in
the fibre modulo \(p\) as in \eqref{ib:v-psi}.
There is an exact sequence of fppf sheaves
\[
  0\longrightarrow \widehat{W(\omega_A)}_{j_0(K_0)}
  \longrightarrow \widehat{E(B)}_{B_0'}
  \longrightarrow B\longrightarrow 0 ,
       \qquad K_0=\ker(V_{B_0}).
\]
\end{proposition}

\begin{proof}
We use the realization over a general base of Mazur and
Messing \cite[I, 4.1.6 and 4.2.1, pp.~48--51]{ib:mm74}
and its compatibility with reduction. Work locally with
\(p^n=0\) and commuting operators
\(D_i=\nabla_{\partial_i}\) in étale coordinates. Modulo
\(p\), \(D_i^p\) acts by a scalar \(c_i\), the value of
\(p\)-curvature, since \(\partial_i^p=0\) there. Thus
quasi-nilpotence forces \(c_i\) to be nilpotent, by
application to a frame. Conversely, if \(c_i^a=0\)
for all \(i\), then \(D_i^{pa}\) takes the line into
its multiple by \(p\). The operators commute with multiplication by \(p\),
so \(D_i^{pan}=0\). For \(r\) coordinates every product
of total order greater than \(r(pan-1)\) vanishes.
The test is intrinsic by its equivalent formulation on
the fibre modulo \(p\).

By Proposition~\ref{ib:v-formal} applied there, the
condition on a point over \(T\) is exactly that its
restriction to \((T_0)_{\mathrm{red}}=T_{\mathrm{red}}\)
land in \(B_0'\). The immersion of \(B_0'\) has locally
finitely generated ideal, given by \(p\) and lifts of
the components of \(\psi_0\). This proves the completion
assertion and, on the vector subgroup, gives the indicated
kernel.

It remains to lift a point of \(B(T)\). Work locally to
choose a lift \(z\) to \(E(B)\), trivialize the bundles
and make \(T\) affine with ring \(R\). Modulo \(p\) we
want a form \(\eta_0\) satisfying
\(Q_0(\eta_0)=-\psi_0(z_0)\). In the coordinates of
\eqref{ib:v-q} lift the coefficients \(c_{ij}\) of
the restricted powers and the components \(b_i\) of
\(\psi_0(z_0)\) arbitrarily to \(R\). The algebra
\[
   R[x_1,\ldots,x_g]/
       (x_i^p-\textstyle\sum_j\widetilde c_{ij}x_j+
                       \widetilde b_i:1\le i\le g)
\]
is free of rank \(p^g\) by the same leading monomial
argument, valid over any ring. Its spectrum gives an
fppf cover on which the universal \(x_i\) define a form
\(\eta\). The lift \(z+\eta\) has zero \(p\)-curvature
modulo \(p\) and hence is quasi-nilpotent. This proves
surjectivity without lifting Frobenius or Verschiebung
to \(S\).
\end{proof}

Over this base the equations just used only lift the
finite cover needed for the proof. They give no prescribed
additive map of vector groups over \(S\). The group along
which the completion is taken in the special fibre, and
the meaning of nilpotence for lines, are the two pieces of
the characteristic-\(p\) description that suffice.

\section{Torsors with a Frobenius structure}
\label{ib:frob-torsors}

In the preceding section one killed the curvature of a
connection by varying a differential. The question in
cote~46, scans 5--9, is whether one can choose a frame
fixed by an endomorphism. It begins with a torsor, without
a module or even a field. In the case of a vector bundle
the fixed frames will form a finite étale cover. The last
question on scan~9 asks what happens to the classification
if one drops local freeness or finite generation
\cite[folios 4--8]{ib:montpellier46}.

\subsection{The distinguished object}

Let \(G\) be a sheaf of groups on a site and \(f:G\to G\)
an endomorphism. In the notation of scan~5, extension of
structure group gives \(P^f=P\times^{G,f}G\). A map
\(\varphi:P\to P\) of sheaves of sets on a right \(G\)-torsor,
satisfying
\[
           \varphi(xg)=\varphi(x)f(g),
\]
gives an isomorphism \(P^f\to P\) by
\([x,g]\mapsto\varphi(x)g\). It is equivariant, hence
an isomorphism as one sees in local sections. Its inverse
has the direction of the isomorphism at the top of
scan~5. Conversely evaluate the map out of \(P^f\) at
\([x,1]\). The map \(\varphi\) itself need not be invertible.
Pairs \((P,\varphi)\) and equivariant isomorphisms commuting
with the structure form a stack in groupoids by descent
of torsors and of morphisms. The insertion on scan~5
singles out the object \((G,f)\).

\Needspace{6\baselineskip}
\begin{proposition}[The marked object and its frames]\label{ib:lang-gerbe}
Put \(N=\operatorname{Eq}(f,1_G)\), where \(1_G\) is
the identity endomorphism. The stack is a gerbe if and
only if
\begin{equation}\label{ib:lang-map}
               L:G\longrightarrow G,\qquad
               u\longmapsto f(u)u^{-1}
\end{equation}
is an epimorphism of sheaves of sets. In this case
\((P,\varphi)\mapsto P^\varphi\), the sheaf of fixed
sections, is an equivalence with the stack of right
\(N\)-torsors. The right quotient sheaf \(G/N\) always
identifies via \(L\) with the sheaf image of \(L\).
\end{proposition}

\begin{proof}
Choose a local section \(x\) and write \(\varphi(x)=xa\).
In this frame the map is \(g\mapsto af(g)\).
An arrow from the object of parameter \(a\) to the
object of parameter \(b\) has the form \(g\mapsto ug\).
The square on scan~6 gives exactly
\begin{equation}\label{ib:lang-order}
         ua=bf(u),\qquad b=uaf(u)^{-1}.
\end{equation}
The next display on the sheet reads \(b^{-1}a=f(u)u^{-1}\).
This would follow if \(a\) commuted with \(u\). For the
identity endomorphism of the symmetric group on three
letters take \(u=(12)\), \(a=(23)\). Then \(b=(13)\)
works in the square, whereas \(b^{-1}a\ne1\).
See \cite[N11--N12]{ib:46-first},
\cite[\S1]{ib:sa18-check},
\cite[cote~46, calculations 1--2]{ib:second-picard} and
\cite[Changing frames]{ib:between-chapters}.

It suffices to compare every object locally with the
marked one. Taking \(a=1\) in \eqref{ib:lang-order}
gives \(L(u)=b^{-1}\), and every \(b\) occurs. This proves
the gerbe criterion. The arrows out of the marked object
amount to fixed sections, by taking the value at \(1\).
Two such sections differ by a unique element of \(N\)
on the right. Conversely from an \(N\)-torsor \(Q\)
form
\[
         Q\times^N G,\qquad [y,g]\longmapsto[y,f(g)] .
\]
This descends since \(f\) fixes \(N\). The two comparison
maps \(y\mapsto[y,1]\) and \([x,g]\mapsto xg\) for
\(x\in P^\varphi\) are isomorphisms in local fixed
frames. Finally \(L(u)=L(v)\) is equivalent to
\(f(v^{-1}u)=v^{-1}u\), proving the last assertion.
\end{proof}

In the language of classifying stacks the
2-fibre product of \(BG\) with \(BG\) over \(BG\times BG\),
by the graph of \(Bf\) and the diagonal, parametrizes
two torsors with isomorphisms \(P\simeq Q\) and
\(P^f\simeq Q\). Eliminating \(Q\) gives just the pairs above.
For the fpqc topology compare Lei Zhang
\cite[Proposition 1.1 and the paragraph before Remark 1.2]{ib:zhang-gerbes},
where the covering map used is \(u\mapsto u f(u)^{-1}\),
the pointwise inverse of \eqref{ib:lang-map}.
The local criterion here still applies if the map is
only known to be surjective as a sheaf map.

\subsection{The lemma in the margin}

Lang \cite[\S2, Proposition 2, Theorem 1 and corollary,
pp.~556--557]{ib:lang56} studies both \(x^{-1}x^{(q)}\)
and \(x^{(q)}x^{-1}\). The rational translations preserving
the first are on the left and those preserving the second
are on the right. In his argument a generic point \(x\)
gives a generic point \(x^{(q)}zx^{-1}\) for fixed \(z\).
The resulting images meet. Grothendieck asks for a lemma
using the vanishing of the Lie map
\cite[scan~7 and its margin]{ib:montpellier46}.
The reference there to Serre \cite{ib:serre59-groups}
gives p.~119. We give the infinitesimal proof, including
the open immersion in the diagram on that page of the notes.
Compare \cite[N13--N15]{ib:46-first},
\cite[\S2]{ib:sa18-check} and
\cite[cote~46, calculations 3--5]{ib:second-picard}.

\Needspace{6\baselineskip}
\begin{lemma}[Twisted orbits]\label{ib:lang-relative}
Let \(G\) be smooth over \(S\) and \(f\) an endomorphism
of \(S\)-groups with \(\operatorname{Lie}(f)=0\).
For a section \(z\), also after base change,
\[
                 \lambda_z(u)=f(u)zu^{-1}
\]
defines an étale map \(G\to G\). In particular \(N\) is
étale and \(G/N\) for the étale topology maps by \(L\)
as an open immersion into \(G\). This immersion is
surjective if the geometric fibres are connected.
More generally, on a geometric fibre with finitely many
components it is surjective precisely when the induced
endomorphism of the component group fixes only \(1\).
\end{lemma}

\begin{proof}
Consider a square-zero immersion \(T_0\subset T\) with
ideal \(J\), a section \(u_0\) on \(T_0\) and a prescribed
lift \(w\) of \(\lambda_z(u_0)\). Locally lift \(u_0\) to
\(v\) by smoothness. The kernel of reduction at the identity
is the additive group of the pulled back Lie bundle tensored
with \(J\). Indeed differences of two lifts act on functions
by relative derivations at their common reduction, and the
differential of multiplication at the identity is addition.
Thus \(f\) kills this kernel. All lifts have \(f(u)=f(v)\),
so that the unique solution is
\[
                        u=w^{-1}f(v)z .
\]
It reduces to \(u_0\), hence has the required image.
Uniqueness glues the lifts. The maps are locally of finite
presentation, which proves étaleness. Now \(N\) is the
fibre over \(1\) of \(L=\lambda_1\). The map onto the open
image of \(L\) is an étale cover. Apply
Proposition~\ref{ib:lang-gerbe} to obtain the quotient.

Over an algebraically closed field the maps are the orbit
maps for \(u\cdot z=f(u)zu^{-1}\). Their images are open
and two such images meeting have a common rational point
over that field, so the orbits agree. These opens cover
since they contain all closed points and the fibre is
locally of finite type over the field. Thus each connected
component lies in one orbit. Write \(\pi\) for the group of
components and \(\bar f\) for the induced endomorphism.
The components met by \(L\) have indices
\(\bar f(c)c^{-1}\), \(c\in\pi\). For finite \(\pi\) the
size of this image is \(|\pi|/|\operatorname{Eq}(\bar f,1_\pi)|\)
by the same coset calculation as above.
\end{proof}

For the identity endomorphism of a constant group the open
image is just the identity. Taking the group \(\mathbf Z\)
also shows why étaleness alone does not give finiteness of
\(N\). On the constant group of order three inversion is
an endomorphism and \(L(u)=u^{-2}=u\). The finiteness
condition on the component test matters too. On
\(\mathbf Z\) with \(f=-1\) the only fixed component
is zero and the image is \(2\mathbf Z\).

\Needspace{6\baselineskip}
\begin{corollary}[Frobenius over a finite field]\label{ib:lang-finite}
Let \(G\) be a connected group scheme of finite type
over \(k=\mathbf F_q\), and \(f\) its \(q\)-power
Frobenius. Then \(L\) is a finite étale surjection, a
right torsor under the constant group \(G(k)\). Over
any \(k\)-scheme, fpqc pairs \((P,\varphi)\) for this
endomorphism correspond to \(G(k)\)-torsors for the
étale topology. Every fppf \(G\)-torsor over \(k\) has
a \(k\)-point.
\end{corollary}

\begin{proof}
For smooth \(G\), use the lemma. For the general case
use the argument of \cite[Lemma 2.1, pp.~3--4]{ib:zhang-gerbes}.
The \(q\)-power Frobenius of \(T\) factors as \(jt\) for
\(j:T_0\hookrightarrow T\) as above, since \(J^q=0\).
One can replace \(f(v)\) in the lifting formula by
\(u_0t\), independent of any preliminary lift, since every
lift \(u\) satisfies \(f(u)=u\circ jt\). This proves
étaleness for all the \(\lambda_z\). The geometric
connectedness used in the orbit proof follows from
connectedness here. Indeed the component of the identity
over \(\bar k\) is open and closed, invariant under Galois,
and descends with its complement to \(k\). The complement
must be empty.

The fixed scheme is étale of finite type over \(k\).
Its geometric points are exactly \(G(k)\), all rational,
so it is constant and finite. The coset calculation
makes \(L\) a torsor under it, hence finite étale since
this holds over the trivializing cover. Apply
Proposition~\ref{ib:lang-gerbe}, using that a torsor for a
finite étale group is represented by a finite étale scheme
by faithfully flat descent of finite locally free algebras
and étaleness.

Finally take a point \(x\) of the torsor over \(\bar k\),
available by taking a closed point of a trivializing cover
locally of finite type. Write \(\sigma x=xa\) for
\(\sigma:c\mapsto c^q\). Then \(xu\) is fixed exactly
when \(f(u)u^{-1}=a^{-1}\). Choose such a \(u\). Both
the section and the change of frame are defined over
some finite extension. Its Galois group is generated by
\(\sigma\), so descent gives a \(k\)-section.
\end{proof}

This is the use of Lang's theorem for the special fibre
in Proposition~\ref{ib:completed-classes}. For the
corollary on scan~8 one must carry along the covering
hypothesis. A torsor under the finite group need not be
connected. If \(f\) is the \(q^s\)-power instead, the
fixed points form \(G(\mathbf F_{q^s})\) with its
\(q\)-power Galois action. They become a constant group
over \(\mathbf F_{q^s}\), and can already be constant
over a smaller field if the action permits it.

\subsection{Fixed bases}

Let \(S\) be an \(\mathbf F_q\)-scheme and write \(F\)
for its \(q\)-power Frobenius. On scans 8--9 take \(q=p\).
The word \emph{nondegenerate} concerns the linearization
\[
        \Phi:F^*E\xrightarrow{\ \sim\ }E,\qquad
        \phi(e)=\Phi(1\otimes e).
\]
Here \(E\) is quasi-coherent and \(\phi(ae)=a^q\phi(e)\).
Write \(\mathcal V\) for the kernel of \(1-\phi\) on
the associated étale sheaf. This is the solution sheaf
in the terminology of Bhatt and Lurie
\cite[Construction 2.3.1 and Proposition 2.3.2]{ib:bhatt-lurie}
when \(q=p\). Both the choice of \(\Phi\) and its effect
on morphisms matter.

Katz \cite[Proposition 4.1.1, pp.~142--145]{ib:katz73}
treats a flat affine scheme over the length \(m\) Witt
vectors of a perfect field containing \(\mathbf F_q\),
with normal reduced irreducible special fibre and a lift
of \(F\). For \(m=1\) he solves the equations for
individual vectors and then for a basis. For \(m>1\) he
lifts fixed bases by solving additive equations at the
successive steps. Compare the formulation for smooth
algebras over a perfect field in
\cite[Theorem 1.1]{ib:mathew-perfect}.
Emerton and Kisin \cite[\S3.1 and Proposition 3.2]{ib:emerton-kisin}
work over a smooth \(\mathbf Z/p^m\)-scheme with a lift
of the absolute \(p\)-Frobenius and finite local coefficient
algebra over \(\mathbf Z/p^m\). They pass through coefficients
flat over the base ring in the proof of the fixed-section
comparison. On the sheet, in characteristic \(p\), one
can work over the whole base using the torsor of frames.

\Needspace{6\baselineskip}
\begin{theorem}[Fixed frames]\label{ib:lang-frames}
For arbitrary \(S\) as above, \((E,\Phi)\mapsto\mathcal V\)
is an equivalence from vector bundles of rank \(r\)
with the indicated structure to locally constant étale
sheaves of \(\mathbf F_q\)-vector spaces of dimension \(r\).
The inverse is extension of scalars to \(\OO_S\), with
\(F\) acting on scalars. The scheme of fixed frames is
a finite étale right torsor under
\(\mathrm{GL}_r(\mathbf F_q)\).
\end{theorem}

\begin{proof}
In a basis, write \(\phi(v)=A v^{[q]}\) on columns, with
\(A\) invertible and brackets denoting entrywise powers.
A matrix \(g\) of new basis columns is fixed precisely when
\[
                  A g^{[q]}=g,\qquad L(g)=A^{-1}.
\]
Thus the frame scheme is locally a pullback of
\eqref{ib:lang-map} for \(\mathrm{GL}_r\), which is
connected as a principal open of affine space.
Apply Corollary~\ref{ib:lang-finite}. In a fixed frame
the fixed sections have locally constant coefficients in
\(\mathbf F_q\). Indeed \(T^q-T\) splits with pairwise
comaximal linear factors over this field, even after
scalar extension. The same equation on entries describes
\emph{all} matrices of structure-preserving linear maps
between two fixed frames, including rectangular matrices.
This proves full faithfulness. For the inverse construction
take \(\mathcal V\otimes_{\mathbf F_q}\OO_{S_{\mathrm{et}}}\)
and descend its local free modules along the étale
trivializations. The transition matrices commute with
Frobenius, and taking fixed sections returns \(\mathcal V\).
\end{proof}

See \cite[scan~9]{ib:montpellier46},
\cite[\S3]{ib:sa18-check} and
\cite[cote~46, calculation~6]{ib:second-picard}.
For the classifying stack form of the Lange--Stuhler
theorem on categories fibred in groupoids see
\cite[Theorem I and Corollary 3.1]{ib:zhang-gerbes}.
When only periodicity \(F^*E\simeq E\) is given, one
may choose such an isomorphism to obtain a trivializing
cover. One cannot forget the choice in the equivalence.
For instance on \(\Spec\mathbf F_q\) all rank-one
bundles are isomorphic and different nonzero scalars
in the formula for \(\Phi\) give pairwise nonisomorphic
pairs.

\subsection{The two finiteness questions on scan 9}

If \(E\) is locally of finite presentation, local freeness
follows. Here is the argument of
\cite[N16]{ib:46-first} and \cite[\S3]{ib:sa18-check}.
Write \(M\) for the corresponding finite module
on an affine open, and put
\(I_i=\operatorname{Fitt}_i(M)\). Formation of minors
commutes with base change. Hence
\[
               I_i=I_i^{[q]}=(a^q:a\in I_i).
\]
A finitely generated such ideal localized at a point
is either the unit ideal or zero. In the proper case
it is contained in the maximal ideal \(\mathfrak m\)
there, and \(I_i^{[q]}\subseteq\mathfrak m I_i\).
Use Nakayama. In fact for a module of finite type
with \(\Phi\) it suffices that the Fitting ideals be
locally of finite type. Choose generators at a point
lifting a residue basis of size \(r\). They generate on
a neighbourhood since \(M\) is finite. For \(r>0\) the
ideal of all entries of relations among them is \(I_{r-1}\).
It is zero at the point, hence on a smaller neighbourhood
by finite generation of that ideal. This gives a basis.
The case \(r=0\) is immediate. Finite presentation gives
the required finite generation by a finite matrix.
See \cite[Lemmas 15.8.4, 15.8.8 and 51.17.1]{picard:Stacks}
and \cite[cote~46, calculation~7]{ib:second-picard}.
The last of the three lemmas treats a finite module
over a noetherian local ring.

For a finite module without this hypothesis, one can
still ask separately whether its fixed sections are locally
constant and whether they recover the original module.
The distinction is visible even in cyclic modules.

\Needspace{7\baselineskip}
\begin{proposition}[Fixed generators and relations]\label{ib:lang-flat}
Let \(E\) be quasi-coherent of finite type with \(\Phi\)
as above. Write \(r(s)=\dim_{\kappa(s)}E(s)\) for its
fibre dimension. Then
\[
   \dim_{\mathbf F_q}\mathcal V_{\bar s}=r(s),\qquad
   \mathcal V\otimes_{\mathbf F_q}\OO_{S_{\mathrm{et}}}
                \longrightarrow E_{\mathrm{et}}
       \quad\text{is surjective}.
\]
The following tests hold.
\begin{enumerate}
\item The sheaf \(\mathcal V\) is locally constant
if and only if \(r\) is locally constant.
\item Evaluation is an isomorphism if and only if
\(E\) is flat over \(S\).
\item Both conditions hold if and only if \(E\) is
finite locally free. Over a reduced base the first
condition alone suffices.
\end{enumerate}
\end{proposition}

\begin{proof}
On a neighbourhood of \(s\) take \(r=r(s)\) generators
lifting a basis at \(s\), as above. Write the images of
these generators under \(\phi\) in terms of them. The
resulting matrix is invertible at \(s\) since formation
of the linearization commutes with base change to the
residue field. Shrink so its determinant is a unit.
This exhibits \(E\) as a quotient compatible with \(\phi\)
of a free module of rank \(r\) with invertible
linearization. By Theorem~\ref{ib:lang-frames}, étale
locally there are fixed generators \(e_1,\ldots,e_r\)
forming a basis in the fibre at \(\bar s\).

We need to know that a fixed section vanishing in this
fibre has zero germ. Work over the strict henselization
\(R=\OO_{S,\bar s}^{\mathrm{sh}}\) with maximal ideal
\(\mathfrak m\). This is the stalk of the structure
sheaf on the small étale site. Taking the kernel
of \(1-\phi\) there computes the fixed stalk. A section
in question has the form \(v=\sum x_i e_i\) with
\(x_i\in\mathfrak m\). For the polynomial
\[
 D(T)=\prod_{\lambda\in\mathbf F_q^r}
       \left(T-\sum_i\lambda_i x_i\right)
     =T^{q^r}+\sum_{j<r}d_jT^{q^j}
\]
the displayed form follows by adjoining the \(x_i\)
one at a time. Start with \(T\). If the old polynomial
is \(B\), the next is
\(B(T)^q-B(x_i)^{q-1}B(T)\), by \(\mathbf F_q\)-linearity
of \(B\). This works with repeated factors as well.
All \(d_j\) lie in \(\mathfrak m\), by reduction. Each
\(D(x_i)\) is zero. Consequently
\[
       0=\phi^r(v)+\sum_{j<r}d_j\phi^j(v)
         =\left(1+\sum_{j<r}d_j\right)v .
\]
The last coefficient is a unit. Thus \(v=0\).
The fixed vectors in the fibre are exactly the
\(\mathbf F_q\)-span of the reductions of the \(e_i\).
They all lift, so these generators give a basis of
\(\mathcal V_{\bar s}\). They also give the asserted
surjection.

If \(r\) is locally constant, the chosen fixed generators
form a basis in every fibre of an étale neighbourhood.
They trivialize \(\mathcal V\) there by the stalk calculation.
The converse follows from the dimension formula and
openness of étale maps.

For the flatness test the evaluation at \(\bar s\) is
the map from \(R^r\) given by our minimal generators.
If \(E\) is flat and \(\sum a_i e_i=0\), put \(J=(a_i)\).
The element \(\sum a_i\otimes e_i\) of \(J\otimes_R E_{\bar s}\)
vanishes, by tensoring \(J\hookrightarrow R\).
Reducing this tensor product modulo \(\mathfrak m\) shows
\(a_i\in\mathfrak m J\) for every \(i\), since the
reductions of the \(e_i\) form a basis. Nakayama yields
\(J=0\). Conversely an isomorphism makes these stalks
free, which implies flatness by faithful flatness of the
strict henselizations. Compare
\cite[Lemma 10.78.5]{picard:Stacks}.

If both tests hold, evaluation shows that \(E\) is étale
locally free of finite rank, hence a vector bundle by
descent. Conversely apply Theorem~\ref{ib:lang-frames}.
Finally suppose \(S\) is reduced and \(r\) locally constant.
In the original Zariski neighbourhood with \(r\) generators,
every entry of every relation vanishes in all residue
fields, and hence is zero.
\end{proof}

\Needspace{6\baselineskip}
\begin{example}[Two failures for a cyclic module]\label{ib:lang-cyclic}
For \(q=p\) let
\[
  A=\bigcup_{n\geq0}\mathbf F_p[t^{1/p^n}],\qquad
  I=(t^{1/p^n}:n\geq0).
\]
The union is taken in a perfect closure. Then \(I=I^{[p]}\)
and \(F^*(A/I)=A/I^{[p]}\) identifies with \(A/I\).
The ideal is a strictly increasing union of principal
ideals, as is seen by the orders of the generators at
\(t=0\). At \(I\) the element \(t\) kills the nonzero
residue module over a domain. This is the example of
\cite[N17]{ib:46-first}. See also the local valuation
form in \cite[\S3]{ib:sa18-check}.

Pass to \(R=A/(t)\) and \(J=I/(t)\). The relation
\(J=J^{[p]}\) persists. Every element of \(J\) is
nilpotent, \(J\ne0\) and \(R/J=\mathbf F_p\).
There is only one point. For \(E=R/J\) the section \(1\)
gives the constant solution sheaf of rank one, by
Proposition~\ref{ib:lang-flat}. Evaluation is the quotient
\(R\to R/J\) and loses a nonzero ideal. Thus even a
constant solution sheaf of the correct fibre dimension
need not recover \(E\).

For the other direction take
\(R=\prod_{n\geq1}\mathbf F_p\) and let \(J\) consist
of the finitely supported sequences. Again \(E=R/J\)
has the indicated linearization. Each finite set in \(J\)
is fixed by multiplication by an idempotent in \(J\),
the indicator of the union of its supports. At any prime
containing \(J\) the ideal therefore localizes to zero.
At every other prime it becomes the unit ideal. Thus
\(E\) is flat and evaluation is an isomorphism. The
closed set \(V(J)\) is nonempty since \(J\) is proper.
Every nonempty basic open contains a coordinate point,
by evaluating a nonzero entry, and \(E\) vanishes at all
such points. Hence the fibre dimension jumps at every
point of \(V(J)\). The solution sheaf is not locally
constant.
\end{example}

\subsection{Infinite rank over a field}

For the part of scan~9 left open in \cite[N18]{ib:46-first}
one must decide what to ask of an infinite family of
solutions. In the following field case there is a test
on each individual vector. For \(q=p\) the test is
the monic relation in Bhatt and Lurie
\cite[Definition 2.4.1 and Remark 2.4.2]{ib:bhatt-lurie}.
Their definition of an algebraic Frobenius module also
requires the additive map to be bijective. Here we retain
the isomorphism of the linearization, which permits an
imperfect field. On \(\mathbf F_p(t)\) with \(\phi(x)=x^p\),
for example, \(1\) is a fixed basis although \(t\) has no
inverse image under \(\phi\). One should also distinguish
finite generation over the base ring from finite generation
over the skew polynomial ring in the Frobenius operator
\cite[Notation 11.1.1 and Definition 11.1.3]{ib:bhatt-lurie}.

\Needspace{7\baselineskip}
\begin{proposition}[Finite spans of forward orbits]\label{ib:lang-orbit}
Let \(K\) be a field containing \(\mathbf F_q\), let \(K_s\) be a
separable closure and let \(E\) be a \(K\)-vector space
of arbitrary dimension with \(F^*E\simeq E\). The map
\[
  K_s\otimes_{\mathbf F_q}(K_s\otimes_K E)^{\phi=1}
                \longrightarrow K_s\otimes_K E
\]
is an isomorphism if and only if for every \(v\in E\)
the \(K\)-span of the vectors \(\phi^i(v)\), \(i\geq0\),
has finite dimension. Under this condition the fixed
vectors over \(K_s\) give an equivalence with discrete
\(\mathbf F_q\)-vector spaces carrying a continuous action
of \(\operatorname{Gal}(K_s/K)\).
\end{proposition}

\begin{proof}
A finite \(\mathbf F_q\)-independent family of fixed
vectors stays independent over \(K_s\). In a shortest
dependence normalize one coefficient to \(1\), apply
\(\phi\) and subtract. Minimality forces all coefficients
to satisfy \(c^q=c\). This proves injectivity. If the map
is surjective, every \(v\) after scalar extension is a
linear combination of finitely many fixed vectors. All its
iterates belong to their span. Linear independence over
\(K\) persists after scalar extension, giving the test.

Conversely each finite orbit span \(W\) is stable.
The linearization on it is injective by exactness of
extension of scalars over a field and injectivity on
\(F^*E\). Dimension gives an isomorphism. Use
Theorem~\ref{ib:lang-frames} over \(K\) and split the
finite étale frame scheme over \(K_s\). This proves
surjectivity. Finite sums of these subspaces again have
the same property, so \(E\) is their filtered union.

Each solution is defined over a finite extension and
has open stabilizer. In the converse direction a discrete
continuous representation \(V\) is the union of its
finite-dimensional stable subspaces, by finiteness of
each orbit under the profinite group. The action on
each such subspace factors through a finite Galois
quotient. Apply the inverse of Theorem~\ref{ib:lang-frames}
there, descending the corresponding constant sheaf from
the finite Galois covering. These constructions respect
inclusions and maps. Passage to the union preserves both
the linearization isomorphism and the equation for fixed
vectors, and each vector in the union belongs to one of
the finite stages. The finite-stage inverse isomorphisms
therefore give inverse isomorphisms on the unions.
\end{proof}

Two qualifications are useful. A fixed basis over
a \emph{single finite separable extension} requires an
open subgroup acting trivially on the entire solution
space, equivalently a finite image. For example over
\(\mathbf F_q\) take the sum, over all \(n>0\), of the
permutation representations on the \(n\) embeddings of
\(\mathbf F_{q^n}\) in \(K_s\). Frobenius acts by a cycle
of length \(n\) in each summand, so no positive power
acts trivially on the whole. Second, even over an
algebraically closed field, on the free space with basis
\(e_i\) for \(i\in\mathbf Z\) the rule
\(\phi(e_i)=e_{i+1}\) extended semilinearly gives an
invertible linearization and no nonzero fixed vector.
Indeed translation by one changes every nonempty finite
support. This is precisely where a proof by a finite
frame scheme ceases to apply.

\section{Twisting an action and lifting a cocycle}
\label{ib:twists}

In the second group of notes in cote~46 we meet the same
two equations in another order. The map for the geometric
lemma on scan~77 is the inverse in the group of the value
of \(L\) in \eqref{ib:lang-map}. The quotient question on
scan~80 needs an equation with a prescribed right hand
side. The requisite change of action is explained just
afterwards, on scans 81--82. We begin there
\cite[scans 73--85]{ib:montpellier46}.

\subsection{Which sets test equivalence?}

Let a group \(\Gamma\) act on \(G\) by automorphisms.
On scan~81 the hypothesis that \(M\) is an abelian
group is struck out. We have left actions of \(\Gamma\)
and \(G\) on a set \(M\) with
\[
           \gamma(gm)=\gamma(g)\gamma(m).
\]
For \(f_{\gamma\delta}=f_\gamma\gamma(f_\delta)\)
in \(G\), write \(M_f\) for the same set with action
\(\gamma_f m=f_\gamma\gamma(m)\).
Indeed applying first \(\delta_f\) and then \(\gamma_f\)
gives \(f_\gamma\gamma(f_\delta)\gamma\delta(m)\).
Thus the fixed elements are those satisfying
\(\gamma(m)=f_\gamma^{-1}m\), called \(f\)-automorphic on
scan~82. If both actions preserve additional structure,
so does this one. In particular with conjugation on \(G\),
\[
   \gamma_f(g)= f_\gamma\gamma(g)f_\gamma^{-1},
   \qquad \gamma_f(gm)=\gamma_f(g)\gamma_f(m).
\]
Compare Serre \cite[I, \S5.3, pp.~47--48]{ib:serre-gc}
and the semilinear example in Milne
\cite[Theorem 3.37, p.~77]{ib:milne-groups}.

The final lines of scan~82 have \(M_g\) beside \(M_{f'}\).
In the comparison of the two cocycles just introduced
we take \(g=f\), as suggested in
\cite[notes on scan~82]{ib:46-twists}.
There is a choice to be made in the proposed test with
\(M=G\). Left translation specifies only one of its
two actions.

\Needspace{6\baselineskip}
\begin{proposition}[A single test for equivalence]\label{ib:twist-test}
Two cocycles \(f,f'\) are cohomologous if and only if
\(M_f\) and \(M_{f'}\) are isomorphic as \(\Gamma\)-sets
for every compatible \(G\)- and \(\Gamma\)-set \(M\).
In the reverse implication it suffices to test nonemptiness
of \(M_{f'}^\Gamma\) on one such \(M\) depending on \(f\).
\end{proposition}

\begin{proof}
Suppose \(f'_\gamma=a^{-1}f_\gamma\gamma(a)\).
Then \(m\mapsto am\) gives the isomorphism
\(M_{f'}\to M_f\), since \(a f'_\gamma=f_\gamma\gamma(a)\).
This is even natural in \(M\).

Conversely take \(M=G\) with left translation and with
the following initial \(\Gamma\)-action on its elements.
\[
                 \gamma\cdot x=\gamma(x)f_\gamma^{-1}.
\]
It is an action by the cocycle identity in inverse order,
and \(\gamma\cdot(gx)=\gamma(g)(\gamma\cdot x)\).
Equivalently it is the left torsor obtained by inversion
from the right torsor of \(f\), on which \(\gamma\)
acts by \(y\mapsto f_\gamma\gamma(y)\). Compare
\cite[I, \S5.2, Proposition~33, p.~47]{ib:serre-gc}
and \cite[pp.~2--3]{ib:harari-descent}.
Now \(1\) is fixed in \(M_f\). A fixed point \(x\)
in \(M_{f'}\) satisfies \(f'_\gamma\gamma(x)=xf_\gamma\).
Taking \(a=x^{-1}\) gives the assertion.
\end{proof}

This explains the scope of the calculation in
\cite[\S20]{ib:sa18-check} and
\cite[cote~46, calculation~80]{ib:second-picard}.
Take \(\Gamma=G=\mathbf Z/5\) acting trivially on the
coefficient group, and \(f,f'\) given by multiplication
by \(1,2\), respectively. They are distinct in \(H^1\).
If one allows only \(G\)-sets with \emph{trivial}
initial \(\Gamma\)-action, their twists are separately
isomorphic on every set. Each orbit is a point or a free
orbit. On a free orbit with chosen origin, multiplication
by \(2\) intertwines the first action with the second.
This choice cannot be natural. Naturality on the regular
set with respect to right translations would force the
map to be a left translation, which cannot intertwine
the two steps. The test in the proof instead starts with
\(\gamma\cdot x=x-\gamma\). The first twist now fixes
every point and the second fixes none. Thus the
quantifier on scan~82 already suffices without requiring
a natural family of isomorphisms.

\subsection{Cyclic groups and the passage to the limit}

Use \(T\) for an automorphism of a group \(G\) such that
each element is fixed by some positive power. With the
notation of scans 78--79 let \(G_n=G^{T^n}\) and
\(C_n=\mathbf Z/n\). This group acts on \(G_n\) by
\(T\). The inclusion \(G_n\subseteq G_m\) is for \(n\mid m\).
For instance inversion on \(\mathbf Z\) fixes all elements
at level two and only zero at level three. Put
\[
          N_{n,T}(a)=aT(a)\cdots T^{n-1}(a),
          \qquad N_{0,T}(a)=1.
\]
We use continuous cohomology for profinite groups acting
on discrete groups. The given action extends continuously
to \(\widehat{\mathbf Z}\), by the finite action on each
orbit. For fixed elements \(H^0(C_n,G_n)=G_1\).
For \(H^1\) compare \cite[I, \S5.1 and \S5.8(c)--(d), pp.~56--57]{ib:serre-gc},
the finite Galois levels in
\cite[(23), p.~79]{ib:milne-groups} and
\cite[\S21]{ib:sa18-check}.

\Needspace{6\baselineskip}
\begin{lemma}[The level of a conjugating element]\label{ib:twist-level}
A cocycle of \(C_n\) in \(G_n\) is determined by the
value \(a\) at the generator, subject only to \(N_{n,T}(a)=1\).
This equation in \(G\) already implies \(a\in G_n\).
If \(a,b\) both satisfy it and
\(b=u^{-1}aT(u)\) with \(u\in G\), then \(u\in G_n\).
Consequently the maps by inflation in
\[
 H^1_{\mathrm{cont}}(\widehat{\mathbf Z},G)
       =\varinjlim_{n} H^1(C_n,G_n)
\]
over the positive integers ordered by divisibility are
injective. The left side is a singleton if
\(u\mapsto u^{-1}T(u)\) is surjective on \(G\).
\end{lemma}

\begin{proof}
The value on the \(i\)-th power must be \(N_{i,T}(a)\).
Splitting a product after the first \(i\) terms proves
the cocycle law, and the norm equation gives periodicity.
Applying \(T\) to \(N_{n,T}(a)=1\) and comparing the
common \(n-1\) factors gives \(T^n(a)=a\).
The second assertion follows by cancelling adjacent terms
in
\[
 N_{n,T}(u^{-1}aT(u))=u^{-1}N_{n,T}(a)T^n(u).
\]
This is the product carried from scan~78 to scan~79.
For \(n\mid m\), inflation preserves the value \(a\),
which proves injectivity. A continuous cocycle on the
profinite group is trivial on an open subgroup
\(n\widehat{\mathbf Z}\), by continuity at the identity.
It is then constant on cosets and its values are fixed
by that subgroup, by computing the cocycle on the two
orders of the factors. This proves the formula for the
limit. The last assertion follows by comparison with \(1\).
\end{proof}

More precisely, if \(D=\ker(C_m\to C_n)\), the sequence
on scan~78 is exact as a sequence of pointed sets
\[
  1\longrightarrow H^1(C_n,G_n)\longrightarrow
      H^1(C_m,G_m)\longrightarrow H^1(D,G_m)^{C_n}.
\]
Here \(G_m^D=G_n\). Restriction lands in invariant
classes since for a cocycle \(c\), \(g\in C_m\), \(d\in D\),
\[
        g(c_d)=c_g^{-1}c_d\,d(c_g)
\]
by commutativity of \(C_m\). The same formula on \(D\)
shows that its action on the classes is trivial.
A class restricting to the distinguished one has a
representative trivial on \(D\), by changing the cocycle
by a single element of \(G_m\). It factors through \(C_n\)
with values in \(G_n\) as in the proof.
For abelian coefficients the periodicity on scan~78 is
the usual one \cite[II, Proposition 3.4]{ib:milne-cft}.
Indeed the free resolution of the trivial
\(\mathbf Z[C_n]\)-module \(\mathbf Z\) alternates
\(s-1\) and \(1+s+\cdots+s^{n-1}\), \(s\) the generator.
The kernel of \(s-1\) consists of constant coefficient
lists, and that of the sum consists of lists of total
zero, precisely the successive differences. Applying
\(\operatorname{Hom}_{\mathbf Z[C_n]}(-,G_n)\)
gives period two in positive degrees.
The two cancelled bibliographical lines at the top
of scan~79 on cohomology operations and double
suspension intervene in the calculation of \(T^n(u)\)
but supply no step of it.

\subsection{The last factor on scan 80}

Let \(1\to G'\to G\to G''\to1\) be an exact sequence
with compatible \(T\)-actions as above. Write \(T_a\)
for \(\operatorname{Int}(a)T\) and write \(H^1(T,-)\)
for the continuous group cohomology set of the lemma.
In the following criterion the norm formula is meaningful
even if \(T_a\) does not give a continuous action
of \(\widehat{\mathbf Z}\).
See \cite[scans 79--80, Lemmas 4--5]{ib:montpellier46},
\cite[remarks on scan~80]{ib:46-twists} and
\cite[cote~46, calculations 76--78]{ib:second-picard}.

\Needspace{6\baselineskip}
\begin{proposition}[The two quotient tests]\label{ib:twist-norm}
The map \(H^1(T,G)\to H^1(T,G'')\) is injective if
for every cocycle value \(a\) in \(G\) the image of
\(v\mapsto v^{-1}T_a(v)\) on \(G\) contains \(G'\).

Let \(\bar a\in G''\) satisfy \(N_{n,T}(\bar a)=1\)
and choose any lift \(a\in G\). Its class lifts to
\(H^1(T,G)\) if and only if for some multiple \(m\)
of \(n\) the equation
\begin{equation}\label{ib:twisted-obstruction}
       N_{m,T_a}(t)=N_{m,T}(a)^{-1}
                  \quad\text{has a solution }t\in G'.
\end{equation}
In particular the map is surjective if every element
of \(G'\) has finite order.
\end{proposition}

\begin{proof}
Given two cocycles with equivalent images, lift a
conjugating element from \(G''\). Adjust the first
cocycle by this element. Its new value \(a\) and the
second value \(b\) then satisfy \(b=ta\) with \(t\in G'\).
By hypothesis \(t=v^{-1}aT(v)a^{-1}\), giving the desired
equivalence. The solution \(v\in G\) suffices for the
conclusion. The request on scan~80 for \(v\in G'\)
would require control of the image on that subgroup.

For lifting, set \(a_i=N_{i,T}(a)\).
Induction using \(a_{i+1}=a_iT^i(a)\) gives
\(T_a^i=\operatorname{Int}(a_i)T^i\), hence
\[
               N_{m,T}(ta)=N_{m,T_a}(t)\,a_m .
\]
This proves \eqref{ib:twisted-obstruction} for an exact lift
of the value at level \(m\). A lift of the class can be
adjusted to such a lift of the value by taking a preimage
in \(G\) of the conjugator in \(G''\). After adjustment
the cocycle is still continuous, so one can pass to a
common multiple of its level and \(n\). Conversely a
solution gives the cocycle with value \(ta\) by
Lemma~\ref{ib:twist-level}.

Finally choose \(m\) divisible by \(n\) with \(T^m(a)=a\).
Then \(a_m\in G'\). If its order is \(d\),
\(N_{dm,T}(a)=a_m^d=1\), so no adjustment of \(a\) is
needed at that larger level.
\end{proof}

The last factor in the expansion on scan~80 lies in
\(G'\). Replacing it by \(1\) would suppose that the
lift was already a cocycle at that level. For trivial
\(T\), the generator of \(\mathbf Z/2\) does not lift to
an element killed by \(2\) in \(\mathbf Z/4\), but does
lift to one killed by \(4\).

The last display of the sheet stops with an arrow.
The proposed hypothesis mentions automorphisms of
\(G'\) induced from \(G\), then writes a map from
\(G\) to \(G\). Surjectivity of the displayed products
\emph{on \(G'\)} suffices, taking precisely the
automorphisms \(\operatorname{Int}(a_i)\) there.
If one takes extensions by inner automorphisms and
imposes surjectivity only on the ambient group, consider
\[
       0\longrightarrow\mathbf Z\longrightarrow
       \mathbf Q\longrightarrow\mathbf Q/\mathbf Z
       \longrightarrow0,\qquad T=1 .
\]
Every such product on \(\mathbf Q\) is multiplication
by a positive integer and is surjective. A continuous
homomorphism from \(\widehat{\mathbf Z}\) to the discrete
group \(\mathbf Q\) has finite image and is zero, while
the image of \(1\) can be any torsion class in
\(\mathbf Q/\mathbf Z\). Thus surjectivity on \(G\)
alone does not solve the question, even in the limit.

\subsection{The geometric lemma and a twisted finite field}

We can now finish the proof interrupted on scan~77.
The proposition on scan~75 is about an action on points,
with the twist coming from automorphisms of the
\emph{algebraic group}. This last condition is used
in the geometric proof. We leave the target of the short,
uncertain marginal objection on scan~75 undecided. See
\cite[scans 75--77]{ib:montpellier46},
\cite[notes on scans 75--77]{ib:46-twists} and
\cite[cote~46, calculation~75]{ib:second-picard}.
Compare the closed orbit proof for a Steinberg
endomorphism and the argument with a topological
generator in \cite[Theorem 17.96 and Corollaries
17.97--17.98, pp.~383--384]{ib:milne-groups}.

\Needspace{6\baselineskip}
\begin{proposition}[A twisted Frobenius]\label{ib:twist-finite}
Let \(G\) be a connected algebraic group over
\(k=\mathbf F_q\), let \(L=\mathbf F_{q^n}\) and put
\(\Gamma=\operatorname{Gal}(L/k)\). For a cocycle
\(\psi\) of \(\Gamma\) in
\(\operatorname{Aut}_{L\text{-groups}}(G_L)\),
give \(G(L)\) the action
\(x\mapsto\psi_\gamma(\gamma x)\) of \(\gamma\).
Then \(H^1(\Gamma,G(L)_\psi)=1\).
\end{proposition}

\begin{proof}
Write \(\sigma\) for the \(q\)-power generator and
\(u\) for the same operation on \(G(\bar k)\).
Write \(h=\psi_\sigma\), also for its scalar extension.
On geometric points put \(T=hu\). The action of
\(\sigma^i\) on \(h\) is conjugation \(u^ihu^{-i}\).
The cocycle identity therefore gives
\[
     T^n=h(uhu^{-1})\cdots(u^{n-1}hu^{1-n})u^n
        =u^n .
\]
This is the product in the last computation on scan~76.
In using the two shorter products at the top and at
\((*)\), one must include the initial \(h\) and for the
conjugation use exponent \(-i\) on the right, where
the line following the first product has \(i-1\).
The identity follows before evaluation on points
by expanding \(\psi_{\sigma^n}=1\).

The map \(T\) on points is induced by the composition
of the base change of the \(q\)-power Frobenius of
\(G/k\) with \(h\) on \(G_{\bar k}\). Its differential
vanishes. Thus
\[
                  b\longmapsto b T(b)^{-1}
\]
is surjective by Lemma~\ref{ib:lang-relative} and
inversion for smooth \(G\). For a group scheme of
finite type use the same orbit argument. In the
square-zero proof of Corollary~\ref{ib:lang-finite}
postcompose the value determined by the reduction
with \(h\). This still gives a unique lift for every
twisted orbit map. In applying the proof after extension
of the field, compute the Frobenius value on the
projection to \(G/k\) and retain the given base
coordinate.

In particular the map on scan~77 uses an automorphism
of \(G_{\bar k}\), the group on which the formula
evaluates it. The letter \(\Gamma\) at that place
cannot supply the stated operation on \(x^{(q)}\).
The differential of the displayed map in \(b\)
at the identity is the identity.
Its image is a subgroup in the commutative case.
In general the identity for the map \(\Theta\) there is
\[
    \Theta(xy)=\Theta(x)\,
                  \operatorname{Int}(T(x))(\Theta(y)).
\]
To finish the interrupted argument one uses openness
of \emph{each} orbit as above.

For the value \(a\in G(L)\) of a cocycle at \(\sigma\)
choose a geometric \(b\) with \(a=bT(b)^{-1}\).
Condition \((**)\) on scan~76 gives
\[
             1=N_{n,T}(a)=bT^n(b)^{-1}=b u^n(b)^{-1}.
\]
Thus \(b\in G(L)\), as required.
\end{proof}

\subsection{Finding a unit in the average}

The argument on scans 73--74 begins with the extension
of scalars of an algebra over the fixed field, allowing
a twist by algebra automorphisms. The version on scans
83--85 starts with an arbitrary semilinear action. It is
helpful to keep the additive and the multiplicative
questions separate. Compare the field argument of
Hilbert and Noether in
\cite[II, Proposition 1.22 and Corollary 1.23]{ib:milne-cft},
the descent argument \cite[A.64]{ib:milne-groups} and
\cite[\S20]{ib:sa18-check}.

\Needspace{6\baselineskip}
\begin{theorem}[Units of a finite-dimensional algebra]\label{ib:twist-units}
Let a finite group \(\Gamma\) act faithfully on a field
\(K\), and by compatible semilinear ring automorphisms on
a finite-dimensional associative unital \(K\)-algebra \(A\).
For a cocycle \(f\) with values in \(A^\times\)
there exists \(y\in A\) for which
\[
             x=\sum_{\gamma\in\Gamma}f_\gamma\gamma(y)
                      \quad\text{is invertible}.
\]
Then \(f_\gamma=x\gamma(x)^{-1}\) and
\(H^1(\Gamma,A^\times)=1\).
\end{theorem}

\begin{proof}
Put \(k=K^\Gamma\), so \(K/k\) is Galois of degree
\(|\Gamma|\). Recall the argument. The automorphisms are
linearly independent as functions \(K\to K\) over \(K\).
In a shortest nonzero relation, evaluate at \(cz\) and
subtract the relation at \(z\) multiplied by the value
of one automorphism at \(c\). Choosing \(c\) where two
automorphisms differ shortens the relation. Thus for
suitable \(c_i\in K\) the matrix
\((\gamma(c_i))_{\gamma,i}\) is square and invertible,
since the columns as \(c_i\) varies span the whole
column space. For \(z\in K\)
express the column \((\gamma(z))_\gamma\) in this basis.
Acting by \(\Gamma\) permutes rows on both sides, so
the unique coefficients lie in \(k\). The \(c_i\) are
independent over \(k\) by the same matrix. There are now
as many automorphisms as the degree, as claimed.

For any semilinear space \(V\) the sums
\(\sum_\gamma\gamma(c_i v)\) are fixed and their
\(K\)-span contains \(v\), by that matrix. A
\(k\)-independent family of fixed vectors stays independent
over \(K\), by normalizing a shortest relation and applying
each \(\gamma\). Thus \(K\otimes_k V^\Gamma=V\),
without any dimension hypothesis, as indicated on
scan~84. The trace \(K\to k\) is nonzero by independence.
If \(\lambda\) has trace \(1\), every fixed vector \(v\)
is itself the sum of the translates of \(\lambda v\).

Apply this first to \(A\) and then to its additive
space with the twisted action \(z\mapsto f_\gamma\gamma(z)\).
The cocycle identity proves that these are semilinear
operators giving an action. Thus \(A=K\otimes_k A^\Gamma\)
as an algebra for the first action, and the sums in the
theorem give exactly the fixed vectors for the second.
In particular \(f_\delta\delta(x)=x\), by reindexing.
For a compatible semilinear left \(A\)-module \(M\),
multiplication by \(x\) takes \(M^\Gamma\) into
\(M_f^\Gamma\), since \(f_\delta\delta(xm)=xm\)
for \(m\in M^\Gamma\). This proves the assertion
beside the sum on scan~83.

Take a basis of \(A\) consisting of vectors fixed
for the second action. In these coordinates the
determinant of left multiplication is a polynomial over
\(K\) nonzero at the coordinates of \(1\).
Nonvanishing detects units. Surjectivity gives a right
inverse, and injectivity then makes it also a left inverse.
If \(k\) is infinite the polynomial cannot vanish on
all \(k\)-tuples, by induction using the one-variable
root bound. This gives a fixed unit.

For finite \(k\) the unit group of \(A^\Gamma\) is a
principal open of its affine space, nonempty even after
base change. It is smooth and geometrically connected.
Apply Proposition~\ref{ib:twist-finite} to this group
with trivial automorphism cocycle, using the descended
algebra. We get a unit \(x\) with \(f_\gamma\gamma(x)=x\).
Here too \(y=\lambda x\) works in the sum.
\end{proof}

In the field case on top of scan~85, linear independence
alone makes the average nonzero for some \(y\). For the
polynomial argument on scans 74 and 84 one can also see
directly why the relevant tuples of conjugates are dense
when \(k\) is infinite. In a basis of invariants for the
original action, write each coordinate of \(y\) as
\(\sum_i c_i t_i\) with \(t_i\in k\). Passing from these
parameters to their list of conjugate values is an
invertible linear change over \(K\) in each block. Hence
a polynomial vanishing on all such lists is zero.
In testing the resulting polynomial at a tuple supported
at the identity on scan~74 the required assignments
are \(A_1=1\) and \(A_\gamma=0\) for \(\gamma\ne1\),
where the transcription has \(\gamma=1\). On scan~84
one keeps just the \(\gamma_0\)-coordinate. Compare
\cite[notes on scans 74 and 84]{ib:46-twists}.
For finite \(k\), density would fail. The aside about
Poincaré's zeta-Fuchsian functions on scan~83 also
requires a distinction. An infinite sum would need a
domain of convergence and a justification of reindexing.

For a possibly infinite Galois extension in the first
formulation on scan~73 use continuous actions and cocycles,
giving \(A\) the discrete topology. An open normal subgroup
can be chosen fixing an algebra basis, its structure
constants and the finitely many cocycle values, and
on which the cocycle is trivial. Indeed the continuous
image is finite and the identity has an open inverse
image containing the identity. Intersect the finitely
many required open subgroups and take the normal core.
The invariant algebra for that subgroup has the chosen
basis over the corresponding finite extension, and the
cocycle descends to the finite quotient. The theorem
applies there. This includes the matrix algebra and
the \(\mathrm{GL}_r\) corollary.

There is a second way around the finite-field difficulty.
Milne \cite[Example 3.42(a), p.~78]{ib:milne-groups}
uses the right regular module over \(B=A^\Gamma\).
The fixed vectors \(W\) for the twisted action form
a right \(B\)-module. Scalar extension identifies
\(K\otimes_k W\) with \(K\otimes_k B\) as right
\(A\)-modules. Restriction back to \(B\) gives
the isomorphism
\(W^{\oplus d}\simeq B^{\oplus d}\),
where \(d=[K:k]\) for the finite extension.
These modules have finite length, so by Krull--Schmidt
each indecomposable occurs equally often in \(W\)
and \(B\), after cancelling the integer \(d\) in its
multiplicity. Thus an isomorphism \(B\to W\) sends
\(1\) to a fixed element which acts by an isomorphism
on \(A\) after scalar extension, hence to a unit.
The finite dimension of the algebra is important for
both proofs. This is just the issue raised by the
wording of the next proposition, on scan~85.

\section{Restriction to inertia and a Sylow subgroup}\label{ib:restriction-inertia}

Can one recognize an isomorphism of two descent data
over a single closed point? The answer depends on what
one keeps at the point. Grothendieck first keeps the
local ring and restricts to inertia. He then asks
whether the residue algebra together with restriction
to a Sylow subgroup suffices
\cite[scans 85--93]{ib:montpellier46}.
For algebras finite as modules the first test works
even in wild ramification. The second can distinguish
the trivial class and still identify two different
classes. The obstruction is already visible on a
square-zero thickening with two characters.

We use the convention of Proposition~\ref{ib:twist-test}.
If \(f,g\) are cocycles with values in the units of
a ring \(A\), put
\[
  \Delta_\gamma(x)=f_\gamma\gamma(x)g_\gamma^{-1}.
\]
This action is additive. In the composite the factors
on the right occur as
\(\gamma(g_\delta)^{-1}g_\gamma^{-1}=g_{\gamma\delta}^{-1}\).
A fixed unit is precisely an isomorphism from the datum
\(g\) to \(f\), for it satisfies
\(g_\gamma=x^{-1}f_\gamma\gamma(x)\).
With \(f\) on both sides we have the ring action
\(\gamma_f\) of scan~88. We write \(A_f\) for the ring
with this action.

\subsection{Two restrictions over a semilocal ring}

Let a finite group \(\Gamma\) act on a commutative
semilocal ring \(O\), transitively on its maximal ideals.
For one of these, \(\mathfrak m\), put
\[
 R=O_{\mathfrak m},\qquad k=O/\mathfrak m,\qquad
 D=\operatorname{Stab}_\Gamma(\mathfrak m),\qquad
 I=\ker(D\longrightarrow\operatorname{Aut}k).
\]
These are the decomposition and inertia groups
\(\Gamma_d,\Gamma_i\) of scan~85. Take a unital
associative \(O\)-algebra \(A\), finite as an
\(O\)-module, with a compatible action by ring
automorphisms, so that \(\gamma(ax)=\gamma(a)\gamma(x)\)
for \(a\in O\). Write \(B=A/\mathfrak m A\).

\Needspace{6\baselineskip}
\begin{theorem}[Restriction to inertia]\label{ib:inertia}
Both maps of pointed sets
\[
 H^1(\Gamma,A^\times)\longrightarrow
 H^1(D,A_{\mathfrak m}^{\times})\longrightarrow
 H^1(I,A_{\mathfrak m}^{\times})
\]
are injective. If \(|I|\) is invertible in \(k\),
the map from the middle set to \(H^1(I,B^\times)\)
is also injective.
\end{theorem}

The first arrow includes localization. The second uses
the local algebra itself. The further reduction to \(B\)
is struck out in the display on scan~85. In the tame
case with \(I\) acting trivially on \(B\), the last
test amounts to conjugacy of homomorphisms
\(I\to B^\times\). Triviality on \(k\) alone does not
give this description.

For the comparison with the earlier arguments see
\cite[pp.~201--204]{ib:enonces} and
\cite[pp.~228--231]{ib:enonces-four}, where the pages
numbered 84--89 correspond to scans 85--90.
There a trace-one scalar lifts a residual isomorphism
on \(D\) in the tame case. Independence of automorphisms
and a determinant over an infinite field give this
isomorphism from the test on \(I\).
We retain the weighted sum, but take it over \(D/I\)
on actual \(I\)-invariants. One needs just a
finite-dimensional part of their image in \(B\).
This gives the assertion left separately on
pp.~204 and 231 respectively, without noetherianity,
normality or faithfulness on \(O\).

\begin{proof}
We will use the following unit test throughout. An element
of a module-finite algebra is a unit if it is one modulo
each maximal ideal of the base. Indeed the cokernels of
left and right multiplication vanish by Nakayama's
lemma at every maximal ideal. Hence there are left and
right inverses, and they agree.

First suppose two classes on \(\Gamma\) give the same
class over \(D\). There is a \(D\)-fixed unit \(x\)
for \(\Delta\) in \(A_{\mathfrak m}\). Write \(x=a/s\)
with \(s\in O\setminus\mathfrak m\).
Multiplying by the product of the \(D\)-translates of
\(s\) gives the image of \(y\in A\), still a unit in the
localization. All \(\Delta_d(y)-y\) vanish there.
Choose one element outside \(\mathfrak m\) killing
these finitely many differences in \(A\), and multiply
\(y\) by the product of its \(D\)-translates. We now have
\(D\)-invariance in \(A\) and invertibility at
\(\mathfrak m\). This carries out the clearing of
denominators begun and cancelled on scan~85.

By the Chinese remainder theorem choose a scalar with
residue \(1\) at \(\mathfrak m\) and \(0\) at all other
maximal ideals. The product of its \(D\)-translates
has the same residues. Multiplying once more by this
product gives a \(D\)-fixed \(z\) for which
\[
                    \sum_{\gamma D\in\Gamma/D}
                                \Delta_\gamma(z)
\]
is \(\Gamma\)-fixed and reduces to a unit at
\(\mathfrak m\). Only the identity coset contributes
there. By transitivity and the two unit factors in
\(\Delta_\gamma\), the sum is a unit everywhere.
In particular there is no division by \(|D|\).

For the second arrow we may assume that the local
algebra is nonzero, the zero case being immediate.
Start with cocycles on \(D\).
Replacing \(f\) by \(d\mapsto u^{-1}f_d d(u)\)
with the given isomorphism \(u\) on \(I\), arrange
that \(f_i=g_i\) for \(i\in I\). Put
\[
  Q=D/I,\qquad C=((A_{\mathfrak m})_f)^I,\qquad
  h_d=g_df_d^{-1}.
\]
Then \(h_{de}=h_d d_f(h_e)\), and \(h_i=1\).
Writing \(id=d(d^{-1}id)\) shows \(i_f(h_d)=h_d\).
Hence \(h\) is a cocycle on \(Q\) with values in
\(C^\times\). The inverse of an invariant unit is
invariant. This is the inflation step of scans 88--89,
in the twisted group of units
\cite[I, \S5.8(a), p.~56]{ib:serre-gc}.
On \(C\) the action \(\Delta_d(x)=d_f(x)h_d^{-1}\)
factors through \(Q\). We seek a unit fixed for this
additive action.

Let \(k_0\) be the image of \(R^I\to k\).
This is a field, since an invariant element of nonzero
residue has an invariant inverse. In characteristic \(p>0\)
put \(q\) equal to the \(p\)-part of \(|I|\), and take
\(q=1\) in characteristic zero. Then
\[
                            k^q\subset k_0.
\]
Indeed for \(a\in R\) the polynomial
\(\prod_{i\in I}(T-i(a))\) has invariant coefficients.
Modulo \(\mathfrak m\) it is
\((T^q-\bar a^q)^{|I|/q}\). The coefficient of
\(T^{|I|-q}\) gives the assertion, since \(|I|/q\)
is a unit in \(k\). Compare
\cite[Tags 0BRF and 09EG]{picard:Stacks}.
Thus \(Q\) acts faithfully on \(k_0\). An automorphism
fixing it fixes every \(q\)-th power in \(k\), hence
every element. This proves the faithfulness needed
on scan~89 even when \(k_0\ne k\).

Write \(C_0=\operatorname{im}(C\to B)\), a
\(k_0\)-algebra with semilinear \(Q\)-action induced
by \(d_f\). In \(C_0\) take the \(k_0\)-subalgebra
generated by the images of the \(h_d\), their inverses
and all translates of these elements, with the identity.
It is stable under \(Q\) and finite-dimensional over
\(k_0\). To see the finiteness, choose a \(k\)-basis
of \(B\). The coordinates of the finite list of
generators and the multiplication constants generate
a finite extension of \(k_0\) inside \(k\), by the
power inclusion. Every word has coordinates in that
extension. This argument avoids assuming that \(C\)
is finite over \(R^I\).

By Theorem~\ref{ib:twist-units} on this subalgebra
we have a unit \(b\) there with
\(\bar h_d=b^{-1}d_f(b)\). Thus \(\Delta_d(b)=b\).
Lift \(b\) to \(v\in C\). Choose \(\lambda\in R^I\)
whose image in \(k_0\) has trace \(1\) for
\(k_0/k_0^Q\), using the field argument of that theorem.
Then
\[
                 x=\sum_{\delta\in Q}
                          \Delta_\delta(\lambda v)
                   \quad\text{has residue }b .
\]
It is fixed under \(D\), and is a unit by the local
unit test. This proves the second injection.

Finally, suppose \(|I|\) is a unit in \(k\) and the
restriction to \(I\) gives an isomorphism only over
\(B\). Lift that isomorphism as an element of
\(A_{\mathfrak m}\), and average its translates by
\(\Delta_i\) over \(I\), dividing by \(|I|\).
The residue is unchanged. This gives a unit implementing
the isomorphism on \(I\) over the local ring, as required.
\end{proof}

For the matrix case compare Lorenz
\cite[p.~2, \S\S2.5--2.6, pp.~8--10, and \S3.6, pp.~17--18]{ib:lorenz}.
He writes a right action. With
\(\gamma(x)=x^{\gamma^{-1}}\), his cocycle \(d\)
corresponds to \(f_\gamma=d(\gamma^{-1})^{-1}\).
For a commutative ring \(S\) with surjective group
trace, he identifies a cocycle in \(\mathrm{GL}_n(S)\)
with a semilinear action on \(S^n\) and uses projective
modules over the skew group ring. His maps
\(\rho'_{M,n}\) and \(\rho_{M,n}\) restrict to
decomposition and inertia at \(M\) and reduce modulo
\(M\). In comparing their neutral fibres he uses
Hilbert 90 for the residue extension. Reduction modulo
the Jacobson radical has trivial kernel by lifting an
isomorphism of projectives. In the theorem the two
actions are compared directly by \(\Delta\), and the
test that needs no assumption on the trace retains
the local algebra at inertia.

For example, let a group of order \(p\) act trivially on
\(O=\mathbf F_p[\epsilon]/(\epsilon^2)\), with \(A=O\).
Sending a generator to \(1+\epsilon\) gives a nontrivial
class with trivial reduction. It stays nontrivial if a
faithful action on the base is desired. Enlarge the
square-zero ideal by a direct summand
\(\mathbf F_p[\Gamma]\) with its regular action and
all products in the enlarged ideal zero. Projection
to \(O\) is equivariant, so a coboundary would give a
coboundary in the first example.

There is also a finiteness issue on scan~85. Its
insertion \emph{de type fini} does not specify the
module interpretation given above. The distinction
matters even over a field. In the example of
\cite[\S22]{ib:sa18-check}, also
\cite[cote~46, calculation 81]{ib:second-picard},
let \(O=\mathbf C\) with complex conjugation and take
\(A=\mathbf C[t,t^{-1}]\) with \(\sigma(t)=t^{-1}\).
Inertia is trivial. The value \(t\) defines a cocycle
since \(t\sigma(t)=1\). Units are monomials, as follows
by comparing lowest and highest exponents in a product
equal to one. Hence \(u^{-1}\sigma(u)\) has even
exponent for every unit \(u\). Finite generation as
an algebra does not suffice.

\subsection{Completion and the intervening infinitesimal quotients}

Grothendieck's approach on scans 86--87 gives more
information about approximation. Let \(\mathfrak r\)
be the Jacobson radical of \(O\). Chinese remainders
for the pairwise comaximal powers of the maximal ideals,
followed by inverse limit, give
\[
  \widehat A=\prod_{\mathfrak n}\widehat{A_{\mathfrak n}},
 \qquad
 H^1(\Gamma,\widehat A^\times)
        \simeq H^1(D,\widehat{A_{\mathfrak m}}^\times).
\]
Indeed \(\mathfrak r^n=\prod_{\mathfrak n}\mathfrak n^n\)
and \(O/\mathfrak n^n\) is local. The factors are indexed by
\(\Gamma/D\). The stabilizer is \(D\), so the occurrence
of \(\Gamma\bmod\Gamma_i\) on scan~86 needs this
interpretation by cosets of the stabilizer
\cite[notes on scan~86]{ib:46-twists}.

For the second formula restrict and project to the
factor at \(\mathfrak m\). If two cocycles become
equivalent there, transport a fixed unit for \(\Delta\)
there to every factor by \(\Delta_\gamma\). The
\(D\)-invariance makes the result well defined and
gives a fixed unit of the product. Conversely choose
\(r_{\mathfrak n}\mathfrak m=\mathfrak n\) with
\(r_{\mathfrak m}=1\). A cocycle \(c\) on \(D\)
in the first factor extends by
\[
 f_\gamma(\mathfrak n)=
 r_{\mathfrak n}\left(
   c_{r_{\mathfrak n}^{-1}\gamma r_{\gamma^{-1}\mathfrak n}}
                  \right).
\]
The two consecutive indices for \(\gamma\) at
\(\mathfrak n\) and \(\delta\) at
\(\gamma^{-1}\mathfrak n\) multiply to the index for
\(\gamma\delta\). Applying the cocycle identity for
\(c\) gives \(f_{\gamma\delta}=f_\gamma\gamma(f_\delta)\).
This proves the nonabelian Shapiro formula here.
Compare \cite[I, \S5.8(b), p.~56]{ib:serre-gc}
and the product argument in \cite[p.~203]{ib:enonces},
\cite[p.~231]{ib:enonces-four}.

\Needspace{6\baselineskip}
\begin{proposition}[Approximate isomorphisms]\label{ib:inertia-approx}
Suppose \(S=O^\Gamma\) is noetherian and \(O\)
is finite over \(S\). For two fixed cocycles with values
in \(A^\times\), equivalence modulo \(\mathfrak r^n A\)
for all \(n\ge1\) implies equivalence over \(A\).
No compatibility between the isomorphisms is needed.
In particular the map to \(H^1(\Gamma,\widehat A^\times)\)
is injective.
\end{proposition}

\begin{proof}
The contraction \(\mathfrak a=\mathfrak m\cap S\)
is the unique maximal ideal of \(S\), since every
element of \(S\) outside it is a unit at every
maximal ideal of \(O\) and has invariant inverse.
The two topologies agree. Indeed
\(\mathfrak aO\subset\mathfrak r\) and
\(O/\mathfrak aO\) is finite-dimensional over the
residue field of \(S\), with nilpotent radical
\(\mathfrak r/\mathfrak aO\).
Use the \(S\)-linear map of scan~86
\[
 \Phi:A\longrightarrow M=\prod_{\gamma\in\Gamma}A,
 \qquad x\longmapsto
           (xg_\gamma-f_\gamma\gamma(x))_\gamma.
\]
The target there written \(A^\Gamma\) is a product
in this formula. Exactness of completion on finite
\(S\)-modules identifies \(\ker\widehat\Phi\)
with the completion of the kernel
\cite[Tag 00MB]{picard:Stacks}. Thus a unit in the
completed kernel can be matched modulo
\(\mathfrak r A\) by an element \(v\) of the kernel.
It is \(v\) that gives the isomorphism over \(A\)
in the concluding formula of scan~87.

For the stronger assertion in the margin apply
Artin--Rees to \(N=\operatorname{im}\Phi\subset M\)
\cite[Tag 00IN]{picard:Stacks}. For large \(j\),
\(N\cap\mathfrak a^j M\subset\mathfrak a N\).
Take \(n\) with \(\mathfrak r^n\subset\mathfrak a^jO\)
and lift an isomorphism modulo \(\mathfrak r^n A\)
to \(x\in A\). Then \(\Phi(x)\in\mathfrak a N\),
so \(\Phi(x)=\Phi(y)\) for some \(y\in\mathfrak a A\).
Now \(x-y\) belongs to the kernel and has unit
reduction at every maximal ideal.
\end{proof}

The assumptions on \(S\) in the completion argument
are substantive. The assertion
about residue fields on scan~89 and the question marks
in the margin of scan~91 can both be tested on
Nagata's action on the dual numbers
\cite[Part I, Propositions 0.9--0.10]{ib:nagata69}.
Write \(O=k[\epsilon]/(\epsilon^2)\) in characteristic
\(p>0\). For a nonzero derivation \(\partial:k\to k\),
\[
 \sigma(a+b\epsilon)=a+(b+\partial a)\epsilon
\]
is an automorphism by the product rule and has order
\(p\), since its \(j\)-th power uses \(j\partial\).
If \(C=\ker\partial\), the invariants are
\(C\oplus k\epsilon\). The action on the residue field
is trivial, yet only \(C\) lifts to invariants.
The following two computations of \(C\) are given in
\cite[\S22]{ib:sa18-check} and
\cite[cote~46, calculations 83 and 85]{ib:second-picard}.
For \(k=\mathbf F_p(t)\) and \(\partial=d/dt\), the image of the
invariants is \(\mathbf F_p(t^p)\). Indeed differentiating
the expansion on \(1,t,\ldots,t^{p-1}\) over this
subfield kills just the constant term of the expansion.
Even the matrix case in the margin requires a lifting
condition, as is seen entry by entry. Here \(k\)
has finite degree over \(C\), so the invariant ring
is itself Artinian.

If \([k:C]\) is infinite, the square-zero ideal
\(k\epsilon\) cannot be finitely generated over the
invariant ring. Nagata obtains this case by taking
powers of individual variables as their derivatives
\cite[Proposition 0.8]{ib:nagata69}.
We use the shift of Koll\'ar
\cite[Example~12, pp.~232--233]{ib:kollar-relations}.
For \(k=\mathbf F_p(t_0,t_1,\ldots)\) put
\(\partial t_i=t_{i+1}\). To see the infinite degree
directly, suppose there were a linear relation over
\(C\) among the \(t_i\), with last coefficient one.
Apply \(\partial\) repeatedly. This shifts every
index by the same amount, fixing the coefficients.
Eventually the variable of highest index lies beyond
all the variables in those coefficients. The relation
would express it rationally in the preceding ones.

Over \(\mathbf F_p\) one can identify the constants
exactly as in the two studies above. We have
\(\ker\partial=k^p\).
In fact the monomials with finite support and exponents
less than \(p\) form a basis over \(k^p\), by clearing
denominators and sorting exponents modulo \(p\).
If \(n\) is the highest index occurring with a positive
exponent in such an expansion of \(a\), then
\(\partial a/\partial t_n\ne0\). Its multiple by
\(t_{n+1}\) cannot cancel against the other terms of
\(\partial a\), which lie in \(k^p(t_0,\ldots,t_n)\).
Consequently \(O^\Gamma=k^p\oplus k\epsilon\) for
\(\Gamma=\langle\sigma\rangle\). Its square-zero ideal
is infinite-dimensional over \(k^p\), so this invariant
ring is not noetherian and \(O\) is not finite over it.
The original local ring has length two.
For a different construction with a regular local ring
of dimension two, Giokas and Singh
\cite[Theorem 2.1, pp.~932--935]{ib:giokas}
extend Nagarajan's example to every prime characteristic.
Their shifts of coefficient variables by multiples of
\(y\) and \(-x\) preserve the forms \(a_nx+b_n y\).
The resulting chain of ideals in the invariants plays
the role of the infinitely many independent generators
here.

There is one more step of the notes to recover. When
\(O\) is local the kernel of reduction of units from
level \(n+1\) to \(n\), for \(n\ge1\), is
\[
  1+\mathfrak m^n A/\mathfrak m^{n+1}A
       \simeq (\mathfrak m^n A/\mathfrak m^{n+1}A,+),
\]
since \(2n\ge n+1\). Units lift across this square-zero
ideal. The cancelled calculation on scan~88 gives
the order of the powers needed on scan~90. The ground
field for this vector space is \(k=O/\mathfrak m\)
\cite[notes on scans 88--90]{ib:46-twists}.
For faithful residue action the additive cohomology in
positive degrees vanishes for every semilinear
\(k\)-space \(V\). Indeed for homogeneous equivariant
cochains on \(\Gamma\), use the homotopy
\[
 (s c)(g_0,\ldots,g_{j-1})=
  \sum_{a\in\Gamma} a(\lambda)c(a,g_0,\ldots,g_{j-1}),
 \qquad \operatorname{Tr}(\lambda)=1 .
\]
Equivariance follows by changing the summation index.
In \(s d+d s\) the terms deleting one of the \(g_i\)
cancel, leaving the term deleting \(a\), namely \(c\).
For the field itself Milne
\cite[II, Proposition 1.24, p.~67]{ib:milne-cft}
uses a normal basis to identify the additive module
with an induced module.
Starting from Theorem~\ref{ib:twist-units} at level one,
lift a trivialization from level \(n\). After changing
the cocycle by this lift, it takes values in the
displayed kernel, so this vanishing gives a
trivialization at level \(n+1\). Under the hypotheses
of Proposition~\ref{ib:inertia-approx} this proves
the desired vanishing over \(O\). Theorem~\ref{ib:inertia}
with \(I=1\) gives it directly.

\subsection{Which isomorphism lifts?}

Keep \(O\) local and let \(P\subset\Gamma\) have index
\(m\) invertible in \(k\). Grothendieck takes the Sylow
subgroup \(\Lambda\) for the residue characteristic,
or the trivial subgroup in characteristic zero.
The word \emph{injective} replaces \emph{bijective}
on scan~91. The proposed test is
\[
 H^1(\Gamma,A^\times)\longrightarrow
 H^1(\Gamma,B^\times)\times H^1(P,A^\times).
\]
Its two entries allow different changes of basis.
To compare them, consider for given \(f,g\) the diagram
\[
\begin{array}{ccc}
 (A^\times)^{\Delta_\Gamma} &\lhook\joinrel\longrightarrow&
 (A^\times)^{\Delta_P}\\
 \Big\downarrow\rlap{\(\scriptstyle\pi\)} &&
 \Big\downarrow\rlap{\(\scriptstyle\pi\)}\\
 (B^\times)^{\Delta_\Gamma} &\lhook\joinrel\longrightarrow&
 (B^\times)^{\Delta_P}.
\end{array}
\]
Here \(\pi\) denotes reduction, and the superscript
denotes fixed elements as a set. Equality in the two
tests gives a point at bottom left and one at top right.
The issue is whether their images can be made to agree.
The coset sum in \cite[pp.~200--201]{ib:enonces}
and \cite[pp.~227--228]{ib:enonces-four} answers
the lifting part of this question.

\Needspace{6\baselineskip}
\begin{proposition}[Matching the reductions]\label{ib:sylow-match}
The classes of \(f,g\) agree precisely when
\[
        (B^\times)^{\Delta_\Gamma}\ \cap\
        \pi\big((A^\times)^{\Delta_P}\big)
                  \ne\varnothing .
\]
Every point of this intersection lifts to a
\(\Delta_\Gamma\)-fixed unit. For a chosen
\(u\in(A^\times)^{\Delta_P}\), a point
\(b\in(B^\times)^{\Delta_\Gamma}\) belongs to the
intersection if and only if \(b\pi(u)^{-1}\) lifts
to an element of \((A_f)^P\).
\end{proposition}

\begin{proof}
A global isomorphism supplies both points. Conversely
let \(z\) be a \(P\)-isomorphism lifting a point \(b\)
of the intersection. Then
\[
     x=m^{-1}\sum_{\gamma P\in\Gamma/P}\Delta_\gamma(z)
\]
is well defined by \(P\)-invariance and fixed under
\(\Gamma\) by reindexing. All summands have residue
\(b\), so \(x\) is a unit with this residue.
Writing \(z=wu\), we have
\(\Delta_a(wu)=a_f(w)u\) for \(a\in P\).
This gives the last assertion, since any lift of a
unit of \(B\) is a unit. The same proof works for
an equivariant surjection \(\pi:A\to B'\) with kernel
contained in \(\mathfrak m A\), using \(B'\) throughout.
\end{proof}

Surjectivity of \((A_f)^P\to B\) is the sufficient
condition of the two published versions. For \(f=1\)
it follows from the condition \(A^\Gamma\to B\)
surjective in the margin. Thus under that condition
the neutral fibre is a singleton. The same lifting works
if \(f_a=t^{-1}a(t)\) on \(P\), since conjugating
ordinary invariants by \(t^{-1}\) gives the twisted
ones. For a commutative \(A\) there is no change in
the action on the ring, so the map is injective.
For \(P=1\) it is injective without this assumption.

Here is how the infinitesimal proof on scans 92--93
gives the neutral fibre under the margin hypothesis.
Suppose a cocycle is trivial on \(P\) up to equivalence
and is trivial up to equivalence modulo \(\mathfrak m^n A\).
As above work modulo \(\mathfrak m^{n+1}A\), changing
the cocycle to \(1+c_\gamma\) with \(c\) additive
in the top layer. Write \(A'\) for the algebra at this
level. On \(P\) we have
\(a(u)-u=uc_a\) with \(u\in (A')^\times\).
Choose an invariant lift \(v\) of its residue.
Then \(y=v^{-1}u\) satisfies \(y\equiv1\bmod\mathfrak m\)
and \(a(y)-y=yc_a=c_a\).
The multiplication by \(y\) disappears precisely
because the layer is killed by \(\mathfrak m\).
Use the affine action \(z\mapsto\gamma(z)-c_\gamma\)
on \(A'\). The \(m\) translates of \(y\) indexed
by cosets have a fixed average \(w\), since affine
maps preserve averages with weights summing to one.
Thus \(\gamma(w)-w=c_\gamma\). This proves the
restriction argument in the additive group directly.
Compare restriction followed by corestriction on
the \(p\)-primary component in
\cite[II, Corollary 1.33, p.~71]{ib:milne-cft}.
The average already has residue \(1\), which scan~93
arranges by adding an invariant. Hence \(wc_\gamma=c_\gamma\)
and \(w^{-1}\gamma(w)=1+c_\gamma\). This proves
the induction. Proposition~\ref{ib:sylow-match}
avoids passing from the finite levels to the ring.

In reducing the comparison of two classes to this
argument one changes the action on the algebra. The
readings \cite[\S22]{ib:sa18-check} and
\cite[cote~46, calculation 86]{ib:second-picard}
isolate this step. The question whether the original
margin suffices for arbitrary pairs in the noncommutative
case is left open in \cite[p.~201]{ib:enonces} and
\cite[p.~228]{ib:enonces-four}. The following example
gives a negative answer.

\Needspace{6\baselineskip}
\begin{example}[Two incompatible changes of basis]\label{ib:sylow-example}
Take \(\Gamma=C_3\times C_2\) with respective generators
\(s,t\), and \(P=\langle s\rangle\). Over \(k=\mathbf F_3\)
let
\[
 O=k\oplus J,\qquad J=k\epsilon\oplus k[\Gamma],
 \qquad J^2=0,\qquad A=M_2(O).
\]
Here \(\epsilon\ne0\). The group ring summand
is used only as a vector space
with the left regular action. The group fixes \(k\)
and \(\epsilon\), and acts entrywise on matrices.
The ring \(O\) is local Artinian, the action on it is
faithful, and constants give a section of
\(A^\Gamma\to B=M_2(k)\). Consider the two cocycles
\[
\begin{array}{c|cc}
     &s&t\\ \hline
 f &\begin{pmatrix}1+\epsilon&0\\0&1\end{pmatrix}
   &\begin{pmatrix}1&0\\0&-1\end{pmatrix}\\[3pt]
 g &\begin{pmatrix}1&0\\0&1+\epsilon\end{pmatrix}
   &\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\end{array}
\]
The entries are fixed, the displayed values commute,
and \((1+\epsilon)^3=1\), so these homomorphisms
are cocycles. Their reductions agree, and interchanging
the basis vectors identifies the restrictions to \(P\).

Project \(O\) equivariantly to \(k[\epsilon]/(\epsilon^2)\)
by killing the regular summand. The action on this
quotient is trivial. For a \(P\)-isomorphism the
equation \(f_s x=x g_s\) there says
\(\epsilon x_{11}=\epsilon x_{22}=0\).
Its reduction must be invertible anti-diagonal.
Conversely all four such matrices lift by constants.
For a residue isomorphism on \(\Gamma\), commuting
with \(f_t=g_t\) forces the two off-diagonal entries
to vanish, since \(2\) is a unit. All four invertible
diagonal matrices work. Thus in the lower right
corner of the diagram the images are
\[
 \left\{\begin{pmatrix}0&a\\b&0\end{pmatrix}\right\}
 \quad\text{and}\quad
 \left\{\begin{pmatrix}a&0\\0&b\end{pmatrix}\right\},
                   \qquad a,b\in k^\times .
\]
They are disjoint. In particular there is no isomorphism
over \(O\) on \(\Gamma\). In the twisted action even
the reduction of a \(P\)-invariant endomorphism must
commute with \(\operatorname{diag}(1,0)\), by the same
calculation with \(f_s\) on both sides. This exhibits
the loss of the lifting hypothesis under twisting.
\end{example}

For an invertible module the automorphisms are scalars.
The commutative conclusion thus applies to descent
of a line with a chosen basis when the invariant lifts
exist. In the example the two eigenspaces of \(t\)
remember which line received the infinitesimal
character of \(s\). Reduction erases the character,
and restriction to \(P\) erases the distinction between
the two eigenspaces.

\section{A free action with no scheme quotient}\label{ib:open-projective}

The heading on scan~94 of cote~46 announces
counterexamples to passage to the quotient. On the
following leaf Grothendieck asks what would follow if
a free action on an open of projective space had an
effective quotient \cite[scans 94--95, sheets 93--94]{ib:montpellier46}.
We take this to mean a scheme representing the fppf
quotient sheaf. There is a distinction from the affine
problem of Proposition~\ref{ib:affine-cover}. Even a
free action with an algebraic space as its quotient
can fail this test.

Two details of the text decide what can be recovered.
We read the group as \(GP(N)_S\), with \(S=\operatorname{Spec}k\).
Compare the explicit convention in
\cite[Corollary 1.8 and Remark 1.9, scan 106, site page 105]{ib:ega25}.
There \(GP(r)\) comes from a free module of rank \(r+1\)
by dividing its general linear group by scalars.
With this convention the group on scan~95 is
\(\mathrm{PGL}_{N+1}\). At a geometric point of
\(\mathbf P^N\) the stabilizer for the usual action
is the subgroup preserving a line. In a basis starting
on that line the entries below the first diagonal
entry in the first column vanish, and we divide the
invertible matrices of this form by the scalars.
The dimension is \((N+1)^2-N-1=N^2+N\).
Thus the required nonempty open is impossible for
\(N\ge1\). For \(N=0\) the group is trivial.
The subscript on the first line is less clear than
the letters \(GP\). The expansion of the group name
uses the parallel text, independently of this subscript.

The second detail is the underlined conclusion about
\(W\). The earlier reading \emph{affine} led to the
objection that an ample bundle need not make a scheme
affine, as on \(\mathbf P^1\)
\cite[scan~95]{ib:46-twists},
\cite[\S23]{ib:sa18-check},
\cite[cote~46, calculation 87]{ib:second-picard}.
The word here reads \emph{séparé}. The preceding
\emph{affine} qualifies the open subset upstairs.
Separatedness is exactly the conclusion needed for
the last sentence about the graph. The argument
applies if one allows the group and the dimension
of the representation to vary independently.

\Needspace{9\baselineskip}
\subsection{Descending the anticanonical bundle}

\begin{proposition}[The graph obstruction]\label{ib:closed-graph}
Let a smooth affine algebraic group \(G\) over an
algebraically closed field \(k\) act on \(\mathbf P^n_k\).
Suppose \(G\) has no nontrivial character
\(G\to\mathbf G_m\). Let \(V\) be a \(G\)-invariant
open on which the action is free. If the fppf quotient
\(W=V/G\) is a scheme, the descent of
\(\omega_{\mathbf P^n/k}^{-1}|_V\) is ample on \(W\).
In particular \(W\) is separated over \(k\) and
\[
           G\times V\longrightarrow V\times V,
                 \qquad(g,v)\longmapsto(v,gv)
\]
is a closed immersion.
\end{proposition}

\begin{proof}
The cases of an empty open and \(n=0\) are immediate.
The action on differentials gives a linearization of
\(L=\omega_{\mathbf P^n/k}^{-1}\), using differentials
relative to \(G\) for the action on \(G\times\mathbf P^n\).
The chain rule gives the cocycle identity. As a line
bundle \(L\simeq\OO(n+1)\), by taking determinants
in the Euler sequence. In particular there is no
need to linearize \(\OO(1)\).

The quotient map \(q:V\to W\) is an fppf \(G\)-torsor.
Indeed equality in the quotient means that locally
there is an element carrying one point to the other.
Freeness makes it unique, so it descends. Local lifts
of the quotient sections now trivialize the map.
See \cite[Tag 06PH]{picard:Stacks}, also for existence
of the quotient as an algebraic space. Since \(G\)
is affine, \(q\) is affine by descent
\cite[Tag 02L5]{picard:Stacks}. The linearization
descends \(L|_V\) to a line bundle \(M\) on \(W\).

For every nonempty affine open \(U\subset W\), the
open \(q^{-1}U\) is affine in \(\mathbf P^n\).
Its complement is the support of a reduced hypersurface.
Here is the argument for this assertion on scan~95.
Take the product \(F\) of homogeneous equations of
all codimension-one components of the complement,
using factoriality of the polynomial ring. If there are
none, start with \(F=1\). Inside \(D_+(F)\) the remaining
complement has codimension at least two. Regular functions
on \(q^{-1}U\) extend uniquely across it. On each
standard affine chart localized at \(F\), a reduced
fraction with a nonunit denominator would have a pole
along one of its irreducible factors. The extensions
therefore exist and agree. If \(F=1\) these functions
would all be constant, impossible on a nonempty affine
open of dimension \(n>0\). Otherwise \(D_+(F)\)
is itself affine and the inclusion of affine schemes
induces an isomorphism of their rings of functions.
Thus \(q^{-1}U=D_+(F)\). Compare
\cite[Tag 0BCU]{picard:Stacks}.

Put \(d=\deg F\). The section \(s=F^{n+1}\) of
\(L^{\otimes d}\), via the displayed identification,
has invariant divisor. Each \(g\in G(k)\) permutes
the reduced boundary components, and the ratio of
the two sections with that divisor is a constant unit.
The line \(ks\) in the space of sections is therefore
stable under \(G\), since \(G\) is reduced and
\(G(k)\) is dense. The action on this line is a
character, hence trivial. So \(s|_V\) descends to
a section of \(M^{\otimes d}\) with nonvanishing
open precisely \(U\). This proves ampleness, since
\(W\) is quasi-compact as the image of \(V\)
\cite[Tag 01PR]{picard:Stacks}.

For clarity, two maps from a valuation ring to \(W\)
agreeing at the generic point must agree everywhere.
Choose two sections as above whose affine opens contain
the respective closed images, and raise them to powers
so they are sections of the same bundle. The ratio
of the second to the first is regular along the first
map, its inverse along the second. They are inverse
already in the valuation ring since they are so in
the fraction field. Both maps thus land in the first
affine open and agree. The valuative criterion applies,
as the intersection of two such opens is affine
by trivializing the common power on the first.
This is the separation argument of
\cite[Tag 01PY]{picard:Stacks}.
The graph in the statement is \(V\times_W V\)
mapping into \(V\times V\), a base change of the diagonal.
\end{proof}

\subsection{A free open for a projective group}

To exhibit the obstruction we keep a projective
linear group and change the space. The example is a
comparison with the manuscript, which gives no such
pair of matrices. In the complex case Florentino
\cite[\S3, Proposition 3.2, pp.~8--9]{ib:florentino}
tests stability of tuples of two by two matrices under
simultaneous conjugation by \(\mathrm{SL}_2\).
A diagonal one-parameter subgroup sends an upper
triangular tuple towards its diagonal, and conversely
a limit after a change of basis forces such a triangular
form. The resulting condition for stability is absence
of a common invariant line. We will retain triangular
tuples with trivial projective stabilizer and compare
two limits inside the free locus.

\Needspace{6\baselineskip}
\begin{example}[Two simultaneous conjugations]\label{ib:free-matrices}
Let \(G=\mathrm{PGL}_2\) act by simultaneous conjugation
on \(M_2(k)\oplus M_2(k)\), the affine chart with
first coordinate \(1\) of
\(\mathbf P(k\oplus M_2(k)\oplus M_2(k))\) in line
coordinates. The group is smooth affine, being the
determinant open in the projective space of matrices.
It has no characters. Indeed the upper and lower
elementary unipotent groups have none since an invertible
polynomial in one variable is constant. These groups
generate \(\mathrm{SL}_2(k)\) by row operations,
and this maps onto \(\mathrm{PGL}_2(k)\) since \(k\)
is algebraically closed. Reducedness then suffices.

Take the open \(V\) where
\[
 M_2/k\,1\longrightarrow M_2\oplus M_2,\qquad
       C\longmapsto(CA-AC,CB-BC)
\]
has rank three for the given pair \((A,B)\).
A maximal minor is locally invertible, so the kernel
on matrices consists of scalars even after arbitrary
base change. Lifting a projective matrix locally to an
invertible matrix proves freeness on all test schemes.

Fix \(A\) and vary \(B\) in two ways over \(\mathbf A^1\).
\[
 A=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad
 B(u)=\begin{pmatrix}0&1\\u&0\end{pmatrix},\qquad
 B'(u)=\begin{pmatrix}0&u\\1&0\end{pmatrix}.
\]
Both paths stay in \(V\). A matrix commuting with
\(A\) is diagonal, and the entry \(1\) off the diagonal
in either second matrix forces the diagonal entries
of a commuting matrix to agree. For \(u\ne0\),
conjugation by \(\operatorname{diag}(u,1)\)
fixes \(A\) and takes \(B(u)\) to \(B'(u)\).
At \(u=0\) no diagonal change of basis interchanges
the two nonzero positions. This holds over every
field extension. The relation thus contains the
punctured path in \(V\times V\) and misses its
special point. Proposition~\ref{ib:closed-graph}
rules out a scheme quotient in every characteristic.
The fppf quotient is a nonseparated algebraic space.
\end{example}

There is an additive example of the same limit
calculation. In characteristic zero take the basic
three-dimensional representation considered by
Dufresne and Kohls
\cite[Proposition 3.1(b)(i) and Theorem 3.2(a), pp.~6--7, 10--11]{ib:dk}.
In their formula on p.~10 set \(x=x_0\), \(y=x_1\)
and \(z=2x_2\). The action becomes
\[
       a(x,y,z)=(x,y+ax,z+2ay+a^2x).
\]
On \(D(x)\cup D(y)\) it is free. The stabilizer equations
are \(ax=0\) and \(a(2y+ax)=0\), hence \(a=0\)
on both opens. This invariant open sits in the affine
chart of a projective representation by adjoining a
trivial coordinate. In the family \((u,1,0)\), the
parameter \(-2/u\) gives \((u,-1,0)\) away from zero.
At zero even the second coordinate cannot change.
This is the opposite-sign pair in the closure of the
graph for their \(n=2\). Winkelmann
\cite[Lemma 8, p.~600]{ib:winkelmann} uses just this
specialization in four dimensions over \(\mathbf C\).
In his coordinates \(x_1=x,\ x_2=y,\ x_3=z/2\),
the last coordinate changes by \(a(y^2-xz-1)\).
This extra translation makes the action free even
at \(x=y=0\), while it vanishes on the paths above.
For the equality displayed there one takes
\(a=-2/\epsilon\) in place of \(2/\epsilon\),
since \(1+a\epsilon=-1\) and
\(a+a^2\epsilon/2=0\). The nonseparation argument
is unchanged. For the invariant functions on the
four-dimensional space compare
\cite[Example 4.2, p.~7]{ib:ach}. Here the free
open of the three-dimensional representation already
suffices for Proposition~\ref{ib:closed-graph}.

Finally the character assumption matters. On
\(\mathbf A^2\setminus\{0\}\) let
\(t(x,y)=(tx,t^{-1}y)\) for \(t\in\mathbf G_m\).
This is again free in an affine chart of projective
space. Each of \(D(x),D(y)\) is a trivial torsor over
the line with coordinate \(xy\), by taking \(x=1\)
or \(y=1\) respectively. The two bases glue along
\(D(xy)\) by the identity. Thus the fppf quotient is
the line with doubled origin, a scheme. The orbits
of \((1,u)\) and \((u,1)\) agree off zero but differ
at zero. The two equations \(x,y\) now transform by
nontrivial characters, exactly where the argument
with \(F\) used triviality.

The cancelled English lines below the calculation on
scan~95 form a separate fragment. For the projective
group acting on maps in place of points we turn to
cote~57, scans 158, 160 and 162.

\section{Projective frames of a complete linear system}
\label{ib:frames}

On the projective line, what projective transformations fix
the identity map? Only the identity. What projective
transformations preserve its image? All of them. This is
the test in \cite[D02]{ib:57-curves} for the compressed
parenthesis about automorphisms in
\cite[scans 160 and 162]{ib:montpellier57}. To decide which
action is free, start with the heading on scan~157 and the choice
of a basis on scan~158 \cite[scans 157--158]{ib:montpellier57}. Grothendieck first keeps an isomorphism of
line bundles, then forgets it, then allows a class without
any chosen representative.

Write \(f:X\to S\), and assume throughout this section that
\begin{equation}\label{ib:units-universal}
       \OO_T\xrightarrow{\sim}(f_T)_*\OO_{X_T}
                      \qquad(T\to S).
\end{equation}
This makes precise the use we shall make of the word
\emph{Stein} on scan~158. Put \(V=\OO_S^r\),
\(r=N+1\ge2\), and write \(\mathbf P(E)\) for the space of
invertible quotients of \(E\). Thus
\(q:\mathbf P(V)=\mathbf P^N_S\to S\) has
\(q_*\OO(1)=V\). On scan~158 the exponent of the free
module and the superscript on projective space are both
written \(N\). We keep \(N\) for the projective dimension
in accordance with Remark~1.9 of cote~25. The bases in
the first equivalence then have \(N+1\) members.
The oblique note on change of base and the scope of
the question in the other margin are discussed in
\cite[scans 158--162]{ib:57-curves-second}.

\subsection{The isomorphism remembered on scan 158}

For an invertible sheaf \(L\) on \(X\) suppose
\(E=f_*L\) locally free of rank \(r\), with
\(E_T\xrightarrow{\sim}(f_T)_*L_T\) for every \(T\to S\).
Assume evaluation \(f^*E\to L\) surjective, so it
gives \(i:X\to\mathbf P(E)\). Following scan~158 call
\(j:X\to\mathbf P(V)\) \emph{special} here if the natural map
\begin{equation}\label{ib:complete-system}
             V\longrightarrow f_*j^*\OO(1)
\end{equation}
is an isomorphism and remains so after every base change,
with the direct image formed anew. This is completeness
of the indicated system of generating sections. The insertion \emph{very
ample} on scan~158 is unnecessary for the equivalence.
We reserve the closed immersion condition for the last
part of this section.

\Needspace{6\baselineskip}
\begin{proposition}[The two equivalences with a fixed line bundle]
\label{ib:frame-fixed}
A frame \(b:V\xrightarrow{\sim} E\) amounts to a special
map \(j\) together with an isomorphism
\(\alpha:j^*\OO(1)\xrightarrow{\sim}L\). Equivalently it
amounts to an isomorphism
\(\varphi:\mathbf P(V)\xrightarrow{\sim}\mathbf P(E)\)
and the same \(\alpha\) for \(j=\varphi^{-1}i\).
Forgetting \(\alpha\) gives isomorphisms of sheaves
\[
 \begin{aligned}
  \underline{\operatorname{Isom}}(V,E)/\mathbf G_m
  &\simeq
  \underline{\operatorname{Isom}}_S(\mathbf P(V),\mathbf P(E))\\
  &\simeq
  \{\,j\text{ special}\mid [j^*\OO(1)]=[L]\,\}.
 \end{aligned}
\]
The brackets denote equality in the fppf Picard sheaf.
The quotient on the left can already be taken as a
Zariski sheaf.
\end{proposition}

\begin{proof}
A frame gives the quotient \(f^*V\to f^*E\to L\).
Conversely take \eqref{ib:complete-system} followed by
\(f_*\alpha\). The two constructions are inverse by
adjunction and the universal property of projective
space \cite[II, 4.2.3]{ib:ega2}. In particular
\(j=\mathbf P(b)i\), so \(\varphi=\mathbf P(b^{-1})\).
For a fixed \(j\), two choices of \(\alpha\) differ by multiplication by
a unit from \(S\), by \eqref{ib:units-universal}.

Here is the lifting step for \(\varphi\). It is Theorem~1.6
and Corollaries 1.7--1.8 of the annotated typescript
\cite[scans 103--106, site pages 102--105]{ib:ega25}.
Compare \cite[Lemma 2.11 and Theorem 2.12]{ib:fpz}
for the automorphism case. On every geometric fibre
an isomorphism preserves the ample generator of the
Picard group. Indeed projective space over a field
has class group generated by a hyperplane, since its
complement is factorial, and restriction to a line
distinguishes all the powers. Thus
\(\varphi^*\OO_{\mathbf P(E)}(1)\otimes\OO_{\mathbf P(V)}(-1)\)
is trivial on each fibre.

For use over arbitrary bases, a line bundle \(B\)
on \(\mathbf P^N_T\) trivial on the geometric fibres
is the pullback of \(q_{T*}B\), which is invertible.
Over a locally noetherian base, \(H^1(\OO)=0\) on the
fibres and \(h^0(\OO)=1\) give the assertion about the
direct image by cohomology and base change
\cite[III, 7.7.5 and 7.7.10]{ib:ega32}. The evaluation
is an isomorphism on the fibres and hence everywhere.
For \(T=\Spec A\) arbitrary descend the line bundle
to a finitely generated \(\ZZ\)-subalgebra of \(A\).
One can take a finite principal affine refinement of
the standard cover and retain the coefficients for
the opens, the units and their inverses, the covering
identities and the cocycle identities. At the image
of a given point the fibre is trivial by the degree
calculation over a field. In a neighbourhood the same
base change argument gives an invertible direct image.
Remove the closed image under the projective projection
of the locus where evaluation fails to be an isomorphism.
Pulling back gives the assertion near the original point.
These local descriptions glue by pushing forward,
since \(q_{T*}\OO=\OO_T\) universally.

It follows that \(\varphi^*\OO(1)=\OO(1)\otimes q^*M\)
up to isomorphism, with \(M\) a line bundle on \(S\).
Pushing forward gives \(E\simeq V\otimes M\).
The original map is induced by this isomorphism,
as one sees by pulling back the universal quotient.
Thus \(\varphi\) locally comes from a frame, unique up
to a unit. Restrict its local isomorphism of hyperplane
bundles to \(X\). If \(\alpha\) is prescribed, there
is a unique rescaling to give \(\alpha\), again by
\eqref{ib:units-universal}. The resulting frames glue.

Finally a line bundle on \(X\) of relative class zero
comes from \(S\). Indeed fppf locally it is pulled back
from a base line, and the transition isomorphisms between
these pullbacks descend uniquely to the base by
\eqref{ib:units-universal}, after trivializing the two
base lines. Their cocycle identity descends as well.
This is the argument of
\cite[2.2--2.4]{ib:fga232} and
\cite[Lemma 99.11.3, Tag 0D24]{picard:Stacks}.
So the required \(\alpha\) exists Zariski locally if
the relative classes agree. This proves all three
descriptions after any base change.
\end{proof}

The same computation explains the degree calculation
on site pages 102--104 of cote~25. On a part of the base
where a map from \(\mathbf P(E)\) to \(\mathbf P(E')\)
has fixed fibre degree \(d\), its quotient line is
\(p^*M(d)\), for \(p:\mathbf P(E)\to S\). Assume \(E\)
of rank at least two. Generation on fibres forces
\(d\ge0\). By adjunction the data are \(M\) and a map
\[
           E'\longrightarrow M\otimes\Sym^d E
\]
whose evaluation generates \(p^*M(d)\), modulo
isomorphisms of \(M\). Indeed \(p_*\OO(d)=\Sym^d E\)
by homogeneous coordinates. For \(d=0\) the map factors
through a section over \(S\). For \(d=1\) the displayed
map must be surjective. A proper image on a fibre
would be killed by a one-dimensional quotient there,
giving a base point. Surjectivity suffices and gives
a linear closed immersion, locally the vanishing
of the coordinates coming from the kernel.

The proof also gives the determinant construction requested
in the margin of Remark~1.9. For a finite locally free \(E\)
of positive rank use the open \(D_+(\det)\) of
\(\mathbf P(\underline{\operatorname{End}}(E)^\vee)\).
The dual in the formula accords with our quotient
convention. It can be suppressed by the trace pairing
\((a,b)\mapsto\operatorname{tr}(ab)\), since transposed
matrix units give dual bases over every ring.
A point is locally an endomorphism with invertible determinant,
up to a unit. These points are precisely the sections of
\(\mathrm{GL}(E)/\mathbf G_m\) as a sheaf. Locally on
the base the determinant open is an affine standard open
of projective space, of finite presentation. It is smooth
as an open in projective space. With multiplication induced
by composition it represents the automorphism group of
\(\mathbf P(E)\), sending \(a\) to \(\mathbf P(a^{-1})\).
In rank one both groups are trivial. Compare
\cite[calculation 59 on the projective bundle]{ib:25-study}
and \cite[Proposition 2.6]{ib:fpz}.

\Needspace{6\baselineskip}
\begin{example}[A projective frame without a global matrix]
\label{ib:matrix-line}
Faber, Pardue and Zelinsky
\cite[Corollary 2.7 and \S2.4, pp.~4 and 9]{ib:fpz}
give the following example. Take
\[
 R=k[x,y]/(y^2-x^3+x),\quad \operatorname{char} k\ne2,
 \qquad I=(x,y),\qquad A=\begin{pmatrix}x&y\\y&x^2\end{pmatrix}.
\]
We have \(I^2=(x)\) since \(x=x^3-y^2\). Thus \(I\)
is an invertible ideal, with inverse \(x^{-1}I\).
The determinant generates \(I^2\), so the columns
give an isomorphism \(R^2\to I\oplus I\), as one sees
by trivializing \(I\). It gives a projective frame
over \(\Spec R\). The line \(I\) is nontrivial.
Indeed the norm of \(a(x)+b(x)y\) is
\(a^2-(x^3-x)b^2\). The two possible leading degrees
have opposite parity. A unit therefore has \(b=0\)
and is constant. A generator \(h\) of \(I\) would
satisfy \(h^2=cx\) with \(c\in k^\times\). Its norm
would have degree one, impossible by the same degree
calculation. Thus no global invertible matrix gives
this frame. Taking \(X=\mathbf P^1_R\) and \(L=\OO(1)\)
shows why the second equivalence on scan~158 uses
a section of the quotient sheaf.
\end{example}

\subsection{Forgetting the representative}

Let \(C_r\) denote the part of the fppf Picard sheaf
whose sections locally have representatives as in
Proposition~\ref{ib:frame-fixed}. Here we take \(f\) quasi-compact and quasi-separated.
The conditions descend.
In fact replacing \(L\) by \(L\otimes f^*M\) replaces
\(E\) by \(E\otimes M\) and tensors evaluation by
\(f^*M\). On overlaps these are the only changes to
consider by \eqref{ib:units-universal}. For such \(f\), direct images of quasi-coherent
modules commute with flat base change in degree zero,
by the equalizer for a finite affine cover with finite
affine refinements on the intersections. So the assertions
on representatives can also be tested after a faithfully
flat cover, applying the same test to each base change.

Write \(J\) for the sheaf of special maps to \(\mathbf P(V)\),
and \(G=\mathrm{PGL}(V)\). Use the right action
\(j\cdot a=a^{-1}j\), with \(a\) acting on the target
as above. In the first line of \(A''\) on scan~160 we
interpret a class over \(S\) as a class of lines on
\(X\) relative to \(S\), as in \(A'''\) on the same
sheet. A line on \(S\) alone would give the zero
relative class. The following is the descent implicit in
\cite[scans 158, 160, 162]{ib:montpellier57},
\cite[D01--D03]{ib:57-curves},
\cite[\S5]{ib:pic-first} and
\cite[question 646]{ib:second-picard}.

\Needspace{6\baselineskip}
\begin{theorem}[Projective frames and the relative class]
\label{ib:frame-class}
The map \(J\to C_r\) sending \(j\) to \([j^*\OO(1)]\)
is a \(G\)-torsor for the fppf topology. For \(\xi\in C_r(T)\) there is a
Brauer--Severi scheme \(P_\xi\) over \(T\) with a map
\(i_\xi:X_T\to P_\xi\), locally the map given by the
complete system. Its projective frames
\[
  \underline{\operatorname{Isom}}_T
         (\mathbf P(V_T),P_\xi)
\]
are the fibre of \(J\) at \(\xi\). Equivalently a
section of \(C_r\) over \(T\) amounts to a right
\(G_T\)-torsor \(F\) over \(T\) and an equivariant map
\(F\to J_T\), up to unique isomorphism.
\end{theorem}

\begin{proof}
Over a cover where \(\xi=[L]\), the fibre is the
sheaf of projective frames of \(E=(f_T)_*L\), by the
proposition. This sheaf is locally nonempty and the
action by precomposition is simply transitive.
Thus \(J\to C_r\) is locally surjective and
\(J\times G\to J\times_{C_r}J\) is an isomorphism.
These assertions are local in the fppf topology.
For a torsor with an equivariant map the composite to
\(C_r\) is invariant and gives \(\xi\) by descent.
The map into the fibre is an isomorphism, since it is
equivariant between torsors. This proves uniqueness.

On \(F\) take the constant projective space and the
special map given by \(F\to J_T\). Change of frame
gives descent data on both. The projective space
descends to a scheme. Indeed its anticanonical bundle
has canonical descent data as in
Proposition~\ref{ib:closed-graph}. Its direct image
is locally the module of degree \(r\) forms, compatible
with base change, and descends as a vector bundle.
The Veronese immersion given by those forms is
equivariant. Its ideal in the resulting projective
bundle descends by faithfully flat descent of modules
and maps. This constructs \(P_\xi\), and the compatible
morphisms descend to \(i_\xi\). In the chosen frame
\(\varphi:\mathbf P(V_T)\to P_\xi\) the map is
\(\varphi^{-1}i_\xi\), as required. This argument
applies to any fppf form of projective space. Compare
\cite[\S8.1]{ib:brauer-I} and
\cite[scan~41, Proposition~1]{ib:montpellier46},
\cite[N51]{ib:46-first}. Smoothness descends as well,
and the anticanonical bundle is relatively very ample.
\end{proof}

Thus in the correspondence continued on scan~162 the
torsor used with \(\underline{\operatorname{Hom}}_S\)
is over the base. The words there place it on \(X\).
Its pullback to \(X_T\) does occur, since the special
map over \(F\) has source \(X_T\times_T F\). The two
bases play different roles. Even with \(X\) fixed,
passing to a relative class can lose an actual line
bundle. The following gives an intrinsic test.

\Needspace{6\baselineskip}
\begin{proposition}[The hyperplane class on the descended space]
\label{ib:frame-lift}
For \(\xi\in C_r(T)\), the following conditions are
equivalent.
\begin{enumerate}
\item Some invertible sheaf on \(X_T\) represents \(\xi\).
\item \(P_\xi\simeq\mathbf P(E)\) for a vector bundle \(E\) on \(T\).
\item There is an invertible sheaf on \(P_\xi\) of degree
one on every geometric fibre.
\end{enumerate}
A section of \(P_\xi\to T\) suffices for these conditions.
The class \(r\xi\) always has an invertible representative.
\end{proposition}

\begin{proof}
The first condition gives the second by the construction
with \(E=(f_T)_*L\), and the second gives the third by
taking the tautological quotient. Any degree-one sheaf
is locally over a splitting cover the tautological
quotient tensored with a base line, by the fibre
calculation in Proposition~\ref{ib:frame-fixed}.
Its pullback by \(i_\xi\) therefore represents \(\xi\).
More generally on any such form \(p:P\to T\) a
degree-one sheaf \(H\) gives the isomorphism
\(P\to\mathbf P(p_*H)\) by evaluation, as one checks
on the cover. The condition in Proposition~2 of scan~41
is equivalent. Its \(r\) is the dimension of
the fibre, here \(r-1\). In our notation the line
\(H^{\otimes r}\otimes\omega_{P/T}\) has degree
\(r(\deg H-1)\) on each fibre and a line trivial on
the fibres comes from \(T\), by the same calculation
and descent. Taking the inverse canonical bundle
itself and pulling back to \(X_T\) gives the assertion
about \(r\xi\).

For a section \(s:T\to P\), normalize local degree-one
sheaves by tensoring each \(H\) with
\(p^*(s^*H)^{-1}\). The normalized sheaves have a
specified trivialization on \(s\). Two such sheaves
differ by a base line, trivialized on \(s\), and hence
are uniquely isomorphic respecting those trivializations.
These isomorphisms satisfy the cocycle law. This proves
Proposition~3 of \cite[scan~41]{ib:montpellier46}.
It gives a projective bundle. A global projective frame
is an additional choice and need not exist.
\end{proof}

The proof by duality suggested there appears in
\cite[\S0, pp.~288--289]{ib:brauer-II}, as noted in
\cite[N52--N53]{ib:46-first},
\cite[\S11]{ib:sa18-check} and
\cite[cote~46, calculations 37--38]{ib:second-picard}.
On the dual projective space a point specifies a
hyperplane. The incidence condition is invariant under
change of projective coordinates, so a section of \(P\)
cuts out a degree-one relative divisor on its dual.
Evaluation of the associated line identifies the dual as
a projective bundle. Dualize again to obtain the assertion.

For example, the real conic
\(x^2+y^2+z^2=0\) acquires the form \(\mathbf P^1\)
over \(\CC\). Its degree-one class is invariant and
gives a section of the fppf Picard sheaf over \(\mathbf R\).
It satisfies the conditions for \(C_2\). The descended
map is an isomorphism by the calculation over \(\CC\).
An actual degree-one sheaf would make the conic a
projective line over \(\mathbf R\), although it has no
real point. This realizes the suggestion at the end of
\cite[scan~47]{ib:montpellier46}. Conversely, if \(X_T\)
itself has a section over \(T\), its composite with
\(i_\xi\) supplies one on \(P_\xi\).

\subsection{The two dual spaces}

For a proper variety over a field the passage to the
target of the complete system is given by Liedtke
\cite[Lemma 3.2, Theorem 3.4 and Remark 3.5, pp.~12--15]{ib:liedtke-bs}.
One splits the class over a finite Galois extension.
Isomorphisms of its representative with its conjugates
are determined up to scalars. On the projective space
of quotients the ambiguity disappears, and the complete
map descends. Compare Grothendieck
\cite[(5.3)--(5.5), pp.~127--129]{ib:brauer-III},
who credits J.~Giraud on p.~129 for the verification
of the Brauer class. There the space with a check above
the \(P\) parametrizes divisors. To compare this with scan~160 we follow the suggestion
in \cite[N56 and N63]{ib:46-first} to calculate the two
scalar defects. We use the fppf topology. The obstruction
to lifting a general relative class lies in
\(H^2(T,\mathbf G_m)\) by the low-degree terms for
\(f_T\), since \((f_T)_*\mathbf G_m=\mathbf G_m\).
For \(C_r\) the projective frames give a finite rank
realization. Indeed endomorphism algebras of the local
bundles of sections glue by conjugation because scalars
act trivially. This gives an Azumaya algebra, that is,
an algebra locally isomorphic to a matrix algebra in
the flat topology. We need no identification of the
whole cohomology group with classes of such algebras.

Over a splitting cover let \(E=f_*L\). The map out of
\(X\) goes into \(\mathbf P(E)\). A section of \(L\)
up to a unit, nonzero on each fibre, gives locally an
inclusion of a direct summand of rank one in \(E\).
Thus its parameter space is \(\mathbf P(E^\vee)\).
The two spaces descend to \(P_\xi\) and its dual
\(\check P_\xi\). On their product the incidence
divisor is given by the composite of the universal
subline of \(E\) with its universal quotient. Its
bundle is \(\OO(1)\boxtimes\OO(1)\), which descends
even when neither factor does. Pulling back by
\(i_\xi\times 1\) gives the universal evaluation.
To obtain relative effective Cartier divisors one
must still require regularity of the sections on the
fibres, as in \cite[4.3--4.5]{ib:fga232} and
\cite[Theorem 3.13]{ib:kleiman}. For flat proper
families with geometrically integral fibres this holds
for every fibrewise nonzero section. See also the
reducible conic on p.~\pageref{ib:conic-x}.

The signs can be fixed without naming an algebra
associated to a torsor. Use the obstruction of the
hyperplane class, as in
\cite[Definition 2.17 and Theorem 2.18]{ib:liedtke-bs}
over a field. With the convention that a defect is
the composite of two transitions times the inverse
of the third, write that defect on local lines as
\[
                   u_{ij}u_{jk}u_{ik}^{-1}=c_{ijk}.
\]
Here \(u_{ij}:L_j\to L_i\) is chosen locally on an
overlap. We allow further covers of overlaps when
necessary. By \eqref{ib:units-universal} the scalar
is on the base. On the direct images \(E_i\) the
defect is the same scalar. On the duals, using
\((u_{ij}^{-1})^\vee\) on sections, it is
\(c_{ijk}^{-1}\). The tautological quotient carries
the same scalar as the bundle from which it is
taken. Equivalently the descent obstruction of
\(\OO_{P_\xi}(1)\) is that of \(\xi\), and that of
\(\OO_{\check P_\xi}(1)\) is its inverse. This last
assertion also follows from incidence. These are
identities of obstructions to lifting relative classes,
with the base \(T\) in all three cases. If the class
of the space of divisors is assigned using the lifts
acting on sections of \(L\) themselves, it is
\(c_{ijk}\). Passing to dual projective space
corresponds to passing to the opposite algebra
\cite[\S8.4]{ib:brauer-I}.

\Needspace{9\baselineskip}
\subsection{The quotient in the last line of scan 162}

\begin{proposition}[The marked and unmarked problems]
\label{ib:frame-stabilizer}
Suppose \(S\) locally noetherian and \(f\) flat and
projective, still with \eqref{ib:units-universal}.
The special maps form an open subscheme \(J\) of
the Hom scheme. Its fppf quotient by \(G\) represents
\(C_r\) as an algebraic space. On the open of special
closed immersions the action is again free. For such an immersion \(j:X_T\hookrightarrow\mathbf P(V_T)\)
the subgroup sheaf stabilizing the Hilbert point
is naturally isomorphic to
\[
        \{\,h\in\underline{\operatorname{Aut}}_T(X_T)
                  \mid h^*[j^*\OO(1)]=[j^*\OO(1)]\,\}.
\]
\end{proposition}

\begin{proof}
The graph construction of
\cite[pp.~267--268, part c]{ib:hil61}
represents maps by the open of the Hilbert scheme on
which projection of the graph to \(X\) is an isomorphism.
Immersions form an open there and are closed immersions
by properness. Write \(B\) for the Hom scheme, locally
of finite type, and \(L\) for the pullback of \(\OO(1)\)
on \(X_B\) by the universal map. To check openness we
cannot assume that \(f_*L\) already commutes with
base change. Use instead the coherent \(Q\) of
\cite[III, 7.7.6 and 7.7.9(i)]{ib:ega32}. Properness of
\(f_B\) and flatness of \(L\) over \(B\) give, universally,
\[
 (f_B)_*(L\otimes f_B^*M)
       =\mathcal{H}om_B(Q,M)
\]
naturally for quasi-coherent \(M\), with \(Q\) pulled
back on changing the base. Locally the construction
takes the cokernel of the dual of the first differential
of a finite free complex in nonnegative degrees
computing cohomology. Indeed applying
\(\operatorname{Hom}(-,M)\) to that cokernel takes
the kernel of the first differential tensored with \(M\).

The universal sections give \(Q\to V_B^\vee\).
On any fibre its dual is \eqref{ib:complete-system}.
Where it is an isomorphism on a fibre it is surjective
in a neighbourhood by Nakayama's lemma. It splits
there locally since the target is free. The kernel
is finite with zero fibre and therefore vanishes
after shrinking again. This proves openness and
shows that on this open the test holds universally,
including on nilpotent thickenings. Conversely a
special family passes the fibre test at every point
and so factors through this open. Now apply
Theorem~\ref{ib:frame-class} and the theorem on free
actions \cite[Tag 06PH]{picard:Stacks}, since \(G\)
is smooth affine of finite presentation. This answers
the quotient question for maps in the indicated
category. A scheme quotient does not follow from
freeness alone, as Example~\ref{ib:free-matrices} shows.

For the last assertion work over any further base.
A target automorphism \(a\) preserving the image
induces \(h\) with \(aj=jh\), uniquely because
\(j\) is a closed immersion. It preserves the
relative class since locally \(a\) lifts to a
linear automorphism. Conversely \(jh\) is special
and has the same relative class if \(h\) preserves
that class. The torsor statement gives a unique
\(a\) with \(aj=jh\). Uniqueness respects products
and base change. Hence this is equality of the
indicated stabilizers as functors, even on dual numbers.
\end{proof}

In the tricanonical example of Deligne and Mumford
\cite[pp.~78, 82--83]{ib:dm69}, a stable curve carries
its tricanonical bundle functorially. Every automorphism
therefore preserves the class. In testing the stabilizer
at the identity, the authors restrict an infinitesimal
projective transformation to a derivation on the curve.
Vanishing of the derivation leaves precisely the marked
stabilizer, already trivial. This explains why one can
have a finite reduced group at the Hilbert point even
though no choice of frame has a nonidentity stabilizer.
The end of the parenthesis on scan~162 is uncertain.
If it asks for trivial automorphisms of \(X\), this
suffices for the Hilbert stabilizer and is unnecessary
for the action on maps.

To see the infinitesimal distinction directly, let \(D\)
be an elliptic curve over an algebraically closed field
of characteristic \(p\ge3\), with origin \(o\). Embed
by the complete system of \(L=\OO_D(p[o])\). Removing
any subscheme of length two leaves positive degree, so
\(H^1\) vanishes by duality. Thus sections separate
points and tangent directions. Let \(a\) be a nonzero
tangent vector at the origin, regarded as a point over
\(k[\epsilon]/(\epsilon^2)\). Translation by \(a\)
is nonidentity, as one sees at \(o\). But
\(t_a^*\OO_D([o])\otimes\OO_D(-[o])\) is trivial
modulo \(\epsilon\), so has transitions
\(1+\epsilon b_{ij}\) in suitable frames. Their
\(p\)-th powers are \(1\). Consequently \(t_a^*L\simeq L\).
Proposition~\ref{ib:frame-stabilizer} gives a nonidentity
infinitesimal projective transformation preserving the
image, whereas none fixes the marked map. This is the
same square-zero calculation that gives the tangent
space of the Picard scheme in Proposition~\ref{ib:tangent}.

\section{Linear subsystems and the Picard class}
\label{ib:subsystems}

Suppose that a pencil of divisors is given without a
choice of coordinates on the pencil. Can we recover a
line bundle on \(X\) from its class? Does the pencil sit
as a line in the space of all divisors of that class?
Grothendieck draws the square for the first question
on scan~47 of cote~46. A fragment on scan~49 supplies
the argument for descending a line in that square.
The second question involves the module \(Q\) on
scan~47. Its rank can jump. This is the difficulty
singled out on scan~45
\cite[scans 43, 45, 47, 49]{ib:montpellier46},
\cite[N55--N64]{ib:46-first},
\cite[scans 43--49]{ib:46-systems}.

\subsection{Local sections and a generic section}

First distinguish the senses of \emph{locally} on scan~43.
A Brauer--Severi scheme \(p:P\to S\) of relative
dimension \(r-1\), \(r\ge2\), becomes
\(\mathbf P^{r-1}\) on an fppf cover. Isomorphisms of
the fibres here and below refer to schemes over their
residue fields unless we explicitly pass to geometric
fibres. Over any base the following are equivalent.
\begin{enumerate}
\item \(P\) is the projectivization of a vector bundle.
\item Its relative hyperplane class lifts to a line bundle.
\item The obstruction of that class vanishes in
\(H^2_{\mathrm{fppf}}(S,\mathbf G_m)\).
\end{enumerate}
Indeed \(p\) satisfies \eqref{ib:units-universal}, as one
can check after splitting. Apply the low-degree sequence
of Section~\ref{ib:frames} and evaluation as in
Proposition~\ref{ib:frame-lift}. Local sections for the
Zariski topology give a local projectivization by the
same proof. On a general base the issue is to make the
degree-one lines agree. For the fppf topology the
existence of local sections already follows from the
hypothesis on \(P\).

\Needspace{6\baselineskip}
\begin{proposition}[The generic splitting test]
\label{ib:generic-split}
Suppose \(S\) is locally noetherian and every scheme \'etale
over \(S\) is locally factorial. This includes regular
locally noetherian \(S\). The three conditions above are then
equivalent to each of the following.
\begin{enumerate}
\item \(P\) has Zariski local sections.
\item Over each generic point of \(S\), \(P\) has a point.
\end{enumerate}
\end{proposition}

\begin{proof}
A vector bundle is locally free. Restricting local
sections to generic fibres gives rational points. For the return
implication we give two proofs. First assume \(S\)
noetherian and use the injectivity theorem in
\cite[1.4, 1.6--1.10, pp.~291--293]{ib:brauer-II},
as suggested in \cite[N55]{ib:46-first}. Associate to
\(P\) the matrix algebra descended by conjugation
from a projective frame. The projective linear group
is the automorphism sheaf of the matrix algebra
\cite[5.10--5.11]{ib:brauer-I}. To recall the local
argument, an automorphism sends the matrix units to a
new set of matrix units. The new diagonal idempotents
split the free module into isomorphic summands of
rank one. Locally choose a basis for the first. Its
images by the first column give a basis in which the
new units are the old ones. Conjugating matrices
differ by a scalar. Thus we can work in the \'etale
topology, by the splitting argument below. The class
of the algebra vanishes exactly when the projective
transitions lift to vector bundle transitions. This
is the lifting problem above, up to inversion if one uses
the opposite algebra. We will apply the obstruction
sequence in the \'etale topology, where we have
splitting frames. Vanishing there will produce an
actual vector bundle.

Here is the cohomological argument for injectivity.
The components of \(S\) are disjoint, since the local
rings are domains. Work on one, with generic point
\(j:\eta\to S\). On the small \'etale site there is
an exact sequence
\[
  1\longrightarrow\mathbf G_m\longrightarrow
     j_*\mathbf G_m\longrightarrow
     \bigoplus_{x\in S^{(1)}}(i_x)_*\ZZ
     \longrightarrow0 ,
 \qquad i_x:\Spec\kappa(x)\longrightarrow S .
\]
The arrow takes valuations. On every \'etale chart
Weil divisors are locally principal by hypothesis, and
a rational function with zero divisor is a unit.
Here \(S^{(1)}\) denotes the points of codimension one.
The first cohomology of the sum is zero. Indeed Leray
injects the first cohomology of each summand into
\(H^1(\kappa(x),\ZZ)=0\), since a continuous homomorphism
from a profinite group to \(\ZZ\) has finite image.
One may pass to the sum as in
\cite[proof of 1.4]{ib:brauer-II}. In degree one this
also follows by trivializing a torsor on a finite
cover by quasi-compact \'etale charts. Their overlaps
are quasi-compact, so the transition sections use only
finitely many summands. Finally \(R^1j_*\mathbf G_m=0\),
as the generic fibres of the affine \'etale charts
are finite unions of spectra of fields. The sequence
and Leray give injections
\[
 H^2_{\mathrm{\acute et}}(S,\mathbf G_m)
  \lhook\joinrel\longrightarrow H^2_{\mathrm{\acute et}}(S,j_*\mathbf G_m)
  \lhook\joinrel\longrightarrow H^2_{\mathrm{\acute et}}(\eta,\mathbf G_m).
\]
A point splits the generic projective space by the
section argument. The obstruction therefore vanishes,
and the vector bundle descends. For the regular case
use preservation of regularity by \'etale morphisms
and factoriality of regular local rings
\cite[Tag 0AG0]{picard:Stacks}.

For a geometric proof allowing a locally noetherian
base, again work on an integral component. Such
components are open, since the base is locally
noetherian with local rings which are domains.
Choose one hyperplane in the split generic fibre.
Take its schematic closure in \(P\). This construction
commutes with passage to an \'etale splitting chart:
the inclusion from the generic hyperplane is
quasi-compact and one applies flat base change to the
ideal of the schematic image
\cite[Tag 081I]{picard:Stacks}. Over an integral chart
the generic point lies above the original generic point,
and the base change of the generic field is the field
of the chart, since the chart is \'etale. Here we may
take affine charts. Thus one has the closure of a
single hyperplane in a projective space over the chart.
It is an integral closed subscheme of codimension one,
as the local ring at its generic point is unchanged
on passing to the generic fibre. The projective space
is locally factorial, by the polynomial ring theorem
over each factorial local ring and localization.
Hence the closure is Cartier there
\cite[Tag 0AGA]{picard:Stacks}. Its ideal is therefore
invertible already on \(P\) by descent
\cite[Tag 05B2]{picard:Stacks}. The associated line has
fibre degree one everywhere, by local constancy of
the Hilbert polynomial on each chart and its value at
the generic point. This gives the desired projective
bundle.
\end{proof}

\paragraph{The short corollary on scan 43.}
The beginning of the word before \emph{triviality} is
overwritten. For the reading \emph{local isotriviality}
there is a precise comparison in
\cite[3.4, 5.7--5.9, 5.13--5.14]{ib:brauer-I}.
One can first take a Zariski neighbourhood of any
point and then a finite \'etale surjection on which
the projective space is trivial. This works over an
arbitrary base. We give the Auslander--Goldman argument
from that expos\'e.

Let \(\mathcal A\) be the algebra of degree \(r\) just
used. At the point choose an element of its fibre with
separable reduced characteristic polynomial. Over an
infinite residue field this follows by avoiding the
zero locus of the discriminant. It is a nonzero
polynomial, as is seen on diagonal matrices over an
algebraic closure. Over a finite field the algebra is a
matrix algebra by Wedderburn's theorem. Use multiplication
by a generator of the field extension of degree \(r\).
Lift the element to a local section of \(\mathcal A\).
Its characteristic polynomial \(h\) in a splitting
frame is invariant by conjugation and hence descends.
Shrink so that the discriminant is a unit.

Adjoin a root \(u\) by the finite \'etale cover
\(\Spec(\OO_S[t]/h)\) on that neighbourhood.
The factor \(t-u\) is coprime to \(h/(t-u)\).
The corresponding idempotent, evaluated on the lifted
element, has rank one in every geometric matrix fibre.
Its quotient onto its image in a splitting frame gives
a section of the projective space of quotients. The
quotient is equivariant under conjugation, so this is
a section over the cover. Thus \(P\) there is a projective
bundle. The vector bundle is free over the semilocal
ring obtained from the local ring of the initial point
by this finite extension. Indeed one can lift bases at
the finitely many maximal ideals simultaneously and use
Nakayama's lemma. The basis extends after shrinking the
original neighbourhood, by finite presentation and
finiteness of the cover. This proves local isotriviality.
The construction gives no section over the original
generic field in general.

\subsection{The square on scan 47}
\label{ib:sub-incidence}

Let \(f:X\to S\) satisfy \eqref{ib:units-universal}.
Return to the fppf local description at the foot of
scan~43. We follow the selected text for the topology.
A second reading records fpqc, and on scan~45 the
marks of duality vary
\cite[scans 43, 45]{ib:46-systems}.
We specify the direction by writing \(B\) for the
parameter space and \(B^\vee\) for the target of the
map from \(X\) when the system has no base points.

We use the following features of a linear system of
relative effective Cartier divisors. It has a nonempty
projective space of parameters on each geometric fibre.
There is a family \(\mathcal D\) on \(X\times_S B\)
which, fppf locally on \(S\), is given by the linear
combination of a basis of the system with the homogeneous
coordinates of the parameter. In particular \(B\) is
a Brauer--Severi scheme. Over such a cover its description,
with projections \(a,b\), is
\begin{equation}\label{ib:parameter-square}
\begin{gathered}
\begin{array}{ccc}
 X\times_S B &\xrightarrow{\ b\ }& B=\mathbf P(E)\\
 {\scriptstyle a}\downarrow &&\downarrow{\scriptstyle p}\\
 X&\xrightarrow{\ f\ }&S ,
\end{array}\\
       \OO(\mathcal D)\simeq a^*L\otimes b^*\OO_{\mathbf P(E)}(1).
\end{gathered}
\end{equation}
The basis is local. In this convention the module of
combinations is \(E^\vee\), and the section in the
formula corresponds to \(f^*E^\vee\to L\). Here and
below we allow tensoring the two factors by opposite
base lines. The local classes of \(L\) agree in the
Picard sheaf, since their pullbacks agree over \(B\)
and \(B\to S\) is an fppf cover. Denote the class by
\(\xi\). This is the map \(\lambda\) on scan~45.

\Needspace{6\baselineskip}
\begin{proposition}[The parameter of a subsystem]
\label{ib:sub-lift}
The class \(\xi\) is represented by a line bundle on
\(X\) if and only if \(B\) is a projective bundle.
For any representative \(L\) there is a unique line
\(H\) on \(B\), up to unique isomorphism with its
displayed identification, such that
\[
 b^*H \simeq \OO(\mathcal D)\otimes a^*L^{-1}.
\]
It has degree one in the split description and gives
\(B\simeq\mathbf P(p_*H)\). A section of \(X\to S\)
suffices for these conclusions.
\end{proposition}

\begin{proof}
Suppose \(L\) is given. The right side in the formula
is the line \(M\) of scan~49. It is locally a pullback
from \(B\). Indeed the local line on \(X\) in
\eqref{ib:parameter-square} differs from \(L\) locally
by a base line, by the definition of the Picard sheaf.
For lines \(H_1,H_2\) on \(B\),
\[
 b_*\underline{\operatorname{Hom}}(b^*H_1,b^*H_2)
       =H_1^{-1}\otimes H_2
\]
by trivializing the lines and applying
\eqref{ib:units-universal}. This is valid on every
overlap. The gluing maps for \(M\) therefore come
from unique gluing maps for the local lines on \(B\).
They satisfy the cocycle law by faithfulness. Descent
of invertible modules \cite[Tag 023T]{picard:Stacks}
gives \(H\), canonically \(b_*M\) by the same calculation.
This proves the assertion of scan~49 without assuming
in advance that direct image of an arbitrary line
commutes with base change. Evaluation works as in
Proposition~\ref{ib:frame-lift}. For a system of rank one
\(B=S\) and \(p_*H=H\) already.

Conversely, if \(B\) is a projective bundle, take a
tautological line \(H\). On the cover in
\eqref{ib:parameter-square} it agrees with the parameter
line up to a line from the base. This follows by the
degree calculation in Proposition~\ref{ib:frame-fixed},
and is automatic for projective dimension zero.
Now \(\OO(\mathcal D)\otimes b^*H^{-1}\) comes locally
from \(X\). Apply the same proof to \(a\), a projective
bundle, to obtain \(L\) on \(X\). Finally a section of
\(X\) allows one to normalize local representatives
of \(\xi\) along it. Their identifications respecting
the normalization are unique by \eqref{ib:units-universal}
and hence glue.
\end{proof}

This proves the lifting criterion even for a system
with base points. A section of \(X\) is used for normalization.
No choice of an individual divisor in the system is
needed. The cancellation
of twists in \eqref{ib:parameter-square} also identifies
the obstruction of the parameter hyperplane class with
the inverse of the obstruction of \(\xi\), just as for
the complete system. In the margin on scan~47 flatness
has been struck out. The calculation of \(M\) needs only
the stated local form and universal functions. The
existence of a module representing sections is a
different assertion
\cite[N64]{ib:46-first},
\cite[scan~49]{ib:46-systems},
\cite[cote~46, question 12]{ib:second-picard}.

\subsection{The image inside the complete system}

Assume now that \(f\) is proper, flat and of finite
presentation, still with \eqref{ib:units-universal}.
For a representative \(L\) there is a finitely presented
module \(Q_L\) on \(S\) characterized by
\begin{equation}\label{ib:q-system}
 \underline{\operatorname{Hom}}(Q_L,N)
     \simeq f_*(L\otimes f^*N)
\end{equation}
for quasi-coherent \(N\), compatibly with arbitrary
base change. See Grothendieck
\cite[4.3--4.5, pp.~153--154]{ib:fga232},
\cite[7.7.5--7.7.6, 7.7.9]{ib:ega32}
and Kleiman \cite[3.10, Theorem 3.13]{ib:kleiman}.
Here is a construction over arbitrary bases. The
complex \(Rf_*L\) is perfect and commutes with derived
base change \cite[Tags 0A1H and 0B91]{picard:Stacks}.
In this result flatness makes the tensor with \(L\)
exact over the base. Over a noetherian affine base one
uses finiteness for proper direct image and finite Tor
amplitude, and the general case follows by descent of
the finitely presented data to a noetherian ring.

Locally take a bounded complex of finite free modules
representing \(Rf_*L\). Over the residue field there
is no negative cohomology. Splitting off pairs joined
by a unit entry in the differential near the point
removes all negative terms. For the remaining complex
\(C^0\to C^1\to\cdots\) put
\[
              Q_L=\operatorname{coker}
                     \big((C^1)^\vee\to(C^0)^\vee\big).
\]
Then \eqref{ib:q-system} follows by taking the kernel
in degree zero after tensoring by \(N\), by the
projection formula. Equivalently, on an affine base use
the base change to the square-zero algebra
\(\OO_S\oplus N\) and take the summand with coefficients
in \(N\). Uniqueness in \eqref{ib:q-system} glues these
local constructions. Cokernels commute with base change.
This proof explains why replacing \(Q_L\) by
\((f_*L)^\vee\) requires care.

\Needspace{6\baselineskip}
\begin{proposition}[Linearity of the parameter map]
\label{ib:linear-parameter}
With these hypotheses and a choice of \(L\) representing
\(\xi\), put \(E=p_*H\) as in
Proposition~\ref{ib:sub-lift}. The map to the complete
space of sections up to scalar is the closed immersion
\[
                  B=\mathbf P(E)\longrightarrow\mathbf P(Q_L)
\]
defined by a surjection \(Q_L\twoheadrightarrow E\).
\end{proposition}

\begin{proof}
The equation of \(\mathcal D\) gives a section of
\(a^*L\otimes b^*H\). Apply \eqref{ib:q-system}
over \(B\). One obtains \(p^*Q_L\to H\), surjective
because on every geometric fibre over a parameter the
equation is regular and thus nonzero. Its adjoint is
\(Q_L\to E\). At any geometric point of \(S\), if
the image were proper, a one-dimensional quotient of
\(E\) killing it would give a parameter at which the
first map vanished. Thus the adjoint too is surjective
by Nakayama's lemma. Its projectivization is a closed
immersion, since the map of symmetric algebras is
surjective. By adjunction its tautological quotient
is the map with which we started.
\end{proof}

The insertion over \emph{morphism} on scan~47 is short.
The selected reading gives a monomorphism. The readings
in \cite[scan~47]{ib:46-systems} also record a possible
abbreviation for \emph{canonical}. The proof gives both
properties with the indicated data. The degree-one
input is essential to the proof
\cite[N61--N62]{ib:46-first},
\cite[cote~46, question 11]{ib:second-picard},
\cite[\S11]{ib:sa18-check}.
For \([u:v]\mapsto [u^2:uv:v^2]\) the image is the
conic \(Z_1^2=Z_0 Z_2\). The charts \(Z_0\ne0\) and
\(Z_2\ne0\) recover the two affine coordinates on the
line and cover the conic. This is a closed immersion
in every characteristic, yet the hyperplane line
pulls back to \(\OO(2)\). A proper linear subsystem
also shows why surjectivity of the map of parameter
spaces cannot be required. On \(\mathbf P^1\) the
pencil spanned by \(u^2,v^2\) is a line in the plane
of all quadratic forms.

\subsection{The Grassmannian and the warning about descent}
\label{ib:warning-systems}

We can now specify the scope of the representability
assertion in part (c) on scan~45. Keep the hypotheses
of \eqref{ib:q-system}. Over a given class consider
linear systems up to isomorphism of their parameter
spaces carrying one family to the other. We take
systems of rank \(r>0\), that is, projective dimension
\(r-1\), requiring \emph{every} member on every
geometric fibre to be an effective Cartier divisor.
In particular the generators of the system are linearly independent
on every fibre. For geometrically integral fibres linear independence
suffices for regularity of all these combinations.

\Needspace{8\baselineskip}
\begin{theorem}[Descent of the Grassmannian of systems]
\label{ib:grassmann}
For \(\xi\) in the relative Picard sheaf over \(S\)
the systems of rank \(r\) over \(\xi\) form an algebraic
space. Where \(\xi=[L]\), it is an open subscheme of
the Grassmannian of locally free quotients of \(Q_L\)
of rank \(r\). For geometrically integral fibres it is
the whole Grassmannian there.

If some positive multiple of \(\xi\) is represented by
a line bundle Zariski locally on \(S\), the Grassmannians
themselves descend to a scheme, locally projective
over \(S\), and the systems form an open subscheme.
This applies in particular to projective \(f\).
All assertions apply after change of base, with the
class and the hypotheses taken over the new base.
\end{theorem}

\begin{proof}
First fix \(L\). By Proposition~\ref{ib:linear-parameter}
a family gives a quotient \(Q_L\twoheadrightarrow E\).
Conversely, on \(\mathbf P(E)\) take the tautological
quotient of \(Q_L\) and apply \eqref{ib:q-system}.
The resulting section has the required linear form.
Keep the quotient if the section is regular on each
geometric fibre of \(X_{\mathbf P(E)}\to\mathbf P(E)\).
It then cuts out a relative effective Cartier divisor.
Indeed one uses the local criterion for flatness for a
single element on a flat algebra of finite presentation
\cite[Tag 062Y(3)]{picard:Stacks}. At a zero, regularity
of the equation on the fibre gives a neighbourhood
where the equation is regular and the quotient flat
over the base. This condition persists under base
change. The two constructions are inverse. The line
\(H\) and the quotient are recovered by descent from
the equation with its line, so changing a presentation
has no effect. Nor is there a residual automorphism of
the parameters, since the parameter map into
\(\mathbf P(Q_L)\) is a monomorphism.

Write \(G=\operatorname{Gr}_r(Q_L)\) and \(E\) now
for the universal quotient. To construct \(G\), present
\(Q_L\) locally as a quotient of a finite free module.
In the usual Grassmannian impose the vanishing of the
relations in the universal quotient. These are closed
conditions. The usual charts choose \(r\) generators
mapping to a basis \cite[Tag 089T]{picard:Stacks}.
In particular the determinant of the quotient gives
a closed immersion
\[
             G\lhook\joinrel\longrightarrow
                    \mathbf P(\textstyle\bigwedge^r Q_L).
\]
Indeed for a free source, on the chart of an invertible
minor put its columns equal to the identity matrix.
The other entries are then signed ratios of minors.
Each remaining normalized minor must equal the
determinant formed from these entries, and these
equations suffice on the chart. This proves the
closed immersion for the free source. For \(Q_L\)
one restricts to the closed locus of the relations,
where the alternating quotient factors through
\(\bigwedge^r Q_L\).

On \(X\times_S\mathbf P_G(E)\) the locus of regularity
on the fibres over \(\mathbf P_G(E)\) is open by the
local criterion just used. The composite to \(G\)
is proper. Removing the image of the closed complement
therefore gives precisely the open for the systems.
Over integral geometric fibres each nonzero section
is regular, so no removal is needed. With universal
functions alone the section \(x\) on the conic \(xy=0\)
in \(\mathbf P^2\) must be removed from the rank-one
space (see p.~\pageref{ib:conic-x}). For higher ranks one
must exclude even a system containing that member.

For a general \(\xi\) choose representatives fppf
locally. A change \(L\mapsto L\otimes f^*M\) by a
base line induces
\begin{equation}\label{ib:system-change}
       Q_L\longmapsto Q_L\otimes M^{-1},
       \qquad E\longmapsto E\otimes M^{-1}.
\end{equation}
This follows by applying \eqref{ib:q-system} with
\(M\otimes N\). It preserves the quotient parameter,
the universal divisor and the open condition.
Isomorphisms between representatives may have to be
chosen on a further cover. Their scalar ambiguity
acts trivially on the quotient functor. The resulting
isomorphisms of Grassmannians thus agree on overlaps
and satisfy the cocycle law. Families also descend:
the form of projective space descends by the
anticanonical argument of Theorem~\ref{ib:frame-class}
and the relative divisor by descent of its ideal.
There is no choice in the descent maps for a given
system, by the monomorphism proved above. The
Grassmannians descend as algebraic spaces by
\cite[Tag 0ADV(2)]{picard:Stacks}. They have finite
type over the charts of the base. The invariant open
therefore also descends.

Here one meets the warning on scan~45. If \(Q_L\)
is not locally free, one cannot simply repeat the
anticanonical argument for a smooth projective bundle.
Instead suppose \(m\xi=[K]\) for a positive integer \(m\),
working Zariski locally. For each representative \(L\)
there is a base line \(N_L\) with
\[
             f^*N_L\simeq L^m\otimes K^{-1}.
\]
It is canonically the direct image of the right side,
by the same descent as for \(M\) on scan~49. The change
in \eqref{ib:system-change} tensors \(N_L\) by \(M^m\).
Thus the following quotient is unchanged:
\[
  \big(\textstyle\bigwedge^r Q_L\big)^{\otimes m}
                  \otimes N_L^{\,r}
       \twoheadrightarrow
     (\det E)^m\otimes N_L^{\,r}.
\]
More precisely its source is on the base chart and
is pulled back to \(G\) in this display. Each side
has scalar exponent \(-rm+mr=0\), so the maps of
sources on overlaps are independent of the chosen
identifications and satisfy descent. The source
descends to a finitely presented module by
\cite[Tag 023T]{picard:Stacks}. The displayed map
embeds \(G\) as a closed subscheme of its projectivization.
It is the determinant immersion followed by the
degree \(m\) Veronese immersion and the linear
immersion for the quotient of a tensor power by its
symmetric power. For a presented module the Veronese
argument reduces to the free case by restriction,
or one takes the subalgebra in degrees divisible by
\(m\) in its symmetric algebra. Its Proj is unchanged,
as one sees on the charts given by \(m\)-th powers
of generators. The ideals of the local images now
descend by the same module theorem. This proves
effectivity as a scheme.

For projective \(f\) the needed multiple exists by
the determinant calculation below. Compare
\cite[Corollary~4.4]{ib:fga232}, which invokes finite
flat quasi-sections for the rank-one parameter, and
\cite[(5.4) and Corollary~(5.5), pp.~128--129]{ib:brauer-III},
which uses sufficiently ample twists to realize the
obstruction by a Brauer class.
\end{proof}

\paragraph{Which multiple suffices?}
The following argument uses the alternating determinant
of Knudsen and Mumford
\cite[Propositions 3--4 and Theorem 2, pp.~38--43]{ib:km-det}.
The weight calculation for curves occurs in Melo and
Viviani \cite[(6.1), Lemma~6.2 and Corollary~6.3]{ib:mv-weight}.
They apply it to the gerbe over the rigidified universal
Jacobian. Here we can apply it to any test scheme with
its class \(\xi\).

\Needspace{6\baselineskip}
\begin{proposition}[Multiples represented by line bundles]
\label{ib:system-weight}
Suppose \(f\) is proper, flat and of finite presentation
and satisfies \eqref{ib:units-universal}. Let \(F\) be a vector bundle on \(X\). On any part of the
base on which
\[
                     d=\chi(X_s,L_s\otimes F_s)
\]
is constant, \(d\xi\) is represented by a line bundle.
Here \(L_s\) is read on a geometric fibre.
The integer is locally constant. If there is a system
of rank \(r\) over \(\xi\), then \(r\xi\) too has a
representative. In particular \((r,d)=1\) suffices
for that system to have a split parameter.
\end{proposition}

\begin{proof}
For a local representative put
\(D_L=\det Rf_*(L\otimes F)\).
The complex is perfect and compatible with change of
base by the same result used for \eqref{ib:q-system}.
Its virtual rank \(d\) is the alternating sum of the
ranks of the terms in a finite locally free complex.
It is locally constant, independent of the representative
on each geometric fibre and therefore locally constant
on the base, since fppf covers are open. Under a change
by \(M\) the determinant is tensored by \(M^d\), by
taking determinants term by term. The isomorphism is
compatible with changes of resolution by the determinant
functor. See also Section~\ref{ib:det-origins}.
Consequently
\[
                   L^d\otimes f^*D_L^{-1}
\]
descends. The two scalar actions cancel, even if an
identification of representatives is changed on a
refinement. This proves the first assertion. For a
given system use \(L^r\otimes f^*(\det E)\) instead,
by \eqref{ib:system-change}. Taking tensor products
and inverses proves the assertion for relatively prime
integers by Proposition~\ref{ib:sub-lift}.

If \(f\) is projective, take \(F\) to be a high power
of a relatively very ample line. At a given geometric
point the twist of \(L_s\) has vanishing higher
cohomology and is generated by its sections by Serre's
theorem. The fibre is nonempty by universal functions.
Thus \(d>0\) there, and hence on a neighbourhood.
This finishes the projective case of
Theorem~\ref{ib:grassmann}.
\end{proof}

Over a finite locally free surjective quasi-section of
rank \(e\) one may instead take the determinant of the
direct image of the restriction of \(L\) to that
quasi-section. It changes by \(M^e\). This explains
the role of the quasi-sections in the proof indicated
in the Bourbaki expos\'e. For a smooth proper curve of
genus \(g\) with \(L\) of degree \(b\), the choices
\(\OO_X,\omega_{X/S}\) give \(b+1-g\) and \(b+g-1\).
Thus the greatest common divisor of \(r,b+1-g,2g-2\)
suffices in the presence of the system. Indeed the order of the obstruction divides
each of these integers. For example
the obstruction vanishes for a pointed curve whatever
the common divisor.

\paragraph{The canonical section.}
The assertion about \(\lambda\) on scan~45 needs a
convention about rank zero
\cite[N58--N59]{ib:46-first}.
For the positive ranks alone there cannot be such a
section on the entire Picard functor. Already
\(\OO_{\mathbf P^1}(-1)\) has no nonzero sections.
If one includes the quotient of rank zero \emph{over
each specified class}, one obtains a copy of the
Picard sheaf by taking \(Q_L\to0\) locally. The class
must be retained. The empty family by itself has lost
it. This part is open and closed since ranks are locally
constant. Hence representability by a scheme of the
disjoint union over all ranks in this convention implies
the same for the Picard sheaf. Conversely, if the Picard
sheaf is a scheme, apply Theorem~\ref{ib:grassmann}
to its universal class, which need have no global
representative. For projective \(f\) this gives
representability by a scheme of the union. Under the
proper flat hypotheses alone the proof gives algebraic
spaces, both for the Picard sheaf
\cite[Tag 0D2C]{picard:Stacks} and for the systems.
For the latter assertion one applies the theorem over
an \'etale presentation and descends. We have not
deduced the stronger scheme conclusion in that
generality. The diagonal note on scan~45 mentions
projectivity and a henselian local base. Its remaining
conditions and their logical connection are uncertain
\cite[N60]{ib:46-first}, \cite[scan~45]{ib:46-systems}.
We do not take projectivity as a consequence of that
note.

\Needspace{9\baselineskip}
\subsection{How far can one drop flatness?}

\begin{example}[A point on the generic fibre and a line on the special fibre]
\label{ib:nonflat-system}
The margin on scan~47 and the argument on scan~49 lead
to a test of the flatness hypothesis in
\cite[Theorem~4.3 and Corollary~4.4]{ib:fga232}.
Let \(A=k[t]\) for a field \(k\), \(S=\Spec A\), and take
\[
  X=V(tZ)\subset\mathbf P^2_S
     \quad [U:V:Z],\qquad L=\OO_X(1).
\]
The projection \(f\) is projective of finite presentation
with a section \([1:0:0]\). Its fibres are geometrically
integral. Away from the origin they are projective lines.
At the origin the fibre is the whole plane. We have
\eqref{ib:units-universal}, but no \(Q_L\) as in
\eqref{ib:q-system}. Over the class \([L]\), the
functor of relative effective Cartier divisors, required
as usual to be flat over the test scheme, is represented
by
\[
        \mathbf P^1_{D(t)}\ \amalg\ \mathbf P^2_{V(t)}
                    \longrightarrow S .
\]
Both spaces here parametrize hyperplanes in the
corresponding fibres. In particular this morphism
is not proper.
\end{example}
\begin{proof}
Over any \(A\)-algebra \(B\) the ideal on
\(\mathbf P^2_B\) is the image of
\[
               (tB)\otimes_B\OO(-1)
                      \xrightarrow{\ Z\ }\OO .
\]
This arrow is injective, as one sees in each coordinate
chart. Thus the ideal has zero cohomology and
\(H^0(X_B,\OO)=B\). After twisting by one the map on
global sections is \(tB\to B^3\) into the last
coordinate. These calculations with arbitrary
coefficients follow from the monomial calculation
of \cite[Tag 01XT]{picard:Stacks}. In the coordinate
cover the monomials of degree \(-1\) contribute
neither global sections nor classes with all three
exponents negative. Each remaining summand is
contractible by adding or deleting an index with
nonnegative exponent. In particular
\[
               H^0(X,L)= A^2\oplus A/(t).
\]
The injection \(A\xrightarrow{t}A\) induces a
noninjective map on this module. The functor in
\eqref{ib:q-system} therefore fails left exactness.

Let a divisor be given over \(T\to S\) and take a
point \(s\) of \(T\) over the origin. Its fibre is a
line in the plane, so choose a point on it. The ambient
\(X_T\) is flat over \(T\) at that point, by
\cite[Tags 062U and 062V]{picard:Stacks}. To recall
why, in a noetherian local ring with regular equation
\(h\) and flat quotient, tensor the divisor sequence
with each finitely generated ideal of the base. The
kernel in the ideal criterion for flatness of the
ambient ring is multiplied onto itself by \(h\),
by exactness for the quotient, so vanishes by
Nakayama. Tag 062V descends the equation and the
flat quotient to noetherian data to give the assertion
for arbitrary \(T\) when the ambient morphism is
locally of finite presentation.

Write \(R=\OO_{T,s}\) and \(C\) for the local ring of
\(X_T\) at the chosen point. Trivialize the hyperplane
line in a coordinate chart and write \(z\) for \(Z\)
in this frame. We have \(tz=0\). By flatness,
\[
                  z\in\operatorname{Ann}_R(t)C.
\]
If \(t\ne0\) in \(R\), its annihilator lies in the
maximal ideal, so \(z\) is zero in the local ring
of the plane fibre. But the linear equation of a
hyperplane is a nonzero germ even at a point lying
on it. Thus \(t=0\) in \(R\). In particular \(t\)
vanishes on a neighbourhood of \(s\) in \(T\).

It follows that \(T\) splits into open and closed
parts over \(D(t)\) and \(V(t)\). On each part the
hyperplane calculation gives precisely the indicated
projective space of parameters, and all its families
are allowed. This proves the formula on arbitrary
tests. The first summand is closed in the parameter
scheme and has nonclosed image in \(S\).
\end{proof}

The example separates the two questions even with
universal functions, a section, geometric integrality
and projectivity. The argument on scan~49 still
descends a line. The conclusion that the parameter
is the projectivization of a finitely presented
module would make it proper.

\Needspace{9\baselineskip}
\subsection{Constant fibre dimension and a missing section}

\begin{example}[A pencil present only on the closed fibre]
\label{ib:infinitesimal-system}
Consider the issue of local freeness in
\cite[scan~45]{ib:montpellier46} and
\cite[Remark~4.5]{ib:fga232}.
Let \(C\) be a smooth projective connected curve of
genus two over an algebraically closed field \(k\).
Take \(R=k[\epsilon]/(\epsilon^2)\), \(S=\Spec R\)
and \(X=C\times S\). Deform the canonical bundle
\(\omega_C\) to a line \(L\) by multiplying its
transition functions by \(1+\epsilon a_{ij}\), where
\(a\ne0\) in \(H^1(C,\OO_C)\). A canonical form \(s\)
lifts if and only if
\[
                        a\cup s=0\quad\text{in }H^1(C,\omega_C).
\]
Indeed for a lift written locally as \(s+\epsilon t_i\)
the differences of the \(t_i\), expressed in the same
frame, must give \(a_{ij}s\). This is the connecting
map in the sequence with kernel \(\epsilon L\) and
quotient \(\omega_C\). By Serre duality
\cite[Tag 0BS3]{picard:Stacks}, the functional is
nonzero. Take a basis \(s_0,s_1\) on which it is
\(0,1\) after identifying \(H^1(\omega_C)\) with \(k\)
by the trace.

In the construction of \(Q_L\) cancel all unit entries
over \(R\). Modulo \(\epsilon\) the differential is
then zero, so the two terms are free of ranks two and
one and there are no other terms. Its differential
is \(\epsilon\) times the connecting map, since to
compute this map one lifts a vector, applies the
differential and divides by \(\epsilon\) in the
kernel. Thus the complex and its parameter spaces are
\[
 \begin{gathered}
  R^2\xrightarrow{(0,\epsilon)}R,\qquad
  Q_L\simeq R\oplus k,\qquad
  \mathbf P(Q_L)=V(\epsilon V)\subset\mathbf P^1_R
                     \quad [U:V],\\
           \operatorname{Gr}_2(Q_L)=\Spec k .
 \end{gathered}
\]
Indeed a quotient of rank two from the free source
\(R^2\) must be an isomorphism after base change to the
test scheme, and kills the relation precisely where
\(\epsilon=0\). The rank-one space contains a lifted
point \([1:0]\), but is not flat even there. On
\(U\ne0\), \(z=V/U\) is killed by \(\epsilon\) and
is nonzero modulo \(\epsilon\) in the local ring at
that point. In a flat module every element killed by
\(\epsilon\) lies in its image, by tensoring the
exact sequence \(R\xrightarrow{\epsilon}R
\xrightarrow{\epsilon}R\) at the middle term.
The sole geometric fibre gives no warning by a jump
of dimension.

One can also see why forming the ordinary dual of
\(f_*L\) is unsafe. Here \(f_*L=R\oplus(\epsilon)\).
Its dual happens to be isomorphic to \(Q_L\) as an
abstract module. Yet the map
\((f_*L)\otimes_R k\to H^0(C,\omega_C)\) has image
\(k s_0\). In general even the abstract modules can
differ. Pull the same deformation back by
\(R\to R'=k[x,y]/(x,y)^2\) with \(\epsilon\mapsto x\).
The cokernel construction gives \(R'\oplus R'/(x)\).
The dual of the kernel of \((0,x)\) is
\[
 R'\oplus\operatorname{Hom}_{k}\big((x,y),(x,y)\big).
\]
Indeed the annihilator of \(x\) is the maximal ideal,
and every homomorphism from that ideal to \(R'\)
takes values in the ideal. The two modules have
lengths five and seven respectively.
\end{example}

\subsection{A morphism and a rational map}
\label{ib:sub-rational}

In (a) of scan~45 the marks over the letter \(P\)
are hard to separate. In (b) both the parameter
and the target carry a check in the selected text
\cite[scan~45]{ib:montpellier46},
\cite[scans 45, 47]{ib:46-systems}.
The incidence calculation determines which space
occurs in each role. On a splitting cover the map
\(f^*E^\vee\to L\) is surjective precisely when the
system has no base points. It gives a morphism to
\(\mathbf P(E^\vee)\) by \cite[4.2.3]{ib:ega2}.
These morphisms glue to \(X\to B^\vee\), since a
base twist leaves the quotient unchanged.
In reverse, pull the incidence divisor back along
the morphism. For a flat family as above one needs
each geometric hyperplane equation to pull back to
a regular section on the fibre. On integral geometric
fibres this says exactly that the image is contained
in no hyperplane. This extra condition excludes a
redundant linear coordinate. The two operations
recover one another by the tautological quotient.
They work with the parameter identified with \(B\).

For (b) the sheet leaves an extra local condition
unnamed \cite[N57]{ib:46-first}. Here is the
extension test over a field. We give its hypotheses
explicitly since a fixed component on a special fibre
may be invisible on the total space.

\Needspace{6\baselineskip}
\begin{proposition}[Extension of the hyperplane line]
\label{ib:rational-line}
Let \(X\) be a proper geometrically integral,
geometrically normal variety over a field. For a
rational map \(X\dashrightarrow B^\vee\) with
geometrically nondegenerate image, take a finite
separable splitting field for \(B\). On the resulting
variety let \(j:U\hookrightarrow X\) denote the open
of definition of the map \(u\) in split coordinates,
suppressing the field extension. Then the map comes
from a system parametrized by \(B\) without a fixed
divisorial component if and only if
\[
                          j_*u^*\OO(1)
\]
is invertible. This holds in particular if \(X\) is
regular or strictly locally factorial.
\end{proposition}

\begin{proof}
The maximal open of definition contains all points of
codimension one. Indeed their local rings are discrete
valuation rings, and one scales the projective coordinates
to be integral with a unit among them. By normality the
direct image in the statement is the unique rank-one
reflexive extension, by
\cite[Tags 0EBJ, 0EBM]{picard:Stacks}. In the indicated
factorial cases it is invertible since after the separable
extension Weil divisors are locally principal
\cite[Tags 0AG0, 0AGA]{picard:Stacks}.

If it is invertible, each coordinate extends as a
section, by the definition of direct image. The
sections generate on \(U\), so have no common
divisorial zero. Geometric nondegeneracy ensures
that every nonzero linear combination is nonzero
after passage to an algebraic closure. These sections
therefore give the desired system over the splitting
field. Conversely for such a system, away from the
common zero locus the bundle is the pullback of
\(\OO(1)\). The complement has codimension at least
two. Reflexive extension proves the necessity and also
the uniqueness of the system, with the parameter fixed.

For descent one may enlarge the splitting field to a
finite Galois extension. The open used for extension
may always be shrunk by a subset of codimension at
least two. Thus one may intersect the finitely many
conjugate opens. The conjugate systems agree there
by incidence with the original map. Uniqueness gives
agreement everywhere, and their divisors descend on
\(X\times B\). The same argument, or faithful flatness
for invertibility after a further finite separable
extension, gives independence of the splitting field.
\end{proof}

For example, on the projective cone
\(xy=z^2\) with coordinates \([x:y:z:w]\) take
\([x:z]=[z:y]\) where both pairs are defined.
These two expressions give a map off the vertex.
The cone is a hypersurface, regular away from the
vertex by the affine charts \(x\ne0\) and \(y\ne0\).
It is normal by the depth criterion, also after
extension of the field. The first coordinate of the
map cuts out \(x=z=0\) with multiplicity one, seen
on the chart \(y\ne0\). The closure of this ruling
is not Cartier at the vertex. In the local ring
there the ideal \((x,z)\) needs two generators as
their linear terms are independent. If the extended
line were invertible, the extended section would
give precisely this Cartier divisor. Indeed on a
normal variety the divisor of a section is determined
by its codimension-one multiplicities, and the ideal
of a prime Weil divisor consists of the functions
vanishing at its generic point. Thus the map has
no such system on the cone.

For a separate relative issue consider
\([u:v]\dashrightarrow [u:t v]\) on the projective
line over \(k[t]\). The total space is regular and
the two sections have no common divisor. Their common
zero is a single closed point of the surface.
But on \(t=0\) one member vanishes identically.
It cannot define a relative effective divisor there.
This is why the extension test over a field does not
by itself give the proposed relative correspondence.

\section{Moving a divisor and moving its class}
\label{ib:div-tangent}

At the foot of \cite[scan~164, folio~163]{ib:montpellier57}
Grothendieck places two notes below a single row of
cohomology groups. In one the divisor is to move with a
prescribed deformation of its class. In the other no such
deformation is given. For instance, on a smooth curve
of genus two one can always lift a point through a
small extension of local Artin rings. One cannot move it
to follow every infinitesimal motion of its degree-one
class. The point moves on the curve,
of dimension one. Its class moves in the Picard
scheme, of dimension two.

Here and on scans 180--183 the passage from sections to
divisors involves a quotient. At a divisor \(Y\) with
associated invertible sheaf \(L\) one loses one dimension
from \(H^0(L)\) even in the linear system of a single
point. On passing to all divisors one gains precisely
the directions in the Picard scheme in which its defining
section lifts. In positive characteristic there may be more such
directions than the dimension of the reduced Picard
variety.

\subsection{The two boundaries}

Let \(S\) be locally noetherian and \(f:X\to S\)
projective and flat with geometrically integral fibres.
Write
\[
  p:\mathcal D=\operatorname{Div}_{X/S}
     \longrightarrow P=\Pic_{X/S},\qquad
  Y\longmapsto[\OO_X(Y)]
\]
for the Abel map. We use relative effective Cartier
divisors and the fppf Picard sheaf. Here the schemes
are locally of finite presentation over \(S\).
For existence see Grothendieck
\cite[\S\S4--5]{ib:hil61},
\cite[Theorem~3.1 and \S4]{ib:fga232}
and Kleiman \cite[Theorems~3.13 and~4.8]{ib:kleiman}.
The hypotheses give \eqref{ib:units-universal}.
One can work locally for the \'etale topology on \(S\)
with a section of \(X\). Indeed the smooth locus meets
every geometric fibre, by geometric integrality, and
a smooth surjection admits such local sections
\cite[Tags 056V, 01V9 and 055U]{picard:Stacks}. With
a section, normalization there makes the relative class
into a uniquely rigidified line bundle
\cite[\S2]{ib:kleiman}. This also explains the use of
the sheaf in the indicated topology.

Work first over a geometric point with field \(k\)
and use \(X\) for the fibre. Write \(d\) for the
point of \(\mathcal D\) defined by \(Y\) and
\(\lambda=p(d)\). With \(\mathcal J\) its ideal put
\(L=\mathcal J^{-1}\), let \(s\) be the canonical
section, and write \(N=L|_Y\), the normal sheaf. We
also use \(N\) for its direct image on \(X\). Multiplying
\(\mathcal J\hookrightarrow\OO_X\) by \(L\) gives
\begin{equation}\label{ib:div-sheaf}
             0\longrightarrow\OO_X\xrightarrow{s}L
                   \longrightarrow N\longrightarrow0 .
\end{equation}
This is the calculation just above the tangent labels.
Its cohomology gives
\begin{equation}\label{ib:div-long}
\begin{aligned}
 0\longrightarrow k &\xrightarrow{s}H^0(L)
       \longrightarrow H^0(N)
       \xrightarrow{\partial^0} H^1(\OO_X)\\
       &\xrightarrow{s} H^1(L)
       \xrightarrow{u} H^1(N)
       \xrightarrow{\partial^1} H^2(\OO_X)
       \longrightarrow H^2(L).
\end{aligned}
\end{equation}
The last superscript on the sheet reads \(1\), like
the preceding two, at the edge where the argument of
the last group is crowded. The degree \(2\) in
\eqref{ib:div-long} is required by the connecting map.
For the earlier alternatives and the two marginal
conditions see \cite[D04--D06 and R04]{ib:57-curves},
\cite[scan~164, R1]{ib:57-curves-second},
\cite[scan~164]{ib:57-div-read} and
\cite[question~647]{ib:second-picard}.
The earlier reading \emph{simple} and the word
\emph{smooth} in the English text give the same geometric
question here. The published argument in
\cite[5.4--5.6, pp.~271--272]{ib:hil61} treats
precisely the two adjacent vanishings.

\Needspace{6\baselineskip}
\begin{proposition}[The differential of the Abel map]
\label{ib:abel-differential}
There are identifications
\[
 T_d(\mathcal D/P)=H^0(L)/k s,\qquad
 T_d(\mathcal D/S)=H^0(N),\qquad
 T_\lambda(P/S)=H^1(\OO_X).
\]
Under these identifications \(dp=\partial^0\).
For a small extension of local Artin rings with kernel
\(I\) annihilated by the maximal ideal and residue field
\(k\), the obstruction to lifting the divisor over the
given extension of the base lies in \(H^1(N)\otimes_k I\).
Its image by \(\partial^1\) is the obstruction to lifting
its invertible sheaf. If a lift of the sheaf is specified,
the obstruction to following that lift lies in
\(H^1(L)\otimes_k I\) and maps to the divisor obstruction
by \(u\).
\end{proposition}

\begin{proof}
We use Grothendieck's calculation for quotients
\cite[5.1--5.4]{ib:hil61} in the local equations of
Mumford \cite[Lectures 22--24, pp.~154, 157--159,
164--166]{ib:mumford-curves}. Fix signs as follows.
On an affine cover let \(f_i\) cut out \(Y\), with
\(f_i=g_{ij}f_j\). The frames of \(L\) satisfy
\(e_j=g_{ij}e_i\) for \(e_i=1/f_i\).
A vector of the divisor scheme is given by equations
\(f_i-\epsilon h_i\), with \(\epsilon^2=0\). Such
equations give relative divisors by the fibre criterion
\cite[Tag 062Y]{picard:Stacks}. They agree on overlaps
exactly when \(h_i e_i\) agree modulo \(\OO_X\).
Changing the equation by a unit reducing to 1 changes
\(h_i\) by a multiple of \(f_i\). This gives \(H^0(N)\).
The identification is linear, as the same calculation
works with any vector space as square-zero ideal and is
functorial in that space.

A deformation of the line has transitions
\(g_{ij}(1+\epsilon a_{ij})\), with the \(a_{ij}\)
an additive cocycle taken modulo coboundaries. Our
choice of signs gives
\[
                a_{ij}=h_j e_j-h_i e_i .
\]
Indeed this difference is regular, and multiplying
\(f_j-\epsilon h_j\) by the displayed transition gives
\(f_i-\epsilon h_i\). This identifies \(dp\) with the
first boundary for the differential \(b_j-b_i\).
Its kernel is the image of \(H^0(L)\), whose own kernel
is \(k s\). In the description by a quotient of
\(H^0(L)^\vee\) near the top of the sheet, evaluation
at \(s\) gives a quotient onto \(k\), hence onto
\(\OO_Y\) after scalar extension to \(Y\). The quotient
defining a point of the linear system is taken over
the base. The dual of its kernel over the field is
just \(H^0(L)/k s\).

Now take the small extension \(B'\to B\). Use affine
opens of the given \(X_{B'}\) on which the equations
over \(B\) are principal. Lift these equations to
\(F_i\), and their transition units to \(G_{ij}\).
Use \(G_{ji}=G_{ij}^{-1}\). Flatness identifies
the kernel on functions with \(\OO_X\otimes_k I\).
Put
\[
    b_{ij}=(G_{ij}F_j-F_i)e_i,\qquad
    c_{ijk}=G_{ij}G_{jk}G_{ik}^{-1}-1 .
\]
Here \(b_{ij}\) has values in \(L\otimes_k I\).
On a triple intersection the identity
\[
 b_{ij}+b_{jk}-b_{ik}
    =(G_{ij}G_{jk}-G_{ik})F_k e_i=s\,c_{ijk}
\]
uses the fact that a factor multiplying an element of
\(I\) may be reduced to the closed fibre. Consequently
\(\bar b\), the image of \(b\) in \(N\otimes_k I\),
is a cocycle and \(\partial^1[\bar b]=[c]\).
The latter is the obstruction for the line, since
multiplying the \(G_{ij}\) by units in \(1+\OO_X\otimes_k I\)
changes \(c\) by just the corresponding coboundary.

Changing the \(F_i\) adds a coboundary to \(b\).
Changing the lifts of the units adds a multiple of \(s\)
and leaves \(\bar b\) unchanged. Replacing the original
equations by unit multiples has no effect, as one may
lift the units and change the frames at the same time.
If \([\bar b]=0\), lift a correcting zero-cochain on
\(Y\) to \(L\) on the affine opens, and change the
\(F_i\) accordingly. The remaining \(b_{ij}\) are
multiples of \(s\), removed by changing \(G_{ij}\).
The resulting relative divisors glue. Conversely
a lift gives zero obstruction. The affine intersections
are affine by separatedness, so these computations
calculate sheaf cohomology.

For a prescribed lift of the line take its transitions
as \(G_{ij}\). Now \(c=0\), so \(b\) is itself a
cocycle. Its class vanishes exactly when the sections
can be lifted compatibly with these transitions. In
passing from a prescribed class to a prescribed line
we may use a section over the Artin ring, obtained
by lifting a smooth point over \(k\). An identification
on reduction is immaterial, since two differ by a unit
of \(B\) and that unit lifts. This proves all three
obstruction assertions.
\end{proof}

There is also a version of the tangent calculation
along a section over a base. Over an affine test scheme
\(T\), use the split extension by a quasi-coherent
module \(M\). Tensor \eqref{ib:div-sheaf} for the family
on \(X_T\) over \(T\) by \(M\). It stays exact because
the relative divisor is flat. The first term in degree
zero is \(\Gamma(T,M)\) by \eqref{ib:units-universal}
applied to the split extension and to \(T\). The same
calculation with equations gives the three tangent
functors, locally on the base where there is a section
of \(X\), and the identifications agree on overlaps.
One must form cohomology with the indicated coefficients.
Tensoring a list of direct images obtained earlier
can lose precisely the information seen in
Example~\ref{ib:infinitesimal-system}.

\Needspace{9\baselineskip}
\subsection{Which morphism is smooth?}

\begin{theorem}[The two notes on scan 164]
\label{ib:div-smooth}
At the geometric point \(d\) above the following
assertions hold.
\begin{enumerate}
\item If \(H^1(L)=0\), then \(p\) is smooth at \(d\),
of relative dimension \(h^0(L)-1\). In this case
\(\mathcal D/S\) is smooth there if and only if
\(P/S\) is smooth at \(\lambda\).
\item If \(H^1(N)=0\), then \(\mathcal D/S\) is
smooth at \(d\).
\item Suppose \(P/S\) smooth at \(\lambda\). Then
\(\mathcal D/S\) is smooth at \(d\) of relative
dimension
\[
            \rho=h^1(\OO_X)+h^0(L)-1-h^1(L)
\]
if and only if \(Y\) is semiregular, that is, if
\(\partial^1\) is injective.
\end{enumerate}
\end{theorem}

The first two assertions are Grothendieck's
\cite[5.4 and 5.6]{ib:hil61}. The third is
Kleiman's relative form of the completeness theorem
\cite[pp.~307--309]{ib:kleiman-complete}, restricted
here to the projective situation. His proof uses the
description of a linear system by the module \(Q\)
and credits Kempf's work on special divisors.

\begin{proof}
For the second assertion use
Proposition~\ref{ib:abel-differential} and the
infinitesimal criterion \cite[Tag 02HX]{picard:Stacks}.
In this application one can take small extensions with
residue field the actual residue field of the divisor
point, since the divisor itself is defined there.
The vanishing descends from the geometric point by
field extension. The calculation of \(\bar b\)
requires no section of \(X\).

For the first and third assertions, take an \'etale
neighbourhood on which \(X\) has a section and let
\(\Lambda\) be the universal rigidified line on
\(X\times_S P\). By \eqref{ib:q-system} and the
description of rank-one systems,
\(\mathcal D=\mathbf P(Q_\Lambda)\) over \(P\).
Every nonzero section on a geometric fibre is regular
here. Around the image of \(d\) cancel unit entries
in the finite free complex for \(\Lambda\) until
the remaining differentials are zero at \(\lambda\).
Write \(a=h^0(L)\), \(b=h^1(L)\). The resulting
presentation
\[
 \OO_P^{b}\xrightarrow{A}\OO_P^{a}
                       \longrightarrow Q_\Lambda\longrightarrow0
\]
gives \(b\) equations in \(\mathbf P^{a-1}_P\),
obtained by applying a row of homogeneous coordinates
to the columns of \(A\). If \(b=0\) the first assertion
follows, since on an affine projective chart the
morphism is a projection. Smoothness of the product
over \(S\) descends to the factor, for one can lift
infinitesimal tests with the affine coordinates
adjoined and then forget them.

For the third assertion let \(q=h^1(\OO_X)\).
The ambient space is now smooth over \(S\) of relative
dimension \(q+a-1\). By \eqref{ib:div-long},
\begin{equation}\label{ib:expected-div}
             h^0(N)=\rho+\dim\im u .
\end{equation}
Thus semiregularity is precisely independence on the
geometric fibre of the differentials of the \(b\)
equations at \(d\). In local smooth coordinates an
invertible minor gives smoothness over \(S\) of
relative dimension \(\rho\) by the Jacobian criterion
\cite[Tags 00T7 and 01V7]{picard:Stacks}.
The converse follows from the same dimension identity.
\end{proof}

The word \emph{universal} on the sheet allows the
vanishing to be used after change of base. Here even
the vanishing on the geometric fibre gives this
conclusion near the point. In a finite free complex
minimal there the term of degree one is zero. This
remains true after any base change and tensor with
any module. Use the complex on \(P\) for the universal
line and the one on \(\mathcal D\) for the normal
line on the universal divisor, which is flat and
proper over \(\mathcal D\). This explains why a
fibrewise cohomology test suffices. A dimension count
of tangent spaces alone would give no such conclusion.

There is a second way to see the sufficiency in
part~3. Smoothness of \(P/S\) kills the obstruction
to lifting the class. Locally with a section the line
then lifts. The equality
\(\partial^1[\bar b]=[c]\) and injectivity give the
lift of \(Y\). This is Mumford's argument with
smoothness in place of his exponential splitting of
units in characteristic zero
\cite[Lecture~23]{ib:mumford-curves}. For the latter,
over an Artin local \(k\)-algebra with residue field
\(k\), split off the units on the special fibre of
the constant family. On the remaining factors the
finite logarithm identifies \(1+\mathfrak m\OO\)
with \(\mathfrak m\OO\), and a vector space splitting
of the map of maximal ideals suffices.

In applying Kleiman's accounts
\cite[Remark~5.18, pp.~45--46]{ib:kleiman} and
\cite[\S5, p.~25]{ib:kleiman-history}, two numerical
distinctions are useful. It is the \emph{kernel} of
\(\partial^1\) that must vanish to use the obstruction
argument there. This is equivalent to \(u=0\), as in
the definition at the start of the remark. And the
deficiency \(\delta\) entering the equality
\(h^0(N)=h^0(L)-1+\delta\) on p.~25 is
\[
          \delta=\dim\im\partial^0
                 =q-\dim\coker\partial^0 .
\]
Thus one takes the image dimension in the formula
following (6) there, where the cokernel dimension is
printed. For example when \(H^1(L)=0\) one has
\(\delta=q\) and cokernel zero. These conventions
give the stated dimension conclusions directly
from the exact sequence.

On a smooth surface over a field the dual form of
semiregularity is the surjectivity of
\[
                  H^0(\omega_X)\longrightarrow
                  H^0(\omega_X|_Y).
\]
Indeed applying sheaf \(\Hom(-,\omega_X)\) to the
resolution \eqref{ib:div-sheaf} identifies the
first sheaf Ext of \(N\) with \(\omega_X|_Y\),
and the sheaf Hom of \(N\) with zero. Serre duality
therefore identifies the dual of the boundary with
this restriction. See the comparison with Severi
and Kodaira--Spencer in
\cite[pp.~305--306]{ib:kleiman-complete}.
For a divisor on a curve, in contrast, \(H^1(N)\)
always vanishes by finite support. In the genus-two
example at the start of the section this proves the
smoothness assertion for the point. The tangent map
to the Picard scheme cannot be onto since its source
has dimension one and its target dimension two.

\subsection{Three tests of the hypotheses}

\paragraph{A nonzero second boundary.}
On \(E_1\times E_2\) for elliptic curves take \(Y\)
the sum of the two axes. Then \(L\) is the external
product of the two lines of degree one defined by
the origins. Each has a unique section up to scalar
and no higher cohomology. Thus \(h^0(L)=1\) and
\(h^1(L)=h^2(L)=0\). By K\"unneth
\cite[Tag 0BED]{picard:Stacks},
\(h^1(\OO_X)=2\) and \(h^2(\OO_X)=1\).
Consequently \(\partial^0\) and \(\partial^1\)
are both isomorphisms, of ranks two and one.
The Abel map is \'etale here by
Theorem~\ref{ib:div-smooth}(1). The Picard scheme
is smooth, as one also sees from the two-dimensional
family of lines pulled back from the factors. Its map
from the product of the dual elliptic curves has a
left inverse by restriction to the axes. Thus the local
dimension at the origin is at least two, and the
tangent dimension is two. Translate to the class of \(L\). Thus a nonzero
group \(H^1(N)\) need carry no effective obstruction.

\paragraph{Smoothness in excess dimension.}
On \(\mathbf P^1\times E\) take the fibre \(Y\)
over a point of the projective line. Then \(N=\OO_E\),
\(q=1\), \(h^0(L)=h^1(L)=2\) and \(H^2(\OO_X)=0\).
The Picard scheme is smooth by
\cite[2.10(ii)]{picard:FGA}. The pencil of fibres has
nonzero normal derivative, and \(h^0(N)=1\). Hence
the divisor scheme is smooth of dimension one there,
although \(\rho=0\) and semiregularity fails. Indeed
the local dimension is at least one from the pencil
and at most one from its tangent space. Here \(dp=0\).

\paragraph{A smooth Abel map with nonreduced source.}
Take \(X_0\) in Chapter~\ref{igusa:chapter} in
characteristic two. By Theorem~\ref{igusa:flat-picard}
and its cohomology calculation, \(\Pic^\tau\) is finite
flat of rank eight over an elliptic curve, while
\(h^1(\OO_{X_0})=2\). Thus the dimension at the
identity is one and the tangent dimension two. A
reduced group scheme locally of finite type over this
field would be smooth, by translating its smooth
locus. In particular the local ring at the identity
is nonreduced. Translation gives the same conclusion
at every closed point of the Picard scheme. Choose a
high power \(L\) of a very ample line, so that
\(H^1(L)=0\), and any nonzero section. The projective
chart in the proof of Theorem~\ref{ib:div-smooth}
shows that the divisor scheme too is nonreduced
there. This is the application of Igusa's example
in \cite[5.6]{ib:hil61}. The flatness over Artin
bases in Chapter~\ref{igusa:chapter} is quite
compatible with it.

\subsection{How far can a normal vector move?}
\label{ib:ruled-div}

The example cited in \cite[5.5]{ib:hil61} concerns a
positive-dimensional family. It is useful to distinguish
it from the isolated section on an elliptic ruled surface
in Mumford \cite[pp.~155--156]{ib:mumford-curves} and
Kleiman \cite[Remark~5.18]{ib:kleiman}. Sernesi
\cite[\S\S2--3]{ib:sernesi-zappa} traces this distinction
and gives two genus-two constructions corresponding to
Zappa's examples. His account reports joint work with
Ottaviani. We compute the local equations to see the
obstruction lost on passing to a reduced parameter space.

Let \(C\) be a smooth projective connected curve over
an algebraically closed field \(k\). Put \(K=\omega_C\).
For an extension
\[
  0\longrightarrow\OO_C\xrightarrow{e}V
     \longrightarrow K\longrightarrow0
\]
consider \(\pi:X=\mathbf P(V)\to C\). The quotient
onto \(K\) gives a section \(Y\) cut out by \(e\)
in \(\OO_X(1)\). Hence its normal line is \(K\).
Let \(\sigma_i\) be local splittings on affine opens
of \(C\), with \(\sigma_j-\sigma_i=e a_{ij}\).
Thus \(a\in H^1(K^{-1})\) is the extension class.

Every infinitesimal deformation of \(Y\) in \(X\) is
again a section. In fact, over a local Artin algebra
the projection of the deformed divisor to the curve
is proper and quasi-finite, hence finite
\cite[Tag 02LS]{picard:Stacks}. The map on
algebras is an isomorphism modulo the maximal ideal.
The target algebra is flat over the Artin ring, so
first its cokernel and then its kernel vanish by
Nakayama's lemma. The same proof works when the
extension itself varies. Locally the kernel of the
quotient defining the deformed section has generator
\(e-\sigma_i(x_i)\), with \(x_i\) in \(K\) tensored
by the maximal ideal. Equating the two generators
up to a unit gives
\begin{equation}\label{ib:ruled-chart}
 x_j-x_i=-a_{ij}x_i x_j,\qquad
 e-\sigma_j(x_j)=(1-a_{ij}x_j)(e-\sigma_i(x_i)).
\end{equation}
In particular the first-order directions are the
global sections \(v\) of \(K\). Lifting
\(x_i=\epsilon v\) from \(\epsilon^2=0\) to
\(\epsilon^3=0\) requires and suffices that
\[
                      [a_{ij}v^2]=0\quad\text{in }H^1(K).
\]
Indeed the second coefficients must differ by
\(-a_{ij}v^2\). By duality the equation is
\(\langle a,v^2\rangle=0\). Here and below the
product of sections is ordinary multiplication.

\Needspace{6\baselineskip}
\begin{example}[An elliptic curve and a varying extension]
\label{ib:elliptic-ruled}
Let \(C\) be elliptic. Trivialize \(K\), fix a nonzero
class \(a\in H^1(\OO_C)\), and use the extension with
class \(t a\) over the affine line with coordinate \(t\).
At its distinguished section over \(t=c\), put \(T=t-c\).
The completed local rings for the divisor and for the
divisor with its relative class fixed to that of
\(\OO_X(1)\) are respectively
\begin{equation}\label{ib:elliptic-rings}
 k[[T,x]]/\big((c+T)x^2\big),\qquad
 k[[T,x]]/\big((c+T)x\big).
\end{equation}
\end{example}

\begin{proof}
Over a local Artin \(k\)-algebra with residue field \(k\),
a constant choice \(x_i=x\) satisfies \eqref{ib:ruled-chart}
with \(a\) replaced by \(t a\) if \(t x^2=0\).
To see that these are all choices, argue by small
extensions starting with \(x=0\). If the solution on
the smaller ring is constant, take a constant lift
\(y\). Any solution above it has the form \(y+z_i\)
with \(z_i\) in the kernel of the extension on that
open. Its equation is
\[
                          z_j-z_i=-t y^2 a_{ij}.
\]
Thus \(t y^2=0\), since \(a\ne0\) and \(t y^2\)
belongs to the kernel. The \(z_i\) then give one
constant, proving the assertion inductively.

For kernel line \(B\) of the quotient the class of
the divisor differs from \(\OO_X(1)\) by the pullback
of \(B^{-1}\). By \eqref{ib:ruled-chart} its transitions
are \(1+t x a_{ij}\), since \((t x)^2=0\).
Pullback is injective by the distinguished section.
The class on the curve is trivial exactly when \(t x=0\).
Indeed the ideal generated by \(t x\) is square-zero,
and units of the curve modulo this ideal lift since
they are base units. Thus the group
\(H^1(\OO_C)\otimes_k(t x)\) injects into the Picard
group by adding 1 to cocycles. These functorial
descriptions on all local Artin tests give
\eqref{ib:elliptic-rings}.
\end{proof}

For \(c\ne0\) the section in the fibre gives a double
point with reduced fixed-class fibre. It is isolated,
but its unique tangent direction up to scalar
changes the class. For \(c=0\) the entire pencil in
the fibre keeps the class. Over the base the direction
can fail to lift one step later. Setting \(t=x=\epsilon\)
works for \(\epsilon^3=0\) and admits no lift to
\(\epsilon^4=0\). The obstruction in degree three
is independent of the higher coefficients chosen.

\Needspace{6\baselineskip}
\begin{proposition}[The sections on the two genus-two surfaces]
\label{ib:zappa-chart}
Let \(C\) have genus two and \({\rm char}(k)\ne2\).
Take \(a\ne0\) and let \(m\) be the rank of the form
\[
 H^0(K)\times H^0(K)\longrightarrow k,\qquad
          (v,w)\longmapsto\langle a,vw\rangle .
\]
At the section \(Y\) the completed local ring of
the divisor scheme is
\[
 \begin{cases}
     k[[x,y]]/(y^2),&m=1,\\
     k[[x,y]]/(xy),&m=2.
 \end{cases}
\]
In the first case the reduced branch is the pencil.
In the second the fixed linear system is a point.
\end{proposition}

\begin{proof}
These are the two positions of the extension class
in \cite[Lemma~3.1 and the two cases on pp.~238--240]{ib:sernesi-zappa}
over the complex numbers. In fact
\(\Sym^2 H^0(K)\to H^0(K^2)\) is an isomorphism.
Both dimensions are three by Riemann--Roch and the
three products are independent, since the ratio of
the two sections of a basis is nonconstant. Thus the
rank-one locus is the conic of evaluations on squares,
the bicanonical image. The boundary
\(H^0(K)\to H^1(\OO_C)\) for \(V\) is cup product
with \(a\), represented by this form. It follows
that \(h^0(V)=3-m\). Also \(h^1(V)=h^0(V)\) by
Riemann--Roch.

On the surface, \(H^i(\OO_X(1))=H^i(V)\),
\(h^1(\OO_X)=2\), and \(H^2(\OO_X)=0\), by the
projective bundle calculation
\cite[Tag 01XX]{picard:Stacks}. In particular the
Picard scheme is smooth by \cite[2.10(ii)]{picard:FGA}.
Put \(b=3-m\). The presentation in the proof of
Theorem~\ref{ib:div-smooth} cuts out the divisor scheme
by \(b\) equations in a smooth space of dimension
\(b+1\). Its tangent space has dimension two, so we
can eliminate \(b-1\) independent linear parts in
the completed ring. We are left with one equation
\(F\in(x,y)^2\) in two parameters.

Its quadratic term is a nonzero scalar multiple of
\(\langle a,v^2\rangle\) in tangent coordinates. To
check the equation with its multiplicity, use the
universal first-order vector
\(v=xv_1+yv_2\) for a basis \(v_1,v_2\) of \(H^0(K)\).
Over \(k[x,y]/(x,y)^3\) one may quotient the space of
quadratic monomials by any subspace. By
\eqref{ib:ruled-chart} the vector lifts exactly when
that subspace contains \(\langle a,v^2\rangle\).
By the presentation it lifts exactly when the subspace
contains the quadratic term of \(F\). Thus the two
terms span the same line. Here the characteristic
assumption ensures that the quadratic form is nonzero
and has rank \(m\).

For rank two, choose coordinates making the quadratic
term \(xy\). Every term of degree \(n\ge3\) is
\(xA+yB\) with \(A,B\) homogeneous of degree \(n-1\).
Correcting \(y,x\) respectively by \(A,B\) removes the
error at that degree. The successive changes converge
in the maximal-ideal topology and have invertible
linear part. This gives the second ring.

For rank one, the fixed system is a projective line,
smoothly embedded as a closed subscheme near \(d\).
Choose formal coordinates so that it is given by
\(y=0\) in the ambient formal plane. Then \(y\)
divides \(F\). Along the pencil the nearby members
are sections. Indeed the nowhere vanishing vectors
in \(V\) form an open set among its global sections,
by properness of \(C\), and \(e\) is one of them.
Each associated quotient of \(V\) has kernel
\(\OO_C\) and determinant \(K\), hence normal line
\(K\). The tangent space to the divisor scheme
therefore has dimension two all along this open
pencil. This forces the first derivatives of \(F\)
to vanish modulo \(y\). More explicitly, on the
original smooth chart every maximal minor of the
Jacobian of the \(b\) equations vanishes on the
open pencil, hence in its local ring since the pencil
is reduced. After completion and elimination of the
\(b-1\) coordinates these minors generate the two
partials of \(F\) modulo \(F\). Thus \(y^2\) divides
\(F\). Its nonzero quadratic term makes the remaining
factor a unit.
\end{proof}

Both sections have two infinitesimal parameters. On
the first surface a direction transverse to the pencil
already stops at second order. On the other there
are two actual branches, and a direction with a
nonzero component along each cannot move to second
order. Over a field of characteristic two the equation
\eqref{ib:ruled-chart} still computes the obstruction,
but a nonsingular alternating pairing has identically
zero diagonal. The rank-two conclusion above uses
the characteristic assumption.

\section{Seven tests for a linear system}
\label{ib:seven-tests}

The four sheets before the discussion of cones in
\cite[scans~180--183]{ib:montpellier57} start by
dividing sections by units and end by testing flatness
on symmetric powers. To pass from one end to the
other we need to know which lines of sections actually
give divisors. We follow the distinctions on the first
two sheets, prove the equivalences on the last and
examine the change of hypothesis in its first line.
Compare \cite[scans~180--183, S2--S3]{ib:57-cones},
\cite[scans~180--183]{ib:57-div-read},
\cite[item~623]{ib:second-picard} and the published
statement \cite[4.3--4.5]{ib:fga232}.

\subsection{Orbits and sections of the quotient}

Let \(f:X\to S\) be proper, flat and of finite
presentation with \eqref{ib:units-universal}, and
let \(L\) be a line bundle on \(X\). On the test
\(T\to S\) write \(U_L(T)\) for the sections of
\(L_T\) regular on every fibre. The star on the
sections of \(L\) on scan~180 singles out these
admissible sections, whereas the star on the functions
means units. The zero scheme of such a section is
a relative effective Cartier divisor by
\cite[Tag 062Y]{picard:Stacks}. Flatness, struck out
near the beginning, is inserted on scan~182. Even
the passage from a fibrewise regular equation to a
regular equation on the total space can need it.
For example \(z\) in
\[
             k[\epsilon,z]/(\epsilon^2,\epsilon z)
\]
over \(k[\epsilon]/(\epsilon^2)\) is regular on
the fibre and kills \(\epsilon\). For a projective
example concerning the whole parameter functor see
Example~\ref{ib:nonflat-system}.

With an actual isomorphism \(\OO(Y)\simeq L_T\)
one has an element of \(U_L(T)\). Requiring the
isomorphism to exist, but forgetting it, gives
\(U_L(T)/\Gamma(T,\OO_T^\times)\), since the units
upstairs all come from \(T\). Requiring only that
\(\OO(Y)\) be of the form \(L_T\otimes f_T^*B\)
for a line \(B\) on \(T\) gives the sections of the
quotient \emph{sheaf}. Indeed local choices of a
generator of \(B\) give sections related by units.
Conversely the relating units are unique, since a
regular section has trivial scalar stabilizer.
The cocycle identity follows, and gluing gives \(B\)
and a section of the indicated twist. The same proof
works for the fppf topology by descent of line bundles.
Thus equality in the fppf Picard sheaf imposes just
this latter condition. On the first two sheets a
further qualification relative to \(Y\) survives
among the changes of letters. The argument here uses
ordinary equality of relative classes. It does not
classify isomorphisms with prescribed restriction to
an auxiliary subscheme.

For instance set \(X=\mathbf P^1_k\), \(L=\OO(1)\)
and \(T=\mathbf P^1_k\). The diagonal on \(X\times T\)
has line bundle \(\OO(1,1)\), by its determinant
equation. This gives a section of the quotient
which is no orbit of a global section of \(L_T\).
Restriction to a point of the first factor detects
the missing twist.

When the functors are represented, the fixed-class
functor is
\begin{equation}\label{ib:div-pullback}
     \mathcal D^L=\mathcal D\times_{P,\lambda} S,\qquad
       \lambda=[L]:S\longrightarrow P .
\end{equation}
In the triangle on scan~181 it is the arrow
\(p:\mathcal D\to P\) that pulls back the section.
The letter \(\varphi\) used in the inverse image
there labels \(P\to S\) in the triangle. The
condition \(p\theta=\lambda\) determines the intended
arrow. If a universal representative \(\Lambda\)
on \(X\times_S P\) exists, apply this construction
over \(P\) to its identity section. One obtains
\(\mathcal D\) as \(\mathcal D^\Lambda\), exactly the
passage on scan~182. This calculation gives a necessary
condition when the schemes exist. In the other direction
one can construct the fixed-class space directly.

\subsection{A flat point of a projectivization}

Write \(Q=Q_L\) for the module called \(E\) on the
sheet, characterized by \eqref{ib:q-system}. The
space \(\mathcal D^L\) is the open of \(\mathbf P(Q)\)
where the tautological section is fibrewise regular.
Indeed a surjection \(Q_T\to B\) is exactly a section
of \(L_T\otimes f_T^*B\) which is nonzero on every
fibre. Regularity cuts out the stated open by the
rank-one case of Theorem~\ref{ib:grassmann}.
On integral geometric fibres these conditions agree.
This identifies the projectivization in the display
on scan~183 headed by the spelling \emph{Dix} with
the divisor space of the subsequent list under the
hypothesis in Grothendieck's published Theorem~4.3.

\Needspace{6\baselineskip}
\begin{lemma}[One point and one symmetric power]
\label{ib:flat-one}
Let \(A\) be a local ring with maximal ideal \(\mathfrak m\)
and \(Q\) finitely presented. If \(\mathbf P(Q)\)
has a point over the closed point where it is flat
over \(A\), then \(Q\) is free. The same conclusion
holds if \(\Sym^n Q\) is free for any one \(n>0\).
\end{lemma}

\begin{proof}
Choose a minimal surjection \(A^r\to Q\), so every
relation has coefficients in \(\mathfrak m\). In
the projective assertion \(r>0\). On a standard
chart in \(\mathbf P^{r-1}_A\) at the given point
write \(B\) for the local ring and \(J\) for the
ideal of \(\mathbf P(Q)\). It is generated by the
dehomogenized linear relations, hence is finite
and contained in \(\mathfrak mB\). Flatness of
\(B/J\) over \(A\) gives an injection
\(J/\mathfrak mJ\to B/\mathfrak mB\). Its image
is zero. Nakayama gives \(J=0\).

A relation therefore becomes a zero polynomial after
localization at the point. Its annihilator in the
polynomial ring contains a polynomial whose reduction
modulo \(\mathfrak m\) is nonzero. For a direct proof that
the relation vanishes, let \(J_0\subset A\) be
the ideal generated by its coefficients. Multiply the
relation by this annihilating polynomial and take the
identity so obtained in
\((J_0/\mathfrak m J_0)[T_1,\ldots,T_{r-1}]\).
Multiplication there by a nonzero polynomial over
the residue field is injective, as one sees in each
coordinate of a vector space basis. The coefficients
of the relation therefore belong to \(\mathfrak m J_0\).
By Nakayama \(J_0=0\). Dehomogenizing a linear
form preserves all its coefficients, so \(Q=A^r\).

For the symmetric power assertion the case \(r=0\)
is immediate. Otherwise
\(\Sym^n(A^r)\to\Sym^n Q\) is an isomorphism modulo
\(\mathfrak m\) and a surjection between free modules
of the same finite rank if the target is free. It
is then an isomorphism. Multiplying any relation by
the \((n-1)\)-st power of the first variable detects
it in this degree.
\end{proof}

\Needspace{6\baselineskip}
\begin{theorem}[The list on scan 183]
\label{ib:flat-seven}
Fix \(s\in S\). Assume either that \(\mathcal D^L\)
has a point over \(s\) or that \(H^0(X_s,L_s)=0\).
In particular this alternative holds for geometrically
integral fibres. The following conditions are equivalent.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item \(\mathcal D^L\) is flat over \(S\) at every
point over \(s\).
\item It is smooth over \(S\) at every such point.
\item \(\Sym^n Q\) is locally free at \(s\) for all
sufficiently large \(n\).
\item For some \(k>0\), \(\Sym^{nk}Q\) is locally free
at \(s\) for all sufficiently large \(n\).
\item \(Q\) is locally free at \(s\).
\item \(L\) is cohomologically flat in degree zero
near \(s\).
\item The comparison
\[
     (f_*L)_s\longrightarrow H^0(X_s,L_s)
\]
is surjective.
\end{enumerate}
In the nonempty case one point suffices in (i),
and one positive exponent suffices in (iii).
\end{theorem}

\begin{proof}
Work over \(A=\OO_{S,s}\). By \eqref{ib:q-system}
the dimension of \(Q\otimes k(s)\) is \(h^0(L_s)\).
In the zero case \(Q\) is zero locally. In the other
case flatness at one point of the open gives freeness
by Lemma~\ref{ib:flat-one}. Freeness at the stalk
extends to a neighbourhood by finite presentation.
Then the open is smooth there and all symmetric
powers are locally free. This proves the equivalence
of (i)--(v), using the second assertion of the lemma
for (iv).

For (vi) we read the short prefix before \emph{flat}
as degree zero, in accordance with
\cite[Remark~4.5]{ib:fga232}. Thus the formation of
\(f_*L\) is to commute with arbitrary change of base
near \(s\). Freeness of \(Q\) gives this by
\eqref{ib:q-system}, and gives exactness in the
coefficient module as well. Base change gives (vii).
Finally (vii) means that every linear form on the
residue space of \(Q\) lifts to a functional on \(Q\)
over \(A\). Lift a dual basis and compose
\(A^r\to Q\to A^r\) using minimal generators. The
resulting matrix is invertible modulo \(\mathfrak m\),
hence invertible. This proves (v). The last comparison
also explains the reference to K\"unneth beside the
list. One can test it in degree zero of the free
complex in \eqref{ib:q-system}.
\end{proof}

Applied to the universal line after local splitting,
this gives an exact test for smoothness of the Abel
map at a divisor, as in the last paragraph of
\cite[Remark~4.5]{ib:fga232}. The sections on the
residue fibre must lift over the local ring of the
space of classes in the splitting neighbourhood.
Equivalently, the image of the comparison must span
after extension to the geometric residue field. The particular line
may have more sections over the fibre than over an
infinitesimal neighbourhood. For instance in
Example~\ref{ib:infinitesimal-system} the symmetric
power of degree \(n>0\) is \(R\oplus k^n\). The
summands killed by \(\epsilon\) correspond to the
monomials involving the second generator.

\subsection{When a primary fibre has nilpotents}

On scan~183 \emph{integral} is struck out and
\emph{primary} written above it. The qualification
in front remains uncertain
\cite[scan~183]{ib:57-cones,ib:57-div-read}.
We can test the interpretation that the geometric
fibre has just one associated point, as for a primary
ideal in \cite[3.2.4, pp.~41--42]{ib:egaiv2}.
Then a section is regular precisely when its image
at that point in the residue field is nonzero. A
nonzero global section can have zero image there.

\Needspace{6\baselineskip}
\begin{example}[The missing directions in the projective space]
\label{ib:primary-open}
Let \(C\) be a smooth projective connected curve
over an algebraically closed field \(k\), and \(M\)
a line on \(C\) without global sections. Consider
the finite scheme over \(C\) with algebra
\(\OO_C\oplus M\), with \(M^2=0\), and denote its
projection by \(\pi:X\to C\). Locally the ring has
the form \(A[z]/(z^2)\) for a domain \(A\). Its
zero-divisors form the prime ideal \((z)\), so the
fibre over \(k\) has just one associated point.
The construction is projective, with only constant
global functions universally. For a line \(B\) on
\(C\), sections of \(\pi^*B\) are pairs
\[
    (v,w)\in H^0(C,B)\oplus H^0(C,B\otimes M).
\]
Regularity says \(v\ne0\). Take \(C=\mathbf P^1\),
\(M=\OO(-1)\), \(B=\OO(1)\). The divisor space is
a projective plane minus one point. The omitted
direction is a nilpotent section. All seven tests
hold, but the open is strictly smaller than the
projectivization.
\end{example}

\Needspace{6\baselineskip}
\begin{example}[An empty open and a nonfree module]
\label{ib:primary-empty}
Take \(C\) elliptic, \(M\) nontrivial of degree zero,
and \(B=M^{-1}\). Then \(H^0(B)=0\) and
\(H^0(B\otimes M)=k\). Pass to the constant family
over \(R=k[\epsilon]/(\epsilon^2)\) and tensor
\(B_R\) by a first-order deformation \(J\) of
\(\OO_C\) with class \(0\ne a\in H^1(\OO_C)\).
Use \(L=\pi_R^*(B_R\otimes J)\).

The complex for \(B_R\otimes J\) is acyclic since
both cohomology groups of \(B\) vanish and one can
cancel unit entries over \(R\). For the second
summand, \(J\), the connecting map takes \(1\) to
\(a\). Hence its minimal complex is
\(R\xrightarrow{\epsilon}R\) in degrees zero and
one, by the calculation in
Example~\ref{ib:infinitesimal-system}. Thus \(Q_L=k\)
and no nonzero section on the special fibre lifts.
All sections there are nilpotent in the sense that
they vanish on \(C\). The open \(\mathcal D^L\)
is therefore empty, hence smooth and flat, although (iii)--(vii)
all fail. This accounts for the nonemptiness alternative
in Theorem~\ref{ib:flat-seven} and for the role of
geometric integrality in the published statement.
\end{example}

\section{Divisors of arbitrary degree on a form of projective space}
\label{ib:forms-degree}

At the end of \cite[scan~41]{ib:montpellier46} a margin
announces that divisors of degree \(n\) themselves form
a Brauer--Severi scheme. The heading on scan~56 opens
a second account of the subject. Item 3~bis on scan~57
takes up the margin, and the proof occupies scans~58--60.
The last step on scan~60 is descent. The next two pages
supply the local algebra that allows the divisor to be
pulled back in that argument. See the first reading
\cite[N54 and the continuation table]{ib:46-first},
the comparison \cite[\S\S11 and 16]{ib:sa18-check},
and \cite[cote~46, question~10]{ib:second-picard}.

There are two projective spaces in the construction.
For example a conic in a split plane gives a point
of the space of equations. The quadratic Veronese map
from the plane goes into the \emph{dual} of this space.
Over a field both have dimension five, but under descent
their Brauer classes are opposite. Even on the split
plane, replacing the dual of the space of quadratic
forms by the symmetric square of the dual requires care
in characteristic two.

\subsection{The isomorphism functor on scan 57}

The numbered programme \cite[scan~57]{ib:montpellier46}
uses the two names Brauer--Severi and Ch\^atelet and
ends item~4 by identifying them. The comparison we can
make precise is between a form locally split for the
\'etale topology and a proper flat family of finite
presentation whose geometric fibres are projective
spaces of the indicated dimension. We leave the initial
letter before \emph{isomorphic}, the incomplete line
bundle condition in item~2, and the crossed expression
in the inserted Corollary~3 separate from this
interpretation. See \cite[scans~56--57]{ib:46-systems}.
The sheet mentions a course of Serre without giving its
title.

\Needspace{6\baselineskip}
\begin{theorem}[Grothendieck's neighbourhood theorem]
\label{ib:projective-fibre}
Let \(f:X\to S\) be proper, flat and of finite
presentation. Suppose for some geometric point over
\(s\in S\) the fibre is isomorphic to \(\mathbf P^d\).
There is an open neighbourhood \(U\) of \(s\) and a
finite \'etale surjection \(U'\to U\) such that
\(X_{U'}\simeq\mathbf P^d_{U'}\).
\end{theorem}

This is \cite[8.2--8.3]{ib:brauer-I}. Compare
\cite[cote~46, calculation~57]{ib:second-picard}.
Grothendieck indicates the infinitesimal reason in
Remark~8.5. We give the argument with the isomorphism
functor suggested in item~4.

\begin{proof}
After shrinking about \(s\) we may suppose \(f\)
smooth. Indeed it is smooth at the points of the
given fibre by flatness and geometric smoothness
\cite[Tag 01V9]{picard:Stacks}, and the image of the
complement of the smooth locus is closed by properness.

Consider
\[
        I=\underline{\operatorname{Isom}}_S(\mathbf P^d_S,X).
\]
It is an algebraic space locally of finite presentation
over \(S\). In fact in the Hilbert space of
\(\mathbf P^d_S\times_S X\) take the intersection of
the two opens where the projections from the universal
family are isomorphisms. Both factors are proper, flat
and of finite presentation, so the graph argument
\cite[Tags 0D1A--0D1C and 05XD]{picard:Stacks}
applies in both directions. In particular a morphism
over an infinitesimal thickening whose reduction is
an isomorphism is itself an isomorphism here.

We show that \(I\) is smooth. Let \(T_0\subset T\)
be a square-zero extension of affine test schemes
over \(S\) with ideal \(J\), and take an isomorphism
over \(T_0\). As a map it lifts locally on
\(\mathbf P^d_T\) by smoothness of \(X/S\).
Writing \(q:\mathbf P^d_{T_0}\to T_0\), the differences
of lifts are derivations and form a cocycle in
\[
       T_{\mathbf P^d_{T_0}/T_0}\otimes q^*J
\]
by the given isomorphism. Its first cohomology vanishes.
Indeed tensor the Euler sequence
\[
  0\longrightarrow\OO\longrightarrow
        \OO(1)^{d+1}\longrightarrow
        T_{\mathbf P^d_{T_0}/T_0}\longrightarrow0
\]
with \(q^*J\). It stays exact as it splits locally, and
the two sheaves on the left after tensoring have no
higher cohomology. The calculation on the standard
affine cover in \cite[Tag 01XT]{picard:Stacks} works
with the coefficient module \(J\) since it decomposes
by monomials, with split exact complexes in the
acyclic degrees. Thus we can correct the lifts by
derivations and glue. By the open condition just proved
the lift belongs to \(I(T)\). The infinitesimal
criterion \cite[Tag 04AM]{picard:Stacks} applies.

A scheme \'etale over \(I\) meeting the specified point
is smooth over \(S\). Its image is an open neighbourhood
of \(s\). Over that neighbourhood the family therefore
splits on a smooth cover, hence also \'etale locally by
\cite[Tag 055U]{picard:Stacks}. For \(d=0\) the local
isomorphisms are unique. For \(d>0\) apply the finite
\'etale splitting argument following
Proposition~\ref{ib:generic-split}, shrinking once more.
\end{proof}

Over a complete local ring the open neighbourhood is
the whole base. If the closed fibre is split, an
isomorphism there even lifts to the base, by smoothness
of \(I\) and completeness. Indeed, observe that \(I\) over the neighbourhood is a torsor
under the affine group \(\mathrm{PGL}_{d+1}\), hence
affine by descent \cite[Tag 041Z]{picard:Stacks}. A rational point of its closed fibre
lifts successively modulo powers of the maximal ideal,
and the compatible homomorphisms from its affine
coordinate ring give the lift by completeness. A
geometrically split fibre need not have a frame over
the residue field, as the real conic in
Section~\ref{ib:frames} shows.

Finite presentation matters away from noetherian bases.
For instance let \(A=\prod_{i\ge1} k\) and \(J\) be the
ideal of sequences of finite support. Then \(A/J\) is
flat, being the filtered colimit of the quotients by
the ideals supported on finite sets, all direct summands.
The composite
\[
         \mathbf P^d_{A/J}\longrightarrow
         \Spec(A/J)\longrightarrow\Spec A
\]
is proper and flat. Every point of \(V(J)\) has
projective space as fibre. Every basic neighbourhood
of such a point meets a coordinate point of \(\Spec A\),
where the fibre is empty. Indeed a function nonzero at
the chosen point has some nonzero coordinate. Thus no
such neighbourhood has the conclusion of the theorem.

For the nonsingular case in item~2, take a connected
regular locally noetherian base. Triviality on a Zariski
neighbourhood of one point implies generic splitting
and hence a projective bundle by
Proposition~\ref{ib:generic-split}. Splitting of the
single fibre is weaker. The constant real conic without
real points over \(\mathbf A^1_{\mathbf R}\) splits at
the closed point defined by \(t^2+1\), yet has no
point over \(\mathbf R(t)\). A rational point would
give a point over some nonempty open and then at a real
value of \(t\).

The pointed description in item~3 admits a normalization
that fixes the ranks. For a form \(X\) of relative
dimension \(r-1\) with section \(s\), use the unique
degree-one line \(H\) trivialized on \(s\) as in
Proposition~\ref{ib:frame-lift}. Then \(E=f_*H\)
has rank \(r\), with a quotient \(E\to\OO_S\) whose
kernel is a locally direct summand of rank \(r-1\).
Conversely such a quotient gives the pointed
\(\mathbf P(E)\). Both constructions respect
isomorphisms by uniqueness of the normalized line.
For just a summand \(K\subset E\) of corank one, one
first tensors by \((E/K)^\vee\). In particular
simultaneously twisting the two sheaves by a line
does not change the pointed space. If the dimension
in item~1 of the programme is denoted by \(r\)
instead, both ranks increase by one.

\subsection{The local criterion on scans 61 and 62}

A Cartier divisor on \(X\) is given by local invertible
fractions \(h_i\) whose ratios are regular units.
Equivalently it gives the locally principal fractional
ideal generated by the \(h_i\), with the convention that
a positive divisor gives an ideal in \(\OO_X\). Thus
\(\Gamma(X,\mathcal K_X^*/\OO_X^*)\) on scan~61 uses
the quotient of sheaves for the total quotient sheaf
\(\mathcal K_X\). A single global fraction would impose
principality. The manuscript now takes an ideal in
\(\OO_X\), and asks for a criterion that it define a
positive divisor which is \emph{transverse}, that is,
has a regular equation also on the fibres.

\Needspace{6\baselineskip}
\begin{proposition}[The two flatness conditions]
\label{ib:divisor-transverse}
Let \(X\to S\) be flat, \(X,S\) locally noetherian,
\(Z\subset X\) a closed subscheme and \(x\in Z\) over
\(s\in S\). The following are equivalent at the point.
\begin{enumerate}
\item The ideal of \(Z\) has a regular generator which
remains regular in the fibre at \(x\).
\item \(Z\) is flat over \(S\) at \(x\) and its fibre
is an effective Cartier divisor in \(X_s\) at \(x\).
\end{enumerate}
If \(X\to S\) is locally of finite presentation and
\(Z\to X\) of finite presentation, the equivalence holds
over arbitrary schemes under the same ambient flatness
hypothesis, and either condition gives a relative effective
Cartier divisor on a neighbourhood. Such divisors are
preserved by arbitrary base change.
\end{proposition}

\begin{proof}
We first follow \cite[scans~61--62]{ib:montpellier46}
at the local rings \(A=\OO_{S,s}\), \(B=\OO_{X,x}\).
Write \(k=\kappa(s)\), \(J\subset B\) for the ideal and
\(C=B/J\). The left side of the first quotient formula
in the proof of necessity on scan~61 denotes the ring
of \(X'\), our \(Z\). The prime is missing there and
present in the following sequence
\cite[scan~61]{ib:46-systems}. For a regular generator
\(h\) the sequence
\[
           0\longrightarrow B\xrightarrow{h}B
              \longrightarrow C\longrightarrow0
\]
is an \(A\)-flat resolution. Regularity after reduction
gives \(\operatorname{Tor}_1^A(k,C)=0\), hence \(C\)
is \(A\)-flat by the local criterion for flatness
\cite[Tag 00MK]{picard:Stacks}. This supplies the
reference left blank on scan~62.

Conversely flatness of \(C\) identifies \(J\otimes_A k\)
with the ideal of the fibre and makes \(J\) flat over
\(A\). Lift a regular generator on the fibre to \(h\in J\).
Then \(h\) generates \(J\) by Nakayama's lemma. Write
\(I\) for the kernel of \(B\xrightarrow{h}J\). After
tensoring with \(k\), \(I\otimes_A k\) still injects
into \(B\otimes_A k\) by flatness of \(J\), and its
image is zero by regularity on the fibre. A second
application of Nakayama gives \(I=0\). The two uses
are legitimate since \(B\) is noetherian.

For the assertion on a neighbourhood, apply
\cite[Tag 062Y, parts 2 and 3]{picard:Stacks},
also compared in \cite[\S16]{ib:sa18-check}
and \cite[cote~46, calculation~61]{ib:second-picard}.
In detail, one can first lift a fibre generator
to \(h\in J\) without assuming \(C\) flat. After
shrinking, its zero scheme is a relative effective
Cartier divisor. This is part~1 with the chosen lift.
One descends the flat finitely presented algebra and
the single equation to a noetherian ring. Regularity
on the fibre at the point descends along the residue
field extension and localization, whose local map is
faithfully flat. Apply \cite[Tag 00MF]{picard:Stacks}
and openness of flatness there, then pull back.
If \(C\) is flat at the point, the first Nakayama
argument applies since \(J\) is finitely generated.
Thus \(J=(h)\) near the point. If \(J\) is already
principal near the point one simply takes its
generator for \(h\). Finally the resolution above
remains exact under arbitrary base change because
\(C\) is flat, giving the last assertion
\cite[Tag 056Q]{picard:Stacks}.
\end{proof}

Without either flatness of \(Z\) or an a priori local
equation, the fibre can be misleading. In
\(\mathbf A^1_{k[\epsilon]/(\epsilon^2)}\) take the ideal
\((u,\epsilon)\), where \(u\) is the coordinate.
The only fibre has equation \(u=0\). At the origin
the ideal needs two generators, as its quotient by
its square has basis \(u,\epsilon\). The quotient
ring \(k\) is not flat over the dual numbers. In
this example the fibre ideal has lost a generator
precisely at the tensoring step on scan~62.

\subsection{The universal equation}

For a Brauer--Severi scheme \(p:X\to S\) of relative
dimension \(r-1\ge1\) let \(h_X\) be its hyperplane
class in the fppf Picard sheaf and put
\[
    \alpha(X)=\partial(h_X)\in H^2_{\mathrm{fppf}}(S,\mathbf G_m)
\]
as in Section~\ref{ib:frames}, using additive notation
for cohomology. The degree of a relative effective
divisor is the degree of its associated line on the
geometric fibre, measured by that generator. It is
locally constant. After splitting and trivializing
the bundle, twist the line by minus its degree on
one fibre. The argument in the proof of
Proposition~\ref{ib:frame-fixed} makes the result
a base line near this fibre. The degree therefore
descends to a locally constant function on the base.
This explains the parenthesis about one fibre on a
connected base in item~3~bis of scan~57. One must
still have a relative divisor.

\Needspace{6\baselineskip}
\begin{theorem}[The scheme of forms]
\label{ib:forms-parameter}
Let \(n\ge1\), and put \(b=\binom{n+r-1}{n}\).
The functor on \(S\)-schemes sending \(T\) to the
relative effective Cartier divisors of degree \(n\)
on \(X_T/T\) is represented by a Brauer--Severi
scheme \(\Phi^n(X)\) of relative dimension \(b-1\).
It commutes with arbitrary base change. On a
splitting chart \(X=\mathbf P(E)\) one has
\begin{equation}\label{ib:forms-equation}
     \Phi^n(X)=\mathbf P\big((\Sym^n E)^\vee\big).
\end{equation}
The associated Veronese map has target the dual
\(\check{\Phi^n(X)}\). The hyperplane obstructions are
\[
       \alpha(\Phi^n(X))=-n\alpha(X),\qquad
       \alpha(\check{\Phi^n(X)})=n\alpha(X).
\]
\end{theorem}

\begin{proof}
We follow the proof of \cite[scans~58--60]{ib:montpellier46}
with the quotient convention of
Section~\ref{ib:frames}. See also
\cite[scans~58--60]{ib:46-systems} and
\cite[cote~46, calculations 58 and 60]{ib:second-picard}.
On the split chart put \(W=\Sym^n_{\OO_S} E\).
The symmetric power is formed on the base, even where
the subscript in the display on scan~58 reads \(X\).
The direct image of \(\OO_X(n)\) is \(W\) universally
\cite[Tag 01XX]{picard:Stacks}, so the line in the
opening sentence of scan~59 must be the \(n\)-th
power of the tautological quotient for this comparison.

A line quotient of \(W_T^\vee\) is equivalently a
line subbundle \(J\subset W_T\), locally a direct
summand. The composite
\[
             p_T^*J\longrightarrow p_T^*W_T
                      \longrightarrow\OO_{X_T}(n)
\]
gives a relative effective divisor. Indeed its local
generator gives a nonzero polynomial on every
geometric fibre, so the criterion of
Proposition~\ref{ib:divisor-transverse} applies. Here
\emph{nowhere vanishing} concerns the vector of
coefficients on \(T\). The polynomial on \(X_T\)
itself has the divisor as its zero scheme.
Conversely for such a divisor \(D\) the degree test
gives
\[
     \OO_{X_T}(D)\simeq\OO_{X_T}(n)\otimes p_T^*M,
     \qquad M=(p_T)_*\big(\OO_{X_T}(D)(-n)\big).
\]
The canonical section gives \(M^\vee\to W_T\),
a line subbundle since it has rank one on every
fibre. These constructions are inverse to each
other. Locally two equations for the same divisor
differ by a unit, which comes from the base by
\eqref{ib:units-universal}. The local equations
therefore give a section of the quotient sheaf by
units, exactly the quotient on scan~59. Their line
need not have a global generator.

The action on \(W\) of a scalar \(u\) on \(E\)
is multiplication by \(u^n\). On \(W^\vee\) it
is \(u^{-n}\). Thus the two projective actions
descend from the general linear group to the
projective linear group. Twisting by the torsor of
frames of \(X\) gives the two forms of projective
space, using effective descent as in
\cite[8.1]{ib:brauer-I}. Concretely, the inverse
canonical line on projective space is relatively
ample and has a canonical descent datum from
differentials. Descend its graded algebra of sections
and take relative \(\operatorname{Proj}\), which
recovers the space on the splitting cover. The closed
ideals of relative effective divisors descend as
well. Invertibility, the injection into the structure
sheaf and flatness of its cokernel can all be tested
faithfully flat locally. The degree is unchanged by
extension of a residue field. Thus the split
bijection gives the asserted representation on all
test schemes.

The quotient \(p^*W\to\OO_X(n)\) on the chart
induces the Veronese map to \(\mathbf P(W)\), which
descends by the same equivariance. On the product
with \(\mathbf P(W^\vee)\) the universal divisor
is cut out by evaluation. Its line
\(\OO_X(n)\boxtimes\OO(1)\) has cancelling scalar
weights. In the cocycle computation of
Section~\ref{ib:frames} the two bundles of rank \(b\)
have defects \(c_{ijk}^{n}\) and \(c_{ijk}^{-n}\).
This gives both signs.
\end{proof}

Over a field, there exists a divisor of degree \(n\)
in the theorem precisely when the period of \(X\)
divides \(n\). Indeed a rational point on the form
space makes it split, and a split space has a rational
point. Compare Lichtenbaum's sequence and Kang's
Veronese construction in
\cite[Theorem~2.18 and Corollary~3.6]{ib:liedtke-bs}.
The number \(b\) counts coordinates in the latter
construction. The target has dimension \(b-1\),
as one sees directly by counting the degree \(n\)
monomials. Thus for the real conic even degrees work,
and odd degrees do not.

Over a scheme, vanishing of the obstruction makes the
space of forms a projective bundle. It can still lack
a section. For example take \(S=\mathbf P^2_k\) and
let \(E\) be the kernel of the three coordinate
sections \(\OO_S^3\to\OO_S(1)\). It has rank two.
If \(X=\mathbf P(E)\) admitted a relative divisor of
degree one, \(E\) would be an extension of a line by
a line. But \(H^1(E(-1))=k\) from the defining
sequence, whereas every line on the plane has vanishing
first cohomology \cite[Tag 01XT]{picard:Stacks}.

For the different question of a \emph{generator} of
an equation line, see the plane quartic in Tome~II.A
\cite[Chapter~8, \emph{The fibre over a plane quartic}]{ib:height-IIA}.
Use the description of projective matrices in
\cite[Proposition~2.6 and Corollary~2.7]{ib:fpz}.
As the projective coordinates vary over
\(\mathrm{PGL}_3\subset\mathbf P^8\), a fixed quartic
\(F\) gives the line of \(F(Ax)\). Its class is
\(\OO(-4)\), since all coefficients have degree four
in \(A\). The complement is the integral cubic
\(\det A=0\), the closure of the rank-two orbit with
a simple zero there. Removing it gives class group
\(\ZZ/3\ZZ\), equal to the Picard group by regularity.
Hence this line has no global generator even though
the family of curves has been identified with the
constant one.

\subsection{Which dual symmetric power?}
\label{ib:two-norms}

The insertion at the top of
\cite[scan~58]{ib:montpellier46} moves the dual from
outside the symmetric power to the argument of that
power. Further down the placement of a mark on \(E\)
is uncertain, as is a stroke over one of the symbols
for the power. The quotient onto a line at the foot
of the page fixes the construction needed for the
proof on scan~59. It does not settle every notation
on scan~58. We test the insertion for \emph{ordinary}
symmetric powers.

Put \(V=E^\vee\). Dualizing the coinvariants in the
tensor power gives
\[
  (\Sym^n E)^\vee=(V^{\otimes n})^{\mathfrak S_n}
                      \simeq\Gamma^n V.
\]
Here \(\Gamma^n\) denotes the divided power. In the
last isomorphism we have used local freeness. For a
basis \(v_1,\ldots,v_r\), the divided monomial of
multi-degree \(\nu\) goes to the sum \(e_\nu\) of
the distinct words containing \(\nu_i\) copies of
\(v_i\). These sums form a basis, since an invariant
has constant coefficients on each orbit. This is
Roby's comparison with symmetric tensors
\cite[III, \S\S5--6, pp.~253--256]{ib:roby63}.
For the divided monomial basis and extension of
scalars see \cite[III, Theorems~3--4]{ib:roby63}
and Ferrand \cite[2.2.3--2.2.7]{ib:ferrand-norm}.

Two comparisons enter the readings of the page
\cite[\S11]{ib:sa18-check},
\cite[cote~46, calculation~59]{ib:second-picard}.
They go in opposite directions. The inclusion followed
by passage to coinvariants gives \(q\). Summing all
permutations of a word gives \(N\), which is well
defined on coinvariants. Thus
\begin{equation}\label{ib:two-comparisons}
\begin{aligned}
 q:\Gamma^n V&\longrightarrow\Sym^n V,
       & e_\nu&\longmapsto\binom n\nu v^\nu,\\
 N:\Sym^n V&\longrightarrow\Gamma^n V,
       & v^\nu&\longmapsto\Big(\prod_i\nu_i!\Big)e_\nu .
\end{aligned}
\end{equation}
The first coefficient counts the orbit, the second the
stabilizer. Both composites are multiplication by \(n!\),
as in \cite[III, Proposition~3]{ib:roby63}. For binary
quadratics the matrices are respectively
\[
           \operatorname{diag}(1,2,1),\qquad
           \operatorname{diag}(2,1,2).
\]
In characteristic two the mixed orbit sum is in the
kernel of \(q\), whereas the two squares are in the
kernel of \(N\). Pairing two symmetric powers by summing
over permutations uses \(N\). The typescript on
Verschiebung uses \(q\) on the invariants in degree \(p\),
where only the pure terms survive
(Section~\ref{ib:verschiebung}).

A singular comparison matrix by itself would leave
the possibility of some other natural projective
isomorphism. The following test answers this question.
Equivariance here refers to the projective linear
\emph{group scheme}, so in particular it must persist
after extension of the field.

\Needspace{6\baselineskip}
\begin{proposition}[The comparison under change of frame]
\label{ib:dual-powers}
Let \(V\) have dimension \(r\ge2\) over a field \(k\)
and \(n\ge1\). There is a \(\mathrm{PGL}(V)\)-equivariant
isomorphism
\[
             \mathbf P(\Gamma^n V)\simeq\mathbf P(\Sym^n V)
\]
if and only if every multinomial coefficient
\(\binom n\nu\) with \(r\) parts is nonzero in \(k\).
This always holds in characteristic zero.
In characteristic \(p>0\) the condition is
\begin{enumerate}
\item for \(r=2\), \(n+1=a p^e\) for some
      \(1\le a<p\), \(e\ge0\),
\item for \(r\ge3\), \(n<p\).
\end{enumerate}
\end{proposition}

\begin{proof}
Sufficiency follows from \(q\).
For necessity extend to an algebraically closed field.
By the projective frame calculation in
Proposition~\ref{ib:frame-fixed} the isomorphism
comes from an invertible linear map
\(B:\Gamma^n V\to\Sym^n V\), using its inverse if
necessary. Equivariance says that the two ways of
composing \(B\) with a change of basis agree up to
a scalar. This scalar is a multiplicative function
of the change of basis and is one on scalar matrices,
which have weight \(n\) on both sides. It is also
one on elementary matrices. Indeed every elementary
matrix with nonzero off-diagonal entry is conjugate
to every other in the same position, and two such
entries can be chosen with nonzero sum. Multiplication
then forces their common value to be one. Elementary
matrices generate the special linear group, and
every invertible matrix over this field is a scalar
times one of determinant one.

Thus \(B\) intertwines the linear actions. The diagonal
torus forces \(B(v_1^{\otimes n})=c v_1^n\) for a
nonzero scalar \(c\). Changing the first basis vector
gives \(B(v^{\otimes n})=c v^n\) for all \(v\).
Expanding at \(v=\sum_i t_i v_i\) and comparing
coefficients over the infinite field gives \(B=cq\).
This proves necessity without assuming that a linear
isomorphism was part of the data.

For \(r\ge3\) and \(n\ge p\) take the parts
\(1,p-1,n-p\) and zeros. The coefficient is
\(p\binom np\). For \(n<p\) all factorials are
units. For the binary case we follow the carry
calculation of McDowell and Wildon
\cite[Lemma~6.9 and proof of Proposition~6.10]{ib:mw22}.
Writing \(n=\sum_{i=0}^h n_i p^i\), \(n_h\ne0\),
expand
\[
           (1+z)^n=\prod_{i=0}^h(1+z^{p^i})^{n_i}.
\]
The coefficient of \(z^j\) is nonzero precisely when
each digit \(j_i\le n_i\). This holds for every
\(0\le j\le n\) if every digit \emph{below} the
leading one is \(p-1\). Conversely, if \(i<h\)
and \(n_i<p-1\), then \(j=(n_i+1)p^i<n\) fails
the test. Adding one to \(n\) gives the stated
description, including the case of a carry beyond
the leading digit.
\end{proof}

There is a small qualification to the last digit step
in \cite[Proposition~6.10, p.~32]{ib:mw22}.
The authors work with two-dimensional representations
and \(|k|>1+2n\). Their orbit calculation and the map
\(q\) give the criterion above. The step from every
\(j\) being a carry-free summand to \emph{all} digits
of \(n\) being \(p-1\) for \(n\ge p\) imposes an
extra condition on the leading digit. For example
over \(\mathbf F_{27}\), take \(p=3\) and \(n=5\).
The diagonal of \(q\) is
\[
                    1,\ 5,\ 10,\ 10,\ 5,\ 1 .
\]
Thus the comparison is invertible although \(n\ge p\)
and \(n+1\) is not a power of \(p\). The degree
less than \(p\) used after their Corollary~1.5 and
the characteristic-zero use after Proposition~6.13
are unchanged. This comparison refers to version~3
of the preprint.

In particular it is \eqref{ib:forms-equation} that
works on all charts in all characteristics. The
alternative on scan~58 works under change of frame
whenever the coefficients in the proposition are
units on the base, by \eqref{ib:two-comparisons}.
The fact that two projective spaces are abstractly
isomorphic after choosing bases would not give the
compatibility with inverse images required on that
sheet.

\section{Two obstructions for a bundle of matrix algebras}
\label{ib:matrix-bundles}

A projective frame bundle need not lift to a vector
bundle. If it does lift, can one choose a lift with
trivial determinant? The distinction controls the two
questions in \cite[scans~63--66]{ib:montpellier46}.
On scan~63 Grothendieck changes the setting to complex
analytic geometry, with the usual topology. On scan~66
he proposes to start with the topological problem,
and the margin specifies continuous sections.
The last question, on scan~67, has a discrete group
for its argument. We will make all three changes of
coefficients explicit.

We follow \cite[\S\S1.1--1.8]{ib:brauer-I} and
\cite[\S1]{ib:sch-analytic}. Write \(\mathcal R\)
for the sheaf of holomorphic functions on a complex
manifold or of continuous complex functions on a CW
complex. Work on a connected space and take bundles
of positive finite degree. Use the groups of local
sections, with
\(\mathrm{PGL}_n\) for the group on \(n\) coordinates
denoted by \(\mathrm{GP}(n-1)\) on these sheets.
The final expression in Question~2 was uncertain
in the first reading \cite[scan~65]{ib:46-twists}.
We use the later reading of \(n-1\) there and on
scan~66 \cite[scans~65--66]{ib:46-brauer-notes}.
One can recover the degree separately from the kernel
in the lower sequence on scan~63.

\subsection{The coefficient map}

Identify \(1\bmod n\) with \(\exp(2\pi i/n)\).
There is a diagram with exact rows
\[
\begin{array}{ccccccccc}
1&\to&\mu_n&\longrightarrow&\mathrm{SL}_n&\to&
                   \mathrm{PGL}_n&\to&1\\
 &&\downarrow&&\downarrow&&\Vert\\
1&\to&\mathcal R^\times&\longrightarrow&\mathrm{GL}_n&\to&
                   \mathrm{PGL}_n&\to&1.
\end{array}
\]
Local sections of the quotient map exist by normalizing
a nonzero entry and then taking local roots of the
determinant. The quotation marks around exactness on
scan~63 matter. In degree one we have pointed sets.
For instance the fibre of the map from vector bundles
over a liftable projective bundle is an orbit under
tensoring by lines.

Choose local lifts \(g_{ij}\) of projective transitions,
with \(g_{ji}=g_{ij}^{-1}\), refining the cover as needed.
Use the convention \(g_{ij}g_{jk}g_{ki}\) for the
scalar defect. Associativity gives a two-cocycle,
and changing the lifts changes it by a scalar coboundary.
Changing the local frames conjugates the product, which
fixes scalars. For determinant-one lifts write the
class as \(d_n(P)\in H^2(X,\mathbf Z/n)\), for general
lifts as \(b(P)\in H^2(X,\mathcal R^\times)\).
The cohomology used here agrees with \v Cech cohomology
over refinements. Vanishing means precisely that one
can change the lifts to transitions. Inclusion of
coefficients takes \(d_n\) to \(b\). Kummer gives
\[
0\longrightarrow \operatorname{Pic}_{\mathcal R}(X)/n
 \longrightarrow H^2(X,\mathbf Z/n)
 \longrightarrow H^2(X,\mathcal R^\times)[n]
 \longrightarrow 0,
\]
where the first group uses lines in the chosen category.
Thus the order on scan~63 divides \(n\). It may be one.

If \(E\) is a vector lift, divide its transitions by
chosen \(n\)-th roots of their determinants. The resulting
scalar defect is the inverse of the Kummer cocycle for
\(\det E\). In terms of the exponential sequence,
\begin{equation}\label{ib:det-sl}
              d_n(P)=-c_1(E)\pmod n .
\end{equation}
Indeed, divide logarithms of the determinant transitions
by \(n\) before exponentiating. Their integral coboundary
reduces to the Kummer cocycle. Tensoring \(E\) by a line
adds \(n\) times the class of the line to \(c_1(E)\).
On the projective line,
\(E=\mathcal O(1)\oplus\mathcal O^{n-1}\) gives
\(b(P)=0\) while \(d_n(P)\) generates
\(H^2(\mathbf{CP}^1,\mathbf Z/n)\).

\subsection{The equivalence on scan 64}

Conjugation identifies \(\mathrm{PGL}_n\) with the
automorphism sheaf of the matrix algebra. For a direct
verification let \(e'_{ij}\) be the images of the matrix
units. The mutually isomorphic images of \(e'_{ii}\)
split the free module into \(n\) lines. Choose locally
a generator \(v\) of the first, then take \(e'_{i1}v\)
as basis vectors. They conjugate all the matrix units
as required, and the choice of \(v\) affects the basis
by a scalar. Thus the bundles in the disjoint union
on scan~64 are locally matrix algebras. Rank \(n^2\)
as a module alone would be insufficient.

\Needspace{6\baselineskip}
\begin{proposition}\label{ib:matrix-descent}
On these algebras take the equivalence
\[
 A\otimes\operatorname{End}(E)
       \simeq B\otimes\operatorname{End}(F)
\]
for some two vector bundles \(E,F\). Tensor product
gives a group on the classes and \(b\) gives an injection
of this group into \(H^2(X,\mathcal R^\times)_{\rm tors}\).
For bundles of degrees \(m,n\) the special linear
obstruction satisfies
\[
 d_{mn}(A\otimes B)=
 (1\mapsto n)_*d_m(A)+(1\mapsto m)_*d_n(B)
             \quad\text{in }H^2(X,\mathbf Z/mn).
\]
\end{proposition}

\begin{proof}
The written equality on scan~64 uses the same split
factor on both sides. Multiplication by its degree
preserves the ratio of the two degrees. Even over a
point, the product of a matrix algebra of degree two
and its opposite then has degree four and cannot be
equivalent to the unit. This is the issue raised in
\cite[scan~64]{ib:46-systems} and worked out in
\cite[\S17]{ib:sa18-check},
\cite[cote~46, calculations 62--64]{ib:second-picard}.
Use the two factors of \cite[1.2]{ib:brauer-I}.
Transitivity follows by tensoring the two comparisons
until the middle algebra carries both intermediate
factors. Products of split factors are split, by the
endomorphism formula for a tensor product.

The inverse is the opposite algebra by the map on
scan~65,
\[
 A\otimes A^{\rm op}\longrightarrow\operatorname{End}(A),
             \qquad a\otimes b\longmapsto(x\mapsto axb).
\]
Locally \(e_{ij}\otimes e_{kl}\) sends \(e_{jk}\) to
\(e_{il}\) and all other basis elements to zero.
These are exactly the matrix units on the module of
matrices. For the tensor formula take tensor products
of the special linear lifts. Their defects multiply as
roots of unity, giving exactly the two coefficient maps
over which the margin on scan~65 ranges. The general
linear defects multiply too. A zero defect class is
equivalent to a lift, hence to an endomorphism algebra.
This proves invariance under the relation, additivity
and injectivity, and the degree kills the image.
\end{proof}

There is an intermediate map on the \emph{monoid}.
The coefficient maps \(1\mapsto1/n\) into
\(\mathbf Q/\mathbf Z\) turn the two terms in the
formula into an ordinary sum. The map generally fails
to descend to the Brauer group. On the projective
line the split example above has image \(-1/n\),
whereas the unit has image zero. This also distinguishes
the stable comparison by constant matrix factors in
\cite[Remark~1.8]{ib:brauer-I} from the comparison by
endomorphism bundles. It is the \emph{composite} into
units which factors on scan~65.

\subsection{Where topology intervenes}

For continuous functions the additive sheaf is fine,
so the exponential sequence gives
\(H^2(X,\mathcal R^\times)\simeq H^3(X,\mathbf Z)\).
It takes the class of a degree \(n\) algebra to
\(\beta_n d_n\), since a logarithm of the scalar
\(\exp(2\pi i a/n)\), divided by \(2\pi i\), is \(a/n\).
We can replace \(\mathrm{PGL}_n(\mathbf C)\) by its
maximal compact subgroup \(\mathrm{PU}(n)\) in this
classification. Polar decomposition on invertible
matrices gives the homotopy equivalence after quotient
by scalars, and the bundles are numerable
\cite[Proposition~1.4]{ib:hs-phantom}.
Serre's theorem \cite[1.6--1.7]{ib:brauer-I} gives
all torsion in degree three for finite CW complexes.
For compact Hausdorff spaces, use sheaf cohomology
and the argument of
\cite[Theorem~1.6]{ib:hs-phantom}. A lift to finite
coefficients is represented by a map to the corresponding
Eilenberg--Mac Lane space. Its image lies in a finite
subcomplex. Realize the integral Bockstein there and
pull back. This gives no prescribed degree.

For holomorphic functions the relevant part is
\[
 H^2(X,\mathbf Z)\to H^2(X,\mathcal O_X)
 \to H^2(X,\mathcal O_X^\times)
 \to H^3(X,\mathbf Z)\to H^3(X,\mathcal O_X).
\]
The term on the left of the group of interest can
contribute torsion after taking its quotient by
integral classes. Thus one cannot apply the continuous
answer directly. We return to analytic realization
in Section~\ref{ib:discrete-brauer}.

\section{The degree on the universal example}
\label{ib:universal-degree}

The opening of \cite[scan~66]{ib:montpellier46}
singles out the universal class. There is a way of
testing a proposed degree without computing the
cohomology of the projective unitary group. Pull the
bundle back to a projective space, where it lifts to a
vector bundle. After one more pullback the latter must
be a sum of copies of a single line. The integrality
condition on the original vector bundle measures how
large the degree must be.

We use the topological period and index of Antieau
and Williams
\cite[\S\S1--2]{ib:aw-twisted}. The period of a
Brauer class is its order, the index the greatest
common divisor of the degrees representing it. This
last convention requires care. A calculation of a
greatest common divisor by itself supplies no bundle
of that degree. The upper bound below comes from
Antieau and Williams \cite[Theorem~A, \S\S3--4]{ib:aw-bound}.
We use their calculation with Cartan's complexes to
lift the map itself. The test by projective space
will give the converse on the skeleta. For an earlier
realization of the upper degree by stable cancellation
see Becerra and Lupercio
\cite[Proposition~7.3 and Theorem~7.4]{ib:regular},
applied to the weight-one bundle as explained in
Section~\ref{ib:weight-degree} below.

There is a precise overlap at
\cite[Conjecture~C]{ib:aw-bound}. In dimension \(2d\)
with \(d=j+1\geq2\), the conjecture asks for sharpness
when \(\gcd(n,j!)=1\). For \(j\geq2\) this range is
already covered by Crowley and Gu
\cite[Theorem~1.5(2), Proposition~6.8 and p.~19]{ib:cg-local},
as observed in \cite{ib:degree-comparison}.
Indeed the least prime divisor \(p\) of \(n>1\) is
odd and \(2j+2\le2p\). They use the universal skeleton
itself. In \cite[(6.46)]{ib:cg-local} the pullback
of the next Postnikov
class forces the next factor of the prime power by
its order. To combine the local assertions, take
each exact prime power \(q^a\) in \(n\). Restrict by
the cellular map of skeleta induced by the coefficient
inclusion \(1\mapsto n/q^a\) from \(\mathbf Z/q^a\).
The integral Bockstein restricts to the universal one
of period \(q^a\), so the same degree must be divisible
by \(q^{aj}\) for each \(q\). For \(j=1\) the period
alone supplies the lower bound. Period one is trivial.
In dimension two the group \(H^3\) vanishes, so the
only possible period at that endpoint is one.
The projective space calculation below also detects
the whole power of each small prime contributed by
\(j!\), including beyond the range \(j\le p\).
There is a discrepancy in dimension eight for periods
divisible by four. We give a second test in that
dimension below.

Write \(K_n=K(\mathbf Z/n,2)\), \(u_n\) for the class
corresponding to the identity of \(\mathbf Z/n\), and
\(\beta_n\) for the integral Bockstein. Take a CW model
finite in each dimension. For instance one can realize
the simplicial abelian group of normalized \(2\)-cocycles
of the simplices with coefficients in \(\mathbf Z/n\).
In each degree there are only finitely many. A simplicial
map to it specifies such a cocycle, and homotopy amounts
to changing the cocycle by a coboundary. Indeed, the
two ends of a cylinder induce the same map on cohomology,
and conversely a cochain realizing the difference at the
second end can be extended over the cylinder with value
zero at the first. Add its coboundary to the pullback of
the first cocycle. See
\cite[Theorem~4.57]{ib:hatcher-at} for the classification
by the universal class. This verifies the representing property
(the simplicial group is a Kan complex).

\Needspace{8\baselineskip}
\begin{theorem}\label{ib:skeleton-degree}
Let \(n\geq2\), \(j\geq1\), and let \(X\) be either the
\((2j+1)\)- or the \((2j+2)\)-skeleton of \(K_n\). The
class \(\alpha=(\beta_n u_n)|_X\) has period \(n\).
The degrees of the matrix bundles representing \(\alpha\)
are exactly the positive multiples of
\[
             n^j\prod_{p\mid n}p^{v_p(j!)}.
\]
At every such degree \(m\) the special linear obstruction
is the image of \(u_n|_X\) by \(1\mapsto m/n\) in
\(\mathbf Z/m\). The same prescribed image is attainable
for \emph{every} class in \(H^2(T,\mathbf Z/n)\) on
a CW complex \(T\) of dimension at most \(2j+2\).
\end{theorem}

\begin{proof}
The skeleton has trivial fundamental group and second
homology \(\mathbf Z/n\), by cellular approximation and
Hurewicz. Thus \(H^2(X,\mathbf Z)=0\), and
\(H^2(X,\mathbf Z/n)\) is cyclic of order \(n\) generated
by the restriction of \(u_n\). In particular \(\beta_n\)
is injective in this degree. If a degree \(m\) occurs,
then \(n\mid m\). The coefficient inclusion
\(1\mapsto m/n\) intertwines the integral Bocksteins,
and \(\beta_m\) too is injective. This proves the
assertion about the special linear obstruction.

\emph{Necessity.}
Let \(H=\mathcal O(1)\) on \(\mathbf{CP}^j\), with
\(x=c_1(H)\). Choose a cellular map
\[
       f:\mathbf{CP}^j\longrightarrow X\subset K_n,
       \qquad f^*u_n=x\bmod n .
\]
Let \(q\) raise every homogeneous coordinate to the
\(n\)-th power. Then \(q^*H=H^n\). The following
square commutes up to homotopy, with \([n]\) induced
by multiplication by \(n\) on the coefficient group.
The bottom map is constant.
\[
 \begin{array}{ccc}
 \mathbf{CP}^j & \xrightarrow{\quad q\quad} & \mathbf{CP}^j\\
 \scriptstyle f\downarrow && \downarrow\scriptstyle f\\
 X &\xrightarrow{\quad[n]\quad}& K_n
 \end{array}
\]
On the right use also the inclusion \(X\hookrightarrow K_n\).
The composite \(fq\)
is nullhomotopic in \(K_n\), since it classifies zero.
It is nullhomotopic already in \(X\). The cone on
\(\mathbf{CP}^j\) has dimension \(2j+1\), so use
cellular approximation relative to the base of the
cone. Here \(q\) preserves the standard flag of
projective subspaces. This dimension count is the
reason for taking the odd skeleton as well.

Suppose \(P\) is a projective bundle of degree \(m\)
with obstruction \(\alpha\). Since integral cohomology
in degree three of projective space vanishes, \(f^*P\)
has a vector bundle lift \(E\). Write \(c_1(E)=b x\).
The determinant calculation in
\eqref{ib:det-sl} gives
\[
             -b\equiv m/n\pmod m.
\]
Now \(q^*E\) has trivial \emph{projective} frame bundle.
A choice of that trivialization reduces the frames to
scalars. Thus \(q^*E\simeq(H^a)^{\oplus m}\) for an
integer \(a\), and
\[
                nb=ma,\qquad a\equiv-1\pmod n .
\]
Reversing the convention for the special linear
boundary reverses the sign and leaves \((a,n)=1\).

Use \(K^0(\mathbf{CP}^j)=\mathbf Z[t]/(t^{j+1})\),
\(t=[H]-1\), as in
\cite[Proposition~2.24, pp.~66--68]{ib:hatcher-k}.
There the line can equally be taken to be the dual,
since inversion of \(1+t\) makes an integral triangular
change of basis with unit diagonal entries up to sign.
The pullback substitutes \((1+t)^n-1\) for \(t\).
Over the rationals its inverse substitutes
\((1+t)^{1/n}-1\), by the binomial identity in the
truncated ring. Consequently
\begin{equation}\label{ib:fractional-line}
 [E]=m(1+t)^{a/n},\qquad
 m\binom{a/n}{j}=
 \frac{m\prod_{i=0}^{j-1}(a-in)}{n^j j!}\in\mathbf Z .
\end{equation}
For each \(p\mid n\) every factor in the numerator
apart from \(m\) is a unit at \(p\). This proves the
required divisibility, simultaneously for all \(p\mid n\).

\emph{The obstruction groups for sufficiency.}
We recall the part of the proof of
\cite[\S3 and Theorem~4.1]{ib:aw-bound} needed here.
For \(s\geq1\) the group \(H^{2s+1}(K_n,\mathbf Z)\)
is killed by
\begin{equation}\label{ib:cartan-exponent}
               e_s=n\prod_{p\mid n} p^{v_p(s)} .
\end{equation}
Indeed, for \(p^r\Vert n\) use the cyclic summand
of order \(p^r\). In Cartan's computation
\cite[expos\'e~11, \S\S4--5, Th\'eor\`eme~1]{ib:cartan11},
the first factor for height two is the tensor product of
the divided power algebra on \(x\) of degree two with
the exterior algebra on \(y\) of degree three,
with \(dy=p^r x\). Here \(y\) is the negative of
the generator in Cartan's (9), p.~11-07. His sign
at height two is \((-1)^{2-1}\), and we use the
convention of \cite[\S3, p.~5]{ib:aw-bound}. Thus
\[
 d\bigl(y\gamma_{s-1}(x)\bigr)=p^r s\gamma_s(x).
\]
Its positive homology in degree \(2s\) is cyclic of order
\(p^r s\). Each other elementary factor at this prime
has an exterior generator \(z\) in odd degree and a
divided power generator \(w\) one degree higher.
Indeed the remaining pairs in Cartan's (10) at
height two have degrees \(1+2p^i,2+2p^i\), \(i\geq1\)
\cite[\S3]{ib:aw-bound}. Choose signs so that
\(dw=pz\). Its positive homology is killed by \(p\),
since \(d\gamma_i(w)=pz\gamma_{i-1}(w)\).
In the split additive K\"unneth formula every tensor or
torsion product involving such a positive group is
therefore killed by \(p\). The finite calculation in each
degree passes to the \(p\)-primary homology by Cartan's
surjection. In particular only the \(p\)-part of
\(p^r s\) enters this calculation. This gives exponent
dividing \(p^{r+v_p(s)}\) at \(p\), and there is
no positive homology at primes outside \(n\), nor any
positive rational homology. The integral universal
coefficient sequence gives \eqref{ib:cartan-exponent}.
For \(s=1\) this also recovers the first obstruction group.

\emph{Construction.}
Use the compact form \(\mathrm{PU}(l)\) of the projective
linear group. Put \(B_l=B\mathrm{PU}(l)\). In the
Postnikov tower for \(B_l\), the map to its second
stage \(K(\mathbf Z/l,2)\) is given by the special
linear boundary. Indeed the universal covering
\(\mathrm{SU}(l)\to\mathrm{PU}(l)\) identifies
\(\pi_1(\mathrm{PU}(l))\) with the scalar roots of unity.
The subsequent groups in the relevant range are
\[
 \pi_{2s}(B_l)=\mathbf Z\quad (2\le s\le l),
 \qquad
 \pi_{2s-1}(B_l)=0\quad(2\le s\le l).
\]
These follow from the circle extension, the stability
range of \(\mathrm U(l)\to\mathrm U(l+1)\) with quotient
\(S^{2l+1}\), and Bott periodicity
\cite[Theorem~2.11 and Corollary~2.12]{ib:hatcher-k}.
Tensoring by the identity of size \(e\) induces
multiplication by \(e\) on the displayed infinite cyclic
groups. In unitary coordinates it is block sum of \(e\)
copies, as in Serre's argument
\cite[proof of Proposition~2.1(v)]{ib:as-twisted}.
On \(\pi_2\) it induces the coefficient inclusion
\(1\mapsto e\).

Start on \emph{all} of \(K_n\) with the identity into
the second stage of \(B_n\). It already gives the third
stage. Inductively, given a map into stage \(2s-1\)
of \(B_l\), \(l\ge s\), its obstruction to lifting one
stage lies in \(H^{2s+1}(K_n,\mathbf Z)\).
For the lifting description see
\cite[\S4.3, Proposition~4.72]{ib:hatcher-at}.
After tensoring by the identity of size \(e_s\), the
obstruction for the composite into stage \(2s-1\)
of \(B_{le_s}\) is the old obstruction multiplied by
\(e_s\). In fact a map of Postnikov towers gives a map
of the two lifting fibrations, with precisely that map
on the homotopy group of the fibre. Equivalently,
on each \((2s+1)\)-cell one composes the sphere
representing the obstruction with the block sum map.
All the bases here are simply connected. By
\eqref{ib:cartan-exponent} the new lift exists. Also
\(le_s\ge s+1\), so the following odd group vanishes.

Repeat for \(s=2,\ldots,j\). The degree at stage
\(2j+1\) is \(n e_2\cdots e_j\), the number in the
statement. For \(j=1\) the product is empty. On a
complex of dimension at most \(2j+2\) this stage lifts
to the classifying space, since the homotopy fibre of
the truncation has no homotopy in degrees through
\(2j+1\). Precompose with the classifying map of the
specified class on \(T\). The coefficient maps compose
to \(1\mapsto m/n\), and a last tensor with an identity
matrix gives every further multiple.
\end{proof}

Thus the upper bound on the index gives an actual
degree here. For \(j=2\) the answer
\(\gcd(2,n)n^2\) is that of Antieau and Williams
\cite[Theorems~A and B, pp.~16--17]{ib:aw-six}.
They compute the order of the degree-five operation
modulo the products of the Brauer class with integral
classes of degree two. On the universal skeleton the
latter classes vanish. In particular a class of period
two on a finite six-complex can require degree eight.
This disproves Question~2 on scan~65 in the continuous
category even on a finite CW complex. For a general
complex of bounded dimension the theorem still gives
an affirmative answer to topological Question~1,
by choosing a Bockstein preimage at the period.
The lower bound was proved for the universal example.
Pullback may lower the index. Here are the least degrees
for the universal example. The entries in the column for dimensions seven and eight use \(3!=6\).
\[
\begin{array}{c|rrrr}
  &\multicolumn{4}{c}{\text{dimension of the skeleton}}\\
 n & 3,4 & 5,6 & 7,8 & 9,10\\ \hline
 2 & 2&8&16&128\\
 3 & 3&9&81&243\\
 4 & 4&32&128&2048\\
 5 & 5&25&125&625\\
 6 & 6&72&1296&31104
\end{array}
\]

\subsection{The factor two in dimension eight}
\label{ib:degree-eight}

For \(j=3\) the formula is
\(\gcd(2,n)\gcd(3,n)n^3\). Compare Gu
\cite[Theorem~1.7]{ib:gu-i}, which gives the upper
bound and attains it for \(4\nmid n\).
In \cite[Theorem~1.3 and Proposition~1.4]{ib:gu-ii},
for \(4\mid n\) the proposed degree on the universal
skeleton is \(\gcd(3,n)n^3\). We compare the indicated preprint versions throughout
this subsection. The value for \(4\mid n\) also
appears in Proposition~1.1 and Theorem~1.3 of
\emph{On topological Brauer classes over 8-complexes
with periods divisible by 4} (arXiv:1803.05100v1,
p.~2) and in Proposition~1.4 of v2, p.~3.
The factor two must be retained for these periods as well.
This leaves the optimal uniform exponent four in the
bound by a power of \(n\) unchanged.

For a check independent of the integral basis in
\eqref{ib:fractional-line}, take \(n=4\). If the degree
is \(m=64d\) with \(d\) odd, the same pullback to
\(\mathbf{CP}^3\) yields an odd \(a\) and
\[
 c_i(E)=\binom{64d}{i}\frac{a^i}{4^i}x^i
 \qquad(1\le i\le3)
\]
by pulling Chern classes back under \(q\). Thus \(c_1\)
is even and \(c_3\) is odd. Over \(\mathbf F_2\) one has
\[
          \mathrm{Sq}^2 c_2=c_1 c_2+c_3 .
\]
Indeed, split into Chern roots \(x_i\) and apply the
Cartan formula \cite[\S4.L, pp.~489--490]{ib:hatcher-at}
to \(\sum_{i<k}x_ix_k\), using
\(\mathrm{Sq}^1 x_i=0\) and \(\mathrm{Sq}^2 x_i=x_i^2\).
But \(\mathrm{Sq}^2(x^2)=0\), so the left side vanishes
and the right side does not. This excludes every odd
multiple of \(64\), even if one asks only for the greatest
common divisor.

We can localize the distinction in the Postnikov
argument of \cite[\S4, especially Lemmas~4.4 and 4.6
and (4.18)]{ib:gu-ii}. Put \(n=2^r\), \(r>1\), and
take Gu's \(m=n^2\), so the proposed matrix degree
is \(mn=n^3\). Write \(Y\) for the homotopy fibre in
(4.7) of the integral class of degree four on
\(B(\mathrm{SU}(mn)/\mu_n)\).
Through stage six it is a fibration
\[
 K(\mathbf Z,6)\longrightarrow Y[6]
                  \longrightarrow K_n
\]
with class \(\kappa\) obtained by restriction of
\(\kappa_5\) to the first factor in (4.1).
The splitting through stage five used here can also be
seen from the degree \(2n^2\) construction above.
For a multiple \(l\) of \(n\), the classifying space
of \(\mathrm{SU}(l)/\mu_n\) is the homotopy pullback
of \(B_l\to K_l\) along the coefficient inclusion
\(K_n\to K_l\). Indeed, the two classifying fibrations
over the respective coefficient spaces have the same
fibre \(B\mathrm{SU}(l)\), on which the induced map is
the identity. This remains a homotopy pullback after
truncating at any stage at least two. The bases are
already truncated, and the homotopy exact sequences
identify the new fibres with the corresponding
truncations of \(B\mathrm{SU}(l)\). Thus a lift of
the coefficient inclusion through that stage gives a
section for the intermediate group. Tensor up to \(n^3\),
which is divisible by
\(2n^2\). This gives a section through stage five, hence
the first Postnikov class vanishes. The degree-four
coordinate has no ambiguity on \(K_n\), since
\(H^4(K_n,\mathbf Z)=0\) by the same height-two
calculation (there is no third homology and the fourth
is torsion). The integral generator defining (4.7)
induces an isomorphism on \(\pi_4\), so its restriction
to the \(K(\mathbf Z,4)\) factor is a generator.
Its homotopy fibre through stage five therefore gives
exactly the section used in restricting \(\kappa_5\).

In fact \(\kappa\) is nonzero of order two. If it
vanished, the section would lift over the eight-skeleton,
since \(\pi_7\) vanishes in this range. That would give
the excluded degree \(n^3\). To see that \(2\kappa=0\),
start instead at degree \(n^3/2\), still divisible by
\(2n^2\), with the corresponding section through stage
five. Tensor by the identity of size two. The resulting
section through stage five is the same up to homotopy
over \(K_n\), by the vanishing of \(H^4\).
This comparison alone expresses \(\kappa\) as twice a
class. To compute its order, tensor once more by the
identity of size two. At degree \(2n^3\) the construction
of Theorem~\ref{ib:skeleton-degree} lifts the section
through stage six on \(K_n\) itself. Uniqueness through
stage five and naturality on \(\pi_6\) therefore give
\(2\kappa=0\).

Now the integral generator on the fibre transgresses to
\(\kappa\). The image of integral restriction to the fibre
in degree six is \(2\mathbf Z\). With coefficients
\(\mathbf F_2\), the generator transgresses to zero,
since \(\kappa\) is twice a class. There are no other
possible differentials out of this term. Thus restriction
is onto with these coefficients. Passing from \(Y[6]\)
to \(Y\) does not change degree six. Classes from \(K_n\)
restrict to zero, and so do reductions of integral
classes. Hence the additional mod-two class in this
degree cannot be taken to be the reduction of an integral
class as in Y.2 of Lemma~4.4. The map \(h\) in (4.9)
has source \(K(\mathbf Z,3)\), a different fibre.
Surjectivity of its pullback modulo two does not
provide the integral lift needed in Lemma~4.6. The extra summand in the
obstruction is detected already by the pullback to
projective space.

The same distinction concerns the account of the
eight-dimensional case in \cite[p.~2]{ib:aw-bound},
separately from its Theorem~A. In Crowley, Gu and
Haesemeyer \cite[Theorems~2.1, 2.3 and 2.5]{ib:cgh}
one can see exactly where the extra factor enters.
On the eight-skeleton, the successive subgroups of
ranks after the differentials of lengths three and
five are \(n\mathbf Z\) and
\(\gcd(2,n)n^2\mathbf Z\). Indeed, these are the
permanent ranks on the four- and six-skeleta by the
rank description of the twisted Atiyah--Hirzebruch
sequence \cite[Propositions~2.6--2.8]{ib:aw-twisted},
\cite[\S4]{ib:aw-bound} and Theorem~\ref{ib:skeleton-degree}.
The edge map takes the rank of a virtual
twisted bundle. Its image is generated by actual
twisted ranks, precisely the degrees under consideration.
Restriction to those skeleta does not affect the
successive obstructions in degrees three and five.
For the latter, the target in degree five has no
incoming contribution from degree two and restriction
is injective on cycles. The final index on the
eight-skeleton shows that the image of the differential
of length seven has order \(\gcd(3,n)n\), including
when \(4\mid n\).

There are two uses in the proof of
\cite[Theorem~1.2, p.~12]{ib:cgh}. For \(3\nmid n\)
the appeal is directly to their Theorem~2.5. For
\(3\mid n\) their Proposition~3.4 gives order dividing
\(n\) for the class of \(R_n(\xi)\) on the manifold.
They then use (2.7) to pass to order dividing \(n/2\)
for the differential when \(4\mid n\). The universal
calculation does not supply this improvement in either
branch. In reading the fraction in (2.7), division by
two cannot be performed on the generator \(R_n\) of
the cyclic group of order \(\gcd(3,n)n\) on p.~4
when \(4\mid n\). A bound saving this factor would
need a further argument on the manifold.
Our example makes no assertion of sharpness for
closed manifolds.

For an odd prime \(p\) and \(n\) a positive power
of \(p\), the formula for \(1\le j\le p\) gives
\(n^j\) up to \(j=p-1\) and \(p n^p\) at \(j=p\).
Compare Crowley and Gu
\cite[Theorem~1.5 and \S6, especially the use of
Proposition~6.8 on p.~19]{ib:cg-local}. Their argument
at the last stage uses the order \(pn\) in cohomology
localized at \(p\).
The extra factor in the displayed degree occurs when
the prime divides the period. For instance at
\(p=3\), \(j=3\), period five, the degree bound is
\(125\) and there is no factor three. In reading the
attainment assertion in part~(2) at the last two
dimensions one must require \(p\mid n\). A lower
bound on the least prime divisor alone will not give
this factor.

\subsection{Taking all the skeleta at once}

On the full \(K_n\), \(n>1\), the integral Bockstein of
\(u_n\) still has order \(n\). No finite degree works.
Indeed, one degree would have to be divisible by
\(n^j\) for every \(j\). In fact
\[
           \operatorname{Br}(K_n)=0,\qquad
           H^3(K_n,\mathbf Z)_{\rm tors}\simeq\mathbf Z/n.
\]
To see this also for a nonzero multiple \(r\beta_n u_n\)
of order \(k\), write \(r/n=b/k\) in lowest terms.
If a bundle existed, apply the
projective space test to \(K_n\) itself, in all dimensions.
In degree \(m\) the special linear obstruction pulled
back to projective space now has coefficient \(mb/k\)
modulo \(m\). Indeed \(H^2(K_n,\mathbf Z)=0\), and the
coefficient homomorphism
\(\mathbf Z/n\to\mathbf Z/m\), \(1\mapsto mb/k\),
gives this Bockstein. Thus \(a/n\) in
\eqref{ib:fractional-line} has reduced denominator \(k\)
and \(k^j\mid m\) for every \(j\). The cohomology
assertion follows also from universal coefficients,
since \(H_2(K_n)=\mathbf Z/n\) and \(H_3(K_n)\)
is torsion.

For the earlier arguments see Atiyah and Segal
\cite[proof of Proposition~2.1(v), p.~10]{ib:as-twisted}
for the obstruction at two, Antieau and Williams
\cite[Theorem~5.8 and Corollary~5.10]{ib:aw-twisted}
for the generator, and Hornbostel and Schr\"oer
\cite[Theorem~3.1 and second proof, pp.~9--11]{ib:hs-phantom}.
Looping a proposed factorization of the universal
Bockstein through \(B\mathrm{PU}(m)\) would pull the
generator on \(B(\mathbf Z/n)\) in degree two back
from a finite-dimensional group. Its powers are all
nonzero by the cyclic group calculation
\(H^*(B(\mathbf Z/n),\mathbf Z)=\mathbf Z[z]/(nz)\),
\(\deg z=2\). For general multiples one needs care,
since powers of a nonzero multiple of \(z\) can vanish.
The denominator argument above treats them all.

There are two further qualifications to the intermediate
question on scan~66.
\begin{enumerate}
\item On a finite CW complex every
\(v\in H^2(X,\mathbf Q/\mathbf Z)\) has finite order
since \(H_2(X,\mathbf Z)\) is finitely generated and
\(\mathbf Q/\mathbf Z\) is injective. For \(nv=0\),
exactness for multiplication by \(n\) writes \(v\)
as the image of a class with \(\mathbf Z/n\)
coefficients. Theorem~\ref{ib:skeleton-degree} realizes
it after increasing the degree. This gives the
surjectivity in \cite[1.8]{ib:brauer-I}, before
passing to integral degree three.
\item On the wedge of the spaces
\(S^2\cup_{\ell}e^3\), one for each prime \(\ell\)
with attaching map of degree \(\ell\), choose the
homomorphism \(\bigoplus_\ell\mathbf Z/\ell\to
\mathbf Q/\mathbf Z\) given by \(1\mapsto1/\ell\)
on every summand. It has infinite order. Its integral
boundary does too, since \(H^2(X,\mathbf Q)=0\).
Thus the image of the rational coefficient boundary
need not consist of torsion. Even in dimension three,
where all torsion in degree three is represented, the
intermediate question can have a negative answer.
\end{enumerate}

Finally the fixed-degree test applies in the initial
analytic setting. A finite CW complex is homotopy
equivalent to a finite simplicial complex
\cite[Theorem~2C.5]{ib:hatcher-at}. Realize the latter
as a subcomplex of a simplex. In the barycentric
subdivision retain the open set where the sum of the
coordinates belonging to vertices of the subcomplex
is positive. Setting all other coordinates to zero
and renormalizing is a retraction, with the straight
line homotopy on each simplex. Projecting an ambient
Euclidean space of even dimension onto the closed
simplex by nearest points and taking the inverse image
of this neighbourhood gives an open complex manifold
with the same homotopy type. Transport the class
\(u_2\) of the six-dimensional example there.
The analytic \(\mu_2\) is the same constant sheaf.
Any holomorphic projective lift of degree two would
give a continuous one. The example therefore excludes
such a lift in both categories, without identifying
their two groups of invertible functions.

\subsection{The same degree over a Stein algebra}
\label{ib:stein-degree}

Return to the holomorphic functions of scan~63.
On a connected Stein manifold the comparison with
continuous bundles works at each degree by the
Grauert--Oka principle, as Hotchkiss points out in
\cite[Remark~2.2]{ib:hot-torus}. Benoist and Hotchkiss
\cite[Propositions~3.1--3.2 and Theorem~6.1]{ib:stein}
make the comparison also over the ring of global
functions. Their Remark~6.3 asks about sharpness for
Stein spaces, and Theorem~6.8 gives period two and
index eight even after passage to the meromorphic
field. We apply their argument with
Theorem~\ref{ib:skeleton-degree}, following the
comparison in \cite{ib:degree-comparison}.

In the rest of this section write
\[
 b_j(n)=n^j\prod_{p\mid n}p^{v_p(j!)},\qquad
 b_0(n)=b_j(1)=1,\qquad D=2j+1\ \text{or}\ 2j+2 .
\]
Unless otherwise indicated \(j\geq1\).

\Needspace{8\baselineskip}
\begin{corollary}\label{ib:stein-sharp}
On every connected Stein manifold of complex dimension
\(D\), every Brauer class of period \(n\ge1\)
over the ring of holomorphic functions has a representative of
degree \(b_j(n)\). For each \(n\geq2\) there is such
a manifold \(S\) and a class for which the possible
degrees are precisely the positive multiples of
\(b_j(n)\). The same holds for the corresponding
holomorphic class and the image over the field of
meromorphic functions. The period remains \(n\).
\end{corollary}

\begin{proof}
A Stein manifold of complex dimension \(D\) has the
homotopy type of a CW complex of dimension at most
\(D\) \cite[proof of Corollary~6.2]{ib:stein}. In the
opposite direction we use the realization of a
countable \(D\)-complex by a Stein manifold of
complex dimension \(D\) in
\cite[Theorem~3.6]{ib:stein}. In our range \(D\ge3\)
the construction thickens an immersion of a locally
finite simplicial model in \(\mathbf R^{2D}\).
The thickening is parallelizable, with handles of
index at most \(D\), so Eliashberg's theorem applies.
Use this with the finite skeleton \(X\) of
Theorem~\ref{ib:skeleton-degree}.

For either passage, the topological bundle of matrix
algebras of degree \(m\) is classified by its
\(\mathrm{PGL}_m(\mathbf C)\)-torsor up to
isomorphism. The Oka principle applies to this
group and to the general linear groups, so it
preserves the sets of representatives at each
degree and the equivalence in
Proposition~\ref{ib:matrix-descent}. The monoidal
equivalence of vector bundles on \(S\) with finite
projective modules over \(\mathcal O(S)\) in
\cite[(2.2) and Proposition~3.2]{ib:stein} respects
rank and the isomorphism
\(A\otimes A^{\rm op}\simeq\operatorname{End}(A)\).
Thus it carries precisely the algebras in question
in both directions. This proves the assertions over
\(\mathcal O(S)\) and on \(S\), using
\cite[Theorem~3.5]{ib:stein} to identify the class
with its integral class of degree three. On the
universal example even the special linear obstruction
in the analytic topology is fixed, by the identification
of the two sheaves of \(m\)-th roots of unity and the
vanishing of \(H^2(S,\mathbf Z)\).

For the last assertion one can use
\cite[Corollary~5.3 and Theorem~6.7]{ib:stein}. Here is the
index argument of their Proposition~6.6 in the finite
homotopy type case. Put \(R=\mathcal O(S)\) and
\(K=\mathcal M(S)=\operatorname{Frac}(R)\).
For the last equality a meromorphic function has
a coherent ideal of denominators, with a nonzero
global section by Cartan's Theorem~A. Let \(A\)
represent the class over \(R\), of degree \(m\).
If the index over \(K\) is \(r\), a simple right
\(A_K\)-module has dimension \(mr\) over \(K\),
by writing \(A_K\) as a matrix algebra over its
division algebra. Extend a finite presentation over
\(A\) by clearing its denominators. Analytification
gives a coherent right module of generic rank
\(mr\). Indeed the presenting matrix has its generic
rank on a nonempty open set, by its minors in local
frames, or by writing the finite projective modules
as summands of free ones.

The image of a homotopy equivalence \(X\to S\) is
compact. Take a connected relatively compact Stein
neighbourhood of this set, using a sublevel of a
strictly plurisubharmonic exhaustion. Near the compact
set the module admits a resolution of length at most
\(D\) by right \(A^{\rm an}\)-modules locally free
as holomorphic vector bundles. Indeed at each step
use Cartan's Theorem~A and compactness to surject
onto the current coherent module by a finite free
\(A^{\rm an}\)-module, shrinking to a smaller Stein
sublevel as needed. Fix the nested sublevels in
advance, choosing generators on the closure of the
next one at each step. The last kernel is locally free
over the structure sheaf since the local rings are
regular of dimension \(D\). Take all these sublevels
large enough to contain the compact image.

For a nonzero term of vector bundle rank \(ms\)
in this resolution, the algebra of module
endomorphisms has degree \(s\) and the given Brauer
class. Its tensor product with
\((A^{\rm an})^{\rm op}\) is the full algebra of
vector bundle endomorphisms, by the calculation
for a right module over a matrix algebra. Pull back
to \(X\). Each \(s\) is divisible by \(b_j(n)\), so
their alternating sum \(r\) is also. The representative
of degree \(b_j(n)\) over \(R\) gives the reverse
divisibility and supplies all the multiples after
extension to \(K\). For preservation of period one can apply
the same argument to each power of the class. If
that power splits over \(K\), one has \(r=1\)
for it, so its topological period divides one.
This also follows from
\cite[Corollary~5.3]{ib:stein}.
\end{proof}

Thus at fixed period the factorial in
\cite[Corollary~6.2]{ib:stein} contributes just its
prime factors supported on \(n\), with their full
multiplicities. At period four in dimension eight
one gets an algebra of degree \(128\) whose generic
fibre is a division algebra over the meromorphic
field.
These examples concern classes extending over the
Stein manifold. They give no upper bound for
arbitrary ramified classes over its meromorphic field.

\subsection{Which multiplicities occur on a gerbe?}
\label{ib:weight-degree}

There is another interpretation of the fixed-degree
question. For a finite connected CW complex \(M\),
a banded \(\mu_n\)-gerbe is described locally by
the trivial gerbe and a class
\(\xi\in H^2(M,\mathbf Z/n)\) on triple overlaps.
Here and below cochains on covers may be taken after
refinement. The band identifies the stabilizer with
\(\mu_n\) compatibly in all charts. A regular complex
bundle of rank \(nk>0\) has fibre \(k\) copies of the
regular representation at each point. Thus every
character must occur with multiplicity \(k\).

Becerra and Lupercio
\cite[(7.3)--(7.7), Proposition~7.3 and Theorem~7.4]{ib:regular}
use this to construct a regular bundle of rank
\(n b_j(n)\) when \(\dim M\le D\).
In fact the character idempotents split a bundle into
weights \(a\in\mathbf Z/n\). With their convention
the local matrices in weight \(a\) have scalar
defect the \(a\)-th power of the gerbe cocycle.
They are the transitions of a twisted bundle for
\(a\beta_n\xi\). Conversely, a matrix algebra bundle
representing this Brauer class gives such transitions
in the same degree. Lift the projective transitions
locally, then adjust by a scalar cochain to obtain
the specified defect, using the exponential sequence.
These operations are inverse up to the choices of
lifts and the corresponding line twists.

Thus the least possible positive regular multiplicity
in virtual bundles is the least common multiple of
the indices of the twists. It is attained by an actual
bundle whenever twice this multiplicity is at least
\(\dim M-1\). Indeed, to realize a difference in one
weight, embed the subtrahend in the minuend. The
twists cancel in the bundle of homomorphisms.
On each characteristic disk the fibre of injections
retracts onto the complex Stiefel manifold, which
is \(2k\)-connected for rank difference \(k\) by
the successive sphere fibrations. This suffices for
extension by cells, and the cokernel realizes the
difference \cite[Lemmas~2.1--2.2]{ib:regular}.
The bound of Antieau and Williams applies to each
twist, whose period divides \(n\). Consequently the
indices of all these twists divide \(b_j(n)\), and
\(b_j(n)\ge2^j\ge j+1\) if \(n>1\).
This explains in particular the earlier realization
of the upper degree by the weight-one bundle.
For the universal skeleton it gives the prescribed
special linear obstruction too, since the Bockstein
there is injective. For any CW complex of dimension
at most \(D\) one can then pull back from the finite
universal skeleton, as in
\cite[proof of Theorem~3.3 and Remark~3.4]{ib:stein}.
Only the space classifying a \emph{fixed} finite
coefficient group is used here. On a finite-dimensional
complex with infinitely many cells a map to the direct limit
of the projective classifying spaces need not factor
up to homotopy through a finite stage. The class
of infinite order on the wedge above illustrates the same
failure of bounded denominators.

The comparison in \cite{ib:degree-comparison} applies
the lower bound to weight one. In fact one can prescribe
all the weights independently.

\Needspace{8\baselineskip}
\begin{corollary}\label{ib:weight-ranks}
On the banded \(\mu_n\)-gerbe of \(u_n|_X\) in
Theorem~\ref{ib:skeleton-degree}, the lists of
multiplicities of complex vector bundles are exactly
\[
             k_a\in b_j\bigl(n/\gcd(a,n)\bigr)
                              \mathbf Z_{\geq0}
               \qquad (a\in\mathbf Z/n).
\]
In particular the least regular rank is \(n b_j(n)\).
\end{corollary}

\begin{proof}
Write \(a/n=c/d\) in lowest terms, so that the
twist has period \(d\). Weight zero is unrestricted.
For \(d>1\) sufficiency follows by taking a Bockstein
preimage at period \(d\), applying
Theorem~\ref{ib:skeleton-degree} and using the
transitions above. Take the sum over the weights.

Conversely, suppose \(m=k_a>0\), so \(d\mid m\).
The unique special linear obstruction at this degree
is induced by \(1\mapsto mc/d\) from \(\mathbf Z/n\)
to \(\mathbf Z/m\), by the integral Bockstein.
In the test on \(\mathbf{CP}^j\) use the same
\(n\)-th power map. With \(c_1(E)=b x\) and
\(q^*E=(H^h)^{\oplus m}\) the two equations become
\[
        -b\equiv mc/d\pmod m,\qquad nb=mh.
\]
Thus \(h/n=b/m\) has reduced denominator \(d\).
Apply \eqref{ib:fractional-line} with this exponent
to get \(b_j(d)\mid m\). Since \(b_j(d)\mid b_j(n)\)
for \(d\mid n\), the regular assertion follows.
\end{proof}

For instance, on the eight-skeleton for \(n=4\)
the least positive multiplicities in weights
\(0,1,2,3\) are \(1,128,16,128\).
The least regular rank is \(512\).
The five-dimensional case of order two is
\cite[Theorem~7.5]{ib:regular}.

\paragraph{The individual differentials.}
The same calculation supplies examples for
\cite[Question~10.1]{ib:regular}. Use a finite
simplicial model \(M\) of the universal \(D\)-skeleton
of the same dimension, with the transported gerbe.
Use a simplicial two-cocycle on its barycentric
subdivision as twisting elements for the constant
groups \(\mu_n\) as in
\cite[Proposition~7.1 and \S8.2]{ib:regular}.
In the cellular spectral sequence for complex
\(K\)-theory the left edge consists on page two of
compatible representation classes. There are no
incoming differentials there. Survivors to page
\(2s+1\) are the families which extend virtually
over the \(2s\)-skeleton, by the exact couple of
skeletal pairs \cite[Proposition~6.1 and
Theorems~6.2, 6.4]{ib:regular}. In particular the
least positive multiple of the regular representation
surviving to this page is \(b_{s-1}(n)\) for
\(1\le s\le j\), and the least surviving the next
differential is \(b_s(n)\). Indeed the same upper
bounds apply on these smaller skeleta. Cellular
approximation of the chosen equivalence from the
universal skeleton supplies the corresponding lower
bounds by pullback, valid also for differences
of bundles. In dimension two the classes of degree
three vanish and one copy suffices. It follows that
the differential on this first surviving multiple
has order
\[
        \frac{b_s(n)}{b_{s-1}(n)}
                 = n\prod_{p\mid n} p^{v_p(s)} .
\]

For the single stabilizer group \(\mu_n\), this is
the minimum universal Adams multiplier of
\cite[(5.1)]{ib:regular} unless \(2\Vert n\) and
\(s\) is even. To check the minimum with this
restricted family, take a generator \(z\) of the
character group. In an operation
\(\sum_k c_k\psi^k\) with positive indices, cancellation
on the Bott summand of \(S^{2s}\) applied to \(z\)
requires
\[
             \sum_{k\equiv a\bmod n}c_k k^s=0
                       \quad(a\bmod n).
\]
The coefficient of \(z\) in the image of the regular
representation is \(\sum_{(k,n)=1}c_k\).
For a unit residue \(a\), all the \(k^s\) in that
residue agree modulo \(g_s(n)=\gcd_{u>1,\ u\equiv1\bmod n}
(u^s-1)\)
and are units there. Indeed for
\(p\mid n\) divide two such \(k\)'s in
\(\mathbf Z_p^\times\). The quotient is one modulo
\(p^{v_p(n)}\), so its \(s\)-th power is one modulo
\(p^{v_p(n)+v_p(s)}\) by binomial expansion, with
one more factor two for \(2\Vert n\) and even \(s\)
by factoring the first square. These are exactly
the prime powers of \(g_s(n)\)
\cite[Propositions~3.1--3.2 and proof of
Theorem~5.1]{ib:regular}. Thus every unit-residue
sum of the \(c_k\) is divisible by \(g_s(n)\).
The converse follows by taking an integral linear
combination of \(u^s\,\mathrm{id}-\psi^u\) for the
indicated \(u\). This gives the asserted equality
and explains the extra factor two in the exceptional
case. The comparison there concerns this particular
edge calculation, without a claim about all fibre
families.

\subsection{The obstruction on the free cells}
\label{ib:dense-free}

There is a further use of the cone in the proof of
Theorem~\ref{ib:skeleton-degree}. Can the largest
required rank persist when the stabilizers disappear on
a dense open set? Becerra and Lupercio
\cite[Theorem~D, \S8 and Question~10.3]{ib:regular}
obtain this in dimension five. They make the top cells
free, then follow the fifth differential into the
cohomology of the coarse space. In larger dimensions
other differentials can enter its analogue. We shall
instead test the bundle on the boundary of the cone.
The two weight summands there need only extend
\emph{together}. This possible cancellation is the
point of the calculation.

\Needspace{8\baselineskip}
\begin{theorem}\label{ib:dense-rank}
For every \(D=2j+1\) or \(2j+2\), \(j\geq1\), there is
a finite connected simplicial complex of groups of
dimension \(D\), with groups \(1,\mu_2\) and dense free
locus, on which the least regular rank is
\[
           2b_j(2)=2^{j+1+v_2(j!)}.
\]
Every regular rank is a multiple of this one. Over the
whole nonfree locus the least regular rank is
\(2b_{j-1}(2)\) in odd dimension and \(2b_j(2)\) in
even dimension.
\end{theorem}

\begin{proof}
\emph{The complex and the upper bound.}
Use the simplicial complexes of groups of Pardon
\cite[Definition~2.1, pp.~5--6]{ib:pardon} and the
construction of \cite[(8.4) and Lemma~8.4]{ib:regular}.
Take a finite simplicial model \(M\) of the homotopy
type of the \(D\)-skeleton of \(K_2\), of the same
dimension \cite[Theorem~2C.5]{ib:hatcher-at}.
Make it pure by adjoining a \(D\)-simplex with fresh
extra vertices along each lower-dimensional maximal
face. Each new simplex retracts by deformation onto
the face. Write \(\xi\) for the transported universal
class and \(S=M^{(D-1)}\).

Represent \(\xi\) by a normalized two-cocycle on
chains of faces. With group \(\mu_2\) at each simplex,
identity face injections and these twisting elements
on triples, the resulting orbispace is the banded
gerbe \(\mathcal G\) of class \(\xi\). Indeed, on
open stars one has the trivial gerbe and on triples
the prescribed cocycle. Now put the trivial group
on each \(D\)-simplex, retaining the twists. The
group containing a twist belongs to the smallest
simplex in the triple and is unchanged for every
strict triple. Thus the cocycle identity still gives
coherence and the injections are compatible. We obtain
\[
         \mathcal X\longrightarrow\mathcal G
                           \longrightarrow M .
\]
The first map is induced by subgroup inclusion. It
is an equivalence over \(S\). The interiors of the
\(D\)-simplices are free and their union is dense by
purity. The regular bundle of rank \(2b_j(2)\) pulls
back from \(\mathcal G\), since a multiple of the
regular representation restricts to such a multiple
on each subgroup.

\emph{The rank over \(S\).}
Put \(i=j-1\) for odd \(D\), \(i=j\) for even \(D\).
The universal bound in dimension \(D-1=2i+2\) or
\(2i+1\), respectively, gives rank \(2b_i(2)\) on
\(\mathcal G|_S\). For \(i=0\) the Bockstein is zero
and rank two suffices. For \(i>0\) map the
\((D-1)\)-skeleton of \(K_2\) to \(M\) by the chosen
equivalence on the \(D\)-skeleton. Cellular
approximation places the map in \(S\). Pullback of
\(\xi\) gives the universal class, so the corresponding
divisibility follows from
Corollary~\ref{ib:weight-ranks}. This proves also
the assertion on \(\mathcal X\) for even \(D\).

\emph{The boundary test for \(D=2j+1\).}
Take a regular bundle \(V\) of rank \(2k\) on
\(\mathcal X\). With \(H=\mathcal O(1)\) on
\(\mathbf{CP}^j\), choose the map
\(f:\mathbf{CP}^j\to S\) as in the necessity proof
of Theorem~\ref{ib:skeleton-degree}, followed by
a cellular homotopy equivalence of the
\(D\)-skeleton with \(M\).
Then \(f^*\xi=c_1(H)\bmod 2\). For the coordinate
squaring map \(q\), the composite \(fq\) extends
over the cone into \(M\).

The pulled back gerbe on \(\mathbf{CP}^j\) is the
gerbe of square roots of \(H\), since taking square
roots of its transitions gives this cocycle. It
carries the tautological odd line \(L\) with
\(L^2=H\) pulled back from the base. Compare
\cite[(9.1)--(9.2)]{ib:regular} in dimension two.
On this gerbe \(V\) takes the form
\[
                  E_0 \oplus (L\otimes E_1),
\]
where the two \(E_i\) are ordinary bundles of rank
\(k\) on projective space, written also for their
pullbacks. Indeed the even summand descends and so
does the odd summand tensored by \(L^{-1}\), since
both then have trivial stabilizer action. In
particular, \(E_0\) comes by \(f\) from a bundle
on \(S\).

We claim that the ordinary bundle
\begin{equation}\label{ib:combined-boundary}
                 q^*E_0\oplus(H\otimes q^*E_1)
\end{equation}
is trivial. To see the issue, the extension of \(fq\)
is into the \emph{coarse} space, where \(V\) is
not given. Choose a section of the pulled back
\(\mathcal G\) over the cone. This is possible by
contractibility. On the boundary this chooses a
square root of \(q^*H=H^2\), necessarily isomorphic
to \(H\), since \(H^2(\mathbf{CP}^j,\mathbf Z)\) has
no two-torsion. Evaluation on the section therefore
gives exactly \eqref{ib:combined-boundary} there.

Here is the extension of this evaluated bundle.
Use a finite simplicial model of \(\mathbf{CP}^j\)
of dimension \(2j\) with a homotopy equivalence to
projective space. Pull back the cone map and make it
simplicial after subdivision, keeping the boundary in
\(S\) during the homotopy
\cite[Theorems~2C.1 and 2C.5]{ib:hatcher-at}.
In the star proof of simplicial approximation, the
image of a vertex on the boundary belongs to \(S\),
so any vertex whose open star contains this image
lies in its carrier in \(S\). The straight homotopy
on boundary simplices stays in \(S\). Choose the
section over this new cone, extending it along
the boundary homotopy. For the latter, the
cylinder retracts onto the end where the section
is given, so the gerbe class there is zero and
any difference torsor extends as well.

On the inverse image of \(S\) evaluate \(V\) on the
chosen section. The remaining open simplices of the
cone all have dimension \(D\), each mapping
isomorphically to an open top simplex of \(M\).
Pull back \(V\) by the characteristic disk of
each such free cell of \(\mathcal X\)
\cite[Lemma~2.1]{ib:regular}. This gives an ordinary
bundle on that disk.
Its map to \(\mathcal G\) and the chosen section
over this disk are isomorphic, since their difference
is a \(\mu_2\)-torsor on the disk. Over the boundary,
where \(\mathcal X\to\mathcal G\) is an equivalence,
this gives the required bundle isomorphism to the
one already constructed. Glue along each boundary
separately. All intersections of distinct such disks
belong to the subcomplex on which the evaluated bundle
has already been fixed.
The resulting ordinary bundle on the cone is trivial.
Restriction, homotopy invariance along the boundary
cylinder and the homotopy equivalence prove the claim.

\emph{Why the even summand cannot cancel the obstruction.}
In positive degrees below \(2j\) one has
\(H^*(S,\mathbf Q)=0\). Indeed in these degrees
restriction from \(M\) is an isomorphism, and the same
holds from \(K_2\) to its \(D\)-skeleton. The positive
rational cohomology of \(K_2\) vanishes by the path
fibration, whose fibre \(B(\mathbf Z/2)\) is rationally
acyclic by transfer. Hence
\[
       [E_0]=k+c t^j,\qquad c\in\mathbf Z,
       \qquad t=[H]-1 .
\]
In fact the lower positive components of the Chern
character vanish, and the first term of
\(\operatorname{ch}(t^a)\) is \(c_1(H)^a\).
Apply the inverse of \(q^*\) over the rationals
to \eqref{ib:combined-boundary}. We obtain
\[
       [E_1]=(1+t)^{-1/2}(k-c t^j),\qquad
       k\binom{-1/2}{j}-c\in\mathbf Z .
\]
The integer \(c\) cannot change the denominator.
All factors \(1,3,\ldots,2j-1\) in the numerator
are odd, so \(2^{j+v_2(j!)}\mid k\), as required.
\end{proof}

This gives attainment with dense free locus in every
higher dimension in the first part of
\cite[Question~10.3]{ib:regular}. For instance in
dimension nine the least ranks on the nonfree locus
and the entire complex are \(32\) and \(256\).
The argument uses finite complexes of groups. It
does not impose a smooth orbifold structure or
treat the question about odd-prime monodromy.

The vanishing below \(2j\) is essential to this test.
For example, consider \(j=2\) and \(k=4\)
\cite{ib:vi-weight}. In \(\mathbf Z[t]/(t^3)\) the classes
\[
             A=4+t,\qquad B=4-3t+2t^2
\]
satisfy \(q^*A+(1+t)q^*B=8\), although \(b_2(2)=8\)
does not divide \(4\). Indeed substitution of \(2t+t^2\)
for \(t\) gives \(4+2t+t^2\) and \(4-6t+5t^2\),
respectively. The first class \(A\) cannot be the
even summand here, since \(c_1(A)=c_1(H)\ne 0\).
With the allowed first class \(4+ct^2\) the coefficient
of \(t^2\) in the second would have to be \(3/2-c\).

One can read the last differential from these ranks
\cite{ib:degree-comparison}. Suppose \(D=2j+1\) and
use the normalization \(\omega\) of
\cite[(6.2), Definition~6.3 and Theorem~6.4]{ib:regular}.
It is regular on \(S\) and has rank two on the free
cells. The least positive \(a\) for which \(a\omega\)
is realized virtually is \(b_j(2)\), and on \(S\) it
is \(b_{j-1}(2)\). Indeed every sufficiently large
multiple of the virtual minimum occurs as an actual
multiplicity by that theorem. Apply our divisibility
to two successive such multiples and subtract. The
bundles constructed above give the reverse divisibility.
Since \(S\) is the \(2j\)-skeleton, the last differential
on \(b_{j-1}(2)\omega\) therefore has order
\[
              b_j(2)/b_{j-1}(2)=2^{1+v_2(j)}.
\]
Thus for the family \(1,\mu_2\) it attains the Adams
multiplier \(g_j(2)\) when \(j\) is odd. The trivial
group adds no condition on the multiplier, since
the trivial representation already occurs among
the tests for \(\mu_2\). For even \(j\) the order
here is half that multiplier. At \(j=2\) Becerra and
Lupercio prove the upper bound four for this family
on the surviving regular multiple
\cite[p.~27, after Question~10.1]{ib:regular}.
The calculation on our examples alone gives no such
upper bound in higher even stages.

\section{Classes from the fundamental group}
\label{ib:discrete-brauer}

The second half of \cite[scan~66]{ib:montpellier46}
begins again with a universal space, this time the
universal cover \(\widetilde X\) of \(X\). Let
\(\pi=\pi_1(X)\). For \(A=\mathbf Z/n\) with trivial
action the exact sequence begins
\begin{equation}\label{ib:brauer-inflation}
 0\longrightarrow H^2(\pi,A)
 \longrightarrow H^2(X,A)
 \longrightarrow \operatorname{Hom}(\pi_2(X),A)^\pi
 \longrightarrow H^3(\pi,A).
\end{equation}
Indeed, filter the double complex of group cochains
with values in the cochains of the cover. Computing
group cohomology first gives cochains of the base,
since lifts of each simplex form a free orbit and on
each orbit the cochain module is coinduced. The other
order gives \(H^i(\pi,H^k(\widetilde X,A))\).
The row \(k=1\) vanishes. The group in bidegree
\((0,2)\) is the stated invariant group by Hurewicz
and universal coefficients. Its only possible outgoing
differential is \(d_3\) to \((3,0)\), as displayed.
In particular the middle restriction need not be
surjective on the strength of the displayed portion
of the manuscript alone.

Grothendieck proposes to realize the first term by
homomorphisms \(\pi\to\mathrm{PGL}_n(\mathbf C)\)
up to conjugation. This is a sufficient condition,
since the associated flat bundle has constant transition
functions, and taking its obstruction is inflation.
The restriction to flat bundles needs separate justification
for a converse. The cocycle
\[
            U_gU_h=c(g,h)U_{gh}
\]
now uses matrices, with a single matrix for each group
element. Its coefficient in the last question on
scan~67 is \(\mathbf C^\times\) as an abstract group.
The natural map from \(H^2(\pi,\mathbf Q/\mathbf Z)\)
is injective, since the subgroup of roots of unity is
divisible and splits off as an abelian group. We take
the actions on both coefficient groups to be trivial.

\Needspace{9\baselineskip}
\subsection{Finite quotients and holomorphic bundles}

\begin{proposition}[Schr\"oer's criterion]
\label{ib:analytic-multipliers}
Suppose every class in \(H^2(\pi,\mathbf Z/n)\) comes
from a finite quotient for every \(n>0\). Then every
torsion multiplier in \(H^2(\pi,\mathbf C^\times)\)
is realized in some finite degree. If \(X\) is a
connected complex manifold and
\(\operatorname{Hom}(\pi_2(X),\mathbf Q/\mathbf Z)^\pi=0\),
every torsion class in \(H^2(X,\mathcal O_X^\times)\)
is realized by a flat holomorphic projective bundle.
\end{proposition}

\begin{proof}
These are the steps in
\cite[Proposition~3.3 and Theorem~4.1, pp.~10--11]{ib:sch-analytic}.
Schr\"oer assumes goodness in the sense of Serre.
It implies the stated condition by comparison with
continuous cohomology of the profinite completion.
Continuous cochains with finite coefficients factor
through finite quotients by compactness.

Lift a torsion multiplier by Kummer to a class with
values in \(\mu_n\). In the analytic case do the same
on \(X\). The right-hand term of
\eqref{ib:brauer-inflation} preceding \(H^3\)
vanishes by inclusion into the indicated invariant
group. In either case one obtains a normalized cocycle
\(c\) on a finite quotient \(G\). On a space with
basis \((v_h)_{h\in G}\) take
\[
              U_gv_h=c(g,h)v_{gh}.
\]
The two-cocycle identity says exactly that
\(U_gU_k=c(g,k)U_{gk}\). Projectivize and inflate
to \(\pi\). In the analytic case form the bundle by
descent along the universal cover. The transition
matrices are locally constant, hence holomorphic,
and the defect has the required class. The degree
here is \(|G|\), which need not be \(n\).
\end{proof}

For the finite quotient construction one can also
normalize all determinants by roots of unity. Indeed
the displayed matrices are monomial with root-of-unity
entries. The resulting change of cocycle is a
coboundary with coefficients in \(\mathbf Q/\mathbf Z\).
Thus the corresponding question with these coefficients
has an affirmative answer for classes coming from
finite quotients.

For instance a complex torus \(X=\mathbf C^g/\Lambda\)
has contractible universal cover. Every alternating
form on the lattice with values in \(\mathbf Z/n\)
comes from \(\Lambda/n\Lambda\). In a basis, take a
triangular bilinear cocycle with the prescribed
antisymmetrization. Its evaluation on the coordinate
two-tori determines the cohomology class. This proves
the hypothesis directly in this case. Compare
\cite[Corollary~4.2 and the discussion following it]{ib:sch-analytic}.
All these holomorphic Brauer classes have trivial
continuous obstruction, since \(H^3(X,\mathbf Z)\)
is free. For \(g\ge2\) there are nonzero classes
among them. Indeed the map
\(H^2(X,\mathbf Z)\to H^2(X,\mathcal O_X)\) has
nonzero image \(L\). After complexification it is
represented on constant forms by taking their
\((0,2)\) part, by the de Rham and Dolbeault resolutions.
A nonzero constant \((0,2)\) form cannot be
\(\bar\partial\)-exact. Its product with a complementary
constant form can be chosen to have nonzero integral,
contrary to Stokes' theorem. The group \(L\) is nonzero, free and
finitely generated. For \(n>1\) and \(v\in L\) a
basis element, \(v/n\) defines a class of order \(n\)
in the quotient by \(L\), hence in
\(H^2(X,\mathcal O_X^\times)\) by the exponential
sequence.

\subsection{The two questions about arbitrary groups}

The following examples use the computations in
\cite[\S18]{ib:sa18-check},
\cite[cote~46, questions 16--17]{ib:second-picard}
and \cite[scans~66--67]{ib:46-brauer-notes}.
One needs both the order of the multiplier and the
dimension of a module for the twisted group algebra.

\Needspace{6\baselineskip}
\begin{proposition}\label{ib:pauli-multiplier}
Let \(G_s=(\mathbf Z/2)^{2s}\), with elements denoted
by pairs \((a,b)\) of binary vectors of length \(s\).
The multiplier
\[
         c\bigl((a,b),(a',b')\bigr)=(-1)^{b\cdot a'}
\]
has order two for \(s>0\), and the degrees of its
projective representations over \(\mathbf C\) are
precisely the positive multiples of \(2^s\). The
same formula on pairs of finite support in countably
many coordinates has order two and admits no nonzero
finite-dimensional projective representation.
\end{proposition}
\begin{proof}
Bilinearity gives the cocycle identity. Coboundaries
on an abelian group are symmetric, whereas the two
orders of the generators of one pair give opposite
signs. This proves the order assertion for both
coefficient groups. After changing lifts by a
one-cochain we may assume that the given multiplier
itself occurs. For one pair take
\[
 S=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 D=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
Both square to one and \(DS=-SD\). The four matrices
\(S^aD^b\) are a basis of \(M_2(\mathbf C)\), with
multiplication twisted by the indicated signs.
Tensoring these bases for the \(s\) pairs identifies
the twisted algebra with \(M_{2^s}(\mathbf C)\).
Its modules are sums of the column module, as one
sees by applying the diagonal matrix units. Conversely
these sums give all the asserted degrees. Restriction
from countably many pairs forces divisibility by
\(2^s\) for every \(s\), as claimed.
\end{proof}

Already \(s=2\) excludes degree two for the indicated
class in \(H^2(G_s,\mathbf Z/2)\). The infinite example
excludes even variable degree for the last question
on scan~66. Hornbostel and Schr\"oer
\cite[Theorem~5.2 and Propositions~5.5--5.6]{ib:hs-phantom}
treat the stronger problem for all bundles over the
classifying space of an abelian torsion group in a
specified range. Here is the connection for this
example. The inclusions of successive finite groups
split, and each is a finite \(2\)-group. Hence the
hypotheses of their Proposition~5.5 apply. Even its
finite-stage input suffices. On \(BG_s\), each
continuous projective bundle comes from a projective
unitary representation, by the theorem of Dwyer and
Zabrodsky \cite{ib:dz-maps} used there. See also
\cite[Lecture~7, slide 7-6, pp.~72--73]{ib:dw-class}
with source a finite \(2\)-group and target the
compact Lie group \(\mathrm{PU}(m)\). The connecting homomorphism
\(H^2(G_s,\mathbf C^\times)\to H^3(G_s,\mathbf Z)\)
is an isomorphism by averaging with additive complex
coefficients. The constant and continuous exponential
sequences give the same integral class on such a
representation. Thus a bundle realizing the integral
boundary of the infinite example would have degree
divisible by \(2^s\) on every \(BG_s\). This last
comparison uses the finite group theorem. The
calculation for representations needs no such input.

One can see the same obstruction without identifying
bundles with representations. This gives another link
to \eqref{ib:fractional-line}. We use the integrality
of the Chern character on a torus as in the computation
of Hotchkiss
\cite[Lemmas~3.3--3.4 and p.~7]{ib:hot-torus}.
In his Theorem~4.1 on complex tori the hypotheses
include absence of nonzero integral Hodge classes in
degrees two and four. Here the bundle is pulled back
from a finite group. Triviality on a finite cover of
the real torus will supply the needed identity for its
Chern character.

Map \(T=(S^1)^{2s}\to BG_s\) by reduction of the lattice
modulo two. Suppose a continuous projective bundle of
degree \(m\) represents the integral boundary of \(c\)
on \(BG_s\), and pull it back to \(T\).
The class has order two by averaging, so \(m\) is even.
Since \(H^3(T,\mathbf Z)\) has no torsion, there is a
vector lift \(E\). In the coordinate basis \(x_i,y_i\)
of \(H^1(T,\mathbf Z)\) put
\(\omega=\sum_i x_i y_i\). Then
\[
                   c_1(E)\equiv (m/2)\omega\pmod m .
\]
Indeed, view the signs of \(c\) in \(\mu_m\).
The two classes in \(H^2(BG_s,\mathbf Z/m)\), this one
and the special linear obstruction, have the same
integral boundary. Their difference comes from
\(H^2(BG_s,\mathbf Z)\), which is torsion by transfer
and pulls back to zero. On the torus the cocycle is the
sum of the cup products of the coordinate pairs with
coefficient \(m/2\), for which the order of the pair
does not matter. Now apply \eqref{ib:det-sl}.

Twisting by a line, arrange \(c_1(E)=(m/2)\omega\).
The composite of doubling on \(T\) with the map to
\(BG_s\) is nullhomotopic. Thus the doubled pullback
of \(E\) is a sum of \(m\) copies of one line. Comparison
of the first Chern classes gives \(2\omega\) for the
class of that line. As doubling acts on degree \(k\)
by \(2^k\), this proves
\[
            \operatorname{ch}(E)
              =m\exp(\omega/2)=m\prod_{i=1}^s(1+x_i y_i/2).
\]
Its top coefficient is integral. Indeed, the split
sequence for a product and its smash product, iterated
over the circles, decomposes reduced \(K^0(T)\) into
pullbacks from even spheres by coordinate projections
followed by collapse of the fat wedge. The character
of a Bott generator is integral on each such sphere
\cite[pp.~53--55, Proposition~4.3]{ib:hatcher-k}.
This proves \(2^s\mid m\) again.

For the unrestricted question on scan~67 there is
also a much smaller group. Taking determinants gives
\(c^m=\partial(\det U)\) in degree \(m\). On
\(\mathbf Z^2\) take
\(c((r,s),(u,v))=2^{rv}\). The two generators would
have invertible lifts satisfying \(UV=2VU\), which
would imply \(2^m=1\). This cohomology class has
infinite order by the same symmetry test. In contrast
the continuous Brauer group of the classifying
two-torus is zero, since there is no integral
cohomology in degree three.

\section{Restriction of scalars and the existence of a point}
\label{ib:restriction-scalars}

Why does Grothendieck interrupt the proof of the torsor
formula to check for a point? On
\cite[scans~68--69]{ib:montpellier46} a space on
which the group acts has already passed the test with
two variables. If there are two points, there is a
unique group element carrying the first to the second.
But restriction of scalars can turn a nonempty scheme
into the empty scheme. Over an inseparable extension
the test for a geometric point of the restriction
already involves nilpotents.

Write \(L/k\) for the finite extension \(k'/k\) of
the sheet, \(\pi:\operatorname{Spec}L\to\operatorname{Spec}k\)
and \(R_L X'\) for the restriction denoted there
by \(X_1\) or by a product sign. Work with sheaves,
so that no representability assumption is needed
for the adjunction
\[
             (R_L X')(T)=X'(T_L),
             \qquad T_L=T\times_k L .
\]
For \(T=\operatorname{Spec}k\) this gives (i) with
\(X'\) in the right member. On an affine scheme of
finite type use a basis of \(L\) to expand each
variable and equate the coefficients of each equation.
This constructs the restriction as an affine scheme.
In particular the calculations below refer to schemes
on all test algebras.

The later French reading in (ii) is \emph{simple},
and the proof uses \emph{simplicit\'e} over \(k'\)
\cite[scans~69--71]{ib:46-res-reading}.
The English reading has smooth over \(k\) in
the statement. For this argument we take \(G'\)
smooth over \(L\), as in the proof. Smoothness over
\(k\) would exclude the purely inseparable example, since
\(L\otimes_k\bar k\) then has nonzero nilpotents
which inject into the functions locally at the
identity by faithful flatness.
Grothendieck expressly records this meaning of
\emph{simple} and the risk of confusion for algebraic
groups in \cite[0, 19.0.1, p.~69, note~1]{ib:egaiv1}.
There is no hypothesis on normal subgroups here.
The group acting on \(P_1\) is \(G_1=R_LG'\).
The wording of the question about counterexamples in
the margin is uncertain
\cite[notes on scan~69]{ib:46-twists}.
We consider it separately for the two topologies.

\subsection{Which torsors correspond?}
\label{ib:shapiro}

For the smooth affine case see Conrad
\cite[Lemma~4.1.6, p.~575, referring to Oesterl\'e, IV, 2.3]{ib:conrad-ff}
and Milne \cite[(23), Lemma~3.44 and Proposition~3.50]{ib:milne-groups}.
The following description of the image makes explicit
the descent on the sheet. Compare
\cite[Proposition~B.1.6 and Lemma~B.1.7]{ib:donlagic}
and \cite[cote~46, question~18]{ib:second-picard}.

\Needspace{8\baselineskip}
\begin{proposition}\label{ib:restriction-image}
Let \(G'\) be an algebraic group over \(L\). The functor
from fppf \(R_LG'\)-torsors over \(k\) to fppf
\(G'\)-torsors over \(L\) given by base change and
evaluation is fully faithful. Its essential image
consists of those \(P'\) for which
\[
              P'(L\otimes_k A)\ne\varnothing
\]
for some nonzero \(k\)-algebra \(A\) of finite type.
On this image the inverse is restriction of scalars.
The image is the whole category if \(G'\) is smooth
or \(L/k\) is separable. For commutative \(G'\)
under either hypothesis the comparison is an
isomorphism in all degrees. On the small \'etale
sites the comparisons hold without either hypothesis.
\end{proposition}

\begin{proof}
The evaluation \((R_LG')_L\to G'\) comes from
multiplication \(B\otimes_k L\to B\) for every
\(L\)-algebra \(B\). For a right torsor, extend
the structure group by this map. Choose a
trivializing cover \(T\to\operatorname{Spec}k\).
The transition elements on \(T\times_k T\) are
precisely the elements of \(G'\) on
\(T_L\times_L T_L\). The same holds for the
cocycle identity on triples. After a common
refinement for two torsors, a map between them is
left multiplication in the chosen coordinates,
subject to the compatibility on doubles. Both the
multiplier and the compatibility correspond by the
same adjunction. This proves full faithfulness.

Conversely, if \(P'\) has a section over \(T_L\),
its cocycle there gives the desired torsor over
\(k\), and identifies it with \(R_L P'\).
Indeed restriction preserves the isomorphism
\(P'\times G'\simeq P'\times P'\), and the section
ensures local nonemptiness. This also separates
the two assertions, full faithfulness and essential
surjectivity, at the end of the argument for (ii).
Any fppf cover of a field can be refined by a nonempty
affine of finite type, giving the stated condition.

For the \'etale assertion take a separable closure
\(k_s\). The algebra \(L\otimes_k k_s\) is a product
of separably closed fields. In fact the maximal
separable subextension splits as a product, and
the remaining extension on each factor is purely
inseparable, linearly disjoint from the separable
extension of its base. Each resulting field is
separably closed since its algebraic closure is
purely inseparable over it. Thus any \'etale cover
over \(L\) admits a section over this product,
using a finite subcover by spectra of finite
separable extensions. The section of this finite
cover descends to \(L\otimes_k E\) for some finite
Galois extension \(E/k\) inside \(k_s\). This is
the cofinality in the last lines of scan~69. A
smooth group has smooth torsors, which admit
\'etale local sections. If \(L/k\) itself is
separable we can instead split \(L\) by a finite
Galois extension and take a common fppf refinement
of the finitely many trivializing covers there.

For the higher groups let \(M'\) denote the
commutative coefficient. In degree \(i\) of the
\v Cech complex one simply has
\[
 (R_LM')(T^{i+1})=M'((T_L)^{i+1}),
\]
with products over the respective fields and with
all face maps preserved. Over a field the limit for
\'etale covers computes Galois cohomology. For a
finite Galois cover the complex is the group cochain
complex on its sections, by decomposing the repeated
products by automorphisms. Continuous cochains on
the absolute group with discrete coefficients
factor through finite quotients with values fixed
by the corresponding open normal subgroup, by
compactness. Passing to the limit is exact.
The identification with derived \'etale cohomology
also follows from the equivalence with discrete
Galois modules \cite[Tags 04JQ and 03QU]{picard:Stacks}.

For smooth \(M'\) its restriction is smooth too.
For example, the infinitesimal test is the lifting
test on the base-changed nilpotent thickening,
with affine source, and formation of the restriction
commutes with filtered limits of affine test schemes
\cite[Propositions~B.1.3--B.1.5]{ib:donlagic}.
Apply the smooth comparison
\cite[Appendix, Theorem~11.7]{ib:brauer-III} on
both fields. For finite separable \(L/k\), fppf
direct image is exact, since over a splitting
cover it is a finite product. It preserves injectives
as right adjoint to exact inverse image. This proves
the last fppf assertion and avoids any use of
ordinary \v Cech cohomology for arbitrary flat covers.
\end{proof}

\subsection{The infinitesimal coefficients in the margin}
\label{ib:infinitesimal-shapiro}

Here is the counterexample from
\cite[the nonsmooth case of restriction of scalars]{ib:second-picard}.
Take \(k=\mathbf F_p(s)\), \(L=k(t)\), \(t^p=s\).
Translation makes \(z^p=t\) an \(\alpha_{p,L}\)-torsor
by \eqref{ib:affine-alpha}. For any \(k\)-algebra \(A\)
one has
\[
         \left(\sum_{i=0}^{p-1}a_i t^i\right)^p
                      =\sum_{i=0}^{p-1}a_i^p s^i
                         \quad(a_i\in A).
\]
The coefficient of \(t\) is zero. Thus the restriction
is empty, even allowing nilpotents in \(A\ne0\).
Proposition~\ref{ib:restriction-image} shows that the
class itself is missed. In contrast, the small
\'etale sheaf of \(\alpha_{p,L}\) is trivial,
and so is its direct image, even though the
restricted group scheme has positive dimension.
In the coordinates above it is the hypersurface
\(\sum s^i a_i^p=0\) in affine \(p\)-space.

One can compute exactly how much is missed. In the
next formula \(L/k\) is again any finite extension
in characteristic \(p\). For \(q=p^h,\ h\ge1\),
put \(F=kL^q\subset L\), the field generated by
\(k\) and the \(q\)-th powers. Write \(\alpha_q\)
for the kernel of \(x\mapsto x^q\) on \(\mathbf G_a\).
All cohomology in the formula is fppf.

\Needspace{10\baselineskip}
\begin{proposition}\label{ib:shapiro-powers}
Under the comparison of
Proposition~\ref{ib:restriction-image} the two
maps are the inclusions
\[
\begin{aligned}
 H^1(k,R_L\alpha_q)&=F/L^q
       &&\lhook\joinrel\longrightarrow L/L^q=H^1(L,\alpha_q),\\
 H^1(k,R_L\boldsymbol\mu_q)&=F^\times/L^{\times q}
       &&\lhook\joinrel\longrightarrow L^\times/L^{\times q}
                                 =H^1(L,\boldsymbol\mu_q).
\end{aligned}
\]
The two cokernels are the groups of \(k\)-points
of \(R^1\pi_*\alpha_q\) and \(R^1\pi_*\boldsymbol\mu_q\),
respectively. These sheaves are
\(R_L\mathbf G_a/R_F\mathbf G_a\) and
\(R_L\mathbf G_m/R_F\mathbf G_m\).
\end{proposition}

\begin{proof}
Let \(B\) stand for \(\mathbf G_a\) or \(\mathbf G_m\).
The image sheaf of the \(q\)-th power map on \(R_LB\)
is exactly \(R_FB\). Indeed the \(k\)-span of \(L^q\)
is a finite dimensional domain, hence is the field
\(F\). Choose \(u_i\in L\) so that the \(u_i^q\) form
a \(k\)-basis of \(F\). A sum \(\sum a_i u_i^q\)
over a \(k\)-algebra acquires a root after adjoining
roots of the \(a_i\), a finite free faithfully flat
extension. A root of a unit is a unit. Conversely,
if an element of \(F\otimes_k A\) is a unit after
extension to \(L\otimes_k A\), it was already a unit
by faithful flatness. This proves the assertion on
all test algebras after sheafification.

The resulting surjection \(R_LB\to R_FB\) has kernel
\(R_L\alpha_q\) or \(R_L\boldsymbol\mu_q\). The groups
\(H^1(k,R_LB)\) and \(H^1(k,R_FB)\) vanish by the
smooth comparison and additive or multiplicative
Hilbert 90. The boundary of \(a\in B(F)\) goes to
the torsor \(z^q=a\) over \(L\), by evaluation.
This proves the formulas, including the maps.

For the direct images observe that \(R^1\pi_*B=0\).
In the additive case use vanishing on affines.
In the multiplicative case over an affine test scheme
a line over its finite inverse image becomes free
locally over the base. Indeed the algebra over each
local ring is semilocal, and the generator there
extends over a neighbourhood by finite presentation.
Thus sheafifying the presheaf of first cohomology
gives zero. Apply direct image to the additive
or Kummer sequence and take the cokernel computed
above. Vanishing of \(H^1(k,R_FB)\) permits taking
the quotient of the points.
\end{proof}

For instance, take \(L=k^{1/p}\) with
\(1<[k:k^p]<\infty\). Then \(F=k=L^p\), so both
source groups vanish, whereas the two target groups
are \(L/k\) and \(L^\times/k^\times\). The additive
coefficient \(R_L\alpha_p\) occurs also in
Rosengarten's analysis of unipotent groups
\cite[Theorem~1.5 and Proposition~9.4]{ib:rosen-wound}.
For a nonsmooth commutative
unipotent group scheme over a field of finite degree
of imperfection, his Proposition~9.4 gives a nonzero
map to \(R_{k^{1/p}}\alpha_p\). He divides by the
reduced subgroup over the perfect closure, maps the
nonzero infinitesimal quotient to \(\alpha_p\),
descends to a finite stage and applies his
Proposition~7.5. Here we are computing torsors
under the restricted group. In particular its
trivial first cohomology in this example says
nothing about smoothness.

\subsection{The form of the additive group on scan 70}
\label{ib:radicial-units}

Suppose now that \(L/k\) is purely inseparable of
degree \(d=p^r>1\) and exponent \(e\), so that
\(Q=p^e\) is the smallest power of \(p\) for which
\(L^Q\subset k\). Set
\[
             P=R_L\mathbf G_m,\qquad
             U=P/\mathbf G_m
\]
using diagonal scalars. These are the groups in
\cite[scan~70]{ib:montpellier46}. For the nonsplit
extension see Milne \cite[16.20]{ib:milne-groups}
in degree \(p\), and for the exponent see
Bate, Martin, R\"ohrle and Stewart
\cite[Example~4.3(ii)]{ib:radicals}.

The group \(P\) is the open subset of the vector
space \(L\) on which the determinant norm is
invertible, and \(U\) is the corresponding open
in the space of lines. Over \(\bar k\) put
\(C=L\otimes_k\bar k\) and let \(I\) be the kernel
of multiplication to \(\bar k\) for the unique
embedding \(L\hookrightarrow\bar k\). It is generated
by the differences \(u\otimes1-1\otimes u\), killed
by the \(Q\)-th power map. Thus \(I\) is nilpotent.
The quotient map on units splits by scalars and
\[
          P_{\bar k}=\mathbf G_m\times(1+I),
          \qquad U_{\bar k}\simeq 1+I .
\]
Here \(1+I\) denotes the group with points
\(1+I\otimes_{\bar k} A\) over a \(\bar k\)-algebra
\(A\). Its filtration by \(1+I^i\) has successive
quotients the vector groups of \(I^i/I^{i+1}\).
In particular \(U\) is smooth, connected,
commutative unipotent of dimension \(d-1\).
Its exponent is exactly \(Q\). For the lower bound
use \(u\in L^\times\) with \(u^{Q/p}\notin k\) in
the quotient of the points.

In particular \(1+I\) is the geometric unipotent
radical, since any such normal subgroup maps
trivially to the multiplicative quotient.
No nontrivial smooth connected unipotent group over
\(k\) embeds in \(P\). Indeed any map of groups
to \(P\) corresponds by adjunction to a character
over \(L\), and after passage to \(\bar k\) such a
character is trivial since each geometric point has
order a power of \(p\) in a unipotent matrix
representation and the source is reduced. Thus the extension by scalars cannot split.
The geometric unipotent radical in the margin belongs
to \(P\), since \(\mathbf G_m\) itself has trivial
unipotent radical. This also supplies the subscript
needed in the brackets on scan~71.

There is also a cohomological way of seeing the
failure of splitting, the one used on the sheet.

\Needspace{7\baselineskip}
\begin{proposition}\label{ib:units-brauer}
There is a canonical isomorphism
\[
          H^1(k,U)\simeq
          \ker\bigl(\operatorname{Br}(k)
               \longrightarrow\operatorname{Br}(L)\bigr).
\]
For \(k=k_0((t))\), \(k_0\) finite of characteristic
\(p\), and \(L=k_0((t^{1/d}))\), this group is cyclic
of order~\(d\).
\end{proposition}

\begin{proof}
Use Proposition~\ref{ib:restriction-image} for
\(\mathbf G_m\). In the long sequence the preceding
group is \(H^1(L,\mathbf G_m)=0\), and the following
map is restriction, by adjunction on scalars and
\cite[Tag 03R7]{picard:Stacks}. Thus the degree at
the far right of the kernel on scan~70 must be two.
The later transcription has degree one there
\cite[scan~70]{ib:46-res-reading}.

The double square brackets on the sheet are retained
in the reading \cite[scan~70]{ib:46-twists}. Here
we take the fraction fields to apply local class
field theory. In the description by unramified
cyclic algebras \cite[IV, 4.2--4.4]{ib:milne-cft},
the class with parameter \(t\) for the constant
extension of degree \(m\), with Frobenius generator,
has invariant \(1/m\). These classes generate
\(\mathbf Q/\mathbf Z\). The constant extension
still has degree \(m\) over \(L\) and the parameter
becomes the \(d\)-th power of a uniformizer there.
Thus restriction multiplies invariants by \(d\),
including in the purely inseparable case.
\end{proof}

A splitting would inject this nonzero group into
\(H^1(k,P)=0\). For \(p=d=2\) it also follows
that the one-dimensional form in the brackets
cannot be the additive group. We can exhibit its
nontrivial torsor by a single equation.

\Needspace{7\baselineskip}
\begin{example}\label{ib:units-conic}
Write \(L=k(\sqrt a)\) with \(a\notin k^2\),
in characteristic two. In the coordinates
\(x+y\sqrt a\), put \(N=x^2+ay^2\). The map
\[
          [x:y]\longmapsto
          (X,Y)=\left(\frac{xy}N,\frac{y^2}N\right)
\]
identifies \(U\) with the kernel of
\(\mathbf G_a^2\to\mathbf G_a\),
\((X,Y)\mapsto X^2+aY^2-Y\).
For the inverse use \([X:Y]\) where \(Y\) is
invertible and \([1+aY:X]\) where \(1+aY\)
is invertible. The equation gives equality on
the intersection and the norms of the two pairs
are \(Y\) and \(1+aY\). Multiplying \(x+y\sqrt a\)
by \(u+v\sqrt a\) gives numerator
\[
    (xu+ayv)(xv+yu)=(x^2+ay^2)uv+(u^2+av^2)xy
\]
for the first coordinate, and the second coordinate
also adds. The displayed homomorphism to
\(\mathbf G_a\) is surjective as a flat sheaf,
since one can adjoin a square root.

For \(a=t\) in the preceding local field, choose
\(b\in k_0\) of absolute trace one. Then
\[
                    X^2+tY^2-Y=b/t
\]
is the nonzero class. Indeed its left side has
coefficient \(y_{-1}^2-y_{-1}\) at \(t^{-1}\),
where \(y_{-1}\) is the corresponding coefficient
in \(Y\). This has trace zero. Thus there is no
\(k\)-point. The same calculation gives the
isomorphism with \(\mathbf Z/2\) by trace of the
coefficient, since the additive group has vanishing
first cohomology and we have already computed the
order. Over \(\bar k\) the parameter
\(X+\sqrt a\,Y\) identifies the kernel with the
additive group.
\end{example}

\subsection{The norm, the power map and the centre}
\label{ib:radicial-norm}

On \cite[scan~71]{ib:montpellier46} Grothendieck
passes to the norm kernel \(V\) and asks for a
descent argument. The distinction between degree
and exponent in \cite[\S19]{ib:sa18-check},
\cite[scans~70--71]{ib:46-res-reading} and
\cite[cote~46, calculations 71--73]{ib:second-picard}
is essential. We shall recover the group over \(k\)
as well as its geometric reduction.

\Needspace{10\baselineskip}
\begin{proposition}\label{ib:norm-kernel}
With \(d,Q,P,U\) as above, put
\(V=\ker(N_{L/k}:P\to\mathbf G_m)\).
Then as group schemes over \(k\)
\[
      V=R_L\boldsymbol\mu_d,\qquad
      V_{\rm red}=R_L\boldsymbol\mu_Q .
\]
In particular \(V\) is reduced exactly when \(d=Q\).
Neither group is smooth. For each of \(m=d,Q\)
there is a nonsplit exact sequence of fppf sheaves
\begin{equation}\label{ib:norm-extension}
       1\longrightarrow\boldsymbol\mu_m
        \longrightarrow R_L\boldsymbol\mu_m
        \longrightarrow U\longrightarrow1 .
\end{equation}
Over \(\bar k\) the reductions of both groups are
the unipotent radical \(1+I\) of \(P_{\bar k}\).
Its smallest field of definition inside \(\bar k\),
as a subgroup of \(P\), is \(L\).
\end{proposition}

\begin{proof}
Choose a basis \(b_0=1,b_1,\ldots,b_{d-1}\) of
\(L/k\), and set \(z=\sum b_i x_i\) in universal
coordinates. For \(m=Q,d\) the element
\(z^m=\sum b_i^m x_i^m\) is scalar. Over \(\bar k\),
multiplication by \(z\) on the successive quotients
of the filtration of \(C\) by powers of \(I\) is
multiplication by \(\ell=\sum b_i x_i\), with
\(b_i\) now in \(\bar k\). The determinant is
\(\ell^d\), hence the norm is the scalar \(z^d\)
already over \(k\), as a polynomial law. This proves
the formula for \(V\). Its equation in affine space is
\[
             \left(\sum b_i^Q x_i^Q-1\right)^{d/Q}=0 .
\]
The inner polynomial is irreducible over \(k\).
Indeed after base change it is \((\ell-1)^Q\).
A proper monic factor in \(x_0\) would be
\((\ell-1)^s\), \(0<s<Q\). Write \(s=p^a u\)
with \(p\nmid u\). Its coefficient at
\(x_0^{s-p^a}x_i^{p^a}\) for \(i>0\) is
\(u b_i^{p^a}\). These cannot all be in \(k\),
by minimality of \(e\). A factor of degree zero
in \(x_0\) divides the leading coefficient one.
This proves the assertion about reduction over
\(k\). The geometric equations are powers of the
same linear equation, of exponents \(d,Q>1\),
so neither scheme is smooth.

To lift a section of \(U\), first lift it locally
to \(z\) in \(P\), then divide by an \(m\)-th root
of the scalar \(z^m\), again a flat local operation.
The kernel on scalars is \(\boldsymbol\mu_m\).
A section of groups would split the extension by
\(\mathbf G_m\) on composing with the inclusion
in \(P\), which is impossible. In fact pushing
\eqref{ib:norm-extension} out by
\(\boldsymbol\mu_m\hookrightarrow\mathbf G_m\)
gives the extension by scalars, by multiplication.
Thus its boundary on \(H^1(k,U)\), followed by
\(H^2(k,\boldsymbol\mu_m)\to\operatorname{Br}(k)\),
is exactly the injection of
Proposition~\ref{ib:units-brauer}. This also proves
directly that its image is killed by \(Q\).

Finally the geometric reduction is the hyperplane
\(\ell=1\) in the affine space of \(L\). It is
defined over \(L\). If it descends inside \(P\) to
a subfield \(K\) of \(\bar k\) containing \(k\),
its composite immersion into the affine space
is closed by faithfully flat descent. The vector
space of affine linear polynomials vanishing on
it commutes with extension of fields, by exactness.
This line is generated by \(\ell-1\). Normalizing
the constant term shows that every \(b_i\) belongs
to \(K\), as desired.
\end{proof}

If \(L^p\subset k\), the subgroup \(R_L\boldsymbol\mu_p\)
is therefore the \emph{reduction} of \(V\). It equals
\(V\) precisely in degree \(p\). For instance take
\(k=\mathbf F_p(a,b)\) with two independent variables
and \(L=k^{1/p}\). The monomials in \(a^{1/p},b^{1/p}\)
with both exponents below \(p\) form a basis, by
separating the powers of \(a,b\) modulo \(p\).
Here \(d=p^2,\ Q=p\). The two kernels have the
same points over every field extension. On
\(k[\epsilon]/(\epsilon^{p+1})\) the scalar
\(1+\epsilon\) belongs only to the norm kernel.
This is already a test on the diagonal subgroup.

\paragraph{The centre on the last lines.}
For a smooth algebraic group \(G'\) over \(L\)
one has
\[
             Z(R_LG')=R_L Z(G').
\]
Compare \cite[Proposition~B.1.4]{ib:donlagic}.
For the inclusion from right to left use the
definition on all test algebras. For the other,
the evaluation \((R_LG')_L\to G'\) is surjective
as a sheaf. Over an \(L\)-algebra \(B\) the map
\(B\otimes_k L\to B\) is a nilpotent thickening
on spectra, by the calculation with differences
above. Smoothness gives the lift locally. If
\(z\in(R_LG')(A)\) is central, its adjoint in
\(G'(A\otimes_k L)\) therefore commutes with every
section after any further base change. Indeed
lift that section locally by evaluation and apply
evaluation to the commutation identity there.

In particular for \(G'=\mathrm{SL}_{d,L}\) the
centre after restriction is \(V\). Commuting with
the elementary matrices forces scalar matrices
over every test algebra, and determinant one gives
the stated roots of unity. In degree \(p\) this
is the example \(\mathrm{SL}_p\) of scan~71.
For \(d>p\) and \(L^p\subset k\) that example has
centre \(V_{\rm red}\). Its geometric reduction
still needs precisely \(L\) as field of definition.

\paragraph{Which arrow is the norm?}
In \cite[Example~B.1.8, pp.~69--70]{ib:donlagic}
take any \(q=p^h\) with \(L^q\subset k\). The dashed
arrow from \(P\) to \(\mathbf G_m\) is the scalar
power \(z\mapsto z^q\) of
Proposition~\ref{ib:shapiro-powers}. Its kernel
is \(R_L\boldsymbol\mu_q\) and the first direct
image there is \(U\). To identify this arrow with
the determinant norm one needs \(q=d\), as the
restriction to scalars alone shows. Even
\(L=k^{1/q}\) needs this qualification when the
degree of imperfection exceeds one, as in the
example with two variables.

The identification in
\cite[Example~A.1.6, pp.~62--63]{ib:donlagic}
uses just the power map. On scalar matrices in
\(R_L\mathrm{GL}_q\) the determinant with values
in \(P\) is \(z^q\). Thus after identifying
\(P/R_L\boldsymbol\mu_q\) with \(\mathbf G_m\)
the resulting map to \(P\) is diagonal inclusion.
On second cohomology one obtains precisely the
restriction on Brauer groups. Likewise the occurrence
of \(R^1\pi_*\boldsymbol\mu_q\) over the separable
closure in \cite[Example~3.1.6, Step~3]{ib:donlagic}
uses the quotient by the image of the power map.
For the local-field illustration in Example~B.1.8
the kernel has order \(d\). One gets order \(p^h\)
by taking the full extension \(k^{1/p^h}\) there,
or equivalently by taking the least possible \(h\)
for that extension of local fields. Indeed a characteristic
\(p\) local field with finite residue field is a
Laurent series field, and its full \(p^h\)-root
field has degree \(p^h\). If the least exponent
is \(h\), a single element already has this degree.
The inclusion
\(L\subseteq k^{1/p^h}\) by itself allows smaller
degrees.

\paragraph{An index in the local Brauer group.}
\label{ib:local-index}
This distinction matters even over a local field.
In \cite[diagram~(4.2) and Example~4.1.5, pp.~40--41]{ib:donlagic}
take \(k=k_0((t))\), \(k_0\) finite of characteristic \(p\),
and \(L\subseteq k^{1/q}\) as there, allowing also \(L=k\).
Write \(d=[L:k]\). We have \(d\mid q\) and \(L=k^{1/d}\),
since \(L^d\subseteq k\) and \([k^{1/d}:k]=d\).
The calculation in \cite{ib:local-norm} starts with
the following part of the diagram for \(G=R_L\mathrm{GL}_q\)
\[
 H^1(L,\mathrm{PGL}_q)
   \xrightarrow{\ \widetilde\delta\ }\operatorname{Br}(L)
   \xrightarrow{\ \ell_0\ }\operatorname{Br}(k)
   \xrightarrow{\ \eta\ }\operatorname{Br}(L).
\]
Here \(\ell_0\) is induced by the quotient of the centre
by the centre of the derived group, and \(\eta\) by the
map from this quotient to the abelianization. In local
invariants their values are
\[
                  \ell_0=[q/d],\qquad \eta=[d]
                     \quad\text{on }\mathbf Q/\mathbf Z .
\]
Indeed the centre maps computed above give the scalar
power followed by diagonal inclusion. Thus \(\eta\)
is restriction, which is \([d]\) by
Proposition~\ref{ib:units-brauer}. The composite
in the other order, \(\ell_0\eta\), is \([q]\).
Both \(\ell_0\) and \([q/d]\) have this composite with
the \emph{surjection} \([d]\), so they agree.

For the boundary \(\widetilde\delta\) in the second
diagram on p.~41 the intermediate Kummer group must
be \(H^2(L,\boldsymbol\mu_q)\), with the same base as
the projective linear group. Indeed the central extension
by \(\mathbf G_m\) is the pushout of the one by
\(\boldsymbol\mu_q\) for \(\mathrm{SL}_q\). Thus the
image is killed by \(q\). Every invariant \(j/q\)
occurs, by taking the cyclic algebra for the constant
extension of \(L\) of degree \(q\) with parameter the
\(j\)-th power of a uniformizer
\cite[IV, 4.2--4.4]{ib:milne-cft}. It has degree \(q\). Its torsor of matrix trivializations
has this boundary, up to the sign convention for the
action. Both signs occur as \(j\) varies. Consequently
\[
 \ker\ell_0=\operatorname{Br}(L)[q/d]\ \subseteq\
 \operatorname{im}\widetilde\delta=\operatorname{Br}(L)[q]
       =\ker(\eta\ell_0).
\]
In particular \(\ell_0(\operatorname{im}\widetilde\delta)
=\operatorname{Br}(k)[d]=\ker\eta\).
The displayed inclusion has index \(d\). The
strictness sought in the example holds for every
\(d>1\), while the isomorphism for \(\ell_0\) and the
order \(q\) for \(\ker\eta\) require \(d=q\).
For \(q=p^2\) and \(L=k^{1/p}\) both arrows are
multiplication by \(p\) and the two subgroups have
orders \(p\) and \(p^2\). The general argument of
\cite[Corollary~4.2.9, p.~45]{ib:donlagic} uses lifting
and twisting and is independent of this isomorphism.

\chapter{Further formal groups, duality and integral operations}
\label{ib:integral-groups}

A module \(M\) over a commutative ring \(k\) gives two
functors on commutative \(k\)-algebras. One sends \(B\)
to the elements of \(M_B=M\otimes_k B\), the other to the
linear forms on \(M_B\). On two consecutive pages
Grothendieck asks when these functors are schemes and writes
down a perfect biduality between them
\cite[scans~33--34, archive numbers~32--33]{ib:montpellier53}.
Already \(M=\mathbf Z/p\) over \(\mathbf Z\) separates
the questions. Its only integral linear form is zero.
Over \(B\) the forms make up \(B[p]\), the elements
annihilated by \(p\). This functor remembers enough to
recover \(B/pB\), though the latter functor has no
representing scheme over \(\mathbf Z\).

In Cartier duality the target of a character is instead
the multiplicative group
\cite[scan~16]{ib:montpellier53}. Here too one must say
which algebras can be used to test a map. A character can be nontrivial over the dual numbers
although its restriction to every field is trivial.
We begin with the linear question, where even the first
infinitesimal neighbourhood suffices to decide
representability.

\section{Linear forms and elements}
\label{ib:linear-functors}

Use the notation of the two pages, also used by Demazure
\cite[I, 4.6.1--4.6.5.1]{ib:demazure-i},
\[
 W(M)(B)=M_B,\qquad
 V(M)(B)=\operatorname{Hom}_B(M_B,B)
        =\operatorname{Hom}_k(M,B).
\]
Here \(W\) has no connection with Witt vectors. Both
functors are modules over the ring functor
\(\mathbb O=W(k)\), with \(\mathbb O(B)=B\). In the second argument of the internal
Hom on scan~34 we use this scalar module after base change.
Thus at \(B\) a member of
\(\underline{\operatorname{Hom}}_{\mathbb O}(X,Y)\)
is a natural family of \(C\)-linear maps \(X(C)\to Y(C)\)
on all \(B\)-algebras \(C\). In this section \(X^*\) denotes
this internal Hom into \(\mathbb O\).

\begin{proposition}\label{ib:linear-bidual}
Evaluation induces isomorphisms
\[
             W(M)^*=V(M),\qquad V(M)^*=W(M)
\]
for every module. Both assignments to module functors are fully faithful,
\(W\) covariantly and \(V\) contravariantly.
\end{proposition}

\begin{proof}
A natural linear map from \(W(M)\) to \(W(N)\) on
\(B\)-algebras is determined by the map \(M_B\to N_B\).
Indeed the images of the \(m\otimes 1\) determine the images
of all elements after every extension of scalars. Conversely
every such map extends. This gives the first identity.

For the other identity use the universal form
\[
     M_B\longrightarrow A=\operatorname{Sym}_B(M_B),
               \qquad m\longmapsto m\text{ in degree one}.
\]
The algebra \(A\) represents the functor of forms, by the universal property
of the symmetric algebra
\cite[I, 9.4.8--9.4.10, pp.~372--373]{ib:ega-new-i}.
A natural function of a form with values in the scalar
ring is determined by its value \(a\in A\) on this form.
Multiplying the universal form by an indeterminate \(t\)
acts on \(a=\sum a_i\) by \(\sum t^i a_i\), with \(a_i\)
homogeneous of degree \(i\). Linearity forces this to be
\(ta\) in \(A[t]\). Hence \(a\in M_B\), and every such
element acts by evaluation. This proves the second identity,
compatibly with all base changes. The two evaluation maps
identify each functor with its double dual. Dualizing a
map of the \(V\)'s therefore reduces full faithfulness
to that of \(W\).
\end{proof}

The use of an indeterminate matters even over a finite
field. The function \(x\mapsto x^p\) on \(\mathbf F_p\)
is linear, but substituting \(t\) for \(x\) separates it
from the identity as an operation on algebras. Compare
the internal Hom calculation of \'Alvarez, Sancho and
Sancho \cite[Proposition~0.1]{ib:ass-modules}.
Theorem~1.1 there characterizes those \(W(M)\) isomorphic
as module functors to some \(V(N)\). Grothendieck and
Dieudonn\'e state the following criterion even when
the representing object is allowed to be any scheme
\cite[I, 9.4.10, p.~373]{ib:ega-new-i}.

\begin{theorem}\label{ib:tensor-representable}
For an arbitrary \(k\)-module \(M\), the functor \(W(M)\)
is represented by an algebraic space over \(k\) if and only
if \(M\) is finite projective. In this case the space is
the affine scheme
\(\operatorname{Spec}\operatorname{Sym}_k(M^\vee)\),
where \(M^\vee=\operatorname{Hom}_k(M,k)\).
\end{theorem}

For a coherent module over a noetherian base the
same criterion follows from
Nitsure's answer to a question of Vistoli
\cite[Corollary~2]{ib:nitsure}. His proof treats a
projective family, comparing dimensions of kernels over
an Artin local ring in Steps~6--7 of Theorem~1.
For the general case compare the answer to Critch
\cite{ib:mo-w}, which obtains a finite projective
cotangent module by smoothness. We use the argument of
\cite[\S32]{ib:sa18-check} and
\cite[cote~53, question~39]{ib:second-picard}. Allowing
an arbitrary square-zero ideal gives the two properties
needed for the product argument on scan~33.

\begin{proof}
Let \(X\) represent \(W(M)\), and let
\(e:\operatorname{Spec}k\to X\) be the zero section.
For a \(k\)-module \(N\) give \(k\oplus N\) the algebra
structure with \(N^2=0\). Consider lifts of \(e\) to this
algebra. One lift is fixed by the inclusion of \(k\).
The difference from it of any other lift is a derivation
along \(e\) with values in \(N\). Indeed the product rule
is exactly the condition that adding this difference to
the fixed lift give a ring map. For a scheme we can do
this on affine opens and glue
\cite[Tag 04BU]{picard:Stacks}. For an algebraic space
use the same description on the \'etale site
\cite[Tags 0618 and 04D0]{picard:Stacks}. Here the two
thickenings are \(\Spec k\subset\Spec(k\oplus N)\)
and \(X\subset X\). The latter has zero conormal
module, so there is no condition on the derivation.
Taking differences and adding derivations are inverse
constructions. This extension of the argument to spaces
is pointed out in \cite{ib:aut-comparison}. Thus, putting
\(Q=e^*\Omega^1_{X/k}\), the two descriptions of the
fibre over zero give
\begin{equation}\label{ib:tensor-tangent}
        M\otimes_k N
         \ \simeq\ \operatorname{Hom}_k(Q,N).
\end{equation}
This identification is natural in \(N\). It is linear
even if the original representing bijection was given only
on sets. Apply naturality first to the two projections
of \(N\oplus N\), then to addition and to multiplication
by each scalar.

Consequently \(M\otimes_k-\) preserves injections and
arbitrary products of modules. This justifies using both
tests on scan~33 without any assumption of affineness on
\(X\). The first gives flatness. For the second, take all
factors equal to \(k\). Then
\[
           M\otimes_k k^I \longrightarrow M^I
\]
is an isomorphism for every set \(I\). Take \(I\) to be
the underlying set of \(M\). A preimage of the tuple of
all elements is a finite sum of pure tensors, so its
first factors generate \(M\).

Choose an exact sequence
\(0\to K\to P\to M\to0\), with \(P\) finite free.
Compare its tensor product with \(k^I\) and its \(I\)-fold
product. The top row is exact by flatness of \(M\).
The comparison is an isomorphism on \(P\) and \(M\),
hence also on \(K\). The same tuple argument shows that
\(K\) is finitely generated. We have proved that \(M\)
is finitely presented and flat, hence finite projective
\cite[Tags 059H and 00NX]{picard:Stacks}. For the product
argument over a small linear category see also
\cite[Step~1, formula (SM40.5)]{ib:alp-product}.

Conversely for finite projective \(M\) the map
\(M_B\to\operatorname{Hom}_k(M^\vee,B)\) is an isomorphism.
Check it on a finite free module and take the summand cut
out by the idempotent on scan~33. The symmetric algebra
now gives the stated scheme.
\end{proof}

One can also deduce finite projectivity directly from
\eqref{ib:tensor-tangent}. Take the tensor
\(\sum m_i\otimes q_i\) corresponding to \(1_Q\).
Write \(\lambda_i\in Q^\vee\) for the image of \(m_i\)
under the same isomorphism at \(N=k\). Naturality for
\(1\mapsto q_i\) gives
\(q=\sum\lambda_i(q)q_i\). Hence \(Q\) is a summand
of a finite free module and \(M=Q^\vee\).

\begin{example}\label{ib:linear-torsion}
For \(k=\mathbf Z\) and \(M=\mathbf Z/p\), the universal
form has coordinate ring \(\mathbf Z[x]/(px)\).
A linear function on this functor over \(B\) is the
degree-one element \(b x\) of \(B[x]/(px)\). Its
coefficient is determined modulo \(pB\), giving the
biduality at the start of the chapter. The failure of
flatness is seen by tensoring multiplication by \(p\)
on \(\mathbf Z\) with \(M\).
\end{example}

For finite projective \(M\) the last line about
automorphisms on scan~34 follows as well.
The endomorphism functor is \(W(M^\vee\otimes M)\).
In a local basis the automorphisms form the open set on
which the determinant is invertible. These opens agree
on overlaps by invariance under change of basis.

\subsection{Automorphisms on the two copies of a thickening}
\label{ib:linear-end}

The last assertion on scan~34 has a converse if the
module is finitely presented. We take all endomorphisms of the
\emph{pulled back} module, including ones which do not
lift to the original module.

Nitsure \cite[Theorem~1, Lemmas~4 and~8]{ib:nit-gl}
treats automorphisms of a coherent sheaf over a noetherian
scheme. He uses the reduction of a matrix of relations
due to Srinivas and compares a parabolic subgroup with
its reduction. Naumann \cite[Theorem~1 and Lemmas~1--4]{ib:naumann}
proves the scheme criterion over any base and the algebraic
space criterion over a locally noetherian base.
As observed in \cite{ib:aut-comparison}, the general
space criterion already follows by combining his
scheme theorem with the result of Conrad, Lieblich
and Olsson on thickenings
\cite[Corollary~3.1.12, p.~23]{ib:clo-nagata}.
We give both the deduction and a direct test on
a pushout \cite[Tags 07RS and 0GG2]{picard:Stacks}.
The test exhibits a single relation obstructing all
three functors.

\begin{proposition}\label{ib:aut-pushout}
Let \(E\) be a quasi-coherent module of finite presentation
on a scheme \(S\). Consider, on \(S\)-schemes \(T\), the
three functors
\[
  \Gamma(T,E_T),\qquad
  \operatorname{End}_{\mathcal O_T}(E_T),\qquad
  \operatorname{Aut}_{\mathcal O_T}(E_T).
\]
If any one is an algebraic space, \(E\) is locally free.
In that case all three are affine schemes over \(S\).
\end{proposition}

\begin{proof}
For locally free \(E\) use the preceding constructions
in a local basis. The automorphisms are affine over the
base since locally one inverts a single determinant.

Suppose \(E\) is not locally free. At some point its
stalk \(M\) is not free. Indeed a basis at a point
would give a presentation by generators on a neighbourhood,
with finitely generated kernel vanishing at the point,
so would give a basis after shrinking. Write
\((A,\mathfrak m)\) for the local ring there. Choose a
minimal set of generators and a presentation
\[
         A^s\xrightarrow{D} A^r\longrightarrow M
                           \longrightarrow0 .
\]
The entries of \(D\) generate a nonzero ideal
\(I\subseteq\mathfrak m\). Nonvanishing follows from
nonfreeness, and minimality gives the inclusion by
reduction to the residue field. Put
\[
   B=A/\mathfrak m I,\qquad J=I/\mathfrak m I,\qquad
   C=B\times_{B/J}B .
\]
By Nakayama's lemma \(J\ne0\), and the maximal ideal
of \(B\) kills \(J\). Choose a column \(v\ne0\) of
the matrix over \(B\). Thus \(v\in J^r\), where the
superscript denotes a direct product.

Here is how to finish by the earlier theorems.
The module \(M_B\) is free of rank \(r\) modulo
\(J\), but is not free over \(B\). Otherwise the
surjection \(B^r\to M_B\), an isomorphism modulo the
maximal ideal, would be invertible, contrary to the
relation \(v\). This is the reduction in Naumann's
Lemma~1 before passing to a one-dimensional quotient
of \(J\). If an algebraic space \(X\) represents
endomorphisms or automorphisms, \(X_{B/J}\) is affine
space of matrices or the corresponding general linear
group. Since \(J^2=0\), this scheme has the same
reduction as \(X_B\). Thus \(X_B\) is a scheme by
\cite[Corollary~3.1.12]{ib:clo-nagata}, or directly by
\cite[Tag 05ZR]{picard:Stacks} for a first order
thickening. Naumann's scheme criterion over \(B\)
would force \(M_B\) to be free. This replaces the
Artin quotient in \cite[\S2.4]{ib:naumann}.
For sections use Theorem~\ref{ib:tensor-representable},
which needs no finite presentation assumption.

For a direct proof in all three cases, give \(C\) its diagonal \(B\)-algebra structure.
This is again a local ring. An element is a unit
exactly when its common residue is nonzero. Every
relation in the induced presentation of \(M_C\) lies
on the diagonal of \(J^r\times J^r\). Indeed the
columns do, and multiplying a column by \((b,b')\in C\)
uses only the common residue of \(b,b'\). Thus
\[
           w=[(0,v)]\in M_C
\]
is nonzero, but both projections to \(M_B\) kill it.
This treats the first functor. For the other two,
send the first generator to \(w\) and the remaining
generators to zero. This defines an endomorphism \(u\)
since the maximal ideal of \(C\) kills \(w\). Also
\(u^2=0\) since \(w\) has all its coefficients in
that ideal. So \(1+u\) is an automorphism, distinct
from the identity but equal to it on both copies of
\(\operatorname{Spec}B\).

For any algebraic space \(X\) over \(S\) the two
restrictions together are injective on \(X(C)\).
Here is the part of the pushout assertion we need.
For two maps agreeing on both copies, their equalizer
over \(\operatorname{Spec}C\) is a scheme by
representability of the diagonal. It receives maps from
both copies, agreeing on \(\operatorname{Spec}(B/J)\)
since the equalizer is a monomorphism. The maps land
in a common affine neighbourhood of the image of the
closed point because \(B\) is local. The ring fibre
product therefore combines them into a map from
\(\operatorname{Spec}C\) to the equalizer. Its
composite to \(\operatorname{Spec}C\) is the identity,
as is seen on the two projections. This proves
injectivity and gives the required contradiction.
\end{proof}

For the example of Nitsure \cite[Example~9]{ib:nit-gl}
take \(M=\mathbf Z/2\) and localize at \(2\). Here
\(B=\mathbf Z/4\). In
\(C=(\mathbf Z/4)\times_{\mathbf F_2}(\mathbf Z/4)\)
one has \(2C=\{(0,0),(2,2)\}\), which excludes
\((0,2)\).
Thus the unit \(1+(0,2)\) of \(C/2C\) is invisible
on the two copies. This exhibits the failure for
\(R\mapsto(R/2R)^\times\) on rings.

\begin{example}\label{ib:linear-polynomial}
The question on cote~68, scan~44, folio~43
\cite[Book~I]{ib:archive-en} concerns the construction
of additive actions by exponentiation. The base change
used to read off the coefficients of an action does
not imply representability. Take the example proposed
in the comparison with Tome~I.A
\cite[Chapter~6]{ib:ia-exponential}
and worked out in \cite{ib:aut-comparison}.
For \(A=\mathbf Q[z]\) and \(M=A/(z)\), the map
\[
        (R/zR)\otimes_R R'\longrightarrow R'/zR'
\]
is an isomorphism for every \(R\to R'\) of \(A\)-algebras.
In particular this holds for \(R[t]\) and for each
\(R[t]/(t^{n+1})\).

Consider natural actions by linear automorphisms
of \(W(M)\), first for nilpotent parameters. On the
truncated ring the action at the scalar \(t\) is
multiplication by a unit
\(f_n(t)\in\mathbf Q[t]/(t^{n+1})\) when \(R=A\).
These units determine the action by evaluation, and
give a series \(f\) with \(f(0)=1\) and
\(f(s+t)=f(s)f(t)\) by testing on two independent
truncated variables. Conversely such a series acts on
\(R/zR\) by evaluation at any nilpotent of \(R\).
Differentiating in one variable at zero gives
\(f'=f'(0)f\), so the formal actions are precisely
the exponentials with parameter in \(\mathbf Q\).
An ordinary action on all scalars requires a polynomial
unit over \(\mathbf Q\), hence is trivial.

Nevertheless putting \(B=A/(z^2)\) gives
\[
 C=B\times_{\mathbf Q}B=\mathbf Q[x,y]/(x,y)^2,\quad
 x=(z,0),\quad y=(0,z),\quad z\longmapsto x+y .
\]
The class of \(y\) survives in \(C/(x+y)\) and vanishes
on both copies. So does multiplication by this class,
and \(1+y\) restricts to the identity twice.
None of the three functors is an algebraic space.
\end{example}

\section{Characters over a variable base}
\label{ib:characters}

Grothendieck begins the note on Cartier duality
\cite[scan~16, archive number~15]{ib:montpellier53}
by hesitating between an arbitrary base \(S\) and a field.
The base can be arbitrary in both his worked cases. Write
\[
  G^D(T)=\Hom_{T\text{-groups}}(G_T,\mathbb G_{m,T})
  \qquad(T\longrightarrow S).
\]
For a group functor we use homomorphisms of functors over
\(T\). Thus a second application of \(D\) makes sense
even when the first dual has no representing scheme.
For commutative \(G\), evaluation gives \(G\to G^{DD}\).

The question about representability for affine \(G\) of
finite type needs care. In the French text a negative
is struck through and the addition above it appears to
mention \(G=\mathbb G_m\). The short sign in parentheses
is uncertain. We leave the intended assertion undecided,
as in \cite[question~33]{ib:second-picard}.
The multiplicative group belongs to the first positive
case below. It is the \emph{end} of this note that explicitly
asks how to include the additive group. We take up that
question in \S\ref{ib:additive-characters}.

\subsection{The character of a diagonalizable group}

Let \(M\) be any abelian group. Write \(M_S\) for the
disjoint union of copies of \(S\) indexed by \(M\).
The diagonalizable group
\(D_S(M)=\Spec_S\mathcal O_S[M]\) has, over a ring \(R\),
points \(\Hom(M,R^\times)\). In the group algebra the
basis elements satisfy
\[
 e_m e_n=e_{m+n},\qquad \Delta e_m=e_m\otimes e_m,
 \qquad \epsilon(e_m)=1 .
\]
Thus \(M_S^D=D_S(M)\), since a morphism from the
constant group is given by the images of its sections
indexed by \(M\). The reverse calculation is the
application of linear representations proposed on the page.

\begin{proposition}[Grothendieck]\label{ib:weights}
For any \(S\), evaluation identifies
\(D_S(M)^D\) with \(M_S\). In particular
\(\mathbb G_m^D=\mathbf Z_S\) and
\(\mu_n^D=(\mathbf Z/n)_S\) for \(n>0\), even in
residue characteristics dividing \(n\).
\end{proposition}

\begin{proof}
We give Grothendieck's argument
\cite[1.2--1.4]{ib:sga3-viii} using Demazure's
description of a representation
\cite[4.4.1 and 4.7.2--3]{ib:demazure-i}.
Work on an affine test scheme \(\Spec R\). For a
linear action on a module \(N\) evaluate at the universal
point with values in \(R[M]\). This gives
\[
     \rho(x)=\sum_m P_m(x)\otimes e_m
           \in N\otimes_R R[M]\qquad(x\in N).
\]
The sum is finite for each \(x\). Evaluation at the
identity gives \(\sum_m P_m(x)=x\). Evaluate the action
law on the two universal points over \(R[M]\otimes_R R[M]\).
The coefficient of \(e_m\otimes e_n\) in
\((\rho\otimes1)\rho(x)=(1\otimes\Delta)\rho(x)\)
gives \(P_m P_n=\delta_{mn}P_m\). Conversely these
equations give an action by substitution. Equivalently
\(N\) is the direct sum of the weight modules \(P_m N\).

A character acts on \(N=R\). Now the \(P_m(1)\) are
orthogonal idempotents of sum one, only finitely many
nonzero. They partition \(\Spec R\) into open and closed
pieces. On the piece for \(m\) the character is \(e_m\).
These partitions glue on an arbitrary \(T\) to a locally
constant map \(T\to M\), and every such map gives a
character. The correspondence takes \(m\) to evaluation
at \(m\), as claimed.
\end{proof}

A finiteness qualification enters if we make the same
calculation for two diagonalizable groups
\cite[1.4--1.5 and editorial notes 4--6]{ib:sga3-viii}. A homomorphism
\(D_S(M)_T\to D_S(N)_T\) gives a homomorphism
\(N\to M_S(T)\). Each \(n\in N\) gives a locally
constant function on \(T\). For \(N\) finitely generated
these are simultaneously constant locally, by intersecting
the neighbourhoods for a finite set of generators.
For \(N=\bigoplus_{i\ge1}\mathbf Z\) and
\(M=\mathbf Z/2\), take
\(T=\Spec\prod_{i\ge1} k\) over a field \(k\). Send
the \(i\)-th generator to the indicator of the \(i\)-th
factor. The resulting map to the set \(\Hom(N,M)\)
takes infinitely many values, impossible for a locally
constant map on a quasi-compact space.

\subsection{A finite locally free source}

The marginal note on scan~16 allows an arbitrary affine
target. Its proof uses finiteness on the source twice
\cite[question~33, calculation~R5]{ib:second-picard}.

\begin{proposition}\label{ib:finite-source}
If \(G\) is a finite locally free group scheme over \(S\)
and \(H\) an affine group scheme over \(S\), the functor
of group homomorphisms \(G\to H\) is an affine scheme
over \(S\). Neither group need be commutative.
\end{proposition}

\begin{proof}
Work locally on \(S=\Spec R\), with \(A=\mathcal O(G)\)
free of finite rank. Present \(\mathcal O(H)\) by
generators and relations, allowing arbitrary sets of both.
The image of each generator in \(A\otimes_R B\) is a tuple
of elements of the test algebra \(B\). The coefficients
of each relation are polynomials in these coordinates,
so give a closed subscheme of the affine scheme of tuples.
This represents maps of underlying schemes. Requiring
agreement at the identity and compatibility with multiplication
gives further closed equations, the latter by comparing
coefficients in the tensor basis of \(A\otimes_R A\).
These two conditions imply compatibility with inverses
on all points. The representing schemes glue uniquely
by the functor they represent. Affineness is local on
the base.
\end{proof}

\begin{theorem}[Finite Cartier duality]\label{ib:finite-characters}
For \(G=\Spec_S\mathcal A\) finite locally free and
commutative, \(G^D=\Spec_S\mathcal A^\vee\) with the
transposed Hopf structure. The dual is finite locally
free of the same rank, and evaluation \(G\to G^{DD}\)
is an isomorphism.
\end{theorem}

\begin{proof}
We follow the two equations on scan~16 and the proof
of Gabriel \cite[3.3.1, p.~263]{ib:gabriel-original},
\cite[3.3.0--1, p.~463]{ib:gabriel-viia}.
Write \(A\) for the algebra over an affine open as above.
The star on \(W(A)^*\) on this page means \emph{units}.
A map to \(\mathbb G_m\) sends the Laurent coordinate
to a unit \(u\in A_B\). For a character one needs
\[
           \Delta u=u\otimes u,\qquad \epsilon(u)=1.
\]
Conversely these equations already imply invertibility,
since multiplication after applying the antipode in one
factor gives \(u\,S_A(u)=1\).

Write \(\lambda*\mu=(\lambda\otimes\mu)\Delta\)
for convolution on \(A^\vee\). Under finite projective
duality \(u\) corresponds to the linear map
\(\lambda\mapsto\lambda_B(u)\) to \(B\). The two
equations say exactly that this map preserves
multiplication and unit, since
\((A\otimes_R A)^\vee=A^\vee\otimes_R A^\vee\)
and the unit of convolution is \(\epsilon\).
Commutativity of \(G\) makes convolution commutative.
The product of two characters is multiplication in
\(A_B\), so the coproduct of the representing algebra
is the transpose of multiplication in \(A\). Likewise
the counit and antipode transpose the unit and antipode.
Applying the construction twice gives the ordinary
finite projective biduality map, which is evaluation
and commutes with every change of base.
\end{proof}

For a noncommutative finite locally free group one still
has the two equations. The representing algebra is
\(A^\vee\) modulo the two-sided ideal generated by all
commutators, as the second marginal note explains.
Indeed every target \(B\) for an algebra map is
commutative. One cannot infer reflexivity of \(G\)
from this description, since all its characters kill
group commutators.

\begin{example}\label{ib:alpha-p-pairing}
Over any \(\mathbf F_p\)-algebra, \(\alpha_p^D\simeq\alpha_p\).
For \(A=R[t]/t^p\), let \(d_i\) extract the coefficient
of \(t^i\), \(0\le i<p\). Then
\[
 d_i*d_j=\binom{i+j}{i}d_{i+j},\qquad
 \Delta d_n=\sum_{i+j=n}d_i\otimes d_j ,
\]
where \(d_r=0\) for \(r\ge p\). Hence \(d_1\) is
primitive and \(d_1^i=i!d_i\) for \(i<p\). It generates
\(A^\vee\) with the single relation \(d_1^p=0\).
The resulting pairing is
\[
    (x,y)\longmapsto E_p(xy),\qquad
    E_p(z)=\sum_{i=0}^{p-1}z^i/i! .
\]
Indeed \(\sum t^i\otimes d_i\) is the universal element.
Compare the calculation in \cite[Section~27]{ib:sa18-check}.
\end{example}

\subsection{The two uses of a diagonal}
\label{ib:two-diagonals}

The checked algebra on scan~16 is called an algebra of
distributions. Grothendieck makes the meaning precise on
the lower part of scan~22 and the continuation on scan~23
\cite{ib:montpellier53}. He takes the
\emph{full} functor of linear forms
\[
    \operatorname{Dist}(\Spec A)(B)=V(A)(B)=\Hom_R(A,B).
\]
Thus for a finite constant group it sees every point.
Distributions supported at the identity alone would miss
all the other points. In the notation of scan~22,
\(V(A)\boxtimes V(C)=V(A\otimes_R C)\).
The bilinear map into this functor sends \((x,y)\) to
\(a\otimes c\mapsto x(a)y(c)\).

To check its universal property for bilinear maps into
\(V(N)\), take the universal pair over
\(\Sym_R A\otimes_R\Sym_R C\). A natural map of the
pair into \(V(N)\) gives a linear map from \(N\) into
this bigraded algebra. Scaling the two arguments by two
indeterminates forces its image into bidegree \((1,1)\),
which is \(A\otimes_R C\). Conversely every such linear
map gives a bilinear operation. This proves the assertion
by Proposition~\ref{ib:linear-bidual}. If one module is
finite projective, a dual basis identifies this operation
with the ordinary tensor product on values. In general,
even over a field, for \(A=C=k[t]\) the form
\((t^i,t^j)\mapsto\delta_{ij}\) has infinite rank and
is no finite sum of products of linear forms.

The diagonal \(\Spec A\to\Spec A\times\Spec A\) induces
the transpose of multiplication. Thus the boxed equation
on scan~22 says \(x(ab)=x(a)x(b)\). To recover points we
also impose \(x(1)=1\), the counit mentioned just above
the box and used explicitly on scan~16
\cite[Section~29]{ib:sa18-check}. Indeed \(e=x(1)\) is idempotent, and the map
is an algebra map into \(eB\) and is zero on the
complementary factor. In particular the zero functional
always satisfies the boxed equation.

In the other direction, a multiplication on \(\Spec A\)
induces the convolution used in Theorem~\ref{ib:finite-characters}.
Associativity and commutativity can be tested after this
passage, since evaluations at points over all algebras
are included and separate scheme maps. A group-like
convolution identity of counit one likewise comes from
a two-sided identity point. For a finite constant group
\(F\) the evaluations multiply by
\(\delta_g*\delta_h=\delta_{gh}\), giving \(R[F]\).
For \(D_S(M)\) the dual of the free module on the \(e_m\)
is \(\prod_{m\in M}R\) with pointwise product. For an infinite index set the product
topology retains the finite sets of coefficients that
determine continuous linear forms with discrete target. The
addition on \(M\) reappears in the transpose of
multiplication, which sends \(f\) to
\((m,n)\mapsto f(m+n)\).

Finally a tangent vector at the identity is a functional
\(x\) for which \(\epsilon+\eta x\) is a point over
\(R[\eta]/\eta^2\). Its equation is
\(x(ab)=x(a)\epsilon(b)+\epsilon(a)x(b)\). As in
the proof in \S\ref{ib:height-dictionary}, convolution
commutators preserve this equation, as do convolution
\(p\)-th powers in characteristic \(p\). Indeed
precomposition with multiplication preserves convolution
and the two tensor positions commute. For the bracket,
the coefficient of \(\eta\theta\) in the group commutator
of \(\epsilon+\eta x\) and \(\epsilon+\theta y\), with
\(\eta^2=\theta^2=0\), is \(x*y-y*x\).
For the restricted power use the invariant derivation
\((1\otimes x)\Delta\). Its \(p\)-fold iterate corresponds
by coassociativity to the \(p\)-fold convolution power,
and is a derivation by the binomial formula.

\section{The character functor of the additive group}
\label{ib:additive-characters}

The words about including \(\mathbb G_a\) on scan~16
break off just where representability and biduality
part company. We give the calculation of the dual in
the form of Arinkin and Mundinger
\cite[Theorem~3.1.5 and Example~5.2.10]{ib:arinkin-mundinger}.
Their theorem concerns affine commutative groups whose
coordinate module is flat Mittag-Leffler. For a projective
coordinate module compare the functorial duality of
\'Alvarez, Sancho and Sancho
\cite[Section~3, especially Theorem~3.5]{ib:ass-cartier}.
Here the module has an explicit basis and we can give
the whole argument.

\begin{proposition}\label{ib:additive-bidual}
On any base the evaluation map
\(\mathbb G_a\to\mathbb G_a^{DD}\) is an isomorphism.
On an affine base \(\Spec R\), the dual
\(\mathbb G_a^D\) is the increasing union, as a sheaf,
of spectra of finite free \(R\)-algebras. Over any
nonempty base this dual is not an algebraic space.
\end{proposition}

\begin{proof}
A character over \(B\) is a polynomial
\(P(t)=\sum_{i\ge0}a_i t^i\) with
\(P(0)=1\) and \(P(x+y)=P(x)P(y)\). Its inverse is
\(P(-t)\). Thus
\begin{equation}\label{ib:character-coeff}
   a_0=1,\qquad
   a_i a_j=\binom{i+j}{i}a_{i+j},\qquad
   a_i=0\ \text{for all sufficiently large }i.
\end{equation}
For a degree bound \(n\), the first \(n+1\) monomials
span a subcoalgebra of \(R[t]\). Its dual \(\Gamma_n\)
has basis \(d_0,\ldots,d_n\), where \(d_0=1\) and
\[
  d_i d_j=\binom{i+j}{i}d_{i+j},\qquad
  d_s=0\quad(s>n).
\]
Thus \(X_n=\Spec\Gamma_n\) represents exactly the
characters of degree at most \(n\), with universal
character \(\sum_{i=0}^n d_i t^i\). Forgetting \(d_{n+1}\)
gives the closed immersion \(X_n\to X_{n+1}\).
Every character lies in some \(X_n\) on each affine
open. These schemes need not be subgroups. Multiplication
takes \(X_n\times X_m\) to \(X_{n+m}\) and pulls
\(d_r\) back to \(\sum_{i+j=r}d_i\otimes d_j\).

Now take a character of this union. Over \(\Spec R\)
it gives compatible units \(\sum_{i=0}^n b_i d_i\)
in all the \(\Gamma_n\). Conversely compatible maps
on the stages define a map by restriction on affines
and gluing. The value at the identity gives \(b_0=1\).
Test the group law on \(X_n\times X_m\). Comparison of
the coefficient of \(d_i\otimes d_j\) gives
\(b_{i+j}=b_i b_j\) for every \(i,j\), by letting
the two bounds vary. Therefore \(b_i=b_1^i\).
These units are just evaluation of the universal
polynomials at \(b_1\). This proves biduality after
all changes of base.

For the last assertion pass to an algebraically closed
residue field \(k\). A field admits only the constant
character \(1\), since a polynomial unit over a field
is constant. Suppose there were an algebraic space
representing the dual over \(k\). Take an affine
\'etale chart through a \(k\)-point above \(1\).
On this chart the universal character has a finite
degree bound \(N\). Every character over a local
Artin \(k\)-algebra with residue field \(k\) lifts
to the chart, starting with this point and using
formal \'etaleness on successive square-zero quotients.
Hence \(N\) would bound all their degrees.

In characteristic zero the characters
\[
     \sum_{i=0}^n \frac{z^i t^i}{i!}
        \quad\text{over } k[z]/(z^{n+1})
\]
have degree \(n\). This is the system of truncated
exponentials in Milne's exercise
\cite[Exercise~1-1, p.~38]{ib:milne-groups}.
It is compatible under reduction but does not come
from a polynomial unit over \(k[[z]]\).
In characteristic \(p>0\) even the single test ring
\(k[\eta]/\eta^2\) gives unbounded degrees, with
\(1+\eta t^{p^r}\) for \(r\ge0\). Both contradict
the bound. Compare Cotner's tests for more general
sources and targets \cite[Examples~4.1--2]{ib:cotner-hom}.
\end{proof}

For the tangent space at \(1\) the characters have the
form \(1+\eta f(t)\), with \(f\) an additive polynomial.
This is the case of the trivial adjoint action in
Brion \cite[p.~2 and Lemma~3.3(i)]{ib:brion-hom}.
The tangent space is one-dimensional in characteristic
zero and infinite-dimensional in characteristic \(p\).
Thus the higher order test in characteristic zero has
a role which a dimension count cannot play.

\subsection{Polynomial and formal characters}

The finite support in \eqref{ib:character-coeff} is
essential. For a homomorphism of formal groups the
same equations on coefficients apply without it.
Over a \(\mathbf Q\)-algebra the equation with \(j=1\)
gives \(a_i=a_1^i/i!\). Polynomial characters therefore
correspond to nilpotent elements \(a_1\), whereas
formal characters allow arbitrary \(a_1\).

Cartier gives the polynomial formula below in
\cite[\S14, Example~4, (23)--(24)]{ib:cartier62}.
In Joshua Mundinger's English translation it is on
p.~15 \cite{ib:cartier62-en}. We include the formal
case and the restriction map, following Rosengarten.

\begin{proposition}[Cartier, Rosengarten]\label{ib:character-digits}
Over an \(\mathbf F_p\)-algebra \(B\) the formal
characters are uniquely
\[
     \prod_{r\ge0} E_p(c_r t^{p^r}),\qquad
                    c_r\in B,\quad c_r^p=0 .
\]
They are polynomial precisely when all but finitely
many \(c_r\) vanish. Restriction to \(\alpha_{p^h}\)
keeps the first \(h\) parameters and is surjective
on \(B\)-valued characters.
\end{proposition}

\begin{proof}
Compare \cite[Lemmas~2.2.3--5, pp.~20--21]{ib:ros-tate}.
In characteristic \(p\), expansion of
\((1+X)^m=\prod_r(1+X^{p^r})^{m_r}\) for the base
\(p\) digits \(m_r\) shows that the binomial
coefficient in \eqref{ib:character-coeff} vanishes
when adding \(i,j\) involves a carry. With no carry
it is the product of the digit binomial coefficients.
Put \(c_r=a_{p^r}\). Repeatedly adding \(p^r\) gives
\(c_r^j=j!a_{jp^r}\) for \(0\le j<p\) and \(c_r^p=0\)
at the first carry. Combining distinct positions gives
\[
           a_m=\prod_r c_r^{m_r}/m_r! .
\]
Conversely this formula satisfies the equations,
including those with carries since then one factor
contains a \(p\)-th power. It is the coefficient of
the stated product. For \(\alpha_{p^h}\) the same
argument uses \(i,j<p^h\) and a zero right hand
side if \(i+j\ge p^h\). An overflow involves a carry,
so creates no new condition. Taking all remaining
digits zero extends the character.
\end{proof}

The parameters describe the points, but the group
law need not be coordinatewise addition. For instance
over \(\mathbf F_2[u,v]/(u^2,v^2)\),
\[
         (1+ut)(1+vt)=1+(u+v)t+uvt^2.
\]
Each character on the left has second parameter zero.
The product has second parameter \(uv\ne0\).
This also shows why the first stage \(X_1\) above
is not in general a subgroup.

\subsection{Extensions of the dual}
\label{ib:dual-extensions}

We work on the big fppf site. Write \(\Ext^1_T\)
for classes of extensions of abelian sheaves over \(T\),
and \(\underline{\Ext}^1\) for the associated sheaf of
local classes \cite[Lemma~2.2.13]{ib:ros-tate}.
There are two distinct extension questions, according
as the quotient is the additive group or its dual.
We begin with the dual.

Russell \cite[Lemma~1.14, pp.~862--863]{ib:russell}
considers duals of affine algebraic groups over a field.
For the additive group in positive characteristic his
argument uses exactness after dualizing an extension
by \(\mu_p\). Gonz\'alez-Avil\'es asked how to justify
this passage over an arbitrary test algebra. Mundinger
pointed to the following more general result
\cite{ib:mo-dual-ext}. If \(G=\Spec A\) is affine,
commutative and of finite presentation over \(R\), and
\(A\) is flat Mittag-Leffler over \(R\), then
\(\underline{\Ext}^1(G^D,\mathbb G_m)=0\).
Arinkin and Mundinger
\cite[Lemma~4.2.4 and Corollaries~4.2.5--6]{ib:arinkin-mundinger}
construct a torsor of splittings by dualizing the
weight-one module of the multiplicative torsor on
\(G^D\). It is an fpqc \(G\)-torsor, hence of finite
presentation by descent in this case.

For \(G=\mathbb G_a\) there is a direct way to find
a splitting over the affine base itself. It uses the
same coefficient comparison as biduality.

\begin{proposition}\label{ib:split-dual}
Let \(H=\mathbb G_a^D\). Every extension of \(H\)
by \(\mathbb G_m\) over an affine scheme splits.
Over any scheme \(S\) the sheaf of splittings is a
\(\mathbb G_a\)-torsor, and there is a natural isomorphism
\[
       \Ext^1_S(H,\mathbb G_m)\simeq H^1(S,\mathcal O_S).
\]
\end{proposition}

\begin{proof}
First suppose \(S=\Spec R\). For an extension
\(1\to\mathbb G_m\to E\to H\to1\), take a section
of the underlying torsor on \(X_0\) given by the identity.
On \(X_n\) the pullback of \(E\) is the frame bundle
of a line bundle. A generator over \(X_{n-1}\) lifts
to a section over \(X_n\) by affineness, and the lift
is a generator since the kernel of
\(\Gamma_n\to\Gamma_{n-1}\) is square-zero for \(n>0\).
We obtain a compatible section \(s\) on the union,
normalized at the identity.

Write the group law on \(H\) additively. The discrepancy
\[
          f(x,y)=s(x)s(y)s(x+y)^{-1}
\]
is an invertible function on \(H\times H\), equal to
one on either axis. In the compatible bases
\(d_i\otimes d_j\) of the product stages it thus has
constant term one and only terms with \(i,j>0\) beyond
it. Give such a term degree \(i+j\). Products add
degrees, and substitution of a sum preserves total
degree by the formula for \(d_r(x+y)\).

Suppose all positive terms below degree \(n\) have
been killed, starting with \(n=2\). Write \(c_{ij}\)
for the remaining coefficients in degree \(n\).
In
\[
        f(x,y)f(x+y,z)=f(y,z)f(x,y+z)
\]
compare the term \(d_i(x)d_j(y)d_k(z)\) for
\(i,j,k>0\) and \(i+j+k=n\). This gives
\(c_{i+j,k}=c_{i,j+k}\). Hence all the degree \(n\)
coefficients are equal to one \(c\), by moving one
unit at a time between the indices. For \(n=2\)
there is just one coefficient. Replace \(s(x)\) by
\[
                     s(x)(1+c\,d_n(x)).
\]
This is possible since every positive degree function
is nilpotent on each finite stage. In degree \(n\)
the discrepancy acquires
\[
        c\bigl(d_n(x)+d_n(y)-d_n(x+y)\bigr)
             =-c\sum_{i=1}^{n-1}d_i(x)d_{n-i}(y).
\]
Thus the new terms start above degree \(n\).
Each \(X_m\) sees only the first \(m\) changes.
On \(X_m\times X_l\) terms of degree greater than
\(m+l\) vanish. The stabilized sections therefore
give a homomorphism on the entire sheaf.

Any two splittings differ by a character of \(H\),
hence by a section of \(\mathbb G_a\) by
Proposition~\ref{ib:additive-bidual}. Over \(S\) choose
splittings on affine opens. Their differences form
an additive cocycle. Conversely such a cocycle glues
the split extensions by multiplying their first
coordinate by the corresponding characters of \(H\).
Changing the splittings gives precisely a coboundary,
and Baer sum adds the cocycles. This identifies the
group with the indicated Zariski cohomology.
\end{proof}

In particular let \(F\) be an extension of \(H\)
by \(\mu_p\) over an affine \(\mathbf F_p\)-scheme.
Push it out along \(\mu_p\hookrightarrow\mathbb G_m\).
A splitting gives a retraction to \(\mathbb G_m\),
whose restriction to \(F\) is a character extending
the given inclusion of \(\mu_p\). Thus
\(F^D\to(\mathbf Z/p)_S\) hits \(1\), and its kernel
is \(H^D=\mathbb G_a\). This proves the exactness
needed in this step of Russell's argument without
assuming exactness of duality for arbitrary extensions.

\section{When a torsor gives an extension}
\label{ib:character-cusp}

In the last proof we began with a group and chose a
section of the torsor. On cote~43, scans~167--169,
Grothendieck also asks for the reverse passage. Given
a torsor on a group, when can one multiply its points?
The two marginal conditions on scan~167 intervene at
different steps \cite[Book~I, cote~43]{ib:archive-en}.
The calculation on scan~168 explains what kind of map
is meant in the first margin. A homomorphism of groups
on a product is already determined by its restrictions
to the axes. Here the map to be tested is initially
only a morphism of the underlying schemes.
For instance, take the constant extension
\[
           0\longrightarrow\mathbf Z/2
           \xrightarrow{\,1\mapsto 2\,}\mathbf Z/4
           \longrightarrow\mathbf Z/2\longrightarrow0
\]
over a field. The section \(0\mapsto0,\ 1\mapsto1\)
trivializes the torsor. Its failure to preserve addition
is zero on the axes and equal to \(2\) at \((1,1)\)
in the middle group. There is no group section since
both lifts of \(1\) have order four.

Let \(G,\gamma\) be commutative groups on the big fppf
site of \(S\). We write \(e\) for the zero section of
\(G\), \(m\) for addition, \(p_i\) for the projections
from \(G^2\), and \(\xi\) for the class of a
\(\gamma\)-torsor \(P\) on \(G\). A class is primitive if
\begin{equation}\label{ib:primitive-torsor}
             m^*\xi=p_1^*\xi+p_2^*\xi
              \quad\text{in }H^1(G^2,\gamma).
\end{equation}
The extra condition \(e^*\xi=0\) on the sheet follows by
restriction to \((e,e)\). The sum in this formula is the
contracted product. In a pair of fibres one identifies
\((u+a,v)\) with \((u,v+a)\) for \(a\in\gamma\).
For \(\gamma=\mathbb G_m\) the torsor is the bundle
of frames of a line \(L\). The contracted product
corresponds to tensor product, so the condition reads
\begin{equation}\label{ib:primitive-condition}
              m^*L\simeq p_1^*L\otimes p_2^*L .
\end{equation}

\begin{proposition}[Grothendieck]\label{ib:primitive-rigid}
Forgetting the group law gives a homomorphism
\[
             \Ext^1_S(G,\gamma)\longrightarrow H^1(G,\gamma)
\]
with primitive image.
\begin{enumerate}
\item It is injective if every map of sheaves of sets
\(G^2\to\gamma\) zero on both axes is zero.
\item Suppose every map of sheaves of sets \(G^r\to\gamma\)
comes from a section of \(\gamma\) on \(S\), for
\(r=1,2,3\). Then every primitive torsor, with a chosen
point over \(e\), has a unique commutative group law
with this unit inducing its given torsor action and
making the projection a homomorphism.
\item If the hypothesis of the second assertion holds
after every base change, the resulting identification
with primitive classes also computes
\(\underline{\Ext}^1(G,\gamma)(T)\) over every \(T/S\).
\end{enumerate}
\end{proposition}

The sheaf formulation in the last assertion is the
generalized Barsotti--Weil formula of Ribeiro and Rosengarten
\cite[Theorem~3.1, pp.~14--17]{ib:ribeiro-rosengarten}.
Their Proposition~2.8 gives the obstruction sequence from
the Breen--Deligne resolution. We follow the two margins
and the normalization on scan~168, with the direct
inverse construction of \cite[C9]{ib:sa19-check}.
Compare also the second proof in
\cite[pp.~16--17]{ib:ribeiro-rosengarten}.

\begin{proof}
A group extension \(E\) of \(G\) by \(\gamma\) gives
an isomorphism from the contracted product to the
fibre over the sum by addition in \(E\). This gives
\eqref{ib:primitive-torsor}, and Baer sum gives precisely
the contracted product on the underlying torsors.
If a torsor is trivial, translate its section \(s\) by
\(-s(e)\). The two paths on scan~168 are then
\[
\begin{array}{ccc}
 G\times G&\xrightarrow{\ s\times s\ }&E\times E\\
 {\scriptstyle m}\downarrow&&\downarrow{\scriptstyle m_E}\\
 G&\xrightarrow{\ s\ }& E .
\end{array}
\]
Their difference \(s(x)+s(y)-s(x+y)\) takes values
in \(\gamma\) and vanishes on the axes. The first
hypothesis makes \(s\) a group section.

Conversely choose \(u_0\in P_e(S)\) and an isomorphism
realizing \eqref{ib:primitive-torsor}. This gives a map
\(\mu:P\times P\to P\) over \(m\) satisfying
\[
       \mu(u+a,v+b)=\mu(u,v)+a+b .
\]
Two such maps differ by translation by a map
\(G^2\to\gamma\), since their difference is invariant
in each factor and torsors have local sections.
Under the second hypothesis this translation is constant.
Thus there is exactly one choice with
\(\mu(u_0,u_0)=u_0\). The left and right translations
by \(u_0\) differ from the identity by maps
\(G\to\gamma\) vanishing at \(e\), hence are the
identity. Interchanging the factors now gives the same
map by uniqueness. On triples the two composites have
the same equivariance for the sum of three translations.
Their difference descends to \(G^3\) and vanishes at
\((e,e,e)\). This proves associativity.

For a point \(u\) over \(x\) on any test scheme,
\[
           P_{-x}\longrightarrow P_e,\qquad
                  v\longmapsto\mu(u,v)
\]
is an equivariant map of torsors, hence an isomorphism,
as one sees on trivializing both locally. The unique
preimage of \(u_0\) gives the inverse of \(u\), naturally
under pullback. Finally \(a\mapsto u_0+a\) identifies
\(\gamma\) with the kernel and the equivariance formula
recovers its action.

An automorphism of an extension inducing the identity
on kernel and quotient translates each fibre by a
section depending additively on its base point. The
group of such automorphisms is \(\Hom(G,\gamma)\).
Under the last hypothesis it vanishes after every
base change. Thus local representatives of compatible
classes have unique isomorphisms on overlaps. These
satisfy the cocycle condition and glue, since sheaves
with their maps and laws descend. Exactness can be
checked locally. This proves the last assertion.
\end{proof}

The margin on scan~168 describes a \(\gamma\)-action
in the sentence about \(G\). It is on the torsor \(P\)
over \(G\) that the action in the proof is defined.
On scan~169 the reference for inversion is to Serre,
p.~183. Colliot-Th\'el\`ene
\cite[Theorem~4.12, pp.~10--11]{ib:ct-lectures}
identifies the argument he adapts there as Chapter~VII,
\S3, no.~15, Theorem~5 on that page of
\cite{ib:serre59-groups}. His construction pulls the
class back along \(x\mapsto(x,-x)\) to obtain the
inverse torsor and corrects a lift of inversion by
a character. The page reference here follows this
identification.

The manuscript uses group schemes, assuming \(\gamma\)
faithfully flat for simplicity. In the proof the extension
must give a torsor in the chosen topology. When \(G\) and
the torsor are schemes the operations just constructed are
scheme morphisms, by Yoneda. In particular every fppf torsor
on a scheme under an affine group scheme is a scheme by
faithfully flat descent of affine morphisms. We do not
assume that every sheaf extension has a middle term
represented by a scheme.

\subsection{The additive group and primitive lines}

For connected linear algebraic groups over a field,
reductive in positive characteristic, Colliot-Th\'el\`ene
\cite[Theorem~4.12]{ib:ct-lectures} treats torsors under
smooth groups of multiplicative type. A product theorem
gives primitivity for torsors trivialized at the identity,
and Rosenlicht's lemma controls the discrepancy on triples.
For the relation to translation invariance compare
Rosengarten \cite[pp.~1--2]{ib:ros-lines}.

For \(G=\mathbb G_a\), \(\gamma=\mathbb G_m\), on a
reduced base the second hypothesis of
Proposition~\ref{ib:primitive-rigid} holds. Indeed
polynomial units over a reduced ring are constant, by
reduction to fields. But over the dual numbers even
\(1+\epsilon xy\) is a nonconstant unit equal to one
on both axes. Hence the third hypothesis fails.
Ribeiro and Rosengarten resolve this problem in two
steps. Over a rational algebra they kill the obstructions
in degrees two and three
\cite[Proposition~2.8, Lemma~6.4 and Corollaries~7.2
and~7.5]{ib:ribeiro-rosengarten}. For passage to the fppf
sheaf they use de Jong's calculation of the cohomology
of the formal additive group. We give the first step
by integrating the discrepancies on the two diagrams
of the manuscript, then carry out the descent on
isomorphisms of extensions.

\begin{proposition}[Ribeiro and Rosengarten]\label{ib:primitive-additive}
For a \(\mathbf Q\)-algebra \(R\), passage to the
underlying line induces an isomorphism
\[
  \Ext^1_R(\mathbb G_a,\mathbb G_m)
     \ \simeq\
  \{[L]\in\Pic(R[w])\mid m^*L\simeq p_1^*L\otimes p_2^*L\}.
\]
In particular a section of the underlying torsor
suffices for the existence of a splitting as groups.
\end{proposition}

\begin{proof}
A \(\mathbb G_m\)-torsor on the affine line is the
frame bundle of an invertible module by flat descent.
The tensor product of lines realizes Baer sum. We
shall repeatedly use the fact that a polynomial unit
with constant term one becomes one over every residue
field. Its nonconstant coefficients generate a nilpotent
ideal, since there are finitely many of them. Thus its
logarithm and the inverse exponential are finite sums.

First suppose the line is trivial. Normalize a section
\(s\) to be the identity at zero. Put
\[
  \ell(x,y)=\log\bigl(s(x)s(y)s(x+y)^{-1}\bigr).
\]
It vanishes on the axes and satisfies
\[
 \ell(x,y)+\ell(x+y,z)=\ell(y,z)+\ell(x,y+z).
\]
With \(a(t)=\partial_2\ell(t,0)\), differentiation in
\(z\) at zero gives
\(\partial_2\ell(x,y)=a(x+y)-a(y)\).
Integrate coefficientwise, taking \(f'=a\), \(f(0)=0\).
Then \(\ell(x,y)=f(x+y)-f(x)-f(y)\). The section
\(s(x)\exp f(x)\) is a splitting. This proves injectivity.

Now take a line satisfying \eqref{ib:primitive-condition}.
Its value at zero is trivial by restriction to \((0,0)\).
Choose a frame there and an isomorphism
\(\mu_{x,y}:L_x\otimes L_y\to L_{x+y}\) on the plane.
Normalize it on both axes to use this frame as unit.
Indeed if the two restrictions give the scalar functions
\(r(x),s(y)\), multiply \(\mu\) by
\(r(0)/(r(x)s(y))\), since \(r(0)=s(0)\).

The ratio of the two ways of multiplying three factors
is a polynomial unit. Write
\[
  \exp A(x,y,z)=
  \frac{\mu_{x+y,z}(\mu_{x,y}\otimes1)}
       {\mu_{x,y+z}(1\otimes\mu_{y,z})}.
\]
Here the ratio means the scalar relating isomorphisms
between two lines. The logarithm \(A\) vanishes when
any variable is zero. Comparing the two ways of
reassociating four factors, or cancelling the five
ratios, gives
\[
\begin{split}
 0={}&A(y,z,t)-A(x+y,z,t)+A(x,y+z,t)\\
    &{}-A(x,y,z+t)+A(x,y,z).
\end{split}
\]
Put \(b(x,y)=\partial_3 A(x,y,0)\). Differentiating in
\(t\) at zero yields
\[
 \partial_3 A(x,y,z)=b(y,z)-b(x+y,z)+b(x,y+z).
\]
Take \(\partial_2 F=b\), with \(F(x,0)=0\).
Then \(F(0,y)=0\) as well, and integration gives
\[
 A(x,y,z)=F(y,z)-F(x+y,z)+F(x,y+z)-F(x,y).
\]
Multiplying \(\mu_{x,y}\) by \(\exp F(x,y)\) cancels
this associator and preserves the normalization.

The resulting associative law on frames has inverses
by the perfect pairing of \(L_x\) with \(L_{-x}\)
into the rigidified line \(L_0\). Its kernel over zero
is central since scalar multiplication commutes with
both factors. The commutator therefore descends to
an alternating bimultiplicative function on the plane.
Its logarithm is additive in each variable and so
equals \(cxy\) over \(R\), by comparison of polynomial
coefficients over a \(\mathbf Q\)-algebra. Vanishing on the diagonal gives
\(c=0\). The extension is commutative.
\end{proof}

\begin{corollary}\label{ib:char-fpqc}
Over a \(\mathbf Q\)-scheme every extension of
\(\mathbb G_a\) by \(\mathbb G_m\) splits fpqc locally.
Every map of sheaves of sets from the fppf sheaf
\(\underline{\Ext}^1(\mathbb G_a,\mathbb G_m)\) to an
algebraic space over the base factors uniquely through
the base.
\end{corollary}

\begin{proof}
Over an affine test apply the faithfully flat
trivialization of Theorem~\ref{ib:affine-fpqc}
to the underlying line, then
Proposition~\ref{ib:primitive-additive}. The first
step uses the proof produced by ChatGPT 6 Pro and
contributed by Akhil Mathew
\cite[Theorem~1.1]{ib:graded-pic}. The image of each
extension in the space agrees with the image of zero
by fpqc descent for algebraic spaces
\cite[Proposition~66.17.1]{picard:Stacks}. Equality
on actual extensions suffices by fppf sheafification.
The resulting section of the space is determined
by zero.
\end{proof}

There is also a route through big Witt vectors.
Bhatt, Mathew and Vologodsky
\cite[Proposition~3.5, pp.~19--23]{ib:sheared-witt}
identify the groupoid of extensions of the big Witt
group by \(\mathbb G_m\) with that of lines on the
affine line trivialized at zero, by restriction along
the Teichm\"uller map. In the realization of the
additive law of the big Witt group by multiplication
of series \(1+tR[[t]]\), taking the linear coefficient
is a projection to \(\mathbb G_a\) with section
\(x\mapsto\exp(xt)\) over a \(\mathbf Q\)-algebra.
Pull an extension back by the projection. Trivializing
its rigidified line fpqc locally therefore splits
the pullback, and restriction to the section gives
a splitting of the original extension. The direct
calculation above also decides which lines on
\(\mathbb G_a\) arise before changing the base.

\subsection{Which extension classes are visible locally?}

For a \(\mathbf Q\)-scheme \(T\), write \(Y=T_{\mathrm{red}}\).
There are three comparisons
\[
\begin{split}
 \underline{\Ext}^1(\mathbb G_a,\mathbb G_m)(T)
  &\longrightarrow
       \underline{\Ext}^1(\mathbb G_a,\mathbb G_m)(Y)\\
  &\longleftarrow \Ext^1_Y(\mathbb G_a,\mathbb G_m)
  \longrightarrow
       H^1_m(\mathbb G_{a,Y},\mathbb G_m),
\end{split}
\]
where \(H^1_m\) denotes the primitive subgroup in
\eqref{ib:primitive-torsor}. Theorem~6.1 of Ribeiro
and Rosengarten \cite[pp.~30--35]{ib:ribeiro-rosengarten}
makes these maps isomorphisms for quasi-compact
quasi-separated \(T\). The distinction between an
extension and a section of the sheaf matters even
over a scheme as simple as a doubled projective line.

\begin{proposition}\label{ib:primitive-sheaf}
All three maps are isomorphisms for every
\(\mathbf Q\)-scheme \(T\).
For \(T\) affine one may also compute the first
group as \(\Ext^1_T(\mathbb G_a,\mathbb G_m)\).
\end{proposition}

\begin{proof}
Over an affine base the group of actual extensions
is unchanged by reduction. Indeed by
Proposition~\ref{ib:primitive-additive} it is computed
by a kernel on Picard groups of affine spaces.
Passing to the reduction preserves each Picard group.
For a square-zero ideal this follows from the sequence
of units and vanishing of higher cohomology for
quasi-coherent modules on affines. Iterate for a
nilpotent ideal, then use that every nil ideal is the
union of its finitely generated subideals. Invertible
modules, their inverses and the finitely many identities
giving the isomorphisms descend to a finite stage.
This proves the assertion of \cite[Lemma~6.4]{ib:ribeiro-rosengarten}.

We check directly that on the affine fppf site the
presheaf of extension classes is a sheaf. By
the coefficient calculation in \eqref{ib:character-coeff}, the group
of automorphisms fixing kernel and quotient over a
\(\mathbf Q\)-algebra \(R\) is
\[
    \Hom_R(\mathbb G_a,\mathbb G_m)=
    \operatorname{Nil}(R),\qquad a\longmapsto\exp(aw),
\]
where \(\operatorname{Nil}(R)\) is the nilradical.
In fact the character equation gives the coefficients
\(a^i/i!\), and finite support is exactly nilpotence.

We use de Jong's argument as given by Bhatt
\cite[Lemma~2.2.17 and Remark~2.2.18, pp.~20--21]{ib:bhatt-gauges}.
It suffices to check descent for affine \'etale covers
and finite locally free surjections. Every fppf cover
refines to a composite of such covers
\cite[Tag 0DET]{picard:Stacks}, by first reducing to
a locally quasi-finite flat cover and then separating
a finite part near each point \'etale locally.
Over an affine base one can combine a finite covering
family of affine \'etale maps into one. Both types of
cover are stable under affine base change.

For either type \(R\to B\) the augmented complex
\[
  \operatorname{Nil}(R)\longrightarrow
  \operatorname{Nil}(B)\longrightarrow
  \operatorname{Nil}(B\otimes_R B)\longrightarrow\cdots
\]
with alternating insertion of \(1\) is exact.
In the \'etale case the nilradical in each term is
extended from \(R\), since an \'etale algebra over
a reduced ring is reduced. Thus this is faithfully flat
descent for an \(R\)-module. In the finite locally free
case take the trace divided by the rank, componentwise.
It takes nilpotents to nilpotents, as one sees over
every residue field, and sends \(1\) to \(1\).
Apply it to the first factor of each tensor power.
This still preserves nilpotents since trace commutes
with base change. The composite with the first
insertion is the identity, and the other insertions
commute past the trace with their index lowered by one.
This gives a contracting homotopy.

Suppose two extensions become isomorphic on the cover.
The difference of the two pullbacks of an isomorphism
is a degree-one cocycle in this complex. Correct the
isomorphism by a degree-zero cochain so it descends.
Conversely, an extension over \(B\) whose two classes
agree over \(B\otimes_R B\) admits an isomorphism
between the pullbacks. On triples its defect is an
automorphism. It is a degree-two cocycle since the
two ways of composing three isomorphisms on quadruples
agree. Here conjugating by any isomorphism of extensions
acts trivially on the displayed group of automorphisms,
as both ends of the extension are fixed. Subtracting a
degree-one cochain removes the defect. The extension
now descends. These two arguments give separatedness
and gluing. They also give descent for composites,
by gluing in stages and testing agreement after base
change. This proves the claim on affines.

On a reduced scheme the last arrow of the comparison
is an isomorphism by Proposition~\ref{ib:primitive-rigid}.
There is no nonidentity automorphism of an extension
over any reduced open. Thus actual extension classes
glue uniquely for Zariski covers of \(Y\), by the
last argument of that proposition. The middle arrow
is an isomorphism on affine opens by the preceding
paragraph and therefore everywhere. Finally the first
arrow is a map of Zariski sheaves on the common
underlying space and is an isomorphism on affine opens
by reduction. This local argument removes any need
for a finiteness condition on \(T\).
\end{proof}

\begin{example}\label{ib:primitive-double}
Let \(Y=\mathbf P^1_{\mathbf Q}\) and let \(T\) have
structure sheaf
\(\mathcal O_Y\oplus\mathcal O_Y(-2)\), with second
summand square-zero. Glue the split extensions on the
two standard affine opens by
\[
                (h,w)\longmapsto(h(1+a w),w)
\]
where \(a\) is a section of the second summand on the
overlap. Such gluings are classified by
\(H^1(Y,\mathcal O_Y(-2))\). Indeed every automorphism
there or on either chart has this form by the
character calculation, and composition adds the
coefficients. In the frame on the first chart the quotient
is
\[
     \mathbf Q[t,t^{-1}]
        \big/\bigl(\mathbf Q[t]+t^{-2}\mathbf Q[t^{-1}]\bigr).
\]
Thus \(t^{-1}\) gives a nonsplit extension whose image
in the fppf sheaf is zero. In the opposite extension
problem of Proposition~\ref{ib:split-dual} this same
class occurs in \(H^1(T,\mathcal O_T)\).
\end{example}

\subsection{The square and cube in a primitive line}

The affine case of Proposition~\ref{ib:primitive-sheaf}
can detect seminormality. We give a conductor proof
of the calculation by Ribeiro and Rosengarten
\cite[Lemma~6.5 and Remark~6.6]{ib:ribeiro-rosengarten}.
It identifies the polynomial module of Schanuel
\cite[Appendix~1]{ib:coquand} with the gluing
used below and gives its multiplication without
a computation of generators in two variables.

\begin{proposition}\label{ib:primitive-conductor}
Over a reduced ring \(R\) the group of primitive
lines on \(\mathbb G_a\) is zero if and only if
\(R\) is seminormal. In particular for an affine
\(\mathbf Q\)-scheme \(T\),
\(\underline{\Ext}^1(\mathbb G_a,\mathbb G_m)(T)=0\)
if and only if \(T_{\mathrm{red}}\) is seminormal.
\end{proposition}

\begin{proof}
Over a seminormal ring every line on the affine line
is pulled back from the base, by Traverso--Swan
\cite[I.3.11]{ib:kbook}. For the matrix argument see
Lemma~\ref{ib:polynomial-line} and for the passage
to arbitrary rings the last part of the proof of
Theorem~\ref{ib:affine-fpqc}. A primitive line is
trivial along zero, hence trivial.

Otherwise take \(b,c\in R\) with \(b^3=c^2\) but no
common square and cube root in \(R\). In the product of
the residue fields the root \(s\) exists. It is \(c/b\)
where \(b\ne0\) and zero elsewhere. Since \(R\) is
reduced it embeds in this product. Set
\[
   B=R[s],\qquad I=\{r\in R:rs\in R\}.
\]
Then \(I\) is also an ideal of \(B\), as \(s^2=b\).
We have \(s^2\in I\) since \(s^3=c\). The square
\(R=B\times_{B/I}R/I\) therefore gives a line on
\(\Spec R[w]\) by gluing trivial lines with coordinate
relation
\[
             u=(1+s w)h\qquad\text{over }(B/I)[w].
\]
Here and below we use patching of finite projective
modules \cite[I.3.10--12]{ib:kbook}. The unit on the
overlap is a character in \(w\), since \(s^2=0\)
there. Consequently the multiplications on the two
trivial lines agree on the overlap and give a primitive
line. In fact they give an extension, since all the
group identities can be checked on the two pieces
by the same fibre product, with any number of variables.

The module embeds by the first coordinate in \(B[w]\)
because \(R/I\to B/I\) is injective. Its image is
\[
                 M=(1+s w,s^2w^2)_{R[w]} .
\]
Indeed the two indicated polynomials satisfy the gluing
condition. Every allowed \(u\) is a multiple of \(1+s w\)
by a polynomial over \(R\), up to a term in \(I[w]\).
For \(i\in I\) use
\(i=(1+s w)i(1-s w)+s^2w^2 i\), with
\(i(1-s w)\in R[w]\). This accounts for the whole
error term.

If the line were trivial, one could take \(u,h\) to
be units, normalized at zero. Since \(B\) is reduced,
\(u=1\). Hence \(h=1-s w\) modulo \(I\), forcing
\(s\bmod I\) to lie in \(R/I\). This would give
\(s\in R\). The last assertion follows by applying
Proposition~\ref{ib:primitive-sheaf}.
\end{proof}

The affineness condition in the converse has content.
Take the example of Weibel given in
\cite[Remark~6.7]{ib:ribeiro-rosengarten}. Over
\(\mathbf P^1_k\) let \(L=\mathcal O(-1)\), and let
\(Y\) be the relative spectrum of
\(\mathcal O\oplus\bigoplus_{j\ge2}L^{\otimes j}\)
inside the symmetric algebra. On each standard chart
the ring is \(R[s^2,s^3]\) with \(R\) a polynomial ring
in one variable over \(k\). Hence \(Y\) is reduced and
fails the square and cube test. Yet a line on
\(\mathbb A^1_Y\) trivialized at zero is trivial.
Indeed in the conductor square the two rings upstairs
are \(R[s,w]\) and \(R[w]\), both factorial. Choose
frames extending the given ones at zero. The gluing
unit on \(R[s,w]/s^2\) is uniquely \(1+s f(w)\) with
\(f\in wR[w]\), since units on the two pieces are
constant in \(w\). The same holds on the intersection.
Changing the local generator \(s\) of \(L\) shows
that the coefficients of \(s f(w)\) are global
sections of \(L\). They all vanish. The resulting
trivializations agree because their ratio is a
normalized polynomial unit over a reduced ring.
Thus all primitive classes vanish although on either
chart there are nonzero ones.

\subsection{Restriction to the first Frobenius kernel}

On a change of base the two generators of \(M\) remain
generators. The embedding in \(B[w]\) need not remain
an embedding. This distinction makes it possible to test
the underlying line without a flatness hypothesis
(Example~\ref{ib:affine-cusp}). To test the group law
one can instead form a frame on \(\alpha_p\) \emph{before}
changing the base. We follow the comparison
\cite{ib:cusp-comparison} with the pairing in
Example~\ref{ib:alpha-p-pairing} and the cocycles of
Sekiguchi and Suwa \cite[\S\S2.1--2.5]{ib:sek-suwa-I}.

\begin{proposition}\label{ib:conductor-kernel}
Let \(R\) be reduced of characteristic \(p>0\). Use
\(s,B,I,M\) of Proposition~\ref{ib:primitive-conductor}
and let \(E\) be the extension defined by the frames of \(M\).
For every \(R\)-algebra \(D\) the following are equivalent.
\begin{enumerate}
\item \(E_D\) splits as a group extension.
\item Its restriction to \(\alpha_{p,D}\) splits.
\item Some \(c\in D\) satisfies \(c^p=s^p\), where
\(s^p\in R\) is mapped to \(D\).
\end{enumerate}
In fact the splittings in the second assertion are
parametrized by these roots, and every such splitting
extends to \(\mathbb G_{a,D}\).
\end{proposition}

\begin{proof}
Over \(R\), on \(w^p=0\) the pair
\(e(w)=(E_p(sw),1)\) gives a frame. Its entries are
units, and \(s^2=0\) on the overlap. In
\(\mathbf F_p[X,Y]/(X^p,Y^p)\) put
\[
       C(X,Y)=\sum_{i=1}^{p-1}
               \frac{X^iY^{p-i}}{i!(p-i)!}.
\]
Then \(C^2=0\) and for any \(z\)
\begin{equation}\label{ib:trunc-defect}
   E_p(zX)E_p(zY)=E_p(z(X+Y))(1+z^p C).
\end{equation}
This is the binomial theorem in degrees below \(p\).
For \(i,j<p\), \(i+j\ge p\), compare the coefficients
of \(z^{i+j}X^iY^j\) after multiplication by \(i!j!\).
On the right the sum is
\(\sum_k\binom ik\binom j{p-k}=\binom{i+j}p=1\)
in the field, by extracting degree \(p\) from
\((1+T^p)(1+T)^{i+j-p}\).

Since \(s^p\in I\), the two coordinates now give over \(R\)
\[
       e(X)e(Y)=(1+s^p C)e(X+Y).
\]
Here tensoring the conductor square with the free
\(R\)-module \(R[X,Y]/(X^p,Y^p)\) preserves the
fibre product. Pull back this \emph{equality} and the
frame to \(D\). A splitting there on \(\alpha_p\)
has the form \(g(w)e(w)\) with \(g_0=1\) and
\[
       g(X+Y)=g(X)g(Y)(1+s^p C).
\]
In degrees \(1\le i<p\) the coefficient of
\(X^{i-1}Y\) gives \(i g_i=g_{i-1}g_1\).
Thus \(g(w)=E_p(-cw)\) with \(c=-g_1\).
By \eqref{ib:trunc-defect} the remaining condition is
\((s^p-c^p)C=0\), equivalent to \(s^p=c^p\) since
\(C\) has a unit coefficient.

For the converse work over the free algebra
\(U=R[c]/(c^p-s^p)\). The conductor square remains
cartesian here. Put \(U'=U\otimes_R B\),
\(U_0=U/IU\) and write \(\bar c\) for the residue
of \(c\) in \(U_0\). Take
\[
      h=E_p(-\bar c w),\qquad u_0=E_p((s-c)w),\qquad
      a=\frac{(s-c)(-c)^{p-1}}{(p-1)!}\in U'.
\]
Since \(\bar c^p=(s-c)^p=a^p=0\) in the respective
rings, \(h\) and \(u=u_0 E_p(a w^p)\) are characters
by Proposition~\ref{ib:character-digits}. On the overlap
\(U\otimes_R(B/I)\) expansion with \(s^2=0\) gives
\[
       (1+s w)h-u_0
          =s(-\bar c)^{p-1}w^p/(p-1)!=a w^p .
\]
There \(a^2=a(s-\bar c)=0\), so \(u=u_0+a w^p\).
The two characters therefore give a splitting.
On \(w^p=0\) we have
\(E_p((s-c)w)=E_p(sw)E_p(-cw)\), so this splitting
extends the one prescribed. Pull back by \(U\to D\)
for any chosen root. The other lifts differ by
characters trivial on \(\alpha_p\), precisely the
products of Proposition~\ref{ib:character-digits}
starting with \(r=1\).
\end{proof}

\paragraph{Which Witt coordinate has been tested?}
Suppose now that the line over \(D[w]\) is trivial.
Only here do we know that \(E_D\) has a section as
schemes. For extensions with such a section,
Sekiguchi and Suwa \cite[\S1.1 and Theorem~2.5.1,
pp.~568--574]{ib:sek-suwa-I} identify the group
of classes with
\[
      \widehat W(D)/F\widehat W(D),
\]
where the Witt vectors have nilpotent entries of
finite support and \(F\) raises each entry to the
\(p\)-th power. Their Corollary~3.5 adjoins roots of
these entries over a local ring with factorial reduction.
That hypothesis ensures the section and would exclude
the local ring of the cusp. For the groupoid, including
automorphisms, see Bhatt, Mathew and Vologodsky
\cite[Corollary~3.10]{ib:sheared-witt} with \(n=1\).
They split the pullback along \(W\to W_1\) and use
the duality between Verschiebung and Frobenius.

Use the convention \(e(X)e(Y)=G(X,Y)e(X+Y)\).
For a Witt representative \(\mathbf a\), the cocycle
of \cite[\S\S2.2 and 2.5]{ib:sek-suwa-I} restricts
to \(1+a_0 C\). Indeed, only the zeroth factor of the
product can contribute. In its integral series the
first term after the constant is
\[
             a_0\,\frac{X^p+Y^p-(X+Y)^p}{p}.
\]
Divide before reduction and use \((p-1)!=-1\)
modulo \(p\). Further terms have degree at least
\(2p\), beyond \(2p-2\). The coefficient comparison
in the proof, applied to the ratio of two defects,
shows that \(1+xC\) and \(1+yC\) differ by a
coboundary exactly when \(x-y\in D^p\).
Thus for the line with multiplication above,
\[
                 a_0\equiv s^p\pmod{D^p}
                    \quad\text{in }D/D^p .
\]
The right hand side is an additive class. It decides
splitting for this family by the explicit lift over \(U\).

In general the higher coordinates matter. Over
\(D=\mathbf F_p[\eta]/(\eta^2)\), the vector
\((0,\eta,0,\ldots)\) is nonzero and \(F\) kills
\(\widehat W(D)\). Its extension splits on \(\alpha_p\)
and remains nonsplit on \(\mathbb G_a\). Equivalently,
pull back the class of \((\eta,0,\ldots)\) along
Frobenius on the additive group, which acts by
Verschiebung on classes
\cite[Remark~3.7 and Example~3.9]{ib:sek-suwa-I}.

\subsection{The same line in two characteristics}

On \(A=k[v^2,v^3]\), with \(k\) a field, consider
the conductor square
\[
\begin{array}{ccc}
  A & \longrightarrow & k[v]\\
  \downarrow && \downarrow\\
  k & \longrightarrow & k[v]/v^2 .
\end{array}
\]
Along its bottom right corner \(1+vw\) is a character
of \(\mathbb G_a\), since \(v^2=0\) there. Glue
the trivial lines on the two pieces by this unit,
with coordinates related by \(u=(1+vw)h\).
This gives a line on \(\Spec A[w]\), by patching
finite projectives \cite[I.3.10--12]{ib:kbook}.
The multiplication isomorphisms for the two trivial
lines agree on the overlap by the character identity.
They too patch, with their unit, symmetry and
associativity identities, by the same construction
over polynomial rings in two and three variables.
The frame bundle gives a commutative extension \(E\)
of \(\mathbb G_a\) by \(\mathbb G_m\).

This is the cusp used in characteristic zero by
Arinkin and Mundinger
\cite[Example~4.3.1]{ib:arinkin-mundinger}, adapting
Gabber's example on two branches
\cite[Remark~2.2.16]{ib:ros-tate}. For the underlying
line see Example~\ref{ib:affine-cusp}. We compare
the two trivialization problems on the very same cover.

\begin{proposition}\label{ib:cusp-character-test}
Let \(D\) be any \(A\)-algebra.
\begin{enumerate}
\item In characteristic zero \(E_D\) splits precisely
when some element of \(D_{\mathrm{red}}\) has square
\(v^2\) and cube \(v^3\). The class of \(E\) survives
fppf sheafification.
\item In characteristic \(p>0\), \(E_D\) splits precisely
when \(c^p=v^p\) for some \(c\in D\). A finite free
cover of rank \(p\) splits \(E\), and every finite
locally free cover splitting it has rank divisible by
\(p\).
\end{enumerate}
In the second case there is a finite free cover of rank
\(p^2\) on which the line is trivial but the extension
does not split.
\end{proposition}

\begin{proof}
The first assertion follows from
Proposition~\ref{ib:primitive-additive} and the line
calculation in Example~\ref{ib:affine-cusp}. Recall
why fppf localization fails. After completion at the
cusp an fppf cover admits a finite free refinement.
Triviality on it would kill a positive power of the
line by taking determinants. But the gluing unit of
the \(n\)-th power is \(1+n v w\), and polynomial units
on both reduced pieces are constant in \(w\).
The same argument before completion gives exact order
\(p\) for the line in characteristic \(p\). For a finite
locally free cover of rank \(n\), the determinant of
the direct image of the structure sheaf occurs on
both sides of the projection formula and cancels.
Thus \(p\mid n\) is necessary.

Suppose now that \(k\) has characteristic \(p\).
Proposition~\ref{ib:conductor-kernel} applies with
\(s=v\). In the flat case we can also read the
root directly from a splitting on the two pieces.
Indeed for \(D\) flat over \(A\) write
\[
  C=D\otimes_A k[v],\qquad D_0=D/(v^2,v^3)D,
  \qquad D=C\times_{D_0[v]/v^2}D_0 .
\]
The square remains cartesian by flatness. A splitting
amounts to polynomial characters \(u,h\) over
\(C,D_0\) with \(u=(1+vw)h\) on the overlap.
Their linear coefficients \(u_1,h_1\) have zero
\(p\)-th power by Proposition~\ref{ib:character-digits}.
The pair \((v-u_1,-h_1)\) agrees on the overlap
and so defines \(c\in D\) satisfying \(c^p=v^p\).

Conversely take such a \(c\), and let \(\bar c\)
denote its image in \(D_0\). We have
\((v-c)^p=0\) in \(C\) and \(\bar c^p=0\) in \(D_0\).
The natural first choices are
\[
       u_0=E_p((v-c)w),\qquad h=E_p(-\bar c w).
\]
Expanding modulo \(v^2\) gives
\[
        (1+vw)h-u_0
         =\frac{v(-\bar c)^{p-1}}{(p-1)!}w^p .
\]
This is precisely the degree at which a second
parameter can enter. Put
\[
       a=\frac{(v-c)(-c)^{p-1}}{(p-1)!}\in C,
       \qquad u=u_0 E_p(a w^p).
\]
As \(a^p=0\), this is a character. On the overlap
\(a=v(-\bar c)^{p-1}/(p-1)!\), whence \(a^2=0\)
and \(a(v-\bar c)=0\). The extra factor adds exactly
the missing term, proving the assertion also for \(p=2\).
In particular \(A[c]/(c^p-v^p)\) is a splitting
algebra of rank \(p\).

Finally take \(D=A[z]/(z^{p^2}-v^{p^2})\).
After adjoining \(v\) the difference \(z-v\) is
nilpotent, so \(z\) gives the square and cube on
the reduction as in Example~\ref{ib:affine-cusp}.
But no element of \(D\) has \(p\)-th power \(v^p\).
Indeed the constant coefficient in the free basis
\(1,z,\ldots,z^{p^2-1}\) of the \(p\)-th power of
\(\sum b_i z^i\) is
\[
        \sum_{j=0}^{p-1} b_{pj}^{\,p} v^{jp^2}.
\]
This polynomial in \(v\) has zero coefficient at
\(v^p\), since the first possible positive exponent in an
element of \(A\) is two. This proves the
last distinction.
\end{proof}

Even a closed subscheme of the cusp can distinguish
the two conditions. Take
\[
        D=k[v^2,v^3]/(v^{p+1},v^{p+2})
               \quad(\operatorname{char} k=p).
\]
Its reduction is \(k\), so the line is trivial.
The basis over \(k\) is \(1,v^2,\ldots,v^p\).
Every \(p\)-th power is constant and \(v^p\ne0\).
Thus the extension remains nonsplit even on
\(\alpha_p\). At \(p=2\) this gives precisely the
defect \(1+\eta XY\) on the dual numbers, with
\(\eta=v^2\), as opposed to the higher Witt
coordinate considered above.

Rosengarten \cite[Proposition~2.2.14]{ib:ros-tate}
proves fppf local splitting over every
\(\mathbf F_p\)-scheme by adjoining \(p\)-th roots,
passing to a ring with surjective Frobenius, then
descending the splitting to a finite stage. Here
one can specify which root suffices and why a root
of higher order alone need not suffice.

The same test works for the square and cube of
Proposition~\ref{ib:primitive-conductor}. In the notation
of its proof, assume \(R\) has characteristic \(p>0\).
By Proposition~\ref{ib:conductor-kernel}, for any
\(R\)-algebra \(D\) the extension defined by \(M\)
splits precisely when some \(d\in D\) satisfies
\(d^p=s^p\). To recover the direct argument when \(D\)
is flat, replace \(C,D_0\) in the proof by \(D\otimes_R B,D/ID\) and the overlap by
\(D\otimes_R(B/I)\), with \(B/I\) taken before
tensoring. The two linear coefficients still produce
the pair \((s-u_1,-h_1)\), since \(s^p\in I\).
The correction in degree \(p\) works with
\(a=(s-d)(-d)^{p-1}/(p-1)!\), since \(s^2=0\)
on the overlap and \(d^p=s^p\). In particular
\(R[z]/(z^{p^2}-s^{p^2})\) trivializes the line by
the units \(1+(s-z)w(1+s w)\) and \(1-\bar z w\).
They are units since \(s-z\) and \(\bar z\) are
nilpotent on the respective pieces. A splitting
would give, on comparing constant coefficients
in the basis in \(z\),
\[
             s^p=\left(\sum_{j=0}^{p-1}
                           b_{pj}s^{jp}\right)^p,\qquad
                  b_{pj}\in R .
\]
The right hand side is the \(p\)-th power of an element
of \(R\). Since \(B\) is reduced this would give
\(s\in R\).

In characteristic zero the dual sequence
\[
  0\longrightarrow\mathbb G_a^D\longrightarrow E^D
   \longrightarrow\mathbf Z_A
\]
is not surjective at the right even fppf locally over
the cusp. A lift of \(1\) would retract the central
inclusion and split the extension. In particular
the fppf sheaf in Corollary~\ref{ib:char-fpqc} is
nonzero over every nonempty \(\mathbf Q\)-scheme,
by using the cusp over a residue field. It cannot
be an algebraic space since then its identity would
factor through zero. This supplies an affine example
of the need for the extension term on scan~16.
For an abelian scheme the term already accounts for
the dual abelian scheme, as used in the proof of
Theorem~\ref{ib:good-semi}.

\section{Extensions by an \'etale group}
\label{ib:extensions-etale}

After the reference to Serre on scan~169, Grothendieck
applies his criterion to an \'etale coefficient group.
He then notes that the result should hold independently
of the criterion. In the base change formula the two
subscripts on the right refer to the pullbacks of the
two groups on the left. We therefore use
\(\gamma_0=\gamma\times_S S_0\) in the second place,
where the sheet repeats \(G\times_S S_0\)
\cite[Book~I, cote~43, scan~169]{ib:archive-en}.

Let \(G\) be a commutative \(S\)-group scheme and
\(\gamma\) an \'etale commutative \(S\)-group scheme.
If \(G\) has geometrically connected fibres, every map
\(G^r\to\gamma\) over \(S\) agrees with its value at
the identity pulled back from \(S\). Indeed the
geometric fibres of \(G^r\) are connected, and those
of \(\gamma\) are discrete. The equalizer is open since
the diagonal of \(\gamma\) is open. It contains every
geometric point and is therefore the whole source,
even on a nonreduced base. The same proof uses only
unramifiedness of the target, as in the example on
scan~167.
In particular the hypotheses of
Proposition~\ref{ib:primitive-rigid} persist after
every base change.

\begin{proposition}\label{ib:ext-invariance}
For any universal homeomorphism \(S_0\to S\), pullback
induces an equivalence on the groupoids of extensions
of \(G\) by \(\gamma\), fixing the two ends. This holds
for fppf sheaves and also for extensions represented by
group schemes with an fppf torsor as projection.
No connectedness hypothesis on \(G\) is necessary.
\end{proposition}

\begin{proof}
Use invariance of the small \'etale site
\cite[IX, 4.10 and its footnote]{ib:sga1},
\cite[Tag 04DY]{picard:Stacks}. The theorem in SGA~1
treats finite, surjective radicial maps of finite
presentation. The footnote points out the extension
to integral, surjective radicial maps. Recall the
mechanism. The diagonal and the triple diagonal of
\(S_0\) over \(S\) are surjective closed immersions.
Thus an \'etale scheme on \(S_0\) has a unique descent
datum inducing the identity along the diagonal, by
invariance under thickening. For effectivity one works
first with affines by descent of quasi-compact separated
\'etale morphisms along integral surjections, then glues
using full faithfulness. The equivalence preserves
covering families. We use it over every \(G^r\), including
\(G^0=S\), since their base changes are again universal
homeomorphisms.

For a represented extension the torsor \(P\to G\) is
\'etale, as can be checked fppf locally where it is
\(\gamma_G\). Transport this \'etale scheme and its
action over \(G\). The torsor identities and surjectivity
are preserved. The multiplication is a map of \'etale
schemes over \(G^2\)
\[
                 p_1^*P\times_{G^2}p_2^*P
                     \longrightarrow m^*P .
\]
The unit is a section over \(S\) and inversion is
a map \(P\to[-1]^*P\) over \(G\). Transport all
these maps. Every identity between them can be tested
after pullback by faithfulness over \(S,G,G^2,G^3\).
For instance associativity compares maps into the
pullback by the sum of three arguments. The kernel
identification and the compatibility with the given
action are preserved in exactly the same way, as are
maps of the extensions. This proves the equivalence
in the represented case.

For fppf sheaves the same proof uses torsors on the
small \'etale sites of the \(G^r\). To see this directly, an
fppf torsor is an algebraic space since it becomes
a scheme on a trivializing cover
\cite[Tag 04SK]{picard:Stacks}. It is \'etale and
surjective, as one checks on that cover. Thus an
\'etale atlas supplies \'etale local sections. In
the other direction the transition functions of
a torsor on the small site glue an fppf torsor.
Isomorphisms are translations on such covers, so the
groupoids agree. For the more general result on
smooth coefficients see
\cite[Corollary~2.10]{ib:ribeiro-rosengarten}. Equivariant multiplication
amounts to an isomorphism of contracted products,
and every compatibility can again be read on those
sites. This proves the assertion.
\end{proof}

For connected geometric fibres one may instead apply
invariance just to \(H^1(G,\gamma)\) and the two
conditions defining primitive classes, as in
\cite[cote~43, calculation~656]{ib:second-picard}.
The automorphism calculation explains why scan~170
then gives descent for \emph{classes}. For example
with \(G=\gamma=(\mathbf Z/p)_S\) the split extension
has automorphisms adding a homomorphism of the two ends.
The equivalence of Proposition~\ref{ib:ext-invariance}
still holds in that case.

\begin{example}\label{ib:ext-radicial}
For the finite flat group \(\alpha_p\) one can see the
failure on extensions themselves. Over \(k=\mathbf F_p(a)\)
with \(a\) transcendental, take the subgroup of the
additive plane
\[
                      u^p=a x^p .
\]
Projection to \(x\) is finite free of rank \(p\),
with kernel \(\alpha_p\). Even a section as schemes
would give a \(p\)-th root of \(a\) at \(x=1\).
Over \(k(a^{1/p})\) the section \(u=a^{1/p}x\) is
a group section. Thus a universal homeomorphism of
the \emph{base} kills a nonzero extension class.
This distinguishes a change of base from pulling a
torsor over \(G\) back by Frobenius on \(G\) itself.
\end{example}

\subsection{The Artin--Schreier calculation on an arbitrary base}

Which part of an Artin--Schreier covering of the
line comes from an extension? On scan~170 Grothendieck
writes a direct limit under Frobenius, refers to his
lecture in the Chevalley seminar and concludes with
representability on perfect schemes. His parenthesis
mentions noetherian hypotheses. The word before the
qualification is uncertain. We give the conventions
under which the formula holds without such hypotheses
\cite[Book~I, cote~43, scan~170]{ib:archive-en}.

In the lecture, the line is the quotient by a group
of order \(p\). Grothendieck chooses an Artin--Schreier
equation \(u^p-u=f(x)\) of least degree in \(x\)
\cite[Lemma~3, pp.~7-08--7-09]{ib:groth-cartans}.
He can lower a leading degree divisible by \(p\)
by extracting a root of its coefficient. If the
remaining degree \(d\) exceeds one, the coefficient
of \(x^{d-1}y\) in
\[
             \Delta f=f(x+y)-f(x)-f(y)
\]
is nonzero. Thus \(\Delta f\) has degree \(d\) prime
to \(p\), whereas primitivity requires it to be \(g^p-g\).
This gives the linear equation. For the classification
over an algebraically closed field, Serre identifies
the middle group of a nonsplit extension with
\(\mathbb G_a\) and computes the resulting separable
polynomial of degree \(p\)
\cite[\S8.3, Proposition~3, pp.~52--53]{ib:serre-proalg}.

B\'egueri \cite[Proposition~1.1.1(a), pp.~15--17]{ib:begueri}
already obtains an additive polynomial over an
arbitrary affine base. In her proof the coproduct
of \(u\) differs from the sum by \(Q(x,y)\) with
\(Q^p-Q=\Delta f\). One wants \(Q=\Delta h\)
in order to change \(u\) to \(u-h\).
We supply this step by following the mixed term of
Grothendieck through the powers of Frobenius. The
calculation on additive polynomials alone is given
in \cite[\S8, pp.~70--71, 73]{ib:enonces-four}.
For the perfect-field argument and its coefficient
test see also \cite[C9]{ib:sa19-check} and
\cite[cote~43, calculation~657]{ib:second-picard}.

\begin{theorem}\label{ib:as-perfection}
Let \(S\) be any \(\mathbf F_p\)-scheme and put
\[
       \mathcal O_S^{p^{-\infty}}=
         \varinjlim\bigl(\mathcal O_S\xrightarrow{F}
                 \mathcal O_S\xrightarrow{F}\cdots\bigr),
          \qquad F(a)=a^p,
\]
as a direct limit of sheaves on the Zariski space of \(S\).
There are natural isomorphisms
\[
  \underline{\Ext}^1(\mathbb G_a,\mathbf Z/p)(S)
    \ \simeq\ \Ext^1_S(\mathbb G_a,\mathbf Z/p)
    \ \simeq\ \Gamma(S,\mathcal O_S^{p^{-\infty}}).
\]
On \(S=\Spec R\) the section \([a]_i\) given by
\(a\in R\) at stage \(i\) corresponds to
\begin{equation}\label{ib:as-class}
             u^p-u=a x^{p^i},
\end{equation}
with addition in both coordinates, projection to
\(x\), and kernel embedded by \(n\mapsto(0,n)\)
in the coordinates \((x,u)\). All the extensions
are represented by schemes.
\end{theorem}

\begin{proof}
By Proposition~\ref{ib:primitive-rigid}, actual
extension classes form a sheaf and are precisely
the primitive torsors. The projection of any such
extension is finite \'etale of rank \(p\), by descent
from the constant torsor. On an affine the displayed
limit of sheaves has sections \(R^{\mathrm{perf}}=
\varinjlim_F R\). Indeed on principal opens take the
same limit of the localizations. It satisfies the sheaf
condition on this basis since a finite subcover
suffices and filtered direct limits commute with
finite products and equalizers.

Write \(F\) also for the \(p\)-th power map on
polynomial rings. The Artin--Schreier sequence
\cite[Tags 0A3J and 0A3K]{picard:Stacks} gives
\[
 H^1(\mathbb A^r_R,\mathbf Z/p)
       = R[x_1,\ldots,x_r]/(F-1)R[x_1,\ldots,x_r]
\]
as additive groups. Indeed \(u^p-u=f\) gives a finite
\'etale cover, and \(H^1\) of the additive group
vanishes on an affine by faithfully flat descent
for modules. Evaluation at the origin splits off
the constant summand. We may work with polynomials
with zero constant coefficient.

Write every nonzero exponent vector uniquely as
\(p^i\nu\), where at least one entry of \(\nu\) is
prime to \(p\). On the direct summand for a fixed
\(\nu\) the quotient is
\begin{equation}\label{ib:as-summand}
 \frac{\bigoplus_{i\ge0}R x^{p^i\nu}}
 {(F-1)\bigl(\bigoplus_{i\ge0}R x^{p^i\nu}\bigr)}
     \ \xrightarrow{\ \sim\ }\ R^{\mathrm{perf}},
       \qquad a x^{p^i\nu}\longmapsto[a]_i .
\end{equation}
In fact the relations are precisely
\([a]_i=[a^p]_{i+1}\). Move the finitely many
terms to one stage. If the resulting coefficient
is zero in the limit, some further power of Frobenius
kills it. This proves injectivity even with nilpotents.

Now let \(r=1\). For \(n>1\) prime to \(p\), project
\(\Delta f\) onto the summand of the two-variable
quotient indexed by \((n-1,1)\). A monomial contributing
to \(x^{p^i(n-1)}y^{p^i}\) must come from degree
\(p^in\). In
\((x^{p^i}+y^{p^i})^n\) its coefficient is \(n\).
The composite of \(\Delta\) with the projection is
therefore \(n\) times the \(n\)-th component of \(f\)
in \eqref{ib:as-summand}. Thus primitivity kills
every component except the first. Conversely the
entire first component has additive representatives,
so gives primitive classes. In particular
\(f=f_{\mathrm{add}}+h^p-h\) for such a class.
In B\'egueri's coordinates, normalize the point over
zero to \(u=0\) and take \(h(0)=0\). Then
\(Q-\Delta h\) is fixed by Frobenius and vanishes
at zero. It is zero since a map from the plane to
\(\mathbf Z/p\) is constant on each geometric fibre.
This also gives the change of coordinate directly.

Formula~\eqref{ib:as-class} commutes with every
homomorphism of base rings. The one-step identification
is given on the covering by \(u\mapsto u+a x^{p^i}\).
These affine descriptions agree on intersections,
as can be checked on affine opens there. They glue by
the sheaf property, giving the asserted formula.
\end{proof}

For example, on \(\mathbf F_4=\mathbf F_2[\omega]\),
\(\omega^2+\omega=1\), the class of \(\omega x^2\)
is that of \(\omega^2x\). The coordinate change uses
the inverse Frobenius on the coefficient.
Over \(K=\mathbf F_p(t)\) the class of \(t x^p\)
has no linear representative over \(K\), since that
would give a \(p\)-th root of \(t\). Even the order
of taking sections and forming the limit matters.
On \(S=\coprod_{i\ge0}\Spec K\) take \([t]_i\)
on the \(i\)-th component. These sections define
one extension, but no single stage of
\(\varinjlim_F\Gamma(S,\mathcal O_S)\) supplies them.
Indeed any bound \(m\) fails on the component \(m+1\).

\subsection{On which schemes is the functor representable?}

The last line of the note reads \emph{pr\'esch\'emas}
in the French transcription. The earlier reading
\emph{pro-sch\'emas} would put the emphasis on the
inverse system. Compare
\cite[\S8, p.~66]{ib:enonces} and
\cite[p.~73]{ib:enonces-four}. We take a perfect
scheme to mean one on which absolute Frobenius is
an isomorphism. Write \(S^{\mathrm{perf}}\) for the
inverse limit of \(S\) under absolute Frobenius.
It exists since Frobenius is affine. On an affine it
is \(\Spec R^{\mathrm{perf}}\). A map from a perfect
scheme to \(S\) lifts uniquely to this limit by
successively precomposing with inverse Frobenius.

\begin{corollary}\label{ib:as-space}
On perfect schemes over \(S\) the functor of
Theorem~\ref{ib:as-perfection} is represented by
\[
     \mathbb G_{a,\mathbf F_p}^{\mathrm{perf}}
                 \times_{\mathbf F_p} S^{\mathrm{perf}} .
\]
On all schemes over a nonempty \(S\) it is not an
algebraic space.
\end{corollary}

\begin{proof}
On a perfect test \(T\) the answer is
\(\Gamma(T,\mathcal O_T)\). Both maps, to \(S\) and
to the affine line, lift uniquely as above.
For the second assertion take a residue field \(k\)
of \(S\) and \(A=k[[z]]\). The two extensions given
by \(zx\) and \(0\) are different over \(A\), since
\(z\) survives all powers of Frobenius. They agree
over every \(A/(z^n)\). If the functor were an
algebraic space, the equalizer of these two maps
from \(\Spec A\) would be a scheme, by representability
of the diagonal. It would contain a compatible
family of points over all \(A/(z^n)\). They factor
through one affine open about their common closed
point. Taking the limit of the corresponding ring
maps produces a point over \(A\) in the equalizer,
a contradiction.
\end{proof}

One can also perfect the group in the first
argument over a perfect base. The maps on all its
powers to the corresponding ordinary affine spaces
are universal homeomorphisms. Transport the \'etale
torsor and the law as in
Proposition~\ref{ib:ext-invariance}. Thus this change
of the first argument preserves the answer. Moreover
\(\mathbf Z/p\hookrightarrow\mathbf Q_p/\mathbf Z_p\)
induces an isomorphism on these extension groups.
Indeed the Hom group to the latter constant group is
zero by connectedness and multiplication by \(p\)
on the extension group is zero by functoriality
in the first variable. Apply the exact sequence of
multiplication by \(p\) on the coefficient group.
The same reasoning works for the direct limit over
finite cyclic kernels, using
\(0\to\mathbf Z/p\to\mathbf Z/p^n\to
\mathbf Z/p^{n-1}\to0\) and injectivity on extensions
under inclusion of the last group in \(\mathbf Z/p^n\).

This is the length-one case of the Serre duality
for unipotent groups in
\cite[pp.~15--18, Propositions~1.1.1 and~1.1.3]{ib:begueri}.
The family \(u^p-u=ax\) is additive in either
argument separately, with the respective sums in the
\(u\)-coordinate. It is the pullback of the
Artin--Schreier cover by multiplication, the
biextension of \cite[Theorem~1.4.2, p.~1221]{ib:saibi}
for Witt vectors of length one. In comparing with
the derived calculation of Artin and Milne
\cite[\S\S3--4, (4.1)--(4.2)]{ib:artin-milne},
keep their site and coefficients. They use Breen's
vanishing on the perfect site, with \'etale covers
and sheaves of \(\mathbf F_p\)-modules. Their
Artin--Schreier differential is \(1-F\), which changes
the sign of the class if one keeps the same right hand
side and inclusion of the kernel. The
preceding computation uses extensions of abelian
fppf sheaves and needs no higher vanishing result.

Finally the distinction between the two functors
\(R\mapsto R^{\mathrm{perf}}\) and
\(R\mapsto\varprojlim_F R\) can be read in the
cohomology used for
Proposition~\ref{ib:primitive-sheaf}. By Bhatt's
calculation \cite[Remark~2.2.18]{ib:bhatt-gauges}
there is an exact sequence of fppf sheaves in
characteristic \(p\)
\[
 0\longrightarrow\widehat{\mathbb G}_a
  \longrightarrow\mathbb G_a
  \longrightarrow \underline{\Ext}^1(\mathbb G_a,\mathbf Z/p)
  \longrightarrow0 .
\]
Indeed \(a\) goes to the extension with right hand
side \(ax\). Its kernel consists of nilpotents, and
\([a]_i\) comes from an ordinary coefficient after
adjoining a \(p^i\)-th root, a finite free cover.
On an affine the cokernel on sections is thus
\(H^1_{\mathrm{fppf}}(R,\widehat{\mathbb G}_a)\).
For \(K\) above it contains the nonzero class of
\(t^{1/p}\) modulo \(K\). The inverse limit, on
the other hand, records a coefficient already
equipped with all its compatible roots.

\section{Can one recover the Hodge line?}
\label{ib:filtration}

The row of \(\mu_p\) in the table of geometric
extensions \cite[Book~I, cote~43, scan~164]{ib:archive-en} has a zero
under \(\mathbf Z/p\), and the reverse entry is also
zero. Indeed over an algebraically closed field of
characteristic \(p\), an extension of \(\mathbf Z/p\)
by \(\mu_p\) splits. The fibre over \(1\) is a
\(\mu_p\)-torsor, represented by a finite flat scheme
by descent. It has a rational point. Its \(p\)-fold sum
is the identity since \(\mu_p\) has just one rational
point. In the reverse order the middle group
is again finite flat by descent. It is an \'etale
\(\mathbf Z/p\)-torsor over \(\mu_p\). Its section through
the identity exists uniquely since \(\mu_p\) is a
strictly local Artin scheme. The section preserves addition
since the difference of the two maps from
\(\mu_p\times\mu_p\) takes values in a constant group,
has connected source and is zero at the identity.

Even for a split ordinary group there is a further
question. If one knows its two operators on crystalline
cohomology, how does one recognize the subspace of
invariant differentials? We shall see why the question
depends on the base, and why replacing equality by
isomorphism does not in general cure the ambiguity.

On cote~93 the Hodge sequence comes first, the theorem
on lifting a group next, and only then the question
whether one has to specify a filtration in characteristic
\(p\) \cite[scans~41--44]{ib:montpellier93}. Compare
the Montr\'eal course \cite[V, \S\S2--3, pp.~110--114]{ib:gbt}
and the \href{https://matematicas.unex.es/~navarro/res/cristaux-eng.pdf\#page=48}%
{English translation by Eric Peterson}
\cite[5.2.1--5.3.2, pp.~48--49]{ib:gbt-peterson}.
We start with the question about characteristic \(p\),
so as to know what must be given when we lift.

\subsection{The two operators on a thickening}

Let \(X\) be an \(\mathbf F_p\)-scheme. We use the big
crystalline site over \(\mathbf Z_p\) with its canonical
divided powers on \(p\), as in
\cite[\S3, pp.~8--10]{ib:lau-div}. A test consists of an
\(X\)-scheme \(U\) and a divided-power thickening
\(U\hookrightarrow T\), with \(p\) locally nilpotent on
\(T\) and compatible divided powers. We use fppf coverings
of \(T\). A finite locally free crystal \(M\) gives a
vector bundle on each \(T\) and compatible identifications
of its pullbacks under maps of tests. Write \(M_X\) for
its value on the identity thickening and \(M^{(p)}\)
for pullback of the crystal by absolute Frobenius of \(X\).
The operators of a Dieudonn\'e crystal are linear maps
\[
  M^{(p)}\xrightarrow{F} M\xrightarrow{V}M^{(p)},
  \qquad FV=p\,1_M,\quad VF=p\,1_{M^{(p)}} .
\]
Our convention is contravariant. For a Barsotti--Tate
group \(G\), i.e.\ a \(p\)-divisible group, take
\(M=\mathbb D^*(G)\), with \(F,V\) induced by relative
Frobenius and Verschiebung. Its Hodge sequence is
\begin{equation}\label{ib:bt-hodge}
 0\longrightarrow\omega_G\longrightarrow M_X
 \longrightarrow\operatorname{Lie}(G^D)\longrightarrow0 .
\end{equation}
Here \(G^D\) is the Cartier dual and
\(\omega_G=(\operatorname{Lie}G)^\vee\). We follow the
star on the last term of the display on scan~41. The
prose there gives the dual's tangent module an unstarred
subscript \cite[C12--C13]{ib:93-early}.
For the sequence and the identification for
\(G=A[p^\infty]\) with the degree-one de Rham sequence
of an abelian scheme \(A\), see
\cite[3.3.5--3.3.7, pp.~143--145]{ib:bbm}. In the
latter comparison the quotient sheaf \(A/G\) has
invertible multiplication by \(p\). Hence its Ext sheaves
with coefficients killed by a power of \(p\) vanish,
as multiplication by that power acts both invertibly
and by zero. This permits the passage from \(A\) to \(G\)
locally at each coefficient level.

Now restrict the tests to \(T\) of characteristic \(p\).
For \(z\) in the defining ideal, \(z^p=p!\gamma_p(z)=0\).
Thus the absolute Frobenius of \(T\) factors as
\[
          T\xrightarrow{\phi_{U/T}}U\hookrightarrow T .
\]
In affine coordinates the first arrow sends a function
on \(U\) to the \(p\)-th power of any lift. Consequently
\(M^{(p)}_{U,T}=\phi_{U/T}^*(M_X|_U)\). On these tests
the requirement on a locally direct summand \(L\subset M_X\)
in the display across scans~43--44 is
\begin{equation}\label{ib:admissible-line}
     \phi_{U/T}^*(L|_U)=\ker F=\operatorname{im}V
                    \quad\text{in }M^{(p)}_{U,T}.
\end{equation}
This is the admissibility condition of
\cite[(3.1)]{ib:lau-div}. For a group, \(L=\omega_G\)
satisfies it. Berthelot, Breen and Messing identify the
quotient by \(\operatorname{im} V\) with the pullback of
the last term in \eqref{ib:bt-hodge}, compatibly with
the projection, by applying the crystal functor to the
Frobenius and Verschiebung sequences at level one
\cite[4.3.9--4.3.10, pp.~198--200]{ib:bbm}.

\begin{lemma}\label{ib:fv-split}
For every such integral crystal the alternating sequence
of \(F,V\) on a characteristic-\(p\) test is locally split
exact. The images are locally free subcrystals on this site.
\end{lemma}

\begin{proof}
Use Lau's argument over a perfect field
\cite[Lemma~6.2]{ib:lau-smooth} and the local argument
in Book~IV \cite[Chapter~37, ``Which data survive
reduction?'']{ib:iv-bt}. At a geometric point of \(T\)
with field \(k\), the map factors through \(U\).
Over \(W_2(k)\twoheadrightarrow k\) the two modules are
free. If \(Fq=pz\), then \(p(q-Vz)=0\), hence
\(q-Vz\) is a multiple of \(p\). Reduction gives the
first kernel equality, and exchanging \(F,V\) gives the
other. The identifications of the crystal give these
equalities on the geometric fibre of our test.

Near the point, split off an invertible minor of \(F\)
of its fibre rank. In the resulting bases \(F=1\oplus D\).
The two zero composites give \(V=0\oplus E\).
The fibre calculation makes \(E\) invertible locally.
Now \(DE=0\) gives \(D=0\). The splittings give the two
subbundles, whose formation thus commutes with the
transition maps.
\end{proof}

The integral origin matters twice
\cite[C17--C19]{ib:93-early}
\cite[calculations 665--667]{ib:93-study}.
On a line in characteristic \(p\) both operators might
be zero if one required only zero composites. Even the
factorization \(xy=p\) on a free line over
\(\mathbf Z_p[x,y]/(xy-p)\) gives an exact reduction
whose images fail to be subbundles at the origin.
Indeed the annihilator of \(x\) modulo \(p\) is \((y)\)
and conversely. Both fibre maps vanish at the origin,
which the Witt-vector argument precludes for a crystal.

\subsection{Equality before and after pullback}

Grothendieck raises the possibility of needing the
filtration separately and immediately proposes to recover
it by faithfulness \cite[scans~43--44]{ib:montpellier93}.
The same step on cote~8 would identify the two summands
\(\nu,\omega\) of the evaluated module arising in
different cohomological degrees for a truncated group
killed by \(p\). Their pullbacks are respectively
\(\ker F\) and \(\operatorname{im}V\)
\cite[scan~13]{ib:montpellier8}. Here is the precise
question isolated in \cite[C20--C21 and C35]{ib:93-early}.
If the two pullbacks agree on \emph{every} such test,
must the original summands agree?

To test \(L\subset L'\), one tests the entries of
\(L\to M_X/L'\) in local bases. Over a reduced base the
identity thickening suffices, by injectivity of Frobenius
on functions. Over \(k[t]/(t^2)\) the lines with slopes
\(0,t\) already have the same ordinary Frobenius pullback.
But on
\[
       k[t]/(t^{2p})\longrightarrow k[t]/(t^2)
\]
the ideal has \(p\)-th power zero. Use the usual divided
powers below \(p\) and zero above and at \(p\).
The two slopes become \(0,t^p\), which are distinct.

More generally Lau proves full faithfulness of the
forgetful functor on reduced or locally Noetherian
local complete intersection bases
\cite[Lemma~3.2 and footnote~1]{ib:lau-div}. For the
second case, complete at a point and write
\(R=P/(f_1,\ldots,f_c)\) with \(P\) a power series ring
over a field and the \(f_i\) a regular sequence. Use
\[
       B=P/(f_1^p,\ldots,f_c^p)\twoheadrightarrow R .
\]
The ideal has divided powers with \(\gamma_p(f_i)=0\)
by flat base change from the truncated power series
variables, using regularity of the sequence. Mixed
divided powers of sums are retained. The other map
\(R\to B,\ \bar b\mapsto b^p\), is faithfully flat,
being a base change of Frobenius on the regular ring
\(P\). Thus it detects all the entries, and completion
detects their vanishing at the original point.
Compare \cite[Proposition~1.2, pp.~334--335]{ib:djm}
and the proof by Koszul relations for polynomial charts
in \cite[Chapter~5, ``When equality can be tested after
crystalline pullback'']{ib:height-IIA}.
The same argument detects whether a morphism respects
the summands, since its pullback carries kernel to kernel.

\subsection{The same kernel and nonisomorphic filtrations}

The example in Book~II.A, Chapter~5
\cite[``Two subbundles with the same crystalline pullback'']{ib:height-IIA},
also in Book~IV \cite[Chapter~37, ``A line invisible to
all the tests'']{ib:iv-bt}, shows that the identity of
the crystal need not carry one admissible line to the
other. Could a change of basis respecting the crystal
and its operators identify them? We will need to test
one entry of the change of basis on a thickening.

Work over \(k=\mathbf F_p\). In the example of Koblitz
\cite[Chapter~3, Example~3.2(4), p.~3.3]{ib:bert-og}
put
\[
 \begin{aligned}
 P&=k[x_1,y_1,x_2,y_2,x_3,y_3],&
 u_i&=x_i y_i,\qquad f=u_1+u_2+u_3,\\
 I&=(x_i^p,y_i^p,\ f\mid 1\le i\le3),&
 R&=P/I .
 \end{aligned}
\]
The obstruction to divided powers studied in
\cite[Lemma~4.1, Corollary~4.2 and Example~4.3]{ib:langer-pd}
is the element
\begin{equation}\label{ib:koblitz-coeff}
 a=\sum_{\substack{i+j+l=p\\0\le i,j,l<p}}
        \frac{u_1^i u_2^j u_3^l}{i!\,j!\,l!}\ \in R .
\end{equation}
In \cite[Propositions~3.3 and~3.6]{ib:zdan-pd} the
polynomial \(P_{f_6}\) has the extra factor \((p-1)!\).
To see \(a\ne0\), use the coefficient in the answer
of SashaP to XYC \cite{ib:sasha-koblitz}. Give the
two variables of pair \(i\) weights \(e_i,-e_i\)
in \(\mathbf Z^3\). Before imposing \(f\), the
weight-zero ring has basis the monomials in \(u_i\)
of individual exponents below \(p\). As \(f\) has weight
zero, the weight-zero ring after imposing it is exactly
\(k[u_1,u_2]/(u_1^p,u_2^p)\) with \(u_3=-u_1-u_2\).
In the polynomial
\[
      \frac{(u_1+u_2+u_3)^p-u_1^p-u_2^p-u_3^p}{p!}
\]
first expand over \(\mathbf Q\) and make the substitution.
The coefficients are \(p\)-integral by the mixed
multinomial expansion. The coefficient of \(u_1^{p-1}u_2\)
is \(-(-1)^p/(p-1)!\), which reduces to \(-1\), also at two.

On the other hand \(\phi_{U/T}^*a=0\) on every
characteristic-\(p\) test of \(\operatorname{Spec}R\).
Locally lift the variables to \(X_i,Y_i\) on \(T\).
The elements \(X_i^p,Y_i^p,\sum X_iY_i\) belong to
the divided-power ideal. Thus
\(\sum X_i^pY_i^p=0\). Apply \(\gamma_p\) to this sum.
The pure terms
\(X_i^{p^2}\gamma_p(Y_i^p)\) vanish, and the remaining
sum is exactly the pullback of \eqref{ib:koblitz-coeff}.

Take the constant rank-two integral crystal with
\[
          F=\operatorname{diag}(p,1),\qquad
          V=\operatorname{diag}(1,p)
\]
in the indicated bases for the module and its twist.
These are the matrices of the split ordinary group
\(\mu_{p^\infty}\oplus\mathbf Q_p/\mathbf Z_p\).
For the two rank-one crystals see
\cite[Lemma~4.1, p.~5]{ib:planes}. A basis over
\(\mathbf F_p\) here means a compatible choice on
the Witt thickenings of \(\mathbf F_p\). These suffice
since every test over the point factors locally over
some \(\mathbf Z/p^n\) with canonical divided powers.
On the multiplicative factor relative Frobenius over
\(\mathbf F_p\) is multiplication by \(p\) and Verschiebung
is the identity. On the constant factor these roles
are reversed. Hence both lines
\(L_0=R e_1\) and \(L_a=R(e_1+a e_2)\) meet
\eqref{ib:admissible-line}. This completes the example
of Books~II.A and~IV.

For the isomorphism question one has to use the
crystal condition even on the entries of a matrix.
The following observation applies to an arbitrary
endomorphism of the underlying free crystal.

\begin{lemma}\label{ib:scalar-degree}
Let \(c\in R\) be the value on the identity thickening
of a global section of the crystalline structure sheaf
over \(\operatorname{Spec}R\), relative to \(k\). Then
the homogeneous components of \(c\) in degrees
\(1,\ldots,2p\) are zero. Equivalently, modulo the
\((2p+1)\)-st power of the maximal ideal the image
of evaluation consists exactly of the constants.
\end{lemma}

\begin{proof}
For the general description of degree zero by
horizontal sections compare
\cite[Tags 07LE, 07LG and 07HW]{picard:Stacks}.
We need only two maps of nilpotent tests. For the
variant over the identity and the assertion in the
lower degrees we follow \cite{ib:scalar-comparison}.

Write \(D\) for the divided-power envelope of \(I\) in
\(P\) over \(k\), with divided-power ideal \(J\).
Evaluate the section on \(D/J^{[p+1]}\to R\) and lift
its value to \(C\in D\). Here \(J^{[m]}\) is generated by
products of divided powers of elements of \(J\) of total
index at least \(m\). It is stable under divided powers
by the product, iteration and sum formulas. Thus this
quotient is a test with nilpotent divided powers, and
restriction to the identity test sends \(C\) to \(c\). We use the universal property and
generator description in
\cite[Tags 07H8 and 07HC]{picard:Stacks}.
In addition to polynomials, \(D\) is generated as an
algebra by the elements
\[
   \gamma_n(g),\qquad
   g=f,x_1^p,y_1^p,\ldots,x_3^p,y_3^p,\qquad n\ge p .
\]
Indeed the lower operations are polynomials.
Choose an expression for \(C\) in these generators and
let \(h\) denote its polynomial part. Then \(h\) represents
\(c\) modulo \(I\).

To differentiate this expression, let \(\mathfrak m\)
be the ideal of variables of \(P\), set \(B=P/\mathfrak m^{2p}\)
and \(N=\Omega^1_{P/k}\otimes_P B\). Take the divided
powers on \(I B\) zero from \(p\) on, which is possible
since \(I\subset\mathfrak m^2\) and \((I B)^p=0\).
On the split square-zero extension \(B\oplus N\)
give \(I B\oplus N\) divided powers by
\[
       \gamma_n(z+w)=\gamma_n(z)+\gamma_{n-1}(z)w
       \qquad(z\in I B,\ w\in N,\ n\ge1)
\]
as in the proof for differentials of the divided-power
envelope \cite[Tags 07HT and 07HW]{picard:Stacks}.
The two maps
\[
            P\rightrightarrows B\oplus N,\qquad
        b\longmapsto(\bar b,0),\quad b\longmapsto(\bar b,db)
\]
extend to divided-power maps from \(D\). They kill
\(J^{[p+1]}\). In a product of total index at least
\(p+1\), even a term linear in \(N\) retains at least
\(p\) factors in \(I B\), or a divided power already
zero there. Both maps induce the same map \(R\to B/I B\). Thus the two values of
\(C\) agree, by functoriality on the test \(B\oplus N\to B/I B\)
over \(\operatorname{Spec}R\). It matters here that
our site allows the closed subscheme
\(\operatorname{Spec}(B/I B)\) over \(\operatorname{Spec}R\).
One can even use a test over the identity. Take
\[
             T=R\times_{B/I B}(B\oplus N).
\]
Its projection to \(R\) is onto, and the kernel
\(I B\oplus N\) inherits the same divided powers,
with action through the second projection. Pair
each map with reduction to \(R\). The two maps from
\(D/J^{[p+1]}\) to \(T\) then give the same comparison
after projecting back to \(B\oplus N\).

Under the first map all the extra generators vanish.
Under the second, those for \(x_i^p,y_i^p\) still vanish
since the differentials of these powers are zero.
Of the others only \(\gamma_p(f)\) can contribute, and
its value in \(N\) is \(f^{p-1}df/(p-1)!\).
Products of two extra generators vanish. Since this
last differential has coefficient degree \(2p-1\),
only the constant multiplier of \(\gamma_p(f)\) matters.
Taking that degree in the equality gives, for some
\(\lambda\in k\),
\[
             d h_{2p}+\lambda f^{p-1}df=0
             \quad\text{in }\Omega^1_{P/k}.
\]
Indeed reduction modulo \(\mathfrak m^{2p}\) has
discarded no coefficient of this degree. The coefficient
of \(x_1^{p-1}y_1^p\,dx_1\) in the second term is
\(\lambda\). In any polynomial differential it is
zero, since differentiation would have to bring down
the exponent \(p\). Thus \(d h_{2p}=0\).
In lower coefficient degrees there was no correction,
so \(dh_j=0\) also for \(1\le j<2p\). In each of
these positive degrees through \(2p\) every monomial
of \(h_j\) has all exponents divisible by \(p\),
so belongs to \(I\). Now use homogeneity of \(I\)
and the fact that every constant gives a section.
\end{proof}

\begin{proposition}\label{ib:filtered-lines}
The filtered crystals with lines \(L_0,L_a\) are
nonisomorphic. More generally, over \(R^{\otimes_k r}\),
\(r\ge1\), let \(a_i\) denote \(a\) in factor \(i\).
For \(s\) in the \(k\)-span of the \(a_i\) let \(L_s\)
be the line generated by \(e_1+s e_2\). All these lines
are admissible. Among the corresponding filtered crystals
there are exactly
\[
                         1+\frac{p^r-1}{p-1}
\]
isomorphism classes.
\end{proposition}

\begin{proof}
Any test of the product is a test over each factor.
Admissibility therefore follows from the vanishing
already proved. Setting all the variables outside a
single factor equal to zero shows linear independence
of the \(a_i\).

Write the value of an automorphism on the identity
thickening as
\(
 A=\left(\begin{smallmatrix}u&b\\ c&v\end{smallmatrix}\right)
\).
There \(AF=FA^{(p)}\) and \(VA=A^{(p)}V\), where
the twist raises the entries to their \(p\)-th powers.
Multiplication gives
\[
        b=0,\qquad c^p=0,\qquad u^p=u,\qquad v^p=v .
\]
The base is local with residue field \(k\) and nilpotent
maximal ideal, so \(u,v\in k^\times\). The equation
for sending \(L_s\) to \(L_t\) is \(c=ut-vs\).
The equations for the operators alone would allow
this value. But each matrix entry of a morphism between
free crystals is a crystalline section. Restrict to
characteristic-\(p\) tests and to each single factor as
above. The right side is homogeneous of degree \(2p\)
there, so Lemma~\ref{ib:scalar-degree} forces it to vanish.
Consequently \(ut=vs\). Conversely, any such pair of
scalars lifts to a constant diagonal automorphism with
entries in \(\mathbf Z_p^\times\), commuting with both
operators. This gives one class for zero and one for
each point of \(\mathbf P^{r-1}(k)\).
\end{proof}

Thus the ambiguity persists even if we allow a new
identification of the underlying crystal. The count is
confined to this family of admissible lines. The split
ordinary group gives \(L_0\). Nothing here realizes a
second line by a group or supplies two co-Lie complexes
as on cote~8. Nor does the proof make a crystalline
section zero from its value on the identity test.
For the latter distinction see the example of
GPT-6 Astra and Claude Opus~5.5 on two
planes \cite[Theorem~A, Proposition~3.1 and Corollary~5.1]{ib:planes},
also in \cite[Chapter~37, ``Two planes and a map
invisible on Witt vectors'']{ib:iv-bt}.
On \(k[a,b,c,d]/(ac,ad,bc,bd)\) their nonzero scalar
is the difference
\(\gamma_p(ac)\gamma_p(bd)-\gamma_p(ad)\gamma_p(bc)\)
computed with lifts. It dies on the identity thickening
since all four products there vanish. It gives a
morphism of filtered crystals between the two constant
factors which is killed by \(p\) and does not arise
from a group homomorphism. The ring of the two planes
is reduced, so here the summand itself is unique.

\section{When does the Hodge line determine the lift?}
\label{ib:ordinary-lifting}

The group on the closed subscheme is now part of the
data. The question is whether lifting it amounts to
moving its Hodge summand. In the split ordinary example
of the Nice address we shall compute both operations on
the same ideal. The passage from one to the other is the
divided-power logarithm. Its kernel measures the failure
to lift morphisms, its cokernel the failure to realize
summands.

\subsection{The qualification on the deformation theorem}

Read the insertion on cote~93, scan~42
\cite{ib:montpellier93}, alongside the notes for Nice
\cite[scans~113--115]{ib:nice-notes}. The latter move
from the definition of a Barsotti--Tate group and the
two power series on scan~113 to the contravariant
functor on scan~114, then to deformations in IV on
scan~115. The overwritten first Hodge term and the gaps
between hypotheses on scan~115 leave some of the wording
uncertain. The negative in the clause about a toroidal
component matters. For the readings see
\cite[C14--C16]{ib:93-early},
\cite[claims 657--658]{ib:93-study} and
\cite[N77--N81 and N88--N90]{ib:nice-reading}.
For the mathematical statement use Grothendieck's
account \cite[\S4, pp.~433--434]{ib:nice},
\cite[V, \S2, p.~111]{ib:gbt} and
\cite[5.2.5]{ib:gbt-peterson}.

Let \(B\to R=B/I\) be a divided-power extension with
\(p^N B=0\). Write \(\gamma_n\) for the divided powers.
On scan~113, the transcribed addition formula repeats
\(x\). Read the second factor as \(\gamma_j(y)\) in
the calculation, and the condition of belonging to
\(I\) for positive indices only
\cite[items 626 and 630]{ib:nice-dossier}. Already for
\(n=1\), putting \(x=0\) and \(y\ne0\) rules out the
repetition, and \(\gamma_0(x)=1\) even for a proper
ideal. Write \(I^{[m]}\) for the ideal generated by
products of divided powers of elements of \(I\) of
total weight at least \(m\).

We allow any divided powers on \(I\). Use the big
crystalline site with the flat topology and with
\emph{zero} divided-power ideal on the ground ring
\(\mathbf Z_p\). This allows more tests than in
Section~\ref{ib:filtration}. See
\cite[1.1.1, 2.5.7 and 3.3.6]{ib:bbm}. In particular
one can vary the divided powers on \(I\) while leaving
the rings fixed. For a group \(H/R\), put
\[
           M(H)=\mathbb D^*(H)_{B/R}.
\]
A lift \(G/B\) with reduction identified with \(H\)
gives a direct summand \(L\subset M(H)\) lifting
\(\omega_H\), by the crystal identification with
\(\mathbb D^*(G)_B\). For a homomorphism
\(f:H\to H'\) the condition on summands is
\begin{equation}\label{ib:arrow-line}
               M(f)(L')\subseteq L .
\end{equation}

\begin{theorem}[Grothendieck--Messing]\label{ib:three-lifts}
Sending \(G\) to its reduction with this summand is
an equivalence of categories in each of the following
cases.
\begin{enumerate}
\item Some \(I^{[m]}\) vanishes.
\item On both sides restrict to groups with connected
geometric fibres.
\item On both sides restrict to groups whose Cartier
duals have connected geometric fibres.
\end{enumerate}
In the last two cases no bound on the divided powers
is required.
\end{theorem}

A connected geometric fibre here means that all its
finite levels are connected. In the third case a
nontrivial multiplicative part would give a nonzero
\'etale quotient of the dual, and conversely, by
Cartier duality over the geometric field. One makes
one restriction for the entire category. Over a fixed
\(H\) the identity in \eqref{ib:arrow-line} forces
equality of the summands, since the inclusion reduces
to an isomorphism modulo the nil ideal \(I\). Thus the
set of lifts \emph{with} an identification on reduction,
up to isomorphisms respecting it, corresponds to the
set of summands.

We recall the argument behind the hypotheses. See
Messing \cite[V, 1.1--1.8, pp.~150--157]{ib:messing},
Lau \cite[Remark~2.6]{ib:lau-smooth} and the treatments
in \cite[Chapter~5, Theorem~5.32]{ib:height-IIA},
\cite[Chapter~37, the condition on scan~42]{ib:iv-bt}
and \cite[Part~B, Theorem~2.7]{ib:sa17-b}.
To use the covariant convention apply the construction
to \(H^D\). Equivalently dualize the module and take
the annihilator of the Hodge step. Indeed the dual of the
quotient in \eqref{ib:bt-hodge} is \(\omega_{H^D}\).
For the pairing, constructed at levels \(p^n\) killing
the test ring and independent of increasing \(n\), see
\cite[5.3.1--5.3.6]{ib:bbm}.

In the first case Messing starts with groups admitting
local lifts. This suffices here. Apply Illusie's
Theorem~4.4(a) to the first truncation over the affine
base and (f) to lift the group with that truncation
\cite[pp.~171--172]{ib:ill-deform}.
In the universal vector extension of a local lift one
lifts the vector subgroup by exponentiating the specified
change of tangent space. The crystalline map of universal
extensions carries one such subgroup into the other
precisely under the tangent condition. Passing to the
quotient gives the required map, uniquely. For existence
of the group, take the quotient by the lifted vector
subgroup. This subgroup lies at a finite stage in the inverse
images of the torsion levels of the chosen local lift.
The quotients of these stages for sufficiently large
indices are finite locally free and multiplication by
\(p\) between successive ones is faithfully flat,
as can be checked on reduction after flatness of the
quotients. The actual \(p^n\)-kernel is obtained as a
kernel between stages \(n+r\) and \(r\), with \(r\)
large enough to kill the vector group by \(p^r\)
\cite[V, pp.~154--157]{ib:messing}. Uniqueness over the
given data supplies descent. For the comparison with the
crystal of Berthelot, Breen and Messing we use Lau's
formulation \cite[Remark~2.6]{ib:lau-smooth}, which
invokes Berthelot and Messing \cite[3.2.11]{ib:bm-iii}.

In the unipotent case the formal group to which
Lau applies this proof has Cartier dual with nil
augmentation ideal \(J\). Its coordinate algebra
is flat, locally a filtered union of duals of finite
free truncations. The augmentation is split. Thus on
evaluating a character congruent to \(1\), the difference
from \(1\) lies in \(IJ\). Write it as
\(z=\sum a_i b_i\), with \(a_i\in I\), \(b_i\in J\)
and \(b_i^{e_i}=0\). Then
\[
 \gamma_n(z)=\sum_{\sum n_i=n}\prod_i\gamma_{n_i}(a_i)b_i^{n_i}
             =0\quad\text{for }n>\sum_i(e_i-1).
\]
The bound works also for products using a fixed finite
list of inputs, by taking a common list of \(b_i\).
This suffices for the inverse identities of exponential
and logarithm and their compatibility with the group
law. It does not give a bound for \(I\) itself.
Lau uses this argument on the formal completion of
the universal extension and obtains the other case
by duality. His Corollary~2.7 comparing displays
has a further compatibility hypothesis on the divided
powers.

The passage to \(R=B/pB\) on scan~43 calls for care.
For the canonical powers
\(\gamma_n(pa)=(p^n/n!)a^n\), the coefficient is a
multiple of \(p\), so the formula is well defined even
with \(p\)-torsion. Indeed \(pa=pb\) implies
\(p(a^n-b^n)=0\), and the identities descend from
the torsion-free polynomial calculation. For odd \(p\),
\(v_p(p^n/n!)\ge n/2\), so weight \(2N\) suffices.
At two, \(v_2(2^n/n!)\) is the binary digit sum of
\(n\), equal to one for arbitrarily large \(n\).
The powers on \(4B\) do vanish in weight \(N\), by
\(v_2(4^n/n!)\ge n\)
\cite[Part~B, Lemma~2.1]{ib:sa17-b}.
Thus one cannot infer an unrestricted lifting theorem
from invariance of the category of unfiltered crystals.
Moreover, the proposed classification on the sheet
assumes an affirmative answer to the earlier question
in characteristic \(p\). The example at the end of
Section~\ref{ib:filtration} already obstructs fullness
there.

\subsection{The ordinary group and its marked lifts}

Grothendieck points to the split group and to the
possible kernel of the logarithm
\cite[\S4, Remark~1, p.~434]{ib:nice}.
We compute the functor on the full subcategory for
which the reduction is isomorphic to
\[
           H=\mu_{p^\infty}\oplus\mathbf Q_p/\mathbf Z_p .
\]
Here \(\mathbf Q_p/\mathbf Z_p\) denotes the constant
group, the union of the cyclic groups generated by
\(1/p^n\) modulo \(\mathbf Z\).
Throughout \(B\to R\) is as in Theorem~\ref{ib:three-lifts},
without any of its three additional hypotheses.
Set
\[
  \ell_\gamma(1+s)=
   \sum_{n\ge1}(-1)^{n-1}(n-1)!\gamma_n(s)
                  \qquad(s\in I).
\]
The two series of scan~113 have quite different
requirements. This logarithm is finite because
\(p^N=0\). It is a homomorphism \(1+I\to I\)
\cite[(3.2.7.3)]{ib:bbm}. Indeed, compare
\(\log(1+X+Y+XY)\) with
\(\log(1+X)+\log(1+Y)\) in the divided-power
basis over \(\mathbf Z_p\). Coefficients agree over
\(\mathbf Q_p\), hence integrally, and the factorial
kills every term of sufficiently high index on
specializing. If the divided powers are nilpotent the
same proof gives the inverse \(\sum_n\gamma_n(s)\).
The factorial argument alone gives no such inverse.

For a unit \(q\) let \(E_q\) denote the Kummer group
of Katz and Mazur in the convention of Howe
\cite[Lemma~3.2.1, Remarks~3.2.5--6]{ib:howe},
who refers to their \S8.7. See also
\cite[Chapter~4, the elementary Kummer extension]{ib:height-IIA}.
For \(m=p^n\) its \(m\)-torsion consists of pairs
\[
      (x,i),\qquad i\in\mathbf Z,\quad x^m=q^i,
                \qquad (x,i)\sim(qx,i+m).
\]
The indices are locally constant. Multiply first
coordinates and add second ones. Taking
\(0\le i<m\) exhibits \(m\) monic equations of
degree \(m\), with division by \(q\) for each carry.
The embedding in the next level sends \((x,i)\)
to \((x,pi)\). In the other direction multiplication
by \(p\) sends \((x,i)\) to \((x^p,i)\) at the
lower level. It is surjective as a flat sheaf by
extracting a \(p\)-th root. The kernel consists of
the first level. More generally the kernel of \(p^n\)
at any higher level is exactly the image of the
\(n\)-th level by the same formulas. Thus this is a
Barsotti--Tate group of height two, in an extension
\[
 0\longrightarrow\mu_{p^\infty}\longrightarrow E_q
 \longrightarrow\mathbf Q_p/\mathbf Z_p\longrightarrow0
\]
with last map \(i/m\bmod\mathbf Z\).
For \(q\in1+I\) its reduction comes with the
identification with \(H\) given by \(q=1\).
In the pushout of
\(\mathbf Z\to\mathbf Z[1/p]\) the relation
\((q,1)=1\) sends the integer generator to \(q^{-1}\)
in the multiplicative group. This accounts for the
inverse in Howe's Serre--Tate coordinate.

\begin{lemma}\label{ib:ordinary-parameter}
The assignment \(q\mapsto E_q\) identifies \(1+I\)
with the isomorphism classes of lifts of \(H\)
marked by an identification on reduction.
Each isomorphism respecting the marking, if it
exists, is unique.
\end{lemma}

\begin{proof}
We use the finite-level Kummer argument of Chai and
Oort \cite[Theorem~2.19, pp.~19--21]{ib:chai-oort08}.
In their Artin local situation the perfect residue
field removes the residual units. Here it is the
\emph{marking} that supplies a trivialization. The
other ingredient is a uniform exponent for \(1+I\).
For \(s\in I\) and \(M=p^N\), for instance,
\[
  (1+s)^M=1+\sum_{j=1}^M
       M(M-1)\cdots(M-j+1)\gamma_j(s)=1 .
\]
Also \(s^{p^N}=0\) since \(p^N\mid (p^N)!\).
We need no common bound on the lengths of arbitrary
products in \(I\).

At level \(m=p^n\) of a marked lift the projection to
the constant cyclic group lifts uniquely, since the
clopen decomposition of a scheme is unchanged modulo
a nil ideal. Applied to the product this also proves
the group law for the projection. Every piece is
finite locally free of rank \(m\), as is seen on
reduction. The kernel is canonically \(\mu_m\).
Indeed its Cartier dual is a lift of the constant
cyclic group. Each lifted clopen piece of the dual
has rank one, hence is the base itself by the unit
map. All identifications are compatible in \(n\)
by the same uniqueness. The projection is faithfully
flat and the fibre over \(1\) is a \(\mu_m\)-torsor
with prescribed section on reduction. It determines
the extension killed by \(m\). A local point of the
fibre gives a splitting by sending \(1\) to it,
and the changes of splitting are exactly translations
of that point by \(\mu_m\).

By the Kummer sequence the torsor is given by a line
with its \(m\)-th tensor power trivialized. Its chosen
frame on reduction lifts over the affine base since
a lift of a generator generates modulo every maximal
ideal. In such a frame the torsor has equation
\(x^m=q_n\) with \(q_n\in1+I\) and with distinguished
root \(1\) over \(R\). A new frame changes \(q_n\)
by an \(m\)-th power in \(1+I\). Thus the marked
class at level \(n\) lies in
\[
                    (1+I)/(1+I)^{p^n}.
\]
Multiplication by \(p\) from the next level carries
the fibre over \(1\) to the fibre over \(1\), by the
\(p\)-th power on the structure groups. Contracting
the torsor by this map sends the equation at level
\(n+1\) to \(x^{p^n}=q_{n+1}\). The transition on
classes is therefore the quotient map. From \(n=N\)
onward the classes are a single unit \(q\).

It remains to put the isomorphisms together. At each
level the choices of marked isomorphism with \(E_q\)
form a torsor under \(\mu_{p^n}(B)\cap(1+I)\).
Restriction down one level raises the difference
to the \(p\)-th power. Consequently the restriction
from \(n+N\) to \(n\) is independent of every choice.
These restrictions are compatible, and any compatible
family must agree with them.
\end{proof}

\subsection{From the marking to the universal cover}\label{ib:marked-cover}

Where does the inverse of \(q\) occur intrinsically?
Howe, Morrow and Wear
\cite[(3.1.1)--(3.1.3), Remark~3.3 and
Theorem~4.4]{ib:hmw}
describe a rigidification of an extension as a
section on universal covers. For a \(p\)-divisible
group \(G\) write
\[
        \widetilde G=\varprojlim_{[p]}G .
\]
Over a \(p\)-adically complete ring their construction
starts with a map \(\varphi\) from a \(\mathbf Z_p\)-local
system \(\Lambda\) to a \(p\)-divisible group \(D\).
It pushes out the inclusion of \(\Lambda\) in
\(\Lambda\otimes\mathbf Q_p\) along \(-\varphi\).
This gives an extension of
\(\Lambda\otimes(\mathbf Q_p/\mathbf Z_p)\) by \(D\),
together with a map \(h\) of \(\Lambda\otimes\mathbf Q_p\)
to the extension. The section sends \(u\) to
\((h(u),h(u/p),\ldots)\). Conversely a section gives
\(h\) by projection to the first coordinate, since
its other coordinates are given by successive divisions
in the source. In the convention of the pushout
on p.~10 and the first display with its explanation on
p.~11 of the preprint, one must negate the restriction used in the proof
of Theorem~4.4 to recover the parameter. Thus
\[
                         \varphi=-h|_\Lambda .
\]
Indeed \(h|_\Lambda\) is the map along which one
pushed out. With this sign the two maps from \(D\)
and \(\Lambda\otimes\mathbf Q_p\) agree on the
relations, hence give the inverse isomorphism by
identity on the ends. Negation preserves additivity
and the kernel on forgetting the section in their
Lemma~4.5.

Here \(\Lambda=\mathbf Z_p\) and \(D=\mu_{p^\infty}\).
We explain how the \emph{marking on reduction}
selects a section, following \cite{ib:kummer-lifts}.
For nilpotent kernels compare Scholze and Weinstein
\cite[Proposition~3.1.3(ii)]{ib:sw-moduli}.
The argument of \cite[Proposition~2.1]{ib:hmw}
uses a topologically nilpotent ideal, and their
comparison with a splitting up to isogeny over the
residue field in Theorem~4.6 assumes the base is
Artin local modulo \(p\). We can work directly with
our bound on the exponent of \(1+I\).

Use a lifting frame as in the proof of
Lemma~\ref{ib:ordinary-parameter}, with \(M=p^N\).
At level \(n+N\) take the point
\[
         s_n=(1,M)\qquad(n\ge0)
\]
before reducing the index. It exists since \(q^M=1\)
and lies over \(M/p^{n+N}=1/p^n\bmod\mathbf Z_p\).
A change of frame multiplies the first coordinate by
the \(M\)-th power of a unit in \(1+I\), hence leaves
this point fixed. Contracting the torsor from the level
above gives \(s_{n+1}^p=s_n\), in multiplicative
notation. The points reduce to the marked splitting
on these generators. Any two sequences with this
property have ratios in \(1+I\). Each ratio is the
\(M\)-th power of the ratio \(N\) places further on,
so the sequences agree.

On \(p^{-n}\mathbf Z_p\) put \(h(a/p^n)=s_n^a\).
Only \(a\bmod p^{n+N}\) is needed. Thus these are
maps on the topological constant sheaves, agreeing on
overlaps. They give the required section. At \(n=0\)
we have
\[
                    h(1)=s_0=(q^{-1},0).
\]
Inverting this value recovers \(q\). In fact on the
\(p^n\)-torsion the resulting isomorphism from \(E_q\)
to the given lift sends \((x,i)\) to \(x s_n^i\).
Here \(x\) belongs to \(\mu_{p^{n+N}}\) since
\(x^{p^n}=q^i\). Taking the \(p^n\)-th power gives
\(q^i s_0^i=1\), and replacing \((x,i)\) by
\((qx,i+p^n)\) has no effect. This gives another
way to assemble the marked isomorphisms.

\subsection{The logarithm in the crystal}

We give the computation by extensions on the
crystalline site. Compare Katz's proof of Dwork's
formula \cite[\S\S3.7 and 4.3]{picard:Katz} and the
calculation of Howe for Kummer groups
\cite[Lemma~2.5.1 and Theorem~3.3.1]{ib:howe}.
Howe splits by adjoining roots and computes a change
of basis over the dual numbers. We use the same
change of basis on \(B/R\) itself, taking the
logarithm in the extension of sheaves. This determines
the value even for divided powers of unbounded weight.

Write \(\mathcal O\) for the crystalline structure sheaf,
\(\mathcal J\) for the ideal of the closed subscheme
on each test and \(\underline K\) for the sheaf taking
\(U\hookrightarrow T\) to \(K(U)\). We use the
description of \(\mathbb D^*(K)\) by the internal
\(\underline{\Ext}^1(\underline K,\mathcal O)\)
of abelian sheaves
\cite[1.1.4, 1.3.1 and 3.3.2--6]{ib:bbm}.
Take the following bases on the two summands of \(H\).
Here the subscripts on the basis vectors refer to
the multiplicative and \'etale factors.
\begin{enumerate}
\item For the multiplicative summand take \(e_m\)
given by pulling
\[
  1\longrightarrow1+\mathcal J\longrightarrow
     \mathcal O^\times\longrightarrow
     \underline{\mathbb G_m}\longrightarrow1
\]
back to \(\underline{\mu_{p^\infty}}\) and pushing
out by the divided-power logarithm into \(\mathcal O\)
\cite[(5.2.1.1)--(5.2.1.3)]{ib:bbm}.
\item For the constant summand take \(e_e\) given
by pushing out
\[
  0\longrightarrow\mathbf Z\longrightarrow
  \mathbf Z[1/p]\longrightarrow
  \mathbf Q_p/\mathbf Z_p\longrightarrow0
\]
by \(1\mapsto1\) into \(\mathcal O\). Constant sheaves
see the same locally constant sections on \(U\) and \(T\).
\end{enumerate}

Here is a check that these classes are bases, including
their normalization. Each summand of \(H\) has height
one. Its crystal is locally free of rank one by
\cite[Theorem~3.3.10, pp.~146--148]{ib:bbm}. Thus
it suffices to check a geometric
point of each fibre, on the identity test, since
formation commutes with base change. Vanishing there
would give a splitting locally on that test.
For the constant summand this would extend \(1\mapsto1\)
to \(\mathbf Z[1/p]\), impossible on evaluation at the
identity in characteristic \(p\). For the multiplicative
summand a splitting would extend the logarithm to the
inverse image of \(\underline{\mu_{p^\infty}}\) in
\(\mathcal O^\times\). On identity tests over the
covering base the resulting map is zero. Indeed
\(\mu_{p^\infty}\) is divisible by \(p\) as an fppf
sheaf and the target there is killed by \(p\).
Pass to dual numbers over any nonempty affine part of
the cover. On their identity test \(1+\epsilon\)
is a \(p\)-th root of unity. Restrict along the map
from the test cut out by \(\epsilon\), with trivial
higher divided powers and the \emph{same} ambient
scheme. The value would still be zero, whereas on
\(1+\mathcal J\) it must be \(\epsilon\).
This contradiction works after any such covering.

A map from the constant to the multiplicative summand
over \(R\) is a system
\[
 \bar g_0=1,\qquad \bar g_n\in R^\times,\qquad
                   \bar g_{n+1}^{\,p}=\bar g_n .
\]
There is a unique compatible system of lifts
\(g_n\in B^\times\) if we allow \(g_0\in1+I\).
Indeed take the \(p^N\)-th power of any lift of
\(\bar g_{n+N}\). Lifts of units exist since \(I\) is nil. The uniform
exponent above proves independence, compatibility and
uniqueness.

\begin{lemma}\label{ib:crys-shear}
The pullback by this map sends
\(e_m\) to \(\ell_\gamma(g_0)e_e\). In the basis
\((e_m,e_e)\) of \(M(H)\) the lifted Hodge line of
\(E_q\) for \(q\in1+I\) is
\begin{equation}\label{ib:log-line}
                 B\bigl(e_m-\ell_\gamma(q)e_e\bigr).
\end{equation}
\end{lemma}

\begin{proof}
On the site over the test \(B/R\), send
\(1/p^n\in\mathbf Z[1/p]\) to \(g_n\) in
\(\mathcal O^\times\) by pulling back from \(B\).
This gives a morphism from the constant exact sequence
to the multiplicative one above, with the given map
on quotients and \(1\mapsto g_0\) on kernels. Pushout
by the logarithm proves the first assertion.

For the second, adjoin a compatible system of roots
\(r_0=q,\ r_{n+1}^p=r_n\). The resulting ring \(B'\)
is faithfully flat over \(B\), a union of free
extensions with bases containing \(1\).
Use the induced divided powers on \(IB'\)
\cite[1.1.1--2]{ib:bbm}.
Equality of the lines can be checked after this change of
base because the modules and filtration commute with
pullback. The splitting \(H_{B'}\to E_{q,B'}\)
takes the constant generator to \((r_n,1)\).
To express the original identification
\(H\to E_q\bmod I\) in this splitting one must
therefore multiply by \(\bar r_n^{-1}\) on that
generator. The change on reduction is the shear
with off-diagonal entry \((\bar r_n^{-1})_n\).
The Hodge line in the splitting is the multiplicative
line. Contravariant pullback by this shear sends its
generator to \(e_m+\ell_\gamma(q^{-1})e_e\), as claimed.
In particular along \(q\mapsto q(1+\epsilon)\) with
trivial higher powers the increment is \(-\epsilon\),
in agreement with \cite[(3.3.1.3)]{ib:howe}.
\end{proof}

\subsection{Which maps of the special fibre lift?}

\begin{theorem}\label{ib:ordinary-log}
On the full subcategories with reduction isomorphic
to \(H\), the functor of Theorem~\ref{ib:three-lifts}
is faithful and satisfies
\[
\begin{array}{c|c}
     \text{property of the functor} &
                  \text{property of }\ell_\gamma:1+I\to I\\ \hline
     \text{full} & \text{injective}\\
     \text{essentially surjective} & \text{surjective}\\
     \text{equivalence} & \text{bijective}.
\end{array}
\]
Each row is an equivalence. In particular these tests
allow a nonreduced \(R\).
\end{theorem}

\begin{proof}
Choose identifications on reduction. At each level
a map from \(\mu_{p^n}\) to the constant cyclic group
is zero since the source has connected geometric
fibres, and a map of a constant cyclic group to itself
is a locally constant scalar. Use duality for endomorphisms
of \(\mu_{p^n}\). Thus an endomorphism \(f\) of \(H\)
and its crystalline pullback have the forms
\[
 f=\begin{pmatrix}a&\bar g\\0&d\end{pmatrix},
 \qquad
 M(f)=\begin{pmatrix}a&0\\\ell_\gamma(g_0)&d\end{pmatrix}.
\]
Here \(a,d\) are compatible systems of locally constant
scalars modulo \(p^j\), acting on \(B\) through
reduction modulo \(p^N\). Indeed the crystal is
additive and \(p^N\) kills its value on this test.
After subtracting a local integer representative the
remaining scalar is \(p^N\) times another compatible
system, obtained by dividing the differences modulo
\(p^{N+j}\) by \(p^N\).
For the other entry use Lemma~\ref{ib:crys-shear}.
Every geometric fibre of \(\bar g\) is zero, but
the map of groups need not vanish. For example take
\[
 R=\varinjlim_j\mathbf F_p[t_j]/(t_j^{p^j}),
                 \qquad t_j\longmapsto t_{j+1}^p .
\]
Then \(\bar g_j=1+t_j\) gives a nonzero map, since
the transition maps on the rings are injective.
We shall use this system below.

For isomorphisms fixing the ends, the effect of
forgetting a rigidification is described by
\cite[Lemma~4.5]{ib:hmw}. We compute the effect of
a prescribed map, allowing arbitrary \(a,d\).
For \(q,r\in1+I\) we claim that \(f\) lifts from
\(E_q\) to \(E_r\) precisely when
\begin{equation}\label{ib:root-arrow}
                        g_0q^a=r^d .
\end{equation}
The powers on these units only require the scalars
modulo \(p^N\). Compare the isomorphism calculation
for fixed ends in \cite[Lemma~3.2.7]{ib:howe}.
At level \(m=p^n\) choose integer representatives of
\(a,d\) locally modulo \(p^{n+N}\).
If the condition holds, the map is
\[
                  (x,i)\longmapsto (x^a g_n^i,di).
\]
Its first coordinate has \(m\)-th power \(r^{di}\).
The relation \((q,m)\) goes to \((r^d,dm)\).
Changing the representatives does nothing because
\(x^{mp^N}=1\) and \(r^{p^N}=1\). Compatibility with
the inclusions follows from \(g_{n+1}^p=g_n\).

Conversely any lift has the prescribed maps on
the two ends, by the clopen description and duality.
On the fibre \(x^m=q\), write its image as \((y,d)\)
using the chosen representative. Then \(y/x^a\)
is invariant under \(\mu_m\) and descends to a
unit \(t_n\in B^\times\). Its reduction is
\(\bar g_n\) and \(t_n^m=r^d/q^a\). Compatibility of
the maps on the fibres under multiplication by \(p\)
gives \(t_{n+1}^p=t_n\). Thus \(t_n=g_n\) by uniqueness,
which proves \eqref{ib:root-arrow}. Since the fibre
over \(1\) and the kernel generate the group flat
locally, this proves uniqueness of the lift as well.

By \eqref{ib:log-line}, condition \eqref{ib:arrow-line}
is precisely
\[
              \ell_\gamma(g_0q^a r^{-d})=0 .
\]
This proves fullness when \(\ell_\gamma\) is injective.
For \(q\ne1\) in its kernel the identity of \(H\)
preserves the two lines for \(E_1,E_q\) and fails
\eqref{ib:root-arrow}. For objects, every line
reducing to \(\omega_H\) is the graph of some
\(b\in I\), since projection on the first factor
reduces to an isomorphism. The graphs obtained from
groups have slopes \(-\ell_\gamma(q)\) by
Lemma~\ref{ib:ordinary-parameter}. This already
allows every marking. In particular an isomorphism
of a pair with one coming from a lift would give a
marking of that lift realizing its prescribed slope.
This proves the second row, hence also the third.
\end{proof}

\paragraph{Why the marking matters.}
In the example of the system \(1+t_j\) above, take
\[
        B=\varinjlim_j\mathbf F_p[t_j]/(t_j^{2p^j}),
             \qquad t_j\longmapsto t_{j+1}^p,
             \qquad I=(t_0).
\]
Then \(I^2=0\), \(t_0\ne0\) and \(B/I=R\). Give
\(I\) the trivial higher divided powers. The system
lifts to \(g_j=1+t_j\) with \(g_0=1+t_0\).
The shear with \(a=d=1\) now gives an isomorphism
\(E_1\to E_{1+t_0}\) by \eqref{ib:root-arrow},
with inverse obtained using \(g_j^{-1}\).
Yet there is no isomorphism respecting the two
markings, and the same shear cannot lift to an
endomorphism of \(E_1\). On the crystal the term
\(\ell_\gamma(g_0)=t_0\) carries the line of slope
\(-t_0\) back to the horizontal coordinate line.
Dropping the shear would lose this isomorphism.

\subsection{Changing the powers without changing the ideal}

Suppose \(I^2=0\) and write \(\theta(s)=\gamma_p(s)\).
The addition identity makes \(\theta\) additive, and
\(\theta(bs)=b^p\theta(s)\) for \(b\in B\).
Then
\begin{equation}\label{ib:square-log}
         \ell_\gamma(1+s)=s-\theta(s),\qquad
         L(E_{1+s})=B(e_m+(\theta(s)-s)e_e).
\end{equation}
Indeed, for \(n>1\) all the interior binomial
coefficients of order \(n\) kill \(\gamma_n(s)\)
by the divided-power product formula. If \(n\)
is not a power of \(p\), one is a unit by the digit
calculation in Proposition~\ref{ib:character-digits}.
For \(n=p^j\), \(j>0\), the coefficient at \(p^{j-1}\)
has valuation one, since after division by \(p\)
it is \(\binom{p^j-1}{p^{j-1}-1}\).
Thus \(p\gamma_n(s)=0\) in these degrees and the
factorial leaves only \(n=p\) after the linear term.
Wilson's congruence gives the displayed sign, also at two.

Here are two ways to vary the outcome.
\begin{enumerate}
\item On \(B=\mathbf F_p\oplus I\) with \(I^2=0\),
any linear endomorphism \(\theta\) of the vector space
\(I\) gives divided powers. Take
\(\gamma_{p^j}=\theta^j\) for \(j\ge0\), all other
positive powers zero. Addition and homogeneity follow
from the square-zero relation and the prime field.
The product identity follows from the same binomial
test. For composition with indices \(p^a,p^b\) the
integer
\[
      \frac{(p^{a+b})!}{(p^a)!\,((p^b)!)^{p^a}}
\]
is \(1\) modulo \(p\). Indeed its valuation is zero,
and the prime-to-\(p\) part of \((p^j)!\) is
\((-1)^{1+p+\cdots+p^{j-1}}\) modulo \(p\), by
separating the multiples of \(p\). All other positive
index pairs with product not a power of \(p\) give zero
on both sides.

For a nonzero finite-dimensional \(I\) take
\(\theta=1\). All lines coincide although every
\(s\in I\) gives a different marked lift. In contrast
\(\theta=2\) for odd \(p\), or
\(\theta(x,y)=(y,x+y)\) on \(\mathbf F_2^2\),
gives an equivalence on the category in
Theorem~\ref{ib:ordinary-log} even though the
divided powers have no bound. In infinite dimension
the two tests can separate. On a direct sum with basis
\(v_0,v_1,\ldots\), take \(1-\theta\) to send \(v_i\)
to \(v_{i+1}\) for fullness alone, or to send \(v_0\)
to zero and \(v_{i+1}\) to \(v_i\) for essential
surjectivity alone.

\item On \(\mathbf Z/4\) the ideal \(I=(2)\) has
square zero. With the canonical divided powers
\(\gamma_2(2)=2\), so \(\ell_\gamma\) vanishes.
With the trivial higher powers it is an isomorphism.
In the first case \(E_1\) and \(E_{-1}\) have equal
Hodge lines. In the second their slopes are \(0,2\).
Only the first structure is compatible with the
canonical powers on \(2\) in the ground ring.
\end{enumerate}

\begin{example}\label{ib:all-split}
Both categories of Theorem~\ref{ib:ordinary-log}
can have just one isomorphism class while the functor
fails to be full. We give the example of
\cite{ib:kummer-lifts}.

First forget the marking, fixing the end groups.
By \eqref{ib:root-arrow} with \(a=d=1\), this
identifies two parameters just when their ratio
belongs to the subgroup
\[
  \{u\in1+I\mid u=u_0,\ u_{j+1}^p=u_j
                      \text{ for some } u_j\in B^\times\}.
\]
Indeed such a sequence reduces to a shear and is its
unique compatible lift. Conversely each lifted shear
gives such a sequence. This is precisely restriction
from \(\mathbf Q_p\) to \(\mathbf Z_p\) in
\cite[Lemma~4.5]{ib:hmw}, intersected with our
parameters. Each \(u_j\) is killed by \(p^{j+N}\),
so the same finite-quotient construction gives a map
to \(\mu_{p^\infty}\).

Take the previous ring with the elements \(t_j\),
now over \(k=\overline{\mathbf F}_p\), so that
\[
 B=\varinjlim_j k[t_j]/(t_j^{2p^j}),\qquad
 t_j\longmapsto t_{j+1}^p,\qquad I=(t_0),\qquad R=B/I .
\]
Frobenius is onto on \(B\). Thus every parameter has
compatible roots and every extension splits.
Multiplication by \(t_0\) identifies \(R\) with \(I\),
since at stage \(j\) the annihilator of \(t_j^{p^j}\)
is the ideal it generates. Give \(I\) the powers
\[
      \gamma_{p^j}(t_0 b)=t_0 b^{p^j}\quad(j\ge0),
\]
with other positive powers zero. These are independent
of the representative of \(b\bmod I\) and have the
required homogeneity. The addition identity follows
from Frobenius and \(I^2=0\). The product and
composition identities follow from the same
binomial and factorial calculations as above.

Under \(1+I\simeq I\simeq R\), the logarithm is
\(b\mapsto b-b^p\) by \eqref{ib:square-log}.
It is onto, with kernel \(\mathbf F_p\). Indeed
on constants this is the Artin--Schreier equation
over \(k\). Every element differs from a constant by
a nilpotent, and on nilpotents the inverse sends
\(c\) to \(c+c^p+c^{p^2}+\cdots\), a finite sum.
So all lines occur. As all the groups are isomorphic,
all the resulting pairs are isomorphic as well.

The lines of \(E_1\) and \(E_{1+t_0}\) coincide.
The identity on reduction preserves them and fails to
lift between these groups. The shear given by
\(1+t_j\bmod I\) does lift between them. Equivalently,
on the split group itself this shear preserves its
line and fails to lift to an automorphism. For odd
\(p\), the parameter \(1+t_0\) and the value
\(h(1)=1-t_0\) are distinct, a sign check unavailable
for the unit \(-1\).
\end{example}

\paragraph{The same obstruction over a complete base.}
Compare \cite[Proposition~2.5]{ib:sa17-b},
\cite[Chapter~5, Proposition~5.38]{ib:height-IIA}
and \cite[Chapter~37, the square-zero thickening
at two]{ib:iv-bt}. Let \(A\) be separated and complete
for the \(2\)-adic topology, with \(2A\ne0\).
Take the same two systems over \(A\).
With canonical divided powers the lines agree at
every level \(A/2^n A\) relative to \(A/2A\).
One can see this before any base change. Over
\(\mathbf Z_2\), the compatible logarithms of \(-1\)
are killed by two, hence vanish in the inverse limit.
At each level the map from \(\mathbf Z/2^n\) to
\(A/2^n A\) preserves the canonical powers. This proves
the equality even after passage to a ring with
\(2\)-torsion.

In terms of isogenies the relation is equally
explicit. For \(q^a=r^d\), the formulas
\((x,i)\mapsto(x^a,di)\) give the maps with the two
scalar actions. Take \((a,d)=(1,2)\) from \(E_1\)
to \(E_{-1}\) as in \cite[pp.~47--48]{ib:sa17-b},
or \((2,1)\) in reverse as in Books~II.A and IV.
The composites are multiplication by two.
In the first direction the pullback sends the graph
of slope \(b\) to the graph of slope \(2b\) inside
the split Hodge line. In the second direction the
line for \(E_{-1}\) contains \(2e_m\).
Either gives \(2b=0\), with cancellation justified
over \(\mathbf Z_2\).

Nevertheless the identity on reduction cannot lift
from \(E_1\) to \(E_{-1}\). At level two, \((1,1)\)
would go to \((x,1)\) with \(x^2=-1\) and
\(x=1+2c\). The component is fixed since \(2A\)
is in the Jacobson radical, by completeness. But then
\[
                  2(1+2c+2c^2)=0 ,
\]
and the second factor is a unit. The obstruction is
to the prescribed reduction, even if \(-1\) has
some square root in \(A\). This is an integral
assertion. The isogeny question V on scan~115
is a separate one.

The finite locally free groups of Problem~3 on
cote~93, scan~43, require a different comparison.
For instance the trivial extension of the two ends
killed by \(p\) has automorphisms given by a map
from the constant quotient to \(\mu_p\). Over the
dual numbers in characteristic \(p\), sending \(1\)
to \(1+\epsilon\) gives a nonidentity automorphism
reducing to the identity. A compatible family of such
automorphisms through all levels, trivial on reduction,
would be zero by the proof of
Lemma~\ref{ib:ordinary-parameter}. Thus a category
retaining only the reduction map as its arrows could
not give the finite analogue. The margin mentions a
candidate without specifying it. For the filtration
by a map of complexes see
\cite[Chapter~37, the derived filtration in Problems~2
and~3]{ib:iv-bt}. On scan~44 the discussion turns
to abelian schemes. For that theorem with nilpotent
divided powers and no choice of prime see
\cite[Chapter~37, lifting an abelian scheme by moving
its Hodge subspace]{ib:iv-bt}.

\section{The geometric table of extensions}
\label{ib:geometric-table}

The operation of taking a kernel can change the answer
on either side of an extension. Consider, for example,
the two entries on cote~43, scan~164, in the column of
abelian varieties and the rows of \(\mathbb G_m\) and
\(\mu_p\) \cite[Book~I, cote~43]{ib:archive-en}.
If \(B\) is an ordinary elliptic curve over an algebraically
closed field of characteristic \(p>0\), there are \(p\)
classes of extensions of \(\mathbb G_m\) by \(B[p]\).
Every extension of \(\mu_p\) by \(B\) splits. What
happens to the \(p\) classes under restriction?

We give the table first and then prove it, including
the maps responsible for this difference. The question
marks and the reference to Serre on the sheet concern
in particular the additive group. The answer for its
self-extensions will enter the proof for an abelian
coefficient. Compare Serre \cite[VII, \S2 and
Theorems~5--7]{ib:serre-gacc}, Matsumura and Miyanishi
\cite[\S\S3--5]{ib:mm-dualities}, Miyanishi
\cite[II, \S2 and III, \S3]{ib:miyanishi-linear} and
the study of the table in \cite[C8 and C16]{ib:sa19-check}
and \cite[cote~43, calculations 651--654, 680--681
and questions 137--139]{ib:second-picard}.

\subsection{How to read the table}
\label{ib:table-conventions}

Throughout this section \(k\) is algebraically closed of
characteristic \(p>0\), and \(\ell\) is another prime.
The entry in row \(X\) and column \(Y\) is the group
\(E(X,Y)\) of classes of extensions
\[
           0\longrightarrow Y\longrightarrow D
           \longrightarrow X\longrightarrow0
\]
with both ends fixed. We use the abelian category of
commutative group schemes of finite type over \(k\)
\cite[Theorem~5.62]{ib:milne-groups}, with fppf exactness.
For affine \(Y\) the fppf sheaf interpretation gives
the same answer in degree one. The torsor is represented
by an affine scheme over \(X\) by faithfully flat descent,
and finite presentation descends too. For the row and
column of \(\mathbf Z\) use abelian fppf sheaves throughout.
These conventions give groups at a geometric point.
In particular \(k^2\) in the table records two additive
parameters. It says nothing about representability over
variable bases.

Write \(M=\mu_p,\ N=\alpha_p,\ L=\mathbf Z/\ell,\
P=\mathbf Z/p,\ T=\mathbb G_m,\ U=\mathbb G_a\).
Thus \(N\) is the \(W_{11}\) on the sheet. Use \(A\)
for the abelian variety in the row and \(B\) for the
one in the column. Put \(H_A=H^1(A,\mathcal O_A)\)
and write \(P_B\) for the restricted power on \(\Lie B\).
For \(J=M,N,L,P\) put \(h_J=\Hom(A[n],J)\), with
\(n=p,p,\ell,p\), respectively. These are homomorphisms
of group schemes. Finally put
\[
 \begin{aligned}
 L'&=\Hom(\mu_\ell,L),&
 D_B&=\Lie B/P_B(\Lie B),\\
 Q_B&=\varinjlim_n\Hom(\mu_n,B[n]),&
 R_{A,B}&=\varinjlim_n
 \frac{\Hom(A[n],B[n])}{\Hom(A,B)|_{A[n]}} .
 \end{aligned}
\]
In each direct limit, pass from \(n\) to \(nd\) by
precomposing with \([d]\) and including \(B[n]\) in
\(B[nd]\). In particular the denominator maps to the
next denominator.
\begin{equation}\label{ib:ext-matrix}
\setlength{\arraycolsep}{4pt}
\renewcommand{\arraystretch}{1.2}
\begin{array}{c|cccccccc}
 E & M & N & L & P & T & U & B & \mathbf Z\\ \hline
 M & P & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
 N & 0 & k^2 & 0 & 0 & 0 & k & D_B & 0\\
 L & 0 & 0 & L & 0 & 0 & 0 & 0 & L\\
 P & 0 & 0 & 0 & P & 0 & k & 0 & P\\
 T & P & 0 & L' & 0 & 0 & 0 & Q_B & 0\\
 U & 0 & k & 0 & k & 0 & k[F] & H_B^\vee & 0\\
 A & h_M & h_N & h_L & h_P & A^\vee(k) & H_A & R_{A,B} & 0\\
 \mathbf Z & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0
\end{array}
\end{equation}
Here \(L,P\) in the body mean the abstract cyclic groups.
Identifying \(L'\) with \(L\) involves a choice of primitive
root. The dual on \(H_B\) is the linear dual, and the one
on \(A\) denotes the dual abelian variety. In \(k[F]\)
we have \(Fa=a^pF\). We specify the scalar actions below.
The displayed answers include the blanks on the sheet.
They are mathematical conclusions, with no attempt to
supply the cancelled word in the abelian square.

\subsection{The discrete groups and the two smooth affine groups}
\label{ib:table-discrete}

The mark \(\phi\) under the table suggests the computation
\[
 E(\mathbf Z/n,Y)=Y(k)/nY(k).
\]
Indeed a lift of \(1\) exists since a nonempty fppf
cover of the point admits a section over \(k\). This
proves \(E(\mathbf Z,Y)=0\), and the resolution of
\(\mathbf Z/n\) gives the formula. Its invariant is
\(n\) times the chosen lift modulo \(nY(k)\).
Multiplication by \(n\) on \(T\) and on an abelian
variety is surjective also on \(k\)-points. In contrast
\(pU=0\). This proves the three constant rows, including
the entries for \(Y=\mathbf Z\).

In the reverse direction a torsor under a constant
group over \(M\) or \(N\) is trivial. Indeed it is
\'etale locally trivial by smoothness of the coefficient,
and the base is strictly local. A section normalized
at the identity respects addition since its defect on
the connected square is constant. This gives the other
half of the starred vanishing for the finite groups.
For \(X=T,U,A\), a \(\mathbf Z\)-torsor is trivial
over the generic point since a continuous homomorphism
from a profinite group to \(\mathbf Z\) is zero.
Over a connected \'etale chart trivializing the torsor,
this generic section extends uniquely as a constant
section. Indeed such a chart is normal and integral,
and its generic point lies over that of \(X\).
The sections agree on overlaps by the same uniqueness.
Normalization again gives a splitting. This proves the
zeros suggested by the marginal question.

Torsors under \(T\) over \(U\) or \(T\) are trivial by
the Picard groups of the two affine curves. The defect
of a normalized section is a unit on the square, hence
a scalar times a Laurent monomial in the invertible
coordinates. Its values on the axes force it to be \(1\).
Likewise a \(U\)-torsor on \(T\) is trivial by affineness.
For its normalized defect \(c\), take the constant
coefficient in \(z\) in the identity
\[
          c(x,y)+c(xy,z)=c(x,yz)+c(y,z).
\]
Writing \(b(x)=[z^0]c(x,z)\) gives
\(c(x,y)=b(x)+b(y)-b(xy)\), a coboundary.

Thus Kummer on the coefficient gives \(E(T,M)=P\)
and \(E(U,M)=0\), since the characters of \(T\) are
the integral powers and \(U\) has none. It also gives
\(E(T,\mu_\ell)=\mathbf Z/\ell\). Intrinsically,
pushout of \([\ell]\) on \(T\) by a map
\(\mu_\ell\to L\) gives the entry \(L'\) by the exact
sequence in the first variable. As \(\Hom(T,U)=0\)
by comparison of Laurent coefficients, Frobenius and
Artin--Schreier on the coefficient give
\(E(T,N)=E(T,P)=0\). Multiplication by \(\ell\) is
invertible on \(U\) and zero on \(L\), giving
\(E(U,L)=0\). Theorem~\ref{ib:as-perfection} gives
\(E(U,P)=k\), represented by \(z^p-z=ax\).

\subsection{Two rows from the restricted power}
\label{ib:height-extensions}

Miyanishi \cite[II, Lemma~2.2, pp.~10--11]{ib:miyanishi-linear}
splits a restricted Lie algebra extension by correcting
a lift \(z\) until \(z^{[p]}=z\). The following version
also treats the row in which one wants \(z^{[p]}=0\).

\begin{lemma}\label{ib:height-defect}
For \(G\) a smooth commutative algebraic group write
\(W=\Lie G\) and \(P_G(w)=w^{[p]}\). Then
\[
           E(M,G)=0,\qquad E(N,G)\simeq W/P_GW .
\]
In the second formula pullback along multiplication
by \(\lambda\in k\) on \(N\) acts on the displayed
quotient by multiplication by \(\lambda^p\).
\end{lemma}

\begin{proof}
Write \(J=M\) or \(N\). For an extension \(D\) of
\(J\) by \(G\), relative Frobenius gives an exact sequence
\[
        0\longrightarrow G[F]\longrightarrow D[F]
                \longrightarrow J\longrightarrow0 .
\]
Indeed the Frobenius of a lift of a section of \(J\)
lies in \(G^{(p)}\). One can subtract a local section
of \(G\) with that Frobenius since \(G\) is smooth.
The resulting height-one extension recovers \(D\) by
pushout along \(G[F]\to G\), as one sees by mapping
the pushout to \(D\) and comparing both ends. Conversely,
given a height-one extension, its middle group maps
into the Frobenius kernel of the pushout and again
induces the identity on both ends. These inverse
constructions respect addition since pushout does.

By Theorem~\ref{ib:cotangent-height} it remains to
extend the one-dimensional abelian restricted Lie
algebra with generator \(y\) satisfying \(y^{[p]}=\epsilon y\)
by \(W\). Here \(\epsilon=1\) for \(M\), \(\epsilon=0\)
for \(N\), using the invariant derivations \(t\,d/dt\)
and \(d/dt\). The Lie algebra of \(G[F]\) is \(W\).
Exactness in this use of the correspondence follows
also by counting ranks. The Lie kernel is the Lie
algebra of the kernel, and a height-one group of
Lie dimension \(r\) has order \(p^r\). Conversely
surjectivity on Lie algebras forces the image to
have the full order.

Choose a lift \(z\) of \(y\). Any
\(u=z^{[p]}-\epsilon z\in W\) is possible by extending
the power semilinearly on \(W\oplus kz\).
Changing the lift adds \((P_G-\epsilon)w\).
Baer sum adds the two defects, by taking the pair
of lifts before pushing out by addition on \(W\).
For \(M\) the additive map \(P_G-1\) of the affine
space \(W\) has derivative \(-1\). Its image is an
open subgroup and hence the whole space, so it is
surjective on \(k\)-points. For \(N\) the image of
\(P_G\) is a vector subspace since \(k\) is perfect.
The lift for the pullback by \(\lambda\) uses
\(\lambda z\), giving the asserted action.
\end{proof}

On \(\Lie T\) the power is bijective, and on \(\Lie U\)
it is zero. This gives both entries for each smooth
affine coefficient and also the two entries with
coefficient \(B\). The zero at \(E(M,T)\) is the
final value on scan~164 after cancellation. Dualizing
the finite extensions of \(P\) by \(P\) gives
\(E(M,M)=P\) by Theorem~\ref{ib:finite-characters}.
Since \(\Hom(M,U)=0\) by the restricted power and
\(\Hom(N,T)=0\) for the same reason (both maps factor
through the Frobenius kernel of the target), the
Frobenius and Kummer sequences give
\(E(M,N)=E(N,M)=0\).

For an abelian variety the dimension of \(D_B\) is
\[
        \dim_k\ker P_B=\dim_k\Hom(N,B)=a(B).
\]
Indeed semilinear rank and nullity add to \(\dim B\)
over this field. Sending a map to the image of the
standard tangent vector identifies \(\Hom(N,B)\)
with the kernel. Thus a supersingular elliptic curve
gives dimension one in this row, as does \(U\).
See Fanelli and Schr\"oer
\cite[p.~8, following Theorem~1.8]{ib:fanelli-schroer},
who refer to Oort's table on p.~II.14-2
\cite{ib:oort-cgs} for these two cases.

\subsection{The four additive entries}
\label{ib:table-witt}

Serre's factor system for the extension of \(U\) by
\(U\) given by \(W_2\) is
\[
       c_p(x,y)=\frac{x^p+y^p-(x+y)^p}{p}.
\]
Divide over the integers and then reduce. Denote the
class by \(e\). We recall why the answer is
\[
         E(U,U)=\bigoplus_{i\geq0} k\,F_*^i e
                       = k[F]e .
\]
Here the left action is pushout. See Serre
\cite[VII, Proposition~8 and Lemma~3]{ib:serre-gacc},
Lazard \cite[Lemma~3 and III, (3.3)--(3.10)]{Lazard55}
and Hazewinkel and Oort
\cite[Lemma~2.1, pp.~4--5]{ib:ho7214}.

The torsor is trivial, hence the datum up to change
of section is a normalized symmetric polynomial
\(2\)-cocycle modulo coboundaries. Work one homogeneous
degree \(n\geq2\) at a time. Differentiate
\[
       c(x,y)+c(x+y,z)=c(x,y+z)+c(y,z)
\]
in \(z\) at zero. With \(a=[x^{n-1}y]c\) this gives
\[
       \partial_2 c(x,y)
            =a\big((x+y)^{n-1}-y^{n-1}\big).
\]
If \(p\nmid n\), subtract \(a/n\) times
\((x+y)^n-x^n-y^n\) to make \(a=0\). For \(n=p\)
subtract \(-a c_p\) instead. For \(p\mid n,\ n>p\),
the coefficient of \(x^{n-p}y^{p-1}\) on the left
is zero. On the right it is \(a\), since
\(\binom{n-1}{p-1}=1\) in \(k\). Hence \(a=0\)
already. When \(a=0\) both derivatives are zero by
symmetry. The cocycle is a polynomial in \(x^p,y^p\),
and the polynomial in these two variables satisfies
the same cocycle identity. Descending in degree proves
generation, since a coboundary stays a coboundary under
this substitution. Each \(c_p^{p^i}\) is nonzero
of degree \(p^{i+1}\) and all homogeneous coboundaries
of that degree vanish. This proves independence.

Pushout by \(F\) shifts \(i\) to \(i+1\) and raises
coefficients to \(p\). Pullback by \(F\) makes the
same shift leaving coefficients alone. The actions
on \(\Hom(U,U)=k[F]\) have the same description.
Now use
\[
        0\longrightarrow N\longrightarrow U
                    \xrightarrow{F} U\longrightarrow0 .
\]
On applying \(\Hom(U,-)\), injectivity of \(F_*\) on
\(E(U,U)\) gives \(E(U,N)=k\), the constant coefficient
in \(k[F]/F k[F]\). Its class \(a\) is represented
by \(z^p=ax\). In the other variable exactness gives
an injection
\[
       E(U,U)/F^*E(U,U)\lhook\joinrel\longrightarrow E(N,U).
\]
The next term is \(\Ext^2(U,U)\). This
is the distinction made in the second reading
of \cite[C16]{ib:sa19-check}.
Surjectivity here follows from
Lemma~\ref{ib:height-defect}. The restriction of \(e\)
is nonzero by the injection and generates the line
for pushout along scalars on \(U\).

Finally apply \(\Hom(N,-)\) to the same sequence.
The Frobenius pushout on \(\Hom(N,U)=k\) is zero.
It is also zero on \(E(N,U)\), since \(F_*e=F^*e\)
and \(F\) kills \(N\). We obtain
\[
        0\longrightarrow k\longrightarrow E(N,N)
                \longrightarrow E(N,U)\longrightarrow0 .
\]
The first copy is given by \(z^p=ax\) on \(x^p=0\).
A lift of \(e|_N\) is the subgroup of \(W_2\) with
both coordinates killed by Frobenius. Indeed
\(c_p(x,y)^p=0\) there, and pushing the kernel into
\(U\) recovers the restricted extension. Pushing this
lift out by the scalars on its kernel gives an additive
splitting. Thus \(E(N,N)=k^2\) additively. Under pushout
by \(\lambda\) the first coordinate \(a\) changes to
\(\lambda^p a\) and the second to \(\lambda\) times
itself. The first rule follows by sending \(z\) to
\(\lambda z\).

In the calculation by finite Dieudonn\'e modules
\cite[C8]{ib:sa19-check}, using
\cite[III, \S\S6--7]{ib:demazure-pdiv}, both \(F\) and \(V\)
send a lift of a generator of the quotient into the
submodule and kill the submodule. Hence \(p=FV\)
kills the whole module, which is therefore a vector
space. Neither of the two coefficients of \(F,V\)
changes on adding a multiple of the submodule generator
to the lift, and \(FV=VF=0\) imposes no further
condition. Both descriptions concern extensions with
specified ends. For example, in the first family
above, all \(a\ne0\) give the same isomorphism type
\(\alpha_{p^2}\) of middle group.

\subsection{The abelian row and the multiplicative pairing}
\label{ib:abelian-row}

The row denoted by \(\mathrm{Ab}\) on the sheet admits
a short derivation. Every \(U\)-torsor on \(A\) is
primitive. By the K\"unneth formula a class of degree
one for the structure sheaf on \(A^2\) is determined
by its restrictions to the two axes. For \(T\), the
primitive line bundles are the algebraically trivial
ones. Indeed the condition in \eqref{ib:primitive-condition}
implies invariance of the class under every translation,
and conversely the theorem of the square and the seesaw
principle give that condition for a translation-invariant
class. These are precisely the points of \(\operatorname{Pic}^0\)
for an abelian variety. In both cases the needed maps
on powers of \(A\) are constant by properness and
geometric connectedness. Proposition~\ref{ib:primitive-rigid}
thus recovers
\[
           E(A,U)=H_A,\qquad E(A,T)=A^\vee(k).
\]
See Serre \cite[VII, Theorems~5--7]{ib:serre-gacc}
and the Barsotti--Weil formula
\cite[VIII, 3.7, (3.7.1)]{picard:SGA7}. For arbitrary
bases compare \cite[Theorem~A]{ib:ribeiro-rosengarten}.

For \(X=A\) or \(T\) apply \(\Hom(-,Y)\) to the
sequence of multiplication by \(n\) on \(X\). We get
\begin{equation}\label{ib:kummer-source}
 E(X,Y)[n]\ \simeq\
 \Hom(X[n],Y[n])\big/\Hom(X,Y)|_{X[n]} .
\end{equation}
The map from the right is pushout of the sequence.
In particular for \(Y=J\) killed by \(n\) and finite,
every class occurs and every map \(X\to J\) is zero.
This proves the entries \(h_J\). The notation with
\(T(A)\) on the sheet can be read using the inverse
system of all the \(A[n]\), with maps \([d]\) from
level \(nd\) to \(n\). Indeed any map from level \(m\)
to \(J\) can be taken to level \(mn\), where it kills
\(n A[mn]=A[m]\) and factors uniquely through \(A[n]\).
Taking just the geometric points loses both connected
targets in the table.

For \(Y=B\) every class in \eqref{ib:kummer-source}
at level \(n\) persists at level \(nd\) by the map
specified before \eqref{ib:ext-matrix}. Compare the
two multiplication sequences, with \([d]\) on the
middle term and the identity on the quotient.
Every extension class is killed by some \(n\). Here
is the argument of \cite[8.18--8.23]{ib:milne-groups}.
The middle group \(D\) is smooth and connected since
it is a \(B\)-torsor over \(X\). Its generic fibre has
a point over a finite separable extension of \(k(X)\),
say of degree \(n\). Sum the differences from its
\(n\) conjugates to get a map to \(B\) on this fibre,
defined over \(k(X)\), transforming by \([n]\) under
translation by \(B\). The rational map \(D\dashrightarrow B\)
extends everywhere by Weil's extension theorem. After
normalization at zero it is a homomorphism by rigidity,
and its restriction to \(B\) is \([n]\). Thus pushing
out by \([n]\) splits the extension. This proves the
formula for \(R_{A,B}\). The argument gives torsion,
with no uniform bound on the annihilator asserted.

Any homomorphism from \(T\) or \(U\) to \(B\) is zero.
Its image is both affine, as a quotient of an affine
group \cite[5.29]{ib:milne-groups}, and proper. It is
also smooth and connected, hence trivial. This proves
the formula for \(Q_B\). For \(X=T,U\) the coefficient
sequence of multiplication by \(n\) gives
\begin{equation}\label{ib:kummer-target}
     E(X,B[n])\ \xrightarrow{\ \sim\ }\ E(X,B)[n].
\end{equation}
The inclusion of coefficients induces the inclusion
of torsion subgroups. These are the transition maps
for the two direct limits on scan~164. For \(U\)
the stages divisible by \(p\) already give the whole
group since \(pU=0\). This verifies the reduction
of \cite[C16]{ib:sa19-check} and explains the limit
without interchanging a derived functor and a colimit.

Matsumura and Miyanishi
\cite[(5.3)--(5.6), Theorems~4--5 and Lemma~4]{ib:mm-dualities}
identify \(Q_B\) with the continuous character group
of \(\varprojlim_n B^\vee[n](k)\), with values in
\(\mathbf Q/\mathbf Z\) given the discrete topology.
At level \(n\), \eqref{ib:kummer-source} for \(B,T\)
identifies a point of \(B^\vee[n](k)\) with a character
\(b\colon B[n]\to\mu_n\). Pair \(a\colon\mu_n\to B[n]\)
with \(b\) by
\[
          b a=[r]\ \text{on }\mu_n,\qquad
                  (a,b)_n=r/n\bmod\mathbf Z .
\]
This pairing is perfect. By finite Cartier duality
it is composition through \(B[n]^D\) from and to
\(\mathbf Z/n\). Maps from the constant group land
in the reduced subgroup. Maps to it factor through
the component group, which is identified with that
reduced subgroup over \(k\). Composition therefore
gives ordinary evaluation on a finite abelian group
killed by \(n\), with values in
\((\tfrac1n\mathbf Z)/\mathbf Z\).

In the decomposition on p.~459 of
\cite{ib:mm-dualities} just below (5.6), the exponent
of the constant factor of order \(q=p^s\) should be
\(f\) for \(p^f=\#B[p](k)\). The printed \(2f\)
would already give \(p^{2f}\) geometric points at
\(s=1\). Indeed \([p]\) maps \(B[p^{s+1}](k)\)
onto \(B[p^s](k)\) with kernel \(B[p](k)\), so the
order is \(p^{sf}\), and the elementary divisors
are \(f\) copies of \(p^s\). The prime-to-\(p\) factor
has the usual rank \(2\dim B\). The composition proof
of perfectness works unchanged.

For \(b'\) at level \(nd\), multiplication by \(d\)
on its class corresponds to restriction to \(B[n]\).
This follows by comparing multiplication sequences
with the inclusion on their kernels, identity in the
middle and \([d]\) on the quotients. Thus \(b'\)
paired with the image of \(a\) gives \([dr]\) on
\(\mu_{nd}\) if \(b'|_{B[n]}\,a=[r]\). The fractions
agree. The transition maps on the point groups are
surjective and every continuous character factors through
a finite level, proving the assertion.

We can now read the first entry in the abelian column.
The expression \(E(T,B[p])\) written there is
\(\Hom(M,B[p])\) by \eqref{ib:kummer-source}. Restriction to \(M\) with coefficient
\(B[p]\) is injective, since its kernel is the image
of pullback by \([p]\) on \(T\), which acts by zero.
On changing the coefficient to \(B\) every restricted
class vanishes by Lemma~\ref{ib:height-defect}.
More precisely,
\[
      \Hom(M,B)\ \xrightarrow{\ \sim\ }\ E(M,B[p])
\]
by the coefficient sequence, since \(p\Hom(M,B)=0\).
For an ordinary elliptic curve \(\Hom(M,B[p])\)
has order \(p\), by the pairing and self-duality of
the curve. All \(p\) classes therefore survive restriction
with finite coefficient and coalesce on changing the
coefficient. This answers the opening question.

\subsection{The additive pairing and restriction to the first kernel}
\label{ib:additive-pairing}

For the additive group the analogous comparison turns
on Frobenius. Matsumura and Miyanishi
\cite[Theorems~1--3, pp.~451--456]{ib:mm-dualities}
construct a duality between two spaces of extensions
using the universal vector extension and their formula
(3.6), for which they cite Rosenlicht
\cite[p.~707]{ib:rosenlicht58-vector}. Miyanishi
\cite[introduction and III, \S\S3--4]{ib:miyanishi-linear}
also treats the passage to formal groups and credits
Oort \cite{ib:oort-cgs} for the calculation of \(E(U,B)\).
We give the argument in terms of finite group schemes
to compute the restriction on the same coordinates.

\begin{proposition}\label{ib:mixed-restriction}
There is a perfect natural pairing of \(k\)-spaces
\[
           E(U,B)\times E(B,U)\longrightarrow k,
           \qquad
           \langle F^*v,w\rangle^p=\langle v,F_*w\rangle ,
\]
where the scalar actions are pullback and pushout on
\(U\), respectively. Restricting to \(N\subset U\)
in the first variable and pushing out by \(N\subset U\)
in the second gives a perfect pairing
\[
                  E(N,B)\times E(B,N)\longrightarrow k .
\]
More precisely the spaces in this last pairing are the
cokernel of \(F^*\) and the kernel of \(F_*\), respectively.
\end{proposition}

\begin{proof}
Put \(D=B^{(1/p)}\), so \(D^{(p)}=B\), and use
Verschiebung to form the exact sequence
\begin{equation}\label{ib:V-kernel}
        0\longrightarrow K\longrightarrow B
                    \xrightarrow{V_D}D\longrightarrow0 .
\end{equation}
Recall that \(V_D F_D=[p]\), so \(V_D\) is surjective
and its kernel is finite since \(F_D V_D=[p]\) also.
We use naturality of \(V\), its vanishing on \(U\),
and its exchange with \(F\) under finite duality
\cite[VII A, 4.3.1--4.3.3]{ib:gabriel-viia}.
Compare \cite[Chapter~4, Verschiebung and finite
Cartier duality]{ib:height-IIA}.

First, there are two isomorphisms
\[
     E(U,K)\xrightarrow{\ \sim\ }E(U,B),
      \qquad W=\Hom(K,U)\xrightarrow{\ \sim\ }E(D,U).
\]
For the first, the kernel vanishes since
\(\Hom(U,D)=0\), and \((V_D)_*\) kills every extension
of \(U\) by \(B\). Indeed, for a middle group \(J\),
Verschiebung \(J\to J^{(1/p)}\) induces zero on the
quotient \(U\). It therefore gives a map \(J\to D\)
extending \(V_D\) on \(B\). For the second, push
\eqref{ib:V-kernel} out by a map from \(K\) to \(U\).
The kernel vanishes since \(\Hom(B,U)=0\), and the
pullback by \(V_D\) of every extension of \(D\) by
\(U\) splits. For such an extension with middle group
\(J'\), Verschiebung \(J'^{(p)}\to J'\) kills the
kernel \(U^{(p)}\) and thus supplies the required lift
\(B\to J'\) of \(V_D\).

We have \(\dim W=\dim H_D=\dim B=g\).
Moreover \(K^{(p)}\) is the kernel of \(V_B\), so
\(V_K=0\) by naturality. It follows that \(K^D\),
where the superscript now denotes Cartier duality,
has height at most one. By the proof of
Theorem~\ref{ib:cotangent-height}, the coordinate ring
of \(K\) is the restricted enveloping algebra of
\(\Lie(K^D)\). The latter is exactly the space \(W\)
of primitive elements of \(\mathcal O(K)\), and its
power is \(x\mapsto x^p\). In a basis \(x_1,\ldots,x_g\)
write \(x_i^p=\sum_j c_{ij}x_j\), \(C=(c_{ij})\).
Using columns of coordinates and square brackets
for entrywise powers gives the presentation
\begin{equation}\label{ib:additive-polynomial}
  0\longrightarrow K\xrightarrow{x}U^g
     \xrightarrow{\ \Phi\ }U^g\longrightarrow0,\qquad
              \Phi(t)=t^{[p]}-Ct .
\end{equation}
Indeed the defining equations of the kernel are
precisely the restricted enveloping relations.
The map \(\Phi\) is finite faithfully flat. Over the
target ring the monomials \(\prod t_i^{a_i}\),
\(0\leq a_i<p\), form a basis. Successively eliminate
\(t_i^p\) using \(t_i^p=y_i+\sum_jc_{ij}t_j\).
This decreases total degree in \(t\), and simultaneous
reductions at distinct indices agree by replacing
both factors in their product.

Apply \(\Hom(U,-)\). On \(E(U,U)^g\) the map
\(\Phi_*\) is injective since its Frobenius term
raises the highest index of a nonzero vector by one
and its linear term cannot. Thus
\[
       E(U,B)\simeq E(U,K)
           \simeq k[F]^g/\Phi_* k[F]^g .
\]
Every class has a unique representative \(vX\) for
\(v\in k^g\) and \(X\) the coordinate of \(U\).
Indeed subtract \(\Phi(bX^{p^{i-1}})\) to cancel
a highest term \(b^{[p]}X^{p^i}\), \(i\geq1\).
Every nonzero image has degree at least \(p\).
Precomposition by a scalar acts as that scalar on \(v\).
The single reduction of \(vX^p\) gives
\[
                      F^*v=Cv^{[1/p]} .
\]

To identify the pairing, pull \eqref{ib:additive-polynomial}
back by \(vX\) and push out by \(K\to B\). Equivalently
pull back the extension of the last \(U^g\) by \(B\)
whose middle group is
\[
          (B\times U^g)/\{(s,-x(s))\mid s\in K\}.
\]
Viewed over \(D\) by \eqref{ib:V-kernel}, the very
same group is the universal vector extension of \(D\).
Indeed pushout by any linear form on the vector kernel
gives the class of the corresponding element of \(W\),
and the assertion for a vector target follows coordinate
by coordinate. This realizes the two sequences
(3.4)--(3.5) of \cite{ib:mm-dualities} together.
In particular the Hom used to evaluate a vector
against a form in (3.3) is linear Hom. Group
homomorphisms from \(U\) to itself would give \(k[F]\).

Under a change of basis \(x'=Rx\), the map on
the last vector group is \(R^{[p]}\), since
\(C'R=R^{[p]}C\). Hence \(v\) pairs by ordinary
evaluation with
\(W^{(p)}=E(B,U)\), the Frobenius twist of \(E(D,U)\).
The same equation for the rectangular matrix of
pullback of primitive elements along \(K_B\to K_{B'}\)
shows naturality for a homomorphism \(B\to B'\).
If the coefficient column of an element of \(W^{(p)}\)
is \(w\), Frobenius pushout sends it to
\((C^{[p]})^{\mathsf t} w^{[p]}\), since in \(W\)
it sends \(x_i\) to \(x_i^p\). Thus
\[
          (w^{\mathsf t} C v^{[1/p]})^p
                        =(w^{[p]})^{\mathsf t}C^{[p]}v .
\]
This proves the first pairing, with its power of \(p\).

Finally \(E(B,N)\) maps isomorphically to
\(\ker F_*\) since \(\Hom(B,U)=0\).
The source sequence for \(N\) injects
\(\coker F^*=k^g/Ck^g\) into \(E(N,B)\).
Its dimension is \(\dim\ker C\), which by
\eqref{ib:additive-polynomial} is \(\dim_k\Hom(N,K)\).
In fact a homomorphism \(N\to U^g\) is linear
and the Frobenius term vanishes on \(N\).
Every map \(N\to B\) factors through \(K\) by
naturality of Verschiebung on its inverse twist.
Thus the dimension is \(a(B)\), and the injection is
surjective by Lemma~\ref{ib:height-defect}, with
the pullback action of scalars there. The second
pairing follows since the annihilator of the image
of \(F^*\) is exactly \(\ker F_*\).
\end{proof}

This proves the last remaining entries in
\eqref{ib:ext-matrix}. On the second line of scan~164
the subscript on the abelian coefficient is uncertain
between \(p\) and \(\nu\). If it is \(p\), the expression
\(E(U,B[p])\) there gives a space of dimension \(\dim B\)
mapping onto the requested one of dimension \(a(B)\).
It gives an isomorphism by restriction and change of
coefficient exactly when \(F_*\) on \(H_B\) vanishes.
For an ordinary elliptic curve it maps a line to zero.
For a supersingular elliptic curve it is an isomorphism
of lines. This test of the proposed
formula does not decide the reading of the subscript.

\subsection{The cancelled note on degree two}
\label{ib:ext-degree-two}

At the foot of scan~164 the paired edition reads
\(\Ext^2(T,T)\ne0\) in a line struck through.
An earlier reading \cite[scan~164, lower block]{ib:43-early}
also considered \(U\) for the first argument. The
continuation is covered. We treat both possibilities,
without treating the cancellation as a conjecture.
Here are two degree-two calculations in
the algebraic category used in \eqref{ib:ext-matrix}.
The second also explains why the abelian square in
degree one is useful.

\begin{proposition}\label{ib:torus-two}
In this category \(\Ext^2(T,T)=\Ext^2(U,T)=0\).
\end{proposition}

\begin{proof}
Every epimorphism \(G\to T\) admits a lift of some
\([n]\colon T\to T\) with \(n>0\). Indeed \(G^0_{\rm red}\)
still maps onto \(T\), since the quotient is finite
and a proper subgroup of \(T\) would be finite.
By Barsotti--Chevalley its connected smooth affine
part must map onto \(T\), since otherwise the map
would factor through an abelian variety after dividing
the target by a finite subgroup. This affine part
splits as the product of a torus and a unipotent group
\cite[8.27, 16.13 and 16.15]{ib:milne-groups}.
The latter has no characters. Restrict on the split
torus to a factor with nonzero exponent and invert
if necessary.

Now any two-extension dies on pulling back along the
last epimorphism in it, hence under some \([n]\).
But the kernel of multiplication by \(n\) on
\(\Ext^2(T,T)\) is the image of \(E(\mu_n,T)\).
This is zero for prime \(n\) by the table and
\(\mu_\ell\simeq L\), and for all \(n\) by successive
use of the sequences with kernels \(\mu_\ell\) or
\(\mu_p\).

For a last epimorphism \(G\to U\), the same argument
gives a smooth connected affine subgroup mapping onto
\(U\). This time the torus has zero image. Choose the
unipotent factor \(H\) and put \(J=\ker(H\to U)\).
The given class dies over \(H\) since \(H\to U\)
lifts to \(G\). Hence it comes from \(E(J,T)\).
Any such extension has affine middle group. In its
decomposition into unipotent and multiplicative factors,
the latter maps trivially to \(J\), hence equals the
given \(T\). The unipotent factor therefore splits
the extension, as required.
\end{proof}

\begin{theorem}[Oort and Oda]\label{ib:abelian-two}
For abelian varieties \(A,B\) over \(k\) one has
\(\Ext^2(A,B)=0\) in commutative algebraic groups.
\end{theorem}

\begin{proof}
Oort and Oda \cite[pp.~81--87]{ib:oort-oda}
reduce to surjectivity of restriction to \(A[p]\).
After isogenies they work with the simple slopes and
construct the extensions from a higher finite kernel
of \(A\). We keep this last construction and use
Milne's shorter argument
\cite[Theorem~2, pp.~440--441]{ib:milne70}. We detail
the lifting of his pairs of operators
\cite[p.~71, (P1)--(P3)]{ib:milne68} and how to get
the required homomorphism at a finite level.

First every class is torsion. In a splice with
intermediate group \(C\) the first short extension
has class in \(E(C,B)\). Its restriction to
\(C^0_{\rm red}\) is torsion by the generic torsor
argument in \S\ref{ib:abelian-row}, which used only
smoothness and connectedness of the quotient.
Some multiple therefore comes from \(E(C/C^0_{\rm red},B)\),
killed by the order of the finite quotient.
Now for any prime \(r\) there is an exact sequence
\[
  E(A,B)\longrightarrow E(A[r],B)\longrightarrow
           \Ext^2(A,B)\xrightarrow{r}\Ext^2(A,B).
\]
For \(r\ne p\) the second group vanishes by the
constant rows. Let \(r=p\) and take an extension of
\(A[p]\) by \(B\). Taking its kernel of multiplication
by \(p\) gives an extension of \(A[p]\) by \(B[p]\)
killed by \(p\). Indeed one can adjust lifts by local
\(p\)-division in \(B\). Pushing out by \(B[p]\to B\)
recovers the initial extension.

Use contravariant Dieudonn\'e modules over \(W=W(k)\),
with Witt Frobenius \(\sigma\). We recall the exact
inputs from \cite[III, \S\S6--8, pp.~65--72 and IV,
\S\S1, 4]{ib:demazure-pdiv}. Finite commutative group
schemes of \(p\)-power order over a perfect field
correspond by an exact anti-equivalence to finite
length \(W\)-modules with \(\sigma\)-linear \(F\) and
\(\sigma^{-1}\)-linear \(V\), \(FV=VF=p\).
The \(p\)-divisible groups of \(A,B\) give finite free
modules \(M_A,M_B\) with these operators. Reduction
modulo \(p^j\) gives the modules of their \(p^j\)-kernels,
with restriction given by reduction and the map dual
to \([p^i]\colon A[p^{i+j}]\to A[p^j]\) given by
multiplication by \(p^i\). Thus the finite extension
just obtained has module
\begin{equation}\label{ib:finite-module-extension}
  0\longrightarrow M_A/p\longrightarrow L_1
             \longrightarrow M_B/p\longrightarrow0
\end{equation}
and \(pL_1=0\).

We claim that this is the reduction of an extension
of \(M_B\) by \(M_A\). Write the operators linearly
as \(F\colon M^{(\sigma)}\to M\) and
\(V\colon M\to M^{(\sigma)}\). For each end choose
bases on \(M^{(\sigma)}\) and \(M\) independently
putting \(F\) in elementary divisor form. Its diagonal
entries are \(p^a\) with \(a=0,1\), since \(pM\subset FM\).
Then \(V\) has entries \(p^{1-a}\). Split
\eqref{ib:finite-module-extension} as vector spaces,
and use also its twisted splitting. The upper right
blocks of \(F,V\) have entries \(u,v\) in corresponding
positions. For a row of exponent \(a\) and a column
of exponent \(b\), the relations are
\[
          p^a v+u p^{1-b}=0,\qquad
          p^{1-a}u+v p^b=0\pmod p .
\]
They lift simultaneously over \(W\). For \(a=b=0\)
choose any lift of \(u\) and put \(v=-pu\). For
\(a=b=1\) lift \(v\) and put \(u=-pv\). For \(a\ne b\)
lift \(u\) and put \(v=-u\). In each case the
residues agree with both given entries. This yields
the claimed extension with middle lattice \(L\) and
projection \(\pi\colon L\to M_B\).

The Dieudonn\'e--Manin theorem over the algebraically
closed field splits this sequence after inverting \(p\)
\cite[IV, \S4, pp.~81--85]{ib:demazure-pdiv}.
Here a section commuting with \(F\) commutes also with
\(pF^{-1}=V\). Algebraic closure enters, for example,
when two equal slopes require solving a difference
equation with residue equation \(x^{p^d}-x=c\) in the
proof of Lemma~1 there. Clearing denominators supplies
a map \(s\colon M_B\to L\) commuting with the operators
and satisfying \(\pi s=p^j\) for some \(j\geq1\).

For \(y\in M_B\) choose a lift \(l\in L\). Put
\[
          h(y)=p^j l-s(y)\pmod {p^j M_A}.
\]
It is independent of \(l\) and defines a map
\(M_B/p^j\to M_A/p^j\) respecting both operators.
The extension \(L\) is the pullback of multiplication
by \(p^j\) with cokernel \(M_A/p^j\) along the composite
\(M_B\to M_B/p^j\xrightarrow{h}M_A/p^j\). Indeed its
map to that pullback sends
\(l\) to \((p^j l-s(\pi l),\pi l)\) and is the identity
on the two ends.

For the comparison at finite level take the pullback
of \eqref{ib:finite-module-extension} along
\(M_B/p^{j+1}\to M_B/p\). It is isomorphic to the
pullback of
\[
        0\to M_A/p\xrightarrow{p^j}M_A/p^{j+1}
                             \to M_A/p^j\to0
\]
along \(M_B/p^{j+1}\to M_B/p^j\xrightarrow{h}M_A/p^j\).
Indeed an element of the first middle term is a
compatible pair \((l\bmod pL,y\bmod p^{j+1}M_B)\).
Choose representatives with \(\pi l=y\), possible by
adjustment in \(pL\). Send it to
\[
    \big(p^j l-s(y)\bmod p^{j+1}M_A,\ y\bmod p^{j+1}M_B\big).
\]
A change of the representatives changes the first
expression before reduction by an element of
\(M_A\cap p^{j+1}L=p^{j+1}M_A\). The extra level on
\(M_B\) ensures this even for \(s\) with nonzero
reduction. The map respects the operators and induces
the identity on the ends.

For example, even with \(M_A=M_B=W\) and
\(F=\sigma,\ V=p\sigma^{-1}\), take the split lattice
\(L=W^2\), with second projection, and
\(s(y)=(y,p^j y)\). Then \(h=-1\) modulo \(p^j\).
At level \(j\) the pullback of the split sequence
\eqref{ib:finite-module-extension} would be split.
But pulling the sequence with middle term \(W/p^{j+1}\)
back by \(-1\) gives a nonsplit extension of
\(W/p^j\) by \(W/p\), already as \(W\)-modules.
This is why the comparison used one more level.

Return to group schemes. The two pullbacks just
compared correspond to pushing out the given finite
extension into \(B[p^{j+1}]\) and to pushing out
\[
       0\to A[p^j]\to A[p^{j+1}]
                       \xrightarrow{p^j}A[p]\to0
\]
by the morphism \(A[p^j]\to B[p^j]\subset B[p^{j+1}]\)
corresponding to \(h\). This last sequence is the
restriction to \(A[p]\) of multiplication by \(p^j\)
on \(A\). Pushing further to \(B\) proves the desired
surjectivity. Hence multiplication by every prime
on \(\Ext^2(A,B)\) is injective, proving the theorem.
\end{proof}

The field and category enter at different places.
For the field compare the remark of Oort and Oda
\cite[p.~87]{ib:oort-oda} on the prime field. For
the category, an algebraic two-extension has both
middle terms represented by algebraic groups. There
is no such condition in sheaf Ext. For example, for
an abelian scheme \(A\) over \(S\) and a scheme
\(Z\to S\), Ribeiro and Rosengarten
\cite[Corollary~4.2 and Theorem~4.3]{ib:ribeiro-rosengarten}
give the fppf formulas
\[
  \begin{aligned}
    \Ext^2_Z(A_Z,\mathbb G_a)&=H^1(Z,\Lie(A_Z^\vee)),\\
    \Ext^2_Z(A_Z,\mathbb G_m)&=H^1(Z,A_Z^\vee).
  \end{aligned}
\]
The two associated extension sheaves vanish.
In the first calculation the Breen--Deligne resolution
reduces the affine case in degree two to the absence of
primitives in \(\bigwedge^2 H^1(A,\mathcal O_A)\)
and the low-degree differentials on constants and
degree-one classes. Indeed the mixed component of
the coproduct sends \(x\wedge y\) to
\(x\otimes y-y\otimes x\), a split injection in a
local basis even in characteristic two.

For the multiplicative calculation their Lemmas~4.4--4.6
first exclude torsion in the sheaf by finite duality
and then test torsion over completed local rings,
using the additive calculation for a square-zero ideal.
In the completion step one must distinguish triviality
at each finite level from compatible triviality.
Kresch and Mathur \cite[Propositions~3.2 and~5.3]{ib:km-gerbes}
give formal injectivity for gerbes and comparison for
line bundles on a proper scheme over a complete noetherian
ring. These are applied to the powers of the abelian
scheme. The passage from formal extensions to the
inverse limit uses smoothness of the dual abelian scheme
to kill the derived limit in degree one
\cite[Corollaries~5.3 and~5.5]{ib:ribeiro-rosengarten}.
After noetherian approximation, torsion over a residue
field thus gives torsion over the completion, which
descends to a smooth neighbourhood by Popescu's theorem.
This addresses a different degree-two question from
either algebraic calculation above. No vanishing in
all higher degrees follows.

\section{Ext on thickenings and the duality diagrams}
\label{ib:ext-support}

Before the table of group homomorphisms on cote~43,
scan~162, the opening words finish an argument about modules
on a scheme. The formula just proved there occurs
also on scan~125 of the same cote, in a diagram with
the word \emph{dual} beside it. On one side one
passes to a union, allowing larger and larger powers
of an ideal to annihilate a section. On the other
one must give compatible values at \emph{every} order.
The second operation gives formal completion.
Here the groups in the table play no part. The
change of category on this leaf matters even for
the meaning of an extension.

We use \(\Ext\) of modules on the Zariski site here.
For a locally closed subset \(Y\) of \(X\),
\(\Ext^i_Y(X;F,G)\) denotes the right derived functor
in \(G\) of sections with support in \(Y\) of
\(\mathcal H om_{\mathcal O_X}(F,G)\). For closed
\(Y\) these sections are the maps vanishing outside
\(Y\). For general \(Y\) first restrict to an open in
which it is closed. Underlining \(\Ext\) means that
we take the sheaf of such sections before deriving.
Equivalently, sheafify the groups obtained over opens
\cite[VI.1.1--2]{ib:sga2}. We use \(Y\) for the closed
set in both formulas of scan~161, where two letters
are superposed \cite[scans~161--162]{ib:43-early}.

\begin{theorem}[Grothendieck]\label{ib:support-limit}
Let \(X\) be locally noetherian and let \(Y\) be cut
out by the coherent ideal \(\mathcal J\).
Let \(F\) be coherent and \(G\) quasi-coherent.
Write \(F_n=F/\mathcal J^n F\), \(n\ge1\).
Then \(\underline{\Ext}^i_Y(F,G)\) is quasi-coherent,
and the natural maps give
\[
  \varinjlim_n\underline{\Ext}^i_{\mathcal O_X}(F_n,G)
        \xrightarrow{\ \sim\ }\underline{\Ext}^i_Y(F,G).
\]
If \(X\) is noetherian we also have
\[
  \varinjlim_n\Ext^i_{\mathcal O_X}(X;F_n,G)
        \xrightarrow{\ \sim\ }\Ext^i_Y(X;F,G).
\]
The groups on the left are computed on the ambient
scheme, even though their first arguments come from
the thickenings. The transition is pullback along
\(F_{n+1}\twoheadrightarrow F_n\).
\end{theorem}

\begin{proof}
We follow the proof begun on scan~161 and given in
\cite[VI.1.6, 2.1--3]{ib:sga2}. See also
\cite[C7]{ib:sa19-check} and
\cite[calculation~54]{ib:second-picard}.
Precompose with the quotient \(F\to F_n\) in
degree zero and apply this construction to an
injective resolution of \(G\). The image consists
of maps supported on \(Y\). Exactness of filtered
colimits gives the comparison in every degree.

On an affine open put \(X=\operatorname{Spec}A\)
and use \(J,M,N\) for the ideal and the two modules.
A map \(M\to N\) vanishes off \(V(J)\) precisely
when each value is killed by a power of \(J\).
Indeed localize at a finite list of generators and
take a power large enough that every monomial of that
degree contains one of the resulting annihilating
powers. Finiteness of \(M\) then gives one exponent
for the whole image. Thus
\[
 \varinjlim_n\operatorname{Hom}_A(M/J^nM,N)
    =\operatorname{Hom}_A(M,\Gamma_J N),
 \qquad
 \Gamma_J N=\bigcup_n N[J^n].
\]

Here is the point of the last assertion on scan~162.
For injective \(Q\), the module \(\Gamma_J Q\) is
injective \cite[IV, Corollary~2.2]{ib:sga2}.
Indeed a map from an ideal \(L\subset A\) to
\(\Gamma_J Q\) kills \(J^b L\) for some \(b\).
By Artin--Rees \cite[Tag~00IN]{picard:Stacks},
\(L\cap J^c\subset J^bL\) for \(c\) large.
Extend by zero on \(J^c\), then from \(L+J^c\)
to \(A\) using injectivity of \(Q\). The resulting
map lands in \(Q[J^c]\), which proves the assertion
by Baer's criterion.

The higher local cohomology sheaves of \(\widetilde Q\)
with support in \(Y\) vanish. In fact on the affine
they correspond to the modules
\(\varinjlim_n\Ext_A^j(A/J^n,Q)\), by
\cite[II.4--6, 9 and 11]{ib:sga2}, and in degree
zero the module is \(\Gamma_J Q\).
Consequently the spectral sequence
\[
 \Ext^u_{\mathcal O_X}(X;F,\mathcal H^v_Y(G))
          \ \Longrightarrow\ \Ext^{u+v}_Y(X;F,G)
\]
has just its degree-zero term when \(N=Q\).
Indeed Ext from a finite module to a quasi-coherent
module on the affine is computed by a free resolution
of the source with terms of finite rank. Its sheaf Hom
complex has quasi-coherent terms acyclic for sections.
Thus both sides of the comparison are effaced in
positive degrees by embedding the second module into
an injective. This proves the affine assertion in
all degrees. Applying it on each affine open proves
the sheaf assertion. The terms on the left there are
quasi-coherent by the same finite-rank resolutions.

Finally compare the local-to-global spectral sequences
with initial terms
\[
 H^u(X,\underline{\Ext}^v_{\mathcal O_X}(F_n,G)),
 \qquad
 H^u(X,\underline{\Ext}^v_Y(F,G)).
\]
On a noetherian space all opens are quasi-compact,
so cohomology commutes with the filtered colimit
\cite[II, Lemma~7]{ib:sga2},
\cite[Tag~01FF]{picard:Stacks}. The sheaf
assertion identifies the initial terms after passage
to the limit. The filtrations in each total degree
are finite. This proves the global assertion.
\end{proof}

Thus one uses the comparison numbered 2 on scan~161
to deduce 1 in the global case. The sentence about the spectral
sequence on the sheet puts them in the opposite order.
Here the local statement is needed first. Scan~125 uses also \(Z\subseteq Y\) closed.
The formula for support in \(Y\setminus Z\) follows
by using \(X\setminus Z\) as ambient scheme, with
both arguments restricted there. For the other order
\(Y\subseteq Z\) on scan~123 the terms with supports
\(Y,Z,Z\setminus Y\) occur successively in the long
exact sequence \cite[VI, Theorem~1.8]{ib:sga2}.

The case \(F=\mathcal O_X\) gives a reading of
the depth argument in Proposition~\ref{ib:lef-depth}. For example \(H^1_Y(X,G)=0\)
on a noetherian \(X\) says that each extension of an
individual \(\mathcal O_X/\mathcal J^n\) by \(G\)
splits on pulling it back from some larger order.
The required order can depend on the class.
Even the degree-zero comparison can fail globally
on a locally noetherian scheme. Take the disjoint
union of copies of \(\operatorname{Spec}k[t]\)
indexed by \(j\ge1\), with \(\mathcal J=(t)\).
Take \(F=\mathcal O_X\) and on component \(j\) use
\(G=\mathcal O/(t^j)\). Sending \(1\) to \(1\) on
every component gives a supported map, with no
common exponent.

\subsection{Which Hom commutes with the limit?}

Over a noetherian ring, the direct limit in
Theorem~\ref{ib:support-limit} is also called
generalized local cohomology. For the formulation
of Herzog and its identification for finite first
argument with
\(H^i(\mathrm R\Gamma_J\,\mathrm R\operatorname{Hom}_A(M,N))\),
see Freitas, Jorge-P\'erez, Miranda-Neto and Schenzel
\cite[1.1--1.5]{ib:fjms}. For an infinite first
argument one must distinguish the two module formulas
and the sheaf problem.

Take \(A=k[[t]]\), \(K=k((t))\), \(E=K/A\)
and \(x=(t)\) on \(X=\operatorname{Spec}A\). The
example of \cite[D18]{ib:43-dvr}, taken up in
\cite[\S10]{ib:sa19-support} and
\cite[calculation~56]{ib:second-picard}, gives the
directions of both transitions on scan~125. The resolution
by multiplication by \(t^n\) gives
\[
           \Ext_A^1(A/t^n,A)=A/t^n .
\]
The quotient \(A/t^{n+1}\to A/t^n\) lifts to the
identity in degree zero and multiplication by \(t\)
on the relations. Thus the transition on \(\Ext^1\)
is multiplication by \(t\). The maps
\(a\bmod t^n\mapsto a/t^n\bmod A\) identify the
direct limit with \(E=H^1_x(X,\mathcal O_X)\).
Every endomorphism of \(E\) preserves the submodule
\(E[t^n]=t^{-n}A/A\). Its scalar there belongs to
\(A/t^n\). On these scalars the transition is
\emph{reduction}, hence
\[
             \operatorname{End}_A(E)
               =\varprojlim_n A/t^n=A.
\]
Conversely each compatible family acts on the union.
For a discrete valuation ring without completeness
the same argument gives the completion. This is the
case of Matlis's endomorphism theorem
\cite[Theorem~3.7, pp.~522--523]{ib:matlis58}
where the injective hull is visibly \(E\). It is
divisible, hence injective over the principal ideal
domain, and every nonzero submodule meets \(E[t]\).

One can see the duality on each successive quotient.
The pairing of \(E[t^{n+1}]/E[t^n]\) with
\(t^nA/t^{n+1}A\) by multiplication has values in
\(E[t]\). It is perfect, since \(t^{-n-1}\) and
\(t^n\) pair to \(t^{-1}\) and all three spaces are
lines. This is the instance of the filtration in the
English typescript, cote~16, scan~39, Proposition~3.2,
pointed out in \cite[D18]{ib:43-dvr}. The typescript
attributes the result to Matlis. For the dual vector
spaces see \cite[Theorems~3.4 and 3.10]{ib:matlis58}.
Matlis credits A.~Rosenberg and D.~Zelinsky for the
main part of the latter theorem.

Now use the source \(K\), as in the test of
cote~43, scan~51 in \cite[C4]{ib:sa19-check} and
\cite[Chapter~15, Which limits are allowed?]{ib:IAduality}.
It has length one over \(A_{(0)}\).
Each map \(K\to E[t^n]\) is zero since \(K=t^n K\),
yet the quotient \(K\to E\) is nonzero. Its sheaf
map vanishes outside \(x\), so the conclusion of
Theorem~\ref{ib:support-limit} already fails in
degree zero without coherence. This explains why
finite length over the localized ring on scan~51
does not suffice for the indicated interchange.
Finite presentation over \(A\) suffices. A map out
of a finitely presented module is specified by finitely
many values satisfying finitely many relations.
The values and then all their relations occur at
a common stage. The same argument detects equality
of maps at a common stage.

Thus it matters which argument of Hom varies.
On scan~50, for primes \(p\subseteq q\) of a
noetherian ring \(R\), put \(E_p=E_R(R/p)\) and
\(D_p(M)=\operatorname{Hom}_{R_p}(M,E_p)\).
Here \(E_p\) is the injective hull, also injective
over \(R_p\) \cite[Theorem~3.6]{ib:matlis58}.
For \(M\) finitely presented over \(R_p\), we have
\[
  M\otimes_{R_p}\operatorname{Hom}_R(E_p,E_q)
        \simeq\operatorname{Hom}_R(D_p(M),E_q).
\]
The right side is exact by the two injectivities.
Evaluation \(m\otimes u\mapsto(v\mapsto u(v(m)))\)
uses precomposition for the \(R_p\)-action on the
coefficient. It is an isomorphism for free modules of
finite rank, hence for a finite presentation by passing
to cokernels. In particular the inclusion of any
ideal into \(R_p\) stays injective after tensoring
with this coefficient. This gives the flatness
that replaces projectivity on scan~50
\cite[calculation~617]{ib:second-picard},
\cite[Chapter~15, Which limits are allowed?]{ib:IAduality}.
Here we can present \(M\) over \(R_p\) because
the first Hom is taken over \(R_p\) and its values
can then be regarded as \(R\)-modules.
On the next sheet one tries instead to take a direct
limit \emph{in the target} of a Hom over \(R\).

A different comparison fails for \(M=N=E\)
\cite[Example~1.6]{ib:fjms}. All quotients \(E/t^nE\)
are zero. But \(\mathrm R\operatorname{Hom}_A(E,E)\)
is \(A\) in degree zero, so applying
\(\mathrm R\Gamma_{(t)}\) to this module complex
gives \(E\) in degree one only. Meanwhile for the
sheaves on \(X=\operatorname{Spec}A\), the maps
\(\widetilde E\to\widetilde E\) are all supported
at \(x\). Their group is \(A\) already in degree
zero. Indeed localization at \(t\) of the module
of endomorphisms gives \(K\), while forming the
endomorphisms \emph{after} localization gives zero.

\subsection{Which injectives and which bounds?}
\label{ib:point-injectives}

There are three English leaves among the notes of
cote~16. The typed pages 5, 7 and 8 occur on scans
41, 39 and 37, in that order. The middle one gave
the filtration above. The other two explain the use
of modules in a calculation of sheaf Ext. They ask,
in effect, whether a resolution by injective modules
on an affine works for all sheaves of modules there,
and what must be bounded if the first argument is
a complex.

The comparison is with Hartshorne's notes on
Grothendieck's theory \cite[II, \S\S3 and 7]{ib:hartshorne66}.
The preface, pp.~III--V, distinguishes six earlier
expos\'es circulated after the Harvard seminar of
1963--64 from the expanded book. The passage from
Proposition~3.2 on the middle sheet to Lemma~3.3
on the last has a close counterpart on pp.~122--124,
where a definition and a remark intervene between
Propositions~7.5 and~7.6. Proposition~3.4 on the
sheet breaks off in its second condition. For the
published argument compare Proposition~7.17 on
pp.~131--132. Corollary~2.2 on the first sheet
has the two alternatives discussed below. Their
formulation differs from that of II.3.3. The sheets
themselves leave both their author and their precise
relation to the seminar texts undetermined. See the
readings in \cite[scans~37, 39 and 41]{ib:english16},
the comparison in \cite[question~75]{ib:second-picard}
and the comparison of the printed passages for
Tome~II.B \cite{ib:IIb16}.

\paragraph{The point and its closure.}
Let \(X\) be locally noetherian. For \(x\in X\) take
an injective hull \(I_x\) of \(\kappa(x)\) over the
local ring \(\mathcal O_{X,x}\). Thus \(I_x\) is
injective and the extension is essential, meaning
that every nonzero submodule meets the given copy
of \(\kappa(x)\) nontrivially. Both scan~39 and
Matlis \cite[p.~512]{ib:matlis58} credit Eckmann
and Schopf \cite{ib:eckmann-schopf} with existence
and uniqueness up to isomorphism.

Here is the argument for any module \(M\).
Compare \cite[Tags~08XS, 08Y3 and 08Y4]{picard:Stacks}.
Embed \(M\) in an injective \(B\). Inside \(B\)
take a maximal essential extension \(E\) of \(M\),
then a maximal submodule \(C\) disjoint from \(E\).
Both choices are possible by taking unions of chains.
The image of \(E\) in \(B/C\) is essential by
maximality of \(C\). Extend the inclusion of \(E\)
in \(B\) to \(B/C\to B\). The kernel vanishes by
essentiality. The image is still an essential
extension of \(M\), by transitivity, so it equals
\(E\). This exhibits \(E\) as a summand of \(B\).
A map between two such hulls extending the identity
of \(M\) exists by injectivity of the target and
is monic by essentiality in the source. It splits
by injectivity of the source and is onto by
essentiality in the target. For a case of
nonuniqueness of the map, multiplication by
\(1+t\) on \(k((t))/k[[t]]\) fixes its socle
but moves the class of \(t^{-2}\).

Write \(J(x)\) for
the direct image of \(\widetilde I_x\) by
\(\Spec\mathcal O_{X,x}\to X\), as in
\cite[II.7.5--6]{ib:hartshorne66}. For each open
\(U\) this gives
\[
 J(x)(U)=
 \begin{cases}
 I_x& x\in U,\\
 0& x\notin U .
 \end{cases}
\]
Indeed the inverse image of an open containing the
closed point of the local scheme is the entire local
scheme, and \(I_x\) is the union of the submodules
annihilated by powers of the maximal ideal.
To see the last assertion, fix \(v\in I_x\)
and \(t\) in the maximal ideal \(\mathfrak m\)
of \(D=\mathcal O_{X,x}\). The annihilators of
\(t^jv\) in \(D\) stabilize. At stabilization
multiplication by \(t\) is injective on \(Dt^jv\).
This submodule misses the residue field and so
vanishes by essentiality. Apply this to a finite
set of generators of \(\mathfrak m\) and combine
the exponents.
Put \(I^r=I_x[\mathfrak m^r]\).
Applying \(\Hom_D(-,I_x)\) to the successive
quotient maps \(D/\mathfrak m^{r+1}\to D/\mathfrak m^r\)
shows that
\[
  I^{r+1}/I^r\simeq
  \Hom_{\kappa(x)}(\mathfrak m^r/\mathfrak m^{r+1},I^1).
\]
Here \(I^1\) is the copy of the residue field in
its hull, by essentiality. This gives both the
finite lengths and the dimensions on scan~39,
including the earlier example with \(D=k[[t]]\).
Compare \cite[Theorem~3.10]{ib:matlis58} and
\cite[cote~16, calculations 16009--16010]{ib:second-picard}.

Consequently \(J(x)\) has support
\(\overline{\{x\}}\). This is how we read the
capital \(X\) in the two closures in the proof
on scan~37 \cite[Lemma~3.3]{ib:english16-work}.

On an affine containing \(x\) this is the sheaf of
the corresponding indecomposable injective module.
For the comparison with the hull of \(A/\mathfrak p\)
over the affine ring \(A\), the inclusion of that
domain in its fraction field \(\kappa(x)\) is
essential by clearing denominators. A nonzero
\(A\)-submodule of \(I_x\) meets \(\kappa(x)\) too,
by clearing denominators after taking its
\(A_{\mathfrak p}\)-span. Restriction of scalars
preserves injectivity here by exactness of
localization. On a principal open containing \(x\) the
defining element already acts invertibly on \(I_x\),
and otherwise localization kills it. Compare Matlis
\cite[2.5, 2.7, 3.1, 3.4 and 3.6]{ib:matlis58}.
In particular the sheaf is quasi-coherent. For any
sheaf \(F\) of modules one has
\[
   \Hom_{\mathcal O_X}(F,J(x))=
   \Hom_{\mathcal O_{X,x}}(F_x,I_x)
\]
by taking germs and conversely composing with the
germ map over every open containing \(x\).
Exactness of the stalk functor proves injectivity
among all sheaves of modules, as on scan~37.

We shall use the following consequences, including
the answer to the question just after II.7.20 in
\cite[p.~135]{ib:hartshorne66}. See Lunts and
Schn\"urer \cite[Theorem~2.1, p.~912]{ib:lunts-schnuerer}
and the comparisons \cite[\S9]{ib:english16-hom}
and \cite[cote~16, calculation~258]{ib:second-picard}.

\begin{lemma}\label{ib:socle-hulls}
Every quasi-coherent \(F\) embeds in a direct sum of
the \(J(x)\). For such an \(F\) the following are
equivalent.
\begin{enumerate}
\item \(F\) is injective among all sheaves of modules.
\item \(F\) is injective among quasi-coherent sheaves.
\item The stalks of \(F\) are injective over the local rings.
\item \(F\) is isomorphic to a direct sum of the \(J(x)\).
\end{enumerate}
\end{lemma}

\begin{proof}
First, arbitrary sums of injectives are injective
in the category of all sheaves of modules here.
We recall Hartshorne's argument
\cite[II.7.7--9]{ib:hartshorne66}, with the
independent work of Kleiman on II.7.8 and II.7.11
noted on p.~422 there. On a noetherian affine
\(U=\Spec A\), every sheaf of ideals
\(\mathcal I\subset\mathcal O_U\) is generated
stalkwise by a finite list of sections, each on
its own open. Quasi-coherence of \(\mathcal I\)
is unnecessary. At \(x\) choose a principal
neighbourhood \(D(f)\) maximizing the contraction
of \(\mathcal I(D(f))\) to \(A\). Shrinking to
any smaller principal neighbourhood of \(x\)
leaves this contraction unchanged. Thus generators
of the contracted ideal generate the stalks at
every specialization of \(x\) in \(D(f)\), since
each of its neighbourhoods contains \(x\).
Choose an open maximal among those admitting
a finite list. If the complement is nonempty,
use this construction at a generic point of one
component, avoiding the other components.
Adjoining the resulting neighbourhood enlarges
the open, a contradiction.

It follows that \(\mathcal O_U\) is noetherian
as a sheaf of modules. Indeed the finite list for
the union of an ascending chain belongs to a
single stage by quasi-compactness of its domains.
Extensions by zero of these \(\mathcal O_U\)
are therefore noetherian generators on \(X\).
A map from a subobject of one of them into a
direct sum factors through a finite subsum, by
taking inverse images of finite subsums. For a
sum of injectives it thus extends to the generator.
This criterion suffices. Given a maximal partial
extension across a monomorphism, any generator
mapping into the larger object beyond the domain
of extension would enlarge it. Apply the criterion
on the inverse image of that domain and glue
the two maps on the sum. Maximal partial extensions
exist by the union argument.

Here is a direct construction of the embedding in
the lemma. It also shows how to interpret uniqueness
in Theorem~3.1 of scan~39. Use the socle
\[
      S_x(F)=\Hom_{\mathcal O_{X,x}}(\kappa(x),F_x).
\]
For \(J(y)\) this is zero unless \(x=y\), when it
is a line. Indeed if \(x\ne y\) specializes from
\(y\), an element of the maximal ideal at \(x\)
outside the prime of \(y\) acts invertibly. At
\(y\) use essentiality of the hull. Socles at a
point commute with sums and together detect a
nonzero quasi-coherent sheaf. On an affine take a
nonzero element of the module with annihilator
maximal among annihilators of nonzero elements.
Its annihilator is prime and localization there
gives a nonzero socle element.

For each member of a basis of \(S_x(F)\), put
\(Z=\overline{\{x\}}\) with its reduced structure.
The prescribed map at \(x\) extends to a map
\(\mathcal O_Z|_U\to F|_U\) on some neighbourhood
\(U\) of \(x\) by finite presentation. Denote by
\(D\) the sum, over the points and basis members,
of these sources extended by zero to \(X\).
The resulting map \(D\to F\) is injective.
A relation at a stalk would involve just finitely
many summands with domains containing that point.
On their intersection the kernel for this finite
family is quasi-coherent. It has zero socles since
\(\mathcal O_Z\) has a socle only at its generic
point and the chosen images there are independent.
Thus there is no such relation.

Each summand maps also into its own \(J(x)\) by the
inclusion \(\kappa(x)\subset I_x\). Here we use the stalk adjunction.
By injectivity of the sum of the \(J(x)\)
the map from \(D\) extends to
\[
            F\longrightarrow Q=
            \bigoplus_x J(x)^{(\dim_{\kappa(x)} S_x(F))}.
\]
It induces an isomorphism on every socle, since the maps of
the chosen basis members give precisely the
coordinate inclusions. Its kernel is quasi-coherent and
has zero socles, proving injectivity. If \(F\) is
injective in the quasi-coherent category the map
splits, and the complementary summand vanishes by
the same test. If its stalks are injective the
map splits at each stalk, so the quasi-coherent
cokernel again has zero socles and vanishes.
Conversely \(Q\) is injective in both categories.
Its stalks are injective too. Each summand there
is either zero or an injective over a localization
of the local ring and hence over the local ring,
and sums preserve injectivity over a noetherian
ring by Baer's criterion. This proves the lemma.
In particular the multiplicities are intrinsic.
The choices of basis and of the extensions of maps
are not. Compare Matlis's use of Azumaya
\cite[Proposition~2.7]{ib:matlis58}.
\end{proof}

On an affine, decompose an injective module
by Matlis's Theorem~2.5 and Proposition~3.1.
Its associated sheaf is therefore injective
\cite[II.7.14--15]{ib:hartshorne66}.
In the proof of Theorem~\ref{ib:support-limit}
one can consequently use the associated sheaf of
a module injective resolution. The part supported
on \(Y\) keeps precisely those summands \(J(x)\)
with \(x\in Y\). In fact if \(x\notin Y\) every
section on a neighbourhood of \(x\) is detected
at \(x\), and if \(x\in Y\) its closure lies in
\(Y\). This gives a second explanation of the
last step of scan~162.

\paragraph{The exercise on page 5.}
The last sentence on scan~41 breaks off after
introducing a functor. The statement of the
exercise is visible. The following gives the
bounds explicitly. It uses the suggestion to
truncate in each degree in the reading of this leaf
\cite[scan~41]{ib:english16} and the finite
injective dimension test of Hartshorne
\cite[I.7.6, II.3.2--3 and II.7.20]{ib:hartshorne66}.
Compare also \cite[Tags~0D0C and 0G4H]{picard:Stacks}
for the coherent case on a scheme and for a module
complex over a noetherian ring, respectively.

\begin{proposition}\label{ib:hom-bounds}
Let \(L,M\) be complexes of \(\mathcal O_X\)-modules
on a locally noetherian scheme. Assume that \(L\)
has coherent cohomology and that \(M\) has
quasi-coherent cohomology vanishing below \(b\).
Either of the following suffices for
\(\mathrm R\mathcal H om(L,M)\) to have
quasi-coherent cohomology, coherent if the
cohomology of \(M\) is coherent.
\begin{enumerate}
\item The cohomology of \(L\) is bounded above.
\item There is an integer \(n\) such that
\(\underline{\Ext}^i(F,M)=0\) for all \(i>n\)
and every coherent sheaf \(F\) on \(X\).
\end{enumerate}
In the second case the cohomology sheaf of the
derived Hom in degree \(q\) is unchanged if we
replace \(L\) by its canonical truncation to
\([b-q,n-q]\), interpreted as zero for an empty
interval.
\end{proposition}

\begin{proof}
First suppose \(L=F\) is a coherent sheaf and
\(M\) is a single sheaf in degree zero. Locally
take a finite free presentation of \(F\). Continue
to resolve the successive kernels, which are still
coherent. In each degree one needs only finitely
many terms of this resolution. This proves the
assertion about the ordinary sheaf Ext groups.
It is the induction at the top of scan~41, also
in \cite[II.3.2]{ib:hartshorne66}. Compare
\cite[cote~16, calculation~260]{ib:second-picard}.

For a complex \(M\) as in the statement, only
its truncation through degree \(i\) is needed
for \(\underline{\Ext}^i(F,M)\). Indeed the
higher tail contributes nothing in degrees
\(i-1,i\). The canonical filtration of the finite
truncation therefore proves the result for \(F\),
since the indicated classes of sheaves are closed
under kernels, cokernels and extensions. The same
argument in the first variable treats bounded \(L\).
In degree \(q\) we may always discard its part
below \(b-q\). For \(L'\) in degrees \(\le b-q-1\),
\(\mathrm R\mathcal H om(L',M)\) is in degrees
\(\ge q+1\), by using a representative of \(L'\)
bounded above there and an injective resolution
of \(M\) starting at \(b\). The truncation
triangle proves the assertion and finishes the
first case.

In the second case take \(F=\mathcal O_X\).
Then \(M\) has cohomology only in \([b,n]\).
The zero case is immediate. Using
Lemma~\ref{ib:socle-hulls}, represent \(M\) by
a bounded below complex \(I^\bullet\) of
quasi-coherent injectives starting at \(b\).
Indeed resolve the finitely many cohomology sheaves
and form the cones in the truncation triangles.
The maps into bounded below complexes of injectives
can be represented by chain maps. In adding the
term \(H^j(M)[-j]\) to the lower truncation the
resulting complex has, as graded object, the sum
of the two corresponding resolutions.

Put \(Z=\ker(I^n\to I^{n+1})\). The tail starting
with \(I^n\) resolves \(Z\), so for every coherent
sheaf \(F\)
\[
 \underline{\Ext}^1(F,Z)
     =\underline{\Ext}^{n+1}(F,M)=0.
\]
We spell out the passage to stalks in this test
\cite[II.7.17 and 7.20]{ib:hartshorne66}.
Every ideal of \(\mathcal O_{X,x}\) is the stalk
of a coherent ideal on \(X\). On an affine
neighbourhood \(j\colon U\hookrightarrow X\)
take the contraction \(\mathcal J\) and on \(X\)
take the kernel of
\(\mathcal O_X\to j_*(\mathcal O_U/\mathcal J)\).
This ideal is quasi-coherent since the open immersion
is quasi-compact. Indeed \(U\) is a noetherian
space. Thus the ideal is coherent. Take for \(F\)
the quotient by this ideal and compute sheaf Ext
at \(x\) by the finite-rank resolutions above.
Baer's criterion gives injectivity of \(Z_x\)
for every \(x\). The lemma makes \(Z\) injective.

We can now stop \(I^\bullet\) with \(Z\) in
degree \(n\). A source concentrated in degrees
\(\ge n-q+1\) gives a Hom complex zero in
degrees \(q,q+1\). Applying this to the upper
tail of \(L\) proves the upper cutoff. The lower
cutoff already proved gives the stated interval,
and the bounded result applies.
\end{proof}

One must take the indicated truncation in the
derived category. For instance, take \(M=k\) in
degree zero over a field and \(L\) the identity
map \(k\to k\) in degrees \(-1,0\). For \(q=0\)
we can use \([0,0]\). Keeping the term in degree
zero and forgetting the incoming differential
would give a line of maps. Taking the cokernel
at the lower endpoint gives zero, as it must
since \(L\) is acyclic.

In the second alternative the typescript also
requires \(L\) bounded below. The proof explains
why the bound can be dropped. In II.3.3(b) on
p.~92 Hartshorne uses finite injective dimension
of the second argument, with coherent cohomology
in the displayed hypothesis. The precise bridge
for the quasi-coherent case is II.7.20(iii)$_c$
on p.~134, with \emph{sheaf} Ext and a uniform
bound over coherent sheaves. In particular, suppose the sheaf \(G\) in
Theorem~\ref{ib:support-limit} satisfies the second
condition with bound \(n\). Apply the interval
test to each \(F/\mathcal J^m F\) in degree zero.
For \(q>n\) the interval ends below zero. Thus
\(\underline{\Ext}^q_Y(F,G)=0\), by the sheaf
comparison of that theorem. The global groups
can still receive contributions from cohomology
of the lower sheaf Ext groups.

Dropping the bound while retaining just the two
lower bounds would give a different result.
Take both complexes to have one copy of \(k\)
in every nonnegative degree with zero differentials
on \(\Spec k\). In degree zero their derived Hom
has cohomology \(\prod_{j\ge0}k\), since acyclic
complexes of vector spaces split. This is the
example of \cite[\S9]{ib:english16-hom}
and \cite[cote~16, calculation~16018]{ib:second-picard}.
There is even a failure of quasi-coherence if each
copy is replaced by the structure sheaf on
\(\Spec k[t]\). On every affine open the degree-zero
group of global derived Hom is the product of
the rings of sections.
Indeed maps out of the direct sum of the shifted
structure sheaves give the product of the degree
\(j\) hypercohomology groups, which on the affine
are the sections of the cohomology sheaves.
The associated sheaf of these groups is the
degree-zero cohomology sheaf of the internal
derived Hom. Indeed a bounded below injective
resolution of the target restricts to such a
resolution on every open by exactness of extension
by zero. Sheafification gives the product sheaf, since
these products already satisfy gluing on the affine
basis. On \(D(t)\) the section \((t^{-j})_{j\ge0}\)
has no common denominator and therefore cannot
come from localizing the product over \(k[t]\).

\subsection{The inverse limit on the dual side}

Scan~123 asks for a relation with \(D(M)\), and
scan~125 puts a limit of groups with support at
\(a\) below the formula of
Theorem~\ref{ib:support-limit}
\cite[scans~123 and 125]{ib:archive-en-ii}.
Here is one precise reading. It keeps both arguments
of Ext and gives the arrow from the formal scheme.
The distinction between the last two rows matters
\cite[D16--D17]{ib:43-dvr},
\cite[questions~19--20]{ib:second-picard}.
An earlier reading registers a doubt between
\(\widehat G\) and \(\widehat C\) at two places.
In the row with the upward isomorphism one sees
\(\widehat G\). In the row below and again after the
second direct limit the letter looks like
\(\widehat C\), as in the linked edition. We use
\(\widehat G\) throughout the calculation. This
explains a possible continuation of the upper
diagram and leaves the meaning of \(C\) open.

Take a regular noetherian local ring
\((A,\mathfrak m)\) of dimension \(d\), with closed
point \(a\) on \(X=\operatorname{Spec}A\). Let
\(I\subseteq\mathfrak m\), \(Y=V(I)\),
\(\widehat X\) the formal completion along \(Y\)
and \(U=X\setminus\{a\}\).
Write
\[
 E=H^d_{\mathfrak m}(A),\qquad
 D(-)=\operatorname{Hom}_A(-,E).
\]
Here \(E\) is an injective hull of the residue field
\cite[IV, Proposition~5.4 and V, Theorem~2.1]{ib:sga2}.
Use \(F,G\) for finite modules and also for their
associated sheaves, \(F_n=F/I^nF\), and hats on
sheaves for completion along \(Y\). On the formal
scheme take support at \(a\) by the fibre of
restriction to \(\widehat U=\widehat X\setminus\{a\}\).

\begin{proposition}\label{ib:formal-swapped}
For all \(i\) there are natural identifications
\begin{equation}\label{ib:dual-tower}
\begin{aligned}
 D\Ext^i_Y(X;F,G)
   &\simeq\varprojlim_n\Ext^{d-i}_a(X;G,F_n)\\
   &\simeq\Ext^{d-i}_a(\widehat X;\widehat G,\widehat F).
\end{aligned}
\end{equation}
The map from the formal scheme to the limit is
reduction in the second argument at each order.
In particular it sends an extension class to all
its pushouts, with the first argument unchanged.
Moreover
\(\Ext^j_a(X;F,A)\) is zero for \(j\ne d\) and
is \(D(F)\) for \(j=d\).
\end{proposition}

\begin{proof}
At a fixed order we use the regular local case of
the generalization of Suzuki's duality given by
Freitas, Jorge-P\'erez, Miranda-Neto and Schenzel
\cite[Theorem~3.6 and Corollary~3.7(a)]{ib:fjms}.
Their first argument is \(G\), of finite projective
dimension, their second is \(F_n\), and the canonical
module here is \(A\).
For \(G=A\) compare Schenzel
\cite[Theorem~3.5 and Remark~3.6]{ib:schenzel07}.
We spell out the passage to the formal scheme using
the argument of \cite[C.021]{ib:local125} and
\cite[Chapter~15, Duality on the punctured spectrum]{ib:IAduality}.
Here the thickenings already occur in the first
argument before dualizing.

Let \(C\) be the augmented \v Cech complex on a set
of generators of \(\mathfrak m\), with \(A\) in
degree zero. Tensoring by \(C\) computes cohomology
with support at \(a\), by the affine covering of
\(U\) by the corresponding principal opens.
In particular \(C\simeq E[-d]\) since a regular
system of parameters is a regular sequence
\cite[III, Example~3.4 and V.2]{ib:sga2}.
Use bounded finite free resolutions of finite modules
\cite[Tag~00O7]{picard:Stacks}. For any such module
\(L\), evaluation of the resolutions on their duals
gives
\[
\begin{aligned}
 C\otimes_A\mathrm R\operatorname{Hom}_A(G,L)
   &\simeq\mathrm R\operatorname{Hom}_A
       (\mathrm R\operatorname{Hom}_A(L,G),C)\\
   &\simeq D(\mathrm R\operatorname{Hom}_A(L,G))[-d].
\end{aligned}
\]
Indeed for two finite free terms \(P,Q\) we use
the perfect pairing of maps \(P\to Q\) with maps
\(Q\to P\) by trace of the composite. On complexes
this is the usual tensor evaluation with the signs
for switching homogeneous factors. In particular the
isomorphism is natural for every quotient map in
\(L\). The left side computes supported Ext because
the Hom complex of the resolutions computes derived
sheaf Hom and the augmented cover computes support
\cite[VI.1.5--6]{ib:sga2}. Taking \(G=F\) and \(L=A\)
gives the last assertion of the proposition. With
\(G=A\) and \(L=M\) we recover the usual formula
\[
  H^j_{\mathfrak m}(M)=D\Ext_A^{d-j}(M,A)
\]
for a finite module \(M\), the other comparison
on scan~123.
In general take \(L=F_n\), pass to degree \(d-i\)
and use that \(D\) turns colimits into limits.
Theorem~\ref{ib:support-limit} gives the first line
of \eqref{ib:dual-tower}.

For the second, fix the free resolution \(P\) of
\(G\). Use the complexes
\[
                 B_n=C\otimes_A\operatorname{Hom}_A(P,F_n).
\]
The transitions are surjective in each degree.
Their inverse limit replaces every localization of
\(F\) in the complex by its \(I\)-adic completion
\emph{after} localization. This computes supported
Ext on \(\widehat X\). In detail, by flatness of
completion on these noetherian affines
\cite[Tag~00MB]{picard:Stacks}, the completed resolution
still resolves \(\widehat G\). The same free terms,
reduced modulo \(I^n\), need not resolve \(G/I^nG\).
It is essential to calculate with \(P\) and \(F_n\)
on the ambient space. The completed coefficients
on each formal principal open have no higher cohomology
there. On a basis the successive quotients are acyclic
with surjective maps of sections. Their derived limit
is thus the ordinary limit and taking derived sections
commutes with this limit
\cite[Tags~0BKU and 0D60]{picard:Stacks}.
This proves the assertion about the augmented cover,
also when the puncture is empty.

It remains to pass cohomology through this limit.
Write \(u_n\) for transition. The map
\[
 \prod_n B_n\longrightarrow\prod_n B_n,\qquad
 (b_n)\longmapsto (b_n-u_n b_{n+1})
\]
is onto by lifting successively, with kernel
\(\varprojlim B_n\). The cohomology groups of \(B_n\)
are Artinian, by the first calculation. Indeed they
are duals of finite modules and hence submodules of
finite sums of \(E\) \cite[Tag~08Z7]{picard:Stacks}.
Thus in each fixed term the images stabilize. The
difference map on the product of cohomology groups is
onto on the stable images by successive lifting.
On the quotients by the stable images all sufficiently
long composites into any fixed term vanish. There the
inverse is summation of successive composites, a finite
sum in each coordinate. Lifting a solution on the
quotients and correcting on the stable images proves
surjectivity on the whole product. The long exact
cohomology sequence therefore identifies
\(H^j(\varprojlim B_n)\) with
\(\varprojlim H^j(B_n)\).
\end{proof}

\subsection{The shift on removing the closed point}

For \(a\in Y\subseteq Z\) the arrows on scan~123 now
have a precise dual. Write
\[
  B_Y=\mathrm R\Gamma_a\bigl(\widehat X_Y,
     \mathrm R\mathcal H om(\widehat G_Y,\widehat F_Y)\bigr),
\]
with completion along \(Y\), and similarly for \(Z\).
Thus \(B_Y\) is represented by \(\varprojlim B_n\)
above. In the regular local setting of
Proposition~\ref{ib:formal-swapped} one has
\begin{equation}\label{ib:relative-cone}
 D\Ext^i_{Z\setminus Y}(X\setminus Y;F,G)
       \simeq H^{d-1-i}\operatorname{Cone}(B_Z\to B_Y).
\end{equation}
This is the two-support comparison in
\cite[(C.21.6)]{ib:local125} and
\cite[Chapter~15, The shift and the two supports]{ib:IAduality}.
Here is a verification directly on the thickenings.
Choose ideals \(I_Z\subseteq I_Y\). At each order
take the map
\[
 \mathrm R\operatorname{Hom}_A(F/I_Y^n F,G)
     \longrightarrow
 \mathrm R\operatorname{Hom}_A(F/I_Z^n F,G).
\]
Its direct limit represents the map for inclusion of
supports. Indeed, compute using one injective resolution
of \(G\). The unions of Hom complexes compute supported
Ext by the injective calculation above, and the map is
inclusion of the two unions. Its cone therefore computes
the relative term by localization.

The degree changes because duality reverses the
order. To see this functorially at each \(n\), apply
the evaluation of the preceding proof
\[
 C\otimes_A\mathrm R\operatorname{Hom}_A(G,L)
 \longrightarrow
 \mathrm R\operatorname{Hom}_A
       (\mathrm R\operatorname{Hom}_A(L,G),C)
\]
to the two-term complex \(L=[F/I_Z^nF\to F/I_Y^nF]\)
in degrees \(-1,0\). Both terms are perfect, so
evaluation is still an isomorphism. The cone of the
map between the two derived Hom complexes above is
\(\mathrm R\operatorname{Hom}_A(L,G)[1]\).
The left side of the evaluation map is represented by
the cone of \(B_{Z,n}\to B_{Y,n}\), induced
by \(F/I_Z^n F\to F/I_Y^n F\). Thus the dual
of the first cone is the second cone shifted by
\([d-1]\). This argument applies to the quotient
maps between successive orders as well.
The transition maps of the augmented cones are
surjective termwise. Their cohomology groups are
Artinian by the long exact sequence. The same product
argument passes cohomology through the inverse limit,
which proves \eqref{ib:relative-cone}.

Now assume \(A\) complete at \(\mathfrak m\) and
use \(a\subseteq Y\) as the two supports. Then \(B_a\)
is \(\operatorname{Hom}_A(P,F)\), because at a power of
\(\mathfrak m\) all localized terms in the augmented
complex vanish. The finite module \(F\) is also
\(I\)-adically complete. An \(I\)-adic Cauchy sequence
converges \(\mathfrak m\)-adically and every \(I^nF\)
is closed by Krull intersection on \(F/I^nF\)
\cite[Tag~00IP]{picard:Stacks}.
Consequently \(B_Y\to B_a\) projects to the augmentation
term, the map forgetting support. Its cone is the
unaugmented complex of the punctured formal scheme.
Putting \(Y'=Y\cap U\), this gives
\[
 D\Ext^i_{Y'}(U;F,G)
    \simeq \Ext^{d-1-i}_{\widehat U}(\widehat G,\widehat F)
    \simeq \varprojlim_n\Ext^{d-1-i}_U(G,F_n).
\]
For the last equality apply the first one with \(Y=X\)
and \(F_n\) in place of \(F\), then dualize the direct
limit of Theorem~\ref{ib:support-limit} on \(U\).
The maps are the quotient maps on the second argument,
as the evaluation shows.

Thus taking \(X'=U\) in the parallel diagram on
cote~125, scan~6, accounts for both \(d-i\) on the
completed local scheme with support at \(a\) and
\(d-1-i\) on the puncture. For the last inverse limit
alone, regularity may be dropped over a complete
noetherian local ring
\cite[C.022]{ib:local125}. In fact the cohomology
of the unaugmented complexes at each order is an
extension of a submodule of an Artinian module by a
quotient of a finite module. To see this use the
localization sequence with
\(K_n=\mathrm R\operatorname{Hom}_A(G,F_n)\).
Its cohomology groups are finite and vanish in
negative degrees. The groups with support at \(a\)
are Artinian. Indeed, the spectral sequence with
initial terms \(H^u_{\mathfrak m}(H^v(K_n))\)
reduces this to finite modules. Write \(A\) as a
quotient of a complete regular local ring by Cohen's
structure theorem \cite[Tag~032A]{picard:Stacks}.
Compute local cohomology on lifts of the generators
of \(\mathfrak m\) together with generators of the
kernel. Terms localized at a kernel element vanish,
so the regular local calculation gives the assertion.

Use the injective hull of the residue field over
\(A\) for \(D\) now. Each \(N_n=\Ext^j_U(G,F_n)\)
is Matlis reflexive. Indeed the evaluation into the
bidual is an isomorphism on both ends of the extension
by Matlis duality \cite[Tag~08Z9]{picard:Stacks}.
Exactness of \(D\) gives the isomorphism in the middle.
The difference map on \(\prod_n N_n\) is dual to the
map on \(\bigoplus_n D N_n\) sending each summand to
itself minus its image in the next. The latter is
injective by the first nonzero coordinate. Thus the
difference map is onto. A resolution of \(G\) by
finite free modules, possibly infinite to the left,
gives the same product argument since the cover is
finite and each total degree uses only finitely many
terms. This proves the asserted comparison of Ext on
the formal puncture with the inverse limit.

The completeness assumption in the duality on \(U\)
has a visible effect even in dimension one. In the
example of \cite[D18]{ib:43-dvr} replace \(A\)
by \(k[t]_{(t)}\) and \(K\) by \(k(t)\). Write
\(\widehat K=k((t))\). Still
\(K/A=\widehat K/\widehat A\), since a principal
part is finite. But for \(Y=X\), \(F=G=A\) and
\(i=0\) the left side on the puncture is
\[
 D(K)=\varprojlim\bigl(E\xleftarrow{t} E
                          \xleftarrow{t}\cdots\bigr)
      \simeq\widehat K ,
 \qquad E=K/A,
\]
while its proposed partner is \(K\). Indeed
\(K=\bigcup_{n\ge0} t^{-n}A\). The value on \(t^{-n}\)
of the map associated to \(c\in\widehat K\) is
\(t^{-n}c\bmod\widehat A\). Conversely, values \(e_n\)
with \(te_{n+1}=e_n\) specify the class of \(c\)
modulo \(t^n\widehat A\) by multiplying any lift
of \(e_n\) by \(t^n\). They give one Laurent series,
by completeness with the principal part fixed by
\(e_0\). The multiplication pairing from \(K\)
therefore gives only the inclusion \(K\to\widehat K\).
For instance a series with a coefficient one in
the positive factorial degrees and zero elsewhere
cannot be rational. A denominator with nonzero
constant term would give a fixed linear recurrence
eventually, incompatible with arbitrarily long
zero strings followed by a one.

The exchange of arguments requires a separate
hypothesis too. For instance let
\(A=k[\epsilon]/(\epsilon^2)\) and \(F=G=k\).
The two periodic maps, both multiplication by
\(\epsilon\), give a free resolution continuing
indefinitely. All differentials vanish after application
of \(\operatorname{Hom}_A(-,k)\). With \(Y=X=\{a\}\)
the dual of \(\Ext^1_A(k,k)\) is therefore nonzero,
whereas \(d-i=-1\) gives zero on the right of
\eqref{ib:dual-tower}. For the role of the canonical
module and of perfectness see
\cite[Chapter~15, Interchanging the two arguments of Ext]{ib:IAduality}.
The last broken line of scan~125, with no specified
target, cannot by itself determine such a comparison.

\section{The table of internal Hom}
\label{ib:hom-matrix}

What can the question mark after \(\mathbb G_a\) mean
in the sixth row of cote~43, scan~162? The column is
headed by \(V\), the Cartier dual of the additive group
(scans 165 and 193). Over a field the only pairing
\(\mathbb G_a\times\mathbb G_a\to\mathbb G_m\) is the
constant \(1\), since a unit of a polynomial ring over
a field is constant. Over \(k[\varepsilon]/(\varepsilon^2)\),
\[
                         1+\varepsilon XY
\]
is multiplicative under addition in each variable and
gives a nonzero map \(\mathbb G_a\to V\). We shall
recover a whole family of copies of \(V\) in this
place, indexed by the difference of two Frobenius
exponents.

Scan~160 distinguishes internal Hom from the group of
homomorphisms. Scan~163 explains several rows, then
singles out the source \(\mathbb G_a\) and the target
\(V\). On scan~165 a second table groups the finite
entries by type and leads into the polynomial character
equation of Proposition~\ref{ib:character-digits}.
For the readings see \cite[scans~162--165]{ib:43-early}
and \cite[scans~189 and 193]{ib:43-late}. For the
distinction between the two kinds of Hom, the
height-one kernels and the field test above see
\cite[C8]{ib:sa19-check} and
\cite[cote~43, calculations 648--650 and questions
135--136]{ib:second-picard}.

\subsection{The answers on variable bases}
\label{ib:hom-answers}

Keep \(k,\ell,L,P,N,M,T,U,A,B\) as in
\S\ref{ib:table-conventions}. In particular \(k\)
is algebraically closed of characteristic \(p>0\),
\(U=\mathbb G_a\), and \(\ell\ne p\). Write
\(V=U^D\), where \(D\) denotes Cartier duality.
Use abelian sheaves for the big fppf topology. Thus
an entry \(\underline{\Hom}(X,Y)\), evaluated on a
\(k\)-algebra \(R\), consists of homomorphisms
\(X_R\to Y_R\) of sheaves over \(\Spec R\). For two
group schemes these are precisely the homomorphisms
of group schemes over \(\Spec R\). Constants in the
table stand for locally constant sheaves.

Here are the abbreviations used in the computation.
Write
\[
  C=\bigoplus_{i\ge0} U,\qquad
  D_0=\bigoplus_{i\ge0} N,\qquad
  W=\bigoplus_{d\in\mathbf Z} V .
\]
On each affine test scheme the support of a section
of a direct sum is finite. Indeed one can take a
finite subcover of the images of an fppf cover on
which only finitely many components occur locally,
using openness and refining by affines. Vanishing of
the remaining components descends.
In \(C\) we use composition of additive polynomials
when a ring structure is called for. The superscript
\({\rm op}\) reverses this composition. Write \(\Lie B\)
also for the additive group of its underlying vector
space. Set
\[
   H_N=\ker(P_B),\qquad H_M=\ker(1-P_B)
                    \quad\text{on }\Lie B,
\]
where \(P_B\) is restricted power, evaluated as a
polynomial map. Finally \(H_{A,B}\) is the constant
group \(\Hom_k(A,B)\) of homomorphisms of abelian
varieties. The entry \(J_B\) is given by the finite
Hopf algebra of \(B[p]^0\) in
\S\ref{ib:hom-additive}.

\begin{equation}\label{ib:hom-nine}
\setlength{\arraycolsep}{4pt}
\renewcommand{\arraystretch}{1.2}
\begin{array}{c|ccccccccc}
 &L&P&N&M&T&U&\mathbf Z&V&B\\ \hline
 L&L&0&0&0&\mu_\ell&0&0&0&B[\ell]\\
 P&0&P&N&M&M&U&0&V&B[p]\\
 N&0&0&U&N&N&U&0&D_0&H_N\\
 M&0&0&0&P&P&0&0&0&H_M\\
 T&0&0&0&0&\mathbf Z&0&0&0&0\\
 U&0&0&D_0&V&V&C&0&W&J_B\\
 \mathbf Z&L&P&N&M&T&U&\mathbf Z&V&B\\
 V&0&0&U&U&U&U&0&C^{\rm op}&\Lie B\\
 A&0&0&0&0&0&0&0&0&H_{A,B}
\end{array}
\end{equation}

The source is on the left. The calculation concerns
the individual sheaves, including those for which the
manuscript only has a question or an indication of size.
The earlier, crossed-out array on scan~162 puts \(M\)
before \(N\) and \(V\) before a superposed heading.
Its filled entries agree with the corresponding
computations if the latter heading is read as
\(\mathbf Z\). We leave its blanks open. The small
array without headings on the same scan agrees in
all nine positions with the subarray in the order
\(M,N,P\) on both axes. The agreement alone does
not supply missing headings.

To read scan~165, replace its \(\Gamma\) by either
\(L\) or \(P\), and its local family, there denoted
by \(U\), by either \(M\) or \(N\). Thus between
two constant groups of prime order one gets zero
for different primes, and the same cyclic group for
equal primes. For a direct sum of sources one must
take the product of the answers. In that scan the
additive group has a separate row and column.
The formulas apply in particular to the simple
abelian varieties specified there.

\subsection{The constant, toric and abelian rows}
\label{ib:hom-rigid}

Evaluation at \(1\) gives
\[
 \underline{\Hom}(\mathbf Z,G)=G,\qquad
 \underline{\Hom}(\mathbf Z/n,G)=G[n].
\]
In particular \(V[p]=V\), by precomposition with
\([p]\) on \(U\). Together with finite biduality this
gives \(P^D=M,\ M^D=P,\ L^D=\mu_\ell\) and similarly
for higher powers. Identifying \(\mu_\ell\) with \(L\)
uses a choice of primitive root. This is the point of
keeping \(\mu_\ell\) in the first row. Compare the
cancelled adverb on scan~189
\cite[calculation 663]{ib:second-picard}.

The first vanishing on scan~163 follows from the open
diagonal of an unramified target. The equalizer of
a homomorphism and zero is open and contains every
geometric fibre when the source has geometrically
connected fibres, since the geometric target fibres
are discrete and the identity maps to the identity.
An open immersion containing every point is an
isomorphism. This proves the zeroes in the discrete
columns for the geometrically connected group
schemes in our table.

A character of \(T\) over \(R\) is a Laurent polynomial
\(\sum b_i t^i\). Comparing the coefficients in its
value on \(xy\) with the product of its values on \(x,y\)
gives orthogonal idempotents \(b_i\) with sum~\(1\).
Thus the exponent is locally constant and \(T^D=\mathbf Z\).
There is no nonzero primitive Laurent polynomial, by
the same comparison with the sum of the two values.
This deals with \(U\) and its subgroup \(N\), and the
torsion-freeness of \(\mathbf Z\) deals with \(M\).
A map \(T\to V\) is equally a map \(U\to T^D\), by
interchanging the arguments of the pairing. It too
is zero.

For \(T\to B\) use the torsion argument of Brion
\cite[Proposition~4.8, p.~16]{ib:brion-hom}.
On geometric fibres a homomorphism extends over
\(0\) by properness. For each scalar \(a\ne0\) the
identity \(f(at)=f(a)+f(t)\) then holds at \(t=0\),
so \(f(a)=0\). Over \(R\), for each \(n\) prime to
\(p\), the restriction to \(\mu_n\) lands in the
finite \'etale group \(B[n]\) and is zero by the
geometric calculation. This already forces the map
to be zero. Indeed the ideal of its closed equalizer
with zero lies in every \((t^n-1)\) in \(R[t,t^{-1}]\).
For \(n\) greater than the spread of the exponents
of a nonzero Laurent polynomial its terms remain
distinct modulo \(t^n-1\). This form of the argument
works even if \(\Spec R\) has no \(k\)-point.

For \(A\) one has \(\Gamma(A_R,\mathcal O)=R\)
by properness, geometric integrality and flat base
change from \(k\). Hence every pointed morphism into
an affine group scheme is zero. Apply this also over
\(R[t]\) to the pairing for \(A\to V\). For \(A\to B\)
Brion \cite[Proposition~4.10, pp.~17--18]{ib:brion-hom}
uses the scheme of pointed morphisms. The graph
construction gives local finite type, and at a
geometric homomorphism translation identifies a
first-order variation with a map to \(\Lie B\) zero
at the identity. Such a map vanishes by the same
global function calculation. Thus the group of
homomorphisms is \'etale, hence constant over our
field. Thus in these rows the answers are \'etale
for the algebraic group targets in the table.
This explains the two assertions about unramified
functors on scan~163. The reference
there to line six following the formula for \(A\)
corresponds by source to the last row of the large
array. Its sixth row actually begins with \(U\).

For completeness, \(H_{A,B}\) is free of rank at most
\(4\dim A\dim B\). Here is Milne's argument
\cite[12.4--12.6, pp.~21--22]{ib:milne-storrs}.
There is no torsion since a map killed by \(n\)
lands in an affine finite group. First take \(A=B\)
simple. The degree polynomial on any finite rational
span of endomorphisms takes positive integral values
on nonzero endomorphisms, which are isogenies. Its
polynomiality follows by the theorem of the cube
applied to pullbacks of an ample divisor, followed
by taking the top intersection. In the corresponding
real span this polynomial is continuous and vanishes
at zero. The endomorphisms in the span thus form a
discrete subgroup and are a lattice in their span.
Indeed representatives modulo a lattice on a rational
basis lie in a bounded parallelepiped, so only finitely
many occur. Reduction of this saturated lattice
modulo \(\ell\) injects into
\(\operatorname{End}(A[\ell](k))\). An endomorphism
vanishing there vanishes on \(A[\ell]\) by \'etaleness,
and so factors through \([\ell]\). Division by
\(\ell\) stays in the rational span. This bounds
the dimension of every such span by \(4(\dim A)^2\),
and applying discreteness to the whole span proves
finite generation. For two simple varieties a nonzero
map is an isogeny, and composition with an isogeny
in the reverse direction reduces to this case.
For general \(A,B\), take isogenies from a product
of simple varieties onto \(A\) and from \(B\) onto
such a product. Composition embeds the Hom group
in the sum of the Hom groups of pairs of factors,
giving the indicated bound.

\subsection{Two kernels of restricted power}
\label{ib:hom-height}

For \(G=N,M,T,U,B\) every map from \(N\) or \(M\)
factors through \(G[F]\) by naturality of relative
Frobenius. These kernels over \(k\) are flat of
finite presentation, and formation of the kernel
commutes with base change. Thus the correspondence
of Gabriel \cite[VII A, 7.2 and 7.4]{ib:gabriel-viia},
in the form of Theorem~\ref{ib:cotangent-height},
works here over every \(R\). Since the two source
generators have restricted powers \(0\) and the
generator itself, evaluation on them gives
\[
  \underline{\Hom}(N,G)=\ker P_G,\qquad
  \underline{\Hom}(M,G)=\ker(1-P_G)
\]
on \(\Lie G=\Lie(G[F])\). For \(N,U\) the power is
zero and for \(M,T\) it is \(x\mapsto x^p\) in
the bases of Lemma~\ref{ib:height-defect}.
In particular the block for \(M,N\), in the order
used in the second row of scan~165, is
\(\left(\begin{smallmatrix}P&0\\N&U\end{smallmatrix}\right)\).
The bottom left entry is invisible on field points.

For \(G=B\), let \(g=\dim B\) and
\(a=\dim_k\ker(P_B\colon\Lie B(k)\to\Lie B(k))\),
with \(\Lie B(k)\) denoting the tangent space at
the identity. Choose a basis starting with the
kernel on \(k\)-points. The images of the remaining
basis vectors under \(P_B\) are independent since
\(k\) is perfect. The equations for \(H_N\) are
therefore \(x_i^p=0\) for the last \(g-a\) coordinates.
On the other hand \(1-P_B\) has identity differential
everywhere. Its kernel is \'etale of finite type
and hence finite. Its order can be read off without
choosing coordinates. The perfect pairing at \(n=p\)
in \S\ref{ib:abelian-row} identifies
\[
   \Hom_k(M,B)=\Hom_k(M,B[p])
              \simeq\Hom(B^\vee[p](k),\mathbf Z/p)
\]
by composition of a map \(M\to B[p]\) with a character
of \(B[p]\).
Thus with \(p^f=\#B^\vee[p](k)\) there are
noncanonical isomorphisms
\[
             H_N\simeq U^a\times N^{g-a},
             \qquad H_M\simeq P^f .
\]
For an ordinary elliptic curve the pair is \(N,P\),
for a supersingular one it is \(U,0\). In fact
self-duality gives \(f=1,0\) respectively, and
in dimension one a nonzero restricted power
\(x\mapsto c x^p\) gives exactly \(p\) fixed
points. In the supersingular case the entry
\(B[p]\) in row \(P\) is itself connected, since
it has only one geometric point. One must allow
this case too when reading the descriptions of
finite groups in the upper right of scan~165.

\subsection{The character group as source}
\label{ib:hom-v}

There are two different uses of the letter \(V\)
on scan~163. The group of characters of \(U\) occurs
on the left. On the right the vector group of the
invariant differentials represents the tangent
vectors. For any finite commutative \(k\)-group
scheme \(K\), Theorem~\ref{ib:finite-characters} and
Proposition~\ref{ib:additive-bidual} give
\begin{equation}\label{ib:v-lie}
  \underline{\Hom}(V,K)
  \simeq\underline{\Hom}(K^D,V^D)
  \simeq\underline{\Hom}(K^D,U)
  \simeq\Lie K.
\end{equation}
Indeed, pair with \(K^D\) and interchange the
variables. In the last term before \(\Lie K\)
one needs a primitive of
\(\mathcal O(K^D_R)=\mathcal O(K_R)^\vee\).
For a linear functional \(d\) on \(\mathcal O(K_R)\)
primitivity reads
\[
          d(ab)=e(a)d(b)+d(a)e(b),
\]
where \(e\) is augmentation. This is precisely
a tangent vector at the identity. Addition of the
primitives gives addition of vectors.

For \(G=T,U,B\) we may use \(K=G[F]\).
Indeed relative Frobenius kills \(V\). On each
stage \(X_n\) of Proposition~\ref{ib:additive-bidual}
the positive coefficients of the universal
character have zero \(p\)-th powers by
Proposition~\ref{ib:character-digits}. The relative
Frobenius of \(X_n\) therefore factors through its
origin. Apply naturality of relative Frobenius to
\(X_{n,R}\to V_R\to G_R\) viewed as a map from
the stage to \(G_R\). Its composite with Frobenius
of \(G_R\) is zero since the origin maps to the
identity. The stages exhaust the sheaf, proving
the factorization through \(K_R\). Hence the
answer is \(\Lie G\). Similarly the same argument
for finite targets gives the entries for
\(L,P,N,M\), and \(\mathbf Z\) has no \(p\)-torsion.
In particular the emphatic \(U\) in the \(V,U\)
position really is one copy of the additive group.

Here one can see why the enveloping algebra enters
the last example on scan~189. In the polynomial
coalgebra \(k[t]\), \(t\) primitive, the primitives
are the span of \(t^{p^i}\), \(i\ge0\), by the
binomial coefficient test. With restricted power
they form the free restricted Lie algebra on \(t\).
In fact the image of \(t\) prescribes all the
iterated powers, which commute by the adjoint
identity. Their restricted enveloping algebra is
\(k[t]\) again, since the relations express all
the generators as powers of the first and the
map back to \(k[t]\) is the identity on it. It is
this coalgebra whose finite pieces were dualized
to give \(V\). Compare Gabriel
\cite[VII B, 2.2.1--2, 2.6 and Corollary~4.4.1]{ib:gabriel-viib}
on hyperalgebras, primitives and height one.
The formal height-one equivalence there is over
a field. The character and derivation arguments
above give the asserted formula on arbitrary test
algebras. The words inserted above the enveloping
algebra on scan~189 remain uncertain
\cite[scan~189, last example]{ib:43-late}.

Finally, by transposition
\[
      \underline{\operatorname{End}}(V)
          \simeq \underline{\operatorname{End}}(U)^{\rm op}.
\]
Transposing twice gives back the original map
under evaluation. Indeed evaluation on the dual
followed by the dual of evaluation is the identity,
as is seen on a character and an element. Consequently
biduality for \(U\) gives biduality for \(V\) too.

\subsection{Additive polynomials and maps to an abelian variety}
\label{ib:hom-additive}

An additive polynomial over \(R\) has the unique form
\[
                     \sum_{i\ge0} b_i X^{p^i}
\]
with finitely many nonzero coefficients. For any
positive exponent other than a power of \(p\) there
is a mixed binomial coefficient prime to \(p\),
by expanding in base \(p\) as in
Proposition~\ref{ib:character-digits}. Comparison
of the corresponding monomial forces that coefficient
of the polynomial to vanish, even over \(R\).
This gives \(C\), with composition determined by
\(Fb=b^pF\) for \(F(X)=X^p\). Landing in \(N\)
imposes \(b_i^p=0\) for each \(i\), giving \(D_0\).
The maps \(U\to T\) all land in \(M\), so both
entries are \(V\). Pairing with \(U\) also gives
\[
      \underline{\Hom}(N,V)
          \simeq\underline{\Hom}(U,N^D)=D_0,\qquad
      \underline{\Hom}(M,V)
          \simeq\underline{\Hom}(U,P)=0,
\]
using Example~\ref{ib:alpha-p-pairing}. This accounts
for the exchange indicated at the foot of scan~163.

To compute \(J_B\), put \(K=B[p]^0\) and
\(E=\mathcal O(K)\). Since \(pU=0\), the image
of a map \(U_R\to B_R\) lies in \(B[p]_R\).
The composite into the \'etale quotient is zero
by \S\ref{ib:hom-rigid}, so the map lands in \(K_R\).
Thus the entry on scan~165 involving a finite
infinitesimal target works with this particular
target. It need not be a single simple factor.

Here are explicit equations for \(J_B(R)\). In
the finite free algebra \(E_R^\vee\), with unit
\(e\), take a sequence \(d_i\) eventually zero.
Writing \(\Delta^\vee\) for the coproduct dual to
multiplication on \(E_R\), impose
\begin{equation}\label{ib:hopf-j}
 \begin{aligned}
 d_0&=e,& d_i d_j&=\binom{i+j}{i}d_{i+j},\\
 d_i(1)&=0\quad(i>0),&
 \Delta^\vee d_m&=\sum_{i+j=m}d_i\otimes d_j.
 \end{aligned}
\end{equation}
The group law is convolution of the sequences,
\((d*d')_m=\sum_{i+j=m}d_i d'_j\). To prove the
formula write the map on functions as
\[
               a\longmapsto\sum_i d_i(a)X^i .
\]
There is a common finite degree bound by choosing
a basis of \(E\). The first line of \eqref{ib:hopf-j}
says that the map preserves counit and coproduct.
The second says that it preserves unit and product.
These identities suffice since the antipode is the
unique convolution inverse of the identity, and
the sum of maps is computed by the coproduct of
\(E\). For any fixed bound these are finitely many
polynomial equations, with the convention that
out-of-range coefficients are zero.

Over fields the only answer is zero because \(K\)
is finite connected over \(k\) and the source is
reduced. Over \(k[\varepsilon]/(\varepsilon^2)\),
in contrast, all the solutions have the form
\[
           d_0=e,\qquad d_{p^i}=\varepsilon v_i,
           \qquad v_i\in\Lie B,
\]
with the other positive coefficients zero and
only finitely many nonzero \(v_i\). Indeed the
second line says that these first-order variations
are derivations. The first gives the additive
polynomial condition, and \(\Lie K=\Lie B\) since
the differential of \([p]\) is zero.

This is also an obstruction to representability.
Compare Cotner's tangent space argument
\cite[Example~4.2, p.~15]{ib:cotner-hom}.
If \(\dim B>0\), \(J_B\) cannot be an algebraic
space. An affine \'etale chart through a point
over zero would give a single degree bound on the
universal map there. Every one of the dual number
solutions lifts through that chart by formal
\'etaleness starting at the same \(k\)-point.
A fixed nonzero tangent vector in arbitrarily high
positions contradicts the bound. The same proof
applies to \(C\) and \(D_0\) with
\(\varepsilon X^{p^i}\). It applies to the
bicharacters below with \(1+\varepsilon X^{p^i}Y\).

In particular, one should distinguish the two
parts of the \(U\) row in the grouped table on
scan~165. The margin marked \(\alpha\) explicitly
mentions \(D(\mathbb G_a)\). Where the earlier
reading gives \emph{pro-algebraic} the paired edition
reads \emph{ind-algebraic}. The latter seems preferable
on the sheet. The increasing union of
Proposition~\ref{ib:additive-bidual} explains it
without assuming that the finite stages are groups.
The small headings
are hard to place \cite[scan~165]{ib:43-early}.
At \(\beta\) the French transcription reads
\emph{\(k\)-simple}, the linked English text
\emph{\(k\)-smooth}. The descending stroke before
the tall letter favours the first reading, whose
intended sense remains uncertain. If the entry in
question is \(\underline{\Hom}(U,N)\), the subgroup
given by the first coefficient is nonzero and
proper. The functor also fails the infinitesimal
lifting test. Over \(k[s]/s^p\) the polynomial
\(sX\) maps to \(N\), but every lift of its linear
coefficient to \(k[s]/s^{p+1}\) has \(p\)-th power
\(s^p\ne0\). Thus neither simplicity as a sheaf of
abelian groups nor formal smoothness can be used
to restore the heading.

\subsection{Bicharacters of two additive groups}
\label{ib:bi-characters}

It remains to determine the entry \(W\). In the
language of tensor products one would pair two
unipotent groups into a group of multiplicative
type. Bauer and Carlson
\cite[Theorems~1.3 and 13.1, pp.~2526 and 2580]{ib:bauer-carlson}
construct the tensor product of affine commutative
groups over a perfect field and describe its dual
in the unipotent case by formal Dieudonn\'e modules.
Their Example~10.4 on p.~2564 has a useful feature
for our question. In the calculation with Witt
covectors the operator on the double array shifts
both indices together, so the difference of the
indices separates the summands. Here the same
indexing can be seen directly in polynomials. We
need the calculation after extension to arbitrary
\(k\)-algebras, which we give using the character
formula of Rosengarten
\cite[Lemmas~2.2.3--5]{ib:ros-tate}.

\begin{proposition}\label{ib:bichar-formula}
A pairing \(U_R\times U_R\to T_R\) additive to
multiplicative in each variable has a unique expression
\[
  \prod_{d\in\mathbf Z}
    Q_d\bigl(X^{p^{d_+}}Y^{p^{d_-}}\bigr),
  \qquad d_\pm=\max(\pm d,0),
\]
where \(Q_d\in V(R)\) and all but finitely many
\(Q_d\) are \(1\). This is an isomorphism of groups
from \(W(R)\) onto \(\underline{\Hom}(U,V)(R)\).
Interchanging the two arguments sends the component
\(d\) to \(-d\).
\end{proposition}

\begin{proof}
Write \(P(X,Y)\) for the polynomial of the pairing.
It is \(1\) on the axes and \(P^p=1\) since \(pU=0\).
Thus the ideal \(I\) generated by its nonconstant
coefficients is nilpotent. Indeed it is generated by
finitely many elements of \(p\)-th power zero, and
every element of \(I\) also has \(p\)-th power zero.
For \(c\in I\) and \(i,j\ge0\) the polynomial
\[
                  E_p(c X^{p^i}Y^{p^j})
\]
is a pairing, since addition in either variable
splits the exponential and all terms of degree at
least \(p\) in \(c\) vanish.

We first show that \(P\) is a product of these
polynomials with one coefficient \(c_{ij}\) per
position and finite support. Start with the product
\(1\), which suffices modulo \(I\). Suppose the
product agrees with \(P\) modulo \(I^n\), \(n\ge1\).
Divide \(P\) by this product. Modulo \(I^{n+1}\) the
quotient is \(1+H\), where \(H\) is additive in each
variable with coefficients in \(I^n/I^{n+1}\).
This follows from the pairing identities since
\(I^{2n}\subset I^{n+1}\). The mixed binomial
coefficient test works for coefficients in a module,
so
\[
               H=\sum_{i,j} h_{ij} X^{p^i}Y^{p^j}.
\]
Add lifts in \(I^n\) of the nonzero \(h_{ij}\) to
the corresponding \(c_{ij}\), using zero at positions
not yet present. The terms of higher degree in
each exponential change by elements of \(I^{n+1}\),
since every old coefficient belongs to \(I\).
The resulting product agrees with \(P\) modulo
\(I^{n+1}\). This finishes after finitely many steps.

For uniqueness take the ideal generated by the
coefficients of two factorizations. It too is
nilpotent. If the two lists agree modulo its \(n\)-th
power, subtracting the products modulo its next
power gives just the differences of the coefficients
against the distinct monomials \(X^{p^i}Y^{p^j}\).
Thus agreement modulo the first power implies
agreement at every stage.

To read the answer put \(d=i-j\). Here is the
first corner of the array, with \(i\) increasing
downwards. The entries indicate the factor \(Q_d\)
to which each parameter belongs.
\[
 \begin{array}{c|rrrr}
 i\backslash j & 0&1&2&3\\ \hline
 0& 0 &-1&-2&-3\\
 1& 1 & 0&-1&-2\\
 2& 2 & 1& 0&-1\\
 3& 3 & 2& 1& 0
 \end{array}
 \qquad
 Q_d(t)=\prod_{r\ge0}
       E_p(c_{d_++r,d_-+r}\,t^{p^r}).
\]
Proposition~\ref{ib:character-digits} identifies
the list along each diagonal exactly with a polynomial
character. Multiplication of pairings multiplies
these characters separately by uniqueness. The law on the \(c_{ij}\)
need not be componentwise addition. For example in
characteristic two, multiplying \(1+uXY\) and
\(1+vXY\) for \(u^2=v^2=0\) produces the term
\(uvX^2Y^2\) one step farther along the same diagonal.
Transposition reverses the sign of \(d\).
\end{proof}

There is a check against both neighbouring entries.
Restriction in \(X\) to \(N\) retains just \(i=0\)
and gives
\[
             E_p\left(X\sum_j c_{0j} Y^{p^j}\right).
\]
Indeed \(X^p=0\) now kills all higher cross terms
in the exponential identity. Via the self-duality
of \(N\) this is precisely the additive polynomial
in \(D_0\) above. Restricting both variables gives
\(E_p(c_{00}XY)\), a pairing on \(N\times N\).
It corresponds
to multiplication by \(c_{00}\) in
\(\underline{\Hom}(N,N^D)=U\).
Consequently the image under double restriction
is just \(N\subset U\). The equation \(c_{00}^p=0\)
gives the inclusion, and the factor \(E_p(c_{00}XY)\)
already gives every such coefficient on \(U\times U\).

Thus there are four genuinely different calculations
behind the difficult entries of scan~163. They use
the coefficients of additive polynomials, the
character group law, the simultaneous shift in two
variables and the coalgebra of the infinitesimal
part of an abelian variety. They take place in the
category of abelian sheaves. The proposal on
scan~193 to form extensions in a category of groups
on ind-affine schemes leaves abelianity in question
\cite[scan~193]{ib:43-late},
\cite[calculation 667]{ib:second-picard}.
None of the computations requires that proposal.

\section{Two finiteness questions for an affine group}
\label{ib:affine-limits}

For the additive group, the monomials of bounded degree
serve two purposes. They give a finite piece of the
coalgebra and, by duality, a finite scheme of characters.
Can one still pass from one construction to the other
if one knows only that the coordinate module is free?

The two questions occur together on cote~43. At the
bottom of scan~185 Grothendieck asks whether the
coordinate algebra is built from finitely generated
algebras stable under the coproduct. On scan~186 he
considers the continuous multiplication on a product of
copies of the field. On scans~187--189 he
discusses the pairing and proposes the dual group. On
scan~192 he returns to approximation of the original
group, this time over a ring
\cite[scans~185--192]{ib:archive-en-ii}.
Compare the readings \cite[scans~186, 188 and 192]{ib:43-late}
and the related questions distinguished in
\cite[questions~144--146]{ib:second-picard}.

Over a field both constructions work. Over a ring,
even the dual numbers, a commutative group with free
coordinate module can have an ind-finite Cartier dual
while admitting no presentation as an inverse limit
of affine group schemes of finite type. We will
calculate both sides of this example. The distinction
also answers the question of Arinkin and Mundinger
\cite[Remark~2.5.2, p.~13]{ib:arinkin-mundinger}
about filtered colimits of coalgebras, with finiteness
taken over the base ring as in their Theorem~2.5.1.

\subsection{Which coefficients stay together?}

Write \(G=\Spec A\) over a commutative ring \(R\).
The multiplication in \(A\) is commutative. The
coproduct \(\Delta\) is cocommutative when \(G\)
is commutative. We write \(\epsilon\) for the counit
and \(s\) for the antipode. The two tests on scan~192
concern a finitely generated submodule \(V\subset A\)
and the subalgebra \(A_V\) it generates. They are
\begin{equation}\label{ib:two-tensor-tests}
 \begin{aligned}
 \Delta V&\subset
      \operatorname{im}(V\otimes_R V\longrightarrow A\otimes_R A),\\
 A_V\otimes_R A_V&\longrightarrow A\otimes_R A
       \quad\text{is injective}.
 \end{aligned}
\end{equation}
The first test asks that both factors be controlled
at once. The second allows one to regard the
coproduct on the generated algebra as a map into
its own tensor square. In verifying the Hopf
identities we shall also check the passage to the
tensor cube and the stability under inversion.
This avoids any reliance on how the overwritten
ordinal in the bracket on that sheet is read.
We use \emph{affine group scheme} for the object
on the right of the comparison at the foot of the
sheet. One reading of the abbreviation is
\emph{alg.}, another \emph{sch.}
\cite[scan~192]{ib:43-late}. No finite type
condition is imposed there in the argument below.

\begin{proposition}\label{ib:finite-coefficients}
Suppose \(R\) is a field or a Dedekind domain and
\(A\) is flat over \(R\). Every finite subset of
\(A\) lies in a finite projective subcoalgebra.
The group \(G\) is an inverse limit of flat affine
groups of finite presentation over \(R\).
Over a field the transition morphisms in this
presentation are faithfully flat.
\end{proposition}

\begin{proof}
Over a field this is the argument with matrix
coefficients of Bertin
\cite[11.12--14]{ib:bertin-vib} and Milne
\cite[VIII, 4.3--6 and 8.1--2]{ib:milne-affine},
used also in \cite[C12]{ib:sa19-check}.
For the first step over a ring we use the
subcomodule argument of Serre as given in
\cite[11.8 bis, pp.~413--414]{ib:bertin-vib}.
Given a finite set \(F\), choose a finitely generated
submodule \(P\subset A\) containing all the first
factors in expressions for \(\Delta x\), \(x\in F\).
Put
\[
   W=\ker\bigl(A\xrightarrow{\Delta}A\otimes A
                    \longrightarrow (A/P)\otimes A\bigr).
\]
Here and below the tensor product is over \(R\).
By the counit \(W\subset P\), hence \(W\) is
finitely generated since \(R\) is noetherian.
Coassociativity gives \(\Delta W\subset W\otimes A\).
Indeed applying the displayed composite to the
first factor of \(\Delta w\) gives zero, and
tensoring the kernel with \(A\) is exact by flatness.
Thus \(W\) is a finite subcomodule containing
the given set.

Over either base in the proposition \(W\) is projective,
being finitely generated and torsion free. Choose
\(w_i\in W,\ \lambda_i\in W^*\) with
\(w=\sum_i\lambda_i(w)w_i\). Put
\(c_{ij}=(\lambda_i\otimes 1)\Delta w_j\).
Applying the comodule law and the counit gives
\[
 \Delta c_{ij}=\sum_l c_{il}\otimes c_{lj},
 \qquad
 w_j=\sum_i\epsilon(w_i)c_{ij}.
\]
The span \(V\) of the \(c_{ij}\) thus passes the
first test and contains \(W\). It too is finite
projective. The same coefficient argument works
for a flat coalgebra without a multiplication.

Both \(V\) and \(A\) are flat, so the tensor powers
of the inclusion are injective, by replacing one
factor at a time. Thus the identities for a
coalgebra hold in \(V\). For the group calculation,
enlarge \(V\) to \(V+sV\). The formula for
\(\Delta s\) reverses the factors and applies \(s\)
to each. Also \(s^2=1\). The subalgebra generated
by this enlarged module is stable under inversion.
It is torsion free and hence flat over \(R\).
Thus the second test holds and so does its analogue
in degree three. This gives a Hopf subalgebra of
finite type, hence of finite presentation.

Taking two finite sets of algebra generators together
shows that these Hopf subalgebras are directed by
inclusion. They exhaust \(A\), giving the required
limit. Over a field apply \cite[11.14]{ib:bertin-vib}
to the inclusions. In the factorization of the
corresponding group morphism by its kernel, the
map from the quotient to the target is a closed
immersion. Its defining ideal vanishes by the
injectivity on coordinate rings. Thus the faithfully
flat map onto the quotient gives the transition
map itself.
\end{proof}

The module condition in the proof matters twice.
For example, the same argument works if \(R\)
is commutative semihereditary and \(A\) is
projective, with finite \emph{type} in the
conclusion about Hopf algebras. Indeed, to obtain
\(W\) take the span of all coefficients
\((1\otimes\lambda)\Delta x\) for \(x\) in the
given set and \(\lambda\in A^*\)
\cite[11.8]{ib:bertin-vib}.
A finite dual family suffices on the finitely many
second factors appearing here, by projecting a free
module onto \(A\). It follows that \(W\) is finite,
contains the \(x\) and satisfies
\(\Delta W\subset W\otimes A\), by coassociativity.
Finitely generated submodules of a projective
module are projective in this case. Indeed in a finite
free module project onto one coordinate, split off
the resulting finitely generated ideal, and induct
on the number of coordinates. The subalgebra at the
last step is flat as a filtered union of such
submodules. Compare Kihara's local finiteness
theorem for corings \cite[abstract]{ib:kihara}.
Here we have used only the commutative base case
and given the argument.

\subsection{The coefficient image on a regular surface}

There is a further distinction in regular dimension
two. Proposition~13.2 of the addition to Expos\'e~VI~B
\cite[pp.~435--437]{ib:bertin-vib} treats an affine
flat group over a regular noetherian scheme of
dimension at most two. Part (i) gives a closed
embedding into a linear group in the finite type
case. Part (ii) states that in general the coordinate
algebra is a filtered union of flat Hopf subalgebras
of finite type. The proof uses a lemma of Gabber
to make a finite subcomodule locally free. Passing
to the algebra of its matrix coefficients raises
a separate flatness question.

For example, take \(R=k[u,v]\) over a field and
\(A=R[x,y,t,z]\), with \(x,y,t\) primitive and
\[
  \Delta z=z\otimes1+1\otimes z+
                x\otimes ut+y\otimes vt.
\]
This is the group of quadruples with addition in
the first three coordinates and with the bilinear
term \((ux+vy)t'\) added to \(z+z'\) in the last.
Bilinearity gives associativity, and inversion
negates the first three coordinates and takes \(z\)
to \(-z+(ux+vy)t\). The right subcomodule
\(W=R\{1,x,y,z\}\) is free and even split in \(A\)
as a module. Its matrix for right translation is
upper triangular with diagonal entries \(1\), so
the image of the coordinate ring of \(\mathrm{GL}(W)\)
is exactly
\[
              R[x,y,z,ut,vt]\ \subset\ A .
\]
This algebra contains the ideal \(I=(u,v)\) as
a module summand, via \(a\mapsto at\) and extraction
of the coefficient of \(t\). Now \(I\otimes_R I\)
has the nonzero element \(u\otimes v-v\otimes u\)
in the kernel of multiplication. Reduce the two
factors modulo the maximal ideal to see nonvanishing.
Hence \(I\) is not flat, and the same tensor,
with \(u,v\) replaced by \(ut,vt\), prevents
injectivity in the second test of
\eqref{ib:two-tensor-tests} for the image algebra.

Thus the flatness required in (ii) needs more
than taking such images. The example leaves (i)
untouched and does not decide the existence in
(ii) of a different family of flat subalgebras.
Here adjoining \(t\) already gives all of \(A\).
For the question asked on scan~191 there is a way
to dispense with flatness of the approximations.
We give it over an affine base. It uses the two
equivariant maps in the reconstruction argument
of Milne \cite[X, Lemma~1.1 and Theorem~1.2,
pp.~151--153]{ib:milne-affine}.

\begin{proposition}\label{ib:finite-diagrams}
Suppose \(A\) is flat and each finite subset lies
in a finite projective right subcomodule of \(A\).
Then \(G\) is an inverse limit of affine group
schemes of finite presentation. This applies in
particular over a regular noetherian ring of
dimension at most two.
\end{proposition}

\begin{proof}
Use all such subcomodules \(W\). They are directed
under inclusion, by taking finite sets of generators.
For each finite diagram of the following kind take
the group of tuples of automorphisms \(h_W\)
satisfying the indicated equations. The equations
are imposed after arbitrary base change. Each
involves only the displayed modules.
\begin{enumerate}
\item Commute with the inclusions, and fix \(1\)
whenever it belongs to \(W\).
\item For multiplication \(m:W\otimes V\to U\),
where \(U\) contains all products, require
\(h_U m=m(h_W\otimes h_V)\).
\item Write \(d:W\to W\otimes U\) for the
coaction with its coefficients in \(U\). Require
\[
                 d h_W=(1\otimes h_U)d .
\]
\end{enumerate}
For the last condition take \(U\) containing the
finitely many second factors in the coactions of
a generating set of \(W\). The factorization exists
and is unique by flatness of \(W\). This map is
equivariant with the trivial action on the first
target factor, by coassociativity and the inclusion
\(W\otimes U\otimes A\subset W\otimes A\otimes A\).
All three conditions are therefore satisfied by
right translation.

These are subgroup conditions, since they are
preserved by composition and inversion. For each
finite choice they cut out a closed subgroup of
finite presentation in a finite product of general
linear groups. Indeed, locally where the modules are
free, invertibility in each factor is given by
inverting a determinant, and each map equality is
a finite list of polynomial equations. These
descriptions agree on overlaps. Take the inverse
system under enlargement of the finite lists.

A point of its limit over an \(R\)-algebra \(T\)
gives an endomorphism \(h\) of \(A\otimes T\)
by passage to the direct limit in (1). By (1)
and (2) it is a unital algebra map. Hence
\(g=\epsilon_T h\) is a \(T\)-point of \(G\),
where \(\epsilon_T\) is the base change of the
counit. Apply \(1\otimes\epsilon_T|_{U\otimes T}\)
to (3). One gets, in \(W\otimes T\) itself,
\[
                 h_W=(1\otimes g)d_T ,
\]
where \(g\) on the right is restricted along
\(U\otimes T\to A\otimes T\). This recovers
every member of the tuple, even if an inclusion
ceases to be injective after base change.
Conversely the counit recovers \(g\) from right
translation. This proves the assertion on all
test rings.

Finally, over the indicated regular base start
with the finite subcomodule given by the kernel
in the proof of Proposition~\ref{ib:finite-coefficients}.
On its locally free locus it is already a vector
bundle. The complement has codimension at least
two by torsion freeness. Gabber's lemma
\cite[13.1 and the proof of 13.2]{ib:bertin-vib}
identifies its reflexive hull with the direct
image from this open set, embeds the hull in \(A\)
and commutes this direct image with tensoring by
\(A\). Thus the coaction extends to the hull.
A finite reflexive module here is projective.
Indeed, dualizing a finite free presentation
of its dual realizes it as a second syzygy,
and the ring has global dimension at most two.
\end{proof}

\subsection{The first test over the dual numbers}

In the revised Expos\'e~VII~B the editors give
a useful warning \cite[1.3.6, note~63,
p.~533]{ib:gabriel-viib}. Over \(k[t]/(t^n)\)
they take a group-like element \(\phi\) and a
second generator \(x\) with reduced coproduct
\(t x\otimes x\). For \(n=4\), the second
filtration step there is spanned by \(\phi\)
and \(t^2x\). The offending term in
\(\Delta(t^2 x)\) is \(t^3 x\otimes x\), whereas
a tensor of two members of that step has zero
coefficient at \(x\otimes x\). The entire coalgebra
in this example is finite free. To rule out
\emph{every} finite enlargement we shall make the
reduced coproduct move to the next generator.

\begin{theorem}\label{ib:escaping-coefficients}
Let
\[
 R=\mathbf F_2[e]/(e^2),\qquad
 A=R[x_0,x_1,\ldots]/(x_i^2\mid i\ge0).
\]
The following formulas give a commutative affine
group scheme \(G=\Spec A\) whose coordinate module
is free.
\begin{equation}\label{ib:successive-law}
 \begin{aligned}
 \Delta x_i &= x_i\otimes1+1\otimes x_i
                   +e\,x_{i+1}\otimes x_{i+1},\\
 \epsilon(x_i)&=0,\qquad s(x_i)=x_i.
 \end{aligned}
\end{equation}
No finitely generated \(R\)-submodule containing
\(x_0\) passes the first test of
\eqref{ib:two-tensor-tests}. In fact
\begin{enumerate}
\item \(A\) is not a filtered colimit of coalgebras
finite as \(R\)-modules.
\item \(G\) is not an inverse limit of a cofiltered
system of affine \(R\)-group schemes of finite type.
\end{enumerate}
The second assertion holds even if the groups in
the system are allowed to be noncommutative
or nonflat.
\end{theorem}

\begin{proof}
The square-free monomials \(x_S=\prod_{i\in S}x_i\),
for finite subsets \(S\) of the nonnegative integers,
are a basis, with \(x_\varnothing=1\).
Over an \(R\)-algebra \(T\), the points are
sequences \(a=(a_i)\) of elements of square zero.
Their law is
\[
        (a*b)_i=a_i+b_i+e\,a_{i+1}b_{i+1}.
\]
It again has square-zero coordinates. In either
association of three factors, the \(i\)-th
coordinate is
\[
 a_i+b_i+c_i+
 e(a_{i+1}b_{i+1}+a_{i+1}c_{i+1}+b_{i+1}c_{i+1}),
\]
since \(e^2=0\). The law is symmetric, the zero
sequence is the identity and \(a*a=0\).
This verifies all the formulas.

Write \(\lambda_i\) for the coefficient of the
singleton monomial \(x_i\). For \(f\in A\),
\begin{equation}\label{ib:successive-test}
 (\lambda_{i+1}\otimes\lambda_{i+1})\Delta f
                         =e\,\lambda_i(f).
\end{equation}
Indeed, to give total degree two in the two
factors a monomial of degree at least two must
have degree exactly two and contribute two
linear terms. Its indices are distinct, so it
cannot give the same singleton in both factors.

For any submodule \(V\) satisfying the first test
put \(J_i=\lambda_i(V)\), an ideal of \(R\).
Equation~\eqref{ib:successive-test} gives
\[
                   eJ_i\subset J_{i+1}^{\,2}.
\]
Every proper ideal of \(R\) has square zero.
Consequently \(J_i=R\) forces \(J_{i+1}=R\).
The obstruction repeats at each step.
\[
\begin{array}{c@{\quad}c@{\quad}c@{\quad}c@{\quad}c}
 x_0 & \longmapsto & e\,x_1\otimes x_1
     & &\\
 & & x_1 & \longmapsto & e\,x_2\otimes x_2\\
 J_0=R & \Longrightarrow & J_1=R
       & \Longrightarrow & J_2=R\ \cdots
\end{array}
\]
The two upper arrows give reduced coproducts.
The lower arrows concern coefficients. They do
not require \(x_1,x_2,\ldots\) themselves to lie
in \(V\).

If \(x_0\in V\), all the \(J_i\) are therefore
\(R\). In particular \(V\) cannot be contained in
the subalgebra on any finite set of variables.
This excludes both a finitely generated submodule
and a finitely generated subalgebra.

The image of any coalgebra morphism into \(A\)
passes the first test, by applying the morphism
to both tensor factors. No injectivity of tensor
products of images is needed. Filtered colimits
of coalgebras are formed on the underlying modules.
Indeed the coproducts induce a map to the tensor
square of the colimit and the identities can be
tested on each incoming module. Thus \(x_0\)
would come from one stage, which proves (1).
Likewise the coordinate ring of an inverse limit
of affine group schemes is the filtered colimit
of their coordinate rings with the induced Hopf
operations. The image of each would be a finitely
generated subalgebra passing the first test. This
proves (2).
\end{proof}

The failure starts exactly at the passage from one
tensor factor to two. The module
\[
 W=R\,1+R\,x_0+R\,e x_1
\]
is a finite right subcomodule of \(A\).
The reduced coproduct of \(x_0\) is
\((e x_1)\otimes x_1\), and that of \(e x_1\)
vanishes. The summand \(R\,e x_1\) is not
projective. In fact no finite projective right
subcomodule contains \(x_0\), since its coefficients
would give a \(V\) as in the proof of
Proposition~\ref{ib:finite-coefficients}.
On setting \(e=0\) one recovers the product of
copies of \(\alpha_2\), the limit of its finite
subproducts. Even the whole underlying scheme over
\(R\) has the analogous presentation by projection
onto finite sets of coordinates. The projections
are no longer group homomorphisms.

This answers the question on scans~191--192,
including the suggestion of freeness. It also
gives a countably free, hence flat Mittag-Leffler,
counterexample for Remark~2.5.2 of
\cite{ib:arinkin-mundinger}. The assertion about
coalgebras in part~(1) allows arbitrary transition
maps. In particular changing from subcoalgebras
to images does not suffice.

Compare the size bounds of Barr
\cite[1.2--3.1, pp.~602--603]{ib:barr-coal}
and Positselski
\cite[Theorems~3.2 and 4.1]{ib:pos-coal}.
Barr alternates two enlargements, adjoining factors
in expressions for coproducts and solutions of finite
systems of linear equations. The union is pure,
so that the tensor tests for the coalgebra maps
hold. Positselski obtains directed colimits of
coalgebras with countably presented underlying
modules, retaining flatness in the flat case.
In his argument one first specifies the two
structure maps, then imposes the equalities for
coassociativity, counit and, when required, symmetry.
Countable presentation leaves room for the infinite
sequence in \eqref{ib:successive-law}.

\subsection{Open ideals and characters}

Return to scans~186--189. There is a tension on
scan~186 between the suggestion that a condition
is superfluous and the negative wording in the
parenthesis \cite[scan~186]{ib:43-late}.
The question of open ideals on scan~188 has a
positive answer under the freeness hypothesis
there, over any commutative ring \(R\).
The proof is the finite generation argument
in the revised Expos\'e~VII~B
\cite[0.3.1 and 0.4, pp.~510--511 and 516]{ib:gabriel-viib}.
For the more general passage from an algebra
in pro-modules satisfying the Mittag-Leffler
condition to a system of algebras see Arinkin
and Mundinger \cite[Theorem~2.5.1]{ib:arinkin-mundinger}.
They use the threefold product to obtain two-sided
ideals.

Indeed let \(B=R^I\) with the product topology,
\(R\) discrete, and let an associative unital
\(R\)-algebra multiplication on \(B\) be jointly
continuous. Every open submodule \(K\) contains
a kernel of projection onto finitely many
coordinates. In particular \(B/K\) is finitely
generated. Choose open submodules \(P,Q\) with
\(PQ\subset K\), and lifts \(b_i\) of finitely many
generators of \(B/P\). Shrink \(Q\) so that
\(b_iQ\subset K\) for each \(i\). Now \(BQ\subset K\).
Apply the argument on the other side with \(Q\)
in place of \(K\) to find an open submodule \(L\)
with \(LB\subset Q\). Thus
\[
           L\subset BLB\subset K .
\]
Here products denote spans. The middle term is
an open two-sided ideal. Completeness of the
product therefore gives, as topological algebras,
\[
                  B=\varprojlim_J B/J ,
\]
where \(J\) runs through the open two-sided ideals.
Each quotient is finite as an \(R\)-module. Nothing
in the argument makes these quotients projective.

\begin{proposition}\label{ib:open-dual}
Let \(G=\Spec A\) be commutative and \(A\) free as
an \(R\)-module. Give \(B=\operatorname{Hom}_R(A,R)\)
the topology of pointwise convergence and the
convolution product dual to \(\Delta\). On affine
test schemes one has
\[
 G^D=\varinjlim_J\Spec(B/J),\qquad G^{DD}=G .
\]
The schemes in the first formula are finite over
\(R\) and their transition maps are closed immersions.
The second isomorphism is induced by evaluation.
\end{proposition}

This is the free case of Arinkin and Mundinger
\cite[Theorem~3.1.5, p.~16]{ib:arinkin-mundinger}.
They credit Drinfeld for the use of flat
Mittag-Leffler modules and report an independent
proof by Mathew and Vologodsky for countably
generated projective coordinate modules
\cite[p.~4, including note~4]{ib:arinkin-mundinger}.
For the projective case in the language of functors
of monoids compare \'Alvarez, Sancho and Sancho
\cite[Theorem~3.5]{ib:ass-cartier}. We spell out
the argument to distinguish the two kinds of
finite approximation in the manuscript. For the countably
generated projective case compare also Kothari and Mundinger
\cite[Proposition~2.1.13, pp.~6--7]{ib:km-connected}.
Their functor on a cocommutative coalgebra takes group-like
elements after extension of scalars. They pass by linear
duality to the pro-algebra and apply Arinkin and Mundinger.
We shall see directly why its finite algebra quotients need
not give a covering by finite projective subcoalgebras.

\begin{proof}
Choose a basis \(a_i\), \(i\in I\), of \(A\).
Then \(B=R^I\). Each coordinate of a convolution
product uses just the finite list of coefficients
of \(\Delta a_i\). Hence multiplication is
continuous, and we have the open ideals above.

Over an \(R\)-algebra \(T\), a continuous linear
map \(B\to T\), for \(T\) discrete, is given
by a finite sum \(f=\sum a_i\otimes t_i\).
It is a unital algebra map exactly when
\[
                \Delta_T f=f\otimes_T f,\qquad
                \epsilon_T(f)=1 .
\]
Indeed the two sides of the first equation are
tested on pairs of basis functionals. Evaluation
on the unit of \(B\) gives the second. The
antipode gives \(f^{-1}=s_T(f)\), so these are
exactly the characters of \(G_T\) on scan~188.
A continuous algebra map factors through some
\(B/J\), and intersections of open ideals are
open for finite families. This proves the first
formula. Multiplication of characters is
multiplication of the corresponding elements \(f\).
It need not preserve individual stages, as we
saw in Proposition~\ref{ib:additive-bidual}.

A function on this union after base change to
\(T\) is a compatible family of functions on the
stages. Its module is
\begin{equation}\label{ib:dual-functions}
 \varprojlim_J (B/J)\otimes_R T
       \ \simeq\ \operatorname{Hom}_R(A,T).
\end{equation}
To see this use all open submodules in the limit.
Both the open ideals and the kernels of projection
to finitely many coordinates are cofinal among them, with the smaller submodules giving the later indices.
Using the latter gives the product \(T^I\). In the
same way functions on the square of the union
give \(\operatorname{Hom}_R(A\otimes_R A,T)\), by
using two independent finite sets of coordinates.
These arguments take the limit \emph{after} tensoring.

For clarity, the map to a stage \(B/J\) from
the product description of functions sends
\(b:A\to T\) to
\[
                 \sum_i \overline{a_i^*}\otimes b(a_i),
\]
where \(a_i^*\) is the corresponding coefficient
functional. Only finitely many summands survive.
The universal character on that stage is
\(\sum_i a_i\otimes\overline{a_i^*}\).
Multiplying two universal characters shows that
the pullback of \(b\) under multiplication on
\(G^D\) corresponds to \(a\otimes a'\mapsto b(aa')\).
The product of its two pullbacks under the projections
corresponds to \(a\otimes a'\mapsto b(a)b(a')\).
The value at the identity is \(b(1)\). Hence
a character of \(G^D_T\) amounts to a unital
algebra map \(A\to T\). Conversely evaluation
at such a map is a unit on every stage and gives
that character. All the descriptions commute
with base change, proving biduality.
\end{proof}

Over a field, finite subcoalgebras in
Proposition~\ref{ib:finite-coefficients} yield the
open ideals by taking annihilators. Conversely
dualizing a finite quotient gives a finite
subcoalgebra, and taking smaller open ideals
exhausts \(A\) in this way. Over a ring, the
map from the tensor square of the dual of a
finite quotient to the dual of its tensor square
need not be an isomorphism. The use of all stages
together in \eqref{ib:dual-functions} avoids that
step. In particular one can construct the group
asked for on scan~189 without assuming the
sufficient condition proposed there.

\subsection{The dual of the example}

For Theorem~\ref{ib:escaping-coefficients} we
can see the failure of flatness directly on
characters. In particular it cannot be remedied
by a different choice of finite stages.

\begin{proposition}\label{ib:dual-nonflat}
For \(R,A,G\) as in Theorem~\ref{ib:escaping-coefficients}
the characters over \(T\) are
\begin{equation}\label{ib:dual-sequence}
    \prod_{i\ge0}(1+a_i x_i),\qquad
    a_0^2=0,\qquad a_{i+1}^2=e a_i,
\end{equation}
where the \(a_i\in T\) have finite support.
Their group law is coordinatewise addition.
They form an increasing union of finite subgroup
schemes, none of which is flat. No family of
schemes flat over \(R\) maps to \(G^D\) so as to
cover it even locally for the fppf topology.
\end{proposition}

\begin{proof}
In \(B\) let \(u_S\) extract the coefficient of
\(x_S\) and put \(u_i=u_{\{i\}}\).
Equation~\eqref{ib:successive-test} gives
\[
 u_0^2=0,\qquad u_{i+1}^2=e u_i .
\]
When \(i\notin S\) one has
\(u_S u_i=u_{S\cup\{i\}}\). Indeed any use of
the term multiplied by \(e\) in
\eqref{ib:successive-law} gives a common index
in the two tensor factors or gives zero. The
ordinary terms give precisely one decomposition
with disjoint prescribed sets. Thus the product
of distinct \(u_i\)'s is the corresponding
\(u_S\), with \(u_\varnothing=\epsilon\).
The relations displayed above present the
subalgebra they generate, since they reduce any
monomial to a multiple of a square-free one and
the \(u_S\) are linearly independent.

This subalgebra is dense in the product \(B\).
A continuous homomorphism to a discrete \(T\)
must send all but finitely many \(u_i\) to zero.
Conversely a sequence as in \eqref{ib:dual-sequence}
gives a homomorphism on this subalgebra by
\(u_i\mapsto a_i\). It kills all \(u_S\) outside
the finitely many subsets of the support. Hence
it extends linearly and continuously to \(B\),
and multiplicativity extends by joint continuity.
The element of \(A\otimes T\) it gives has
coefficient \(\prod_{i\in S}a_i\) at \(x_S\).
This gives the formula for the character.
Multiplying two such products adds the parameters
because \(x_i^2=0\).

Bounding the support by \(n\ge0\) gives the finite
subgroup \(H_n=\Spec B_n\), where
\[
 \begin{aligned}
 C_n&=R[u_0,\ldots,u_n]/
       (u_0^2,\ u_{i+1}^2-e u_i\mid 0\le i<n),\\
 B_n&= C_n/(e u_n).
 \end{aligned}
\]
The last equation comes from setting \(a_{n+1}=0\).
The map \(B_{n+1}\to B_n\) sets \(u_{n+1}=0\).
The algebra \(C_n\) is free on square-free monomials
by successive monic division. In \(B_n\), the class
of \(u_n\) is killed by \(e\) but survives modulo
\(e\). This precludes flatness, since for any
flat \(R\)-module \(M\),
\[
                 \ker(e:M\to M)=eM
\]
by tensoring the sequence \(R\xrightarrow{e}R
\xrightarrow{e}R\), exact at the middle term.

In fact let \(T\) be flat over \(R\). From
\(e a_n=0\) we get \(a_n\in eT\), hence
\(a_n^2=0\). Descending the equations gives
\(a_i\in eT\) for every \(i\). Thus every map
to \(G^D\) from a flat \(R\)-scheme restricts to
the identity section on its special fibre, as
one sees on affine opens. Yet over
\(\mathbf F_2[\tau]/(\tau^2)\), with \(e=0\),
there is the character \(1+\tau x_0\).
It cannot become trivial on a faithfully flat
cover, since vanishing of the coefficient \(\tau\)
descends. This proves the last assertion.
\end{proof}

One can also see exactly where the extra equation
in \(B_n\) disappears. In the category of modules
the projection \(B_{n+1}\to B_n\) factors as
\[
        B_{n+1}\longrightarrow C_n\longrightarrow B_n .
\]
For the first arrow keep only the square-free
monomials with indices at most \(n\). This is
well defined since the ideal \((e u_{n+1})\)
in \(C_{n+1}\) is \(e C_n u_{n+1}\).
It is not the algebra map setting \(u_{n+1}\)
equal to zero, which would force \(e u_n=0\)
in \(C_n\). Thus one gets the system of finite
free modules by interposing \(C_n\) at successive
steps and forgetting multiplication. This is the
distinction between the pro-module condition in
Arinkin and Mundinger
\cite[Definitions~2.5.7 and 2.6.1,
Corollary~2.6.3]{ib:arinkin-mundinger}
and flatness of individual schemes in a presentation.
The same example separates the two questions
of scans~188 and~192. Its pairing with the dual
recovers the original group, while the original
group admits no approximation by affine groups
of finite type.

\section{The pro-object and its limit}\label{ib:pro-limits}

On scans~190 and 191 of cote~43, between the
construction of the dual group and the tests on
its algebra, Grothendieck asks which maps recover
an inverse system \cite[scans~190--191]{ib:archive-en-ii}.
One can see the point already for Witt vectors.
In Serre's example \cite[\S2.1, pp.~12--13]{ib:serre-proalg}
one keeps the kernels of the truncations and the
quasi-algebraic structures on the quotients. In
his condition (M) a homomorphism has to respect
the subgroups of definition and induce morphisms
on the quotients. Knowing the abstract group of
infinite vectors does not supply these data.

\subsection{Which way do the test maps go?}

Write \(\mathcal X=(X_i)\), \(\mathcal Y=(Y_j)\)
for small cofiltered diagrams in a locally small
category \(\mathcal C\), and \(cX\) for the constant
diagram with value \(X\). We use the conventions of
Grothendieck and Verdier
\cite[8.2.5 and 8.10.1--9]{ib:gv-pro}.
Regard
\[
           F_{\mathcal X}(Y)=
                 \varinjlim_i\operatorname{Hom}_{\mathcal C}(X_i,Y)
\]
as a \emph{covariant} functor of \(Y\). The colimit
is taken along the reversed index arrows. Then
\begin{equation}\label{ib:pro-hom}
 \begin{aligned}
 \operatorname{Hom}_{\operatorname{Pro}(\mathcal C)}
                         (\mathcal X,\mathcal Y)
   &=\operatorname{Nat}(F_{\mathcal Y},F_{\mathcal X})\\
   &=\varprojlim_j\varinjlim_i
              \operatorname{Hom}_{\mathcal C}(X_i,Y_j).
 \end{aligned}
\end{equation}
Indeed, maps out of a colimit are compatible families
and Yoneda evaluates each family member at \(Y_j\).
This gives the opposite category of functors in the
embedding suggested at the head of scan~190. Testing
on the other side gives
\[
 \operatorname{Hom}_{\operatorname{Pro}(\mathcal C)}
                         (cY,\mathcal X)
   =\varprojlim_i\operatorname{Hom}_{\mathcal C}(Y,X_i)
   =\operatorname{Hom}_{\mathcal C}(Y,X),
\]
where the last equality requires the existence of
\(X=\varprojlim_{\mathcal C}X_i\).
Thus the projection in the note, whenever defined
on all pro-objects, is right adjoint to \(c\).
The universal map \(cX\to\mathcal X\) is the
counit. Testing against \emph{all} pro-objects on
the left would of course recover \(\mathcal X\)
by Yoneda.

For example take \(\mathcal C\) to be sets,
\(X_n=\{0,1\}^n\) and \(X=\{0,1\}^{\mathbf N}\),
with truncation maps. No morphism
\(\mathcal X\to cX\) can be inverse to the
counit, since every such morphism comes from a
map \(X_n\to X\). Nor can the two objects be
isomorphic by another map. The induced map on
points in the direction \(\mathcal X\to cX\)
always has finite image.

Suppose now that \(\mathcal C\) is a full subcategory
of \(\mathcal E\) and the limits exist in
\(\mathcal E\). The criterion for full faithfulness
of realization \(\mathcal X\mapsto\varprojlim_i X_i\)
is that for every \(\mathcal X\) and every \(Y\)
of \(\mathcal C\) the map below be bijective.
The limit on the right is formed in \(\mathcal E\).
\begin{equation}\label{ib:pro-criterion}
 \varinjlim_i\operatorname{Hom}_{\mathcal C}(X_i,Y)
       \longrightarrow
 \operatorname{Hom}_{\mathcal E}(\varprojlim_i X_i,Y).
\end{equation}
Necessity follows on taking \(cY\) as target.
For sufficiency take the limit over the target
diagram in \eqref{ib:pro-hom}. This is
\cite[8.7.5(a)]{ib:gv-pro} applied to opposite
categories.

The two question marks on scan~191 concern a
proposed sufficient condition, that the objects of
\(\mathcal C\) be artinian \cite[scan~191]{ib:43-late}.
Keep the same tower but now take finite sets inside
sets, so that every descending chain of subobjects
of a stage stabilizes. Consider the two functions
to \(\{0,1\}\) of
\cite[C12 and the second reading]{ib:sa19-check} and
\cite[calculations 664--665]{ib:second-picard}.
The first detects the all-zero sequence. The second
detects infinitely many ones. Neither is determined
by any finite prefix. In the first case put a single
one after a prescribed string of zeros. In the
second case continue any prefix first with zeros
and then, as a second choice, with ones. This
disproves surjectivity of \eqref{ib:pro-criterion}.

Even for vector spaces, a linear functional on
\(\mathbf F_p^{\mathbf N}\) can vanish on the
direct sum and take the value one on the constant
sequence of ones. The direct sum meets the line of
constant sequences in zero. Define the functional
on their sum and extend a basis. No such
functional factors through a truncation. For
comparison, in Gabriel's construction
\cite[II, \S4, Proposition~7 and Theorem~1,
pp.~355--357]{ib:gabriel62} a small artinian
abelian category gives a locally noetherian category
of left exact functors into abelian groups.
The representables are the noetherian objects.
The artinian hypothesis controls their subobjects
there. It imposes no continuity on maps of limits
in an arbitrary larger category.

For finite sets give the limits their inverse
limit topology and use continuous maps. Then
\eqref{ib:pro-criterion} is bijective. To see the
surjectivity use compactness, as in
\cite[Tags 08ZY and 08ZZ]{picard:Stacks}.
The limit is a closed subspace of a product of
finite discrete spaces. A continuous map to a
finite discrete set is constant on the members
of a finite cover by basic cylinders, hence is
determined by a single stage dominating the
finitely many coordinates used. For a nonempty
target extend the function from the image to
that whole stage arbitrarily. For injectivity
one needs a little more. The image of the limit
in a stage is already the image of some later
stage. Indeed the images are filtered downwards
and finite. Each point in their intersection lifts
by compactness, since each finite system of
compatibilities together with that point can be
satisfied using a common refinement. Thus two
maps agreeing on the limit agree at some later
stage. The same compactness argument shows that
an empty limit has an empty stage, which treats
the empty target as well.

\subsection{An affine scheme as a pro-object}

For affine schemes the decisive finiteness is in
the equations defining the \emph{target}. We make
precise the example on scan~191
\cite[calculation 666]{ib:second-picard}.
The compressed base hypothesis there mentions
quasi-compactness and, as another possibility, a
locally noetherian prescheme
\cite[scan~191]{ib:43-late}. We separate the
two issues in modern terminology.

\begin{proposition}\label{ib:affine-pro}
Over a quasi-compact and quasi-separated scheme \(S\),
realization identifies the pro-category of affine
\(S\)-schemes of finite presentation with the
category of affine \(S\)-schemes. Over a noetherian
base one can equivalently use finite type.
\end{proposition}

\begin{proof}
Write the affine \(S\)-schemes as relative spectra
of quasi-coherent \(\mathcal O_S\)-algebras. Thus
inverse limits correspond to direct limits of
algebras. Let \(\mathcal B\) be the algebra of the
target in \eqref{ib:pro-criterion} and
\(\mathcal A_i\) those of the source stages.
The assertion about morphisms is the affine
calculation in Grothendieck and Dieudonn\'e
\cite[8.8.2(i), especially 8.8.2.3]{ib:egaiv3},
also in the French reading text
\cite[\S8]{ib:egaiv3-reading}.
On an affine open where \(\mathcal B\) is given
by finitely many generators and relations, lift
the images of the generators from the colimit to
one stage. The relations vanish there after one
further enlargement. Equality of two maps after
passage to the colimit is detected on the
generators and hence also holds at some stage.
Use a finite such covering of \(S\), and finite
affine coverings of its pairwise overlaps for
the equality test. This gives one stage on which
the maps glue and proves both assertions of
\eqref{ib:pro-criterion}.

For existence we give the generator and relation
argument of the Stacks Project
\cite[Tags 01PE--01PG, 01PI, 01PJ--01PK and 05JS]{picard:Stacks}.
We need two extension facts on a quasi-compact open
\(U\subset S\), for \(\mathcal F\) quasi-coherent
on \(S\).
\begin{enumerate}
\item A finite type quasi-coherent submodule of
\(\mathcal F|_U\) extends to one of \(\mathcal F\).
\item A map \(P\to\mathcal F|_U\) from a finitely
presented module extends to a map to \(\mathcal F\)
from a finitely presented module restricting to \(P\).
\end{enumerate}
For both, adjoin one affine open \(V\) at a time,
so the problem is on \(V\) with data on the
quasi-compact open \(D=U\cap V\). For (1) take
the inverse image in \(\mathcal F|_V\) of the
direct image of the given submodule under
\(j:D\hookrightarrow V\). This is quasi-coherent.
Indeed \(j_*\) preserves quasi-coherence here,
as one sees by localizing the equalizer for a
finite cover of \(D\) by principal opens in \(V\).
The inverse image has the prescribed restriction.
On that same finite cover take numerators of
finite lists of generators. They generate a
finite type submodule on \(V\) with the same
restriction.

For (2) first extend the map by the fibre product
\[
  \mathcal F|_V
      \times_{j_*(\mathcal F|_D)} j_*(P|_D)
        \longrightarrow \mathcal F|_V .
\]
By (1) take a finite type submodule still restricting
to \(P|_D\). Present it as a quotient of a finite
free module on \(V\). The kernel is of finite type
on \(D\) by finite presentation there. By (1)
take a finite type submodule of this kernel with
the same restriction. Dividing the free module by
this smaller kernel gives the required extension.
At each step glue along \(D\). Finitely many such
steps suffice for \(S\).

Now take the category of finitely presented
quasi-coherent algebras mapping to a given
quasi-coherent algebra \(\mathcal A\), using one
representative of each isomorphism class. This is
a set of data up to isomorphism by describing
presentations on affine covers and their gluing
maps. It is filtered. The initial algebra is
\(\mathcal O_S\), two objects map into their
tensor product and two parallel maps can be
coequalized by imposing equality on the images
of local algebra generators. The ideal of differences
is locally finitely generated, so the quotient is
again finitely presented.

The colimit is \(\mathcal A\), as can be checked
on stalks. A section over an affine open gives a
map from the free module of rank one there.
Use (2) with \(\mathcal F=\mathcal A\), and take
the symmetric algebra on the extended module.
This finitely presented algebra supplies the
section locally. If a local section at some stage
maps to zero, shrink to an affine neighbourhood
where it vanishes in \(\mathcal A\). Apply (1)
inside the kernel to extend the submodule it
generates. Quotient by the ideal generated by
that finite type submodule. This kills the section
at a later stage, proving injectivity on stalks.
This gives the required pro-object. Over a
noetherian base an algebra of finite type is
locally finitely presented by the basis theorem.
\end{proof}

Three examples illustrate the scope of the
proposition. They work even for homomorphisms of
commutative group schemes.

\begin{example}\label{ib:three-pro-tests}
Let \(R=k[r_1,r_2,\ldots]\) over a field. In the
additive group over \(R\) take the closed subgroups
\[
      X_n:\quad r_1t=\cdots=r_nt=0,\qquad
      X=\varprojlim_n X_n .
\]
The limit is defined by all these equations.
It is of finite type, with the single algebra
generator \(t\). If it is allowed as a
target, its identity map cannot come from any
\(X_n\). Indeed the pullback of \(t\) by such
a map would have coefficient of \(t\) congruent
to \(1\) modulo \((r_1,r_2,\ldots)\), and would
be killed by \(r_{n+1}\) in the algebra of \(X_n\).
In degree one this is impossible, since
\(R/(r_1,\ldots,r_n)\) is a domain.

Next glue two copies of \(\Spec R\) along
\(D=\bigcup_j D(r_j)\) by the identity. The
resulting base is quasi-compact. It fails to be
quasi-separated since no finite number of these
principal opens cover \(D\). Take the same systems
on both charts, glued by the identity. On \(D\)
the group \(X\) is zero. Consequently zero on
the first chart and the inclusion in \(\mathbb G_a\)
on the second define a homomorphism
\(X\to\mathbb G_a\). If it came from \(X_n\),
then after increasing \(n\) the two restrictions
would already be zero and the inclusion, by the
affine equality test. But on \(D(r_{n+1})\) the
two disagree, as one sees by setting
\(r_1=\cdots=r_n=0,\ r_{n+1}=1\).
Here every stage and the target are finitely
presented.

Finally let \(S\) be a disjoint union of copies
of \(\Spec k\) indexed by the positive integers.
This is locally noetherian. Take the system of
the first \(n\) factors of
\(\prod_{j\ge1}\mathbb G_{a,S}\).
Use projection onto factor \(j\) on component
\(j\) of \(S\). This gives a homomorphism on
the limit to \(\mathbb G_{a,S}\), but no single
\(n\) works on all components.
\end{example}

\subsection{Groups in a pro-category}

The margin of scan~191 gives a fully faithful
functor. We can now see why Grothendieck still
had to ask the question at the foot of the page.

\begin{proposition}\label{ib:pro-groups}
For a category \(\mathcal C\) with finite products
the natural functor
\[
  \operatorname{Pro}(\operatorname{Grp}(\mathcal C))
       \longrightarrow
       \operatorname{Grp}(\operatorname{Pro}(\mathcal C))
\]
is fully faithful. It need not be essentially
surjective, even when \(\mathcal C\) consists of
affine schemes of finite presentation over an
artinian local ring.
\end{proposition}

\begin{proof}
Finite powers of a pro-object are computed by
taking the same powers term by term. This follows
from \eqref{ib:pro-hom}, since filtered colimits
of sets commute with finite products and limits
commute with limits. The constant terminal object
is terminal as well. Hence we have the indicated
functor, and faithfulness follows from the same
formula since filtered colimits preserve injections.

For fullness let a homomorphism in the target be
given between the images of two systems of groups.
Project to \(Y_j\). Represent this component by
a map \(X_i\to Y_j\) in \(\mathcal C\). For each
of multiplication, inverse and identity the two
composites required to agree become equal in the
corresponding filtered colimit of sets. Thus
at a common later stage the representative is a
homomorphism. The representatives for different
\(j\) are compatible in the colimits of homomorphisms
by injectivity into the colimits of maps. This
is precisely the source Hom in \eqref{ib:pro-hom}.

Take now \(R\) as in Theorem~\ref{ib:escaping-coefficients}
and let \(\mathcal C\) consist of affine \(R\)-schemes
of finite presentation. By Proposition~\ref{ib:affine-pro}
the target identifies with all affine \(R\)-groups.
Indeed the equivalence preserves finite products.
The essential image consists of the limits of
systems of affine groups of finite presentation. The group of
Theorem~\ref{ib:escaping-coefficients} is outside
the essential image, even though its underlying
scheme is the limit of finite free schemes.
\end{proof}

The finite diagram argument of
\cite[C12]{ib:sa19-check} calls for care here.
In EGA~IV \cite[8.8.2--3]{ib:egaiv3} and
SGA~3 \cite[10.0--3, pp.~398--400]{ib:bertin-vib}
one has a limit of \emph{bases}
\(S=\varprojlim S_i\) with affine transition
maps over a quasi-compact and quasi-separated
base \(S_0\). One starts with an \(S\)-group of
finite presentation. Its underlying scheme
descends to some \(S_i\). Products of this model
give models of the products. The structure maps
descend after increasing the index and finitely
many equalities are then imposed by increasing
the index once more. This works because the same
model, pulled back further, always represents
the given scheme over \(S\).

On a \emph{fixed} base an operation on a limit
\(X=\varprojlim X_i\) gives maps from \(X^2\)
to each \(X_i\). When the hypotheses of
Proposition~\ref{ib:affine-pro} hold these maps
descend to \(X_j^2\to X_i\) for suitable \(j\).
There is no reason to have \(j=i\). In
\eqref{ib:successive-law} the first \(n+1\)
outputs require the first \(n+2\) inputs.
For example take two sequences with just their
\((n+1)\)-st coordinates nonzero, respectively
\(s,t\) in \(R[s,t]/(s^2,t^2)\), numbering from
zero. Their product has \(n\)-th coordinate
\(e\,s\,t\ne0\), invisible in the two truncated
inputs. The coefficient argument shows that
changing the whole system of approximations
cannot remove this difficulty.

\section{What the two operators distinguish}
\label{ib:two-operators}

A single example in the table on scan~172 of cote~43
occupies four places. For a prime \(\ell\ne p\), each
of \(F,V\) on \(\mathbf Z/\ell\) is invertible. This
also puts the group under \(F\) surjective, under
\(V\) injective and at their intersection. On the next
sheet Grothendieck writes it down twice, once near
\(\mathbb G_m\) and once among the discrete groups.
The two occurrences are exchanged by duality over an
algebraically closed field, up to a choice of primitive
root of unity.

The heading on scan~171 joins affine algebraic groups
to formal groups. On scan~173 several implications carry
question marks, as does the position of the dual of the
additive group. The passage to limits is proposed at the
foot of the page. We shall see why the question about a
monomorphism has different answers even for a finite
group and a limit of finite groups. See
\cite[Book~II, cote~43, scans~171--174, 176--178 and 180]{ib:archive-en-ii},
the readings \cite[scans~171--174 and 176--177]{ib:43-early}
and \cite[scans~178 and 180]{ib:43-late}, and
\cite[cote~43, calculation~658 and question~142]{ib:second-picard}.

\subsection{The eight entries}

Let \(k\) be a field of characteristic \(p>0\). Use
commutative groups and test exactness on the big fppf
site. Denote the two operators by
\[
          G\xrightarrow{F_G}G^{(p)}
           \xrightarrow{V_G}G .
\]
An iterate uses successive twists. In particular
\(F^r\) goes from \(G\) to \(G^{(p^r)}\) and
\(V^r\) goes the other way. Nilpotence means that
one such iterate is the zero homomorphism. Recall
\eqref{ib:versch-products}. For finite \(G\), the map
\(V_G\) is dual to \(F_{G^D}\). Indeed the transpose
of multiplication on the dual algebra is comultiplication
on the original algebra, and the transpose of the
diagonal into symmetric powers is the projection
out of symmetric tensors of Section~\ref{ib:verschiebung}.
See Gabriel \cite[4.3.2--3]{ib:gabriel-viia},
Pink \cite[\S14]{ib:pink-fgs} and Milne
\cite[11.39--41]{ib:milne-groups}.

Write \(\mathbb V=\mathbb G_a^D\), so as to reserve
\(V\) for the operator. On this formal group use
the duals of \(V_{\mathbb G_a}\) and \(F_{\mathbb G_a}\)
for \(F_{\mathbb V}\) and \(V_{\mathbb V}\).
This agrees for Frobenius with raising the coordinates
of a point to the \(p\)-th power. All eight groups have
models over \(\mathbf F_p\), which identify their twists
in the following display. We distinguish a noninvertible
epimorphism or monomorphism from an isomorphism.
\begin{equation}\label{ib:operators-table}
\begin{array}{c|c|c|c}
 G & F_G & V_G & G^D\\ \hline
 \mathbb G_m & \text{epi only} & 1 & \mathbf Z\\
 \mathbf Z & 1 & \text{mono only} & \mathbb G_m\\
 \mathbf Z/\ell & 1 & [p]\ \text{invertible} & \mu_\ell\\
 \mu_p & 0 & 1 & \mathbf Z/p\\
 \mathbf Z/p & 1 & 0 & \mu_p\\
 \mathbb G_a & \text{epi only} & 0 & \mathbb V\\
 \mathbb V & 0 & \text{mono only} & \mathbb G_a\\
 \alpha_p & 0 & 0 & \alpha_p
\end{array}
\end{equation}
Here \(1\) denotes the identity. The short strip on
scan~174 repeats the first, fourth and third cases,
with the middle name struck out. The last column of
scan~173 lies apart. On an abelian variety of dimension
\(g\) both operators are isogenies of degree \(p^g\)
by the argument preceding \eqref{ib:two-covers}.
In particular \(V\) can be an epimorphism with
nontrivial kernel already in finite type if one
allows abelian varieties.

For a constant group, relative Frobenius is the
identity and \(V=[p]\). For a diagonalizable group,
comultiplication iterated \(p\) times sends a
character \(e_m\) to \(e_m^{\otimes p}\), so
\(V^*\) sends it to \(e_m\otimes1\). This proves
the multiplicative entries. For the two smooth
one-dimensional groups one adjoins a \(p\)-th root
by a free cover of rank \(p\), with nontrivial
kernel \(\mu_p\) or \(\alpha_p\). Thus
\([p]=0\) on \(\mathbb G_a\) implies \(V=0\)
there. Naturality gives the same for its subgroups.
The dualities follow from
Theorem~\ref{ib:finite-characters}, the character
calculation for diagonalizable groups and
Proposition~\ref{ib:additive-bidual}.
For \(\alpha_p\) the perfect pairing is the
truncated exponential, with coefficients \(1/j!\)
on the diagonal for \(0\le j<p\).

\begin{proposition}\label{ib:shift-character}
On \(\mathbb V\), Verschiebung is injective.
For \(h\ge1\) one has an exact sequence
\[
  0\longrightarrow\mathbb V^{(p^h)}
    \xrightarrow{V^h}\mathbb V
    \longrightarrow(\alpha_{p^h})^D
    \longrightarrow0 .
\]
The intersection of the images is zero. There is
no nonzero finite subgroup scheme of \(\mathbb V\).
\end{proposition}

\begin{proof}
A character \(P(T)\) goes to \(P(T^{p^h})\).
In the coordinates of Rosengarten
\cite[Lemmas~2.2.3--5]{ib:ros-tate}, this inserts
\(h\) initial zeros in a finite sequence
\((c_i)\) with \(c_i^p=0\). By
Proposition~\ref{ib:character-digits}, restriction to
\(\alpha_{p^h}\) keeps just the first \(h\) coordinates.
Every initial segment extends, and these facts give
exactness and the assertion about the intersection.
They also give \(F_{\mathbb V}=0\). For \(h=1\)
the quotient is \(\alpha_p\), which has a nonzero
point over \(k[s]/s^p\).

For a finite commutative \(K\), a map
\(K\to\mathbb V\) is a pairing with \(\mathbb G_a\),
hence a map \(\mathbb G_a\to K^D\). The source is
reduced and connected with a rational point. Its
image in the finite scheme is the reduced origin.
\end{proof}

This gives a meaning to the word \emph{torsion} on
scan~176, where the revised marginal description
speaks of a finite subgroup. Every point of
\(\mathbb V\) is killed by \(p\), yet the group
has no finite subgroup other than zero. It has a
decreasing filtration with successive quotients
\(\alpha_p\), just as \(\mathbf Z\) filtered by
\(p^i\mathbf Z\) has successive quotients
\(\mathbf Z/p\). In neither example is there a last
nonzero step. The map to the inverse limit of the
quotients need not be onto. For \(\mathbb V\) take
the compatible initial segments of
\((s,s,\ldots)\) over \(k[s]/s^p\). They give a
formal character, and no faithfully flat cover makes
its coefficient sequence eventually zero. In
particular, the monomorphism condition on \(V\)
does not exclude unipotent subquotients. Nor does
an epimorphism \(F\) exclude infinitesimal subgroups,
as \(\alpha_p\subset\mathbb G_a\) shows.

\subsection{Finite groups and composition factors}

For a finite group scheme in this discussion,
\emph{local} means connected. The residue field
at its unique point is \(k\). The words
\emph{separable} and \emph{radicial} in the finite
columns on scans~176--177 lead respectively to
finite \'etale groups and groups supported at
the origin after scalar extension.

\begin{theorem}[The four finite factors]
\label{ib:four-finite}
Over a perfect field a finite commutative group
scheme is the canonical product of four factors.
The following table gives their characterizations
and the possible simple factors after extension
to an algebraic closure. Here \(\ell\) runs through
the primes different from \(p\).
\[
\begin{array}{cc|cc|c}
 G & G^D & F_G & V_G &\text{simple factors}\\ \hline
 \text{\'etale}&\text{\'etale}&\text{iso}&\text{iso}&\mathbf Z/\ell\\
 \text{\'etale}&\text{local}&\text{iso}&\text{nilpotent}&\mathbf Z/p\\
 \text{local}&\text{\'etale}&\text{nilpotent}&\text{iso}&\mu_p\\
 \text{local}&\text{local}&\text{nilpotent}&\text{nilpotent}&\alpha_p
\end{array}
\]
On a finite commutative group over any field of
characteristic \(p\), either injectivity or
surjectivity of one of the operators already
makes that operator invertible.
\end{theorem}

\begin{proof}
We give the argument of Pink's lectures
\cite[15.1--6, 16.2--3 and 17.1]{ib:pink-fgs}.
Over any field an injective homomorphism between
finite groups of equal order is an isomorphism.
Indeed a finite monomorphism is a closed immersion,
and the coordinate spaces have equal dimension.
For a surjection, the pullback on coordinates is
injective, giving the same conclusion. Twisting
preserves the order. The differential of \(F\)
is zero, so an isomorphism forces the geometric
tangent space at the identity to vanish. Translation
and Nakayama's lemma show that the geometric group
is \'etale. Conversely relative Frobenius on an
\'etale group is an isomorphism, as one sees over a
separable closure. On a local finite group the
augmentation ideal is nilpotent, so some power of
\(F\) is zero. The converse follows on geometric
points, on which every relative Frobenius is
bijective.

Suppose now that \(k\) is perfect. The reduction
\(G_{\rm red}\) is finite \'etale. Its square is
reduced, so the group law restricts to it. Over
an algebraic closure its points translate \(G^0\)
isomorphically to the respective components. Thus
\[
                  G^0\times G_{\rm red}\longrightarrow G
\]
is an isomorphism by descent. Both factors are
functorial. Apply the same decomposition to the
dual of each factor and dualize back. Each direct
factor of a connected group is connected, and each
direct factor of an \'etale group is \'etale.
This proves the product assertion, and duality
gives the \(V\) column. Functoriality gives zero
maps between different types, so no other
decomposition into these types is possible.

These four projections are exact. Indeed morphisms
are block diagonal, so kernels and cokernels split
block by block. Equivalently, on each block the
two operator conditions pass to subobjects and
quotients by exactness of twisting, nilpotence
and the equal-order argument. Proper passage to
a subgroup lowers the order, so composition
series exist. Over an algebraic closure the simple
\'etale groups have prime order. Their duals are
the corresponding groups of roots of unity.
For the remaining case let \(G\) be simple with
both operators nilpotent. Each nonzero operator
would be an isomorphism, by simplicity of the
source and the equal-order argument. Thus
\(F_G=V_G=0\).

For clarity, the last identification needs no
choice of a splitting field. For a finite commutative
group \(H\) the primitive functions on \(H^D\)
are the derivations at the augmentation of
\(\mathcal O(H)\). This is the tangent
calculation in Section~\ref{ib:height-dictionary}.
For nontrivial local \(G^D\) there is a nonzero
such derivation by Nakayama's lemma. It gives a
nonzero map \(G\to\mathbb G_a\). Since \(F_G=0\)
it factors through \(\alpha_p\). The latter has
prime order and is simple by multiplicativity
of orders in an exact sequence, or directly
by the binomial formula on \(k[T]/T^p\). Thus
\(G\simeq\alpha_p\).
\end{proof}

This answers the question on scan~172 about
recognizing the operator conditions from a
composition series in the finite case. For
example, \(V\) is nilpotent precisely when every
geometric factor is \(\mathbf Z/p\) or \(\alpha_p\).
Indeed if two successive pieces are killed by
\(V^a\) and \(V^b\), their extension is killed
by \(V^{a+b}\), with the indicated twists.
Invertibility passes through an extension by
the short five lemma. These arguments also show
how little the column of simple factors says about
the individual maps. On
\(\alpha_{p^2}\), Frobenius is nonzero and has
square zero. On \(\alpha_p\times\alpha_p\) it is zero.
The simple factors agree.

For another test use the length-two Witt group
of \S\ref{ib:table-witt}. With the sign convention
there, the second coordinate of a sum contains
\(c_p(x,y)\). The sum of \(p\) copies of \((x,y)\)
has coordinates \((0,x^p)\). Indeed the sum of
the carries before reduction telescopes to
\((p x^p-(p x)^p)/p\), and the \(p y\) term
vanishes on reduction. As \(F\) is coordinatewise
\(p\)-th power and is faithfully flat,
\(V(u,v)=(0,u)\). This proves the identity on the
group scheme used in
\cite[calculation~658, Witt vectors of length two]{ib:second-picard}.
Specialization to \(\mathbf F_p\) alone would make
\(F\) the identity on points and would miss the
twist.

\subsection{Which implications survive a limit?}
\label{ib:mono-epi}

In the two rows on scan~177 the left two columns
cover \(\mathbb G_m,\mathbb G_a,\mathbf Z/\ell\)
and \(\mathbf Z/p\). The right two cover the
four finite examples. The word beneath the first
brace seems to be \emph{\(k\)-simples}. Compare
the dot and descending stroke on scan~165
(\S\ref{ib:hom-additive}) and the readings in
\cite[scan~177]{ib:43-early}. The earlier English
translation of 1~December retains \emph{\(k\)-simple}.
The linked English text has \emph{\(k\)-smooth}.
Smoothness does distinguish just those four
examples in the array. Simplicity as a group
scheme would exclude \(\mathbb G_m\) and
\(\mathbb G_a\), both of which have nontrivial
finite subgroup schemes. On scan~176 the partly
reworked words beside the two connected groups
leave the terminology uncertain.

\begin{proposition}
Let\label{ib:finite-type-operators} \(G\) be affine, commutative and of finite type
over \(k\). Then
\[
\begin{array}{rcl}
 F_G\text{ is mono}&\Longleftrightarrow&
 F_G\text{ is iso}\ \Longleftrightarrow\ G\text{ is \'etale},\\
 F_G\text{ is epi}&\Longleftrightarrow&G\text{ is smooth},\\
 F_G\text{ is nilpotent}&\Longleftrightarrow&G\text{ is finite local},\\
 V_G\text{ is nilpotent}&\Longleftrightarrow&G\text{ is unipotent}.
\end{array}
\]
Either monicity or epicity of \(V_G\) is equivalent
to invertibility of \(V_G\), and hence to \(G\)
being of multiplicative type.
\end{proposition}

\begin{proof}
Test after passage to an algebraic closure. In the
directions which give an epimorphism we obtain a
faithfully flat morphism of finite presentation,
a property that descends. For monicity of \(F\)
use the tangent argument above. A smooth scheme
has finite locally free relative Frobenius in
these hypotheses, by \'etale coordinates on
affine space. Conversely a sheaf epimorphism
induces an injection on coordinate rings. For
\(F\) over an algebraically closed field this
implies reducedness. The smooth locus is then
nonempty and translates cover the group.
Nilpotence of \(F\) makes the geometric support a
single point and the converse has already been
proved.

We use the decomposition of Gabriel
\cite[2.5.2 and 2.5.3.B--C, pp.~559--561]{ib:gabriel-viib}.
Over the perfect field the group is canonically
a product \(M\times U\) with \(M\) of multiplicative
type and \(U\) unipotent. One way to get the
two factors is to split the formal dual into its
\'etale quotient and its infinitesimal part. Over
a perfect field reduction gives the section on
each finite local piece. The sections are compatible
with products since tensor products of finite
separable extensions are reduced. The group is
commutative, so this gives a direct product.
Dualizing, the \'etale part gives a diagonalizable
group over the algebraic closure. The characterization
of the other factor by its infinitesimal dual is
explained in the addition
\cite[\S2.8, pp.~565--567]{ib:gabriel-viib}.

On \(M\) the operator \(V\) is invertible by the
character calculation. A unipotent algebraic
group has a finite filtration with successive
quotients subgroups of \(\mathbb G_a\). Intersect
with the filtration by successive upper entries
in a faithful unitriangular representation
\cite[14.21--22, pp.~284--285]{ib:milne-groups}.
Thus \(V\) is nilpotent on \(U\). Nilpotence on
the whole product forces \(M=0\). Conversely, if
\(V\) is either mono or epi on the product, so
is its restriction to the direct factor \(U\).
A zero iterate with that property forces \(U=0\).
\end{proof}

The four panels on scan~176 make the two horizontal
passages in this argument quite concrete.
A finitely generated character group \(X\) has
a finite torsion subgroup and a free quotient.
After splitting the group of multiplicative type,
the corresponding arrows are
\[
   1\longrightarrow D(X/X_{\rm tors})
    \longrightarrow D(X)
    \longrightarrow D(X_{\rm tors})
    \longrightarrow1 .
\]
The left term is a torus, and the two primary
parts, at \(p\) and away from \(p\), of the
right term are respectively connected and
\'etale. Over \(k\) keep the Galois action on
\(X\). A splitting as abelian groups need not
supply an equivariant splitting. The other
passage is from unipotent groups to formal groups
supported at the origin. On finite pieces the
arrows reverse, interchanging \(\mathbf Z/p\)
with \(\mu_p\) and preserving \(\alpha_p\).
For the pair \(\mathbb G_a,\mathbb V\),
Proposition~\ref{ib:shift-character} gives
the reversed arrows explicitly. In the terminology
of \cite[2.5.1 and 2.5.3.A]{ib:gabriel-viib},
\(\mathbb V\) is infinitesimal. The criterion for
an affine group scheme to be unipotent applies
here to its dual \(\mathbb G_a\). Applying that
criterion directly to \(\mathbb V\) would require
an affine scheme, which is excluded by
Proposition~\ref{ib:additive-bidual}.

\begin{example}[Opposite limits]\label{ib:limit-operators}
Consider the inclusions of the cyclic groups
\(C_n=p^{-n}\mathbf Z/\mathbf Z\) and put
\(C=\varinjlim C_n\). Its dual is
\[
       D(C)=\varprojlim_n\mu_{p^n},
       \qquad u_{n+1}\longmapsto u_{n+1}^p .
\]
Indeed a character of a union is a compatible
family of characters. On \(C\), Verschiebung is
surjective with kernel \(C_1\). On \(D(C)\)
relative Frobenius is a monomorphism which is
not an isomorphism. Its ring map on \(k[C]\)
sends \(e_c\) to \(e_{pc}\), under the standard
identification of the twist. This is surjective
and kills \(e_c-1\ne0\) for \(0\ne c\in C_1\).
Thus the two implications with a joint question
mark on scan~173 both require a restriction.

Here \(V\) on \(C\) is locally nilpotent, with
no uniform exponent. Dually, \(F\) induces a nilpotent
operator on each displayed finite quotient,
with no uniform exponent on the limit. In the
other direction the increasing union
\[
     \varinjlim_h\alpha_{p^h}=\widehat{\mathbb G}_a
\]
on affine tests assigns to a ring its nilpotent
elements. The equality follows since finitely many
local nilpotence bounds have a common bound on a
quasi-compact test. On this union \(F\) is even
an epimorphism. For \(a\) nilpotent, the universal
root in \(B[X]/(X^p-a)\) is also nilpotent, and
this is a free cover. Yet \(F^h\) does not kill
the universal point over \(k[T]/T^{p^{h+1}}\).
No nonzero smooth group scheme embeds in this
union, since its value on every reduced algebra
is zero. Thus in passing to inductive limits one
cannot infer a union of smooth subgroups from
surjectivity of \(F\).
\end{example}

There is an asymmetry here. In an increasing
union of group schemes of finite type with
monomorphic transitions, monicity of \(F\)
does imply invertibility. It implies monicity
on each term by the naturality square, hence
each term is \'etale. The inverses are compatible.
Similarly \(V\) monic forces each affine term
to be of multiplicative type. For surjectivity
a lift may first appear at a later stage, as it
does in both increasing unions just considered.
The finiteness condition in brackets on scan~173
mentions an extension involving algebraic and
formal groups. These examples distinguish the
two limit procedures without identifying the
whole category intended in that bracket.

\subsection{Which part descends?}
\label{ib:descent-reduction}

The extra branches on scan~178 are conditional on
a connected separable part being defined over \(k\).
On scan~180 Grothendieck cancels a restriction to
multiplicative groups in the assertion about \(G_0\).
He retains such a distinction for \(G_{\rm red}\).
The following three constructions explain the difference.
Here \(G\) is of finite type. Write \(\bar k\) for an
algebraic closure and \(k_s\) for the separable closure
inside it.

First, the identity component \(G^0\), with the
\emph{induced open subscheme structure}, exists over
\(k\) and its formation commutes with field extension.
This answers the question beside the rational point
on scan~180 in the sense of Gabriel
\cite[2.1.1--2, 2.2, 2.2 bis and 2.3.1, pp.~299--302]{ib:gabriel-via}.
For a connected scheme of finite type with a
rational point, first establish connectedness over
\(k_s\) by looking at
the component through that point. It is fixed by
Galois, hence descends as an open and closed subscheme,
which must be the whole scheme. Indeed the finitely
many idempotents describing this component on a finite
affine cover and their compatibilities descend to a
finite Galois extension, where ordinary descent applies.
A purely inseparable extension induces a universal
homeomorphism, so we have connectedness over
\(\bar k\). It persists over every larger field.
Indeed spread an open and closed
decomposition and a point on each side over a finitely
generated \(\bar k\)-subalgebra of the larger field.
One uses finitely many idempotents as above, and
may first enlarge the field for the two points.
Specialization at a closed point gives a decomposition
over \(\bar k\). A common overfield then treats
every extension of \(k\).

The product of two geometrically connected schemes
of finite type is connected. For example, projection
to the first factor is open by flatness and finite
presentation and has connected fibres if the second
factor is nonempty. Thus the group law restricts
to \(G^0\). Over \(\bar k\) translation now identifies
each component with \(G^0_{\bar k}\), and conjugation
preserves the identity component. This gives the
normal subgroup and the finite \'etale component group
\(\Phi_G=G/G^0\), obtained by descending the finite
set of geometric components with its group law.
See also \cite[5.58--60]{ib:milne-groups}.
The reduction of the component in the first part
of Gabriel's argument has a law on the \emph{reduced}
product. The distinction between that product and
the usual one is essential.

Second, put \(R=(G^0)_{\rm red}\).
The smooth connected group
\((G^0_{\bar k})_{\rm red}\) descends as a closed
subscheme of \(G^0\) precisely when \(R\) is
geometrically reduced. Indeed any such descent is
reduced with the full support, hence must be \(R\).
Conversely, in this case base change gives the desired
reduction, and \(R\times R\) is reduced, so multiplication
restricts to it. Smoothness follows by geometric
translation as above. In particular for a torus
\(T\subset G^0\) the condition is the same on \(G^0\)
and \(G^0/T\), as suggested by the marginal comparison
on scan~178. For the smooth surjection
\(q:G^0\to G^0/T\), the inverse image of the reduction
is reduced, being smooth over a reduced scheme.
It has full support. This identifies it with the reduction of \(G^0\).
After any field extension reducedness ascends along
a smooth map and descends along a faithfully flat one.
This argument needs no splitting of the extension by
the torus.

Third, reduction of the \emph{whole} group may
fail to be a subgroup. For multiplicative type it
is a subgroup. Pass to \(k_s\), where \(G=D(X)\)
for a finitely generated abelian character group \(X\).
Reduction commutes with this extension, since a
separable algebraic field extension is a union of
finite \'etale extensions. On group algebras the map is
\[
        k_s[X]\longrightarrow k_s[X/X[p^\infty]] .
\]
The kernel is generated by the nilpotent differences
\(e_x-1\) for \(x\) of \(p\)-power order, and the target
is reduced by the structure theorem for \(X\).
The subgroup property descends.

\begin{example}[Two failures of reduction]\label{ib:reduction-pair}
Take \(t\in k\setminus k^p\), \(b^p=t\),
\(E=k(b)\). The element
\[
      d=b\otimes1-1\otimes b\quad\text{in}\quad
      E\otimes_k E=E[d]/(d^p)
\]
is nonzero. We use both embeddings of \(E\) into
this test algebra.

The connected example is Gabriel's
\cite[1.3.2(2), p.~299]{ib:gabriel-via}. Write
\(J=\{x^p=t y^p\}\subset\mathbb G_a^2\).
It is integral. Indeed \(t\) has no \(p\)-th root
in \(k(y)\), so the defining polynomial, monic in
\(x\), stays irreducible over \(k(y)\). Over \(E\)
the coordinates \(y,x-by\) give
\(\mathbb G_a\times\alpha_p\). Thus the smooth
geometric reduction does not descend, even though
\(J_{\rm red}=J\) is a group. On \(J\times J\),
with coordinates \(x,y,u,v\), the determinant
\(xv-yu\) has zero \(p\)-th power. It vanishes on
the reduction. The two \(E\)-points
\[
          (b,1,0,0),\qquad (0,0,b,1)
\]
factor through that reduction. Pull them back by
the two embeddings and add. The determinant becomes
\(d\). Thus the reduction is not closed under the
group law. This uses the same determinant as
Gabriel's tangent-space argument. Fanelli and
Schr\"oer \cite[1.5--6, p.~7]{ib:fanelli-schroer}
give another proof using the maximal finite
unipotent quotient. Any map from \(J\) to a finite
group is trivial since \(J\) is connected and reduced
with a rational point, whereas \(J_E\) has
\(\alpha_p\) as a quotient.

For a finite example take
\[
        H=\{(x,y)\mid x^p=x,\quad y^p=t x\}
            \ \subset\ \mathbb G_a^2 .
\]
This is the additive example in Pink's lectures
\cite[p.~33, second example]{ib:pink-fgs}.
The editors' Remark~2.5.2.A in
\cite[pp.~559--560]{ib:gabriel-viib} gives the
same equations, referring to Demazure and Gabriel,
\emph{Groupes alg\'ebriques}, III, \S6, 8.6.
Eliminating \(x\) gives Gabriel's polynomial
\cite[1.3.2(1)]{ib:gabriel-via} with parameter
\(t^{p-1}\). Projection to \(x\) gives
\begin{equation}\label{ib:finite-torsor}
  0\longrightarrow\alpha_p\longrightarrow H
   \longrightarrow\mathbf Z/p\longrightarrow0 .
\end{equation}
Indeed the coordinate algebra is free with basis
\(1,y,\ldots,y^{p-1}\) over \(k[x]/(x^p-x)\).
At \(x=0\) the kernel has equation \(y^p=0\).
The equation \(x^p-x=0\) printed beside \(\alpha_p\)
on p.~560 describes the quotient. For \(a\in
\mathbf F_p^\times\), the fibre at \(a\) is a
copy of \(\Spec E\) with \(y=ab\). Thus even
over \(k_s\) there is no section. And the points
\((1,b),(-1,-b)\) of the reduction, pulled back
as before, sum to \((0,d)\). The reduction above
zero has only \(y=0\). This verifies directly the
observation after \cite[Proposition~1.6]{ib:fanelli-schroer}.
\end{example}

\subsection{The component group in the Picard application}
\label{ib:unipotent-components}

The second example matters when one reads off
a group of components from Galois modules. A
finite universal homeomorphism induces a bijection
on geometric points. Over a separably closed
imperfect field its unique geometric lift can
require a purely inseparable extension. In
\eqref{ib:finite-torsor}, \(H(k_s)=0\), whereas
\(\Phi_H(k_s)=\mathbf Z/p\). Moreover \(H\)
itself is finite unipotent, as is seen either
from the extension or the embedding in
\(\mathbb G_a^2\).

Let \(\Upsilon_G\) denote the maximal finite
unipotent quotient of an algebraic group, as in
Fanelli and Schr\"oer
\cite[Theorem~1.1(vi) and Proposition~1.4]{ib:fanelli-schroer}.
For existence over \(k\), take a minimal kernel
among maps to finite unipotent groups. Closed
subgroup schemes satisfy the descending chain
condition. Intersecting two such kernels gives
another, by taking the image in the product.
The image is finite unipotent, since these groups
are closed under products and subgroups. Hence
this kernel is contained in every other one.
The homomorphism theorem
\cite[5.39 and 5.42]{ib:milne-groups} realizes
the quotient by this kernel as that finite image.

\begin{proposition}[Fanelli and Schr\"oer's component formula]
\label{ib:galois-components}
For any field \(k\) of characteristic \(p>0\),
put \(B=\Phi_G(k_s)\) and let \(N\) be generated
by all Sylow \(\ell\)-subgroups of \(B\) for
all \(\ell\ne p\). There are canonical equivariant
isomorphisms
\[
       \Upsilon_G(\bar k)
         \ \simeq\ \Phi_{\Upsilon_G}(k_s)
         \ \simeq\ B/N .
\]
Here \(G\) need not be commutative. For commutative
\(G\) the last group identifies with \(B[p^\infty]\).
One can use \(\Upsilon_G(k_s)\) on the left if
and only if each geometric component of
\(\Upsilon_G\) has a \(k_s\)-point.
\end{proposition}

\begin{proof}
A finite connected group has exactly one geometric
point. Each geometric component of a finite group
has the same property by translation. This gives
the first isomorphism, since the finite \'etale
component group has all its points over \(k_s\).
It also proves the last assertion about rational
lifts.

The subgroup \(N\) is characteristic. Its index
is a power of \(p\), and every homomorphism to a
finite \(p\)-group kills it. Thus \(B/N\) defines
the largest finite \'etale quotient of \(G\) of
\(p\)-power order. Indeed maps into any finite
\'etale group factor through \(\Phi_G\), and such
groups correspond to finite groups with continuous
Galois action. A finite \'etale group of \(p\)-power
order is unipotent, by a composition series over
\(\bar k\) with factors \(\mathbf Z/p\).
Conversely the geometric points of a finite
unipotent group form a \(p\)-group, by the
unitriangular filtration. Hence
\(\Phi_{\Upsilon_G}\) has the same universal
property. The two maps induced by the projections
from \(G\) are inverse. This is the quotient
argument on p.~7 of \cite{ib:fanelli-schroer},
applied to the component group throughout.
In the commutative case primary decomposition
gives the claimed identification.
\end{proof}

Thus in Proposition~1.4 of that paper the step
from the component group to separable points
requires the rational lifts just specified.
The authors' own nonsplit extensions following
Proposition~1.6 exhibit the obstruction.
For commutative \(G\) over a perfect field
their Theorem~1.8 gives, as before,
\[
   \Upsilon_G\simeq (L/L_{\rm mult})\times
                     \Phi_G[p^\infty],
   \qquad L=G^0/(G^0)_{\rm red}.
\]
Indeed first divide \(G\) by the smooth connected
subgroup \((G^0)_{\rm red}\), killed by every map
to a finite group. The resulting group is finite,
since all geometric components have dimension zero.
Its identity component is \(L\). Split this
\emph{finite} group by reduction as in
Theorem~\ref{ib:four-finite}. On the connected
part discard the multiplicative factor, and
on the \'etale part discard the prime-to-\(p\)
factor. The remaining factors are unipotent,
and all maps from a multiplicative group to a
unipotent one vanish
\cite[14.16--18]{ib:milne-groups}. This proves
the formula without requiring a section of
\(G\to\Phi_G\) before passage to the finite quotient.

For a proper \(k\)-scheme \(Y\) put
\(G=\Pic^\tau_{Y/k}\), the inverse image of the
torsion in the geometric component group, as
in \S\ref{ib:variation-components}. In the notation
of \cite[\S2, Proposition~2.1]{ib:fanelli-schroer}
one obtains
\[
    \Phi_{\Upsilon_{Y/k}}(k_s)
      \simeq \Upsilon_{Y/k}(\bar k)
      \simeq \operatorname{NS}(Y_{\bar k})[p^\infty].
\]
Indeed the geometric component group of \(G\)
is the torsion in \(\operatorname{NS}(Y_{\bar k})\),
finite by finite generation. The \(p\)-part means
elements killed by some power of \(p\). For an
identification with separable points over an
imperfect field the remaining test on each
component is triviality of its torsor under
\(\Upsilon_{Y/k}^0\) over \(k_s\). Example~\ref{ib:reduction-pair}
illustrates that test for finite groups in general.
It makes no assertion about realizing \(H\) by
a Picard scheme. The applications to curves and
surfaces \cite[Proposition~3.1 and Theorem~3.3,
pp.~11--12]{ib:fanelli-schroer} use vanishing
of the component group when the geometric
N\'eron--Severi group is free. The formula above
gives exactly that vanishing. The separate
argument about the connected part uses their
Theorem~2.2.

It is worth keeping the two arguments separate
even over an algebraically closed field. In the
first reduction of \cite[Theorem~3.3, p.~12]{ib:fanelli-schroer},
let \(f\) be the map from the disjoint union \(X\) of
the \(S_2\)-ifications of the components of a
reduced surface \(Y\). The comparison of \(H^2\)
there works if the components meet only in finitely
many points. Indeed the cokernel of
\(\mathcal O_Y\to f_*\mathcal O_X\) then has
finite support, since each integral component
already satisfies \(S_2\) in codimension one.
Along a double curve the cokernel can contribute
in degree one.

Take \(Y=(x_0x_1x_2x_3=0)\) in \(\mathbf P^3\)
and \(L=\mathcal O_Y(1)\). On each plane \(Z\)
the restriction is ample and
\((L_Z\cdot\omega_Z)=-3\). Yet the sequence
\[
  0\longrightarrow\mathcal O_{\mathbf P^3}(-4)
  \longrightarrow\mathcal O_{\mathbf P^3}
  \longrightarrow\mathcal O_Y\longrightarrow0
\]
gives \(H^2(Y,\mathcal O_Y)\simeq
H^3(\mathbf P^3,\mathcal O(-4))=k\) and
\(H^1(Y,\mathcal O_Y)=0\)
\cite[Tag~01XT]{picard:Stacks}. Thus componentwise
negativity alone does not give the asserted
cohomology vanishing. This quartic has trivial
dualizing sheaf by adjunction and lies outside
the del Pezzo case of their Corollary~3.4.

Here the conclusion \(\Upsilon_{Y/k}=0\) still
holds. The Picard scheme has zero tangent space,
and \(\Pic(Y)=\langle L\rangle\simeq\mathbf Z\). Indeed the degrees
on the four planes agree by restriction to their
common lines. Twist to degree zero and trivialize
on each plane. The ratios on the lines are constants.
Make them one along the first plane by rescaling.
The triple points then force all the other ratios
to be one. The sections glue, since on each
coordinate chart a function on the union of the
three coordinate planes is a tuple agreeing on
their intersections. This follows by matching
the coefficients of each monomial, and applies
also to sections by tensoring with the line bundle.
The resulting section is everywhere a generator.
Thus the torsion in the component group and the
connected part both vanish in this example.

\section{Finite length, the socle and localization}
\label{ib:three-lengths}

On scan~193 of cote~43 Grothendieck changes
\emph{simple} to \emph{elementary}. This matters
for the two lists. A series with \(\mathbb G_a\)
among its terms can describe a construction by
extensions without being a composition series.
Before considering the proposed gluing on
scans~181--184, we need the two pages headed
\emph{Abelian categories}
\cite[Book~II, cote~43, scans~195--196]{ib:archive-en-ii}.
They explain how finite objects are to control
objects given by limits. In particular there are
two formulas for the first stage of the dimension
filtration, one in the running text and one in
an insertion. We give a hypothesis under which
they agree and examples separating them. See \cite[scans~195--196]{ib:43-categories}
and \cite[calculations~668--670]{ib:second-picard}.

\subsection{Reconstruction from a length category}

Throughout, a Grothendieck category is an abelian
category with small coproducts, exact filtered
colimits and a set of generators. Fix a universe
for the small sets and diagrams. A length category
is an abelian category in which every object has a
finite composition series. The local condition on
scan~195 asks for a generating set of such objects.

\begin{theorem}[Gabriel]\label{ib:length-ind}
For an essentially small length category
\(\mathcal C\), the category of additive
left exact functors
\[
  \mathcal C^{\rm op}\longrightarrow\mathrm{Ab}
\]
is \(\operatorname{Ind}(\mathcal C)\).
It is a Grothendieck category generated by its
objects of finite length. Those objects are precisely
the representable functors. Conversely, in any
Grothendieck category with a set of finite-length
generators, the objects of finite length form an
essentially small category whose Ind-category
recovers the given category.
\end{theorem}

\begin{proof}
This is the length case of Gabriel
\cite[II, \S4, Proposition~7 and Theorem~1,
pp.~355--357]{ib:gabriel62}. Write \(h_X=\Hom(-,X)\).
For a left exact functor \(L\) consider the maps
\(h_X\to L\), indexed by pairs \((X,x)\) with
\(x\in L(X)\). An arrow to \((Y,y)\) is a map
\(a:X\to Y\) with \(L(a)y=x\). The category is
filtered. Use the zero object for nonemptiness,
direct sums for pairs of objects and the cokernel
of \(a-b\) for two parallel arrows \(a,b\).
Indeed \(y\) comes from that cokernel by left
exactness. These diagrams can be taken small.
Their colimit is \(L\), since a section on any
\(T\) is represented by the identity of \(T\)
with that section, and any two representatives
of it receive arrows from this one. Conversely a
filtered colimit of representables taken pointwise
is left exact. The Hom formula follows as in
\eqref{ib:pro-hom}, with the arrows reversed.

Here are details on exactness. A map between
filtered colimits of \(h_{X_i}\) and \(h_{Y_j}\)
is a filtered colimit of maps
\(h_{X_i}\to h_{Y_j}\) representing it on the
chosen source term. To see this take triples
\((i,j,a:X_i\to Y_j)\) representing the prescribed
map out of \(h_{X_i}\), with commuting squares
as transitions. One can advance \(i\) to any
later term, choose a representative there, and
advance \(j\) until the two representatives agree
on \(X_i\). This last step is precisely equality
in \(\varinjlim_j\Hom(X_i,Y_j)\). The same
procedure works for any finite list of such
equalities. Thus pairs of triples have common
successors. To coequalize parallel transitions
choose index arrows coequalizing them separately
on both sides. First advance the target by its
chosen arrow, composing the representative with
it. Then advance the source by its chosen arrow
as above, advancing the target again if needed.
The resulting transition coequalizes both pairs. Both projections are final,
since one may start above any specified index and
equalize any two resulting choices.

For a single arrow \(a\), the kernel is represented
by \(\ker a\), and the cokernel in the left exact
functor category by \(\operatorname{coker}a\).
For the latter assertion test maps into an arbitrary
\(L\) and use left exactness. For a filtered
diagram of arrows, kernels commute with the colimit
by pointwise computation of kernels and exactness of
filtered colimits in abelian groups. Taking
the colimit of the stated cokernels also gives the
cokernel, by the universal property. Consequently
coimage maps isomorphically to image, by taking
the filtered colimit of this assertion for \(a\).
This proves abelianity, exactness of filtered
colimits and exactness of the embedding. Arbitrary
coproducts are filtered colimits of finite sums.
The representables generate.

A subobject of \(h_X\) is a directed union of
images of representables in it. All these images
are representable by subobjects of \(X\). A
directed family of subobjects of \(X\) has a
largest member by the ascending chain condition.
Thus the whole subobject is representable, as
is the quotient. This proves that \(h_X\) has the
length of \(X\). Every object is now a directed
union of representable subobjects, and one of
finite length already equals one of them.

For the converse every object \(A\) is the union
of the images of finite sums of generators. Finite
length is preserved by finite sums, subobjects and
quotients. Hence every object of finite length is
a quotient of one of these sums, giving essential
smallness since the subobjects form a set. For the
latter fact one may distinguish subobjects by
the sets of maps from the generators that factor
through them. A map from an object of finite
length to \(A\) factors through one of its finite
length subobjects. Indeed pullbacks of the directed
union exhaust the source by exactness of filtered
colimits, and the resulting family stabilizes.
Thus restricted Yoneda carries these unions to
the corresponding filtered colimits of functors.
Taking maps out of a union gives the inverse
limit of the sets of maps out of its terms. This
proves full faithfulness. For essential surjectivity
express a left exact functor as the union of its
representable subobjects and take the corresponding
union in the original category.
\end{proof}

\subsection{The two formulas on scan 196}
\label{ib:localization-formulas}

For an object \(X\) put \(F_{-1}(X)=0\) and let
\(F_i(X)\) be the inverse image of the sum of the
simple subobjects of \(X/F_{i-1}(X)\). This reads
the \(X_0\) of scan~195 as \(F_0(X)\). These
subscripts have no connection with Frobenius.
The image of a simple object is zero or simple.
Induction on \(i\) therefore gives the asserted
functoriality. The sums are semisimple. Indeed a
maximal independent family of simple subobjects
spans the sum, since any simple subobject meeting
its span trivially could be adjoined. For unions
of chains of independent families use exact
filtered colimits. A subobject \(N\) of a sum
of simples has a complement, by choosing a
maximal sum of simple summands disjoint from
\(N\) and applying the same argument modulo
their sum with \(N\). In particular subobjects
and quotients of semisimple objects are semisimple.

The second formula uses the exact quotient functor
\(Q:\mathcal A\to\mathcal A/\mathcal B\) and its
fully faithful right adjoint \(S\), for a localizing
subcategory \(\mathcal B\). Thus \(\mathcal B\)
is closed under subobjects, quotients, extensions
and small coproducts. Conversely these closures
suffice in a Grothendieck category
\cite[III, Propositions~4, 8 and 9,
pp.~372 and 377--379]{ib:gabriel62}.
The object written \(X_{\mathcal B}\) on the sheet
must be taken in \(\mathcal A\) to form the
displayed kernel there. It is \(SQX\), and
\[
 \ker(X\longrightarrow SQX)
       =\text{the largest subobject of \(X\) in \(\mathcal B\)} .
\]
Indeed applying \(Q\) gives an isomorphism by
adjunction, while all maps to \(SQX\) from
\(\mathcal B\) vanish.

\begin{proposition}\label{ib:finite-socles}
Let \(\mathcal A\) be a locally noetherian
Grothendieck category, that is, one with a set
of noetherian generators. Take \(\mathcal A_0\)
to be the smallest localizing subcategory
containing the simples, with quotient and section
\(Q_0,S_0\). Then
\begin{equation}\label{ib:three-equal}
 \sum_{\substack{Y\subset X\\\text{finite length}}}Y
  =\bigcup_{i\ge0}F_i(X)
  =\ker(X\longrightarrow S_0Q_0X).
\end{equation}
In particular the category is locally of finite
length if and only if the middle term is \(X\)
for every \(X\).
\end{proposition}

\begin{proof}
Every \(X\) is the directed union of noetherian
subobjects, by taking images of finite sums of
generators. Let \(\mathcal B\) consist of those
objects all of whose noetherian subobjects have
finite length. It is closed under subobjects and
extensions, using the intersection and image of
a noetherian subobject in an extension. In a
quotient every noetherian subobject is the image
of a noetherian subobject of its inverse image.
Indeed the images of such objects exhaust it and
one image suffices. This proves closure under
quotients. Any noetherian subobject of a coproduct
lies in a finite subsum by the same directed union
argument. Hence \(\mathcal B\) is localizing,
and it contains all simples. Conversely every
object of \(\mathcal B\) is a union of finite-length
subobjects, hence belongs to \(\mathcal A_0\).
This proves equality of the outside terms.

An object of length \(n>0\) is exhausted by
\(F_{n-1}\), since every nonzero quotient has a
simple subobject. For the reverse inclusion take
a noetherian subobject of \(F_i(X)\) and intersect
with the first \(i+1\) stages. Each subquotient
is noetherian and semisimple and hence is a finite
sum of simples. Thus \(F_i(X)\) is a union of
finite-length subobjects. For the last assertion,
if the middle term is always \(X\), apply the
result to the noetherian generators themselves.
\end{proof}

Here is the iteration indicated in the insertion.
Follow Gabriel \cite[IV, \S1, p.~382 and \S2,
Proposition~7, pp.~387--388]{ib:gabriel62}.
Let \(\mathcal A_{-1}=0\). Form
\(\mathcal A_{i+1}\) as the inverse image under
\(Q_i:\mathcal A\to\mathcal A/\mathcal A_i\)
of the localizing subcategory generated by the
simples of that quotient. Write \(S_i\) for the
section and \(\Phi_i(X)=\ker(X\to S_iQ_iX)\).
If \(T\) is the largest subobject of \(Q_iX\)
in the indicated subcategory, then
\[
  \Phi_{i+1}(X)
     =\text{inverse image of } S_i T
             \text{ under } X\longrightarrow S_iQ_iX .
\]
In fact the inverse image maps under \(Q_i\)
to \(T\), by exactness and \(Q_i S_i\simeq1\).
Every subobject of \(X\) in \(\mathcal A_{i+1}\)
maps into \(S_iT\) by adjunction. This proves
both descriptions and functoriality. Local
noetherianity passes to the quotient
\cite[III, Corollary~1 following Proposition~9,
p.~379]{ib:gabriel62}, so one can again use
\eqref{ib:three-equal} there. With this indexing
the condition of dimension at most \(n\) on
scan~196 says \(\mathcal A_n=\mathcal A\).

\subsection{What can fail with exact filtered colimits alone}

Exact filtered colimits by themselves give the
inclusions from left to right in \eqref{ib:three-equal}
in any Grothendieck category. Indeed each
\(F_i(X)\) is a finite successive extension of
sums of simple objects. Each inclusion can be strict.

\begin{example}[Two socle stages]\label{ib:loewy-two}
Take \(R=k\oplus U\), where \(U^2=0\) and
\(U\) is an infinite-dimensional \(k\)-space.
This is the example of
\cite[C13]{ib:sa19-check} and
\cite[calculations~669--670 and P9]{ib:second-picard}.
For every \(R\)-module \(X\), both \(UX\)
and \(X/UX\) are vector spaces over \(k=R/U\).
Thus \(F_1(X)=X\) for every \(X\). Every module
also belongs to the localizing subcategory generated
by \(k\). But a finite-length submodule of \(R\)
must lie in \(U\). An element \(a+u\) with
\(a\ne0\) is a unit and generates \(R\), which
contains the infinite direct sum of simple modules
\(U\). The three terms for \(R\) are therefore
\(U,R,R\). If \(\dim U=d\) is finite and positive,
the regular module has length \(d+1\) with the
same two socle stages. There is no bound on
composition length in terms of these two stages.
\end{example}

\begin{example}[A further simple quotient]\label{ib:loewy-limit}
For the other inclusion use the ring of Quy
and Rohrer \cite[2.11--2.12, pp.~14--15]{ib:quy-rohrer},
also used in \cite[1.4 B and 5.4 B]{ib:rohrer-torsion}.
Let
\[
 R=k[x_1,x_2,\ldots]/
          (x_i x_j\ (i\ne j),\ x_i^{i+1}\ (i\ge1)),
 \qquad \mathfrak m=(x_1,x_2,\ldots).
\]
The only simple module up to isomorphism is
\(k=R/\mathfrak m\), since every \(x_i\) is
nilpotent. Thus \(F_j(X)\) is the annihilator
of \(\mathfrak m^{j+1}\) in \(X\), by induction.
The union is what Rohrer calls the small
\(\mathfrak m\)-torsion. Each ideal \(R x_i\)
has finite length \(i\), with successive bases
provided by powers of \(x_i\). Their sum
\(\mathfrak m\) is direct, and every element in
it lies in a finite subsum. No power of
\(\mathfrak m\) kills \(1\), since \(x_i^i\ne0\)
for every \(i\). Hence the first two terms of
\eqref{ib:three-equal} are \(\mathfrak m\).
But the localizing subcategory contains
\(\mathfrak m\) and also \(R/\mathfrak m\).
It therefore contains \(R\). In this example
the three terms are \(\mathfrak m,\mathfrak m,R\).
The simple quotient left after the union explains
why that union cannot be the kernel of localization.
\end{example}

The two tests separate the roles of the hypotheses
in the manuscript. The square-zero calculation
shows why exhaustion by the socle stages need
not supply generators of finite length. To test
the kernel formula in that same calculation one
must remember closure under extensions. It is the
second example that detects a failure of the
kernel formula itself.

\section{Can one glue along the finite groups?}
\label{ib:glue-groups}

In his Brussels lecture Cartier credits a suggestion
of Grothendieck in the construction of the dual formal
group of a commutative affine group. His table compares
the affine groups with compact groups, the formal ones
with discrete groups. He asks what would correspond to
a locally compact commutative group outside both
classes \cite[\S1, pp.~88--89]{ib:cartier62}.
For an English version see Joshua Mundinger's
translation \cite[p.~2]{ib:cartier62-en}. Compare
the two categories on the two sides of the duality
in Arinkin and Mundinger
\cite[\S1.1]{ib:arinkin-mundinger}.

There are two different suggestions in cote~43.
On scans~181--182 Grothendieck gives an isomorphism
between parts of two modules and a rule for maps.
On scan~183 he asks what happens on passing to limits.
On scan~193 he wants to form extensions with the
elementary groups on both lists. He envisages groups
on ind-affine schemes, leaving the extra structures
unspecified. These pages give no chronology for
the relation of the questions to Cartier's lecture.
See \cite[Book~II, scans~181--184 and 193]{ib:archive-en-ii}
and the readings \cite{ib:43-late}.

The distinction matters for the question of
abelianity raised on scan~193. In the first
construction even one map of a free \(k[F]\)-module
will lack a cokernel. In the second, retaining
all ordinary maps between certain groups already
causes trouble. We follow the questions on the
arrows and the choice of systems in
\cite[cote~43, calculations~659 and 667,
questions~143 and 148]{ib:second-picard}.
The tests below concern specified readings only.

\subsection{Two arrows in opposite directions}

For orientation recall Gabriel's gluing of two abelian
categories along a third
\cite[VI, \S1, pp.~439--441]{ib:gabriel62}.
Given \emph{exact} functors \(P,Q\) from the two
categories to the third, form triples
\((X,Y,u:PX\xrightarrow{\sim}QY)\), with a commuting
square for a morphism. This gives an abelian category with exact projections.
Indeed compute kernels and cokernels on the two
components. Exactness induces isomorphisms between
their images under \(P,Q\), and the universal maps
on the components commute with these isomorphisms
by uniqueness. The canonical map from coimage
to image is then invertible on both components,
hence invertible. Restriction to the intersection
of two open sets supplies Gabriel's example.

The diagram at the end of scan~181 puts \(\alpha\)
on \(C_1\) and \(\beta\) on \(C_2\). The prose
takes \(X\) in \(C_2\) and \(Y\) in \(C_1\) but
uses \(\alpha(X)\) and \(\beta(Y)\). See the
mathematical note on this passage in
\cite[scan~181]{ib:43-late}. We take the explicit
arrows on scan~182 as our guide and leave the
diagram on 181 as it stands.

Work first over \(k=\mathbf F_p\) so there is no
twist on coefficients. We read the ring of scan~181 as the
inverse limit
\[
 A=\varprojlim_n A_n,\qquad
 A_n=\mathbf Z_p[F,V]/(FV-p,V^n).
\]
Here \(p^n=0\) in \(A_n\), so the coefficient ring
can equally be \(W_n(k)=\mathbf Z/p^n\).
The transition maps are reduction. A discrete
finitely generated module \(X\) over \(A\) factors
through one \(A_n\), since the open annihilators of
a finite set of generators have open intersection.
Conversely all finite type \(A_n\)-modules give such
modules. Use \(\mathfrak m=(F,V)\) and write
\[
 tX=H^0_{\mathfrak m}(X)
   =\bigcup_{r\ge1}\ker(F^r:X\to X).
\]
Indeed \(V^nX=0\), so a vector killed by \(F^r\)
is killed by \(\mathfrak m^{r+n-1}\), and the
converse with a possibly different exponent is
immediate. The ring \(A_n\) is noetherian.
Consequently \(tX\) is finitely generated and
one \(r\) works on all of it. The quotient of
\(A_n\) by \(F^r\) is finite over \(\mathbf Z/p^n\),
so \(tX\) has finite length. It is the largest
subobject on which \(F\) is nilpotent. In the
opposite category this gives the largest quotient
of the indicated type. Other finite modules can
have \(F\) invertible, for instance \(k[F]/(F-1)\)
with \(V=0\).

On these finite \(\mathfrak m\)-primary modules
use the duality of Demazure
\cite[III, pp.~66--68]{ib:demazure-pdiv},
\[
 D N=\Hom_{\mathbf Z_p}(N,\mathbf Q_p/\mathbf Z_p),
 \qquad
 (F\lambda)(x)=\lambda(Vx),\quad
 (V\lambda)(x)=\lambda(Fx).
\]
It preserves the relation \(FV=p\) and exchanges
the bounds on nilpotence. Exactness follows from
divisibility of the target over the discrete valuation
ring. Evaluation gives biduality, as one sees first
on cyclic modules and then on finite sums. The
proposed objects and arrows of scan~182 now read
\begin{equation}\label{ib:pair-square}
\begin{array}{ccc@{\qquad}ccc}
 X&\xrightarrow{\ a\ }&X'&
 tX&\xrightarrow{\ t a\ }&tX'\\
 &&&\downarrow\scriptstyle u&&\downarrow\scriptstyle u'\\
 Y&\xleftarrow{\ b\ }&Y'&
 D tY&\xrightarrow{\ D(t b)\ }&D tY'.
\end{array}
\end{equation}
The two vertical arrows are isomorphisms.
Only the duality on this finite part is needed.
The two readings of the adjective describing
the modules on scan~181 differ, \emph{cocycliques}
with a doubt in \cite{ib:43-late} and \emph{de type
explicitable} in the paired text. Neither reading
is needed for the square. A map
is just the pair \((a,b)\) making the right square
commute, with the usual composition in the module
category and its opposite.

On the full subcategory where \(tX=X\) and \(tY=Y\)
the first projection is an equivalence with finite
\(\mathfrak m\)-primary modules. Given \(a\), the
equation \(D b=u'a u^{-1}\) determines \(b\)
uniquely and gives its existence. Take \(Y=DX\)
for essential surjectivity. Here the gluing
works. Already the exact sequence
\begin{equation}\label{ib:pair-sequence}
 0\longrightarrow B\xrightarrow{F}B
   \xrightarrow{\pi} k\longrightarrow0,\qquad
 B=A_1=k[F],\quad \pi(F)=0 ,
\end{equation}
shows the limit of Gabriel's argument, since
\(tB=0\) and \(tk=k\). That observation by itself
says nothing about a cokernel computed some other
way.

\begin{proposition}\label{ib:pair-cokernel}
In \eqref{ib:pair-square}, multiplication by \(F\)
on \((B,0)\) has no cokernel. On \((0,B)\)
it has no kernel.
\end{proposition}

\begin{proof}
Write \(L=(B,0)\), \(R=(0,B)\) and \(S=(k,k)\),
using any isomorphism \(k\simeq Dk\). There are
maps
\[
        L\xrightarrow{(\pi,0)}S
          \xrightarrow{(0,\pi)}R .
\]
They are nonzero and their composite vanishes.
In fact \(\Hom(L,R)=0\).

If \(c:L\to(X,Y,u)\) were a cokernel, the first
of these maps would factor through \(c\).
Thus the image \(x\) of \(1\) in \(X\) would be
nonzero. Since \(cF=0\) and \(VB=0\), we have
\(Fx=Vx=0\). Hence \(tX\ne0\) and \(tY\ne0\).
Choose a nonzero \(y\in tY\) killed by \(V\)
by taking the last nonzero iterate on any nonzero
element. The map \(B\to Y\) taking \(1\) to \(y\)
is defined since \(B=A_1\) and \(Y\) is killed by some \(V^n\),
with \(A_n/(V)=A_1\). Together with the
zero first component it gives a nonzero map
\((X,Y,u)\to R\), as both maps on the right
of the square have zero target. It kills \(c\),
contrary to the fact that a cokernel is epic.
Exchanging \(X,Y\) and using the transpose
\(tY\simeq D^2tY\xrightarrow{Du}DtX\)
exchanges the category with its opposite and
proves the other assertion.
\end{proof}

For clarity, reduction modulo \(V\) also gives
\(A/(V)=A_1\) in the limit. A compatible family reducing
to zero modulo \(V\) has representatives in
\(\mathbf Z_p[F,V]/(FV-p)\) divisible by \(V\).
After division the representatives agree modulo
\(V^{n-1}\) at level \(n\), since \(V\) is regular.
Indeed the polynomial \(VF-p\) is primitive and
irreducible over \(\mathbf Z_p[V]\) as a polynomial
in \(F\), so it generates a prime ideal. This also
proves the analogous assertion at any finite level.

\subsection{Where the missing composite goes}
\label{ib:missing-composite}

There is a way to see the problem before taking
cokernels. Cartier uses \(\Hom(G,W_n)\) for groups
killed by \(V^n\) and the dual construction for
formal groups killed by \(F^n\)
\cite[\S9, Theorem~1 and \S14, Theorem~5]{ib:cartier62}.
At length one \(W_1=\mathbb G_a\). The two
Hom modules for \(\mathbb G_a\) and \(\alpha_p\)
are exactly \(B\) and \(k\). Indeed the additive
polynomials over \(\mathbf F_p\) form \(k[F]\)
under composition by \S\ref{ib:hom-additive},
and on \(\alpha_p\) only the linear term survives.
For the latter assertion compare the mixed
coefficients of \((X+Y)^i\) for \(1<i<p\).
Restriction is \(\pi\).

These calculations give the same answer with
Demazure's contravariant functor
\(\varinjlim_n\Hom(G,W_n)\)
\cite[III, \S5, pp.~62--65]{ib:demazure-pdiv}.
The transitions insert an initial zero. Naturality
of Verschiebung forces each map into the kernel
of the shift on \(W_n\), the last copy of
\(\mathbb G_a\), because \(V\) is zero on both
sources. For the shift see
\cite[\S7, (6)--(9), and \S8]{ib:cartier62}.
Postcomposition with Frobenius acts by \(F\).
No classification of all modules is needed here.

Consequently, placing formal groups in the first
component by taking the module of their dual and
affine groups in the second by taking their own
module gives the following test.
\begin{equation}\label{ib:pair-test}
\begin{array}{ccccc}
 L&\xrightarrow{(\pi,0)}&S&\xrightarrow{(0,\pi)}&R\\
 \mathbb V&\xrightarrow{\ \rho\ }&\alpha_p&
              \xrightarrow{\ \iota\ }&\mathbb G_a .
\end{array}
\end{equation}
Here \(\iota\) is inclusion and \(\rho\) its dual,
using the self-duality of \(\alpha_p\). The bottom
composite is nonzero. On \(k[s]/s^p\) the character
with initial coefficient \(s\) and all higher
parameters zero maps to \(s\) by
Proposition~\ref{ib:shift-character}. The top
composite has both components zero. Thus keeping
both individual arrows in this interpretation
loses their composite as soon as the middle group
is identified on the two sides. Merely admitting
more modules while retaining the two arrows of
\eqref{ib:pair-square} cannot repair that loss.

Scan~182 also proposes \(\mathbf Z\times A\), using
ordinary torsion on the integral factor. The next
line warns that duality will mix the factors.
For example over an algebraically closed field the
dual of the constant group of order \(p\) is
\(\mu_p\). But at a prime \(\ell\ne p\) a group
of order \(\ell\) and its dual both lie on the
integral side. Fix a primitive \(\ell\)-th root.
The corresponding test is
\[
 \mathbf Z\longrightarrow\mathbf Z/\ell
        \simeq\mu_\ell\hookrightarrow\mathbb G_m .
\]
Again the group composite is nonzero and the pair
composite is zero. In the module calculation replace
\(B,F,k\) by \(\mathbf Z,\ell,\mathbf Z/\ell\).
The proof of Proposition~\ref{ib:pair-cokernel}
still works in the product category if duality
identifies the prime-to-\(p\) finite groups in
this way. Indeed a nonzero \(x\) killed by \(\ell\)
forces nonzero \(\ell\)-primary torsion on the
opposite side, since duality preserves multiplication
by \(\ell\) and \(\ell\) is a unit on the \(A\)-side.
Mapping \(1\) to such an element gives the required
map from \(\mathbf Z\).

\subsection{The Kummer extension}\label{ib:pair-kummer}

The two exact rows on scan~184 have a precise
meaning in abelian fppf sheaves. For every integer
\(n>0\), over any field,
\[
 0\longrightarrow\mathbf Z\xrightarrow{n}\mathbf Z
    \longrightarrow\Ext^1(\mathbb G_m,\mu_n)
    \longrightarrow0.
\]
Use the Kummer sequence on the coefficient.
Power maps give all endomorphisms of \(\mathbb G_m\),
by Laurent coefficients. An extension by
\(\mathbb G_m\) itself splits by the proof of
\S\ref{ib:table-discrete}, valid here over any
field since the Laurent polynomial ring has trivial
Picard group and a unit on the square normalized
on both axes is \(1\). The boundary takes \(a\)
to the extension \(z^n=t^a\) with componentwise
multiplication. In particular \(1\) gives the top
row on the sheet, also for \(p\mid n\).

\subsection{Monic and epic maps of ind-affine groups}
\label{ib:ind-abelian}

There is an obstruction independent of any choice
of module functor. In the following test an
ind-affine scheme means a filtered colimit of affine
schemes as functors on \(k\)-algebras. We specify
when the transition maps have to be monomorphisms.
Use natural homomorphisms as arrows. For a finite
set \(E\) write \(\underline E\) for the corresponding
constant scheme. The constant group \(\mathbf Z\)
is an ind-affine scheme by taking the finite subsets
of the integers. On an affine scheme a locally
constant function to the integers has finite image.

\begin{proposition}\label{ib:dense-integer}
Over any field \(k\), for any prime \(\ell\), no
full subcategory of commutative ind-affine groups
containing both
\[
  \mathbf Z,\qquad
  P=\varprojlim_r\underline{\mathbf Z/\ell^r}
\]
is abelian. If \(k^\times\) has an element \(q\)
of infinite order the same conclusion holds with
\(P\) replaced by \(\mathbb G_m\).
\end{proposition}

\begin{proof}
Use reduction at all finite levels for the map
\(i:\mathbf Z\to P\). It is injective on sections
since two locally constant integer functions
agree if all their reductions agree. Also
\(P(k)=\mathbf Z_\ell\) contains more points than
the countable image of \(\mathbf Z\). Nevertheless
\(i\) is epic in the indicated category.

Indeed let two homomorphisms \(P\to T\) agree
on \(\mathbf Z\). Write \(T=\varinjlim T_j\).
As \(P\) is affine, by Yoneda the two maps are
represented by maps of schemes to one affine
\(T_j\). The representatives need not be group
homomorphisms. At the single point \(i(1)\)
their values agree at some later stage, but we
need equality on \emph{all} the integers at one
stage. We explain why the group laws supply this
extra assertion.

The addition map \(T_j\times T_j\to T\) factors
at some stage. To use it repeatedly without
advancing the index, consider the two group
homomorphisms together by taking their difference
\(h:P\to T\). Choose a representative \(a:P\to T_j\).
At a common later stage \(T_b\), write \(a_b\)
for its image and \(m:T_j\times T_j\to T_b\)
for a representative of addition. We can arrange
\[
 a_b(x+y)=m(a(x),a(y)),\qquad a(1)=a(0),
\]
advancing \(j\) for the second equality before
choosing \(b\). The first equality holds at a
single stage since the source \(P\times P\) is
affine. Thus \(a_b(x+1)=a_b(x)\) as maps on \(P\).
Iteration gives equality at all nonnegative integers
with the value at zero in this one affine scheme.

Now \(\mathcal O(P)=\varinjlim_r k^{\mathbf Z/\ell^r}\).
A function in this algebra vanishing at every
nonnegative integer is zero, since those integers
meet every residue class. Applied to the pullbacks
of functions on \(T_b\), this proves \(a_b\) constant
and \(h=0\). Thus \(i\) is both monic and epic but
has no inverse.

For \(\mathbb G_m\) take \(i(n)=q^n\). The distinct
\(k\)-points give injectivity on locally constant
sections and the same translation argument applies.
A Laurent polynomial vanishing at every \(q^n\)
for \(n\ge0\) vanishes identically. The universal
unit \(t\) of \(k[t,t^{-1}]\) is outside the
image, so once again \(i\) is no isomorphism.
\end{proof}

This proof also explains the fppf quotient.
In the multiplicative example the class of \(t\)
cannot vanish even locally. Otherwise on a
nonempty open part of the integral base, an fppf
cover would make \(t=q^a\) for some fixed \(a\).
Indeed the exponent is locally constant on a
cover and flat morphisms locally of finite
presentation are open. This contradicts the
nonvanishing of \(t-q^a\) at the generic point.
Thus the sheaf cokernel is nonzero. As a functor
on affine schemes it cannot be an ind-affine
scheme, even with arbitrary transition maps,
by the proof just given. For \(P\), any
\(\ell\)-adic integer outside \(\mathbf Z\)
gives the same test, since its reductions cannot
all agree with those of one integer on a nonempty
test scheme.

\begin{example}[The formal completion]\label{ib:dense-completion}
Suppose now that all target presentations have
monomorphic transitions. Over a field of any
characteristic take
\[
   \widehat{\mathbb G}_a\ \longrightarrow\ \mathbb G_a ,
   \qquad
   \widehat{\mathbb G}_a(C)=
   \{x\in C\mid x\text{ is nilpotent}\}.
\]
It is the union of the infinitesimal neighbourhoods
of \(0\) in the affine line. In characteristic \(p\)
the subgroups \(\alpha_{p^r}\) suffice. The map is
monic, misses \(1\), and is epic among these
ind-affine groups. Indeed a map from the line to
an ind-affine target factors through an affine
stage. If it is zero on the completion, it equals
its value at \(0\) on every neighbourhood already
in that stage, by monicity. Use
\(\bigcap_{n\ge1}(t^n)=0\) in \(k[t]\).
Thus the same obstruction arises entirely on the
additive side, even over \(\mathbf F_p\).
\end{example}

For this last argument the condition on the
transitions has force.
In characteristic \(p\) form the colimit of
\(\mathbb G_a\xrightarrow{F}\mathbb G_a
 \xrightarrow{F}\cdots\) as functors on algebras.
Its first map kills the completion and sends \(1\)
to a nonzero element, since \(F^r(1)=1\) for
all \(r\). The transition maps have kernels.
The assertion that \(1\) survives is unchanged
by fppf sheafification, since the argument still
works over every nonzero \(k\)-algebra.

\begin{proposition}\label{ib:extensions-dense}
Consider a full subcategory of commutative fppf
sheaves over \(k\), each of whose objects has a
finite filtration with successive quotients affine
groups or formal groups represented by ind-finite
schemes. It cannot be abelian if it contains both
\(\widehat{\mathbb G}_a\) and \(\mathbb G_a\).
In characteristic \(p>0\) the same holds if it
contains both
\[
  \mathbb V,\qquad
  P'=\varprojlim_h(\alpha_{p^h})^D .
\]
These assertions do not require monomorphic
transitions in presentations of the target sheaves.
\end{proposition}

\begin{proof}
In either case write \(j:X\to Y\) for the natural
map. It is monic and fails to be an isomorphism.
For the second pair use the initial segments and
the infinite sequence in
Proposition~\ref{ib:shift-character}. For a target
\(T\), consider the implication
\[
       h:Y\to T,\quad hj=0\quad\Longrightarrow\quad h=0 .
\]
First let \(T\) be affine and test regular
functions on \(Y\). On the line we have just done
so. Every regular function on \(P'\) comes from a
finite stage. Each map \(\mathbb V\to(\alpha_{p^h})^D\)
is surjective on points over all algebras. Thus
agreement with the constant map after \(j\) forces
agreement on functions at that stage.

For an ind-finite target use that \(Y\) is affine.
The map \(h\) as a map of functors factors through
a finite scheme. This uses the pointwise colimit
on affines, valid also for the fppf sheaf colimit.
Indeed fppf covers of an affine can be refined by
finite families of affines, by openness and
quasi-compactness. The sheaf equalizer then uses
only finite limits. For
\(Y=\mathbb G_a\), every map to a finite scheme
is constant since the line is reduced, connected
and has a rational point. For \(Y=P'\), the map
to a finite scheme factors through a finite stage
of the source, by finite presentation over \(k\).
The composite of \(j\) with that projection is
surjective, proving the implication in this case
as well.

Finally the implication is preserved under
extensions. Compose \(h\) with the map to the
quotient. When that composite is zero, \(h\)
factors through the subgroup, and the factor kills
\(j\) too. Induction proves the implication for
every target in the subcategory. By taking
differences we conclude that \(j\) is epic there.
This contradicts abelianity.
\end{proof}

Thus even allowing successive extensions in both
orders does not suffice in this reading of scan~193.
In particular, for the second pair the source is
one of the listed elementary groups and the target
is an inverse limit of finite groups. The argument
does not require the subcategory to be closed under
all inverse limits. Nor does it rule out an abelian
category with different arrows, or with targets
outside these finite extensions.

\subsection{Quotients and extensions}

What kind of enlargement can retain the quotient?
For the multiplicative example over a perfect field
Bertapelle \cite[pp.~2 and 6--7, Definition~2.1
and Proposition~2.3]{ib:bert-sheaves} gives an
answer. A \(1\)-motivic sheaf there admits a map
from a semiabelian variety with kernel and cokernel
each a product of a finitely generated locally
constant group and a finite connected group.
The projection
\[
       \mathbb G_m\longrightarrow
           \mathbb G_m/q^{\mathbf Z}
\]
in fppf sheaves is already such a presentation.
Its kernel is the constant lattice and its cokernel
is zero. In fact it is normalized, with torsion-free
\'etale kernel. In the proof of Proposition~2.3 the
lift between semiabelian groups for normalized
presentations uses vanishing of Ext in degree one
against the target lattice. One takes the reduced
neutral component of the kernel of that lift, and
its cokernel, to present the two new sheaves.
Our obstruction identifies a quotient this
abelian category must retain and which the
ind-affine category cannot retain.

For the additive example in characteristic zero
Bertapelle's \emph{generalized} \(1\)-motivic
sheaves allow the kernel to be formal and the
source smooth connected algebraic
\cite[Definition~3.0.7, Examples~3.0.9 and
Proposition~3.0.10, pp.~3--5]{ib:bert-general}.
There is an extra condition on the two-extension
obtained by adjoining the kernel and cokernel
of a presentation. It must become trivial on
the connected part of the cokernel. Here the
cokernel of the presentation is zero. In particular
\(\mathbb G_a/\widehat{\mathbb G}_a\) is exactly
of the form in her completion example. These uses
require only the displayed presentations. They
give no classification of an arbitrary formal
extension in positive characteristic.

Consider also Qiaochu Yuan's suggestion of
Tate spaces in the discussion of a question by
HJK \cite{ib:mo-common-category}, motivated by the same
two sides of Cartier duality. In the usual Hausdorff
linear topologies the map
\[
            k[t]_{\rm discrete}\longrightarrow k[[t]]
\]
is monic and epic among Tate vector spaces with
continuous maps. Its image is dense in the
\(t\)-adic topology, so maps to a Hausdorff
target agreeing on it agree everywhere. A series
with infinitely many nonzero coefficients shows
the failure of surjectivity. This is the elementary
topological counterpart of the preceding tests.

The role of extensions here is particularly clear
in Braunling, Groechenig and Wolfson
\cite[Definitions~5.1--3 and Theorem~5.4,
pp.~36--37]{ib:bgw-tate}. For an exact category
they take admissible Ind-diagrams of admissible
Pro-objects, with successive quotients between
any two comparable stages in the original category.
Their elementary Tate objects form the extension
closure of the admissible Ind and Pro parts inside
this category of diagrams. In their proof a stage
provides the Pro-subobject and the remaining
quotient is an Ind-object. In an extension they
put the two diagrams over a common index and use
the exact sequence of quotients between stages to
check the same condition for the middle diagram.
This provides an exact structure. The dense map
above illustrates why abelianity with all
continuous maps would be a further requirement.

In particular the words about taking extensions
on scan~193 leave a choice with mathematical
consequences. Sheaf quotients, admissible extensions
and pairs of maps satisfying \eqref{ib:pair-square}
give different answers even on these small tests.

\setcounter{chapter}{8}
\chapter{Picard schemes, Jacobians and cycles}
\label{ib:picard}

Two points \(p,q\) on a smooth projective curve \(D\) are to be
identified. A line bundle \(M\) on \(D\) then needs one further
datum, an isomorphism \(M_p\to M_q\). If the two points lie on
different connected components we can absorb this choice by changing
the scale on one component. If \(D\) is connected, a scalar changes
both fibres in the same way. The choice survives. As \(M\) varies
in the Jacobian the choices can themselves form a nontrivial torsor.
This is one reason to study the gluing of lines in families.

\section{The normalization of a reduced curve}
\label{ib:curve-normalization}

Grothendieck begins with units on the curve and on its normalization
\cite[scans 147, 149, 151, folios 146, 148, 150]{ib:montpellier57}.
The first diagram singles out double points. The discussion soon
takes in several branches at one point, and distinguishes the
branches on the normalization from the components of the curve.
We will follow the calculation through the group schemes. For the
different uses of multiplicity on these sheets see
\cite[C01--C04]{ib:57-curves} and
\cite[scans 147, 149 and 151]{ib:57-curves-second}.
Compare the computation by component scalars in
\cite[The affine part of the Picard group of a curve]{ib:booki}.
Bosch, L\"utkebohmert and Raynaud
\cite[9.2, Propositions 9--10 and Corollaries 11--12]{picard:BLR}
work over a perfect field. They separate conditions on residues
from conditions on higher jets by inserting the intermediate
curve obtained by identifying branch values. Over an algebraically
closed field we can exhibit both contributions in one conductor
quotient and compute the rank from the incidence graph.

Let \(C\) be a proper reduced connected curve over an algebraically
closed field \(k\). Write
\[
 \nu\colon D=\coprod_{i=1}^{v}D_i\longrightarrow C
\]
for its normalization. Here \(D_i\) is the normalization of the
irreducible component \(C_i\) with the reduced structure. These are
smooth projective curves, of genera \(g_i\). Indeed normalization
is finite for curves of finite type over a field, regularity here
implies smoothness, and proper curves over a field are projective
\cite[Sections 33.43 and 53.2]{picard:Stacks}. At each singular point
\(s\) put
\[
 r_s=\#\nu^{-1}(s),\qquad
 \delta_s=\dim_k(\nu_*\OO_D/\OO_C)_s .
\]
Thus \(r_s\) counts formal branches. In fact completion at \(s\)
replaces the finite semilocal normalization by the product of the
completed local rings at the points above \(s\), each a power series
ring in one variable. The injection into this product still has
finite length cokernel. It is an isomorphism off the closed point,
so the product gives the normalization of the completion as well.

Use a graph \(\Gamma\) with a vertex for each \(D_i\), a vertex for
each \(s\), and an edge from \(D_i\) to \(s\) for each point of \(D_i\)
above \(s\). Two such edges can have the same endpoints. The graph is
connected, since a separation would give two disjoint closed unions
of components covering \(C\). In the nodal case suppressing the
bivalent singular vertices gives the usual dual graph, possibly
with loops. Write
\begin{equation}\label{ib:curve-ranks}
 \rho=\rk H_1(\Gamma,\Z)=1-v+\sum_s(r_s-1),
 \qquad
 \sigma=\sum_s(\delta_s-r_s+1).
\end{equation}
The first identity counts edges outside a spanning tree.
The second sum will count conditions on functions after the
agreement of all branch values has been imposed.

\paragraph{The two genus calculations.}
The normalization sequence
\[
 0\longrightarrow\OO_C\longrightarrow\nu_*\OO_D
 \longrightarrow\bigoplus_s(\nu_*\OO_D/\OO_C)_s\longrightarrow0
\]
uses skyscraper sheaves in the last place. Since \(\nu\) is finite
and \(H^0(C,\OO_C)=k\), Euler characteristics give, for
\(g=h^1(C,\OO_C)\),
\begin{equation}\label{ib:curve-genus}
 1-g=v-\sum_i g_i-\sum_s\delta_s,\qquad
 g=\sum_i g_i+\rho+\sigma .
\end{equation}
The second formula is the one at the foot of folio~150. The first
also reads the lower part of \cite[scan 66]{ib:montpellier58} if
its \(\nu\) counts components and its \(n_s\) is the length
\(\delta_s\). That sheet leaves the local number unspecified
\cite[N60--N61]{ib:58-reading}, \cite[scan 66]{ib:58-second}. One component contributes
\(g_1+\sum_s\delta_s\), two contribute
\(g_1+g_2+\sum_s\delta_s-1\). In particular joining two smooth
components in one node adds nothing to the sum of the genera.
The ring \(k[x,y,z]/(xy)\) beside the sketches has dimension two.
Its transverse slice \(z=0\) gives the node. The proper curve
calculation requires its own hypotheses.

\subsection{The conductor and the sheaf of units}
\label{ib:curve-conductor}

The conductor \(\mathfrak f=\operatorname{Ann}_{\OO_C}
(\nu_*\OO_D/\OO_C)\) is the largest ideal of \(\nu_*\OO_D\)
contained in \(\OO_C\). Put \(Z=V(\mathfrak f)\) in \(C\)
and \(Z'=D\times_C Z\). On an affine open with ring \(A\)
and normalization \(B\) we have
\[
 A=B\times_{B/\mathfrak f}(A/\mathfrak f).
\]
In fact an element of \(B\) reducing into \(A/\mathfrak f\)
belongs to \(A\). This equality of rings exhibits \(C\) as
the pushout of \(D\leftarrow Z'\to Z\), and persists after
every extension of the parameter from \(k\) to a \(k\)-scheme
\(T\), by flatness over \(k\).

Write \(A_s\subset B_s\) for the corresponding factors of the two
finite algebras of \(Z,Z'\) over \(s\). The algebra \(A_s\) is local,
and \(B_s\) is a product of \(r_s\) local algebras. For such an
algebra \(F\) let \(F^\times\) in a sequence of sheaves denote the
group scheme with points \((F\otimes_k R)^\times\) over \(R\).
It is the principal open where the determinant of multiplication
is invertible. We use \(\mathbf{Pic}_{X/k}\) for the fppf sheaf
of line bundles modulo pullbacks from the base. Write
\(J_i=\mathbf{Pic}^0_{D_i/k}\).

\begin{proposition}[Gluing along the conductor]\label{ib:curve-units}
There is an exact sequence of fppf sheaves
\[
\begin{aligned}
 1\longrightarrow\mathbf G_m\longrightarrow\mathbf G_m^v
 &\longrightarrow\prod_s B_s^\times/A_s^\times\\
 &\longrightarrow \mathbf{Pic}_{C/k}
 \xrightarrow{\nu^*}\prod_i\mathbf{Pic}_{D_i/k}\longrightarrow0 .
\end{aligned}
\]
The arrow from \(\mathbf G_m^v\) sends a component scalar to the
same scalar on each of its branches, taken modulo the units on \(Z\).
\end{proposition}

\begin{proof}
Use Ferrand's description of projective modules over a fibre
product \cite[Theorem 2.2(iv) and Remark 2.3(b)]{ib:ferrand}
and the line bundle construction of Brion
\cite[Sections 2.1--2.3]{ib:brion-pinch}. A line on \(C_T\)
amounts to lines \(M,N\) on \(D_T,Z_T\) and an isomorphism
\(N|_{Z'_T}\simeq M|_{Z'_T}\). Explicitly take pairs of sections
which agree under the isomorphism. Near a point of \(Z_T\), work
first over the local ring of \(C_T\). The inverse image under the
finite map is semilocal, and the lines become free. The unit
describing the gluing lifts to a unit there since the ideal of
\(Z'_T\) lies in every maximal ideal of this semilocal ring. After
this change of basis the formula for pairs gives the free module
of rank one by the ring equality. These choices extend over a
neighbourhood by finiteness of the maps and local finite presentation
of the lines. Restriction recovers the triple. The same description
by pairs applies to compatible morphisms, proving full faithfulness.

A line on the product of \(T\) with a finite \(k\)-scheme becomes
trivial over a Zariski cover of \(T\). Over the local ring of \(T\)
use semilocality again, then extend the basis over an open set.
Thus a line on \(D_T\) locally admits gluing with \(N=\OO_{Z_T}\).
Conversely, if its relative class is trivial, locally on \(T\) we
can trivialize \(M\) and \(N\). Changing the latter basis divides
out by the \(A_s^\times\), and changing the former divides out by
the global units of \(D_T\). On each \(D_i\) global functions are
\(k\), universally after tensoring with base functions, by flat
base change. The same assertion holds on \(C\). Hence the global
units contribute \(\mathbf G_m^v\), with just the diagonal
\(\mathbf G_m\) acting trivially on the quotient. This calculation
can be made after a covering representing any given sheaf class,
so gives exactness as asserted.
\end{proof}

Compare the last sequence of
\cite[scan 304, folio 303]{ib:montpellier57} and its qualification
about global units \cite[C04]{ib:57-pinch}. In the notation
\(X'=X\amalg_Y S\) of that page, take \(S=\Spec k\), \(X\) a
smooth proper connected curve, and \(Y\) a nonempty finite subscheme.
The extra units are then \(\Gamma(Y,\OO_Y)^\times/\mathbf G_m\)
as a group scheme. This is the pinching construction of the
generalized Jacobian with modulus \(Y\) described in
\cite[Section 8, following Theorem 8.1]{ib:milne-jac}.
For \(X=\mathbf P^1\) and \(Y\) the disjoint union of two
\(k\)-points this gives the quotient
\(\mathbf G_m^2/\mathbf G_m=\mathbf G_m\) of
\cite[I03]{ib:57-pinch}. Brion's Corollary~2.3 assumes integral geometric fibres on the
unpinched side. The component scalars in
Proposition~\ref{ib:curve-units} explain why the same shorter
sequence need not work with a disconnected normalization. The proof
here uses only units and lines. The comparison of relative rational
functions and divisors higher on folio~303 is a further question.

\subsection{Which conditions survive changes of basis?}
\label{ib:curve-linear}

Let \(I_s=\operatorname{rad} A_s\) and \(L_s=\operatorname{rad} B_s\).
These are the nilradicals and \(I_s=A_s\cap L_s\). Taking the
constants in each local factor splits the residue maps. Thus
\begin{equation}\label{ib:curve-quotient}
 B_s^\times/A_s^\times
   \simeq(\mathbf G_m^{r_s}/\mathbf G_m)\times U_s,\qquad
 U_s=(1+L_s)/(1+I_s).
\end{equation}
All these formulas use the algebras and their indicated subspaces
tensored with the test ring. For instance the nilpotent ideal used
over \(R\) is \(L_s\otimes R\), even if \(R\) itself contains
nilpotents. Compare Brion's calculation of relative unit groups
\cite[Lemmas 4.3--4.4]{ib:brion-pinch}.

\begin{lemma}\label{ib:curve-principal}
The group \(U_s\) is smooth, connected, affine and unipotent of
dimension \(\delta_s-r_s+1\).
\end{lemma}

\begin{proof}
Drop \(s\) and use the filtration by powers \(L^a\), \(a\geq1\).
Choose a vector space complement \(P\) of \(I\) in \(L\) respecting
this filtration. To do so extend bases of the graded pieces of \(I\)
to those of \(L\), and lift the extra basis elements in their
respective degrees. Multiplication
\[
 P\times I\longrightarrow 1+L,\qquad (x,y)\longmapsto(1+x)(1+y)
\]
is an isomorphism of schemes. Indeed modulo \(L^2\) it gives the
direct sum decomposition. Given the factors through degree \(a-1\),
the error in degree \(a\) is corrected uniquely by the two projections
of that error in \(L^a/L^{a+1}\). The product terms involving a
correction have higher degree. This finite recursion is polynomial
and works over every base ring. Hence the quotient is represented
by the affine space \(P\), with the translation by \(1+I\) occurring
in the second factor. The images of \(1+L^a\) have consecutive
quotients the vector groups
\[
 L^a/\bigl(L^{a+1}+(I\cap L^a)\bigr).
\]
Finally \(\dim_k B-\dim_k A=\delta_s\), since both rings were
taken modulo the same conductor. Passing to the radicals subtracts
\(r_s-1\) from this difference.
\end{proof}

\begin{theorem}[The affine part of the Jacobian]\label{ib:curve-jacobian}
The Picard sheaf of \(C\) is a smooth separated group scheme
locally of finite type. Its component group is \(\Z^v\), by
multidegree on the normalization. There is an exact sequence
\begin{equation}\label{ib:curve-extension}
 1\longrightarrow
 \Hom(H_1(\Gamma,\Z),\mathbf G_m)\times\prod_s U_s
 \longrightarrow\mathbf{Pic}^0_{C/k}
 \xrightarrow{\nu^*}\prod_i J_i\longrightarrow0 .
\end{equation}
Here the first factor means the torus of characters of the
displayed lattice. The affine kernel has toric rank \(\rho\)
and unipotent dimension \(\sigma\). In particular
\(\dim\mathbf{Pic}^0_{C/k}=g\).
\end{theorem}

\begin{proof}
For the torus part of \eqref{ib:curve-quotient}, assign a scalar
to each edge. Changes of bases on \(D_i\) and at \(s\) act by
the ratio of the two vertex scalars. The cokernel of this
coboundary is the indicated torus. Indeed take signed products
around cycles. On a spanning tree we can make each edge value one
in succession, starting at a root. The remaining values are precisely
the products on the fundamental cycles, and the remaining common
change of scale acts trivially. All of this uses only multiplication
and inversion. No component scalar affects \(U_s\).
Proposition~\ref{ib:curve-units} now gives the claimed kernel on
the entire Picard sheaf.

For each smooth component the Picard scheme is a disjoint union
of translates of the abelian variety \(J_i\), indexed by degree,
with a universal line after choosing a base point
\cite[Theorems 1.1--1.2]{ib:milne-jac},
\cite[Proposition 44.6.6 and Lemma 44.6.7]{picard:Stacks}.
Translation by the line of the base point takes care of all
degrees. On the product of these schemes use the universal lines
on the respective curves. Their restrictions to \(Z'\) are
trivial locally on this product. A trivialization supplies a
local lift to the Picard sheaf of \(C\) by gluing to the trivial
line on \(Z\). Relative to such a lift the sheaf is the product
of the base open with the kernel. The local products glue by
translations, exhibiting \(\nu^*\) as an affine smooth surjection
with geometrically connected fibres. This proves representability,
smoothness and separatedness. The inverse image of each multidegree
component is connected, since a separation in the source would
give one in the base by openness and connectedness of the fibres.

The kernel is affine and connected, and the quotient in
\eqref{ib:curve-extension} is abelian. To see directly that this
is the full connected smooth affine part, the image of any smooth
connected affine subgroup in the abelian variety is again affine
by the quotient theorem for affine groups
\cite[Proposition 5.29 and Theorem 5.39]{ib:milne-groups}. Being also proper and connected
and reduced, this image is trivial. The dimension is now
\(\rho+\sigma+\sum_i g_i\) by the lemma and the graph calculation.
Apply \eqref{ib:curve-genus}.
\end{proof}

The same two contributions appear in the tangent sequence. The
kernel of reduction on units over \(k[\epsilon]/(\epsilon^2)\)
is \(1+\epsilon\OO_C\simeq\OO_C\). The reduction on global units
is split, so the kernel on Picard groups is \(H^1(C,\OO_C)\).
Here one can use actual lines since \(C\) has a \(k\)-point and
its global functions are universally the base functions. Trivializing
at the point removes scalar automorphisms, and descent of such
rigidified lines is effective. In the normalization sequence the
kernel on \(H^1\) is
\[
 \coker\left(k^v\longrightarrow\bigoplus_s B_s/A_s\right).
\]
It is the direct sum of \(H^1(\Gamma,k)\) and the vector spaces
\(L_s/I_s\). In contrast to this linear calculation, the group law
on \(U_s\) involves multiplication in \(B_s\).

\begin{example}[Principal units of higher exponent]\label{ib:curve-witt}
In characteristic \(p>0\) pinch the divisor \((p+1)[0]\) on
\(\mathbf P^1\) to one point. This is the modulus construction
above. The affine coordinate ring near the image of zero is
\(k+t^{p+1}k[t]\), and the quotient ring on the normalization
along the conductor is \(k[t]/(t^{p+1})\). The Jacobian consists
of principal units there. In particular
\[
 [p](1+t)=(1+t)^p=1+t^p\ne1 .
\]
Thus even for a rational curve the unipotent part need not be
a vector group. This illustrates the qualification in
\cite[C04]{ib:57-curves}. Compare the different subalgebra and
period calculation in \cite[Remark 4.19]{ib:brion-pinch}.
\end{example}

\begin{example}[A gluing torsor on an elliptic curve]\label{ib:curve-elliptic}
Identify two distinct points \(p,q\) of an elliptic curve \(D\)
with origin \(o\). The kernel in \eqref{ib:curve-extension}
is \(\mathbf G_m\). Use \(M_p\to M_q\) as gluing direction.
The two identifications from a common one-dimensional space
give this isomorphism on dividing by the scalar of the common
space. Over a family \(M\) the choices therefore form the
complement of zero in \(M_q\otimes M_p^{-1}\).
Pull back along \(D\to J_D,\ x\mapsto\OO_D(x-o)\). On \(D\times D\)
use
\(\OO(\Delta-\{o\}\times D-D\times\{o\})\), the normalized
diagonal line of \cite[Section 2]{ib:milne-jac}. Restricting
to \(\{q\}\times D\) and \(\{p\}\times D\) gives the ratio
\(\OO_D(q-p)\), up to a constant line. It is nontrivial, since
a rational function with one simple pole would give a degree-one
map to \(\mathbf P^1\). Consequently the extension has no section
even as a torsor. Reversing the direction dualizes the line.
Neither the graph nor the dimension of the kernel records this
dependence on the two points. This gives an example of the
distinction raised in \cite[C07]{ib:57-curves}.
\end{example}

\subsection{When is the Jacobian proper?}
\label{ib:curve-properness}

\begin{corollary}[Multicross singularities and trees]\label{ib:curve-tree}
The following are equivalent.
\begin{enumerate}
\item The Jacobian \(\mathbf{Pic}^0_{C/k}\) is semiabelian.
\item At each singular point \(\delta_s=r_s-1\).
\item The curve is seminormal. At each singular point its completed
local ring is
\[
  k[[x_1,\ldots,x_{r_s}]]/(x_i x_j\mid i\ne j).
\]
\end{enumerate}
The Jacobian is an abelian variety precisely when these conditions
hold and \(\Gamma\) is a tree.
\end{corollary}

\begin{proof}
A semiabelian variety is an extension of an abelian variety by a
torus. Its smooth connected affine subgroups lie in the torus by
the quotient argument of Theorem~\ref{ib:curve-jacobian}. A smooth
connected unipotent subgroup of a torus is trivial, as there are
no nontrivial characters of \(\mathbf G_a\), and here we have a
filtration by vector groups. Thus semiabelianity means that all
\(U_s\) vanish. This gives the second condition. For properness
the whole affine kernel must vanish, since an affine proper group
of finite type is finite, and the kernel is smooth connected.
The torus vanishes precisely when the connected graph has no cycles.

At \(s\) take the intermediate subalgebra in the semilocal
normalization consisting of the functions with a single common
residue at the points over \(s\). Its quotient in the normalization,
as a vector space, has dimension \(r_s-1\), by the Chinese
remainder theorem. Its spectrum maps bijectively to the local curve
and induces isomorphisms on residue fields. Indeed the points
above \(s\) have become one rational point, and the extension
changes nothing away from \(s\). Conversely, every intermediate
algebra with this property has common residue there. This gives
the seminormalization, so the local ring is seminormal just when
\(\delta_s=r_s-1\). On completing, the common-residue algebra
consists of tuples of power series with the same constant. Map
\(x_i\) to a uniformizer on branch \(i\) and to zero elsewhere to
obtain the displayed presentation. Conversely that presentation
has precisely the indicated normalization and colength, which
is unchanged by completion. Compare the multicross criterion of
\cite[Lemmas 53.16.1 and 53.16.3]{picard:Stacks}.
\end{proof}

Passing from \(C\) to its seminormalization replaces \(A_s\)
in the conductor square by \(k+L_s\subset B_s\), using the
diagonal copy of \(k\). The same gluing calculation with this
intermediate algebra leaves the branch scalars unchanged and
kills \(U_s\). In particular the kernel of pullback on Jacobians
is exactly \(\prod_s U_s\), including its scheme structure. For the
general relation with the seminormalization of a reduced proper
scheme over a perfect field see Geisser
\cite[Theorem 3]{ib:geisser-affine} with his corrigendum
\cite[Theorem 3(a)]{ib:geisser-erratum}. In the general theorem
there are inclusions with finite unipotent quotients. The explicit
calculation on curves gives the equality here.

The quotient argument on folio~150 can also be made directly.
Let \(C'\) be a connected reduced union of components and \(C''\)
the reduced union of the remaining components. If \(C''\) is
nonempty, the intersection is a finite scheme. The equality
\(\OO_C=\OO_{C'}\times_{\OO_{C'\cap C''}}\OO_{C''}\), with
direct images understood, follows from the zero intersection
of the two defining ideals. Glue a given line on \(C'\) to the
trivial line on \(C''\) along this intersection, locally on the
parameter as in Proposition~\ref{ib:curve-units}. Multidegrees
zero stay zero. Thus restriction to \(C'\) is surjective also
on the identity components. If the Jacobian of \(C\) is proper
then so is that of \(C'\). For a single component the criterion
forces smoothness, since two branches on the same component give
parallel edges and one seminormal branch gives a regular point.
For two meeting components the same criterion rules out two
distinct points of intersection.

\begin{example}[Three lines]\label{ib:curve-lines}
Compare the tests in \cite[C02--C03]{ib:57-curves}. In the table
each row uses projective rational components, with only the
indicated singularities. The coordinate axes have their projective
closures in \(\mathbf P^3\). The triangle has three distinct nodes.
\[
\begin{array}{lccccc}
 \toprule
 C & v & \sum_s r_s & \sum_s\delta_s &\rho & \sigma\\
 \midrule
 \text{Nodal cubic} &1&2&1&1&0\\
 \text{Cuspidal cubic} &1&1&1&0&1\\
 \text{Three coordinate axes} &3&3&2&0&0\\
 \text{Three concurrent plane lines} &3&3&3&0&1\\
 \text{Triangle of lines} &3&6&3&1&0\\
 \bottomrule
\end{array}
\]
At a cusp \(k[[t^2,t^3]]\subset k[[t]]\) lacks the linear term.
At a node the sole condition is equality of two values. Likewise
on three axes there are two conditions on values. On the three
plane lines \(y=0,\ x=0,\ x=y\), with parameters \(x,y,x\)
respectively, there is a further condition. For \(a x+b y\) the
three coefficients are \(a,b,a+b\). Every triple in degree
\(m\geq2\) is possible, since the restrictions of
\(x^m,y^m,x^{m-1}y\) span all three coordinates. Summing these
homogeneous terms gives the assertion for power series in every
characteristic. The defect contributes a copy of \(\mathbf G_a\).
Thus absence of cycles alone does not ensure properness. In the
triangle the components are smooth, each pair meets only once, and
the local gluings simply identify values. Yet the Jacobian is
\(\mathbf G_m\). The absence of cycles found before the converse
on folio~150 is needed in that converse.
\end{example}

\paragraph{Reading the changes of notation.}
On scan~147 the inserted length for \(\mu_\alpha\) corresponds to
our \(\delta_s\). The further expression \(1+\delta_\alpha\)
uses a different \(\delta\). It would measure the excess over one
in a two-branch calculation. The passage with cancellations there
associates \(\mu'_\alpha\) with the branch count. On scan~149
the subtraction of one is explicit. With that convention the three
terms \(\mu_\alpha,\mu'_\alpha,\mu''_\alpha\) become respectively
\(\delta_s,r_s-1,\delta_s-r_s+1\). The lower bound two beside
\(\mu_\alpha=\mu'_\alpha\) would exclude a node, where both are
one. It is the number of branches of a singular multicross that
is at least two.

On scan~155 the first criterion pairs a zero with ordinary double
points and \(b_1=0\). At an ordinary node the vanishing invariant
is the excess \(\delta_s-r_s+1\), while the normalization length is
one. The second criterion on that sheet, equality of the two
multiplicities, agrees with the convention of scan~149. In the
later sum of incidences on scan~155 it is the full number \(r_s\)
that is needed. These are mathematical interpretations of the
successive formulas. They do not assign a single meaning to all
the occurrences of the letter.

\subsection{The cycles seen by finite covers}
\label{ib:curve-covers}

On folio~148 Grothendieck also reads the rank \(h_1\) from a
cohomology kernel and suggests a cokernel of fundamental groups.
There are two different operations here. For the latter one must
allow unrelated images of the component groups.

\begin{proposition}\label{ib:curve-pi}
Choose a geometric base point on \(C\) and paths to the images of
base points on the \(D_i\). The quotient of
\(\pi_1^{\mathrm{\acute et}}(C)\) by the closed normal subgroup
generated by the images of all the \(\pi_1^{\mathrm{\acute et}}(D_i)\)
is free profinite of rank \(\rho\). For any finite abelian group
\(\Lambda\) of constant coefficients there is an exact sequence
\[
 0\longrightarrow H^1(\Gamma,\Lambda)
 \longrightarrow H^1_{\mathrm{\acute et}}(C,\Lambda)
 \longrightarrow\bigoplus_i H^1_{\mathrm{\acute et}}(D_i,\Lambda)
 \longrightarrow0 .
\]
\end{proposition}

\begin{proof}
A finite \'{e}tale cover of \(C\) is obtained from finite \'{e}tale
covers of \(D\) and \(Z\) and a matching isomorphism over \(Z'\).
See \cite[Lemma 58.18.1]{picard:Stacks}. In the conductor square
one can apply the same projective module gluing as for lines to
the finite locally free algebras. Tensor products correspond
under gluing, as is checked by restriction to the two sides.
Thus the multiplications, units and algebra identities descend.
The resulting finite locally free algebra is \'{e}tale, since
it has \'{e}tale geometric fibres, which may all be checked over
the surjective normalization.

Over each local Artin factor of \(Z,Z'\) a cover is a finite set
of sheets, since the residue field is algebraically closed and
idempotents lift uniquely. Consider the covers trivial on all the
\(D_i\). They give one finite set for each vertex and a bijection
for each edge. Identify the sets along a spanning tree. The
remaining \(\rho\) bijections are arbitrary permutations of one
set, with morphisms the maps intertwining them. This is the
category of finite sets with continuous action of the free
profinite group on \(\rho\) generators, with the usual fibre
functor. The covers selected are exactly those on which the
indicated closed normal subgroup acts trivially. Changing a path
conjugates the corresponding image and preserves its normal
closure. In particular no homomorphism from a direct product
requiring distinct images to commute was used.

For cohomology, apply the gluing to \(\Lambda\)-torsors. Each
torsor on each \(D_i\) has trivial restriction to the local
factors of \(Z'\), so match it to trivial torsors on \(Z\).
Equivariance and the torsor identity can be checked on the two
pieces. In the kernel, choices of trivializations leave an edge
translation for each branch, modulo changes by translations at
the vertices. This is exactly \(H^1(\Gamma,\Lambda)\) and the
identification respects addition of torsors.
\end{proof}

Taking the inverse limit for \(\Lambda=\Z/\ell^a\) and then
tensoring with \(\Q_\ell\) gives the kernel of rank \(\rho\)
for \(\ell\)-adic cohomology when \(\ell\) differs from the
characteristic. The graph terms have surjective transition maps,
so exactness on the right persists in the limit. The degree-zero
terms on the connected curves also have surjective transition
maps.

\begin{corollary}[Prime-to-characteristic torsion]\label{ib:curve-l}
For a prime \(\ell\) invertible in \(k\) we have
\[
 \dim_{\F_\ell}\Pic(C)[\ell]=2\sum_i g_i+\rho
   =g+\sum_i g_i-\sigma .
\]
Thus equality with \(g+\sum_i g_i\) characterizes seminormality.
\end{corollary}

\begin{proof}
Trivialize \(\mu_\ell\) over \(k\) by choosing a primitive root.
Kummer identifies the \(\F_\ell\)-cohomology in degree one with
line bundle torsion, since the global units \(k^\times\) are
\(\ell\)-divisible. Each \(J_i\) contributes \(2g_i\)
by the torsion theorem for abelian varieties
\cite[Lemma 53.17.1 and Proposition 53.17.3]{picard:Stacks}.
Now apply Proposition~\ref{ib:curve-pi} and
\eqref{ib:curve-genus}. Equivalently, on the affine kernel of
\eqref{ib:curve-extension} multiplication by \(\ell\) is invertible
on the successive vector quotients and surjective on the torus,
with kernel \(\mu_\ell^\rho\) there. Thus lifts of torsion points
can be adjusted to be torsion. Multidegree has no torsion.
\end{proof}

This comparison describes a fixed geometric fibre. In a family the
local smoothing equations \(xy=t\) and \(xy=t^m\) over \(k[[t]]\),
\(m>1\), have identical special fibres. The thickness \(m\)
cannot be read from the graph of that fibre. Nor does an abelian
cohomology kernel determine the extensions needed for sections of
a metabelian fundamental group. See the distinction made in
\cite[C06]{ib:57-curves} and \cite[N61]{ib:58-reading}.

\section{The count of parameters at the nodes}\label{ib:curve-stratum}

The sums and sketches on folios~152 and~154
\cite[scans 153 and 155]{ib:montpellier57} give a second use for
the graph. The count involves the stabilizers, as in
\cite[Markings, degree one and the Abel map]{ib:booki}.
Suppose first that all singularities are nodes. Let
\(e\) be their number and \(\nu_i\) the number of marked branches
on \(D_i\), counting both preimages of a self-node. Assume
\[
  2g_i-2+\nu_i>0\quad\text{for every }i .
\]
This is the stability condition for an unmarked nodal curve.
The degree of the dualizing sheaf on \(D_i\) after pullback
is \(2g_i-2+\nu_i\), since a differential on the normalization
may have simple poles over the nodes with opposite residues
on the two branches \cite[Section 1]{ib:dm69}. Equivalently a
rational component needs at least three marked branches and
an elliptic component at least one.

\begin{proposition}[Keeping the nodes]\label{ib:curve-moduli}
In the stack of stable curves of genus \(g\) over \(k\) the
stratum with this fixed dual graph, including the component
genera, has dimension
\[
 \sum_i(3g_i-3+\nu_i)=3g-3-e.
\]
At a curve with labelled branches the equations for keeping
the \(e\) nodes are independent smoothing parameters in a
versal deformation.
\end{proposition}

\begin{proof}
Use Deligne and Mumford's calculation of the local deformation
map \cite[Lemma 1.3, Proposition 1.5 and pp.~81--82]{ib:dm69}.
Here is the calculation of both terms. At a node with completed
ring \(R=k[[x,y]]/(xy)\) the completed differential module has
the resolution
\[
 0\longrightarrow R\xrightarrow{(y,x)}
 R\,dx\oplus R\,dy\longrightarrow\widehat\Omega\longrightarrow0 .
\]
The first map is injective because the two annihilators have
zero intersection. Dualizing gives a local \(\Ext^1\) equal to
\(R/(x,y)=k\), represented by the constant perturbation of \(xy\).
The tangent sheaf is the direct image from the normalization of
the sheaves \(T_{D_i}(-P_i)\), where \(P_i\) sums the marked
branches on \(D_i\). Indeed the equation \(y\,d(x)+x\,d(y)=0\)
for a derivation requires \(d(x)\in(x)\) and \(d(y)\in(y)\),
with no further condition. This description off the nodes is
the usual tangent sheaf.

Consequently the local-to-global sequence is
\[
 0\longrightarrow\bigoplus_i H^1(D_i,T_{D_i}(-P_i))
 \longrightarrow\Ext^1_C(\Omega^1_{C/k},\OO_C)
 \longrightarrow\bigoplus_s k\longrightarrow0 .
\]
Here \(H^2\) of the tangent sheaf vanishes on a curve and
\(\Ext^2_C(\Omega^1_{C/k},\OO_C)=0\) as well, since the local
\(\mathcal{E}xt^1\) has finite support and the higher local
groups vanish. The two-term cotangent complex reduces to
\(\Omega^1\) by the injection just checked and smoothness
elsewhere. Thus the middle term describes first order deformations
and the obstruction group vanishes. Locally the versal equation
is \(xy=t_s\). Both deformation bases are formally smooth, and
the surjection on tangent spaces makes the \(t_s\) part of a
system of parameters in the global base. Setting them all to zero
preserves the nodes, including over nilpotent bases. This gives
the fixed-graph locus locally at the curve. For the passage to
the stack see also \cite[Theorem 5.2]{ib:dm69}.

The tangent lines \(T_{D_i}(-P_i)\) have negative degree by
stability, hence have no sections. There are no infinitesimal
automorphisms, and Riemann--Roch gives \(3g_i-3+\nu_i\) for the
dimension of the \(i\)-th summand on the left. Finally
\[
 \sum_i\nu_i=2e,\qquad \rho=e-v+1,\qquad
 \sum_i g_i=g-\rho .
\]
Substitution yields \(3(g-\rho)-3v+2e=3g-3-e\).
\end{proof}

There is a complementary description by marked smooth curves.
Label the graph, including the two half-edges of every edge.
Then the factors are the moduli stacks of the \(D_i\) marked by
their incident half-edges. Given these curves, identify the two
disjoint sections at each edge. Conversely, cutting open the
labelled nodes recovers the marked families. Locally over a base
ring \(A\), the unsmoothed equation gives
\[
 A[[x,y]]/(xy)=A[[x]]\times_A A[[y]] .
\]
For an algebraic construction take the endomorphism algebra of the
ideal of the union of the node sections. Off the nodes it is the
structure sheaf. In the \'etale chart \(B=A[x,y]/(xy)\)
of \cite[Lemma 53.21.1]{picard:Stacks} the ideal is
\((x)\oplus(y)\). Indeed the parameter in \(xy=a\) vanishes
when a section through the relative singular locus is specified.
There are no cross homomorphisms, since \(y\) kills the first
summand and acts injectively on the second, and conversely for
\(x\). The algebra is therefore \(A[x]\times A[y]\).
This computation persists on the \'etale neighbourhood by flat
base change for Hom of finitely presented modules. It shows
commutativity, finiteness and compatibility with arbitrary change
of the parameter scheme, since the local description works over
every \(A\). The relative spectrum separates the branches, and
its inverse images of the node sections are the marked points,
labelled after the indicated choice. Conversely the original
ring is recovered by equating their values. These constructions
are functorial and inverse to one another. This
uses simultaneous separation at the given nodes, without taking
the absolute normalization of a possibly nonreduced total space.

Forgetting the labelling requires the quotient by the finite
automorphism group of the graph. The product and this quotient
are also the first step of the analytic comparison in
\cite[Result A.5]{ib:exit-graph}. The finite quotient does not
change dimension. In particular no division by the order of the
group in the field is involved. The statements there about
mapping classes and meridians require further topology and do
not follow from this dimension calculation.

\paragraph{The term \(\lambda\).}
The first sum on scan~153 has the range \(g_i\geq1\) in the
transcription and there is a separate genus-one sum. Count genus
one just once. The contribution for \(\nu_i\geq1\) is
\(1+(\nu_i-1)=\nu_i\), since the first marking gives an origin.
For genus zero with \(\nu_i\geq3\), fixing three distinct markings
leaves \(\nu_i-3\) parameters. If rational components with exactly
two marked branches are also admitted, each has one isomorphism
class of marked curves and a one-dimensional automorphism group
\(\mathbf G_m\). Its contribution is zero to the count of independent
parameters for isomorphism classes and \(-1\) to the dimension
of the stack. For the former count add one for each such vertex,
as long as these are the only unstable vertices. This gives the
term \(\lambda\) on the sheet. For example subdividing an edge by
a two-pointed rational component increases both \(e\) and
\(\lambda\) by one. It leaves \(3g-3-e+\lambda\) unchanged.

For arbitrary multicross singularities, let \(c_0=v\) and let
\(c_1\) count the singular points. Interpret \(\nu_i\) as the
number of branch markings, even if several lie over the same point.
The count of incidences on scan~155 then reads
\[
 \sum_i\nu_i=\sum_s r_s=v-1+\rho+c_1.
\]
Using \(\sigma=0\) gives the substitution of
\cite[C05]{ib:57-curves},
\[
 3\sum_i g_i-3v+\sum_i\nu_i+\lambda
   =3g-2\rho-2v+c_1+\lambda-1 .
\]
For nodes this is \(3g-3-e+\lambda\). For higher multiplicities
it is a count on the marked normalization. The one-parameter
smoothing calculation was specific to nodes.

Finally, the marginal description of cycles on scan~153 requires
care with the sketches. Identifying two points of an elliptic
curve as in Example~\ref{ib:curve-elliptic} gives a stable vertex
of genus one carrying a loop. A triangle has shortest cycle of
length three in its dual graph, and remains an example with that
girth if the three rational curves are replaced by elliptic
curves to make it stable. Thus neither rationality of the vertices
on every cycle nor existence of a loop is forced. The numerical
equalities \(-6+2-1=-5\) and \(9-5=4\) are legible at the foot of
scan~155, but their association with a particular drawing is
uncertain \cite[reading of scan 155]{ib:57-curves-second}.

\section{Pinching and the survival of a polarization}
\label{ib:pinching}

The same matching problem has a different effect in higher
dimension. Grothendieck takes two punctured planes, then two
projective spaces \cite[scans 298, 300 and 302]{ib:montpellier57}.
First he compares global functions, then line bundles. In both
cases one can write down exactly what survives the identification.
The accompanying pinching diagram on scan~304 suggests doing so
before taking any quotient by a group.

\subsection{An affine neighbourhood for every orbit}
\label{ib:pinch-orbits}

Keep \(k\) algebraically closed. Take two copies \(U_1,U_2\) of
\(U=\mathbf A^2_k\setminus\{0\}\) and put \(Y=\mathbf G_m\).
Embed \(Y\) in the two copies by \(t\mapsto(t,0)\) and
\(t\mapsto(t^{-1},0)\). Both embeddings are closed in the
punctured planes. Let \(X=U_1\amalg_Y U_2\). The interchange
of the planes by the identity in coordinates induces an
involution \(\iota\) on \(X\), acting on \(Y\) by inversion.

\begin{proposition}[The quotient on folio 299]\label{ib:pinch-quotient}
Both \(X\) and its quotient by this involution are separated
schemes of finite type over \(k\). They admit finite surjections
from \(U_1\amalg U_2\) and \(U\), respectively. Neither is
quasi-affine.
\end{proposition}

\begin{proof}
The pushout exists by Ferrand's theorem
\cite[Theorem 5.4]{ib:ferrand}, applied to the two copies of
\(Y\) in the disjoint union and their fold map to \(Y\). It
also follows from the following explicit charts. These supply
the affine neighbourhood check indicated on
\cite[scan 300]{ib:montpellier57}. Compare
\cite[C01--C02]{ib:57-pinch} and
\cite[scans 298 and 300]{ib:57-inversion}.

Given a finite set of points, take all its inverse images in both
copies. Choose a line \(\ell=0\) through the origin, different
from \(y=0\), missing them all. Each point excludes at most
one such direction and \(k\) is infinite. Its complement \(V\)
in the plane is affine, lies in \(U\) and contains the entire
punctured horizontal axis. Thus the two copies of \(V\) fit
together along all of \(Y\). Writing
\(B=k[x,y,1/\ell]\), \(R=k[t,t^{-1}]\), the resulting stable
open has ring
\[
 P=\{(f,g)\in B\times B\mid f(t,0)=g(t^{-1},0)\}.
\]
Both restriction maps to \(R\) are onto, since \(\ell(x,0)\)
is a nonzero multiple of \(x\). The two closed pieces cover
\(\Spec P\), as the kernels of the projections have zero
product. This also shows that the map from the disjoint union
is finite surjective. To intersect with another such chart
we cannot simply invert \((\ell',\ell')\), whose two restrictions
to \(Y\) need not agree. Use instead
\[
 \left(\frac{\ell'}{\ell},\frac{\ell'}{\ell}\right)\in P .
\]
Both restrictions are the same nonzero constant. These principal
open identifications glue the charts and commute with interchange.

On each of these charts the invariant ring is
\[
 P^\iota=\{f\in B\mid f(t,0)=f(t^{-1},0)\}
        = B\times_R k[t+t^{-1}] .
\]
Indeed an invariant Laurent polynomial is a sum of a constant
and multiples of \(t^a+t^{-a}\), \(a>0\). The recurrence
\(s_{a+1}=(t+t^{-1})s_a-s_{a-1}\), \(s_0=2\), \(s_1=t+t^{-1}\),
works also in characteristic two. The invariant principal opens
above give the quotient charts, since invariants commute with
localizing at invariant elements. Equivalently this is the
pinching of \(U\) along the finite map
\[
  Y\longrightarrow\mathbf A^1,\qquad t\longmapsto t+t^{-1}.
\]
A map from \(X\) constant under interchange is a map on \(U\)
whose restriction to \(Y\) is invariant under inversion. On \(Y\)
such a map factors uniquely through this affine line. Indeed the
finite surjection has the orbits as its geometric fibres, so
inverse images of affine opens of the target descend to opens
by closedness, and the factorization there follows from the
invariant rings on principal opens. The pushout property now
gives the quotient property for schemes.

The maps from \(U\) and from \(X\) to the quotient are finite
surjective. On each chart \(B\) is generated as module over
\(P^\iota\) by \(1,x\), since \(R\) is generated by \(1,t\)
over \(k[t+t^{-1}]\) and the restriction kernel lies in
\(P^\iota\). And \(P\) is generated over its invariants by
finitely many elements, since each element satisfies the monic
quadratic from its orbit and \(P\) is a finite type \(k\)-algebra.
For the latter assertion, \(B\times B\) is finite over \(P\),
so apply Artin--Tate. The same lemma gives finite type of
\(P^\iota\). Both schemes are separated. To check the diagonal
is closed, pull it back under the product of the indicated finite
surjections. For \(X\) this gives the diagonals and the two
graphs of the identification on the closed axes. For the
quotient it gives on \(U\times U\) the diagonal together,
set-theoretically, with the graph of inversion on the axis.
These sets are closed and finite surjections are closed quotient
maps. A scheme diagonal over \(k\) is an immersion, so closedness
of its image suffices.

Finally \(\Gamma(U,\OO_U)=k[x,y]\), by intersecting the
localizations at \(x\) and \(y\). For \(X\) the common restriction
lies in \(k[t]\cap k[t^{-1}]=k\). On the quotient every global
function is constant on the image of \(Y\) as well. This prevents
an open immersion into an affine scheme in either case. The lack
of separation on folio~299 concerns functions on the common
axis. There are many nonconstant global functions, for instance
the pair \((y,y)\).
\end{proof}

The same example has \(\Pic(X)\simeq\Z\).
In fact the punctured planes have trivial Picard group by
factoriality and removal of a codimension-two point, and their
units are constants. The gluing parameter on \(Y\) is therefore
\(k[t,t^{-1}]^\times/k^\times\). The quotient has the same
abstract Picard group, since in its pinching both \(U\) and
\(\mathbf A^1\) have trivial Picard group and constant units.
The calculation concerns ordinary line bundles on these
nonproper schemes.

\subsection{Matching hyperplane classes}
\label{ib:pinch-ample}

Let \(Y\) now be a nonempty proper \(k\)-scheme embedded by closed
immersions into projective spaces \(P_1,P_2\) of positive dimension.
Set \(L_i=\OO_{P_i}(1)|_Y\) and \(X=P_1\amalg_Y P_2\).
Ferrand attributes the examples of \cite[Section 6]{ib:ferrand}
to Jean-Pierre Serre. His Section~6.3 gives the precise
projectivity test for this construction. For the additional
triviality assertion on \cite[scan 302, folio 301]{ib:montpellier57}
we keep the left end of the sequence, as in
\cite[C03]{ib:57-pinch}.

\begin{proposition}[Gluing projective spaces]\label{ib:pinch-polarization}
The scheme \(X\) is proper. There is an exact sequence
\[
 1\longrightarrow\Gamma(Y,\OO_Y)^\times/k^\times
 \longrightarrow\Pic(X)\longrightarrow\Z^2
 \xrightarrow{\ (a,b)\mapsto L_1^a\otimes L_2^{-b}\ }\Pic(Y).
\]
It is projective exactly when the last kernel contains a pair
of strictly positive integers.
\end{proposition}

\begin{proof}
Apply Ferrand's theorem to \(Y\amalg Y\to Y\) once more.
Finite subsets of a projective scheme over \(k\) lie in affine
opens by avoiding them with a hyperplane. The finite surjection
\(P_1\amalg P_2\to X\) gives universal closedness. Separatedness
and finite type follow as above, using the two closed embeddings
and finite descent of finite type over a field. To glue two lines
requires equality of their classes on \(Y\). If the two lines
are trivial, a gluing is a unit on \(Y\) modulo the ratio of
two scalars. This proves exactness. An ample line restricts to
positive powers on the closed pieces. Conversely any matching
positive powers give a line on \(X\) ample after the finite
surjective pullback. Hence it is ample by
\cite[III, Proposition 2.6.2]{ib:ega31}, applied to the proper
scheme over the field.
\end{proof}

If \(Y\) is reduced and connected, its global functions are \(k\).
Independent classes \(L_1,L_2\) then give \(\Pic(X)=0\).
For Grothendieck's proposed plane models take an elliptic curve
over \(\C\) and two degree-three lines whose ratio has infinite
order \cite[Section on a polarization on a pinched variety]{ib:booki}.
Such a ratio exists since the elliptic curve has uncountably many
complex points and only finitely many of each torsion order.
Degree three separates all subschemes of length two by
Riemann--Roch and duality, and the complete systems give embeddings
in \(\mathbf P^2\). Matching powers would first force equal
exponents by degree, then force both to be zero by the choice of
ratio. Thus \(X\) is proper with projective normalization and no
nontrivial line bundle. Over the algebraic closure of a finite
field this choice of ratio is impossible, since each point is
defined over a finite extension and belongs to a finite group.
The further quotient mentioned at the end of folio~301 has no
specified construction there.

\begin{proposition}[Conductors finite over the base]\label{ib:pinch-finite}
Let \(q\colon X'\to X\) be finite, surjective and schematically
dominant between proper schemes over \(S\). Suppose the conductor
subschemes \(Z\subset X\) and \(Z'=q^{-1}Z\subset X'\) are
finite over \(S\). If \(X'\) is projective locally over \(S\),
so is \(X\). If moreover \(X/S\) is flat of finite presentation
with geometrically integral fibres, its fppf Picard sheaf is
represented by a scheme.
\end{proposition}

\begin{proof}
We give the argument of \cite[Part E, finite-conductor pinching]{ib:picard-study},
which uses the ample line construction of
\cite[Proposition 2.4(i)]{ib:brion-pinch}. Work over an affine
neighbourhood of a point of \(S\), with a relatively ample line
\(M\) on \(X'\). The conductor square is a fibre product of
rings on affines because \(\OO_X\subset q_*\OO_{X'}\) and the
conductor is a common ideal. After shrinking the neighbourhood
the restriction of \(M\) to \(Z'\) is trivial. Indeed over the
local base it is free on a finite semilocal algebra and a
trivialization spreads out by finite presentation of the line.
Glue to the trivial line on \(Z\) to obtain \(L\) on \(X\).

For every \(s\) the finite surjection on fibres gives ampleness
of \(L_s\) by \cite[III, Proposition 2.6.2]{ib:ega31}. This use
of the noetherian result is over a field. The passage back to a
neighbourhood holds for an arbitrary base by
\cite[Lemma 37.50.3]{picard:Stacks}, since \(X/S\) is proper.
Properness and relative ampleness give projectivity locally on
the base.

For the last assertion work locally with a projective embedding.
Over a noetherian base this is Grothendieck's Picard theorem
\cite[Theorem 3.1]{ib:fga232}, also proved in
\cite[Section 4, Main Theorem]{ib:kleiman}. A scheme representing
the \'{e}tale sheaf there represents its fppf sheafification as
well by descent. To see the reduction for a general affine base,
descend the finitely presented closed embedding and flatness to
a finitely generated \(\Z\)-subalgebra of the base ring
\cite[IV, 8.8.2, 8.10.5(iv) and 11.2.6(ii)]{ib:egaiv3}.
The geometrically integral fibre locus downstairs is open by
\cite[IV, 12.2.4(viii)]{ib:egaiv3} and contains the image of
the original base, since geometric integrality can be tested
after extending the residue field. Restrict to this open.
Formation of the relative fppf Picard sheaf commutes with base
change by its definition on test schemes. Pull back the
representing scheme and glue the local representations by
uniqueness.
\end{proof}

In the two plane models the common elliptic curve is
positive-dimensional over the base. This explains how the
obstruction can occur despite Proposition~\ref{ib:pinch-finite}.
The proposition presupposes a suitable finite map over the
given base. Normalizing the geometric fibres separately supplies
no such map.

\subsection{Rational functions and divisors in the pinching}
\label{ib:pinch-divisor}

The three vertical arrows on
\cite[scan 304]{ib:montpellier57} involve units, rational functions
and Cartier divisors. We can recover all three in the absolute
curve case. Take a smooth connected projective curve \(D\), a
nonempty finite subscheme \(Y\) and
\(q\colon D\to C=D\amalg_Y\Spec k\), with image point \(s\)
of \(Y\). The construction exists by
\cite[Theorem 5.4]{ib:ferrand}. The curve \(C\) is integral by
\cite[Proposition 5.6(2)]{ib:ferrand}. Denote by \(\mathscr K^\times\)
the sheaf of nonzero rational functions and by \(\mathscr D\)
the quotient by regular units on the Zariski site. The latter is
the sheaf of Cartier divisors.

Here \(\OO_C^\times\to q_*\OO_D^\times\) is injective with
cokernel the skyscraper at \(s\) of
\(\Gamma(Y,\OO_Y)^\times/k^\times\). Indeed in the semilocal
ring over \(s\) units lift from the finite quotient defining
\(Y\), and a unit descends precisely when its residue on \(Y\)
is a scalar. The rational function sheaves agree under direct
image because both curves are integral and have the same generic
point and function field. Finally \(R^1q_*\OO_D^\times=0\) on
this site. A line near the inverse image of a point can be
trivialized on its semilocal ring and then on a neighbourhood
of that fibre, which contains the inverse image of a neighbourhood
since \(q\) is closed. Comparing the quotients now gives
\[
 0\longrightarrow
 i_{s*}\bigl(\Gamma(Y,\OO_Y)^\times/k^\times\bigr)
 \longrightarrow\mathscr D_C
 \longrightarrow q_*\mathscr D_D\longrightarrow0 ,
\]
where \(i_s\) denotes the inclusion. Taking sections preserves
surjectivity since a skyscraper is flasque. Dividing by the common
principal divisors gives the Picard sequence again, because a
rational function with zero divisor on \(D\) is a constant.

The relative diagram on that page assumes flatness and
quasi-projectivity for the original scheme and finiteness and
flatness for the subscheme. These alone allow the subscheme to
contain entire components. For instance over \(k\) take two
disjoint reduced points and pinch their union to one point.
The map on rational units is then the diagonal, with no
surjectivity for a field with more than two elements. There is
no common dense complement in this example. The comparison of
rational functions requires its own density hypotheses. The
calculation with invertible modules uses a surjection of rings
in the fibre product and is independent of such a comparison.

\subsection{A bounded linear system}
\label{ib:bounded-system}

After the heading about noncomplete varieties and Chevalley,
Grothendieck considers a morphism \(X\times Y\to Y\) of integral
varieties and a divisor \(D\) on \(Y\)
\cite[scans 305--306]{ib:montpellier57}. The translates are
assumed linearly equivalent to \(D\). The proposed linear
system \(P\) should contain \(D\) and carry a morphism
\(X\times P\to P\). The notation for translation leaves the
operation unspecified \cite[C05]{ib:57-pinch}. We separate two
interpretations. Take \(D\) effective Cartier, represented by
a nonzero section \(u\) of \(L=\OO_Y(D)\).

\begin{example}[Unbounded iterated pullback]\label{ib:pinch-iterate}
Let \(Y=\mathbf A^1\), \(D=[0]\), and use pullback by \(t\mapsto t^2\),
as in \cite[Section on a polarization on a pinched variety]{ib:booki}.
Already a one-point parameter scheme suffices. The pullback \(2D\)
is linearly equivalent to \(D\), since \(D\) is principal. A
system containing \(D\) and stable under pullback would contain
\(2^aD\) for all \(a\geq0\). A finite-dimensional space of
polynomials has bounded degree, whereas the sections defining
these divisors are scalar multiples of \(t^{2^a}\). This
interpretation of the hypothesis on individual translates thus
does not suffice for stability.
\end{example}

\begin{proposition}[A linearized action]\label{ib:pinch-action}
Suppose instead that an affine algebraic group \(G\) acts on \(Y\)
and \(L\) has a \(G\)-linearization. There is a finite-dimensional
\(G\)-stable subspace \(W\subset H^0(Y,L)\) containing \(u\).
The projective space of lines in \(W\) carries the resulting
action, and the zero divisors of its sections transform by the
given action on \(Y\).
\end{proposition}

\begin{proof}
The linearization transports a section by
\((g\cdot u)(y)=g\,u(g^{-1}y)\). This gives a coaction
\(\eta\colon H^0(Y,L)\to H^0(Y,L)\otimes k[G]\), since formation
of global sections on the quasi-compact separated \(Y\) commutes
with tensoring by a \(k\)-algebra. The cocycle condition and
identity give coassociativity and the counit. Write
\(\eta(u)=\sum u_j\otimes b_j\) with the \(b_j\) linearly
independent. By the counit, \(u\) lies in the span \(W\) of
the \(u_j\). By coassociativity
\[
 \sum_j\eta(u_j)\otimes b_j=\sum_j u_j\otimes\Delta b_j.
\]
Extracting coefficients in the last factor gives
\(\eta(u_j)\in W\otimes k[G]\). This is the finite subcomodule
argument of \cite[Proposition 4.7]{ib:milne-groups}. Projectivizing
the representation gives the asserted morphism. The section
defined by the tautological line in \(W\) is regular on each
geometric fibre, since the nonzero sections on an integral
variety over an algebraically closed field stay nonzero in the
corresponding linear system after field extension. It therefore
cuts out a relative effective divisor by the fibre criterion of
\cite[Section 3]{ib:kleiman}. Transport of the section transports
its zero scheme.
\end{proof}

If \(Y\) has nonconstant units, different points in the projective
space may give the same divisor. Globally, regular sections with
a given zero divisor differ by a unit. Thus a system of sections
modulo scalars and a space of distinct divisors require separate
interpretations in this setting. The linearization used in the
proposition is an additional hypothesis. The heading on scan~305
supplies no action law or linearization, and the remark on
irregularity on scan~306 does not specify which invariant of a
noncomplete variety is intended.

\section{The degree-one torsor and compact supports}
\label{ib:marked}

Take a degree-one line on a curve and choose a basis of its
fibre at each of two points. Even on a family of projective
lines the ratio of these bases can present a global obstruction.
On \cite[scans 141--142 and 144--145, folios 140--141 and
143--144]{ib:montpellier57} Grothendieck approaches this problem
from two sides. He takes a differential in the spectral sequence
of the punctured curve, then asks whether he has calculated the
Kummer boundary of the degree-one torsor of a singular proper
curve. The margin on folio~143 reserves the verification
\cite{ib:margin57}, \cite[scans 142 and 144]{ib:57-curves-second}.
The reading in \cite[Section 2.3]{ib:claude57} gives the
two-term complex of the pinched curve and obtains the comparison
up to sign. We use the relative units on the smooth curve to
fix the sign, following also the suggestion in
\cite[P05--P08]{ib:57-curves} to lift differences of local lines.
For the two formulations compare
\cite[Markings, degree one and the Abel map]{ib:booki},
\cite[Part K, no.~184]{ib:picard-study} and
\cite[items 640--641 of the Picard study]{ib:second-picard}.

Let \(f\colon X\to S\) be a smooth projective family of
geometrically connected curves. Let \(i\colon Y\hookrightarrow X\)
be a closed subscheme \'{e}tale over \(S\), write \(h=fi\),
and put \(j\colon U=X-Y\hookrightarrow X\). The morphism \(h\)
is finite \'{e}tale since it is proper and quasi-finite. First
assume it is surjective. Thus every geometric fibre loses at
least one point. This condition occurs explicitly at the
sequence of units on folio~144. It also accounts for the missing
bottom row on folio~141 \cite[FW06]{ib:57-curves}. We give the
change for empty markings at the end of the calculation.

With nonempty markings the same argument applies to a smooth
proper family. In fact \(Y\) is then a relative effective Cartier
divisor, as is seen \'{e}tale locally where it is a disjoint
union of sections of a smooth curve. The line \(\OO_X(Y)\) has
positive degree on every geometric fibre and is relatively ample
by \cite[Lemma 37.50.3]{picard:Stacks}. Thus one has projectivity
locally over the base.

\subsection{Which lines are being parametrized?}

Write \(\mathscr P\) for the sheaf of isomorphism classes of
pairs \((M,b)\), where \(M\) is a line bundle on \(X\) and
\(b\colon\OO_Y\xrightarrow{\sim}i^*M\) a frame, with the same
description after any base change. We use tensor product and
write it additively. Degree means degree on \(X\).
Set
\[
 J=\Pic^0_{X/S},\qquad T=(\Res_{Y/S}\mathbf G_m)/\mathbf G_m,
 \qquad E=\mathscr P^0,\qquad P=\mathscr P^1.
\]
The superscripts refer to the open and closed degree components.
A unit acts on a frame by multiplication.

\begin{proposition}[The marked Picard scheme]\label{ib:marked-scheme}
The pushout \(Z=X\amalg_Y S\) is a flat proper family of
geometrically integral curves, locally projective over \(S\).
There are natural identifications
\[
 \Pic_{Z/S}=\mathscr P,\qquad \Pic^0_{Z/S}=E,\qquad
 \Pic^1_{Z/S}=P .
\]
In particular \(E\) is smooth with geometrically connected fibres,
and the two sequences of \'{e}tale sheaves
\[
 0\longrightarrow T\longrightarrow E\longrightarrow J
       \longrightarrow0,\qquad
 0\longrightarrow E\longrightarrow\mathscr P
       \xrightarrow{\deg}\underline{\Z}\longrightarrow0
\]
are exact. The image of \(1\) by the boundary of the second
sequence is the class \(\eta=[P]\) in \(H^1(S,E)\).
\end{proposition}

\begin{proof}
Locally over an affine base use the pinching theorem
\cite[Theorem 5.4]{ib:ferrand} and the construction of
\cite[Sections 2.1--2.4]{ib:brion-pinch}. A finite set in a
projective scheme over an affine base has an affine neighbourhood.
The map \(q\colon X\to Z\) is finite surjective and is an
isomorphism away from the closed section \(s\colon S\to Z\)
under \(Y\). The square is cartesian. In sheaves on \(Z\)
one has
\[
 0\longrightarrow\OO_Z\longrightarrow
 q_*\OO_X\oplus s_*\OO_S\longrightarrow s_*h_*\OO_Y
 \longrightarrow0
\]
with difference of restrictions. The affine ring formula gives
flatness of the kernel over the base and commutes with arbitrary
base change, by flatness of the other terms. It also embeds
\(\OO_Z\) in \(q_*\OO_X\), universally, by faithful flatness of
\(h\). This gives integrality on geometric fibres. Descent of
maps along \(h\) identifies the pushout with the coequalizer of
the two maps \(Y\times_S Y\rightrightarrows X\) on folio~143.

For clarity one may first carry out the construction over a
noetherian base. Properness and local projectivity follow there
from \cite[Section 2.1 and Proposition 2.4]{ib:brion-pinch},
by trivializing an ample line along \(Y\) locally on the base as
in Proposition~\ref{ib:pinch-finite}. For a general affine base
spread out the embedding of \(X\), the finite \'{e}tale marking
and its closed immersion. Use the limit argument in that
proposition and restrict downstairs to the open where \(X\) is
smooth of relative dimension one with geometrically integral
fibres and the marking has positive rank. For smoothness and the
relative dimension one can remove the proper image of the
complement of the desired open in the total space. Pullback
gives the same pinching by the ring formula. In particular it
is of finite presentation. Uniqueness glues the constructions.

Functions on \(X\) come from the base, universally, by
cohomological flatness in degree zero
\cite[III, 7.8.6]{ib:ega32}. The same holds for \(Z\), by the
displayed exact sequence. A line on \(Z\) can be normalized
along \(s\) by tensoring with the pullback of its inverse there.
The resulting rigidified line has no automorphisms. Hence
isomorphism classes with this rigidification satisfy effective
descent and give the relative Picard sheaf. Patching as in
Proposition~\ref{ib:curve-units} gives a line on \(X\), the trivial
line on \(S\), and an identification along \(Y\), exactly the
pair above. A geometric fibre has the same degree before and
after pullback to \(X\), since the correction to Euler
characteristic in the sequence is unchanged on tensoring by
a line.

Forgetting the frame gives a surjection of fppf sheaves
\(\mathscr P\to\Pic_{X/S}\). Indeed one can first represent a
class by a line, then split the finite marking and trivialize
its restrictions locally. For the trivial line the possible
frames differ by units on \(Y\), modulo a common scalar. Thus
the map is a torsor under \(T\), a torus as is seen by splitting
\(Y\) \'{e}tale locally. The Picard schemes exist by
Proposition~\ref{ib:pinch-finite}. For a smooth projective
geometrically connected curve the degree-zero scheme is an
abelian scheme, and the degree components are smooth with
geometrically connected fibres
\cite[8.4, Proposition 2 and Theorems 3--4, and 9.2]{picard:BLR}.
Here the noetherian result again passes to the base by pullback.
In applying Theorems 3 and 4, observe that a line on a smooth
geometrically connected proper curve over an algebraically
closed field has a power of degree zero exactly when it already
has degree zero. Hence the finite-type part \(\Pic^\tau\) in
Theorem~4 is the degree-zero part in this case.
Consequently each inverse image has these smoothness and
connectedness properties as well. The torsor admits \'{e}tale
local sections by smoothness. Over \(U\) the graph of its
inclusion into \(X\) is an effective relative Cartier divisor
disjoint from the marking. Its line has a canonical frame there.
This gives the Abel map \(U\to P\), with the convention
\(x\mapsto\OO(x)\). Since \(U/S\) is smooth and surjective,
degree one exists \'{e}tale locally. This proves exactness.
Finally, with coboundary \(p_j-p_i\) for local lifts \(p_i\)
of \(1\), the boundary is the class of their torsor.
\end{proof}

\subsection{The sign of the differential}

Use the small \'{e}tale sites and put
\[
 G=\ker(\mathbf G_{m,X}\longrightarrow i_*\mathbf G_{m,Y}).
\]
This is the relative unit sheaf of
\cite[Definition 7.10 and Remark 7.11]{ib:mvw}.
At a geometric point of \(Y\) its stalk consists of units of the
strict local ring congruent to \(1\) along the marking. Such
units need not equal \(1\). For \(n\geq1\) invertible on \(S\)
each has a unique \(n\)-th root congruent to \(1\), by Hensel's
lemma, applied also in the quotient ring. Off \(Y\) the ordinary
Kummer sequence applies. Together these give the relative
Kummer sequence of \cite[Lemma 7.13, (7.13.1)]{ib:mvw}
\begin{equation}\label{ib:relative-kummer}
 0\longrightarrow j_!\mu_n\longrightarrow G
       \xrightarrow{n}G\longrightarrow0 .
\end{equation}
The extension by zero enters here on the torsion subgroup.

A \(G\)-torsor is the sheaf of frames of a line extending a
specified frame on \(Y\). Conversely extending the group to
\(\mathbf G_{m,X}\) gives the line and the reduction gives
its specified frame. Locally the frame lifts because units lift
from a quotient of a local ring. Thus \(f_*G=0\) and
\(R^1f_*G=\mathscr P\), by the preceding descent argument.
Multiplication by \(n\) on \(E\) is \'{e}tale surjective, as
one sees first on its abelian quotient and then on the torus.
It follows that
\(\mathscr P[n]=E[n]\) and
\(\mathscr P/n=\underline{\Z/n}\) by degree.

\begin{theorem}[The compact-support transgression]\label{ib:marked-sign}
In the spectral sequence
\[
 H^a(S,R^bf_*j_!\mu_n)\ \Longrightarrow\
 H^{a+b}(X,j_!\mu_n)
\]
the only possibly nonzero rows are \(b=1,2\). Identify their
coefficient sheaves by
\[
 R^1f_*j_!\mu_n\xrightarrow{\sim}E[n],\qquad
 R^2f_*j_!\mu_n\xrightarrow{\sim}\underline{\Z/n}.
\]
Use inclusion in \(G\) for the first map and trace for the
second, so the Kummer class of a degree-one line has trace \(1\).
Take boundaries by lifting and differentiating, and the total
differential \(\delta+(-1)^a d\) with \(\delta\) in the base
direction. If \(\partial_n\) is the Kummer boundary for \(E\),
then
\begin{equation}\label{ib:xi-eta}
 d_2^{0,2}(1)=-\partial_n(\eta)\quad\text{in }H^2(S,E[n]).
\end{equation}
Equivalently the obstruction to lifting the fibre class \(1\)
to \(H^2(X,j_!\mu_n)\) vanishes exactly when \(\eta\) is
divisible by \(n\) in \(H^1(S,E)\).
\end{theorem}

\begin{proof}
The first identification follows from
\eqref{ib:relative-kummer}. The same sequence embeds
\(\mathscr P/n\) in \(R^2f_*j_!\mu_n\). On a geometric fibre,
forgetting the marking is an isomorphism in degree two by the
sequence
\[
 0\to j_!\mu_n\to\mu_{n,X}\to i_*\mu_{n,Y}\to0,
\]
since the finite set of marked points has no higher cohomology.
The ordinary Kummer boundary on the smooth proper fibre identifies
the class of a line with its degree modulo \(n\). Proper base
change therefore shows that the embedding is an isomorphism,
with inverse given by trace
\cite[Theorem 59.91.11 and Lemma 59.69.1]{picard:Stacks}.
The same fibre calculation gives zero in degrees above two.
In degree zero a constant root of unity equal to \(1\) at a
marked point is \(1\) everywhere on the connected fibre.

We now keep track of the comparison of complexes. Resolve
\eqref{ib:relative-kummer} by a short exact sequence of injective
resolutions, split in each degree. After applying \(f_*\) denote
the complexes by \(A,B,C\), in order, and the last map by
\(u\colon B\to C\). Thus \(u\) represents multiplication by
\(n\). The inclusion \(z\mapsto(z,0)\) identifies \(A\) up to
quasi-isomorphism with
\[
 F^r=B^r\oplus C^{r-1},\qquad
 d_F(b,c)=(d_B b,u b-d_Cc).
\]
Indeed the quotient is the contractible complex obtained by
using the identity of \(C\) in place of \(u\).
A cycle \(c\in C^1\) represents a local class in \(\mathscr P\).
Lift it to \(b\in B^1\). Its boundary in \(A^2\) is \(d_B b\).
In \(F\) this gives
\[
 (d_B b,0)-d_F(b,0)=(0,-c).
\]
This is the first place the sign matters.

Replace \(B,C\) by their good truncations through degree one,
using the kernels of the differentials in degree one. The
resulting complex maps to \(F\) by inclusion. This is an
isomorphism on cohomology in degrees one and two by the kernel
and cokernel calculations above, and all other cohomology
sheaves vanish on both sides. Projecting each truncation to
its first cohomology in degree one is a quasi-isomorphism since
\(f_*G=0\). We obtain the model
\[
 \begin{array}{c|ccc}
        r&1&&2\\ \hline
        &\mathscr P&\xrightarrow{\ n\ }&\mathscr P
 \end{array}
\]
for \(Rf_*j_!\mu_n\) as a complex of abelian sheaves. Projection
to \(B\) gives the stated identification in degree one. In degree
two the trace of the class of \(v\) in the \emph{right-hand}
copy is \(-\deg v\bmod n\), by the calculation with \(c\).

To compute the differential, use an exact functorial resolution
on \(S\) whose terms remain exact functors after global sections.
For example embed each sheaf in the product of the direct
images of its stalks at a conservative set of geometric points,
and iterate on cokernels. The terms are acyclic for sections
since inverse image to the family of points is exact, its right
adjoint is exact here, and products of abelian groups are exact.
Write \(C^a(-)\) for these groups of sections. Taking first
cohomology in the complex direction gives the Leray spectral
sequence from \(E_2\) on, with the column convention of
\cite[Section 12.25]{picard:Stacks}. This procedure also permits
all the lifts below without assuming that a chosen cover computes
degree-two cohomology.

Lift \(1\in C^0(\underline{\Z})\) to \(p\in C^0(\mathscr P)\).
Then \(\delta p\in C^1(E)\) represents \(\eta\). Choose
\(q\in C^1(E)\) with \(nq=\delta p\). The cocycle
\(\delta q\in C^2(E[n])\) represents \(\partial_n(\eta)\).
Start the spectral sequence calculation with \(-p\) in
bidegree \((0,2)\) and add \(-q\) in bidegree \((1,1)\).
The two components of its differential are
\[
 \begin{array}{c|c}
 (1,2)&-\delta p+nq=0\\
 (2,1)&-\delta q .
 \end{array}
\]
This proves \eqref{ib:xi-eta}. There are no incoming arrows
to \((0,2)\) and no later outgoing ones. The edge map and
the Kummer sequence of \(E\) give the last assertion.
\end{proof}

One can now check the passage through the singular curve in
\cite[Section 2.3]{ib:claude57} without a separate assumption
on its Brauer group. Write \(v\colon Z\to S\) and
\(j'\colon U\to Z\) for the structure map and open immersion
of Proposition~\ref{ib:marked-scheme}. Since \(q\) is finite
and an isomorphism off \(s(S)\), proper base change on its
geometric fibres gives \(Rq_*j_!\mu_n=j'_!\mu_n\).
In the triangle on \(S\) coming from
\[
 0\longrightarrow j'_!\mu_n\longrightarrow\mu_{n,Z}
   \longrightarrow s_*\mu_{n,S}\longrightarrow0
\]
the map to \(\mu_{n,S}\) splits by pullback from \(S\).
Thus the comparison with \(Rv_*\mu_n\) is an isomorphism on
rows one and two. Under pullback to \(X\) the Kummer class
of a line on \(Z\) has trace its degree modulo \(n\), so
\(\Pic_{Z/S}/n\to R^2v_*\mu_n\) is already surjective.
The section gives \(R^1v_*\mathbf G_m=\Pic_{Z/S}\).
This recovers the same two rows and differential by truncation,
as in the unmarked case below. When using local sections \(p_i\)
we take the difference \(p_j-p_i\) for \(\eta\), in the reverse
order to the differences in \cite[Section 2.3]{ib:claude57}.

Folio~143 displays a plus sign. If one identifies \(R^1\)
with \(E[n]\) by taking the inverse line, keeping the trace
and \(P\) fixed, the displayed plus sign results. The same
happens if the transgression denotes the negative of the
spectral sequence differential. The sheets do not specify
these conventions. The following example makes the distinction
detectable.

\begin{example}[Two disjoint sections of a ruled surface]\label{ib:marked-test}
Put \(S=\mathbf P^1_k\), \(L=\OO_S(1)\), and let
\(X=\mathbf P_S(\OO_S\oplus L)\) parametrize line quotients.
Mark the quotients onto the first and second summands, in that
order. Use the second frame divided by the first to identify
\(T\) with \(\mathbf G_m\). Since \(J=0\), this identifies
\(E\) as well. The restrictions of \(\OO_X(1)\) are
\(\OO_S,L\). Thus \(P\) is the torsor of frames of \(L\),
and \(\eta\) corresponds to \(L\) in \(\Pic(S)=\Z\).
Indeed local frames of \(L\) give local points of \(P\) with
the very same transition multipliers. This is the two-point
case of \cite[P07]{ib:57-curves}, with a varying second fibre.

One can also see the Abel map. Away from the two sections the
quotient is an isomorphism on each summand. Normalizing on
\(\OO_S\) gives a nonzero functional \(\alpha\colon L\to\OO_S\).
Its graph in the projective bundle is cut out by the map from
\(L\) to the universal quotient sending \(v\) to the image of
\((-\alpha(v),v)\). Its two restrictions are \(-\alpha\) and
the identity. Dividing by the first gives the frame
\(-\alpha^{-1}\) of \(L\). Thus \(X\) has sections, whereas
\(U\) has none. For \(n=3\) and \({\rm char}(k)\ne3\),
the Kummer injection
\(\Pic(S)/3\hookrightarrow H^2(S,\mu_3)\)
sends the class of \(L\) to an element of order three.
Its negative is different.
\end{example}

\subsection{Forgetting the marking and taking limits}
\label{ib:marked-limit}

Where \(Y\) is empty take \(E=J\) and \(P=\Pic^1_{X/S}\).
This case occurs on an open and closed part of the base.
The row \(R^0f_*\mu_n=\mu_{n,S}\) must now be included. The
calculation of \(d_2^{0,2}\) still works. Use
\(G=\mathbf G_{m,X}\) and \(\mathscr P=\Pic_{X/S}\).
Indeed \(R^1f_*\mathbf G_m\) is the \'{e}tale Picard sheaf,
as \(X/S\) has sections \'{e}tale locally. After truncation
of \(B,C\) through degree one, projecting to their first
cohomology in degree one discards the complex
\(\mathbf G_{m,S}\xrightarrow{n}\mathbf G_{m,S}\)
in degrees zero and one, up to quasi-isomorphism. Its degree-one
cohomology vanishes. The comparison therefore induces
isomorphisms on rows one and two, which suffice by naturality
for this differential. There can now be an outgoing \(d_3\)
from \((0,2)\). The edge-map criterion in
Theorem~\ref{ib:marked-sign} used nonempty markings.
For arbitrary markings the forgetful map on \(R^1\) is induced
by \(E[n]\to J[n]\), and on \(R^2\) it preserves trace.

Over a field, for a smooth proper curve, compare
Petrov and Skorobogatov
\cite[Proposition 6.1(b), pp.~2538--2539]{ib:ps26}.
They dualize the truncation in degrees zero and one, using
Poincar\'e duality on the curve and the torsor calculation of
their Theorem~5.1. Their displayed map carries the Kummer class
of the degree-one torsor first to
\(H^2(k,H^1(J^\vee_{\bar k},\mu_n))\) and then by the
principal polarization \(\lambda\) to
\(H^2(k,H^1(J_{\bar k},\mu_n))\). The last step back to the
curve is pullback along the Abel map \(a\), translated into
\(J\) after a geometric base change. Translation acts trivially
on the degree-zero Picard variety, so no choice enters the map.
With \(\lambda(z)=t_z^*\OO(\Theta)\otimes\OO(-\Theta)\),
pullback by \(\lambda\) on degree-zero lines is the dual of
\(\lambda\), hence \(\lambda\) itself, whereas
\(a^*\lambda=-1\)
\cite[Section 6, Lemmas 6.8--6.9]{ib:milne-jac},
\cite[p.~138]{ib:cais}. This accounts for the minus sign when
the target is written directly in the Kummer coordinates of
the curve. The proper-curve argument alone loses the torus
of the punctures.

For a prime \(\ell\) invertible on \(S\) consider the exact
sequence of inverse systems of abelian sheaves
\[
 0\longrightarrow (E[\ell^r],\ell)
 \longrightarrow(E,\ell)\xrightarrow{\,\ell^r\,}(E,1)
 \longrightarrow0,\qquad r\geq1.
\]
Write \(H^i_{\rm cont}\) for the right derived groups of
\((F_r)\mapsto\varprojlim_r\Gamma(S,F_r)\).
The cohomology of the constant system \((E,1)\) is ordinary
cohomology. Thus the negative of the boundary of \(\eta\)
gives a specific class
\(\xi(\ell)\in H^2_{\rm cont}(S,\mathbf T_\ell E)\)
with the required projections \(d_2^{0,2}(1)\).
Here \(\mathbf T_\ell E\) denotes the displayed torsion system.
For the analogous boundary for an Albanese torsor over a
perfect field see \cite[Section 2, Proposition 2.2 and
Lemma 2.3]{ib:hs09}. No choice of a tower of rational division
points is needed. By \cite[Proposition 1.6 and (3.1)]{ib:jannsen}
one has an exact sequence
\[
\begin{split}
0\longrightarrow\varprojlim\nolimits^1_r H^1(S,E[\ell^r])
 &\longrightarrow H^2_{\rm cont}(S,\mathbf T_\ell E)\\
 &\longrightarrow\varprojlim_r H^2(S,E[\ell^r])
 \longrightarrow0 .
\end{split}
\]
As observed in \cite[P06]{ib:57-curves}, compatibility of the
finite classes alone would give only the image in the last
group. In particular a section of \(U\) kills the continuous
class itself, since the Abel map trivializes \(P\).

\subsection{The remaining obstruction in the torus}
\label{ib:marked-torus}

Return to the surjective marking. The image of \(\eta\) in
\(H^1(S,J)\) is \([\Pic^1_{X/S}]\), since forgetting the frame
identifies the quotient torsor. If this image vanishes,
\(\eta\) lifts to \(H^1(S,T)\), with ambiguity the image of
\(J(S)\) by the boundary. This is the first qualification in
the last calculation on folio~144. For the second, the unit
sequence gives
\[
\begin{split}
0\to\Gamma(S,\OO_S^\times)\to\Gamma(Y,\OO_Y^\times)
 &\to T(S)\to\Pic(S)\to\Pic(Y)\\
 &\to H^1(S,T)\to H^2(S,\mathbf G_m)
 \to H^2(Y,\mathbf G_m).
\end{split}
\]
Here \(h_*\) is exact since \(h\) splits locally into finitely
many copies of the identity. We have kept the full \'{e}tale
groups in degree two. This boundary of a torus class and the
boundary \(\partial_n(\eta)\) have different coefficient sheaves
and different lifting problems
\cite[P10--P11]{ib:57-curves}.

For instance if the chosen unmarked class is represented by
a line \(M\), its lifts form the torsor of frames of \(M|_Y\)
modulo common scalars. Its class comes from \(\Pic(Y)\), so
its boundary in \(H^2(S,\mathbf G_m)\) is zero even in
Example~\ref{ib:marked-test}. In general a section of \(h\)
splits the diagonal inclusion of units by evaluation and hence
gives
\[
 H^1(S,T)=\Pic(Y)/h^*\Pic(S).
\]
Suppose the marking splits into disjoint sections indexed by
a nonempty finite set \(I\). Each section supplies a degree-one
line on \(X\), so the unmarked torsor is trivial. The remaining
group is \(\Pic(S)^I/\operatorname{diag}\Pic(S)\). With a
single section the torus itself vanishes. For any number of
sections, \(\Pic(S)=0\) forces \(\eta\) and all its boundaries
to vanish.

\begin{example}[Vanishing without a section]\label{ib:marked-empty}
Take \(\mathbf P^1\) over \(\mathbf F_2\) and mark \(0,1,\infty\)
\cite[P09]{ib:57-curves}. All three rational points have been
removed. The preceding calculation gives \(\eta=0\), hence
vanishing at every odd level and for every odd Tate module.
A degree-one line with a frame need not be the image of a
rational point under the Abel map.
\end{example}

\subsection{How the marking detects the third differential}
\label{ib:marked-third}

There is a use for the torus on
\cite[scan~145]{ib:montpellier57} even when the object
of interest is the \emph{proper} curve. Suppose that an
element survives \(d_2\) there. Its compact-support
differential then comes from the torus. A boundary of
that lift computes the next obstruction on the proper
curve. The ambiguity in lifting is just the incoming
differential at the target.

Over a field, Petrov and Skorobogatov
\cite[Proposition~6.5, pp.~2540--2541]{ib:ps26}
compute the third differential when the degree-one
torsor of the proper curve is divisible by \(n\).
Their division torsor gives a splitting on the last
two rows. Composition with the extension coming from
the Picard stack gives the class in degree three.
Here we use the marking to compute on the surviving
subgroup, also when the whole row does not survive.
No division torsor for the proper curve is needed.

Keep \(Y\to S\) finite \'{e}tale and surjective and \(n\)
invertible on \(S\). Write \(d_r\) for the differentials
of the proper curve with coefficients \(\mu_n\), and
\(d_{r,Y}\) for those with \(j_!\mu_n\). We write
\(H^i(-)\) for \(H^i(S,-)\) in this calculation.
Denote by \(\lambda,\rho\) the respective boundaries of
\begin{equation}\label{ib:two-marking-rows}
\begin{split}
 0&\longrightarrow\mu_n\longrightarrow h_*\mu_{n,Y}
             \longrightarrow T[n]\longrightarrow0,\\
 0&\longrightarrow T[n]\longrightarrow E[n]
             \longrightarrow J[n]\longrightarrow0 .
\end{split}
\end{equation}
The first sequence follows by splitting the marking
locally, the second by divisibility of \(T\) by \(n\)
as an \'{e}tale sheaf. Splicing them gives the
exact sequence
\[
 0\longrightarrow\mu_n\longrightarrow h_*\mu_{n,Y}
 \longrightarrow E[n]\longrightarrow J[n]\longrightarrow0
\]
from the cohomology of
\(0\to j_!\mu_n\to\mu_{n,X}\to i_*\mu_{n,Y}\to0\).
Indeed the torsor of lifts of a root of unity on \(Y\)
maps, on extending the group to \(G\), to the torsor
of frames of the trivial line restricting to that
root of unity. This fixes the sign of the middle map.

\Needspace{7\baselineskip}
\begin{proposition}\label{ib:marked-survivor}
Let \(z\in H^a(\underline{\Z/n})\) satisfy
\(d_2^{a,2}(z)=0\), \(a\geq0\). Choose any
\(v\in H^{a+2}(T[n])\) mapping to \(d_{2,Y}^{a,2}(z)\)
in \(H^{a+2}(E[n])\). Such lifts exist, and
\[
 d_3^{a,2}(z)=(-1)^{a+3}\lambda(v)
 \quad\text{in}\quad
 H^{a+3}(\mu_n)/d_2^{a+1,1}H^{a+1}(J[n]).
\]
In fact \(d_2^{a+1,1}=(-1)^{a+3}\lambda\rho\).
In particular, for \(a=0\) the trace values obtained
from \(H^2(X,\mu_n)\) are exactly those \(z\) for which
\(d_{2,Y}^{0,2}(z)\) belongs to the image of
\[
 H^2(Y,\mu_n)\longrightarrow H^2(T[n])
               \longrightarrow H^2(E[n]).
\]
\end{proposition}

\begin{proof}
Naturality and the second sequence of
\eqref{ib:two-marking-rows} give the lifts. To compute
the boundary use a termwise exact sequence of complexes
\(0\to A\to B\to D\to0\) representing the marked,
proper and finite direct images, in this order.
We can take all terms in nonnegative degrees and \(D\)
equal to \(h_*\mu_{n,Y}\) in degree zero. Indeed use
a degreewise split sequence of injective resolutions
before applying \(f_*\), then pull back along the inclusion
of the degree-zero cycles of the third complex. This
inclusion is a quasi-isomorphism since \(h_*\) is exact
and the closed immersion has exact direct image.
Use \(C^p(-)\), \(\delta\) and \(\delta+(-1)^p d\)
as in Theorem~\ref{ib:marked-sign}.

In \(A\) write a representative of \(z\) with its
first correction as \(x+w\), in bidegrees \((a,2)\)
and \((a+1,1)\). Thus \(dx=0\) and
\(\delta x+(-1)^{a+1}dw=0\). The cochain
\(\delta w\) represents the marked differential.
Choose a cocycle for \(v\), lift it to
\(c\in C^{a+2}(D^0)\), and lift \(c\) to
\(b\in C^{a+2}(B^0)\). Then \(db\) takes values
in the cycles of \(A^1\), and its class in the first
cohomology sheaf is the image of the chosen cocycle.
We may arrange
\[
                         \delta w=db .
\]
Indeed, in \(C^{a+2}(E[n])\) the difference is a
horizontal coboundary. Subtract from \(w\) a vertical
cycle lifting its primitive. The difference is now
a vertical boundary, which we absorb by adding to \(b\)
a cochain with values in \(A^0\).
All these lifts use exactness of the cochain functors.

In \(B\) add \((-1)^{a+3}b\) to \(x+w\).
Its vertical term cancels \(\delta w\). The remaining
term \((-1)^{a+3}\delta b\) takes values in the cycles
of \(B^0\), namely \(\mu_n\), and maps to
\((-1)^{a+3}\delta c\) in \(D^0\). This gives the
formula. To compute the incoming differential start
instead with a cocycle for a class in \(H^{a+1}(J[n])\).
Lift it to a cochain in \(E[n]\) and then to a vertical
cycle \(w\) of \(A^1\). Its horizontal differential
represents the image under \(\rho\) in \(T[n]\).
The same calculation with \(x=0\) gives the asserted
incoming differential. Thus changing \(v\) changes the
representative by exactly the stated indeterminacy.

For \(a=0\) there is no further differential from the
trace term. The class on the third page survives if
and only if a lift \(v\) can be chosen in the kernel
of \(\lambda\). This kernel is the image of
\(H^2(h_*\mu_{n,Y})=H^2(Y,\mu_n)\). Conversely a marked
differential in the displayed image already vanishes
on passage to the proper second page. This proves the
trace assertion.
\end{proof}

\subsection{The index and the degree-one torsor}
\label{ib:marked-index}

Over a field \(k\) let \(I(X)\) be the greatest common
divisor of the degrees of the closed points of \(X\).
Let \(P(X)\) be the order of \([\Pic^1_{X/k}]\).
Compare Wittenberg
\cite[Proposition~2.1 and the discussion on p.~4]{ib:wit-alb}
on the period, the generic period obtained by passing
to dense opens, and the index. On a curve one can see
the index already with a single nonempty finite
\'{e}tale marking, however chosen. Indeed,
\[
                 \operatorname{ord}(\eta)=I(X).
\]
By Proposition~\ref{ib:marked-scheme} the order on the
left generates the image of \(\mathscr P(k)\) under
degree. These points are actual framed lines by descent.
Every line admits a frame over the product of fields
defining \(Y\), and every line on the smooth curve is
represented by a divisor, by taking a rational section.
Thus the image consists of exactly the multiples of
\(I(X)\). After forgetting the marking one gets only
\(P(X)\mid I(X)\). A rational point of the Picard
scheme need not be represented by a line.

\begin{example}[A differential that changes pages]\label{ib:real-mark}
Return to the real conic
\(x^2+y^2+z^2=0\) of Section~\ref{ib:frame-lift}.
Here \(J=0\), \(P(X)=1\) and \(I(X)=2\). For any
nonempty marking the group \(H^1(\mathbf R,T)\)
injects into \(\operatorname{Br}(\mathbf R)\) by the
unit sequence, since \(\Pic(Y)=0\). It is killed by
two, also by restriction to \(\CC\) and corestriction.
Therefore \(d_{2,Y}^{0,2}(1)=-\partial_n\eta\)
has order \(\gcd(2,n)\). On the proper curve the
second differential is zero. But \(Y\) is a disjoint
union of spectra of \(\CC\), so \(H^2(Y,\mu_n)=0\).
Proposition~\ref{ib:marked-survivor} shows that the
third differential on \(1\) has order \(\gcd(2,n)\)
and the proper trace image is \(2(\Z/n)\).
For \(n=2\) this gives the real instance of Suslin's
calculation in \cite[Example~6.3, p.~2539]{ib:ps26}.
For general \(n\) compare their Corollary~6.6,
which obtains the differential from the Kummer
boundary of the Brauer obstruction of the degree-one
class.
\end{example}

\begin{example}[Vanishing without even a local point]\label{ib:marked-357}
Over \(\QQ\) take the smooth projective model of
\[
\begin{split}
 y^2&=357 A(t)B(t),\\
 A(t)&=t^7-7t^5-11t^4+5t^3+18t^2+4t-11,\\
 B(t)&=t^7+4t^6+5t^5+t^4-3t^3-2t^2+1 .
\end{split}
\]
This is the example of GPT-6 Astra
\cite[the level \(71\) twist at \(357\)]{ib:ogg-71}
used in Tome~III.B
\cite[Chapter~18, Torsion and absolute Kummer cohomology]{ib:ogg-III}.
For the application to markings see \cite{ib:marked-comparison}.
The factors have squarefree product, as can be checked
by the Euclidean algorithm modulo three.
For \(t=0,1,2\) the product is respectively \(1,2,2\)
modulo three. Thus the valuation of the right-hand
side over \(\QQ_3\) is one for integral \(t\), and
\(1+14v_3(t)\) otherwise. Both are odd. At infinity
one would need a square root of \(357\).
Consequently even the proper curve has no point
over \(\QQ_3\).

Let \(D_A\) be the reduced divisor over the roots of
\(A\) and \(H_\infty\) the fibre over infinity. Then
\(\operatorname{div}(A)=2D_A-7H_\infty\), and
\(D_A-3H_\infty\) is a rational divisor of degree one.
Its line can be framed also when the marking meets
the divisor. Thus every \(\eta\) vanishes, and with it
every finite differential on the trace generator
and the continuous boundary of
Section~\ref{ib:marked-limit}. For the proper curve
the line itself gives trace one by Kummer theory.
\end{example}

\subsection{Prescribing the orders at all levels}
\label{ib:marked-orders}

We now arrange for nonvanishing already on the proper
curve. The issue is divisibility. A class of order \(n\)
in \(H^1(k,J)\) might itself be a multiple of \(n\).
For instance Harari and Szamuely
\cite[\S3, p.~9]{ib:hs09} take a Tate elliptic curve over
\(\QQ_p\), \(p\) odd, with parameter \(p\). Local duality
gives a summand \(\QQ_p/\Z_p\) in its first cohomology.
A torsor of order \(p\) in this summand is its own
degree-one Picard torsor under the Abel identification
and has zero Kummer boundary at every level.

Buonerba \cite[Theorem~13.1 and \S13.3, pp.~29--31]{ib:buonerba}
forces nondivisibility by exhibiting a quotient of the
geometric fundamental group on which the obstruction has
full order. Over the compositum of the finite Galois
extensions of a given number field of degree supported
on \(2,3\), he constructs a tower over the Klein quartic.
For each finite extension of this base and each \(n>1\)
prime to six, his argument gives order \(n\) modulo \(n\)
at every sufficiently high level. The threshold may
depend on the extension and on \(n\). The pro-\(\ell\)
surjections of part~(i), for \(\ell\ge5\), suffice since
they hit each primary factor of the desired cyclic
quotient. The pointed tower of his \S11 is different.

For the differential itself we can vary the curve and
stay over the original number field. The comparison
\cite{ib:marked-comparison} observes that one can cut
a curve on a surface of Rungtanapirom
\cite[Theorem~2.3]{ib:rung} and then forget the frames.
To control \emph{all} coefficient levels on the same
curve we shall impose a point of prescribed degree
during the construction. The point bounds the index
from above. A quotient of the arithmetic fundamental
group bounds the order of the differential from below.

\Needspace{8\baselineskip}
\begin{theorem}\label{ib:all-markings}
For each number field \(k\) and each \(n>1\) there is
a smooth projective geometrically connected curve
\(X/k\) of period and index \(n\), with a closed point
of degree \(n\), having the following property.
For every finite \'{e}tale marking \(Y\subset X\),
including the empty one, and every \(m\geq1\),
\[
 \operatorname{ord}\bigl(d_{2,Y}^{0,2}(1)\bigr)
                  =\gcd(m,n)\qquad
                  \text{for coefficients }\mu_m.
\]
Here \(Y=\varnothing\) denotes the proper differential.
The continuous class \(\xi(\ell)\) has order
\(\ell^{v_\ell(n)}\) for every prime \(\ell\).
One can require the same orders after extension to
each of two prescribed finite completions of \(k\).
\end{theorem}

\begin{proof}
\emph{Prescribing the quotient and the point.}
Fix the two distinct finite places. By the
Brauer--Hasse--Noether sequence
\cite[VIII, Theorem~4.2 and Corollary~4.3, p.~241]{ib:milne-cft},
choose a Brauer class with invariants \(1/n,-1/n\)
at those places and zero elsewhere. Its global order
and the two local orders are \(n\). It splits over
a degree \(n\) extension \(L/k\). Indeed take
\(L=k(\sqrt[n]{a})\) with \(a\) of valuation one
at both places, by approximation. The polynomial is
Eisenstein at both, so each local degree is \(n\).
Restriction multiplies each invariant by the local
degree, and the invariant map over \(L\) is injective.

By Kummer theory the class corresponds to
\(\alpha\in H^2(k,\mu_n)\).
Represent it by a continuous normalized cocycle of
\(G_k=\operatorname{Gal}(\bar k/k)\) with values in
\(A=\mu_n(\bar k)\) with its cyclotomic action.
Take a finite Galois extension \(k'/k\) containing
\(L\) and the roots of unity, large enough that
both the cocycle and a cochain splitting it over \(L\)
factor through the finite quotients. This is possible
by compactness and discreteness. For the cochain
on \(G_L\) take the intersection of the conjugates
in \(G_k\) of an open subgroup on whose cosets it
is constant. This is open since \(G_L\) has finite
index. Thus \(L/k\) need not be normal. Write
\(\Gamma=\operatorname{Gal}(k'/k)\),
\(H=\operatorname{Gal}(k'/L)\). Thus we have
\[
 1\longrightarrow A\longrightarrow F
     \xrightarrow{\pi}\Gamma\longrightarrow1
 \qquad\text{and a splitting }s:H\longrightarrow F
 \text{ over }H .
\]
The extension pulled back to \(G_k\) has class
\(\alpha\).

Use the semilinear construction of Rungtanapirom
\cite[Propositions~1.1, 1.5--1.6, 2.1 and Lemma~2.2]{ib:rung}.
We give the modification for the prescribed point.
Let \(F\) act on \(W=\mathbf P^N_{k'}\) by several
copies of its regular representation on the homogeneous
coordinates and on the coefficients by \(\pi\).
Use the left action on the graded ring, hence a right
action on \(W\). Let \(W^o\) be the locus with trivial
geometric stabilizers. Only \(A\) can fix a geometric
point, since the action on the embeddings of \(k'\)
is free for \(\Gamma\). An element of \(A\) of order
\(e>1\) acts in cycles of length \(e\), so over
\(\bar k\) each projective fixed component has
codimension \((N+1)(1-1/e)\). Take enough copies for
this to be at least two.

The quotient \(Q=W/F\) is projective, obtained from
the invariant ring by a sufficiently divisible Veronese
embedding. The map is finite and \(W^o\to Q^o=W^o/F\)
is an \'{e}tale \(F\)-torsor. In particular \(Q^o\)
is smooth. Over \(\bar k\) the components of \(W_{\bar k}\)
are projective spaces permuted transitively, so the
geometric quotient is the quotient of one component by
\(A\). Thus \(Q\) is geometrically integral of dimension
\(N\), and \(Q\setminus Q^o\) has dimension
at most \(N-2\). The intermediate quotient by \(A\)
is \(Q_{k'}\), by descent from \(k'\) to \(k\).

The action of \(s(H)\) descends the coordinate vector
space to \(L\), hence descends \(W\) to a projective
space over \(L\). The invariant open \(W^o\) descends
to a nonempty open in it. Since \(L\) is infinite
there is an \(L\)-point there. Its image in \(Q^o\)
is defined over \(L\), by invariance of the quotient
map. Let \(P\) be the corresponding closed point.
In fact \([k(P):k]=n\). A point of \(Q^o\) splits
the extension pulled back to its residue field,
since the \(F\)-torsor above it lifts the \(\Gamma\)-torsor
given by \(k'\). Hence restriction and corestriction
give \(n\mid[k(P):k]\), and \(k(P)\subset L\).

\emph{Cutting out the curve.}
Take \(N-1\) sufficiently ample hypersurfaces in a
projective embedding of \(Q\), all through \(P\).
They can be chosen over \(k\) so that their intersection
\(X\) with \(Q\) is contained in \(Q^o\) and is smooth
of dimension one. Here are details of the choice.
Over \(\bar k\) the imposed points are distinct.
For large degree the equations through them have
arbitrary linear terms there and generate all first
jets at any other point of the smooth open. Indeed,
one can multiply linear forms by products of hyperplanes
through the imposed points avoiding the point under
test, and separate the imposed points in the same
way. A single bound on the degrees suffices, since the
products use at most one hyperplane per imposed point. Thus independence of the \(N-1\) linear terms
at the imposed points is a nonempty open condition.
Elsewhere on \(Q^o\) the \(N-1\) values impose \(N-1\)
conditions and dependence of the differentials imposes
at least two more, by the rank bound on an
\((N-1)\)-by-\(N\) matrix. The bad incidence therefore
does not dominate the parameter space. On the complement
of \(Q^o\) the value conditions suffice, by its dimension.
This is the incidence argument of
\cite[Tag~0FD6]{picard:Stacks}. The good open has a
\(k\)-point since \(k\) is infinite.

On one geometric component of \(W\) the inverse image
of \(X_{\bar k}\) is a smooth complete intersection
of positive dimension in projective space. Indeed the
equations pull back to forms of positive degree, and
the map is finite \'{e}tale along this intersection.
It is connected. For example its Koszul resolution
has negative twists in positions \(-1,\ldots,1-N\),
which contribute nothing to \(H^0\) or to a
differential into the constants, by cohomology of
projective space. Hence \(X\) is geometrically
connected, and the restricted geometric \(A\)-cover
is connected as well.

\emph{From the quotient to the boundary.}
The \(F\)-torsor restricted to \(X\) gives the middle
vertical map in the diagram
\[
\begin{array}{ccccccccc}
 1&\to&J[n](\bar k)&\to&\Pi&\to&G_k&\to&1\\
 &&\downarrow&&\downarrow&&\Vert\\
 1&\to&A&\to&F\times_\Gamma G_k&\to&G_k&\to&1 .
\end{array}
\]
Here \(\Pi\) is the arithmetic fundamental group of
\(X\) with its geometric kernel abelianized and
reduced modulo \(n\). To see the factorization, use
a geometric point of the cover. The action on its
\(F\)-orbit gives a map to \(F\) over \(\Gamma\).
On the geometric kernel this map takes values in
\(A\), an abelian group killed by \(n\), and is onto
by connectedness. The upper kernel is as indicated
because the Abel map \(X\to\Pic^1_{X/k}\) induces an
isomorphism on geometric abelianizations
\cite[Proposition~9.1 and Lemmas~9.2--9.3]{ib:milne-jac}.
Over \(\bar k\) this follows by testing the characters
of finite order. Kummer theory identifies them with
torsion lines after choosing roots of unity, and
pullback by the Abel map identifies the two groups of
degree-zero lines. On the Jacobian the cover \([n]\)
gives the indicated quotient, independently of the
choice of origin on the torsor. Indeed the cover has
group \(J[n](\bar k)\), and the quotient modulo \(n\)
has this cardinality by the same character calculation.
Translation lifts after division of the translating
point by \(n\), and commutes with deck translations.

The upper extension represents the Kummer boundary
of \(\theta=[\Pic^1_{X/k}]\), up to the convention on
deck transformations
\cite[Proposition~2.2 and Lemma~2.3, pp.~5--6]{ib:hs09}.
Indeed in coordinates given by a geometric origin,
write the action on the torsor as \(z\mapsto\sigma z+c_\sigma\).
Choose continuous lifts \(nb_\sigma=c_\sigma\).
The corresponding lifts of the action to the cover
are \(z\mapsto\sigma z+b_\sigma\), whose defect is
\(b_\sigma+\sigma b_\tau-b_{\sigma\tau}\).
Thus the class in the upper row maps, up to sign, to
\(\alpha\). In particular \(\partial_n\theta\) has
order \(n\), over \(k\) and at both places. No
assumption that \(k\) contains \(\mu_n\) was made.

\emph{Changing the level and the marking.}
The point \(P\) gives a line of degree \(n\), which
can be framed on every marking. Thus \(n\eta=0\)
and \(n\theta=0\) over all three fields. Since
\(\partial_n\theta\) has order \(n\), both period
and index are \(n\). Write \(g=\gcd(n,m)\). If
\(t\theta\in mH^1(k,J)\), then
\((n/g)t\theta\in nH^1(k,J)\). The order at level
\(n\) forces \(g\mid t\). On the other hand
\(\partial_m\eta\) is killed by both \(m\) and \(n\)
and maps to \(\partial_m\theta\). Thus both have
order \(g\). Apply \eqref{ib:xi-eta} and the trace
comparison in Section~\ref{ib:marked-limit}. The
same proof works at the two completions, for every
marking defined there. Finally the continuous class
is killed by \(n\). Since the prime-to-\(\ell\) part
of \(n\) acts invertibly on the torsion system, the
assertion follows by looking at the projection for
\(m=\ell^r\) with \(r\ge v_\ell(n)\).
\end{proof}

This construction does not prescribe the genus.
For comparison, Clark \cite[Theorem~3, Corollary~4
and \S3]{ib:clark-index} constructs genus-one curves
of every index over number fields using classes
controlled at a single place. Sharif
\cite[Theorem~1.2 and \S\S4--5]{ib:sharif-index}
prescribes period and index in genus one with the
elliptic curve fixed, by controlling the obstruction
to a divisor in a rational class. In
Theorem~\ref{ib:all-markings} the two specified places
control a different class, the obstruction to dividing
the degree-one torsor itself. For instance, for
\(n=12\) the orders at levels \(8,9,10\) are
\(4,3,2\), respectively. At level \(12\) no nonzero
trace value survives even on the proper curve.

\section{Divisorial correspondences and the theorem of the cube}
\label{ib:corr}

A line bundle on \(X\times Y\) has two restrictions to the
axes once origins have been chosen. What information remains
after dividing out these two lines? The Poincar\'e bundle on
an elliptic curve times its dual is trivial on the axes,
but its restrictions to the parallel slices run through all
degree-zero line classes. This is the third term on
\cite[scan 15]{ib:montpellier57}. On a product of more
factors Grothendieck puts one such term for each
\emph{unordered pair}. The absence of a term involving
three factors is the theorem of the cube.

The letter to Murre on scans~20--23
\cite[scans 20--23]{ib:montpellier57} distinguishes two
requirements. Infinitesimal rigidity makes the correspondence
functor unramified. To pass from a generic identity to one
over the base one also needs separatedness. Compare the
English original, especially parts~2 and~3, with the
transcription edited by Mateo Carmona
\cite[parts 2--3]{ib:murre-letter}. The proposed date of 1962 is conjectural.
The letter of 18 July 1962 in \S\ref{ib:variation-descent}
is a different text. In his account of Grothendieck's
unpublished work, Murre \cite[pp.~255--257, Theorem 4]{ib:murre}
obtains representability \emph{assuming} separatedness, and
asks whether the assumption follows. We give the argument
from Raynaud's identity closure below. First we need the
calculation on maps from a product.

\subsection{The two rigidity lemmas}

In \cite[scans 24--29]{ib:montpellier57} Grothendieck
separates a local factorization from a closedness argument.
The first needs a condition on functions. In the second the
hypothesis concerns openness of the source map. We give the
two arguments over a locally noetherian scheme \(Y\), as in
the application. We write \(g:X\to Z\) and \(h:Z\to Y\)
throughout, following the triangle on scan~27
\cite[U4--U7 and S2--S8]{ib:57-square},
\cite[item 678]{ib:second-picard}.

\begin{lemma}[Finite image on a fibre]\label{ib:finite-image}
Let \(f=hg:X\to Y\) and let \(h\) be locally of finite type.
\begin{enumerate}
\item If \(f\) is proper, \(\OO_Y\to f_*\OO_X\) is an
isomorphism and \(h\) is separated, the points \(y\) with
\(g(X_y)\) finite form an open \(U\). Over \(U\) there is
a unique section \(\sigma\) of \(h\) with \(g=\sigma f\).
\item If \(f\) is universally open and of finite type, the
same locus is closed.
\end{enumerate}
\end{lemma}

\begin{proof}
In the first case \(g\) is proper by its graph. Its
scheme-theoretic image \(D\) in \(Z\) is proper over \(Y\).
Indeed the map onto it is proper and surjective and stays
surjective after base change, so universal closedness follows
from that of \(X\). Finite type follows locally over \(Y\)
by quasi-compactness. Its fibre over \(y\) has underlying set
\(g(X_y)\). If this is finite, all points of that fibre are
quasi-finite for \(D\to Y\). Delete the closed image of
the complementary locus. The morphism is now finite, and
its algebra injects into \(f_*\OO_X\) by schematic dominance.
The composite from \(\OO_Y\) is an isomorphism, so the
algebra is \(\OO_Y\). This gives the section. Two choices
coincide since the equalizer is closed and \(f\) schematically
dominant. They therefore glue.

For the second assertion work over a noetherian affine open
of \(Y\). A finite union of affine opens of \(Z\) contains
the image. In each, this image is constructible by Chevalley.
Stratify it into finitely many locally closed subsets.
Finiteness on a fibre amounts to dimension at most zero for
each stratum there, a constructible test by
\cite[IV, 9.5.5]{ib:egaiv3}. This test commutes with field
extension. Indeed the image on a fibre pulls back as a set
under extension of the field, since two field extensions
of a common field have nonzero tensor product.

It remains to check specialization. Realize a specialization
by a discrete valuation ring \cite[Tag 054F]{picard:Stacks}
and pull the diagram back. Universal openness makes the
generic fibre dense in the source, since every nonempty
open maps to an open meeting the generic point. If its
image on that fibre is finite, the points of the image
are closed there by constructibility over a field.
The special image in each affine chart lies in the union
of the closures of those points in that chart. Each
reduced closure is integral, of finite type and dominant
over the trait, with generic function field finite over
the fraction field. The dimension inequality gives dimension
at most one. The closed fibre has dimension at most zero
since the uniformizer is nonzero in the domain. Thus the
special image is finite. A constructible subset stable
under specialization is closed.
\end{proof}

\begin{proposition}[The order of the two factors]\label{ib:two-maps}
Let \(X_1,X_2\) be of finite type over a locally noetherian
\(S\), with a section \(e_1\) of \(X_1\) and geometrically
connected fibres of \(X_1\). Suppose
\(p_1:X_1\times_S X_2\to X_1\) is proper and
\(\OO_{X_1}\simeq p_{1*}\OO_{X_1\times_S X_2}\) by the unit.
For any separated group scheme \(G\) over \(S\), each
\(S\)-morphism \(f:X_1\times_S X_2\to G\) is uniquely
\[
           f(x,y)=u(x)v(y),\qquad u(e_1)=1 .
\]
If both sections are given, one has a unique expression
\(f(x,y)=u(x)w(y)c\) with both maps pointed and \(c\in G(S)\).
For this latter assertion it suffices that the product itself
be proper over \(S\) with direct image of its structure sheaf
equal to \(\OO_S\) by the unit.
\end{proposition}

\begin{proof}
Necessarily \(v(y)=f(e_1,y)\). Thus the second map on
scan~25 has target \(G\), where the transcription reads
\(X\) \cite[\S5.2]{ib:claude57}. Put \(g(x,y)=f(x,y)v(y)^{-1}\).
If \(p_1\) is universally open and \(G\) locally of finite
type, apply Lemma~\ref{ib:finite-image} to the map
\((p_1,g)\) into \(X_1\times_S G\). The open and closed
locus contains \(e_1(S)\), so it meets and contains each
connected fibre of \(X_1/S\). This explains the conclusion
after the reference to condition (c) on scan~26, where the
surviving labels are (a) and (b). It also explains the
indices in the example on scan~25. To deduce the condition
on functions for \(p_1\) from a proper flat second factor
one tests \(H^0\) on the fibres of \(X_2\).

Here is a fibre argument that also handles the alternative
on scan~25 concerning primary fibres. The proper map \(p_1\)
has nonempty geometrically connected fibres by the
connectedness theorem \cite[III, 4.3.2 and 4.3.4]{ib:ega31}.
For this form of the theorem one passes to a flat local
extension inducing the desired residue extension. Over the
new local base an idempotent splitting the closed fibre
lifts uniquely through its thickenings and by formal functions
gives an idempotent of the completed local ring. The ring
has none except zero and one. Pulling \(p_1\) back by \(e_1\)
shows in particular that \(X_2\) is proper with geometrically
connected fibres.

Work on a geometric fibre and replace both factors by their
reductions. The second is proper and connected over an
algebraically closed field, hence has only scalar functions.
Over the first factor the projection therefore has only
base functions. The locus of \(x\) on which \(g(x,-)\)
is constant is open. Indeed at such a point put the image
in an affine neighbourhood. Properness keeps the whole
image inside it near \(x\), and every coordinate function
comes from the base. This applies to an arbitrary scheme
target. The locus is closed here as well. Choose a point
\(y_0\) of the second factor. The inequality
\(g(x,y)\ne g(x,y_0)\) defines an open subset by
separatedness and its projection is open by flatness and
finite presentation. On geometric fibres the source being
tested is reduced, so equality at all points gives equality
of maps. The locus contains \(e_1\), hence is everything.

We have thus proved that the image on each \(p_1\)-fibre
is a single point. Apply the same affine-neighbourhood
argument over \(X_1\) itself, using \(p_{1*}\OO=\OO\).
It gives \(g=u p_1\) on the original scheme, including its
nilpotents. The sections obtained are unique by schematic
dominance and separatedness. The composite
\(X_1\times_S X_2\to X_1\to S\) is schematically dominant,
since \(p_1\) is and \(X_1\to S\) has a section. Thus
\(X_2\to S\) is schematically dominant too. It follows
from \(g(e_1,-)=1\) that \(u(e_1)=1\).
With a second section take \(c=v(e_2)\)
and \(w=v c^{-1}\).

Finally suppose only that the product is proper with the
stated direct image and has both marked axes. Each geometric
fibre of the product is connected, so the factors are
connected as well. Each factor is a retract of the proper
product. Its embedding is closed, being the equalizer
of the corresponding idempotent and the identity on the
product. Thus it is proper. On geometric reductions the preceding
argument applies. Divide \(f\) on the right by
\[
             f(x,e_2)f(e_1,e_2)^{-1}f(e_1,y).
\]
The result has one-point image on every fibre, so factors
through \(S\) by the affine argument on the product. Its
restriction at \((e_1,e_2)\) is one. This proves the
remark at the foot of scan~28 with the order of the
factors fixed as in the margin of scan~25.
\end{proof}

The multiplication law on a proper smooth group scheme
with geometrically connected fibres is therefore determined
by the identity. Both restrictions to the axes are the
identity map. Applying the same argument to the opposite
multiplication proves commutativity. For a morphism
\(u:A\to G\) from such a group scheme to a separated group
scheme, apply the proposition to \(u(x+y)\). If \(u(0)=1\)
this gives \(u(x+y)=u(x)u(y)\). Otherwise first replace
\(u\) by \(u(x)u(0)^{-1}\). In these applications the
direct-image condition follows from proper flat base change
in degree zero as explained below. Compare
\cite[Proposition 20.1 and Corollary 20.2]{ib:milne-storrs}
and the discussion of the order of multiplication in
\cite[\emph{When a quotient exists and when a torsor descends}]{ib:booki},
following \cite[\S5.2]{ib:claude57}.

The target on scan~29 is only required to be a group
prescheme locally of finite type. This case follows too.
In the first paragraph of the proof the projection \(p_1\)
for \(A\times A\) is universally open. To apply the first
part of the lemma at an image consisting of a single point
one needs only an affine open about that point. On each
geometric fibre of \(p_1\), a finite image is a single point
by connectedness and constructibility. The local factorizations
glue by restriction to the section of \(p_1\).

On scans~30--32 the target is allowed to be a functor. Here
is what the same reasoning gives for a scheme \(G\) locally
of finite type. Let \(X\to S\) be proper and flat with
\(\OO_S\simeq f_*\OO_X\) universally. For a map \(X\to G\)
the locus of factorization through a section on the fibre
is both open and closed. Indeed finite image is equivalent
to that factorization by the preceding argument, and
Lemma~\ref{ib:finite-image}(2) applies. Uniqueness follows
from faithful flatness. A section on the source and a
prescribed value there force the local factor to be that
value. In particular reduction modulo a nilpotent ideal
detects triviality of a pointed map to a group, and a
pointed map trivial over one point is trivial on its
connected component. Apply this last argument with \(Y\)
as base in Corollaries~3 and~4 on the sheets. In the latter
each fibre of \(Y/S\) is connected and meets the prescribed
section, so an open and closed locus containing that section
fills \(Y\). In Corollary~5 the second map has domain
\(Y\) and target \(G\), and the constant term comes from \(S\).

The unfinished proviso on scan~30 and the space left for
a valuative condition on scan~31 are consequential for a
general functor \cite[U8--U9 and Q1]{ib:57-square},
\cite[item 682]{ib:second-picard}. Formal representability,
compatibility with adic and filtered limits and descent all
enter the proposed criterion. The affine-neighbourhood
argument uses actual scheme opens.
For the Picard sheaf the next argument supplies a different
way of treating pointed maps. It also distinguishes a
valuative question about correspondences from separatedness
of the individual Picard spaces.

\subsection{The tower with a section}
\label{ib:corr-tower}

Write \(P_{X/S}\) for the fppf Picard sheaf. On
\cite[scan 283, folio 282]{ib:montpellier57} the symbol
\(\prod_{Y/S}\) is restriction of scalars. The value of
\(\Res_{Y/S}P_{X/Y}\) on \(T\) is \(P_{X/Y}(Y_T)\). It
makes sense whether or not a scheme represents it. Compare
\cite[P09]{ib:57-pinch}, \cite[items 210 and 608]{ib:second-picard},
\cite[\S4.3]{ib:claude57} and
\cite[\emph{Abelian schemes, torsors and polarizations}]{ib:booki}.

\begin{lemma}[The Picard sequence of a tower]\label{ib:pic-tower}
For \(X\xrightarrow{g}Y\to S\), suppose \(g\) is
quasi-compact and separated, and that
\(\OO_{Y_T}\to g_{T*}\OO_{X_T}\) is an isomorphism for
every \(T\to S\). Then
\[
   0\longrightarrow P_{Y/S}\xrightarrow{g^*}P_{X/S}
     \longrightarrow\Res_{Y/S}P_{X/Y}
\]
is exact. A section of \(g\) splits off the first factor
and makes the last arrow surjective.
\end{lemma}

\begin{proof}
Fix \(T\). Pullback of lines from \(Y_T\) is fully faithful
by the condition on functions and the projection formula.
The same is true after any flat base change on \(Y_T\), by
flat base change for the direct image
\cite[Tag 02KH]{picard:Stacks}. Thus a line trivial locally
over an fppf cover of \(Y_T\) comes from \(Y_T\). Indeed
all transition units on double overlaps come from there
and satisfy the cocycle identity there. This gives
\[
  0\longrightarrow\Pic(Y_T)\longrightarrow\Pic(X_T)
       \longrightarrow P_{X/Y}(Y_T)
\]
exact at the first two groups. With a section \(e\),
represent a class on the right locally and divide each
representative \(L\) by \(g_T^*e_T^*L\). The normalized
representatives are canonically trivialized along \(e_T\).
Their local isomorphisms preserving the trivializations
are unique by the same calculation with units. They glue
and descend the lines. This gives a functorial splitting
with image \(\ker e_T^*\). Now sheafify in \(T\), observing
that the restriction of scalars is already a sheaf.
Compare \cite[Lemmas 99.11.3--4]{picard:Stacks}. This
proof explains why universality with respect to \(S\)
suffices on the page.
\end{proof}

For the product \(Y\times_S Z\), a section of \(Z/S\)
thus splits off \(P_{Y/S}\), assuming the universal
condition on functions for \(Z\). A section of \(Y/S\)
then gives, by evaluation, the second factor \(P_{Z/S}\)
in the last display on scan~283. This second choice
matters. The remaining factor consists of pointed maps
from \(Y\) to \(P_{Z/S}\). If \(Y\) has geometrically
connected fibres and \(P_{Z/S}\) has algebraic geometric
fibres, the images on them lie in the identity components.
In particular one may use \(P^\tau_{Z/S}\) in that pointed
term, or the functor of classes fibrewise in \(P^0_{Z/S}\).
This explains both readings of the superscript
\cite[R02]{ib:57-pinch}. Without connectedness one already gets different
degrees on two copies of the base mapping into
\(P_{\mathbf P^1/S}\).

\subsection{Separatedness of divisorial correspondences}
\label{ib:corr-separation}

For the remainder of this section let the factors be proper,
flat and finitely presented over \(S\), each with only
base functions universally. These conditions persist under
products, by applying the condition on functions to a
projection and then the base map. They imply faithful
flatness. Over an arbitrary base we shall use the following
form of the degree-zero comparison.

\begin{lemma}[The condition on functions]\label{ib:corr-functions}
For \(f:X\to S\) proper, flat and finitely presented,
\(\OO_S\to f_*\OO_X\) is universally an isomorphism if
and only if \(k(s)\to H^0(X_s,\OO_{X_s})\) is an
isomorphism for every \(s\). The locus of this fibre
condition is open. Locally on \(S\), families satisfying it
come by base change from such families over a noetherian base.
\end{lemma}

\begin{proof}
The perfect complex
\[
              \operatorname{Cone}(\OO_S\longrightarrow Rf_*\OO_X)
\]
commutes with derived base change here
\cite[Tag 0B91]{picard:Stacks}. On a fibre the condition
is precisely vanishing in degrees \(-1,0\). Near any
point satisfying it one can remove these terms from a
finite free model, by splitting off the pairs of summands
on which a differential has an invertible matrix entry
\cite[Tag 0BCD]{picard:Stacks}. Indeed after cancellation
the differentials are zero over the residue field and the
ranks are the dimensions of fibre cohomology. The two
terms remain absent after arbitrary base change. This
proves both assertions about the condition.

On an affine base descend the family to a proper flat
family of finite presentation over a finitely generated
\(\ZZ\)-algebra \cite[IV, 8.8.2, 8.10.5 and 11.2.6]{ib:egaiv3}.
The map from our base lands in the open just described by
invariance of the fibre test under field extension. Restrict
the model to that open. The same argument works simultaneously
for finitely many families. This gives the approximation
step used in \cite[Theorem 2.1, p.~8]{picard:LaurentSchroer}
in our setting. In using a complex \(K^\bullet\) there is
a point to watch. The image of \(K^0\to K^1\) need not
commute with nonflat base change. For multiplication by
\(t\) on \(k[t]\), the image tensored with \(k[t]/(t)\)
has dimension one whereas the specialized map has zero
image. Cancellation in the cone uses only invertible
entries and avoids that interchange.
\end{proof}

\paragraph{The marked section on scan 16.}\label{ib:corr-mark}
The same calculation with a perfect complex explains the
rank in the unfinished passage between the product formulas
\cite[scan 16]{ib:montpellier57}, \cite[U2a]{ib:57-square},
\cite[item 681]{ib:second-picard}. Let \(L\) be a line on
such an \(X\). If its higher cohomology on the fibre at
\(s\) vanishes, cancellation in \(Rf_*L\) leaves a single
free module near \(s\), in degree zero. Thus \(V=f_*L\)
there has rank \(\chi(X_s,L_s)\) and commutes with base
change. The assertion calls for hypotheses on the family.
For example a closed point of the affine line has no higher
direct images under its inclusion, but the direct image of
its structure sheaf is not locally free.

A marked section of \(L_T\) is simply a section of \(V_T\).
To pass to the linear system allow a twist by a line \(N\)
on \(T\) and require the section to be nonzero on each
fibre. A section of \(L_T\otimes f_T^*N\) then corresponds
to a quotient \(V_T^\vee\to N\), giving precisely a point
of \(\mathbf P(V^\vee)\) over \(T\) up to isomorphism of
the quotient. For integral geometric fibres it cuts out a
relative effective Cartier divisor. Indeed it is regular on
each fibre, so multiplication by it is injective with flat
cokernel by the fibre criterion
\cite[Tag 062Y(3)]{picard:Stacks}. Conversely a relative
effective divisor with associated line of this form gives
the quotient by its defining section. Full faithfulness of
pullback on base lines shows that the quotient is determined
up to isomorphism. Compare \cite[Lemma 3.4, \S3.10 and
Theorem 3.13]{ib:kleiman} in the locally noetherian setting.
\par\noindent\phantomsection\label{ib:conic-x}On the plane
conic \(xy=0\), the nonzero section \(x\) of
\(\OO(1)\) vanishes on a component and fails this regularity
test. The fragment does not impose even fibrewise nonvanishing
on the marked section. Its last equivalence breaks off,
and the inverted diagram on the sheet supplies no explicit
conclusion.

\paragraph{The two axes.}
Write \(\operatorname{Corr}_S(X,Y)\) for the fppf cokernel
of the exterior product \(P_{X/S}\times_S P_{Y/S}\to
P_{X\times_S Y/S}\). With sections \(x,y\), the tower lemma
identifies this cokernel with pointed maps \(X\to P_{Y/S}\)
and also, by interchanging the factors, with pointed maps
\(Y\to P_{X/S}\). On any test one may equally use a line
with compatible trivializations on both axes. With pullbacks
understood, the normalization of a line \(L\) is
\begin{equation}\label{ib:corr-norm}
        L(X,Y)\,L(X,y)^{-1}L(x,Y)^{-1}L(x,y).
\end{equation}
The final factor pulls back from the base. The formula
gives the two trivializations, agreeing at \((x,y)\).
Conversely an isomorphism of normalized lines can be made
to respect both trivializations by a single scalar on the
base, since the functions on both axes come from there.
There is then no automorphism left. In particular descent
of normalized lines is effective even for fpqc covers.
The same is true of lines rigidified at just one section
for each Picard sheaf. Without sections one checks these
assertions after the fppf cover \(X\times_S Y\to S\) and
descends the resulting unique sections of the sheaves.
Thus taking the associated fpqc sheaves as on scan~15
gives the same functors here.

\begin{theorem}[Separatedness of correspondences]\label{ib:corr-sep}
Under the preceding hypotheses the sheaf
\(\operatorname{Corr}_S(X,Y)\) is a separated unramified
scheme locally of finite presentation over \(S\). Its
geometric fibres have torsion-free groups of points.
\end{theorem}

\begin{proof}
For the separation argument we follow
\cite[Part E, E2]{ib:picard-study}, on the question
in \cite[item 674]{ib:second-picard}. For unramifiedness and
the torsion calculation compare
\cite[pp.~256--257]{ib:murre},
\cite[Part E, discussion of scan 309(g)]{ib:picard-study}
and \cite[\S3, lemma on products]{ib:variation-paper}.
The construction of the sheaf and its pullbacks commutes
with changing the base. By Lemma~\ref{ib:corr-functions}
we may work over a noetherian base. The geometric assertion
will be proved directly over an algebraically closed field.

First the sheaf is an algebraic space locally of finite
presentation. Indeed the three Picard sheaves are such
spaces by \cite[Proposition 99.11.8 and Lemmas 108.9.2--3]{picard:Stacks}.
Their sections are immersions. After the faithfully flat
finitely presented base change giving \(x,y\), the cokernel
is identified with the kernel of restriction to the two
axes. It is the inverse image of the identity section,
hence an algebraic space locally of finite presentation.
Descend along this cover
\cite[Theorem 80.10.1 and Lemma 74.16.1]{picard:Stacks}.
The tangent space of this kernel at a geometric identity
is the kernel of
\[
  H^1(X\times Y,\OO)\longrightarrow
           H^1(X,\OO)\oplus H^1(Y,\OO)
\]
on the geometric fibre. This follows by the sequence of
units for the dual numbers, split over the original scheme.
By K\"unneth the two pullbacks give an inverse, since
both \(H^0\)'s are the field. Thus the kernel vanishes.
Translation and the fibre criterion for unramifiedness
give unramifiedness everywhere. This is the infinitesimal
argument in part~2 of the letter.

For separation it suffices to prove that a section over
a trait vanishing at its generic point vanishes identically.
Indeed the diagonal is open. If its image were not closed,
in an \'etale scheme chart of the product one could realize
a specialization out of that open by a trait
\cite[Tag 054F]{picard:Stacks}, and subtract the two
sections. This is condition (F6) of
\cite[p.~245]{ib:murre}. Let the trait be \(T\). After
a faithfully flat extension of traits choose \(x,y\).
Take a closed point of the generic product, extend the
valuation to its finite residue extension, and use
properness. A valuation extending a discrete valuation in
a finite field extension is still discrete. Its ring is
faithfully flat over the original ring, whether or not
that ring extension is finite.

The pointed map \(a:X_T\to P_{Y_T/T}\) attached to our
section is generically zero. It factors through the
schematic closure \(E\) of the generic identity since
\(X_T\) is flat. Raynaud
\cite[3.2(c), 3.3.5 and 5.2, pp.~40, 42 and 46]{ib:raynaud}
proves that \(E\to T\) is \'etale in this situation.
Here is the step that permits the ambient Picard space to
be nonseparated. The closure is flat over the trait by
torsion-freeness on affine charts. It is a subgroup, since
multiplication on \(E\times_T E\) and inversion on \(E\)
factor through it by flatness and the generic assertion.
Its unit is an immersion, as the Picard diagonal is an
immersion. In an open where the unit is closed, it contains
the entire generic fibre and hence the open schematically,
again by flatness. So the unit is open in \(E\). Pulling
it back by the difference map shows the diagonal is open.
Thus \(E\) is unramified and flat, locally of finite
presentation, as required.

The geometric fibres of \(X_T\) are connected, those of
\(E\) discrete. The value at \(x\) therefore forces \(a\)
to have value zero at every geometric point. Its equalizer
with zero is open and contains all points, so is the entire
scheme, including its nilpotents. Descent proves the claim.
Finally a separated locally quasi-finite algebraic space
over a scheme is a scheme \cite[Tag 0418]{picard:Stacks}.

For torsion, work over an algebraically closed field and
choose origins. A correspondence killed by \(n>0\) gives
a pointed map
\[
                X\longrightarrow P^0_{Y/k}[n].
\]
Indeed the source is connected, and the neutral component
over the field is open and closed. This kernel is affine.
On the reduced neutral group use Barsotti--Chevalley
\cite[Theorem 5.1]{ib:milne-bc}. The group maps to an
abelian variety by a torsor under an affine group, hence
by an affine morphism. The inverse image of the finite
\(n\)-torsion of the abelian variety is affine and contains
the required kernel on the reduced group as a closed
subscheme. Restoring nilpotents preserves affineness.
Now every map from \(X\) to an affine scheme factors
through \(\Spec H^0(X,\OO_X)=\Spec k\), so the pointed
map is zero.
\end{proof}

Consider the question after Corollary~5 on scan~32. The
line must be on the product, since its trivializations
are given on both axes \cite[S12]{ib:57-square}. If the
line becomes trivial over a dense open, the normalized
correspondence vanishes there. Its zero locus is open
and closed, so it vanishes everywhere, even for an open
which is only topologically dense. The rigidifications
then trivialize the line on the product. This last step
would fail for a line pulled back from the base without
the given trivializations.

On scans~21--22 Grothendieck first considers a simpler
argument on a single factor. For a normal integral total
space over a trait with reduced integral closed fibre,
a generically trivial line is represented by a vertical
Cartier divisor. Its Weil divisor is a multiple of that
fibre, hence the divisor of a power of the uniformizer.
Normality detects the Cartier divisor in the Weil group.
Compare \cite[\emph{A third difference which vanishes}]{ib:booki}.
Different vertical coefficients already intervene in
Proposition~\ref{ib:split-conic}. The proof by \(E\)
implements the dimension argument in the letter without
a projective modification. It avoids the possible loss of
the hypothesis on functions that concerns Grothendieck
on scan~22 \cite[scans 21--23]{ib:57-letter-notes}.

The end of scan~313 attributes existence to Raynaud for
proper factors with geometrically integral fibres
\cite[scan 313]{ib:montpellier57}, \cite[item 264]{ib:second-picard}. Under flatness and
finite presentation, such fibres give exactly the required
condition on functions by Lemma~\ref{ib:corr-functions}.
Our use of Raynaud is the identity-closure argument above.
The short entry does not repeat flatness, and this proof
uses it both for the Picard spaces and for the factorization
through \(E\).

\paragraph{The topological comparison.}\label{ib:corr-sp}
At the end of part~3, scans~22--23, Grothendieck asks for
finite index of the image of specialization on fundamental
groups, at least after abelianization. Take a proper flat
family with geometrically connected fibres over a complete
trait with algebraically closed residue field. Specialization
is the map on \'etale fundamental groups
\[
           \pi_1(X_{\bar\eta})\longrightarrow
           \pi_1(X)\simeq\pi_1(X_s)
\]
up to base paths. The isomorphism comes from lifting finite
\'etale covers through the thickenings of \(X_s\) and applying
the existence theorem \cite[X, 2.1--2.3]{ib:sga1}. If the
fibres are geometrically reduced the map is surjective, by
\cite[X, 1.1, 1.4 and 2.4]{ib:sga1}. In fact for a connected
finite \'etale cover of \(X\) the Stein factor is then finite
\'etale over the trait, hence trivial, giving geometric
connectedness on the generic fibre.

One can see the difference between surjectivity and finite
index in the multiple fibres of the type considered by
Zariski \cite[X, 2.5 and XI, \S3, pp.~224--225]{ib:sga1}.
Here is the calculation with translations. Let \(E/k\)
be an elliptic curve over an algebraically closed field,
let \(c\) have order \(n>1\) invertible in \(k\), and put
\(F=E/\langle c\rangle\). Choose a primitive \(n\)-th root
\(\zeta\). Over \(k[[t]]\), with \(t=u^n\), take
\[
 X=(E\times_k\Spec k[[u]])/\langle (z,u)\mapsto(z+c,\zeta u)\rangle .
\]
This quotient is finite flat over \(F_{k[[t]]}\). Indeed
it is obtained by descending the finite free algebra with
equation \(u^n=t\) along the \'etale torsor \(E\to F\).
Thus the family is proper and flat. Its geometric generic
fibre is \(E_{\bar\eta}\) after choosing a root of \(t\),
and the special fibre has reduction \(F\). Even the condition
on functions holds. The global functions on the special
fibre are
\((k[u]/(u^n))^{\langle\zeta\rangle}=k\), by descent, so
Lemma~\ref{ib:corr-functions} applies.

Projection to \(F\) identifies the special fundamental group
with \(\pi_1(F)\), since nilpotent thickening does not change
finite \'etale covers. On the geometric generic fibre that
projection is the isogeny \(E\to F\) after field extension.
By functoriality and invariance for proper varieties over
algebraically closed extensions \cite[X, 1.8]{ib:sga1},
specialization has image of index exactly \(n\), the degree
of this connected \'etale cover. The groups are already
abelian \cite[XI, \S2]{ib:sga1}. Neither the reduced case
nor this calculation settles the finite-index question for
arbitrary fibres with only the stated condition on functions.
The proof of Theorem~\ref{ib:corr-sep} bypasses it.

\subsection{One term for each pair}
\label{ib:corr-pairs}

\begin{theorem}[The product sequence]\label{ib:corr-product}
Let \(X=\prod_{i=1}^r X_i\), with \(r\geq2\) and each
\(X_i\) as in Theorem~\ref{ib:corr-sep}. There is a
canonical exact sequence of sheaves
\[
  0\longrightarrow\prod_i P_{X_i/S}\longrightarrow P_{X/S}
    \longrightarrow\prod_{i<j}\operatorname{Corr}_S(X_i,X_j)
    \longrightarrow0 .
\]
Sections of the factors give a splitting. Write \(P^\tau\)
for classes some positive multiple of which belongs to the
identity component on each geometric fibre, with the multiple
allowed to depend on the fibre. With or without sections
the exterior product induces
\[
               \prod_i P^\tau_{X_i/S}\xrightarrow{\ \sim\ }
                              P^\tau_{X/S}.
\]
\end{theorem}

\begin{proof}
These are the two formulas on scan~15 and the question on
scan~309(g). Compare \cite[U2--U3]{ib:57-square},
\cite[\S5.2]{ib:claude57} and
\cite[\S3, products on arbitrary test bases]{ib:variation-paper}.
For a pair \(i,j\), regarding a line on \(X\) as a family
on \(X_i\times X_j\) gives a map from the product \(Z\)
of the remaining factors to
\(\operatorname{Corr}_S(X_i,X_j)\). Its two pullbacks
to \(Z\times_S Z\) agree. Their equalizer is open, by
unramifiedness, and contains every geometric point by
connectedness of the geometric fibres of \(Z\). This
works over every test base. Thus the map descends to
a section on the base, and the section is independent of
any choices of origins for the other factors. This defines
the arrow to the pair terms.

Choose sections fppf locally. The first map is split by
restriction to the axes. Each pair term has a right inverse
into the full Picard group by pulling back its normalized
bundle \eqref{ib:corr-norm} from the pair. It has trivial
components at the other pairs. Indeed the two coordinate
planes intersect in the origin or in a single axis, just
as in the first diagram of scan~17.

For three factors this proves the theorem of the cube
directly. A line trivial on the three faces gives a map
from the third factor into the correspondence scheme of
the first two. This map is zero by the preceding descent
and its value at the origin. As a family on the first two
factors the line is already normalized, by triviality on
the other two faces. Choose their trivializations compatibly
on the common axis by rescaling one of them. Hence the
line is trivial. The unique trivialization with prescribed
value at the origin respects any compatible trivializations
on the faces, by the condition on functions.

For more factors divide a line by its value at the origin,
then by its normalized one-factor and two-factor lines.
The result is trivial on every coordinate plane. It is
trivial on every larger coordinate product by induction.
Indeed for \(m\geq3\), take two of its \(m\) coordinates
and regard the product of the other \(m-2\) as the third
factor. The three faces are smaller coordinate products.
This proves exactness and the splitting in the pointed
case. Exactness descends.

On geometric fibres a connected group maps trivially
to the discrete group of correspondences. Hence a class
having some positive multiple in the neutral component
maps to torsion in that group, so maps to zero by
Theorem~\ref{ib:corr-sep}. As before the equalizer with
zero is open, so this holds on arbitrary tests. The
resulting individual classes belong to \(P^\tau\), as
one sees by restriction to the axes locally. Conversely
pullback and addition preserve \(P^\tau\).
\end{proof}

There is a useful test of the hypothesis on functions
\cite[\S3, remark following the product lemma]{ib:variation-paper}.
Put \(D=\Spec k[\epsilon]/(\epsilon^2)\) and let \(E/k\)
be an elliptic curve. The sequence of units for the split
extension \(E\subset E_D\) gives a direct summand
\[
      H^1(E,\OO_E)\epsilon\ \subset\ \Pic(E_D).
\]
It lies in the neutral component, since multiplying the
extension coordinate by a parameter connects each class
to zero. It meets \(\Pic(E)\) trivially by reduction,
and \(\Pic(D)=0\). Thus geometric connectedness alone
does not give the second formula.

For two abelian schemes \(A,B\), the pair term consists
of pointed maps \(A\to B^\vee\). These are homomorphisms,
and the inverse construction pulls the normalized
Poincar\'e bundle back along the homomorphism and the
identity. This is the classification used at the foot of
\cite[cote 47, scan 3]{ib:archive-en-ii}. Since
\(P^\tau=P^0\) for abelian schemes, passing to the
N\'eron--Severi sheaves gives
\[
  \NS_{A\times B/S}/(\NS_{A/S}\times\NS_{B/S})
           \simeq \underline{\operatorname{Hom}}_{S\text{-}\mathrm{gr}}(A,B^\vee).
\]
Here the denominator maps in by exterior product. In
\cite[cote 50, scans 10--11]{ib:archive-en} the abstract
calculation with a duality produces the mixed block but
also needs surjectivity onto all possible blocks. Compare
\cite[\emph{Abelian schemes, torsors and polarizations}]{ib:booki}.
In a formal calculation using only twice the integral
alternating forms on \(\ZZ\oplus\ZZ\), the mixed
coefficient is always even. The two axes alone do not
provide a correspondence with coefficient one. In the
geometric case the universal line supplies every coefficient.
The group of divisor classes of an abelian scheme here uses
symmetric homomorphisms under biduality. On scan~11 the
inserted sign in the abstract matrix is that for an
antisymmetric form.

More generally, for \(A\) abelian and \(Y\) any of our
factors, a pointed map \(u:A\to P_{Y/S}\) is a
homomorphism, even if \(P_{Y/S}\) is nonseparated.
Indeed, after choosing a section of \(Y\) locally, represent
the map by a line \(L\) on \(A\times Y\) normalized on
both axes. On \(A\times A\times Y\) the line
\[
                L(a+b,y)L(a,y)^{-1}L(b,y)^{-1}
\]
is trivial on all three faces. The cube assertion proves
additivity. This also proves the preceding description
for abelian schemes after \emph{arbitrary} base change.

\subsection{The coefficient at the origin}
\label{ib:corr-cube}

Write \(L(x)\) for pullback of a line \(L\) on an abelian
scheme \(A\) by a variable point \(x\), and \(L(0)\)
for its fibre at the unit pulled back to the same test.
We compute in the Picard group, writing tensor products
multiplicatively. Compare the three-variable identity on
\cite[scan 19]{ib:montpellier57},
\cite[Theorem 6.1 and Corollaries 6.4--6]{ib:milne-storrs}
and \cite[I, 5.1--4]{ib:milne-av08}.

\begin{corollary}[The integer multiplication formula]\label{ib:corr-integer}
For \(r\geq2\) one has
\begin{equation}\label{ib:corr-sum}
  L\Bigl(\sum_i x_i\Bigr)=
      \prod_{i<j} L(x_i+x_j)\,
      \prod_i L(x_i)^{2-r}\,
      L(0)^{\binom{r-1}{2}} .
\end{equation}
For a line rigidified at zero and any integer \(n\),
\begin{equation}\label{ib:corr-n}
\begin{split}
 [n]^*L
    &=L^n\bigl([2]^*L\,L^{-2}\bigr)^{\binom n2}
     =L^{n^2}\bigl([2]^*L\,L^{-4}\bigr)^{\binom n2}\\
    &=L^{n(n+1)/2}\,\bigl([-1]^*L\bigr)^{n(n-1)/2}.
\end{split}
\end{equation}
\end{corollary}

\begin{proof}
Apply the product decomposition to pullback along addition
on \(A^r\). The origin contributes \(L(0)\), each axis
\(L(x_i)L(0)^{-1}\), and each pair
\[
          L(x_i+x_j)L(x_i)^{-1}L(x_j)^{-1}L(0).
\]
Multiplying gives exponent \(1-r+\binom r2\) at the origin
and \(1-(r-1)\) on a given axis. This proves
\eqref{ib:corr-sum}. In particular the ratio
\[
              D(x,y)=\frac{L(x+y)L(0)}{L(x)L(y)}
\]
is biadditive, by the formula for three variables. Here
additivity in either variable means multiplication of line
classes. Thus \(L(x+y)=L(x)L(y)D(x,y)\) for rigidified
\(L\), and \(D(nx,x)=D(x,x)^n\). The resulting recurrence
with \(L(0)=1\) works forwards and backwards. It gives the
first expression in \eqref{ib:corr-n}. For \(n=-1\) it gives
\(D(x,x)=L(x)L(-x)\), proving the last one. The middle
expression uses \(n+2\binom n2=n^2\).
\end{proof}

The weighted argument at the top of scan~17 is now immediate.
For \(L_*(x)=L(x)L(0)^{-1}\) and integers \(m_i\), one has
\[
  L\Bigl(\sum_i m_ix_i\Bigr)
  = L(0)\prod_i
       \bigl(L_*(x_i)^{m_i}D(x_i,x_i)^{\binom{m_i}{2}}\bigr)
       \prod_{i<j}D(x_i,x_j)^{m_i m_j}.
\]
Indeed each addition contributes the product of its pair
terms by biadditivity. Formula~\eqref{ib:corr-n} applied
to \(L_*\) gives the individual powers.

In the notation of scan~15 the two parenthesized
corrections in the first line of \eqref{ib:corr-n} are
\(\delta L\) and \(\delta' L\). On scan~17 the unnormalized
two-variable factor instead takes value \(L(0)^{-1}\)
at the origin. Omitting \(L(0)\) from \(D\) there adds
one power of \(L(0)\) for each pair when reassembling the
product. The exponent in \eqref{ib:corr-sum} satisfies
\[
     \alpha_2=0,\qquad \alpha_3=1,\qquad
     \alpha_{r+1}=2\alpha_r-\alpha_{r-1}+1 .
\]
This is the recursion of scan~18. For four and five
arguments the exponents are \(3,6\) and the numbers of
pairs are \(6,10\). The ten terms are written out in the
five-variable box on scan~19. The notation \(i\ne j\)
elsewhere can only give the same result if each pair
is used once. Reading it as ordered would double the
pair contribution. This count also determines the
exponent of \(L_{xy}\) in the four-variable calculation
without deciding whether the raised mark there has
been cancelled. The recurrence and initial values also
fix the leading coefficient at \(1/2\), independently of
the reading of the denominator in the substitution for
\(\alpha_3\). See \cite[S1, M1 and M4]{ib:57-square},
\cite[\S5.2]{ib:claude57} and
\cite[item 607]{ib:second-picard}.

Thus a symmetric rigidified line satisfies \([n]^*L=L^{n^2}\)
and one with \([-1]^*L=L^{-1}\) satisfies \([n]^*L=L^n\).
For \(n=3\) the first expression also gives
\([3]^*L=([2]^*L)^3L^{-3}\)
\cite[\emph{A third difference which vanishes}]{ib:booki}.
In the relative Picard group the map
\(a\mapsto[t_a^*L\,L^{-1}]\) is additive, since the base
factor \(L(a)L(0)^{-1}\) in this expression disappears
and \(D\) is biadditive. This is the translation form of
the theorem of the square \cite[Theorem 6.7]{ib:milne-storrs}.
If \(L\) belongs to \(P^\tau\), its pullback by addition
also belongs to \(P^\tau\). By Theorem~\ref{ib:corr-product}
the normalized pair factor \(D\) is then trivial on
\(A\times A\). Conversely triviality of \(D\) makes the
class translation invariant, hence algebraically trivial
on each geometric fibre \cite[7.21--7.23]{picard:AbelianVarieties}.
This explains why the homomorphism in the determinant
calculation below depends only on the N\'eron--Severi class.

\section{A determinant on a Picard torsor}
\label{ib:det-descent}

The diagonal of a smooth proper curve \(C/S\) gives a map
to \(\Pic^1_{C/S}\) even when \(C\) has no section. What can
one construct on the other components without first selecting
an origin? Grothendieck takes the determinant of cohomology of
a varying line. By comparing the answers for different choices
of origin he obtains a section of a product of three torsors
\cite[scans 2--6]{ib:montpellier59}. On scan~9 he predicts
that in the case of curves the section is the canonical class.
The degrees of the three factors add to \(2g-2\). The problem
is to compute the point of that degree.

For the comparison without an origin follow
\cite[An Albanese without an origin and The sign of a determinant
of cohomology]{ib:booki}. We begin with the correspondence
proposed on scan~21 and
worked out on scans 23--25, then return to the two signs on
scans 5 and 19--20. For the two passages and the changes of
notation compare \cite[scans 2--6, 18--25]{ib:reading59}.
The first comparison, in \cite[Sections 4.1 and 4.6]{ib:claude59},
computes the effect of changing the section of \(X\).
The distinction between pulling a line back by a translation
and moving its divisor occurs in the review
\cite[claim 669]{ib:signreview} and the argument
\cite[Section 8]{ib:signproofs}. Compare the Fourier transform
in Book~II, Tome~B
\cite[Chapter 28, Translation of a coordinate and descent on the torsor]{ib:fourier28}.
Here we include the case of a specified abelian scheme mapping
to the Picard functor.

\subsection{Evaluation and the Albanese torsor}
\label{ib:eval}

Let \(f\colon X\to S\) be proper, flat and finitely presented,
with \(\OO_S\to f_*\OO_X\) an isomorphism after arbitrary
change of base. Use the fppf topology. In particular \(\Pic_{X/S}\)
denotes a sheaf. A torsor may be an algebraic space. Write
\(B\) for an abelian scheme, \(A=B^\vee=\Pic^0_{B/S}\) for its
dual and take a homomorphism
\[
                   i\colon B\longrightarrow\Pic_{X/S}.
\]
The case \(B=\Pic^0_{X/S}\) will have a special role.
Here and below the superscript \(0\) specifies membership in
the identity component on all geometric fibres.

We recall the duality facts used in the argument. For an
abelian scheme the fibrewise numerically trivial part of the
Picard sheaf is the dual abelian scheme, and its formation
commutes with base change. See \cite[8.4, Theorem 5]{picard:BLR}
in the projective case and
\cite[Corollaries 4.5--4.7]{picard:LaurentSchroer} for the relative
statement. The Poincar\'e bundle is rigidified on the two zero
sections. Its evaluation map \(B\to A^\vee\) is an isomorphism.
Indeed this holds on geometric fibres by biduality
\cite[Theorem 7.9]{picard:AbelianVarieties}, and the fibre
criterion for isomorphisms applies to these flat finitely
presented schemes. We use this evaluation, with no inversion.

\begin{proposition}[The correspondence on scan 21]\label{ib:alb-pair}
To give \(i\) is equivalent to giving an \(A\)-torsor \(Q\)
with a morphism \(\psi\colon X\to Q\), up to unique
\(A\)-equivariant isomorphism respecting the morphism.
For a line \(W\) representing \(i\) on \(X\times_S B\)
one has
\begin{equation}\label{ib:eval-difference}
   \psi(y)-\psi(x)=d_i(x,y):=[W_y\otimes W_x^{-1}]
   \quad\text{in } A ,
\end{equation}
where subscripts denote restriction along sections of \(X\).
The formula is local over \(S\) and holds after every base change.
If \(B=\Pic^0_{X/S}\) is an abelian scheme and \(i\) is its
inclusion, every map from \(X\) to a torsor under an abelian
scheme factors uniquely through \(\psi\).
\end{proposition}

\begin{proof}
The hypothesis on functions gives nonempty geometrically
connected fibres. In particular \(X\to S\) itself supplies an
fppf cover on which there is a section \(x\). With \(x\)
fixed, a Picard class has a representative equipped with a
trivialization along \(x\), unique up to unique isomorphism
respecting this trivialization. Indeed, divide a local line
by the pullback of its fibre there. Local isomorphisms can
now be normalized and are then unique since every unit comes
from the base. So the descent is effective. This argument
applies also with base \(B\). It gives a line \(W(x)\) for
\(i\), trivialized along \(x\times B\) and also along
\(X\times0_B\), with the trivializations agreeing at the
intersection.

Viewed as a family of lines on \(B\), this gives a pointed
map
\[
                    (X,x)\longrightarrow(A,0).
\]
Indeed the image lies in the identity component on each
geometric fibre by connectedness. Conversely pull back the
normalized Poincar\'e bundle of \(A\times B\) along a pointed
map and the identity on \(B\). It gives the homomorphism
\(B=A^\vee\to\Pic_{X/S}\) by pullback. These operations are
inverse. To see the point about normalization, two lines
giving the same class on \(B\) over \(X\) can differ by a
line from \(X\), which is removed by trivializing at \(0_B\).
The trivialization along \(x\) then agrees by the condition
on functions for \(B/S\).

For another section \(y\) the new representing line is
\(W(x)\) divided by the pullback of its restriction along \(y\).
Thus the pointed map for \(y\) sends \(z\) to
\(d_i(x,z)-d_i(x,y)\). On triple overlaps the differences
satisfy
\[
                d_i(x,z)=d_i(x,y)+d_i(y,z).
\]
Glue copies of \(A\) by these changes of coordinates. The
resulting torsor and map satisfy \eqref{ib:eval-difference}.
Conversely use \(\psi(x)\) as origin in a given pair. Changing
the origin translates the pointed map, which leaves pullback
of classes in \(A^\vee\) unchanged. This follows from
translation invariance of algebraically trivial line classes,
also over an arbitrary base
\cite[Corollary 4.7]{picard:LaurentSchroer}.
The resulting \(i\) therefore descends. An equivariant
automorphism fixing \(\psi(x)\) is the identity.

More precisely, let a second pair with group \(H\) correspond
to \(j\colon H^\vee\to\Pic_{X/S}\). A factorization by a map
of torsors with linear part \(\alpha\colon A\to H\) exists
exactly when
\[
                            j=i\circ\alpha^\vee .
\]
This follows from the pointed correspondence, and the map
is unique for this \(\alpha\) since its value at \(\psi(x)\)
is prescribed. Every morphism of the underlying torsors has
such a linear part, by rigidity after choosing origins
\cite[Proposition 5.4]{picard:LaurentSchroer}.
For the inclusion \(i\) in the last assertion of the proposition,
\(j\) factors through \(B\) by geometric connectedness, and
biduality gives a unique \(\alpha\).
\end{proof}

This is the first choice on scan~23. Taking the inverse in
\eqref{ib:eval-difference} replaces \(Q\) by its inverse and
changes the identification of its group of translations by
\(-1_A\). For the more general Albanese criterion of Laurent
and Schr\"oer \cite[Theorem 10.2, proof on pp.~30--33]{picard:LaurentSchroer},
one asks for a family of maximal abelian subvarieties of
\(\Pic^\tau_{X/S}\). In the setting of that theorem this suffices
even when the full identity component fails to be an abelian
scheme. Their construction also uses the classifying map of a
Poincar\'e sheaf and descent. With an arbitrary \(i\) the
factorization criterion above is essential. For example \(i=0\)
gives a constant pointed map. For the further question on scan~23 about
arbitrary commutative groups, Proposition~\ref{ib:alb-commutative}
treats finite type targets over a field.
Theorem~\ref{ib:alb-maximal} supplies the finite-order argument
from cote~57, scans 61--62. For the use of
this correspondence in \cite[\S\S1.7.2--1.7.4]{picard:ACM}
see \S\ref{ib:torsor-full}, especially Example~\ref{ib:real-torsor}
and the descent argument following it.

\subsection{Two changes of origin}
\label{ib:det-origins}

Take a \(B\)-torsor \(P\) and a map \(u\colon P\to\Pic_{X/S}\)
satisfying \(u(p+b)=u(p)+i(b)\). In the principal example
\(P=\Pic^\delta_{X/S}\) is the inverse image of a section
\(\delta\) of the quotient sheaf
\(\NS_{X/S}=\Pic_{X/S}/\Pic^0_{X/S}\), and \(B=\Pic^0_{X/S}\).
The more general data are those of scan~21.

Locally choose \(x\in X\) and \(p\in P\), and let \(L_x(p)\)
be the representative of \(u(p)\) rigidified at \(x\). Write
\(p_X,p_B\) for the projections of \(X\times_S B\). Form
\begin{equation}\label{ib:det-family}
\begin{split}
 K_x(p)&=Rp_{B*}\bigl(p_X^*L_x(p)\otimes W(x)\bigr),\\
 M_x(p)&=\det K_x(p),\qquad \ell_x(p)=[M_x(p)]\in\Pic_{B/S}.
\end{split}
\end{equation}
The line inside the parentheses, as a family over \(B\), is
the rigidified line of class \(u(p+b)\) at \(b\). When one
works on the component \(P\) itself it is the family on that
component in the coordinates given by \(p\). Accordingly we
use the determinant \(M\) of scan~2 for the restriction in
the last line of scan~4, where the letter looks like \(L\)
\cite[first reading, S1]{ib:reading59}.

Here is the finiteness input left in the margin of scan~2.
The complex is perfect and its formation commutes with arbitrary
derived pullback, using ordinary base change of the family.
Indeed \(p_B\) is proper, flat and finitely presented and
the integrand is invertible
\cite[Lemmas 36.30.1 and 36.30.4]{picard:Stacks}.
We take the ordinary alternating determinant. For a finite
locally free complex \(K^\bullet\) and a line \(N\) this gives
\[
  \det K=\bigotimes_j(\det K^j)^{(-1)^j},\qquad
  \det(K\otimes N)=\det K\otimes N^{\rk K},
  \qquad \rk K=\sum_j(-1)^j\rk K^j .
\]
In particular the exponent of a scalar is the virtual rank.
Locally a bounded acyclic complex of vector bundles splits
into successive pairs, with the determinants of the boundaries
cancelling. Applied to the cone of a quasi-isomorphism this
identifies the lines from different resolutions. We use
the gluing, base change and additivity for short exact sequences
of complexes in Knudsen and Mumford
\cite[Propositions 3--4, Definition 4 and Theorem 2, pp.~38--43]{ib:km-det}.
The signs of the commutativity constraint are those of graded
lines. Where we take determinants after direct image of a short
exact sequence, the sequence can be resolved by a degreewise
split short exact sequence of injective complexes. Thus there
is a specified exact sequence of complexes after direct image.
This avoids any requirement of functorial additivity for
arbitrary triangles in the derived category over a nonreduced
base \cite[p.~44]{ib:km-det}.

Write \(\chi\) for the virtual rank in \eqref{ib:det-family}.
It is locally constant and pulled back from the base, by
connectedness of the fibres of \(B\) and evaluation at zero.
It is the Euler characteristic of \(L_x(p)\) on the fibres.
For a line \(M\) on \(B\) put
\[
 h_M(b)=[t_b^*M\otimes M^{-1}],\qquad t_b(z)=z+b .
\]
This takes values in \(A\), since the translating parameter
moves in a geometrically connected group. Translation on
\(A\) in the sense of pullback of line classes is trivial.
Consequently \(h_M(b+c)=h_M(b)+h_M(c)\), and \(h_M\) depends
only on the class of \(M\) in \(\NS_{B/S}\). This is the
theorem of the square in relative Picard notation
\cite[2.15--2.19]{ib:av-line},
\cite[Corollary 4.7]{picard:LaurentSchroer}.

For torsors we use addition for contracted product and \(h_*P\)
for change of group. Our convention is
\((p+b,a)\sim(p,a+h(b))\) in \(h_*P\). The image of \(p\)
is denoted by \(h_*p\). In particular \(\chi Q\) means
pushout along multiplication by \(\chi\), including when
\(\chi\) is zero or negative.

\begin{theorem}[Descent of the determinant section]\label{ib:det-section}
The integer \(\chi\) and the image \(\mu\) of \(\ell_x(p)\)
in \(\NS_{B/S}\) descend to \(S\). Put
\(R=\Pic^\mu_{B/S}\) and \(h=h_{M_x(p)}\colon B\to A\).
With the convention \eqref{ib:eval-difference},
\begin{equation}\label{ib:det-differences}
\begin{aligned}
 \ell_y(p)-\ell_x(p)&=-\chi\,d_i(x,y),\\
 \ell_x(p+b)-\ell_x(p)&=h(b).
\end{aligned}
\end{equation}
There is a canonical section of the \(A\)-torsor
\begin{equation}\label{ib:det-sum}
       R+\chi Q-h_*P,\qquad
       \sigma=\ell_x(p)+\chi\psi(x)-h_*p .
\end{equation}
It commutes with change of base. With the natural identification
of N\'eron--Severi sheaves for \(P\) and \(B\), the component
\(\Pic^\mu_{P/S}\) is \(R-h_*P\).
\end{theorem}

\begin{proof}
For the first change of origin divide \(L_x(p)\) by the line
\(y^*L_x(p)\) pulled back from the base, and divide \(W(x)\)
by \(W(x)_y\) pulled back from \(B\). The first division has
no effect in \(\Pic_{B/S}\). For the second, the projection
formula gives \(W(x)_y^{-\chi}\) in the determinant. This
proves the first equality and leaves the rank unchanged.
In particular the change of normalization of \(L\) is made
only once, regardless of the uncertain prime in the product
on scan~18 \cite[second reading, M3]{ib:reading59}.

For the second change, at a variable \(z\) in \(B\) the
family for \(p+b\) represents
\(u(p)+i(b+z)\). By uniqueness with the rigidification at \(x\)
it is the pullback of the old family by \(1\times t_b\).
Consequently
\[
      K_x(p+b)\simeq t_b^*K_x(p),\qquad
      M_x(p+b)\simeq t_b^*M_x(p).
\]
This proves the second equality. Both changes leave \(\mu\)
and \(\chi\) unchanged, so they and \(h\) descend. On an
overlap with the choices \(y,p+b\) the three terms of
\(\sigma\) change by
\[
             -\chi d_i(x,y)+h(b),\qquad
              \chi d_i(x,y),\qquad -h(b).
\]
They cancel on every overlap, compatibly on triple overlaps
by the cocycle for \(d_i\) and additivity of \(h\).
This gives a section, including its value, which the vanishing
of a class in \(H^1(S,A)\) alone would not give. Equivalently
\(\ell_x(p)-h_*p\) factors through \(\psi\) by a map of torsors
with linear part \(-\chi\).

For the last assertion let \(j_p\colon B\to P\) send \(z\)
to \(p+z\). If \(D\) is a line class on \(P\), then
\[
                      j_{p+b}^*D=t_b^*j_p^*D .
\]
This both identifies the N\'eron--Severi sheaves and shows
that the coordinates of a fixed \(D\) in the component \(\mu\)
differ by \(+h(b)\). Thus \(D\mapsto j_p^*D-h_*p\) is
independent of \(p\) and is an isomorphism fppf locally,
hence globally. In the opposite direction the class \(M\)
in coordinates at \(p+b\) is represented at \(p\) by
\(t_{-b}^*M\). This is the minus sign of the twist. Compare
\cite[p.~18, formula (2)]{picard:LaurentSchroer}.
\end{proof}

The line in \((**)\) on scan~19 has an uncertain sign.
The argument on scan~20 uses convolution with the sheaf of
the point \(-b\). Under addition this is direct image by
\(t_{-b}\), hence pullback by \(t_b\), exactly as in
Mukai's formula \cite[p.~158, (3.1)]{ib:mukai81} for tensoring
the input of the Poincar\'e transform by a degree-zero line.
The support moves by \(-b\). Thus with the convention
\(\widetilde\mu(b)=[t_{-b}^*M\otimes M^{-1}]\) of translation
of divisors by their images, \(\widetilde\mu=-h\), the second
line of \eqref{ib:det-differences} reads
\(-\widetilde\mu(b)\), and the last factor in the box on
scan~5 reads \(+\widetilde\mu_*P\). This reconciles the two
computations without resolving a stroke of the pen.

For \(B=\Pic^0_{X/S}\) the construction yields the map of
sheaves \(\varphi\colon\NS_{X/S}\to\NS_{B/S}\),
\(\delta\mapsto\mu\), asked for on scan~3. The proof of
descent uses the component as a torsor and makes no additivity
assertion about \(\delta\). Even for a specified \(i\) one
can compare different representatives of a class \(\delta\).
On a geometric fibre a family of representatives varying in
the connected Picard component gives a family of determinants
on \(B\), after choosing a point of \(X\) to rigidify them.
The Euler characteristic is constant there and their classes
differ by elements of \(\Pic^0_B\). For general bases membership
in \(\Pic^0_{B/S}\) is tested on the geometric fibres, so the
same conclusion holds for the relative classes. Here one uses
the Picard scheme of the proper scheme over the geometric field,
as in \cite[8.2, Theorem 3]{picard:BLR}. The point
\(\sigma\) in \eqref{ib:det-sum} still uses the specified
equivariant \(P\to\Pic_{X/S}\).

\subsection{The section in degree \texorpdfstring{\(2g-2\)}{2g minus 2}}
\label{ib:curve-canonical}

Let \(C/S\) be a smooth proper family of geometrically
connected curves of genus \(g\). Write \(\omega=\Omega^1_{C/S}\),
\(P^d=\Pic^d_{C/S}\), \(J=P^0\) and \(A=J^\vee\). We take
\(B=J\), \(P=P^d\), with the natural inclusions. Write
\[
  a_x\colon C\longrightarrow J,\qquad y\longmapsto[\OO_C(y-x)]
\]
when a section \(x\) has been chosen. We use \(\lambda_\Theta\)
for the positive principal polarization, with
\(\lambda_\Theta(b)=[t_b^*\OO(\Theta)\otimes\OO(-\Theta)]\).
On geometric fibres one may take any translate of the
classical theta divisor. For genus zero the Jacobian and its
dual are zero and the homomorphisms below are the unique ones.

For the general subject of determinant bundles and the
principal polarization see also Polishchuk
\cite[Chapter~17, pp.~220--234]{ib:pol17}. The sign in the
calculation below is fixed by the displayed choices of
\(a_x\) and \(\lambda_\Theta\).

There are two appearances of the canonical class in cote~59.
The question on scan~9 concerns the determinant in \emph{every}
degree \(d\). The assertion on scan~28 concerns the symmetry of
the theta divisor, in degree \(g-1\). Compare the argument from
universal curves proposed in
\cite[Section 4.2]{ib:claude59} with the symmetry calculation
in \cite[Part G, G3]{ib:picard-study}. We compute the former
section directly. The method is the determinant comparison
along the diagonal used by Esteves, Gagn\'e and Kleiman
\cite[pp.~4--8, Proposition 2.2, (2.2.1)--(2.2.2)]{ib:egk}
for a right inverse to Abel pullback. They credit Breen with
the determinant construction. Their map uses the \emph{ideal}
of the diagonal and their ratio cancels factors independent
of a degree-zero parameter. For \(a_x\) we must add the diagonal
and keep the factors that determine a point of a torsor.

\Needspace{7\baselineskip}
\begin{lemma}[Pullback of the determinant]\label{ib:det-diagonal}
If \(L\) represents a degree-\(d\) class and
\(\chi=1-g+d\), then in \(\Pic_{C/S}\)
\begin{equation}\label{ib:det-absolute}
  a_x^*M_x(L)=
       L\otimes\omega^{-1}\otimes\OO_C(-(\chi+1)x).
\end{equation}
In particular the degree on the right is \(-g\).
For \(h=h_{M_x(L)}\) one has \(a_x^*h=1_J\).
\end{lemma}

\begin{proof}
Divide \(L\) by its fibre along \(x\) if needed. This changes
only a line from \(S\). Write \(p_1,p_2\) for the projections
of \(C\times_S C\) and \(\Delta\) for the diagonal. Up to
a line from \(S\),
\[
 (1\times a_x)^*W(x)
    =\OO(\Delta)\otimes p_1^*\OO_C(-x)\otimes p_2^*\OO_C(-x).
\]
Indeed the first two factors give the class \([y-x]\)
over the variable \(y\) on the second curve. Restricting
to \(x\) in the first factor gives \(\OO_C(x)\) up to a
line from \(S\), explaining the third factor.

Set \(V=p_1^*(L(-x))\). In the sequence
\[
  0\longrightarrow V\longrightarrow V(\Delta)
    \longrightarrow \Delta_*\bigl(L(-x)\otimes\omega^{-1}\bigr)
    \longrightarrow0
\]
the last line uses the normal bundle of the diagonal, dual
to \(\mathcal I_\Delta/\mathcal I_\Delta^2=\Omega^1_{C/S}\).
Under \(Rp_{2*}\) the first term comes from \(S\), and the last
term gives the indicated line in degree zero. Thus in the
relative Picard group the determinant of the middle term is
\(L(-x)\otimes\omega^{-1}\). Its virtual rank is \(\chi\)
by Riemann--Roch. Restoring \(p_2^*\OO_C(-x)\) contributes
\(\OO_C(-\chi x)\). Base change for \eqref{ib:det-family}
now gives \eqref{ib:det-absolute}. Its degree is
\(d-(2g-2)-(\chi+1)=-g\). Taking the ratio for \(L\otimes b\)
and \(L\), and using \eqref{ib:det-differences}, gives
\(a_x^*h(b)=b\) for the universal degree-zero parameter \(b\).
\end{proof}

\begin{corollary}[The two maps from the Jacobian to its dual]\label{ib:det-abel}
With the sign of scan~23, the map \(c\) of scan~24 takes
\([y-x]\) to \(d_i(x,y)\) and satisfies
\[
                  c=h=(a_x^*)^{-1}=-\lambda_\Theta .
\]
In particular the determinant class \(\mu\) is the negative
theta class.
\end{corollary}

\begin{proof}
The preceding lemma splits \(a_x^*\colon A\to J\). Its section
\(h\) is a closed immersion of abelian schemes of the same
relative dimension, hence an isomorphism. Indeed on a geometric
fibre the image fills the irreducible reduced target by dimension,
and the fibre criterion applies. Restricting the normalized
diagonal line to \(y\) in the first variable gives
\(a_x^*d_i(x,y)=[y-x]\). Consequently the isomorphism \(h\)
identifies the degree-one Abel map \(y\mapsto[\OO_C(y)]\)
with \(\psi\), using \([\OO_C(x)]\) and \(\psi(x)\) as origins.
This proves the asserted Albanese property on scan~24 and
identifies \(c\).

For the polarization sign use
\cite[Theorem 6.6, Lemmas 6.8--6.9 and Remark 6.10(c)]{ib:milne-jac},
\cite[p.~138]{ib:cais}. On a geometric fibre, pullback of
the divisorial correspondence of the positive theta bundle
by the Abel map in one variable and inversion in the other
gives the normalized universal line. This says
\(a_x^*\lambda_\Theta=-1_J\) in our coordinates. Equivalently
\(-h\) is a principal polarization on every fibre, hence is the
relative canonical polarization. The map from the N\'eron--Severi
group of an abelian variety to homomorphisms to its dual is
injective, since the translation-invariant classes are precisely
the algebraically trivial ones
\cite[7.21--7.23]{picard:AbelianVarieties}. This identifies \(\mu\) fibrewise
and therefore in the quotient sheaf.

There is no loss of infinitesimal information in comparing
homomorphisms here. If the difference of two homomorphisms
of abelian schemes is zero on a geometric fibre, its image
over a neighbourhood of that base point lies in an affine
open containing the origin of the fibre. Indeed remove the
closed image of the complement of its inverse image, using
properness. Over an affine neighbourhood the difference
then factors through the base by the condition on global
functions, and is zero by evaluation at the origin. Compare
\cite[Chapter 28, The curve sign]{ib:fourier28} and
\cite[Part G, G3]{ib:picard-study}.
\end{proof}

The \(c\) used to transport torsors on scan~9 is introduced
there by the \emph{positive} theta divisor. In contrast, the
\(c\) on scan~24 is specified by evaluation. The question and
tentative negative answer on the latter sheet are followed on
scan~25 by the beginning of a calculation on a divisor
difference. With our convention for pullback the two maps
are opposites. In reading the expression \(t.\Theta-\Theta\)
on scan~24 one should also specify whether \(t.\Theta\)
denotes pullback or image. Image translation would reverse
the homomorphism attached to the divisor. We now use the positive polarization for
transport, as on scan~9.

\Needspace{10\baselineskip}
\begin{theorem}[The determinant section of a curve]\label{ib:det-omega}
Transport \eqref{ib:det-sum} by
\(\lambda_\Theta^{-1}\colon A\to J\). Under the following
identifications its section is \([\omega]\) for every \(d\).
\[
\begin{array}{c|c|c}
 \text{torsor under }A&\text{torsor under }J
               &\text{map on local points}\\ \hline
 Q &P^{-1}&\psi(x)\longmapsto [\OO_C(-x)]\\
 R=\Pic^{-\Theta}_{J/S}&P^{g-1}
            &D\longmapsto (a_x^*D)^{-1}(-x)\\
 -h_*P^d &P^d &(-h)_*[L]\longmapsto[L]
\end{array}
\]
The three factors \(\chi Q,R,-h_*P^d\) thus have sum
\(P^{g-1-d}+P^{g-1}+P^d=P^{2g-2}\).
\end{theorem}

\begin{proof}
On degree-zero classes \(\lambda_\Theta^{-1}=-a_x^*\).
The first line of the table is therefore compatible with
changing \(x\), by the evaluation formula in the corollary.
The last line uses \(-h=\lambda_\Theta\).

In the middle line the degree is \(g-1\) by
Lemma~\ref{ib:det-diagonal}, since \(D\) differs locally from
\(M_x(L)\) by a degree-zero class on \(J\). Its linear part
is \(-a_x^*\). To check independence of \(x\), put \(b=[y-x]\).
Then \(a_y=t_{-b}a_x\), and hence
\[
             a_y^*D-a_x^*D=a_x^*h(-b)=-b.
\]
The change on inverting is \(+b\), cancelled by replacing
\(-x\) by \(-y\). All three rows are therefore well defined
isomorphisms of torsors with the indicated change of group.

For the determinant itself the middle row gives
\[
       (a_x^*M_x(L))^{-1}(-x)=\omega\otimes L^{-1}(\chi x).
\]
The product of the three local values of \(\sigma\) in their
order on scan~9 is
\[
       \OO_C(-\chi x)\otimes
       \bigl(\omega\otimes L^{-1}(\chi x)\bigr)\otimes L
             =\omega .
\]
This is an equality of relative line classes, even when the
chosen degree-\(d\) line exists only locally. It descends
on \(S\) and is compatible with every change of base.
\end{proof}

To relate the middle row to the theta divisor, put
\(N=L(-\chi x)\), of degree \(g-1\). Adding \(x\) to a line
changes the determinant by the fibre of the new line at \(x\)
tensored with \(W(x)_x\), by the exact sequence of the divisor
\(x\). The latter factor is trivial and the former comes from
\(S\). Repeating in either direction gives
\([M_x(L)]=[M_x(N)]\). In degree \(g-1\) the determinant of
the differential of a local two-term complex of equal ranks
lies in the \emph{inverse} of our alternating determinant.
It vanishes where the varying line has a section. Thus the
divisor convention uses \(M_x(N)^{-1}\) for the theta line.
Compare the determinant ratio and the divisor description in
\cite[Proposition 2.2 and Remark 2.4]{ib:egk}, keeping the
choice of determinant explicit. Our map sends \(M_x(N)\)
to \(\omega\otimes N^{-1}\). By duality this class lies on
theta exactly when \(N\) does. In particular it is the
involution of the degree-\((g-1)\) component that enters the
second construction of the canonical point.

In genus one the formula gives the zero class in \(P^0\),
since the evaluation of relative differentials identifies
\(\omega\) with a line from the base. This does not make
\(\OO_C(x)\) trivial in \(P^1\). In genus zero there need not
be a global section \(x\), but the calculation over a splitting
cover still gives the canonical class in \(P^{-2}\).

\subsection{The sign in the cohomology calculation}
\label{ib:det-mixed}

Why does the calculation on scans 8--9 give the opposite
class? We spell out the passage to the mixed term, as in
\cite[first reading, M3--M4 and R1]{ib:reading59} and
\cite[Section 4.2]{ib:claude59}. The positive sign on the
page is retained in the diplomatic reading
\cite[entry 669]{ib:ink59}.

Work first with a smooth projective geometrically connected
\(X\) of dimension \(n\geq1\) over an algebraically closed
field. Use rational \(\ell\)-adic cohomology for \(\ell\)
invertible in the field and suppress Tate twists by a choice
of generator. Write \(D=c_1(W(x))\) and
\[
  \operatorname{td}(T_X)\exp(c_1(L))=\sum_{i=0}^n a_i,
                    \qquad a_i\in H^{2i}(X).
\]
The two rigidifications kill the two pure parts of \(D\),
so \(D\in H^1(X)\otimes H^1(B)\). Only this bidegree is
needed. For a general \(i\colon B\to\Pic_{X/S}\) the resulting
pairing need not be perfect, as the zero homomorphism shows.

Apply Grothendieck--Riemann--Roch to \(p_B\) and the line
in \eqref{ib:det-family}
\cite[Section 7, pp.~113--115, and the projection and immersion
arguments on pp.~118--119 and 129--131]{ib:borel-serre}.
The Todd factor of \(B\) cancels by the projection formula.
The first Chern class of a perfect complex is that of its
alternating determinant, by taking a resolution. The term
\(p_X^*a_i D^j/j!\) has bidegree \((2i+j,j)\), hence the
only contribution to this class has \(2i+j=2n\) and \(j=2\).
Consequently
\begin{equation}\label{ib:det-rr}
        c_1(M_x(L))=\tfrac12 p_{B*}\bigl(p_X^*a_{n-1}D^2\bigr).
\end{equation}
This use of the formula needs neither the proposed extension
to local complete intersections on scan~7 nor a pure-degree
assertion about the entire Chow correspondence on scan~10.

Take \(X=C\), \(B=J\). Then \(a_0=1\). Write \(e_i,f_i\)
for a symplectic basis on \(C\), with \(e_i f_j=\delta_{ij}\eta\)
and \(\int_C\eta=1\), and use \(E_i,F_i\) on \(J\) pulling
back to \(e_i,f_i\) along \(a_x\). Pullback on \(H^1\) is
an isomorphism by the Kummer sequence and
Corollary~\ref{ib:det-abel}. On \(C\times C\) the normalized
diagonal acts as the identity on \(H^1(C)\). Its mixed
class is therefore
\[
     \sum_i(f_i\otimes e_i-e_i\otimes f_i).
\]
Indeed, multiply on the left by the pullback of \(e_j\) or
\(f_j\) from the first curve and integrate over that curve.
The two answers are \(e_j\) and \(f_j\), respectively.
The nondegenerate pairing determines the tensor. Thus
\[
\begin{split}
 D&=\sum_i(f_i\otimes E_i-e_i\otimes F_i),\\
 D^2&=-2\eta\otimes\sum_i E_iF_i,\qquad
 c_1(M_x(L))=-\sum_i E_iF_i .
\end{split}
\]
For instance the product of \(f_i\otimes E_i\) with
\(-e_i\otimes F_i\) is \(f_i e_i\otimes E_iF_i\), the two
minus signs from the coefficient and the graded product
having cancelled. With a plus between the summands of the
mixed tensor one obtains the positive square of scan~9.
The relative sign between the two summands matters.
Negating the whole tensor, as suggested in
\cite[Section 4.2(c)]{ib:claude59}, leaves its square unchanged.

For an elliptic curve this can also be seen without a basis
\cite[reading of cote 59, scans 8--13]{ib:booki},
\cite[F116]{ib:integration-i}.
On the square of the curve write the normalized diagonal as
\(\Delta-H-V\) with \(H,V\) the two coordinate curves.
The three self-intersections vanish, including that of
\(\Delta\) since the tangent bundle is trivial. The pairwise
intersections have degree one. The square has degree \(-2\),
so the degree of the ordinary determinant is \(-1\), as in
Lemma~\ref{ib:det-diagonal}. One can even read off
the line. The proof of Proposition~\ref{ib:chow-products}
gives \(Rp_{B*}\mathcal P\simeq k(0)[-1]\) here.
Resolve \(k(0)\) by \(\OO(-0)\to\OO\). The shift inverts
the determinant, giving \(\OO(-0)\).

\section{A complex as coefficient}
\label{ib:det-coefficient}

On scans 15--17 of \cite{ib:montpellier59} Grothendieck puts
a complex \(F\) into the determinant. Two different additions
occur. One is addition of complexes in a Grothendieck group.
The other is tensor product of the varying lines in
\(\Pic_{X/S}\). They lead to different rules, even for an
elliptic curve. We first keep the coefficient in the descent
calculation, then compare the section for \(F\) with the
one for the structure sheaf, as proposed at the foot of
scan~16.

\subsection{Which variable is additive?}

Keep the hypotheses of Theorem~\ref{ib:det-section}.
Suppose \(F\) is perfect relative to \(S\), that is,
pseudo-coherent on \(X\) and locally of finite Tor dimension
over \(S\). Define \(K_{F,x}(p)\) and \(M_{F,x}(p)\) by
inserting \(\mathbf Lp_X^*F\) as a derived tensor factor
inside \eqref{ib:det-family}. Write \(\chi_F,\mu_F,h_F,R_F\)
and \(\sigma_F\) for the corresponding rank, class,
homomorphism, component and section.

\begin{proposition}[Additivity in the coefficient]\label{ib:det-k}
The construction of Theorem~\ref{ib:det-section} applies
with these substitutions. For a distinguished triangle
\(F'\to F\to F''\to F'[1]\) of relatively perfect complexes,
\[
 \chi_F=\chi_{F'}+\chi_{F''},\qquad
 \mu_F=\mu_{F'}+\mu_{F''},\qquad h_F=h_{F'}+h_{F''}.
\]
Tensor product identifies \(R_{F'}+R_{F''}\) with \(R_F\).
Under the induced isomorphism of the torsors
in \eqref{ib:det-sum} one has
\(\sigma_F=\sigma_{F'}+\sigma_{F''}\).
\end{proposition}

\begin{proof}
Relative perfection is preserved under derived base change
and tensoring with a line. Proper flat direct image in our
finitely presented situation gives a perfect complex on the
target, compatibly with arbitrary base change
\cite[Definition 36.35.1 and Lemmas 36.35.4--6, 36.35.10]{picard:Stacks}.
For the last assertion one can work over an affine base,
descend the morphism and the relatively perfect complex to
a noetherian stage, and use proper coherence and finite Tor
dimension there. The descent of the complex with its relative
perfection is the content of Lemma~36.35.9 of the same reference.
The base-change map is an isomorphism by Tor independence,
since the morphism is flat.

The two changes of origin act on the varying line exactly
as before. The coefficient is pulled back from \(X\) and
is unaffected by translation in \(B\). Only the rank in the
projection formula changes. Apply derived tensor product and
derived direct image to the triangle. For the resulting perfect
complexes the rank and the \emph{class} of the determinant
are additive. Indeed represent the triangle by a mapping cone
and use the short exact sequence of complexes with subcomplex
the target of the map and quotient its shifted source.
Shifting inverts the determinant. No choice of a functorial
isomorphism for all triangles is needed to obtain an equality
in the Picard group. This proves the three identities and
gives the equality of the local representatives of the
sections, which descends by \eqref{ib:det-differences}.
\end{proof}

Thus one can work in the Grothendieck group of relatively
perfect complexes for fixed \(p\). For fixed \(F\), replacing
\(L\) by \(L\otimes L'\) has the effect of replacing \(F\)
by \(F\otimes L'\), as at the end of scan~15. It does not
in general add the answers for \(L\) and \(L'\). For instance
with \(F=\OO_C\) the class \(\mu(d)\) on the Jacobian of
a curve of positive genus is the same nonzero class
\(-[\Theta]\) in every degree, even at zero. Thus the
assignment on scan~17 is a morphism of functors with the
equivariance in \eqref{ib:det-differences}. The unshifted
map of lines there already fails to carry zero to zero
\cite[reading of cote 59, scans 14--18]{ib:booki}.
We take the Picard functor of \(X/S\) as domain for the
second argument, as in the margin and following calculation
\cite[second reading, S17]{ib:reading59}.

\subsection{The coefficient on a curve}
\label{ib:det-curve-coeff}

Let \(C/S\) be as in Lemma~\ref{ib:det-diagonal}. On a smooth
curve a relatively perfect \(F\) is perfect on \(C\).
Indeed, work on an affine chart \(\operatorname{Spec}T\) over
\(\operatorname{Spec}R\), and denote the corresponding complex
also by \(F\). For any \(T\)-module \(V\),
\[
 F\otimes_T^{\mathbf L}V
   \simeq T\otimes_{T\otimes_R T}^{\mathbf L}
                 (F\otimes_R^{\mathbf L} V).
\]
To see this take bounded above free resolutions over \(T\)
of the two factors. Their exterior product resolves the
derived product over \(R\) since \(T\) is flat over \(R\),
and restriction to the diagonal gives the left side.
The diagonal is a regular immersion of codimension one.
Thus a uniform local Tor bound over \(R\) gives one over
\(T\), losing at most one degree. Pseudo-coherence then
gives perfection, by truncating a bounded above finite free
resolution once the last syzygy is flat and finitely presented.

Write \(\rho\) for the virtual rank, \(D_F=\det F\) and
\(c=\deg D_F\), working on parts of the base where these
integers are constant. On the curve the virtual rank comes
from the base by geometric connectedness, and the degree
is locally constant. The following comparison keeps the
point in the component of degree \(c\).

\begin{theorem}[Recovering the coefficient line]\label{ib:det-rank}
For a degree-\(d\) Picard class, with \(\chi=1-g+d\), one has
\[
        \chi_F=\rho\chi+c,\qquad
        \mu_F=-\rho[\Theta],\qquad h_F=\rho h .
\]
Under the canonical cancellation of \(R_F-\rho R\) and
of the terms involving \(P^d\), the difference
\(\sigma_F-\rho\sigma\) is a section of \(cQ\).
Transport \(Q\) to \(P^1\) by the evaluation isomorphism
\(h^{-1}=a_x^*\), carrying \(\psi(x)\) to \([\OO_C(x)]\).
Then
\[
             \sigma_F-\rho\sigma=[D_F]\quad\text{in }P^c(S).
\]
Transport by the positive polarization instead gives
\([D_F^{-1}]\) in \(P^{-c}(S)\).
\end{theorem}

\begin{proof}
For the rank it suffices to work on a geometric fibre.
The Euler characteristic of a vector bundle is its degree
plus its rank times \(1-g\). This follows from Riemann--Roch
for a line by filtering the bundle by subbundles with line
quotients, successively saturating a line in the generic
fibre. A perfect complex on the projective smooth fibre admits
a bounded vector bundle resolution. Taking the alternating
sum and using \(\det(F\otimes L)=D_F\otimes L^\rho\) gives
the stated rank.

For the determinant, tensor the diagonal sequence in
Lemma~\ref{ib:det-diagonal} in the derived sense with
\(\mathbf Lp_1^*F\). The first term again contributes only
a line from \(S\). The last term now contributes
\[
  \det(F\otimes L(-x)\otimes\omega^{-1})
           =D_F\otimes(L(-x)\otimes\omega^{-1})^\rho .
\]
Restoring the second normalization yields
\begin{equation}\label{ib:det-coeff-absolute}
  a_x^*M_{F,x}(L)=D_F\otimes
     (L\otimes\omega^{-1})^\rho
       \otimes\OO_C(-(\chi_F+\rho)x)
       \quad\text{in }\Pic_{C/S}.
\end{equation}
Taking the ratio for \(L\otimes b\) and \(L\) gives
\(a_x^*h_F(b)=\rho b\), hence \(h_F=\rho h\) and
\(\mu_F=\rho\mu\) by the injectivity used in
Corollary~\ref{ib:det-abel}.

In \eqref{ib:det-sum} the \(P^d\) terms now cancel, and
taking the quotient of line classes identifies
\(R_F-\rho R\) with \(\Pic^0_{J/S}=A\), the trivial torsor.
The remaining local value is
\[
  [M_{F,x}(L)\otimes M_x(L)^{-\rho}]+c\psi(x).
\]
The first term pulls back by \(a_x\) to \(D_F(-cx)\)
by \eqref{ib:det-absolute} and \eqref{ib:det-coeff-absolute}.
The second restores \(cx\). This proves the claimed formula
with the evaluation convention. The positive polarization
has the opposite sign by Corollary~\ref{ib:det-abel}.
\end{proof}

On scan~16 the displayed product starts with a rank letter
and continues with constant term one. The two boxes give
the rank-one dependence on \(F\). Indeed, on a geometric
fibre, writing \(\gamma=c_1(D_F)\) and \(\delta=c_1(L)\),
\[
 (1+\delta)(\rho+\gamma)
        \bigl(1-\tfrac12 c_1(\omega)\bigr)
   =\rho+\gamma+\rho\delta-\tfrac{\rho}{2}c_1(\omega).
\]
The Todd contribution has degree \(\rho(1-g)\).
In \eqref{ib:det-rr} the degree-zero factor is now \(\rho\).
For \(F=\OO_C^{\oplus2}\) on an elliptic curve and \(d=1\)
one obtains Euler characteristic two and determinant of degree
\(-2\). The sign on the theta class is a separate matter
from the missing rank. At the other extreme the zero complex
gives \(K_{F,x}=0\) and a trivial determinant, even in
genus one and degree one. This is the test in
\cite[reading of cote 59, scans 14--18]{ib:booki}. See
\cite[second reading, S16 and M1]{ib:reading59},
\cite[Section 4.5]{ib:claude59},
\cite[Section 8]{ib:signproofs} and
\cite[The sign of a determinant of cohomology]{ib:booki}.
The diplomatic text keeps the ones on the page
\cite[entry 674]{ib:ink59}.

\subsection{The range of Riemann--Roch}
\label{ib:det-lci}

For the abelian variety of scan~17 the tangent bundle is
trivial. Over a geometric field write
\(\operatorname{ch}(L\otimes F)=\sum_{j=0}^n a_j\),
where \(n=\dim X\geq1\). Retain \(a_0\), which is needed
already for \(n=1\). In rational cohomology the bidegree
calculation of \eqref{ib:det-rr} gives
\[
     \chi_F=\int_X a_n,\qquad
     c_1(M_{F,x}(L))=\tfrac12 p_{B*}(p_X^*a_{n-1}D^2).
\]
This is a computation of the two indicated components.
It uses no assertion that the full transform in the rational
Chow ring interchanges ordinary codimensions.

There are two qualifications to the local complete intersection
calculation on scans 7 and 16. For a projective local complete
intersection \(X\) of constant virtual dimension over a
geometric field and a complex \(F\) perfect on \(X\), one
can use Berthelot's formulation of Grothendieck--Riemann--Roch
\cite[Expos\'e VIII, Theorem 3.6, p.~485]{ib:bert-rr}
(English text \cite[Expos\'e VIII, 3.6]{ib:bert-reading}).
The projection \(p_B\) is then a projective complete
intersection morphism with quasi-compact target admitting
an ample line bundle. With the graded pushforward of that
theorem, in the rational graded group for the gamma filtration
one has
\[
 \operatorname{ch}(K_{F,x}(L))=
 (p_B)_{\rm gr}
 \left(\exp(D)\,p_X^*
   \left(\operatorname{ch}(L\otimes F)
     \operatorname{td}(T_X^{\rm vir})\right)\right).
\]
Here \(D\) is the graded first Chern class and
\(T_X^{\rm vir}\) is the dual of the cotangent complex.
For a regular embedding into a smooth variety this is the
restricted tangent bundle minus the normal bundle. The
proof in \cite[Expos\'e VIII, 3.9 and Sections 4--5]{ib:bert-rr}
factors through projective space. Pullback to the blowup
reduces the regular immersion to a divisor, whose ideal
line gives the term \(1-\operatorname{ch}(\mathcal I)\).
For the projection the projective bundle basis reduces
the calculation to the Euler characteristics of the twists
from \(-r\) to zero on projective \(r\)-space. The rank
and determinant class are read in degrees zero and one.
The projectivity assumption enters when we invoke this
theorem. The earlier descent works for a proper flat morphism
of finite presentation with the stated condition on functions.

Moreover relative perfection alone on a singular fibre
does not give a vector bundle class on that fibre. For example
at an ordinary split node with local equation \(uv=0\),
the structure sheaf of the branch \(u=0\) has at the node
an infinite free resolution with successive maps \(u,v,u,v,\ldots\).
Indeed the annihilator of each of \(u,v\) is generated by
the other. After reduction to the residue field all these
maps are zero. On the projective union of two transverse
lines the structure sheaf of one line is therefore perfect
over the ground field but fails to be perfect on the union.
Proposition~\ref{ib:det-k} still applies. Using a Chern
character of vector bundles for this coefficient would
require another argument.

\section{The theta divisor on its torsor}
\label{ib:theta-pair}

One can recover the divisor of effective lines of degree
\(g-1\) from a principally polarized Jacobian. But on which
space is the divisor recovered? The three pages ending
\cite[scans 26--28]{ib:montpellier59} put it on a torsor.
The divisor fixes the identification of the torsor. The margin on scan~28 asks whether the symmetry of the divisor gives
the usual section of the doubled torsor.

The construction in Alexeev
\cite[3.0.5--3.0.7 and 3.0.10--3.0.11]{ib:alexeev}
works by evaluation at zero. We give it with the actions
specified, following also \cite[Part G, G3]{ib:picard-study}.
For curves we compare it with the image of the sum of
points in Bosch, L\"utkebohmert and Raynaud
\cite[9.4, Proposition 4 and its proof, pp.~260--261]{picard:BLR}
and Poonen and Rains \cite[Sections 3.6--3.7]{ib:pr}.
We will use both signs of the diagonal to make the comparison
over the base itself.

\subsection{Evaluation at zero}

For this construction let \(A/S\) be an abelian scheme of
relative dimension \(n\), \(B=A^\vee\) and
\(\delta\in\mathrm{NS}_{A/S}(S)\). Write
\(T_\delta=\Pic^\delta_{A/S}\). It is a \(B\)-torsor,
locally a copy of \(B\) by choosing a representative of
\(\delta\). Its schematicity also follows from
Corollary~\ref{ib:torsor-picard} applied to \(A\).
It has a universal line \(\mathcal U\) on
\(A\times_S T_\delta\), rigidified along zero in \(A\).
We use the convention
\[
  \lambda_\delta(a)=[t_a^*L\otimes L^{-1}],
   \qquad L\in T_\delta,\qquad t_a(z)=z+a .
\]
This is independent of \(L\) by translation invariance
on \(B\). The action of \(a\) on \(T_\delta\) is therefore
\(L\mapsto t_a^*L\), with the rigidification restored.
All such formulas for classes are evaluated on variable
test schemes.

\begin{lemma}[One section]\label{ib:theta-one}
Let \(D\) be a relative effective Cartier divisor on an
\(A\)-torsor \(P\). If on all geometric fibres
\(\deg(D^n)/n!=1\), its line is relatively ample and induces
a principal polarization. For a line inducing a principal
polarization the direct image on the base is invertible,
commutes with base change, and evaluation cuts out the
unique relative effective Cartier divisor in its class.
\end{lemma}

\begin{proof}
After a faithfully flat base change we may choose an origin
on \(P\). Over an algebraically closed field, for a line \(H\)
on \(A\) one has
\[
   \chi(H)=\deg(c_1(H)^n)/n!,\qquad
   \chi(H)^2=\deg\lambda_{[H]},
\]
with zero on the right when the map is not an isogeny.
See \cite[9.11--9.12]{ib:av-cohom}. The first equality
uses the trivial tangent bundle. Here is the computation
for the second. Write \(m\) for addition. The pullback
of the normalized Poincar\'e line by \(1\times\lambda_{[H]}\)
is
\[
      m^*H\otimes p_1^*H^{-1}\otimes p_2^*H^{-1}
\]
up to a constant line. If \(\lambda_{[H]}\) is an isogeny,
the derived direct image under \(p_2\) is the structure
sheaf of its kernel, placed in degree \(n\), by flat base
change from \cite[9.1]{ib:av-cohom}. Its Euler characteristic
is \((-1)^n\deg\lambda_{[H]}\). Omitting the last factor
does not change this Euler characteristic, since a line
on the finite kernel is trivial. On the other hand
\((m,p_1)\) is an isomorphism, so the first two factors
give \(\chi(H)\chi(H^{-1})=(-1)^n\chi(H)^2\).
If the kernel has positive dimension it contains finite
subgroups of arbitrarily large order, by taking torsion
prime to the characteristic in its reduced identity
component. The first two factors, with the two coordinates
interchanged, descend through the quotient in the second
variable by each such subgroup. Indeed they are the
pullback of the Poincar\'e line tensored with \(p_1^*H\).
Their Euler characteristic is thus divisible by all
these orders by Riemann--Roch, and vanishes.

For clarity, effectivity is needed to deduce ampleness
from the stated intersection number. With \(H=\OO(D)\),
the square \(H^2\) is generated by its sections. Indeed
the sums of two opposite translates of \(D\) belong to
this linear system by the theorem of the square, and one
can avoid any given point with both translates. A fibre
of positive dimension for the resulting morphism would
give such fibres through every point. To see this, take
a positive dimensional integral projective curve in the
fibre. The degree of \(H^2\) on every translate of the
curve is the same, hence zero, so every translate is
contracted. The image would have dimension less than
\(n\), contradicting \(\deg(c_1(H^2)^n)>0\). Thus the
morphism is finite, and \(H\) is ample. Compare
\cite[2.20--2.23]{ib:av-line}. The two equalities above
give a principal polarization. Conversely an ample
representative of a principal polarization has positive
Euler characteristic and its square is one.

For an ample \(H\) one has \(H^i(A,H)=0\) for \(i>0\)
\cite[9.14 and the proof of 9.18(vi)]{ib:av-cohom}.
Indeed for \(m\) large and prime to the characteristic,
trace splits the pullback on cohomology by \([m]\).
The bundle \([m]^*H\) differs from \(H^{m^2}\) by a
degree-zero line by the theorem of the cube. It is
therefore a translate of \(H^{m^2}\), since
\(\lambda_{[H^{m^2}]}\) is surjective. Serre vanishing
applies.

Relative ampleness follows from ampleness on the fibres,
locally on the base. For the direct image, use the perfect
complex with base change as in \eqref{ib:det-family}.
In a bounded finite free representative at a point of the
base split off two-term identity summands until all entries
of the differentials lie in the maximal ideal. Reduction
to the residue field now shows that just one line in degree
zero remains. This description holds in a neighbourhood
of the point. Evaluation of the direct image is thus a
section after a local choice of generator, nonzero on each
geometric fibre. Its zero scheme is a relative effective
Cartier divisor by \cite[Lemma 31.19.9(3)]{picard:Stacks}.
In this criterion, one descends a local equation on a
flat algebra of finite presentation to a Noetherian base.
Regularity in the fibre there implies regularity and
flatness of the quotient near the point. Both then persist
under base change. Conversely a relative effective divisor
of this class gives a generator on each fibre and therefore
locally a generator of the direct image. It cuts out the
same divisor. Tensoring by a line from the base makes no
difference. All assertions descend.
\end{proof}

\begin{theorem}[The principal pair]\label{ib:theta-descent}
Suppose \(\delta\) is a principal polarization. There is
an \(A\)-torsor with a relative effective Cartier divisor
inducing \(\delta\), unique up to unique \(A\)-isomorphism
of pairs. It is \(T_\delta\) with the above action and with
the divisor \(\Theta_\delta\) defined by evaluation at zero.
\end{theorem}

\begin{proof}
The homomorphism \(\lambda_\delta\) is an isomorphism,
so this is indeed a torsor. Let \(D_\delta\) be the relative
divisor on \(A\times T_\delta\) given by Lemma~\ref{ib:theta-one}
over \(T_\delta\). Write \(D_L\) for the corresponding
divisor on \(A\) after choosing \(L\). Pull back \(D_\delta\)
by the zero section to obtain the closed subscheme
\(\Theta_\delta\) of \(T_\delta\). Then
\begin{equation}\label{ib:theta-action}
 q^*\Theta_\delta=D_\delta,\qquad
 q(a,L)=t_a^*L .
\end{equation}
Indeed, over a test scheme the generator for \(t_a^*L\)
is the translate of the generator for \(L\), up to a unit
after local trivializations. Its value at zero is the
original value at \(a\), up to a unit. This proves equality
of the local ideals. In particular pulling \(\Theta_\delta\)
back by the local isomorphism \(a\mapsto q(a,L)\)
gives \(D_L\). Thus \(\Theta_\delta\) is a relative effective
Cartier divisor and induces \(\delta\). In the quotient
description on scan~26 the diagonal action in these
coordinates is
\[
             (a,L)\longmapsto(a+u,t_{-u}^*L).
\]
The two signs in this formula are forced by \(q\). In
coordinates \((a,q(a,L))\) this action translates just
the first factor, so \(q\) is the quotient.

Conversely, let \((P,\Theta)\) be another such pair.
Write \(j_p(a)=p+a\). The inverse image on \(A\times P\)
in part (c) on scan~27 is the divisor there denoted
by \(\Theta'\) \cite[second reading, S27]{ib:reading59}.
It gives the morphism
\begin{equation}\label{ib:theta-map}
       I:P\longrightarrow T_\delta,\qquad
       p\longmapsto [j_p^*\OO_P(\Theta)] .
\end{equation}
The map has linear part \(\lambda_\delta\), since
\(j_{p+a}=j_p t_a\). It is therefore an isomorphism.
The equality \(I^*\Theta_\delta=\Theta\) follows by
evaluation at zero, now using the section of \(j_p^*\Theta\).
An equivariant automorphism of \(P\) is translation by a
section of \(A\), as one sees after choosing an origin.
If it preserves \(\Theta\) this section lies in the kernel
of \(\lambda_\delta\), so is zero. This also proves
uniqueness after every base change.
\end{proof}

\subsection{The map out of the inverse torsor}
\label{ib:theta-inverse}

Write \(-P\) for the inverse torsor, with tautological
map \(\sigma_P:P\to -P\) of linear part \(-1\), and
\(\Theta^-=\sigma_P(\Theta)\). The class of this divisor
is still \(\delta\), since pullback by inversion acts
trivially on the N\'eron--Severi sheaf. On scan~28 the
superscript on the transported divisor is uncertain.
For the direction of the displayed arrow there, write
the condition as a pullback
\cite[second reading, S28 and M4]{ib:reading59},
\[
          k:-P\longrightarrow P,\qquad k^*\Theta=\Theta^-.
\]
By Theorem~\ref{ib:theta-descent} the equivariant \(k\)
is unique. Thus \(\iota=k\sigma_P\) is the unique map
preserving the divisor with linear part \(-1\). Its square
is the identity. In the contracted square \(P+P\) the
point \(p+\iota(p)\) is independent of \(p\). This is the
section \(K\) of the margin, since the isomorphism from
\(-P\) associated to that point sends \(\sigma_P(p)\)
to \(\iota(p)\).

\begin{proposition}[The doubled class]\label{ib:theta-double}
In the coordinates \eqref{ib:theta-map}, \(\iota\) is
\([-1]^*\) and \(K\) corresponds to
\[
       c_\delta=[L\otimes[-1]^*L]\in T_{2\delta}(S).
\]
The expression for \(c_\delta\) gives a section for every
\(\delta\in\mathrm{NS}_{A/S}(S)\).
\end{proposition}

\begin{proof}
On \(T_\delta\) inversion on the argument of a line
preserves the evaluation divisor because it fixes zero
and carries the line of sections isomorphically to the
new line of sections. On \(B\) this operation is \(-1\).
Uniqueness gives the first assertion. Tensor product
identifies the sum of two copies of \(T_\delta\) as
\(B\)-torsors with \(T_{2\delta}\). Replacing a local \(L\)
by \(L\otimes b\) multiplies the indicated product by
\(b\otimes b^{-1}\) in the Picard sheaf. This proves
descent without any positivity assumption.

For comparison with \cite[3.0.11]{ib:alexeev} and the
construction on the Jacobian in
\cite[p.~261]{picard:BLR}, let \(\mathcal P\) be the
normalized Poincar\'e line on \(A\times B\).
Then \(c_\delta\) is the class of
\((1,\lambda_\delta)^*\mathcal P\).
In fact the pullback by \(1\times\lambda_\delta\) on
\(A\times A\) is the bundle in the proof of
Lemma~\ref{ib:theta-one}, with the constant factor making
the rigidifications agree. On the diagonal this gives
\([2]^*L\otimes L^{-2}\) in the Picard sheaf. The cube
formula \([2]^*L=L^3\otimes[-1]^*L\) there gives exactly
the asserted expression.
\end{proof}

The fixed locus of \(\iota\) is the fibre of doubling
\(P\to P+P\) at \(K\). It is an \(A[2]\)-torsor for the
fppf topology, since multiplication by two is finite
locally free and surjective on \(A\). In
\eqref{ib:theta-map} it is the torsor of symmetric
representatives of the polarization. No choice of a
fixed point has been made. Compare Poonen and Rains
\cite[(3.4), Remark 3.8 and Proposition 3.14]{ib:pr}.
Their cohomology class \(c_\lambda\) measures the obstruction
to such a representative. It must be distinguished from
the section \(c_\delta\) of the doubled torsor here.

\subsection{Effective lines and the two diagonals}

Return to the curve \(C/S\) of Lemma~\ref{ib:det-diagonal},
writing \(J=\Pic^0_{C/S}\) and \(P=P^{g-1}\).
We first construct \(W_{g-1}\) as a divisor on \(P\).
The Jacobian is an abelian scheme and the \(P^d\) are
torsors as fppf sheaves
\cite[9.3--9.4]{picard:BLR}. In particular we may work
locally with a universal line \(N\) on \(C\times P\).
Write \(\pi:C\times P\to P\).

\begin{proposition}[The effective divisor]\label{ib:theta-image}
The determinant of the differential of a local two-term
representative of \(R\pi_*N\) cuts out a relative effective
Cartier divisor \(W_{g-1}\) on \(P\), compatible with all
base changes. For \(g\geq1\) it is the scheme-theoretic
image of the sum map
\[
  C^{g-1}\longrightarrow P,\qquad
  (x_1,\ldots,x_{g-1})\longmapsto
           [\OO_C(x_1+\cdots+x_{g-1})].
\]
For \(g=0\) the divisor is empty.
For a local point \(p=[N_0]\) of \(P\), using any section
\(x\) of \(C\) locally, one has
\begin{equation}\label{ib:theta-class}
     [j_p^*\OO_P(W_{g-1})]=[M_x(N_0)^{-1}]
              \quad\text{in }\Pic_{J/S}.
\end{equation}
\end{proposition}

\begin{proof}
The fibre cohomology lies in degrees zero and one and
its Euler characteristic is zero. Splitting off identity
summands as in Lemma~\ref{ib:theta-one} gives locally
\([E^0\xrightarrow{u}E^1]\) in these degrees with equal
ranks. The ideal \((\det u)\) is the zeroth Fitting ideal
of the cokernel \(R^1\pi_*N\). It commutes with base change
by this presentation. On a change of universal line the
cokernel is tensored by a line, so the ideal descends.
On geometric fibres the zero set consists of the \(N_0\)
admitting a nonzero section. For \(g=0\) this is empty,
and for \(g\geq1\) it is the image of the sum map on
points. It has dimension at most \(g-1\), whereas the
fibre of \(P\) is integral of dimension \(g\). Hence the
equation is regular on each fibre and we apply
\cite[Lemma 31.19.9(3)]{picard:Stacks}.

The determinant of \(u\) is a section of the inverse
of the alternating determinant. On the complement of the
divisor it is the canonical trivialization from the acyclic
complex. These trivializations agree by the determinant
construction in \eqref{ib:det-family}. Since a Cartier
divisor has schematically dense complement, the local
sections agree everywhere for fixed \(N\). Pulling back
by \(j_p\), the universal family is \(p_C^*N_0\otimes W(x)\)
up to a line from \(J\). Its Euler characteristic is zero,
so that line contributes no factor. This proves
\eqref{ib:theta-class}. By Corollary~\ref{ib:det-abel}
the divisor induces the positive principal polarization.

For the scheme image take \(g\geq1\), allowing a
thickened base. First the sum map factors
through the determinant equation. The canonical section
of the sum of the graphs gives locally a vector in
\(\ker u\) nonzero modulo every residue field. It splits
off a free summand in the source locally. Thus
\(\det u=0\) on the source of the sum map. This argument
applies to any family of effective divisors of degree
\(g-1\).

Every geometric fibre of \(W_{g-1}\) is integral. Indeed
its support is irreducible as the image of a power of
the curve. In the regular ambient fibre a prime divisor
is Cartier, so the fibre divisor is \(rD\) with \(D\)
the reduced prime divisor. Its line gives a principal
polarization, whence
\[
        1=\chi(\OO(rD))=r^g\chi(\OO(D))
\]
by Riemann--Roch. Thus \(r=1\). There is a nonempty open
part on each fibre where \(h^0=1\). To see this, start
with the \(g\)-dimensional space of regular differentials.
Choose \(g-1\) points successively, at each step imposing
one independent vanishing condition by choosing a point
where some remaining differential is nonzero. The residual
space has dimension one. Riemann--Roch gives the assertion
for the line of the sum of these points.

On this open part of \(W_{g-1}\) the kernel is a line
with base change. Indeed a minor of size one less than
the common rank is invertible, and the remaining entry
after cancellation is zero by the equation of \(W_{g-1}\).
A local generator gives a section of the universal line,
nonzero in each fibre. Its divisor is relative effective
Cartier by the same criterion as above and is finite
locally free of degree \(g-1\) over the open part. Here
properness and finiteness of the fibres give finiteness,
and flatness and finite presentation give local freeness.
Such a divisor is fppf locally a sum of sections. For
positive degree pull back by the divisor itself to obtain
a section lying on it. Subtract the graph of this section,
a relative Cartier divisor by smoothness of the curve.
Division of local equations leaves a Cartier divisor of
degree one less on every fibre, hence again a relative
effective divisor. Induction proves the assertion. This
gives local lifts through the sum map, including the
empty sum for \(g=1\).

Finally the indicated open part is schematically dense
even over \(S\). In an affine neighbourhood of any point
of its complement choose a function vanishing on that
complement but nonzero at the generic point of the
fibre in the neighbourhood. This is possible by fibrewise
density. The function is a nonzerodivisor on that
integral fibre, hence is a nonzerodivisor near the point
by the flat fibre criterion used above, now applied on
\(W_{g-1}/S\). More explicitly one may descend the function
and the flat finitely presented algebra to a Noetherian
base and apply the local flatness criterion to this very
function, as in the proof of that lemma. Its nonvanishing
open is therefore schematically dense near the point.
An ideal vanishing on the image vanishes on the open part
by faithful flatness and hence on all of \(W_{g-1}\).
The same proof works after change of base.
\end{proof}

\begin{theorem}[Symmetry on the Jacobian torsor]\label{ib:theta-curve}
In the notation of \eqref{ib:theta-map} for \(A=J\),
the map \(p\mapsto[M_x(N_0)^{-1}]\) identifies
\((P^{g-1},W_{g-1})\) with the principal pair of the
Jacobian. Under this identification
\[
         \iota(N_0)=\omega\otimes N_0^{-1},\qquad
         K=[\omega]\quad\text{in } P^{2g-2}(S).
\]
These assertions hold in arbitrary characteristic.
\end{theorem}

\begin{proof}
The first assertion follows from \eqref{ib:theta-class}
and Theorem~\ref{ib:theta-descent}. For the involution
we compare the two lines on \(J\)
\[
       [-1]^*M_x(N_0),\qquad M_x(\omega\otimes N_0^{-1}).
\]
They have the same N\'eron--Severi class. Their quotient
is therefore detected by \(a_x^*\), by
Corollary~\ref{ib:det-abel}. On pulling the first line
back to \(C\), the family on \(C\times C\) representing
the varying argument is now
\[
      p_1^*(N_0(x))\otimes\OO(-\Delta)\otimes p_2^*\OO(x)
\]
up to a line from \(S\). As \(\chi=0\) we may drop
the last factor. Use the exact sequence
\[
 0\longrightarrow p_1^*(N_0(x))(-\Delta)
 \longrightarrow p_1^*(N_0(x))
 \longrightarrow \Delta_*N_0(x)\longrightarrow0 .
\]
Under \(Rp_{2*}\) the middle term comes from \(S\)
and the last term is \(N_0(x)\). Hence
\[
 (-a_x)^*M_x(N_0) = N_0^{-1}(-x)
       = a_x^*M_x(\omega\otimes N_0^{-1})
           \quad\text{in }\Pic_{C/S},
\]
the second equality by \eqref{ib:det-absolute} for the
positive diagonal. This proves equality of the two
classes on \(J\). Taking inverses and applying
Proposition~\ref{ib:theta-double} gives the assertion
for \(\iota\), with preservation of the divisor as a
closed subscheme. The product of \(N_0\) with its image
is \(\omega\). This last equality descends even when the
local choices do not.
\end{proof}

On geometric points preservation of \(W_{g-1}\) follows
already from Serre duality and \(\chi=0\), as in
\cite[Section 4.8]{ib:claude59},
\cite[claim 673]{ib:signreview} and
\cite[Jacobians, correspondences and biextensions]{ib:booki}.
For the relative statement compare
\cite[Section 3.7, item (6)]{ib:pr} and the relative
duality argument of \cite[Part G, G3]{ib:picard-study}.
The two diagonal sequences give a direct comparison
of line classes, without reducing the base.
The fixed locus parametrizes theta characteristics,
that is, classes \(N_0\) with \(N_0^2=[\omega]\).
The isomorphism on this locus is equivariant for
\(\lambda_\Theta:J[2]\to J^\vee[2]\), giving the
torsor identity of \cite[Theorem 3.16]{ib:pr}.

Here is how the signs answer the margin on scan~27.
Our parameter in \(P^{g-1}\) is acted on by \(J\)
through tensor product. If one uses \(J^\vee=\mathrm{Alb}^0\)
instead, evaluation identifies \(J\) with \(J^\vee\) by
\(h=-\lambda_\Theta\). The action transported by the
positive polarization differs by inversion. Composing
the identification with the divisor-preserving \(\iota\)
interchanges precisely these actions. In particular
\eqref{ib:theta-map} uses the inverse determinant, whereas
the middle row in Theorem~\ref{ib:det-omega} has input
in the negative component. In degree \(g-1\) its value at
\(M_x(N_0)\) is \(\omega\otimes N_0^{-1}\). Thus the
last page obtains the same canonical class as the earlier
question on scan~9, with the two constructions related
by their actual maps.

\section{When a polarization singles out a line class}
\label{ib:polar-section}

The example at the foot of scan~14, folio~13, of
\cite{ib:montpellier59} concerns an abelian surface.
The preceding display for even \(\chi\) gives the triviality of
the torsor to the power \(\chi^{n-2}\), hence of the torsor
itself for \(n=2\). We use that display independently of the
reading of the last line. The French and English transcriptions
put the tensor square first. On the sheet a smaller
\(\Pic^\delta\) is to the left of the larger parenthesis
bearing the square, with writing at two levels and a stroke
above the smaller letters. The order and possible cancellation
are uncertain. Compare \cite[p.~125]{ib:enonces-four}, which
allows replacement by the square, with the reading on
\cite[p.~536]{ib:enonces-four}, which retains both. If \(\chi(\delta)\) is even,
can one choose a point of \(T_\delta\) naturally?
The integral class matters in this question. Passing to
a positive rational ray as on scan~281 of cote~57 would
already identify a polarization with its double
(Proposition~\ref{ib:ample-rays}).
The proposed divisibility on scan~13 would give such
a point immediately. If \(\delta=2\eta\), take
\(c_\eta\) from Proposition~\ref{ib:theta-double}.
But on \(E_1\times E_2\) take the exterior product
of lines of degrees one and two. Its Euler characteristic
is two by K\"unneth and its restriction to \(E_1\times0\)
has odd degree. The class cannot be twice another. This is
the example of \cite[Part G, G2b]{ib:picard-study}
and \cite[reading of cote 59, scans 8--13]{ib:booki}.
For the location of the assertion see
\cite[first reading, scan 13, left margin]{ib:reading59}.

The relevant parity is that of the individual elementary
divisors. We follow the argument in
\cite[Part G, G1]{ib:picard-study},
\cite[Sections 1--2]{ib:polar-polish} and
\cite[Polarization-class torsors and Quadratic refinements
and the universal class]{ib:torsors5}.
A universal section here is a relative Picard class on
the given abelian scheme, functorial under all changes
of base and all isomorphisms of polarized abelian schemes.
By rigidification at zero it has a normalized line
representative. Even for a principal polarization there
is a distinction between choosing such a class and giving
the pair of Theorem~\ref{ib:theta-descent}. The latter
puts the line on a torsor which need have no chosen origin.
For the problem of finding a line on \emph{some} torsor
see Laga \cite[Sections 1.1--1.2 and 3.4--3.6]{ib:laga}.

\subsection{The form on two-torsion}

Assume that two is invertible on \(S\). Set \(V=A[2]\).
Write the perfect Weil pairing
\(e_2:V\times B[2]\to\mu_2\) additively, with
\(-1\) corresponding to \(1\in\mathbf F_2\). Put
\[
           b(x,y)=e_2(x,\lambda_\delta(y)).
\]
We recall the symmetric line construction of Poonen and
Rains \cite[Proposition 3.6 and (3.7), pp.~1312--1313]{ib:pr},
also used in \cite[Section 3.6]{ib:laga}. All the assertions
below are assertions about sheaves.

\Needspace{7\baselineskip}
\begin{lemma}[Quadratic refinements]\label{ib:quadratic-torsor}
The symmetric representatives in \(T_\delta\) form a
\(B[2]\)-torsor. It identifies with the torsor of quadratic
refinements of the alternating form \(b\), that is, maps
\(q:V\to\mathbf F_2\) satisfying
\[
             q(x+y)=q(x)+q(y)+b(x,y).
\]
Translation by \(\beta\in B[2]\) adds \(e_2(-,\beta)\).
\end{lemma}

\begin{proof}
Locally choose \(L\) of class \(\delta\). To make
\(L\otimes\gamma\) symmetric one must solve
\(2\gamma=[[-1]^*L\otimes L^{-1}]\) on \(B\).
Such choices exist \'etale locally and differ by \(B[2]\).
For a symmetric line normalize the isomorphism
\([-1]^*L\simeq L\) at zero. This removes ambiguity since
all automorphisms are scalars from the base. Its square
under inversion is the identity. At \(x\in V\) we get a
sign \(q_L(x)\), in additive notation. These signs add
under tensor product.

For a degree-zero line \(\beta\in B[2]\), the line
\([2]^*\beta\) is trivial with its rigidification. The
character by which the translations in \(V\) act on
this trivialization is the Weil character of \(\beta\).
Indeed duality for the isogeny \([2]\) identifies its dual
kernel with the characters by descent of the trivial
line. Choose \(z\) locally with \(2z=x\). Inversion on the
trivialized pullback exchanges \(z\) and \(-z=z+x\),
preserving the chosen trivialization by normalization.
Comparing the two fibres by the deck translation \(x\)
therefore gives \(q_\beta(x)=e_2(x,\beta)\).
For \(y\in V\) the translated line \(t_y^*L\) is symmetric,
but its symmetry has to be divided by the sign at \(y\).
Consequently
\[
  e_2(x,\lambda_\delta(y))
     =q_{t_y^*L\otimes L^{-1}}(x)
     =q_L(x+y)-q_L(y)-q_L(x).
\]
In particular \(b(x,x)=0\), since \(q_L(0)=0\).
Two refinements differ by a linear form. The Weil
pairing identifies the sheaf of these forms with \(B[2]\).
The equivariant map just constructed between the two
torsors is therefore an isomorphism.
\end{proof}

\begin{theorem}[Parity of the type]\label{ib:polar-parity}
On the locus where \(b\) has rank zero or two there is
a universal section of \(T_\delta\) over \(\mathbf Z[1/2]\).
On the complex moduli stack of type
\(D=(d_1\mid\cdots\mid d_n)\) such a section exists if
and only if at most one \(d_i\) is odd. The same criterion
holds on an integral moduli problem over \(\mathbf Z[1/2]\)
which has this complex fibre and on which the rank of the
form is twice the number of odd \(d_i\).
\end{theorem}

\begin{proof}
For existence use the construction in the proof of
\cite[Proposition 3.12(f), pp.~1314--1315]{ib:pr}.
That statement concerns an abelian variety over a field.
Here \(\ker(\lambda_\delta|_V)\) is the radical \(R\)
by the perfect pairing. It is finite \'etale, and its
formation commutes with change of base. Indeed the map
between finite \'etale groups can locally be written as
a constant matrix. The following prescription thus gives
a morphism of schemes, also when the base is nonreduced,
\[
              q(v)=
       \begin{cases}
           0 & v\in R,\\
           1 & v\notin R .
       \end{cases}
\]
It is zero in rank zero. In rank two, on \(V/R\)
two distinct nonzero vectors have pairing one and their
sum is the third nonzero vector. This gives
\(1=1+1+1\) in the refinement identity. For equal
vectors and pairs including zero the identity follows
from alternation. The formula is invariant under every
isomorphism, so Lemma~\ref{ib:quadratic-torsor} gives
the desired section. No odd divisor of the degree has
been inverted.

For the converse work over \(\mathbf C\).
Inversion is an automorphism of the polarized object.
Thus any universal section must be symmetric. We specify
the monodromy that a corresponding refinement must respect.
Use the lattice \(\Lambda\) with basis \(e_i,f_i\)
and integral alternating form \(E\) with
\(E(e_i,f_j)=d_i\delta_{ij}\), the two sets of basis
vectors separately isotropic. The moduli stack analytically
is the quotient of Siegel upper half-space by the integral
group preserving \(E\)
\cite[Sections 5.3--5.4]{ib:laga}. Indeed, in a marking
the periods can be written \((Z,D)\), with \(D\) now the
diagonal matrix of the type. The Riemann relations give
\(Z=Z^{\rm t}\) and \(\operatorname{Im} Z>0\).
The cone of positive definite imaginary parts is convex,
so this space is connected. The marking identifies \(V\)
with \(\Lambda/2\Lambda\) by \(v\mapsto v/2\) modulo
\(\Lambda\). The dual lattice is
\(\operatorname{Hom}(\Lambda,\mathbf Z)\), the polarization
is given on lattices by \(E\), and the pairing of the
two lattices modulo two is evaluation. In these coordinates
\(b\) is therefore \(E\bmod 2\). Its rank is twice the
number of odd entries. A section of the finite \'etale
torsor on the stack gives a constant refinement on the
marked space, fixed under the integral changes of marking.

For any \(v\in\Lambda\), the map
\[
               x\longmapsto x+E(x,v)v
\]
is integral and preserves \(E\). The cross terms cancel
and the inverse changes the plus to a minus. Reducing
modulo two, for every nonradical \(v\) one may take
\(b(x,v)=1\), so invariance gives
\[
             q(x)=q(x+v)=q(x)+q(v)+1 .
\]
Thus every nonradical \(v\) has \(q(v)=1\).
With two odd pairs the corresponding \(e_i,e_j\)
are orthogonal, and each of \(e_i,e_j,e_i+e_j\) is
nonradical. The quadratic identity would give
\(q(e_i+e_j)=0\). This contradiction rules out the
section already over \(\mathbf C\).
\end{proof}

For a surface, \(\chi\) even means that at least one
elementary divisor is even. In type \((1,2)\) the
distinguished refinement is zero on the radical and
induces the unique odd refinement on the two-dimensional
quotient, as in \cite[Section 4.4(c)]{ib:claude59}.
Indeed the Arf invariant there is the product of the
values on a symplectic basis. There is only one way
for this product to be one. If both divisors are even
the refinement is identically zero. The universal principally polarized surface has no section
of the prescribed Picard component on the abelian
scheme itself.
For principal type in dimension at least two,
Fringuelli and Pirisi \cite[Theorem C]{ib:fringuelli}
compute the entire Picard group of the universal abelian
variety modulo lines from the base over \(\mathbf C\)
without level structure. Its generator induces twice
the principal class. Their proof tests on a Jacobian
with N\'eron--Severi group generated by theta and uses
the restriction to the universal Jacobian. Here the
argument uses just integral transvections, including
when the lattice is not unimodular.

\subsection{Comparing two natural choices}
\label{ib:polar-unique}

Existence alone does not settle the question about a
specified trivialization on scan~13. For that purpose
one needs a further part of the proof of G1 in
\cite[Part G]{ib:picard-study}. We state exactly which
families are varied.

\begin{lemma}[Universal two-torsion]\label{ib:polar-vanishing}
Fix the relative dimension of polarized abelian schemes
over \(\mathbf Z[1/2]\). On the entire moduli problem,
also with any fixed degree of the polarization and any
fixed rank of \(b\), a natural section of \(A[2]\)
or of \(B[2]\) is zero. In particular two natural
sections of the same Picard component of \(A\) on
such a locus agree. The same holds for \(B\).
\end{lemma}

\begin{proof}
Over \(\mathbf C\) return to each type in this locus.
The integral group contains a copy of
\(\mathrm{SL}_2(\mathbf Z)\) acting on each separate
pair \(e_i,f_i\), even if \(d_i\) is even. The two
elementary shears in that pair have no common nonzero
fixed vector modulo two, either on the plane or on its
dual. The same connectedness argument as before proves
the vanishing. In characteristic zero an object is
defined over a finitely generated subfield, which embeds
in \(\mathbf C\). Vanishing descends along field
extensions.

For the specialization we use the polarized lifting
theorem in the form stated by Oort
\cite[Theorem (8.3).1, p.~29]{ib:oort-lift}.
A polarized abelian variety over a field of characteristic
\(p>0\) occurs by reduction of a polarized abelian scheme
over an integral domain of mixed characteristic.
This is the lifting theorem of Mumford and Norman--Oort.
The ingredients are deformation to the ordinary locus
for the given degree \cite{ib:norman-oort}
and the Serre--Tate lift there. See also
\cite[Theorem 2.1 and the discussion on p.~714]{ib:yu-dense}.
It matters that the theorem allows \(p\) to divide the
polarization degree. For \(p\ne2\) localize the domain
at the kernel of the map to the given field. Then two
is invertible, the degree is constant by finite local
freeness, and the rank of the form on \(V\) is constant
by finite \'etaleness. Thus the section in question is
defined on this lift. Its equalizer with zero is open
and closed, and contains the generic point. This proves
vanishing on the given fibre. The same open and closed
equalizer argument on any base now proves vanishing
there. This proof uses lifts on the indicated locus.
It places no condition on lifting an extra marking or
on the components of a finer integral moduli space.

Two choices of a line class are both fixed by inversion,
so their difference gives just such a natural section of
the dual two-torsion. For a component on \(B\) use
biduality.
\end{proof}

The finite calculation accompanying
\cite[Quadratic refinements and the universal class]{ib:torsors5}
illustrates why the two kinds of integral transformations
enter at different stages. Write the reduction of \(E\)
in blocks with coefficients \(\epsilon_i=d_i\bmod 2\).
All refinements have the form
\[
 q(x,y)=\sum_{i=1}^{n}\epsilon_i x_i y_i
                  +\sum_{i=1}^{n}(u_ix_i+v_i y_i).
\]
For an even block every transvection with direction in that
block reduces to the identity. The block shears in the
lemma still force \(u_i=v_i=0\). On a single odd block
the two basis vectors force \(u_i=v_i=1\), and this gives
the refinement equal to one away from zero there. Two
odd blocks give the contradiction in the theorem.
For three labelled blocks, four of the eight parity
patterns give one fixed refinement and four give none,
without level structure. In divisibility order the odd
entries come first, so only four patterns occur, with
zero, one, two or three odd entries.

\section{The determinant and the dual polarization}
\label{ib:adjugate}

On scans 10--11 of \cite{ib:montpellier59} a determinant
is to play the role of an inverse, up to an integer.
The calculation asks first for the integer and its sign,
then for the group of sections in which one is to test
divisibility. We work in the N\'eron--Severi sheaf.
The lifting problem from this sheaf to a line class was
the subject of Section~\ref{ib:polar-section}.

Keep \(A/S\) of relative dimension \(n\geq1\), with
dual \(B\), and allow arbitrary residue characteristics.
For a line \(L\) of class \(\delta\), put
\[
  \Phi_A(L)=Rp_{B*}(\mathcal P\otimes p_A^*L),
  \qquad M(L)=\det\Phi_A(L),\qquad F_A(L)=M(L)^{-1}.
\]
Denote their two line classes modulo \(\Pic^0\) by
\(\varphi(\delta)\) and \(\delta'=-\varphi(\delta)\),
respectively. This is the choice of sign at the beginning
of scan~11 and again on scan~12. It is necessary to
specify it since the last note on scan~11 identifies
\(\varphi(\delta)\) and \(\delta'\)
\cite[first reading, M5--6 and S5]{ib:reading59}.
The descent in Theorem~\ref{ib:det-section} applies with
origin zero and with \(B\) the identity component.
Thus \(F_A\) acts on line classes, and the two operations
on the N\'eron--Severi sheaf are well defined.

\subsection{Translation and the signed composition}

\begin{proposition}[The two compositions]\label{ib:adj-signed}
Let \(\chi=\chi(\delta)\) be the fibre Euler characteristic,
working locally where this integer is constant. Put
\(u=\lambda_\delta\) and \(v=\lambda_{\delta'}\).
Then
\begin{equation}\label{ib:adj-box}
     vu=[\chi]_A,\qquad uv=[\chi]_B.
\end{equation}
For the ordinary determinant both signs are negative.
Moreover \(F_A:T_\delta\to T_{\delta'}\) has linear
part \(v:B\to A\). If \(\delta\) is a polarization,
so is \(\delta'\).
\end{proposition}

\begin{proof}
For the direct argument, compare
\cite[Chapter 28, the two compositions on scan 10]{ib:fourier28}
and Mukai's translation formulas \cite[(3.1)]{ib:mukai81}.
Replacing \(L\) by \(L\otimes\mathcal P_b\) pulls
\(\Phi_A(L)\) back by \(t_b\), which gives the asserted
linear part. For \(a\in A\), another expression for
\(L\otimes\mathcal P_{u(a)}\) is \(t_a^*L\), up to a line
from the base. Changing variables in the direct image
for \(t_a^*L\) tensors \(\Phi_A(L)\) by the evaluation
line \(\mathcal P_{-a}\) on \(B\). The rank of the
complex is \(\chi\). Taking the ordinary determinant gives
\[
          [t_{u(a)}^*M(L)]=[M(L)\otimes\mathcal P_{-a}^{\chi}].
\]
This holds for the universal \(a\), so
\(\lambda_{M(L)}u=[-\chi]_A\) as morphisms. Dualize
to obtain the other order, using symmetry of both maps.
Indeed the bundle for \(\lambda_L\) on \(A\times A\)
in the proof of Lemma~\ref{ib:theta-one} is symmetric
in its arguments. The argument includes degenerate \(u\).

For ampleness consider the pullback along \(u\) itself.
The same bundle formula cancels \(p_1^*L\), leaving
\(m^*L\otimes p_2^*L^{-1}\) up to a base factor. The
change \((z,a)\mapsto(z+a,a)\) over the second \(A\)
therefore gives
\begin{equation}\label{ib:adj-pull}
                   u^*F_A(L)=L^\chi
                 \quad\text{in }\Pic_{A/S}.
\end{equation}
For an ample representative, \(\chi>0\) and \(u\) is
finite faithfully flat, so the inverse determinant is
ample on the fibres. Alternatively apply the line bundle
homomorphism to \eqref{ib:adj-pull} and cancel \(u\)
on the right in \(uvu=[\chi]u\).
This is the argument for polarizations in
\cite[Section 4.3(a)]{ib:claude59} and
\cite[Part G, G2a]{ib:picard-study}. Compare
\cite[p.~162, Proposition 3.11(1)]{ib:mukai81} for the
single nonzero cohomology sheaf over a field and
\cite[Theorem 4.1 and Proposition 4.4]{ib:bl-mod}
for the determinant of the vector bundle in the ample
relative case.
\end{proof}

\begin{corollary}[Iteration]\label{ib:adj-iteration}
For all N\'eron--Severi classes one has
\[
       (m\delta)'=m^{n-1}\delta',\qquad
       \chi(\delta')=\chi(\delta)^{n-1}.
\]
For \(n\geq2\) one has
\begin{equation}\label{ib:adj-repeat}
      \delta''=\chi^{n-2}\delta,\qquad
      \varphi(\varphi(\delta))=(-1)^n\chi^{n-2}\delta.
\end{equation}
A zeroth power in these formulas means one also at zero.
For an elliptic curve \(\delta'\) is always the canonical
degree-one class, and \(\varphi(\delta)\) its negative.
\end{corollary}

\begin{proof}
We supply the polynomial step of the margin of scan~11.
On a geometric fibre the N\'eron--Severi group embeds in
the homomorphisms to the dual, hence is torsion-free.
Indeed a homomorphism killed by a positive integer factors
through an affine finite group and is zero by properness
and connectedness of the abelian variety. The group is
finitely generated \cite[XIII, Theorem 5.1]{ib:sga6}.
Consequently its classes are detected by the first Chern
class in rational \(\ell\)-adic cohomology for any invertible
prime \(\ell\). To see this, the Kummer sequences give
injections modulo every \(\ell^r\) since the points of the
identity component are divisible. Take the inverse limit
and invert \(\ell\).

For \(D=c_1(\mathcal P)\) and \(\Delta=c_1(L)\)
formula \eqref{ib:det-rr} and the trivial tangent bundle
give
\begin{equation}\label{ib:adj-cohom}
 c_1(M(L))=
  \frac{1}{2(n-1)!}\,
     p_{B*}\bigl(p_A^*\Delta^{n-1}D^2\bigr).
\end{equation}
Thus the operation is homogeneous of degree \(n-1\).
In particular its restriction to \(\delta+t\eta\) is
polynomial. This can be seen over \(\mathbf Q\) by
interpolating at \(n\) distinct integers. The interpolating
polynomial with coefficients in the rational N\'eron--Severi
group has the given cohomology class at every integer,
so gives the operation there. For \(n=1\) use the
calculation on the elliptic curve at the end of
Section~\ref{ib:det-mixed}.

Suppose now that \(\delta\) is ample and \(n\geq2\).
The degrees in \eqref{ib:adj-box} give
\(\chi^2\chi(\delta')^2=\chi^{2n}\), hence the asserted
Euler characteristic by positivity. The equality
\(\lambda_{\delta''}v=[\chi^{n-1}]\) and cancellation
of \(v\) give the formula for \(\delta''\).
For any \(\delta\) choose an ample \(\eta\). The preceding
two identities hold for \(\delta+t\eta\) for all sufficiently
large integers \(t\), and all terms are polynomial,
using Riemann--Roch also for the Euler characteristic.
Taking \(t=0\) proves them over the rationals, and
torsion-freeness proves the integral equalities. The sign
of the second equality of \eqref{ib:adj-repeat} follows
from \(\delta''=-\varphi(-\varphi(\delta))\).

The equalities on geometric fibres give equalities over
\(S\). For the line classes modulo \(\Pic^0\), this follows
by testing membership of the difference in \(\Pic^0\)
on geometric fibres. Equivalently use rigidity for
homomorphisms of abelian schemes as in
Corollary~\ref{ib:det-abel}.
\end{proof}

On scan~11 the expression using \(\delta''\) is followed
by one using \(\varphi\) twice without the change of sign.
For instance in dimension three the ordinary determinant
twice gives \(-\chi\delta\). Compare
\cite[first reading, S4--5]{ib:reading59},
\cite[Section 4.3(c)]{ib:claude59} and
\cite[entry 671]{ib:ink59}. The later powers on scans
13--14 use the first equality of \eqref{ib:adj-repeat}.

\subsection{The group of sections in characteristic zero}

Fix \(n\) and a positive integer \(\chi\). In the last
question on scan~11 the site consists of all polarized
abelian schemes in characteristic zero with this value
of \(\chi\). There is no marking, level structure or
choice of a line. The polarization has degree \(\chi^2\)
as an isogeny. Its kernel is finite \'etale, so the type
\(D=(d_1\mid\cdots\mid d_n)\) is locally constant and
\(\chi=\prod_i d_i\). All types occur, for instance on
products of elliptic curves. Each type gives a connected
component. Indeed the description by periods in
Theorem~\ref{ib:polar-parity} gives connectedness over
\(\mathbf C\), and the change of base from \(\mathbf Q\)
to \(\mathbf C\) is faithfully flat. Write \(\mathcal A_D\)
for this component over \(\mathbf Q\), and \(A,B\) for the
universal abelian scheme and its dual. A section below
assigns a relative N\'eron--Severi class to every such
family, compatibly with pullbacks and isomorphisms.

The factor in the next formula and the example of type
\((1,2,2)\) are given in \cite[Section 4.3(d)]{ib:claude59}.
Compare \cite[Section 8]{ib:signproofs} and the reading
of the question in \cite[entry 672]{ib:ink59}.
To pass from the divisibility on a member to the assertion
about generators one needs both a class defined on the
site and a bound on all sections there.

\begin{theorem}[The generator on the dual]\label{ib:adj-gen}
Put \(e=d_n\). The dual polarization \(u^D\) determined
by \(u^D u=[e]_A\) gives a class \(\xi\) with
\[
  H^0(\mathcal A_D,\NS_{B/\mathcal A_D})=\mathbf Z\xi,
  \qquad
  \delta'=(d_1\cdots d_{n-1})\,\xi .
\]
The same equalities hold over \(\mathbf C\). Thus the
determinant, with either sign, generates precisely for
type \((1,\ldots,1,e)\), including every elliptic type.
\end{theorem}

\begin{proof}
Use Birkenhake and Lange
\cite[Theorem 2.1 and Propositions 2.2--2.3]{ib:bl-mod}.
Since \(e\) kills the kernel of \(u\), multiplication by
\(e\) descends uniquely along the quotient \(A\to B\).
Consequently \(u^D\) commutes with every change of base.
One has \(uu^D=[e]_B\) by precomposing with \(u\).
Duality and uniqueness show that \(u^D\) is symmetric.

We recall the passage to classes of lines. Deligne and
Pappas \cite[1.2--1.4, p.~62]{ib:dp} identify the sheaf
of symmetric homomorphisms to the dual with the relative
N\'eron--Severi sheaf. For a symmetric \(w:B\to A\) the line
\(M=(1,w)^*\mathcal P_B\) induces \(2w\). Thus translation
by \(B[2]\) fixes its class. To descend along \([2]\),
use \(M^{\otimes2}\). Indeed the commutator of the lifts
of translations on \(M\) is bilinear on \(B[2]\), hence
has square one. On the tensor square it is trivial.
The resulting commutative extension of \(B[2]\) by
\(\mathbf G_m\) splits fppf locally by the argument of
\cite[1.2]{ib:dp}. A splitting gives descent to a line
\(N\) with \([2]^*N\simeq M^{\otimes2}\). Thus
\(4\lambda_N=4w\), and \(\lambda_N=w\) by torsion-freeness.
The classes inducing \(w\) form a torsor under \(A\),
so exist \'etale locally. Square roots of \(M\) form
a torsor under \(A[2]\), since \(M\otimes N^{-2}\)
has class in \(A\) and can be divided by two fppf locally.
For polarizations compare
\cite[Lemmas 2.1.8--2.1.9]{ib:olsson-mod}.
Thus the class \(\xi\) of \(u^D\) exists globally.
Its pullback under \(u\) has homomorphism
\(uu^Du=eu\), so \(\xi\) is ample. On lattices its
elementary divisors are \(1,e/d_{n-1},\ldots,e/d_1\),
by inverting the blocks of \(u\) and multiplying by \(e\).
In particular it is primitive. The involutive
normalization of the duality of types in
\cite[Proposition 2.3]{ib:bl-mod} uses \(d_1u^D\).
Equation~\eqref{ib:adj-box} instead gives
\(v=(\chi/e)u^D\).

For the upper bound take any section and let \(w:B\to A\)
be its symmetric homomorphism. First work over
\(\mathbf C\). On the marked space of periods, the map
on integral homology is locally constant and hence
constant. Thus \(wu\) gives an endomorphism \(C\)
of \(\Lambda\) commuting with the whole group of changes
of marking. For every nonzero \(z\in\Lambda\) the
transvection
\[
                 x\longmapsto x+E(x,z)z
\]
belongs to this group. Subtract the identity. The image
of the difference over \(\mathbf Q\) is the line
\(\mathbf Q z\), since \(E\) is nondegenerate there.
Commutation forces \(C\) to preserve that line.
Applying this to the basis vectors and their pairwise sums
gives \(C=m\,1\), with \(m\in\mathbf Z\) by integrality.
A homomorphism of complex tori is determined by its map
on the lattice. Hence \(wu=[m]\) on each complex member.
The kernel of \(u\) contains a point of exact order \(e\).
It follows that \(e\mid m\), and cancellation of \(u\)
gives \(w=(m/e)u^D\).

For clarity, equality on complex members gives equality
of the two homomorphisms on the universal family over
\(\mathbf C\). Test on a smooth atlas of finite type.
The equalizer in the base is open and closed by rigidity,
and contains all closed points by the calculation.
Equivalently the zero section in the separated unramified
scheme of homomorphisms is open and closed.
For a section over \(\mathbf Q\) descend this equality
after the faithfully flat extension to \(\mathbf C\).
This also proves the assertion on nonreduced test schemes.
The constructed \(\xi\) has infinite order, as is already
seen from \(u^Du=[e]\).
\end{proof}

The sign can be checked in all dimensions directly on
an exterior product of lines of degrees \(r_i\) on
elliptic curves. On each factor take a basis with top
class \(e_i f_i\) and on the dual the corresponding
basis \(E_i,F_i\). The mixed term
\(e_i F_i-f_i E_i\) has square \(-2e_i f_i E_i F_i\).
Thus integrating the exponential over this factor gives
\(r_i-E_i F_i\). Multiplying over all factors, the
coefficient on \(E_i F_i\) is \(-\prod_{j\ne i}r_j\).
This explains the diagonal computations of
\cite[Section 8]{ib:signproofs} and
\cite[computation note, Section 6]{ib:second-picard}.

For example, on a product of three elliptic curves use
the principal polarizations of the factors to identify
the product with its dual. For \(u=\operatorname{diag}(1,2,2)\)
the two answers are
\[
          u^D=\operatorname{diag}(2,1,1),\qquad
          v=\operatorname{diag}(4,2,2).
\]
The restriction of the input class to the first axis has
degree one. Nonetheless the output has a half over the
entire component. For type \((m,\ldots,m)\) the factor is
\(m^{n-1}\), as in \cite[reading of cote 59, scans 8--13]{ib:booki}
and \cite[F118]{ib:integration-i}.
In dimension two even the primitive type \((1,2)\)
exhibits the distinction between the questions on scans
11 and 13. The inverse determinant generates the group
on the dual, and a line representing the original class
can be chosen by Theorem~\ref{ib:polar-parity}, although
the original class has no half.

\section{Canonical sections and the two powers of the determinant}
\label{ib:det-powers}

In the margin of scan~12 of \cite{ib:montpellier59}
Grothendieck asks for compatibility with the canonical
sections of the squared torsors. On scan~13 he compares
two powers by changing the input. On scan~14 he applies
the construction twice and expressly allows a section
of the N\'eron--Severi sheaf. There is a distinction
between a relation annihilating the class of a torsor
and the actual section produced by the relation. We
shall keep the section throughout, following
\cite[Part G, G2a--b]{ib:picard-study} and the calculation
in \cite[Chapter 28, Two applications in families]{ib:fourier28}.

Let \(\iota_A=[-1]_A\), \(\iota_B=[-1]_B\). For any
\(\delta\) let \(T_\delta^+\) denote the symmetric classes
in \(T_\delta\). They form the fibre of
\(L\mapsto L^2\) above \(c_\delta\), since the equation
\(L^2=L\otimes\iota_A^*L\) is precisely symmetry.
This is a torsor under \(B[2]\) for the fppf topology
in every characteristic. Indeed, after choosing \(L\)
locally one solves a doubling equation on \(B\) and
\([2]_B\) is finite faithfully flat. In the following
formulas juxtaposition of line classes denotes tensor
product. An integral power of a torsor denotes pushout
by the corresponding multiplication map.

\subsection{Which isomorphism preserves the two sections?}

\begin{proposition}[The comparison on two-torsion]\label{ib:adj-square}
With \(v=\lambda_{\delta'}\), the inverse determinant induces
isomorphisms of torsors
\[
 v_* T_\delta \simeq T_{\delta'},\qquad
 (v|_{B[2]})_* T_\delta^+ \simeq T_{\delta'}^+ .
\]
In the second pushout the target group is \(A[2]\).
The square of the first isomorphism carries the image
of \(c_\delta\) to \(c_{\delta'}\).
\end{proposition}

\begin{proof}
Proposition~\ref{ib:adj-signed} gives the first map
by \((L,a)\mapsto F_A(L)\otimes a\). It is equivariant
under \(A\), hence is an isomorphism, as one also sees
by choosing a local \(L\). The two pullbacks of
\(\mathcal P\) by inversion on the separate factors
are both its inverse with the normalized rigidifications.
Change variables on \(A\) to obtain
\begin{equation}\label{ib:adj-sym}
           F_A(\iota_A^*L)=\iota_B^*F_A(L).
\end{equation}
This restricts the map to the asserted one on symmetric
classes and again equivariance gives an isomorphism
after pushout. For the square take the pair \(L,\iota_A^*L\).
Its image has product \(F_A(L)\otimes\iota_B^*F_A(L)\),
which gives the assertion without choosing any symmetric
line. In general \(v|_{B[2]}\) itself need not be an
isomorphism.
\end{proof}

To put back the minus sign in \((*)\) on scan~12 use
\[
  \epsilon_\delta:T_\delta\longrightarrow T_{-\delta},
  \qquad L\longmapsto(\iota_A^*L)^{-1}.
\]
It has linear part \(+1\) on \(B\), since inversion
pulls a degree-zero line back to its inverse. Taking
the inverse line alone would have linear part \(-1\).
Thus the isomorphism out of \(v_*T_{-\delta}\) uses
\(F_A\epsilon_{-\delta}\). In the ordinary determinant
convention the translation calculation at the bottom
of the page reads \(\chi a+\lambda_{M(L)}u(a)=0\), by
\eqref{ib:adj-box}. This explains the two signs starting
from the actual maps.

For a principal polarization \(u\) is an isomorphism
and \(u^*F_A(L)=L\) by \eqref{ib:adj-pull}. Hence the
comparison between the positive components transports
the entire evaluation divisor of
Theorem~\ref{ib:theta-descent}. Indeed \(u\) takes zero
to zero and identifies the two lines of sections and
their evaluation maps, up to a common base factor.
Under \(T_\delta\to T_{-\delta}\) the transported
divisor is the image of \(\Theta_\delta\) under
\(L\mapsto L^{-1}\), since \(\iota_A^*\) preserves it.
This gives a meaning to the divisor comparison in the
cancelled passages on scans 12 and 13 without postulating
an effective representative of a negative polarization.

\subsection{The integers on scan 13}

For any integer \(m\), Corollary~\ref{ib:adj-iteration}
gives \(F_A(L^m)\) class \(m^{n-1}\delta'\).
If \(L\) changes by \(\beta\in B\), its \(m\)-th
power changes by \(m\beta\), so the output changes by
\(m^n v(\beta)\). Consequently
\begin{equation}\label{ib:adj-scale}
 R_m=F_A(L)^{m^n}\otimes F_A(L^m)^{-1}
       \quad\text{is a section of }T_{(m^n-m^{n-1})\delta'} .
\end{equation}
The sign here fixes an order for taking the quotient.
For \(n\geq2\) the exponent is always even. At \(m=-1\)
it is \(2(-1)^n\). Thus the common divisor in the
deduction on scan~13 is the greatest common divisor,
two. The text reads \emph{ppcm} (least common multiple)
\cite[entry 673]{ib:ink59}. Compare also
\cite[first reading, S6 and S6R]{ib:reading59} and
\cite[Even Euler characteristic and divisibility]{ib:torsors5}. The deduction uses integral
linear combinations, as in \cite[Section 9]{ib:signproofs}.
In dimension one the differences are \(m-1\), including
a unit, and the degree-one component on the dual already
has the origin divisor.

\begin{lemma}[The comparison at minus one]\label{ib:adj-minus}
The section \(R_{-1}\) equals \(c_{\delta'}^{(-1)^n}\).
\end{lemma}

\begin{proof}
Use relative duality as in
\cite[Part G, G2b]{ib:picard-study}. For clarity,
write \(p:A\times_S B\to B\) and
\(W=\mathcal P\otimes p_A^*L\). Then
\[
 (Rp_*W)^\vee\simeq Rp_*(W^{-1}\otimes p_A^*\omega_{A/S})[n].
\]
Here \({}^\vee\) on a complex means its derived dual.
The line \(\omega_{A/S}\) comes from \(S\) by translation
of invariant differentials.

We give the base argument since on scan~14 even
degenerate classes occur. For a Noetherian base the
right adjoint of \(Rp_*\) on the structure sheaf is
\(\bigwedge^n\Omega^1_p[n]\)
\cite[Lemma 48.15.7]{picard:Stacks}. This calculation
uses the regular diagonal of the smooth morphism and
its conormal sheaf \(\Omega^1_p\). Test the displayed
isomorphism against a perfect complex on \(B\), using
the projection formula and adjunction. Both sides are
perfect, so these tests suffice. For general \(S\)
work locally on an affine base. Descend \(A,B\), their
product and the line \(W\) to a finitely generated
subring of the base ring, enlarging it so the two
schemes are smooth and proper of the given relative
dimension \cite[Lemmas 32.10.1--3, 32.8.9 and 32.13.1]{picard:Stacks}.
The dimension condition follows by discarding the
open and closed loci of other dimensions, empty in
the limit. Neither the group structures nor a chosen
trivialization of the canonical line is needed at
this stage. Pull back the isomorphism for this model.
Differentials commute with base change, and the perfect
direct images commute with derived base change here by
flatness of the projection. This proves the required
equality of relative classes.

Since \(W^{-1}\) uses \(\mathcal P^{-1}\), the right
side, up to a base line, is
\(\iota_B^*\Phi_A(L^{-1})[n]\).
Dualizing a perfect complex inverts its determinant,
and shifting by \(n\) raises it to \((-1)^n\).
Consequently
\begin{equation}\label{ib:adj-inverse}
          F_A(L^{-1})=(\iota_B^*F_A(L))^{(-1)^{n-1}} .
\end{equation}
Substitution in \eqref{ib:adj-scale} gives the stated
norm directly.
\end{proof}

\subsection{The double transform on scan 14}

Assume \(n\geq2\). Put \(a=\chi^{n-2}\), including \(a=1\)
if \(n=2\) and \(\chi=0\). Throughout, the component
of class \(\delta\) is on \(A\). On scan~14 the subscript
changes to \(B\) just after the two compositions
\cite[first reading, S7]{ib:reading59}.
The group acting on this component is \(B\).

\begin{theorem}[A section in even Euler characteristic]\label{ib:adj-even}
Let \(A/S\) be an abelian scheme of relative dimension
\(n\geq2\). For any N\'eron--Severi section \(\delta\)
of even Euler characteristic there is a symmetric section
\(\tau_\delta\) of \(T_{a\delta}\), natural under base
change and isomorphisms. For \(n=2\) it gives a line of
class \(\delta\) rigidified at zero, even in characteristic
two. No ampleness is needed.
\end{theorem}

\begin{proof}
Put \(H(L)=F_B(F_A(L))\). By
\eqref{ib:adj-repeat} and \eqref{ib:adj-box},
\[
 [H(L)]_{\mathrm{NS}}=a\delta,\qquad
 H(L\otimes\beta)=H(L)\otimes\beta^{a\chi}
                    \quad(\beta\in B).
\]
Indeed the second linear part is \(\lambda_{a\delta}=au\),
and \(auv=[a\chi]_B\). Hence for every \(\chi\)
\begin{equation}\label{ib:adj-section}
       S_\delta=L^{a\chi}\otimes H(L)^{-1}
                  \in T_{a(\chi-1)\delta}(S).
\end{equation}
This is the comparison of the two powers in
\cite[Section 4.4(b)]{ib:claude59}.
In applying \cite[Part G, G2b]{ib:picard-study} one must
match the linear parts before taking a quotient, as in
\cite[Chapter 28, Two applications in families]{ib:fourier28}.
Taking \(L^a\) to match just the class would leave a
factor \(\beta^{a-a\chi}\) on changing the representative.

All the constructions commute with inversion by
\eqref{ib:adj-sym}. Since the result is independent of
\(L\), the section \(S_\delta\) is symmetric. Write
\(C=c_\delta^a=c_{a\delta}\). We have the identity of
sections
\begin{equation}\label{ib:adj-squared}
          S_\delta^2=c_{a(\chi-1)\delta}=C^{\chi-1}.
\end{equation}
In fact the square of a symmetric class is its norm,
and \(c_{r\delta}=c_\delta^r\) using \(L^r\) in the norm.
When \(\chi\) is even put
\[
             \tau_\delta=S_\delta\otimes C^{1-\chi/2}.
\]
The coefficient of \(a\delta\) is
\((\chi-1)+2(1-\chi/2)=1\). This section is symmetric
and its square is \(C\). Any integers \(s,t\) with
\(s(\chi-1)+2t=1\) give the same answer \(S_\delta^s C^t\).
Indeed \(s=1+2j\) and \(t=1-\chi/2-j(\chi-1)\), so
\eqref{ib:adj-squared} cancels all extra factors.
This proves independence of the B\'ezout coefficients
over any base. If the locally constant integer \(\chi\)
varies, apply the construction on its open and closed
loci. The promised rigidification for a surface comes
from the origin, as in Section~\ref{ib:theta-pair}.
\end{proof}

There are two ways to introduce an integer \(m\) into
this argument. They account for two different readings
of the instruction to replace \(\delta\) by \(m\delta\)
on scan~14.

\begin{enumerate}
\item Replace the input class throughout
\eqref{ib:adj-section}. Then \(\chi\) becomes \(m^n\chi\)
by Riemann--Roch, \(a\) becomes \(m^{n(n-2)}a\),
and the class of \(S_{m\delta}\), expressed in terms
of \(\delta\), is
\begin{equation}\label{ib:adj-first}
               a\,m^{(n-1)^2}(m^n\chi-1)\,\delta .
\end{equation}
\item Keep \(L\) and replace the input to the
\emph{second} transform by \(F_A(L)^m\). Then
\(H_m(L)=F_B(F_A(L)^m)\) has class \(am^{n-1}\delta\)
and linear part \([am^n\chi]_B\). Thus
\begin{equation}\label{ib:adj-second}
      S_{\delta,m}=L^{am^n\chi}\otimes H_m(L)^{-1}
         \in T_{a(m^n\chi-m^{n-1})\delta}(S).
\end{equation}
This gives the displayed exponent on the page. Indeed
it combines \(S_\delta^{m^n}\) and
\eqref{ib:adj-scale} applied on \(B\) to \(F_A(L)\).
\end{enumerate}

For instance when \(n=2\), \(m=2\), \(\chi=2\), the
two coefficients are \(14\) and \(6\). At \(m=1\)
both give \(a(\chi-1)\). A further factor \(\chi\)
in the power towards the foot of the page gives a
multiple of this relation. That multiple alone would
lose the required odd factor when \(\chi\) is even.

The common divisor needed for \eqref{ib:adj-second} is
\[
       \gcd_{m\in\mathbf Z}(m^n\chi-m^{n-1})
                       =\gcd(\chi-1,2).
\]
Indeed the values at \(1,-1\) give \(\chi-1\) and
\((-1)^n(\chi+1)\), and if \(\chi\) is odd all values
are even. Even restricting to positive \(m\) gives the
same result. Modulo \(\chi-1\) the values at \(2,3\)
reduce to \(2^{n-1}\) and \(2\cdot3^{n-1}\),
whose greatest common divisor is two
\cite[Section 9]{ib:signproofs}.
In the cancelled line on scan~14 the wording passes
from \emph{pgcd} to \emph{ppcm}. The surviving prime
test requires divisibility of every value.
For the comparison with the diagonal and integer
calculations see \cite[computation note, Section 6]{ib:second-picard}.
The arithmetic controls annihilation. For the actual
section the comparison at \(-1\) gives, by
Lemma~\ref{ib:adj-minus} applied to the second transform,
\[
            S_{\delta,-1}=(S_\delta C)^{(-1)^n}.
\]
It therefore recovers precisely the norm used in the proof.

\subsection{Identification of the section on scan 13}

The remaining comparison concerns \(\tau_\delta\)
itself. The argument with changes of marking is available
for polarizations. The passage to all the classes in
the first line of scan~14 requires care since a morphism
to two-torsion cannot be detected by rational Chern
classes.

\begin{proposition}[Normalization of the even case]\label{ib:adj-norm}
Suppose two is invertible and \(\chi\) is even.
For \(n\geq3\) one has \(\tau_\delta=c_{(a/2)\delta}\).
For \(n=2\) it is the representative with refinement
zero on the radical and one off it.
\end{proposition}

\begin{proof}
First suppose \(\delta\) is a polarization. We give
the argument of \cite[Part G, G2b]{ib:picard-study}.
If \(n\geq3\), then \(a\) is even. Both the proposed
norm and \(\tau_\delta\) are natural sections of
\(T_{a\delta}\) on the full locus of the given degree.
If \(n=2\), the kernel of the polarization has even order,
so on each geometric fibre it meets \(A[2]\) nontrivially.
Indeed its two-primary part
is an \'etale group of even order. The alternating form
on the four-dimensional space therefore has rank at most
two. Theorem~\ref{ib:polar-parity} gives the second
natural choice on this locus. In both cases
Lemma~\ref{ib:polar-vanishing} gives equality.
This step would not follow from uniqueness on an
individual polarized variety, which in general has
many symmetric representatives.

For a general \(\delta\), first work on a geometric fibre.
Choose a representative \(L\) and an ample line \(J\)
of class \(\eta\). Put \(L_t=L\otimes J^{2t}\),
\(\delta_t=\delta+2t\eta\) for integral \(t\).
The form on two-torsion is independent of \(t\).
Also \(\chi_t=\chi(\delta_t)\) stays even. For any class \(\gamma\), \(\chi(\gamma)\) is odd
exactly when \(\lambda_\gamma\) restricts to an
isomorphism on two-torsion. For an isogeny use
\(\deg\lambda_\gamma=\chi(\gamma)^2\). Otherwise
the reduced connected kernel contains a positive
dimensional abelian variety and contributes nontrivial
two-torsion, and \(\chi(\gamma)=0\), as in
Lemma~\ref{ib:theta-one}. This proves parity without
any choice of bases.

For all sufficiently large \(t\) the class \(\delta_t\)
is ample, so the two sections in question agree there.
In dimension two this shows also that the fixed form has
rank at most two. If \(Q\) is the class prescribed by its
refinement for \(\delta\), then the corresponding class
for \(\delta_t\) is \(Q\otimes c_\eta^t\). Indeed
\(c_\eta\) is the square of a symmetric representative
locally, so its refinement is zero. In higher dimension
the proposed norm is
\((c_\delta c_\eta^{2t})^{\chi_t^{n-2}/2}\).

We explain why these equalities specialize back to \(t=0\)
in the \emph{integral} Picard group. For every line \(N\)
on either variety, \([N]-1\) is nilpotent in \(K_0\)
\cite[Chapter II, Proposition 8.8.4]{ib:weibel-KII}.
For a globally generated line take finitely many generating
sections, say \(r\). Their exact Koszul complex gives
\((1-[N]^{-1})^r=0\). Write an arbitrary line as a quotient
of two globally generated ones by twisting. Hence
\[
            [N^s]=\sum_{j\geq0}\binom{s}{j}([N]-1)^j
\]
is a finite sum for all integers \(s\), also for negative
\(s\). The operation taking a perfect complex to the
inverse determinant of its transform is additive on
\(K_0\) by Section~\ref{ib:det-coefficient}. It follows
that \(F_A(L_t)\) is a product of finitely many fixed
lines raised to integer-valued polynomials in \(t\).
Apply the same binomial formula on \(B\) to each of
these lines and its polynomial exponent. Thus \(H(L_t)\)
has the same description on \(A\). This property passes
to \(S_{\delta_t}\), \(\tau_{\delta_t}\) and both proposed
answers, since \(\chi_t\) is polynomial by Riemann--Roch
and even at all integers.

The quotient therefore has a sufficiently high forward
difference identically trivial, where the first difference
of \(U_t\) is \(U_{t+1}U_t^{-1}\). If the difference of
order \(r\) is trivial and the next \(r\) values are
trivial, then \(U_t\) is trivial too, since its exponent
in that difference is \((-1)^r\). Induct backwards
from the ample range. This proves equality at zero
without dividing in a group with two-torsion.

Finally both classes are symmetric, so their difference
over the original base is a section of \(B[2]\). This
finite \'etale scheme detects equality on geometric fibres,
also over nonreduced bases. This proves the proposition.
\end{proof}

\subsection{The surface question and a Jacobian of genus two}

Problem~6 of \cite[pp.~444--445]{ib:enonces} asks
whether the component on an abelian surface is trivial
when \(\chi\) is even. The statement there allows a general
N\'eron--Severi class. Problem~6 of
\cite[pp.~536--537]{ib:enonces-four} asks this for a relatively
ample class. The French example in the same edition
\cite[pp.~125--126]{ib:enonces-four} still treats the general
question. Its group calculation starts with annihilators of a
torsor class or with specified identities for the two maps and
the images of that class. It is the arithmetic of the argument
in \eqref{ib:adj-second}. The geometric identities and the
construction of the section require the two transforms above.

Over a field the obstruction is
the image of \(\delta\) in \(H^1(k,B)\) under the boundary
map in \cite[Section 4, (6)]{ib:ps}. Poonen and Stoll
denote that cohomology class by \(c_\lambda\). Our
\(c_\delta\) denotes the actual line class in \(T_{2\delta}\)
that kills the doubled obstruction. The distinction
between a symmetric representative and an arbitrary
representative is measured by the map from \(H^1(k,B[2])\)
to \(H^1(k,B)\), as in \cite[(3.2), (3.4) and Remark 3.8]{ib:pr}.
If the characteristic is different from two, the
surface case also follows over a field from
\cite[Proposition 3.12(f)]{ib:pr}, since the image
of two-torsion has order at most four. Proposition
3.12(b) of the same paper covers perfect fields of
characteristic two without a parity condition.

Here is how the steps of \cite[p.~445]{ib:enonces}
and \cite[p.~536]{ib:enonces-four} work for
families. The first map there takes the ordinary
determinant. The equality after pullback and the
cancellation of the isogeny for an ample class follow
from \eqref{ib:adj-pull}. The equivariance in the second
step is along \(-v\). In the third step its input on
the dual is antiample, so the argument using only the
zeroth direct image needs modification. The full perfect
complex gives a second ordinary determinant of class
\(\delta\) in dimension two by \eqref{ib:adj-repeat}.
Its linear part is \(u\), so the composite acts on the
group by \([-\chi]\). Taking the inverse determinant
at both steps keeps the ample components and gives
\([\chi]\). Either calculation in cohomology, together
with the norm, proves vanishing of the obstruction for
even \(\chi\). Theorem~\ref{ib:adj-even} gives the
section itself over arbitrary bases, including the case
of a nonample or degenerate input. The symmetric class
of Proposition~\ref{ib:adj-norm} uses the sign function
on an \'etale group. No such description in terms of a
finite vector space is assumed in characteristic two.

The final question in \cite[p.~445]{ib:enonces} and
\cite[p.~537]{ib:enonces-four} suggests an application to
real multiplication. We state explicitly the symmetry
required of the action. The distinction between the two
versions of Problem~6 matters here. The two classes in
the following decomposition have negative Euler
characteristic, so the ample case alone would not apply
to them.

\begin{corollary}[Real multiplication]\label{ib:adj-rm}
Let \(C/k\) be a smooth proper geometrically connected
curve of genus two over a field, \(J\) its Jacobian
with canonical polarization \(\lambda\). Suppose a real
quadratic order of discriminant \(D\equiv1\bmod8\) acts
on \(J\) over \(k\) by endomorphisms fixed by the Rosati
involution of \(\lambda\). There is a \(k\)-point of
\(\Pic^1_{C/k}\) whose square is the canonical class.
\end{corollary}

\begin{proof}
For \(z\) in the order let \(\delta_z\) be the class
with homomorphism \(\lambda z\). The Rosati condition
says precisely that this composite is symmetric, so the
class exists over \(k\) by \cite[1.2--1.3]{ib:dp}.
The assignment is additive because the homomorphism
of a tensor product is the sum. We show that
\(\chi(\delta_z)\) is the quadratic norm, including
its sign. After passing to an algebraic closure,
Riemann--Roch writes \(P(z)=\chi(\delta_z)\) as the
homogeneous rational quadratic polynomial
\(\delta_z^2/2\) on the quadratic field. It takes the
value one at \(1\), and \(P(z)^2=\deg(z)\) for
\(z\ne0\) in the order. Such a \(z\) is an isogeny since
its product with its conjugate is a nonzero integer.
Hence \(P(zw)^2=P(z)^2P(w)^2\) on the nonzero integral
pairs, a Zariski dense set. In the polynomial ring
the identity of squares forces one common sign, which
is positive at \((1,1)\). Over a splitting field use the
two embedding coordinates. A multiplicative polynomial
on coordinatewise products is a monomial with coefficient
one, by comparing the coefficients in the two pairs of
variables. Conjugation interchanges the coordinates,
so the exponents agree. Their sum is two, proving the
norm formula.

Take \(x=(1+\sqrt D)/2\) and \(y=1-x\) in the order.
Both norms are \((1-D)/4\), an even integer.
Also \(\delta_x+\delta_y=\delta_1\) since \(x+y=1\). Thus
\(\tau_{\delta_x}\otimes\tau_{\delta_y}\) is a symmetric
representative of \(\delta_1\) over \(k\), by
Theorem~\ref{ib:adj-even}. Here the two norms are
negative, so the extension beyond polarizations is
essential for this particular decomposition.
Under Theorem~\ref{ib:theta-curve} the symmetric locus
is exactly the fibre of squaring above \(\omega_C\)
in \(\Pic^1_{C/k}\). Compare
\cite[Section 4, Corollary 4]{ib:ps} for the underlying
torsor and \cite[Definition 3.15 and Theorem 3.16]{ib:pr}
for its fixed locus.
\end{proof}

The conclusion concerns a rational point of the Picard
scheme. It does not assert the existence of a rational
point on \(C\) or that every rational divisor class
on \(C\) has a divisor over \(k\).

\section{Sections of the universal Picard sheaf of curves}
\label{ib:franchetta}

The top of scan~10 of \cite{ib:montpellier59}
\cite[first reading, M4]{ib:reading59} suggests
a second way of recognizing the canonical class on scan~9.
Which classes on a smooth proper curve can be specified
functorially over the entire moduli site? The added
marking in genus one changes the answer. We take the
fibres to be geometrically connected. A section means
a class in the relative Picard sheaf for each family,
compatible with all base changes and isomorphisms of
families. The base of the moduli problem will be
\(\Spec\mathbf Z\) or the spectrum of a field.

\begin{theorem}[The modular question]\label{ib:franchetta-site}
For \(g\geq2\) the group of sections is infinite cyclic
generated by \([\omega]\). For \(g=1\) with the marked
section \(e\) it is infinite cyclic generated by
\([\OO(e)]\), and \([\omega]=0\). In both cases the
universal degree-zero section is unique.
\end{theorem}

For the genus-one qualification see
\cite[reading of cote 59, scans 8--13]{ib:booki} and
\cite[Section 4.2]{ib:claude59}. The marked section belongs
to the question itself \cite[entry 670]{ib:ink59}.
For the degree test and the range of the generic theorem
see also \cite[Section 8]{ib:signproofs} and
\cite[item 660]{ib:second-picard}. For the marked section
compare \cite[F117]{ib:integration-i}. On an elliptic curve
the relative differential bundle is pulled back from
the line of invariant differentials on the base.
Thus even on degrees the canonical class cannot
account for \(\OO(e)\).

There are three groups to keep apart. Arbarello and
Cornalba \cite[Theorem 2 and Section 4, pp.~168--169]{ib:ac87}
treat actual lines on the universal curve over an open
of the automorphism-free locus in characteristic zero,
using the pointed moduli space. In general
\(\Pic(X)/\Pic(S)\) for a family with universally
constant functions injects into \(\Pic_{X/S}(S)\).
An element of the latter group need have a representative
only locally. For the generic curve of genus \(g\geq3\)
over the function field of the coarse moduli space,
Schr\"oer's strong Franchetta theorem
\cite[Theorem 5.1]{ib:strong} computes the rational
points of the Picard scheme itself in every characteristic.
For the universal family over the stack the calculation
of actual lines modulo pullbacks is the weak Franchetta
theorem of Fringuelli and Viviani
\cite[Theorem 5.6]{ib:fv}. We first give the short
passage from that theorem to the question on the page,
then detail the ingredients in the pointed case used here.

\begin{proof}[Proof of Theorem~\ref{ib:franchetta-site}]
Work first over an algebraically closed field \(k\).
Write \(\mathcal M_{g,r}\) for the stack of smooth
proper curves with \(r\) distinct ordered markings,
and \(\mathcal C_{g,r}\) for its universal curve.
Over \(\mathcal M_{g,1}\) every relative class gives
a line on \(\mathcal C_{g,1}\) trivialized along the
marking \(p\). Indeed, normalize local representatives
by the inverse of their restriction to \(p\). The
isomorphisms preserving the trivializations are unique
since all units on the curve come from the base. This
gives effective descent, including along isomorphisms
of objects of the stack. Thus in the pointed case the
two groups of classes just distinguished coincide.

By \cite[Theorem 5.6]{ib:fv} the group obtained is
generated by \(\omega,\OO(p)\), freely for \(g\geq2\),
and with the sole relation \([\omega]=0\) for \(g=1\).
This gives the result in genus one. For \(g\geq2\)
pull a section of the unpointed problem to the pointed
problem and write its value as
\[
                        [\omega^r(sp)] .
\]
On a fixed curve the result must be independent of
\(p\). Hence for a fixed \(p_0\) the map
\(p\mapsto \OO(s(p-p_0))\) to the Jacobian is constant.
The Abel map induces the identity on the Jacobian,
so this implies \([s]=0\) on a positive-dimensional
abelian variety. Multiplication by a nonzero integer
is finite surjective, even when the characteristic
divides the integer. Thus \(s=0\). One may equivalently
compare the two markings on \(\mathcal M_{g,2}\).
Every smooth proper curve acquires a section fppf
locally, so equality after adding the marking suffices.
The degree of \(\omega\) proves independence.

Over an arbitrary field use faithfully flat descent
from an algebraic closure, since the generators already
exist over the field. For the full site over \(\mathbf Z\)
use the calculation over \(\mathbf Q\). The moduli stacks
in question are smooth over \(\mathbf Z\)
\cite[Fact 2.1]{ib:fv}. On a smooth atlas the generic
fibre over \(\mathbf Z\) is schematically dense by
flatness. The relative Picard sheaf is separated, as one
can check locally after a marking, where each degree
component is a copy of the Jacobian. The equalizer with
the given multiple of the generator is closed and hence
the whole atlas. Descent proves equality on the site.
This explains in what sense the characteristic-zero
calculation suffices, as suggested on the page.
\end{proof}

In particular the unpointed degree \(2g-2\) class on
scan~9, once constructed functorially with the indicated
degree, has to be \(K\). Even if it was constructed on
the family with an extra degree-\(d\) Picard parameter,
one must check its independence of that parameter
before using this argument. The diagonal calculation
of Theorem~\ref{ib:det-omega} does so directly and also
fixes the sign.

\subsection{Why the pointed group is integral}

Here are details of the one-marking calculation. They
explain the role of the two kinds of singular curves
in Section~\ref{ib:curve-normalization}. We follow
Schr\"oer \cite[Sections 2--5]{ib:strong} and the
extension to the lower genera in \cite[Section 5.3]{ib:fv}.
We use the standard moduli theorem for stable pointed
curves. For \(2g-2+r>0\) the compactified stack is
smooth with geometrically integral fibres, with the
smooth-curve locus dense
\cite[Fact 2.1]{ib:fv}, \cite[Sections 1 and 5]{ib:dm69}.
The node parameters of Proposition~\ref{ib:curve-moduli}
remain independent after adding smooth markings,
since moving such a marking is formally smooth.

First take \(g\geq2\). We use the rational Picard group
calculation of Moriwaki
\cite[Theorem 5.1 and Corollary 5.2]{ib:moriwaki}.
On the coarse moduli space of smooth twice-pointed
curves over \(k\), the rational group is generated by
the Hodge line and the two cotangent lines, interpreted
as rational classes. In that proof the cycle map on the
compactification is injective over \(\mathbf Q_\ell\)
and the second Betti number is bounded by the complex one.
The latter is computed by boundary restrictions in
\cite[Theorem (2.2)]{ib:ac98}. Independent tautological
classes detected by test families attain this bound
\cite[Proposition 4.1]{ib:moriwaki}. Restriction drops
the boundary classes. We use only this rational generation
result.

A line on the universal once-pointed curve restricts
away from the marked section to a line on
\(\mathcal M_{g,2}\). On the open where the first
pointed curve has no automorphisms, the stack agrees
with the coarse space. This open contains the generic
once-pointed curve. Indeed a smooth genus \(g\geq2\)
curve has a finite \'etale automorphism group over an
algebraically closed field, and a nonidentity
automorphism fixes only finitely many points. A divisor
on the open extends as a Weil divisor by closure, and
a positive multiple is Cartier by the \(\mathbf Q\)-factoriality
used in \cite[Corollary 5.2]{ib:moriwaki}.
Restrict the three generators to the punctured generic
curve. The Hodge line and the cotangent at the fixed point
come from the base, and the cotangent at the moving
point is the canonical line. Filling in \(p\) permits
a multiple of \(p\). Thus for a relative class \(L\)
there are integers \(b,c\) and \(m>0\) with
\begin{equation}\label{ib:franchetta-q}
                      L^m=\omega^b(cp).
\end{equation}
The equality of relative classes extends from the
generic point by separatedness on the integral stack.

This punctured-curve argument avoids a possible
ambiguity in the restriction calculation
\cite[Proposition 5.2]{ib:strong}. On the \emph{complete}
moving curve the cotangent at the moving mark picks
up the fixed point as well. In the surface \(X\times X\)
with fixed and diagonal sections, blow up their meeting
point \((p,p)\). The relative dualizing line acquires
the exceptional divisor. Its restriction to the strict
transform of the diagonal is \(\omega_X(p)\), since the
diagonal meets the exceptional curve once. The fixed
section similarly contributes \(\OO_X(p)\) modulo a
constant line. Thus the containment of the restrictions
in the subgroup used there is unchanged.

\subsection{Two specializations}

We describe the traits used in the proof. Start with
a stable once-pointed curve over an extension field \(F\)
of \(k\), with split nodes, and choose a smooth scheme
chart of the compactified stack with an \(F\)-point
above the curve. For example, on a neighbourhood where
a high power of \(\omega(p)\) gives the complete embedding
with formation of sections commuting with base change,
choose a projective frame. The resulting chart is the
locus of the corresponding embedded pointed curves
in the Hilbert scheme with its universal marking. A
frame exists over \(F\) since the curve itself is given.
This is the embedded-curve construction of
\cite[Section 5]{ib:dm69} with the marked point included.
Use the chart after extension to \(F\).

The completed local ring at this point has the form
\(F[[t_1,\ldots,t_N]]\) with the node parameters among
the \(t_i\). Send \(t_i\) to \(u_i t\) in
\[
           V=F(u_1,\ldots,u_N)[[t]]
\]
for algebraically independent \(u_i\). The substitution
is injective by considering the first nonzero homogeneous
part. Thus the generic point maps to the generic point
of the component of the smooth chart, and hence
dominantly to the moduli stack. At a node the smoothing
has equation \(xy=u_i t\) in completed coordinates.
The total space \(Y\) over \(V\) is regular and the
special fibre is the chosen curve over a purely
transcendental extension. This realizes the specialization
used in \cite[proofs of Propositions 3.1 and 4.1]{ib:strong}.
A line on the generic curve extends to \(Y\) by closure
of a divisor. Two extensions differ by a vertical divisor.

\begin{lemma}[Saturation of the coefficients]\label{ib:franchetta-sat}
For \(g\geq2\) both \(b\) and \(c\) in
\eqref{ib:franchetta-q} are divisible by \(m\).
\end{lemma}

\begin{proof}
Use the integral nodal curve in
\cite[Section 4 and Proposition 4.4]{ib:strong}.
Here one can implement independence of the points
directly by varying one at a time. Fix an elliptic curve
\(E/k\) and take for \(F\) the function field of
\(E^{2g-1}\), with its generic points
\(x_1,y_1,\ldots,x_{g-1},y_{g-1},p\) on \(E\).
Identify \(x_i\) with \(y_i\) for each \(i\) and mark
\(p\). The curve is integral, of genus \(g\), and stable.

Use the trait above. An extended line satisfies
\eqref{ib:franchetta-q} on \(Y\) since the integral
special fibre generates the vertical divisors and is
principal. Pull back to the normalization of that fibre.
The dualizing line pulls back to
\(\OO_E(\sum_i(x_i+y_i))\), since the canonical bundle
of \(E\) is trivial and the two branches of each node
allow simple poles. Hence on \(E\) over the residue field
we have a line \(U\) with
\[
                U^m=\OO_E\bigl(b\sum_i(x_i+y_i)+cp\bigr).
\]
Subtract the degree times the origin on each side and
identify \(\Pic^0_E\) with \(E\). Regard \(x_1\) as
variable with the other coordinates and the \(u_i\)
in the coefficient field. The point given by \(U\)
defines a rational map from \(E\) to \(E\) which extends
by properness over the smooth curve. Subtract its value
at zero. This gives a homomorphism \(h\) by rigidity.
Indeed its defect of additivity vanishes on the two
axes and hence everywhere. It satisfies
\([m]h=[b]\). If \(b\ne0\) the degrees give
\(m^2\deg h=b^2\), so \(m\mid b\). The divisibility is
automatic when \(b=0\). Varying \(p\) gives \(m\mid c\)
in exactly the same way. This argument also proves the
independence of \(\omega\) and \(\OO(p)\), since a
relation with \(L\) trivial would give \(h=0\) on both
tests.
\end{proof}

After subtracting the indicated integral combination,
we must exclude a torsion section of the Jacobian.
In genus one every degree-zero universal section on
the marked problem is already killed by two, by the
automorphism \([-1]\). Thus the following argument
finishes both calculations.

\begin{lemma}[Torsion on the pointed problem]\label{ib:franchetta-tor}
For \(g\geq1\) the Jacobian over \(\mathcal M_{g,1}\)
has no nonzero torsion section.
\end{lemma}

\begin{proof}
We recall Schr\"oer's pencil
\cite[Proposition 3.2]{ib:strong}. Take an ordinary
elliptic curve \(E_0/k\) embedded as a cubic by
\(\OO(3o)\), where \(o\) is the origin. In characteristic
zero any elliptic curve will do. If \(l\) is the flex
line at \(o\), take the pencil spanned by \(E_0\) and
the triple line \(3l\). Its generic cubic \(E\) over
\(F=k(T)\) is smooth and ordinary since these are open
conditions at \(E_0\). The base scheme on \(E_0\) is
\(9o\). In regular parameters \(z,w\) with \(E_0\)
given by \(z=0\) its ideal is \((z,w^9)\). It is resolved
by nine successive point blowups. In fact the equation
of the triple line restricts to a parameter to the
ninth power times a unit on the cubic. In the chart along the
strict transform of \(E_0\), dividing out the exceptional
factor changes \((z,w^j)\) to \((z_1,w^{j-1})\),
with \(z=wz_1\), and the other chart has no base point.
On each of the first eight exceptional curves the
leading forms of the generators are proportional,
so the curve is vertical. The ninth exceptional curve
maps with degree one to the pencil and gives \(o\) on
the generic curve. Indeed the generic plane cubic is
smooth at the common base point, and the blowups on it
are isomorphisms.

The Picard group of the blown-up plane is generated
by the pullback of a line and the exceptional curves.
It surjects onto \(\Pic(E)\) by closure of divisors.
The line restricts to \(3o\), so \(\Pic(E)=\mathbf Z[o]\)
and \(E(F)=0\). This last equality persists over a
purely transcendental extension by considering rational
maps from \(\mathbf P^1\) to \(E\) in one variable at
a time. Such maps extend and are constant.

For \(g\geq2\) attach \(g\) copies of \(E\) at their
origins to \(g\) different rational points of
\(\mathbf P^1_F\), and put the marking on the rational
component away from the nodes. In genus two the marking
gives that component its third special point
\cite[Theorem 5.6, Case I, Step II]{ib:fv}. For \(g=1\)
take \(E\) with its origin. Use the trait constructed
above. The special fibre \(Y_0\) has tree graph. Its
Jacobian is the product of the elliptic factors and
has no nonzero point over the residue field. This
follows directly by gluing at the split nodes as in
Proposition~\ref{ib:curve-units}.

We detail the specialization of torsion, especially
at the residue characteristic. Pull the torsion
section back to the generic curve. The marking supplies
an actual line. Extend it to \(Y\), then make its
multidegree zero on \(Y_0\) by twisting by components.
Indeed each elliptic tail has intersection one with
the central component, zero with the other tails and
self-intersection minus one since the full fibre is
principal. These twists clear the tail degrees and
hence also the remaining degree. A vertical divisor
of multidegree zero must by the same calculation be
a multiple of the full fibre. Thus an \(m\)-torsion
line extends to an \(m\)-torsion line \(N\) trivial
on \(Y_0\).

For completeness, in this equal-characteristic trait
one can see injectivity on torsion in
\cite[Lemma 2.2]{ib:strong} directly on the thickenings.
Units of the base give all global units on every
\(Y\bmod t^j\), by induction on \(j\) using
\(H^0(Y_0,\OO)=V/(t)\). If \(N\) is trivial on all
thickenings, its trivializations can therefore be chosen
compatibly. Formal functions \cite[III, 4.1.5]{ib:ega31}
gives a section on \(Y\) generating everywhere, since
it generates on \(Y_0\) and the image of its zero
scheme in the local base is closed.

Otherwise take the first nonzero class of \(N\),
say at order \(r\geq1\). With a trivialization modulo
\(t^r\) its transition functions are
\(1+t^r h_{ij}\), giving a nonzero class
\(\alpha\in H^1(Y_0,\OO)\) modulo \(t^{r+1}\).
Nonvanishing follows from the unit sequence and the
surjectivity on global units just proved. A power prime
to the characteristic multiplies \(\alpha\) by a unit.
In characteristic \(p>0\), taking the \(p\)-th power
gives \(1+t^{pr}h_{ij}^p\), so the class at order
\(pr\) is Frobenius applied to \(\alpha\). This is
nonzero. The normalization sequence identifies this
cohomology with the direct sum for the elliptic tails
(or the single elliptic curve), and ordinarity gives
injectivity of Frobenius, also over our imperfect residue
field. In a basis on each one-dimensional summand the
map is \(x\mapsto a x^p\) with \(a\ne0\).
Iteration contradicts triviality of \(N^m\).
Thus the section is zero on a dominant test, hence on
the integral moduli stack by separatedness.
\end{proof}

\section{The two products and the determinant in the Chow ring}
\label{ib:chow}

The second example on scan~10 of \cite{ib:montpellier59}
starts with a correspondence on cycles and ends with the
two compositions of Proposition~\ref{ib:adj-signed}.
What does the correspondence compute before passing to
the N\'eron--Severi group? There are two issues. The image
of a divisor is to be a curve class. Also, going from an
intersection power to a convolution power entails a sign,
which matters even for a principal polarization.

Work on a geometric fibre, as specified by the insertion
at the start of the example
\cite[first reading, M5]{ib:reading59}.
Let \(A\) have dimension \(n\geq1\), let \(B=A^\vee\)
and use the normalized Poincar\'e bundle \(\mathcal P\).
Write \(\operatorname{CH}^i\) for cycles of codimension \(i\)
modulo rational equivalence with \(\mathbf Q\)-coefficients.
Write \(\Psi\) for the operation denoted by \(\Phi\) on
this page, reserving \(\Phi_A\) for the complex in
Section~\ref{ib:adjugate}. Thus, with \(D=c_1(\mathcal P)\),
\[
 \Psi_A(x)=p_{B*}\bigl(p_A^*x\cdot\exp D\bigr),\qquad
 x*y=m_{A*}(x\boxtimes y)
\]
where \(m_A\) is addition. The units for intersection
and convolution are \(1\) and \([0_A]\), respectively.
The exponential terminates since the product has
dimension \(2n\).

\begin{example}[A point with two components]\label{ib:chow-point}
On a complex elliptic curve \(E\) choose a point \(x\)
of infinite order. Such points exist since the torsion
points form a countable union of finite sets. Then
\[
           \Psi_E([x])=1+c_1(\mathcal P_x).
\]
Indeed projection from \(\{x\}\times E^\vee\) to \(E^\vee\)
is an isomorphism. The second term is nonzero by biduality
and \(\operatorname{CH}^1(E^\vee)=\Pic(E^\vee)\otimes\mathbf Q\).
It disappears in cohomology. The two components come from
the decomposition \([x]=[0]+([x]-[0])\).
\end{example}

This is the test in \cite[reading of cote 59, scan 10]{ib:booki}
and \cite[F119]{ib:integration-i}.
Compare Tome~I.A, Chapter~3
\cite[Integral scalar factorizations through Jacobians]{ib:iafactor}.
The factorial bound there uses one integral power of \(D\).
Here one needs to account for every term in the exponential.

\subsection{Which direction has the sign?}

In cote~47 Grothendieck treats the two directions separately
\cite[scans 10--11]{ib:archive-en-ii}.
The first box has convolution on the source. On scan~11
the formula before applying the Chern character has
convolution on the target and a factor \((-1)^n\).
The product in the second box has to be read as that
convolution. For instance, on \(E\) put \(x=y=[0]\).
Then \(xy=0\) while the transforms are both \(1\).
Their intersection is \(1\), their convolution zero,
since the image of \(E^2\) by addition has dimension one.

For the comparison on that scan see
\cite[Section 4]{ib:checks47} and
\cite[The two products on cycles]{ib:fourier28}.
Kleiman \cite[Lemma 2A12 and Remark 2A13, pp.~377--378]{ib:Kleiman68}
takes a cohomology class \(u\) of K\"unneth type \((1,1)\).
Addition pulls each first-factor class of degree one back
to the sum of its pullbacks, so \(\exp(u)\) takes the
Pontryagin product to cup product. He records Lieberman's
isomorphism for the Poincar\'e class. These passages give
the direction with no sign. For the other direction the
factor can already be determined by the image of the unit.

\begin{proposition}[Inversion and the units]\label{ib:chow-products}
With \(\iota_A=[-1]_A\) one has
\begin{align*}
 \Psi_A([0_A])&=1,& \Psi_A(1)&=(-1)^n[0_B],\\
 \Psi_B\Psi_A&=(-1)^n\iota_A^*,\\
 \Psi_A(x*y)&=\Psi_A(x)\Psi_A(y),&
 \Psi_A(xy)&=(-1)^n\bigl(\Psi_A(x)*\Psi_A(y)\bigr).
\end{align*}
\end{proposition}

\begin{proof}
We give the field argument, comparing Mukai
\cite[Theorem 2.2, p.~156]{ib:mukai81} with Beauville
\cite[Proposition 3, pp.~243--244]{ib:beau83}.
Rigidification gives the first identity. For the second,
the length of the direct image at zero matters
\cite[Section 2]{ib:checks47}.
Here are the details of the argument of Mumford in the
form given by Schnell
\cite[Lemma 3.1 and pp.~1755--1757]{ib:schnell22}.
Choose an invariant volume form on \(A\).

Let \(N\) be a nontrivial line in \(\Pic^0(A)\).
A nonzero section multiplied by its pullback by inversion
would give a nonzero constant, trivializing \(N\).
In degree \(j\) addition followed on cohomology by restriction
along \(a\mapsto(a,0)\) gives the identity through
\[
 H^j(A^2,m_A^*N)
  =\bigoplus_{r+s=j}H^r(A,N)\otimes H^s(A,N).
\]
Here \(m_A^*N\simeq N\boxtimes N\) by the square theorem
after rigidification. Induction on \(j\) gives vanishing
in all degrees.

Consequently \(R^j p_{B*}\mathcal P\) is supported at zero
for every \(j\), by derived base change. Its global sections
give \(H^j(A\times B,\mathcal P)\) by Leray, since finite
support gives no higher cohomology. These groups vanish
above \(n\) by fibre dimension. The same holds for
\(\mathcal P^{-1}\), hence the groups for \(\mathcal P\)
vanish below \(n\) by Serre duality on \(A\times B\).
Thus only \(R^n\) remains. Its fibre at the origin has
dimension one by top base change. By Nakayama it is
isomorphic to \(\OO_Z\) for a closed subscheme supported
at the origin.

For any coherent \(G\) on \(B\), duality for \(p_B\)
and the chosen form give
\[
 \operatorname{Hom}_B(\OO_Z,G)
 \simeq\operatorname{Hom}_{A\times B}(\mathcal P,p_B^*G).
\]
In fact the two sides are obtained by using
\(Rp_{B*}\mathcal P[n]\) and \(p_B^!G[-n]\), respectively.
Apply this to the identity of \(\OO_Z\). Its image under
\(\OO_Z\to k(0)\) is nonzero. By functoriality the
corresponding map on \(A\times Z\) restricts to a nonzero
constant on \(A\times\{0\}\). It is therefore an isomorphism
everywhere on \(A\times Z\). The universal property of \(B\)
implies that \(Z\hookrightarrow B\) factors through \(0\).
This proves length one, including the infinitesimal assertion.
See also the test with dual numbers in
\cite[What happens at the identity]{ib:fourier28}.

The tangent bundle of \(p_B\) is trivial. Applying
Grothendieck--Riemann--Roch to \(p_B\) and to the inclusion
of zero as in \cite[Section 7]{ib:borel-serre} gives
\(\Psi_A(1)=\operatorname{ch}(k(0)[-n])=(-1)^n[0_B]\).
For the composite, use the three factors \(A,B,A\).
The two Poincar\'e classes add to the pullback of the
class on \(A\times B\) by \((a,b,c)\mapsto(a+c,b)\),
by biduality and additivity. Integrating out \(B\)
therefore gives \(m_A^*\Psi_B(1)\), by flat base change.
This is \((-1)^n\) times the graph of inversion.
Interchanging \(A,B\) proves invertibility in both directions.

For convolution, work on \(A,A,B\). Pulling the kernel
back along addition on the first two factors gives
\(\exp(D_{13})\exp(D_{23})\). Pushing the product with
\(x\boxtimes y\boxtimes1\) down to \(B\) gives the product
of the two direct images by flat base change and projection
formula. Finally apply \(\Psi_B\) to
\(\Psi_A(x)*\Psi_A(y)\). The result is
\(\iota_A^*(xy)\), while applying it to \(\Psi_A(xy)\)
gives \((-1)^n\iota_A^*(xy)\).
\end{proof}

\subsection{Which divisors give curve classes?}

Write \(\operatorname{CH}^i_{(s)}(A)\) for the classes \(x\)
on which \([r]^*\) acts by \(r^{2i-s}\) for every nonzero
integer \(r\). Here \([r]\) is multiplication by \(r\).
We recall the calculation of Beauville
\cite[pp.~647--648, Propositions 1 and 2(b)]{ib:beau86},
who works over \(\mathbf C\). The field proof below
also applies in positive characteristic. For the distinction
on scan~10 see \cite[Section 8]{ib:signproofs} and
\cite[item 661]{ib:second-picard}. The argument with
individual powers of \(D\) works in greater generality
in \cite[How multiplication separates the summands]{ib:fourier28}.

\begin{proposition}[The second grading]\label{ib:chow-weight}
For \(0\leq i\leq n\) one has
\[
  \operatorname{CH}^i(A)
    =\bigoplus_{s=i-n}^{i}\operatorname{CH}^i_{(s)}(A),
 \qquad
  \Psi_A\bigl(\operatorname{CH}^i_{(s)}(A)\bigr)
   =\operatorname{CH}^{n-i+s}_{(s)}(B).
\]
In particular a class of codimension \(i\) goes to pure
codimension \(n-i\) precisely when it has grade zero.
\end{proposition}

\begin{proof}
For \(x\) of codimension \(i\), let
\(y_j=p_{B*}(p_A^*x\cdot D^j/j!)\). Its codimension is
\(q=i+j-n\). Base change on the second factor and
\((1\times[r])^*D=rD\) give \([r]^*y_j=r^j y_j\).
Also
\[
 \Psi_B([r]_*y)=[r]^*\Psi_B(y).
\]
Indeed pull the direct image back by the projection and
use the projection formula. Pulling the kernel back by
\([r]\) on either factor gives the same result.
Since \([r]\) is finite flat of degree \(r^{2n}\), this
gives
\[
 [r]^*\Psi_B(y_j)=r^{2n-j}\Psi_B(y_j).
\]
The term of \(\Psi_B(y_j)\) with kernel of exponent \(l\)
is an eigenvector of exponent \(l\), by the first
calculation. Distinct \(l\) give distinct codimensions.
Taking \(r=2\) therefore leaves only \(l=2n-j\), and
the codimension is \(q+l-n=i\).

By inversion the classes
\((-1)^n\iota_A^*\Psi_B(y_j)\) sum to \(x\).
They have exponents \(2n-j\), hence grades
\(s=2i-2n+j\). Since \(0\le q=n-i+s\le n\),
we obtain the displayed range. The sum is direct by the
distinct eigenvalues for \([2]^*\). Transforming back
gives \(y_j\), which has grade \(2q-j=s\).
Interchanging the two varieties proves equality of the
indicated spaces.
\end{proof}

For a line \(L\) put \(\Delta=c_1(L)\) and write
\[
 \Delta_0=\tfrac12(\Delta+\iota_A^*\Delta),\qquad
 \alpha=\tfrac12(\Delta-\iota_A^*\Delta).
\]
The theorem of the cube \cite[2.15--2.19]{ib:av-line}
gives \([r]^*\Delta=r^2\Delta_0+r\alpha\). Indeed, put
\(u_r=[r]^*\Delta\) and apply the cube to the three
maps \([r],[1],[-1]\). This gives
\(u_{r+1}-2u_r+u_{r-1}=u_1+u_{-1}\), which with
\(u_0=0\) gives the formula. The line
\(L\otimes(\iota_A^*L)^{-1}\) belongs to \(\Pic^0\).
Thus the two summands have grades zero and one.
The first represents \(\delta\) in the rational
N\'eron--Severi group. Only the first gives a curve
class on \(B\). The second gives a zero-cycle.

\begin{proposition}[The convolution power on scan 10]\label{ib:chow-det}
With \(M(L)\) the alternating determinant of
Section~\ref{ib:adjugate} and \(C=\Psi_A(\Delta_0)\), one has
\begin{equation}\label{ib:chow-two}
 c_1(M(L))=
   \frac{(-1)^n}{(n-1)!}\,C^{*(n-1)}
     +\frac{\Psi_A(\Delta_0^{n-1}\alpha)}{(n-1)!}
       \quad\text{in }\operatorname{CH}^1(B).
\end{equation}
The zeroth convolution power means \([0_B]\).
In the rational N\'eron--Severi group the first summand
alone gives \(\varphi(\delta)\).
\end{proposition}

\begin{proof}
By Riemann--Roch the class sought is the codimension-one
part of \(\Psi_A(\exp\Delta)\). The term
\(\Delta_0^a\alpha^b\) has grade \(b\), since pullback
respects products. Thus its transform has codimension
\(n-a\). We need \(a=n-1\), leaving only \(b=0,1\)
by dimension. The second summand of \eqref{ib:chow-two}
has grade one, so lies in \(\Pic^0(B)\otimes\mathbf Q\).
Indeed inversion negates it, and inversion fixes the
N\'eron--Severi group.

For \(n\geq2\) there are \(n-2\) multiplications in
the first term, giving the factor
\((-1)^{n(n-2)}=(-1)^n\) by
Proposition~\ref{ib:chow-products}. For \(n=1\)
use the formula for \(\Psi_A(1)\).
\end{proof}

For a symmetric line, \(\alpha=0\). One may in fact
choose a symmetric representative \(L_0\) on a geometric
fibre by divisibility of \(\Pic^0(A)\). For
\(L=L_0\otimes\mathcal P_b\), the class \(\alpha\)
is \(c_1(\mathcal P_b)\). Comparing \(L\) with \(L_0\)
in \eqref{ib:chow-two} and using
Proposition~\ref{ib:adj-signed} identifies the second term
with the class of \(-v(b)\) in \(\Pic^0(B)\otimes\mathbf Q\).
Thus the translation of the determinant measures exactly
what can be lost when replacing \(L\) by \(L_0\).
With \(L_0\) the unsigned power on
the page gives \(\varphi(\delta)\) in even dimension
and \(\delta'\) in odd dimension, for the exponential
kernel and the usual convolution. Equivalently, making
\((-1)^n\Psi_A\) the transform turns intersection into
convolution with no factor, but changes the transform
of the point \([0_A]\) and the sign of the degree-one
output in odd dimension. The boxed compositions on scan~10
use the ordinary determinant in every dimension.

\begin{example}[Three elliptic factors]\label{ib:chow-three}
Take a product of three elliptic curves with its product
principal polarization. Let \(H_i\) be the coordinate
divisor where the \(i\)-th coordinate is zero. Then
\(\Delta=\sum_i[H_i]\). On the dual write \(H'_i\)
for the corresponding divisors and \(C_i\) for the
coordinate elliptic curves. The transform of \([H_i]\)
is \([C_i]\). Indeed the normalized kernel is the exterior
product of the three kernels, and each of the two free
coordinates gives a minus sign. Addition maps \(C_i^2\)
to a curve, so \([C_i]*[C_i]=0\). For \(i\ne j\)
it identifies \(C_i\times C_j\) with the remaining
coordinate divisor. Hence
\[
       \tfrac12 C^{*2}=\sum_i[H'_i],\qquad
       c_1(M(L))=-\sum_i[H'_i].
\]
Replacing the Poincar\'e bundle by its inverse would leave
the two free-coordinate signs unchanged.
\end{example}

This is a calculation with rational cycles on geometric
fibres. It identifies exactly where the extra divisor of
grade one is lost in \eqref{ib:adj-cohom}. It does not
supply the integral descent in Section~\ref{ib:det-powers}
or distinguish two symmetric representatives differing
by a point of order two.

\chapter{Hyperplane restriction and Picard representability}
\label{ib:restriction}

Suppose that a line bundle is given on a smooth hyperplane section
\(Y\) of a smooth projective variety \(X\). Does it extend to \(X\)?
If it does, can two extensions differ? Grothendieck puts these
questions next to a table of equivalences in the Montpellier notes
\cite[cote~57, scans 96--97, folios 95--96]{ib:montpellier57}.
At the bottom of the table he changes the target. He asks
what happens to a line bundle on a sufficiently thick
neighbourhood of \(Y\). In dimension at least four such a bundle
extends uniquely up to isomorphism. The passage from \(Y\) to that
neighbourhood is where an obstruction can occur. We return to
the role of the ambient variety in
Section~\ref{ib:formal-comparison}.

Consider also a family of line bundles on \(X\) which becomes trivial
on \(Y\). Even when restriction detects every nontrivial line bundle
over the ground field, such a family may vary over the dual numbers.
This brings in the Picard scheme. A third question, especially important
for the punctured spectra in the opening pages of cote~57, is what
represents the functor of families in the first place.

\section{Three comparisons on a hyperplane section}
\label{ib:three-comparisons}

Let \(k\) be algebraically closed, let \(X\) be smooth, connected and
projective over \(k\), of dimension \(n\geq2\), and let \(Y\) be a
smooth effective ample Cartier divisor. Write \(L=\OO_X(Y)\),
\(A=L|_Y\), and let \(h\) be the section cutting out \(Y\).
Where we vary the hyperplane we specify a very ample system.
The divisor \(Y\) is connected by the connectedness theorem
\cite[XII, Corollary 3.5]{ib:sga2}, since the depth at each closed
point of \(X\) is \(n\). Thus \(X\) and \(Y\) are integral, and
their only global functions are constants.

For a proper \(k\)-scheme \(Z\), write \(\Pic(Z)\) for the group of
isomorphism classes of line bundles and \(\mathbf{Pic}_{Z/k}\) for
the fppf sheaf associated to
\[
  T\longmapsto \Pic(Z\times_k T)/\Pic(T),
\]
where the denominator means the image under pullback.
We use the same symbol for its representing scheme when it exists.
For \(X\) and \(Y\) this is Grothendieck's existence theorem
\cite[Theorem 3.1]{ib:fga232}. Over our field its \(k\)-points recover
the ordinary group. Indeed an fppf covering of the point admits a
section after choosing a nonempty member and a closed point of an
affine open of finite type. Consequently sheafification neither
identifies distinct classes nor adds any at this point.

The superscript \(0\) denotes the identity component. We write
\(\NS(Z)=\Pic(Z)/\mathbf{Pic}^0_{Z/k}(k)\) and use the superscript
\(\tau\) for the union of components over the torsion subgroup of
\(\NS(Z)\), as in \cite[\S1]{picard:FGA}. The group of points of
\(\mathbf{Pic}^\tau\) can contain elements of infinite order.
For example, the degree-zero line bundles on a complex elliptic
curve are parametrized by the curve itself. Its complex points
are uncountable, whereas the kernel of each positive multiple
of the identity is finite.

\begin{example}[Two surface sections]\label{ib:two-sections}
Consider the two tests of the table in
\cite[B04 and B08]{ib:57-reading}.
In the third Veronese embedding of \(\mathbf P^2\), a general
hyperplane section is a smooth plane cubic. The map on identity
components has source zero and target an elliptic curve. In the
Segre embedding of \(\mathbf P^1\times\mathbf P^1\), every smooth
hyperplane section has restriction map on the full groups
\[
                 \ZZ^2\longrightarrow\ZZ,\qquad
                 (a,b)\longmapsto a+b.
\]
\end{example}

\begin{proof}
Smoothness of the general cubic follows from Bertini
\cite[Tag 0FD6]{picard:Stacks}. Adjunction gives genus one, and
a \(k\)-point identifies the cubic with its Jacobian. Every line
bundle on the plane is a power of \(\OO(1)\), of degree zero on
a line only for the zeroth power. Moreover \(H^1(\mathbf P^2,\OO)=0\),
so the identity component is reduced by the tangent calculation
in \cite[Theorem~5.11]{ib:kleiman}. For the Segre embedding the
equation is bilinear. A matrix of rank one gives two intersecting
rulings, so smoothness forces rank two. After a change of coordinates
the equation is \(x_0y_1-x_1y_0=0\). Both projections identify the
diagonal with \(\mathbf P^1\). The projective bundle formula gives
the two generators on the product, and each restricts to
\(\OO_{\mathbf P^1}(1)\).
\end{proof}

The cubic explains why the general-section assertion for \(\Pic^0\)
in the table needs a dimension qualification even on points
\cite[Example 3.201]{ib:tomeIA}. The diagonal explains the cancelled
assertion about the full group on scan~99. Its kernel is generated by
\(\OO(1,-1)\), whose class has infinite order in the
N\'eron--Severi group. It says nothing against injectivity on
\(\mathbf{Pic}^\tau(k)\). The second calculation is the surface
example in the Picard and Jacobian study of GPT-6 Astra
\cite[Part~A, A2b]{ib:picard-study}. See also the comparison
with the deletion in \cite[\S23]{ib:lefs-study}.

\subsection{The centre of the neighbourhood}

The heading on scan~97 names \(X\) as the centre of \(X_m\).
Taken literally inside \(X\), this gives the zero ideal and a constant
tower. The comparison with \(Y\) has a precise published counterpart.
In Remark~6.8 of his Bourbaki expos\'e on existence
\cite[pp.~160--161]{ib:fga232}, Grothendieck uses \(X_m\) for the
neighbourhood of \emph{\(Y\)} and discusses its Picard \emph{scheme}.
His erratum \cite[Remark 6.8]{ib:fga232err} specifies smoothness
over \(k\). We write
\[
        I=\OO_X(-Y),\qquad Y_m=V(I^{m+1}),\qquad Y_0=Y.
\]
This notation also distinguishes the nilpotent ideal of a divisor
thickening from the nilpotents of a test scheme for the Picard functor.

\begin{theorem}[Restriction and the finite obstruction]
\label{ib:finite}
Suppose \(n\geq3\). Choose \(N\geq0\) so that
\[
       H^1(Y,A^{-m})=0\quad(m>N)
\]
and, if \(n\geq4\), so that \(H^2(Y,A^{-m})=0\) for \(m>N\) as well.
Such a choice is always possible. Restriction gives
\[
 \Pic(X)\ \xrightarrow{\ \sim\ }\ \Pic(\widehat X_Y)
       \ \xrightarrow{\ \sim\ }\ \varprojlim_m\Pic(Y_m).
\]
The projection to \(\Pic(Y_N)\) is injective, and is an isomorphism
if \(n\geq4\). In the latter range there is an exact sequence
\begin{equation}\label{ib:obstruction}
 0\longrightarrow H^1(Y,U_N)\longrightarrow\Pic(X)
  \longrightarrow\Pic(Y)\xrightarrow{\delta_N}H^2(Y,U_N),
 \qquad U_N=1+I/I^{N+1}.
\end{equation}
Here \(U_N\) has the multiplication of units on \(Y_N\), and the
cohomology is Zariski cohomology on the common topological space.
\end{theorem}

The effective Lefschetz theorem supplies a line bundle near the
divisor. Regularity then extends it across the remaining points.
Only after these steps do the successive obstructions on \(Y\)
compute restriction from \(X\). We follow Grothendieck's argument
\cite[XI, \S\S1--2 and XII, Corollaries 3.4--3.6]{ib:sga2}
and the finite description in \cite[Part A, A4]{ib:picard-study}.
Compare also \cite[Proposition 3.209]{ib:tomeIA}.

\begin{proof}
For the effective Lefschetz comparison the closed points of \(Y\)
have depth \(n-1\geq2\) on \(Y\) and depth \(n\) on \(X\).
The remaining closed points of \(X\) have depth \(n\) as well.
Thus completion is fully faithful on vector bundles on every open
neighbourhood of \(Y\), and every formal vector bundle comes from
one on such a neighbourhood \cite[XII, Corollary 3.4]{ib:sga2}.
In the criterion of \cite[Tag 0EL7]{picard:Stacks}, the sum of
local depth and dimension of the point closure is \(n>2\).
A bundle of formal rank one has rank one on a neighbourhood after
shrinking.

The complement of any such neighbourhood is finite over \(k\).
Indeed it is proper and closed in the affine scheme \(X\setminus Y\),
which is affine because a power of \(L\) gives an embedding with
hyperplane section a multiple of \(Y\). This removes no points of
codimension one. A divisor on the neighbourhood extends by closure,
and every Weil divisor on the regular scheme \(X\) is Cartier.
The groups of principal divisors agree under this correspondence,
since the function field and the codimension-one valuations agree.
This proves the first isomorphism.

For \(m>0\) the ideal of \(Y_{m-1}\) in \(Y_m\) is
\(I^m/I^{m+1}=A^{-m}\), of square zero. It has no global sections,
as \(A\) is ample on a positive-dimensional integral projective
variety. Indeed a nonzero section would give injections
\(A^{m r}\hookrightarrow\OO_Y\) for all \(r>0\), contradicting
the growth of the spaces of sections. Thus global functions on
\(Y_m\) inject into those on \(Y_{m-1}\), and constants lift.
By induction they are \(k\) at every level.

Given compatible classes, choose representatives and isomorphisms
between successive restrictions. These give a formal line bundle.
If two systems agree in each Picard group, an isomorphism chosen at
one level can be respected at the next. Any discrepancy is a global
unit, hence a scalar which lifts to the next level. Induction gives
an isomorphism of systems. This proves the second isomorphism.

The map \(a\mapsto1+a\) is additive on the square-zero ideal.
The exact sequence of units and the surjectivity on global units give
\begin{equation}\label{ib:one-step}
 0\longrightarrow H^1(Y,A^{-m})\longrightarrow\Pic(Y_m)
   \longrightarrow\Pic(Y_{m-1})\xrightarrow{o_m}H^2(Y,A^{-m})
\end{equation}
as in \cite[Tag 0C6R]{picard:Stacks}. For \(d=n-1\), Serre duality
and Serre vanishing give
\[
 H^i(Y,A^{-m})^\vee
    \simeq H^{d-i}(Y,\omega_Y\otimes A^m)=0
               \qquad(i<d,\ m\gg0)
\]
\cite[Remark 48.27.6 and Tag 0B5T]{picard:Stacks}.
This gives \(N\) as asserted. All transitions above \(N\) are
injective, so a compatible sequence is determined by its \(N\)-th
term. In dimension at least four all these transitions are
isomorphisms, so any \(N\)-th term extends uniquely as a sequence
of classes. Finally apply cohomology to
\[
  1\longrightarrow U_N\longrightarrow\OO_{Y_N}^{\times}
    \longrightarrow\OO_Y^{\times}\longrightarrow1.
\]
Surjectivity of the last arrow on global sections gives the zero
on the left of \eqref{ib:obstruction}.
\end{proof}

\paragraph{How to test a particular bundle.}
Take an affine cover of \(Y_N\) on whose reductions the bundle is
trivial. On double intersections lift the transition functions
\(g_{ij}\) to units \(\widetilde g_{ij}\), taking inverse lifts in
reverse order. The products
\(\widetilde g_{ij}\widetilde g_{jk}\widetilde g_{ki}\)
form a \(U_N\)-valued cocycle. Its class is \(\delta_N\) of the
bundle. Changing the lifts multiplies this cocycle by a coboundary,
and a trivial class lets us correct the lifts to a gluing datum.
Indeed finite intersections are affine, and the filtration by
\(1+I^j/I^{N+1}\) has quasi-coherent successive quotients \(A^{-j}\)
for \(1\leq j\leq N\). Induction makes those intersections acyclic
for \(U_N\), justifying the \v Cech calculation.

One can instead lift a level at a time. If \(o_m\) vanishes,
the set of lifts of the given class is a torsor under
\(H^1(Y,A^{-m})\). The next obstruction is evaluated on the chosen
lift. Keeping only the dimensions of the layer groups loses that
choice and the multiplication \((1+a)(1+b)=1+a+b+ab\).

The argument with units in Kahn's proof of
\cite[Lemma~3]{ib:kahn-smash}, following a discussion with Yves
Laszlo, gives the exponent on the cokernel in the range below.
We make the power explicit and include finiteness as in
\cite[Part~A, A4b]{ib:picard-study}. For the precise dimension
in the numerical application see Section~\ref{ib:numerical}.

\begin{corollary}[The characteristic prime]\label{ib:exponent}
If \(\operatorname{char} k=p>0\), take any \(e\geq0\) with
\(p^e\geq N+1\) in Theorem~\ref{ib:finite}. The kernel of
\(\Pic(X)\to\Pic(Y)\) is finite and killed by \(p^e\) for
\(n\geq3\). The same holds for the cokernel if \(n\geq4\).
\end{corollary}
\begin{proof}
The identity \((1+a)^{p^e}=1+a^{p^e}=1\) in \(U_N\) kills its
cohomology by \(p^e\). For \(n=3\) the kernel embeds in \(H^1(Y,U_N)\)
by injectivity at level \(N\). For \(n\geq4\) use
\eqref{ib:obstruction}, where the cokernel is the image of
\(\delta_N\).

Finiteness needs another argument, since a vector group over \(k\)
can have infinitely many points of exponent \(p\). For \(Z=X,Y\)
the group \(\NS(Z)\) is finitely generated
\cite[XIII, Theorem 5.1]{ib:sga6}. The reduced identity component
of its Picard scheme is an abelian variety by properness
\cite[Theorem 2.1(ii)]{picard:FGA} and smoothness of reduced
group schemes over a perfect field. Its \(k\)-points form a
divisible group with finite torsion of each fixed order
\cite[Proposition 39.9.11]{picard:Stacks}. Consequently
\(\Pic(X)[p^e]\) is finite. Every point of \(\mathbf{Pic}^0_{Y/k}(k)\)
is a \(p^e\)-multiple, so maps to zero in the bounded cokernel.
That cokernel is therefore a finitely generated group of bounded
exponent and is finite. This is the argument of
\cite[Part A, A4b]{ib:picard-study}.
\end{proof}

\begin{corollary}[Vanishing on the section]\label{ib:vanish}
For \(n\geq3\), if \(H^1(Y,A^{-m})=0\) for every \(m>0\), restriction
is injective. For \(n\geq4\), if in addition \(H^2(Y,A^{-m})=0\)
for every \(m>0\), it is an isomorphism.
\end{corollary}
\begin{proof}
Use \(N=0\) in the injectivity argument, respectively in both
parts of the comparison. This is the smooth case of
\cite[XII, Corollary 3.6]{ib:sga2}. The local rings of \(X\) at
closed points outside \(Y\) in the isomorphism case are regular of
dimension at least four, hence parafactorial.
\end{proof}

For the surjectivity assertion on its own, vanishing of the second
groups suffices when \(n\geq4\). Starting at \(Y\), choose lifts
successively by \eqref{ib:one-step} and use the formal comparison.
The first groups control uniqueness. This separates the two clauses
in the first row of the manuscript.

\subsection{When the section supplies the vanishing}
\label{ib:targets}

There is a difference between the quantifiers on two of the
sheets. The depth calculations in \cite[scan~58]{ib:montpellier58}
concern negative twists of sufficiently large absolute value.
In Corollary~\ref{ib:vanish} we need to reach the very first
twist. The following two cases of the comparison in
\cite[Part~A, A1Q]{ib:picard-study} illustrate how this can
happen. Both hypotheses are on \(Y\).

\begin{proposition}\label{ib:split-section}
Suppose \({\rm char}(k)=p>0\). If \(Y\) is quasi-\(F\)-split,
then \(\Pic(X)\to\Pic(Y)\) is injective for \(n\geq3\) and
bijective for \(n\geq4\). It is also bijective when \(n=4\)
and \(Y\) is Fano.
\end{proposition}

\begin{proof}
Write \(d=\dim Y\). In the first case the vanishing we need is
due to Nakkajima and Yobuko
\cite[Theorems~1.7 and 7.7, with trivial log structures]{ib:ny}.
It also follows from Petrov's decomposition of the de Rham
complex \cite[Corollaries~4.6 and 4.10(2)]{ib:petrov}. For
\(m>0\) take the ample bundle \(A^m\), forms of degree \(d\)
and cohomology in degree \(d-i\). If \(0<i<d\), the sum of
the degrees is \(2d-i>d\). Thus
\[
 H^i(Y,A^{-m})^\vee
    =H^{d-i}(Y,\omega_Y\otimes A^m)=0 .
\]

Here is the descent in the exponent in the first proof. We
spell it out because the cohomology in degree \(d-1\) matters
when \(d=2,3\). Use absolute Frobenius \(F\) and \(p\)-typical
Witt vectors of length \(r\). In the notation of
\cite[\S7, especially (7.3.4)--(7.4.3) and Lemma~7.5(2)]{ib:ny},
put \(E_r=F_*W_r(\OO_Y)/p\), with scalar action through
\(f\mapsto [f]^p\), where brackets denote Teichm\"uller lifts.
Quasi-\(F\)-splitting means that this map from \(\OO_Y\)
has a module retraction for some length \(h\)
\cite[p.~1]{ib:petrov}. Truncation gives a retraction for
every \(r\geq h\). Write \(B_r\) for the quotient of \(E_r\)
by \(\OO_Y\) and \(B_0=0\). The two sequences are
\[
\begin{aligned}
 0&\longrightarrow\OO_Y\longrightarrow E_r
                   \longrightarrow B_r\longrightarrow0,\\
 0&\longrightarrow F_*B_{r-1}\longrightarrow E_r
                   \longrightarrow F_*\OO_Y\longrightarrow0.
\end{aligned}
\]
Indeed the first coordinate of \([f]^p\) is \(f^p\), and
reduction of Witt vectors to their first coordinate has kernel
the image of Verschiebung \(V\). In characteristic \(p\),
\(pW_r=V(FW_{r-1})\), where \(F\) acts componentwise by
\(p\)-th powers. Modulo \(p\), the image of \(FW_{r-1}\)
in length \(r-1\) consists of the \([f]^p\). This follows by
writing a Witt vector as the sum of a Teichm\"uller lift and
a Verschiebung. The formula \(bV(c)=V(F(b)c)\) accounts for
the extra \(F_*\) in the second row
\cite[(5.41)--(5.43)]{Hazewinkel2008}. Taking the quotient
by the common copy of \(\OO_Y\) in \(E_r\) and \(E_1\) gives
\[
             0\longrightarrow F_*B_{r-1}
             \longrightarrow B_r\longrightarrow B_1\longrightarrow0.
\]

Fix \(L'=A^m\) and write \(D_e=(L')^{-p^e}\).
The sheaf \(B_1\) is locally free. Frobenius on the smooth
variety is finite flat, and \(1\) is part of a basis locally,
as it is nonzero modulo the maximal ideal of the base
\cite[Tag 0EC0]{picard:Stacks}. By duality and Serre vanishing,
for all \(e\geq e_0\) the sheaves \(D_e\) and \(B_1\otimes D_e\)
have zero cohomology below degree \(d\). So does
\(B_s\otimes D_e\) for every \(s\), by the last sequence and
the projection formula, since \(F^*D_e=D_{e+1}\).

Now descend one step at a time. If \(D_e\) and \(B_s\otimes D_e\)
have this vanishing for some \(s\geq h-1\) and \(e>0\), the
second row with \(r=s+1\), tensored by \(D_{e-1}\), gives it
for \(E_{s+1}\otimes D_{e-1}\). The first row splits, so both
\(D_{e-1}\) and \(B_{s+1}\otimes D_{e-1}\) inherit the vanishing.
Increasing the Witt length as the exponent falls gets us to
\(D_0\) without requiring an injection on top cohomology.

For a smooth Fano threefold \(Y\), Kawakami and Tanaka give
\(H^j(Y,\Omega^i_{Y/k}\otimes A^{-m})=0\) for \(i+j<3\) and
\(m>0\), in every positive characteristic
\cite[Theorem~7.2]{ib:kt2}. Take \(i=0\) and \(j=1,2\).
In particular, in the case \(\Pic(Y)=\ZZ K_Y\) with very
ample anticanonical bundle, the step of
\cite[proof of Theorem~6.3]{ib:kt1} concerning negative line
bundles uses precisely these two degrees. Since \(A^{-m}\)
is a multiple of \(K_Y\), they follow from
\cite[Corollary~4.5(1)]{ib:tanaka}. The degree range is
essential here. For \(A=\omega_Y^{-1}\) and \(m=1\),
\(H^3(Y,A^{-1})=k\) by duality. The Fano case includes
threefolds which are not quasi-\(F\)-split
\cite[Example~8.7]{ib:kt2}. Apply Corollary~\ref{ib:vanish}
in each case.
\end{proof}

\subsection{Reduction to dimension four}

\begin{proposition}[The four-dimensional test]\label{ib:fourfold}
For smooth hyperplanes in specified very ample embeddings, the
assertion that restriction on Picard groups is an isomorphism
in every dimension at least four is equivalent to the assertion
in dimension four. The same reduction works separately for
injectivity and for surjectivity.
\end{proposition}
\begin{proof}
We use the auxiliary cut of \cite[Part A, A1r]{ib:picard-study}.
If \(n>4\), choose \(b\) so large that on both \(Z=X\) and \(Z=Y\)
\[
       H^i(Z,L^{-a}|_Z)=0\qquad(1\leq i\leq3,\ a\geq b).
\]
This follows from duality and Serre vanishing since \(\dim Y\geq4\).
A general \(D\in|L^b|\) is smooth and meets \(Y\) transversally.
Indeed the sections define embeddings on both \(X\) and \(Y\),
so the smoothness opens given by Bertini intersect.
Put \(E=Z\cap D\) in either case. For each \(m>0\) the sequence
\[
 0\longrightarrow L^{-(m+1)b}|_Z\longrightarrow L^{-mb}|_Z
   \longrightarrow L^{-mb}|_E\longrightarrow0
\]
gives the vanishings in Corollary~\ref{ib:vanish} on \(E\).
Thus the vertical maps in the commutative square
\[
 \begin{array}{ccc}
  \Pic(X)&\longrightarrow&\Pic(Y)\\
  \downarrow\scriptstyle{\sim}&&\downarrow\scriptstyle{\sim}\\
  \Pic(D)&\longrightarrow&\Pic(Y\cap D)
 \end{array}
\]
are isomorphisms. The lower horizontal map is still restriction by
the original hyperplane, for the embedding of \(D\) given by
\(L|_D\) and the original sections. It has the same kernel and
cokernel as the upper map. Iterate until \(\dim D=4\).
\end{proof}

\begin{question}[Grothendieck, cote 57, scan 97]\label{ib:integral}
For a smooth connected projective fourfold over an algebraically
closed field of characteristic \(p>0\) and a specified smooth
hyperplane section, does every line bundle on the section extend
without imposing the cohomological vanishings? Is the kernel zero
for every such section?
\end{question}

The question of surjectivity is explicit on the sheet. The zero
kernel appears there as a boxed assertion. In the description above,
the two issues are the vanishing of the image of \(\delta_N\) and
the vanishing of \(H^1(Y,U_N)\), respectively. The exponent estimate
alone settles neither. For a fixed smooth model over an open
of \(\Spec\ZZ\), see Section~\ref{ib:fixed-model}. The
necessary Frobenius condition and a limit on its converse
are in Section~\ref{ib:degree-loss}.

\section{Families on the infinitesimal neighbourhoods}
\label{ib:families}

A thickening presents two different lifting problems. In passing
from \(Y_{m-1}\) to \(Y_m\) we vary the divisor and hold the base
fixed. In testing a morphism of Picard schemes we hold the divisor
fixed and vary the base. We shall use the exact sequence of units
in both ways.

\subsection{The Picard scheme of each neighbourhood}

Write \(P_Z=\mathbf{Pic}_{Z/k}\) for \(Z=X,Y,Y_m\). Choose a point
\(y\in Y(k)\) and use it on all these schemes. A line bundle on
\(Z\times T\) can be rigidified along \(y\times T\) by tensoring it
with the pullback of the dual of its restriction there. This operation
identifies the quotient by \(\Pic(T)\) with the isomorphism classes
of rigidified bundles. In fact
\[
             (Z\times T\longrightarrow T)_*\OO_{Z\times T}=\OO_T .
\]
On an affine base this follows by tensoring the calculation of
\(H^0(Z,\OO_Z)=k\) with the base algebra over \(k\). The calculation
for \(Y_m\) used only \(\dim Y>0\). Thus every automorphism of a
line bundle comes from a unit on \(T\), and a rigidified bundle
has no nonidentity automorphism. Isomorphisms between local
representatives, if they exist, are consequently unique and satisfy
descent. Faithfully flat descent of line bundles gives
\[
                   P_Z(T)=\Pic(Z\times T)/\Pic(T)
\]
already before sheafification. This is the use of a section in
\cite[\S2.5]{ib:fga232}.

For a finite dimensional \(k\)-space \(W\) let
\(\mathbf V(W)=\Spec\Sym(W^\vee)\), so its points over a
\(k\)-algebra \(R\) form the additive group \(W\otimes_k R\).

\begin{proposition}[Oort's argument for a divisor]\label{ib:oort}
Each \(P_{Y_m}\) is a group scheme locally of finite type over \(k\).
For \(m>0\) the restriction to \(P_{Y_{m-1}}\) is affine. There is
an exact sequence of fppf sheaves
\[
 0\longrightarrow \mathbf V(H^1(Y,A^{-m}))\longrightarrow P_{Y_m}
   \longrightarrow P_{Y_{m-1}}\xrightarrow{o_m}
       \mathbf V(H^2(Y,A^{-m})).
\]
In particular, its image is the closed subgroup cut out by \(o_m=0\).
\end{proposition}

\begin{proof}
We specialize Oort's argument \cite[\S\S6--8]{ib:oort62}, used in
\cite[Proposition 6.5 and Corollary 6.6]{ib:fga232}. The vanishing
of \(H^0(Y,A^{-m})\) simplifies the term coming from global units.
Over \(\Spec R\) the ideal of the smaller neighbourhood is again
square-zero. Its cohomology in degree \(i\) is
\(H^i(Y,A^{-m})\otimes_k R\), by the affine-cover complex and
flatness over \(k\). The map on global units is the identity on
\(R^\times\). Pullbacks from the base lift, and restriction to the
chosen point splits them off compatibly. Thus the sequence of
units gives the asserted sequence, exact on every affine test
scheme up to the final term. No surjectivity onto that term is
intended.

The assertion on existence starts with the smooth \(Y\).
Assume representability at level \(m-1\). By functoriality the
obstruction is a morphism to the indicated vector group. Over each
affine open of its zero scheme the tautological class lifts by
exactness. Translation by a lift identifies the inverse image of
the open with a product with \(\mathbf V(H^1(Y,A^{-m}))\).
Two lifts differ by a unique section of that vector group, so the
resulting affine spaces glue by translations. This represents
\(P_{Y_m}\) by a scheme affine and of finite type over the zero
scheme. The latter is closed in \(P_{Y_{m-1}}\), proving the claim
by induction.
\end{proof}

There is a useful distinction here between a projective scheme
over a field and a projective family. The neighbourhood \(Y_m\)
for \(m>0\) already falls outside the geometrically integral
hypothesis of \cite[Theorem 3.1]{ib:fga232}. The nilpotent reduction
above deals with it over the field. For the further passage to
proper schemes over a field see Murre's result as reported by
Grothendieck \cite[\S0(b)]{picard:FGA} and the account in
\cite[Corollary 4.18.3 and the ensuing discussion]{ib:kleiman}.
The base of a family cannot in general be treated one point at
a time.

\subsection{How much of a Kummer class has to lift?}
\label{ib:flat-classes}

Return to the line bundle \(M\) on \(Y\), in characteristic
\(p>0\). There is a test which uses the class of \(M\)
in degree two. It works even when no vanishing theorem
is available for the first few negative twists. For any
scheme \(Z\) in characteristic \(p\) let
\[
  \partial_r:\Pic(Z)\longrightarrow
        H^2_{\mathrm{fppf}}(Z,\mu_{p^r})
\]
be the boundary for the \(p^r\)-power map. Here \(r\geq1\).
The \(p^r\)-th roots of a unit are obtained on a finite
free cover by a monic equation. Passing to the small
\'etale site alone would lose this exactness
\cite[Tag~03PK]{picard:Stacks}.

Morrow's comparison \cite[Corollary~3.2, Theorem~3.4 and
Remark~3.6]{ib:morrow-log} relates the flat Kummer class
on the thickenings to the logarithmic Hodge--Witt class.
His Remark~3.9 credits earlier work of de Jong on the
flat formulation over finite fields. Here we can use
the units in the proof of Theorem~\ref{ib:finite}
directly. The calculation gives a test at a
\emph{specified} thickness, with the same coefficient
group on both sides.

\begin{lemma}[The flat Kummer class on a thickening]\label{ib:kummer-thick}
Let \(Z_0\hookrightarrow Z\) be a closed immersion of
schemes in characteristic \(p\) defined by an ideal \(J\)
with \(J^{p^r}=0\). A line bundle \(M_0\) on \(Z_0\)
extends to \(Z\) if and only if \(\partial_r(M_0)\)
comes from \(H^2_{\mathrm{fppf}}(Z,\mu_{p^r})\).
\end{lemma}

\begin{proof}
Use the two-term complex of \'etale sheaves in degrees
zero and one
\[
   K_Z=\bigl[\mathbf G_{m,Z}\xrightarrow{p^r}
                                      \mathbf G_{m,Z}\bigr].
\]
Its hypercohomology computes flat cohomology with
coefficients in \(\mu_{p^r}\). Indeed apply the derived
direct image from the flat to the \'etale site to the
Kummer sequence. For \(\mathbf G_m\) this direct image
is the ordinary sheaf of units in degree zero by
Grothendieck's comparison for smooth commutative groups
\cite[III, Lemma~11.1 and Theorem~11.7, part~1,
pp.~171--181]{ib:brauer-III}. This is the first step of
\cite[p.~1559]{ib:morrow-log}. The map from the second
term placed in degree one gives \(\partial_r\) in
cohomology, with the same convention on \(Z_0\).

Identify the small \'etale sites by topological invariance
\cite[Tag~04DY]{picard:Stacks}. Units lift locally through
a nilpotent ideal, and the subgroup \(U=1+J\) is killed
by \(p^r\). Thus there is a short exact sequence of complexes
\[
 0\longrightarrow [U\xrightarrow{0}U]
 \longrightarrow K_Z\longrightarrow K_{Z_0}
 \longrightarrow0 .
\]
The sequence of units maps into this sequence by inclusion
in degree one, after placing the units there. Consequently
the boundary of \(\partial_r(M_0)\) lies in
\[
       H^3_{\mathrm{\acute et}}(Z,U)
       \oplus H^2_{\mathrm{\acute et}}(Z,U)
\]
and has components zero and the ordinary obstruction
to lifting \(M_0\) from the units sequence, up to the
common sign of the boundary. Since \(H^1_{\mathrm{\acute et}}
(-,\mathbf G_m)=\Pic(-)\), this obstruction vanishes
precisely when \(M_0\) lifts. This proves sufficiency without
assuming that the proposed lift of the Kummer class is
itself the class of a line. Necessity follows by functoriality.
\end{proof}

\begin{corollary}[Kummer tests on an ample section]\label{ib:kummer-tests}
In the smooth projective setting of
Theorem~\ref{ib:finite}, assume \(n\geq3\).
For \(M\in\Pic(Y)\), the following are equivalent.
\begin{enumerate}
\item \(M\) extends to \(X\).
\item For every \(r\geq1\), \(\partial_r(M)\) extends to \(X\).
\item For arbitrarily large \(r\), \(\partial_r(M)\) extends
to \(p^rY=Y_{p^r-1}\).
\end{enumerate}
For \(n\geq4\) it suffices to extend one
\(\partial_r(M)\) to \(Y_N\) for any \(p^r>N\), with
\(N\) as in Theorem~\ref{ib:finite}.
\end{corollary}

\begin{proof}
The first two implications are immediate. For the converse
apply Lemma~\ref{ib:kummer-thick}. This gives lifts of
\(M\) to arbitrarily high order. These lifts were chosen
separately. For each fixed \(j\) consider the images in
\(\Pic(Y_j)\) of the sets of lifts to \(Y_m\), \(m\geq j\).
They form a decreasing sequence of nonempty cosets of
the images of
\[
              \ker\bigl(\Pic(Y_m)\longrightarrow\Pic(Y)\bigr).
\]
For each fixed \(j\) these cosets lie in the fibre of
\(P_{Y_j}\to P_Y\) over \(M\), an affine scheme of finite type
by the proof of Proposition~\ref{ib:oort}. The same
holds for the scheme kernels at every level. The image of each
kernel in the kernel at level \(j\) is closed on \(k\)-points.
Indeed Chevalley's theorem gives constructibility, since
over \(k\) a nonempty fibre of finite type has a \(k\)-point.
To see the last step, translate a nonempty open subset
of the closure contained in the image. The closure
is a subgroup on \(k\)-points. Indeed it is stable under
inversion and under translation by image points. Translating
the image by any point of the closure therefore stays in
the closure, and continuity gives the same for its closure.
Thus the subgroup is open in its closure, hence also closed,
by translation to its other cosets.

Thus the cosets stabilize, by noetherianity after translating
the first coset to its subgroup. The stable images at
\(j+1\) map onto those at \(j\), as is seen by taking
\(m\) large enough for both. Choose a compatible sequence.
Theorem~\ref{ib:finite} gives a line on \(X\). If
\(n\geq4\), the same theorem and the lemma with \(Z=Y_N\)
give the last assertion without any passage to a limit.
\end{proof}

The proof separates two operations in Morrow's integral
criterion \cite[Corollary~3.8, p.~1564]{ib:morrow-log}.
For \(k\) with finite \(p\)-basis he tests extension of the
class in \(H^2_{\mathrm{\acute et}}(Y,\ZZ_p(1))\), computed
by continuous cohomology in degree one of the logarithmic
de Rham--Witt sheaves \(W_r\Omega^1_{\log}\).
In his argument the maps \(d\log\) compare the systems
on the completion, and Theorem~3.4(ii) gives a formal
lift realizing a compatible lift of the classes. Effective
Lefschetz then gives the line on \(X\). In the corollary
above we test only existence, with no prescribed compatible
system of classes to realize. The exponent in the last
test comes just from \(1+I/I^{N+1}\).

The dimension bound in the published Corollary~3.8
is essential. In the first arXiv version, pp.~26--27,
the step from a formal line to a line on a neighbourhood
needs this qualification. On the smooth plane cubic of
Example~\ref{ib:two-sections} take a nontrivial line of
degree zero and order prime to \(p\). Such lines exist by
\'etaleness of prime-to-\(p\) torsion on the elliptic
curve. Its class vanishes in every flat test by divisibility,
and in the integral logarithmic group since that group is
a \(\ZZ_p\)-module. It extends formally, since the obstruction
at each step lies in degree two on a curve. Yet the only
line of degree zero on the cubic coming from the plane is
the trivial one.

The rational crystalline comparison in
\cite[Corollary~1.5 and Remark~1.6]{ib:morrow-cr} asks for
a rational line class upstairs inducing the indicated
\emph{Chern class}. In dimension three the pencil in that
proof requires a second section, with the two sections
having smooth common zero scheme. For an ample divisor the
construction of Claude Opus~5.5 \cite{ib:cyclic-pencil}
produces the second section on a cover. Take \(m\) prime
to \(p\) with \(L^m\) very ample and take a section \(b\)
of \(L^m\) with smooth divisor transverse to \(Y\).
On \(w^m=b\) the pencil of \(w\) and the pullback of \(h\)
has base locus \(V(b)\cap Y\), and its member above \(Y\)
is smooth. After applying Morrow's Theorem~1.4 to the
blown-up pencil over the smooth locus, the norm brings
down a multiple of the required class. One divides out the
degree in the rational group. For the proof with the
exceptional divisor and the norm see the treatment by
GPT-6 Astra \cite[section on rational divisor classes]{ib:pencil-check}
and Book~II, Tome~A, Chapter~7,
\emph{A pencil for rational divisor classes on an ample
section}. Tensoring with \(\QQ\) would erase the obstruction
of \eqref{ib:obstruction} in dimension at least four, since
it is killed by a power of \(p\).

\subsection{The other square-zero ideal}

\begin{proposition}[Restriction on tangent spaces]\label{ib:tangent}
Let \(b\geq1\), put \(D=bY=Y_{b-1}\), and let \(K_b\) be the
scheme kernel of \(P_X\to P_D\). Then
\[
 \Lie K_b=\ker\bigl(H^1(X,\OO_X)\to H^1(D,\OO_D)\bigr)
           = h^b H^1(X,L^{-b}),
 \qquad
 \dim_k\Lie K_b=h^1(X,L^{-b}).
\]
The same calculation holds on the identity components and on the
unions of torsion components. When \(K_b\) is finite and connected,
it is trivial precisely when \(H^1(X,L^{-b})=0\).
\end{proposition}

\begin{proof}
Take \(T=\Spec k[\epsilon]/(\epsilon^2)\). The kernel of restriction
to the special fibre for \(Z=X,D\) consists of line bundles given
by transition functions \(1+\epsilon a_{ij}\), modulo changes of
trivialization. The cocycle and coboundary laws are additive, and
global units on \(Z\) lift. This identifies \(\Lie P_Z\) naturally
with \(H^1(Z,\OO_Z)\), with the vector space law induced by addition
of the cocycles and scaling \(\epsilon\)
\cite[Theorem 5.11]{ib:kleiman}. Tangent vectors preserve fibre
products. In the exact sequence
\[
  0\longrightarrow L^{-b}\xrightarrow{h^b}\OO_X
        \longrightarrow\OO_D\longrightarrow0
\]
the map on global functions of \(X\) and \(D\) is an isomorphism.
Thus \(h^b\) acts injectively on the indicated first cohomology
and gives precisely the kernel. Open subgroups containing the
identity have the same tangent space. Finally, a finite connected
group scheme here has local Artin coordinate ring with residue
field \(k\). Zero tangent space says that the maximal ideal is its
own square, hence zero by Nakayama's lemma.
\end{proof}

For \(b=1\) this is the calculation of
\cite[Part A, R3/A3t]{ib:picard-study} for cote~57, scan~100.
The tangent space is isomorphic to \(H^1(X,L^{-1})\) on the ambient variety. The kernel
of \(P_{Y_1}\to P_Y\) in Proposition~\ref{ib:oort} instead uses
\(H^1(Y,A^{-1})\) on the divisor. The two groups classify changes in different objects.

\begin{lemma}\label{ib:open}
If \(n\geq3\), then \(P_X\to P_{bY}\) is an open immersion for all
sufficiently large \(b\). If \(n\geq4\), it is an isomorphism
already for each \(b>N\) with \(N\) as in Theorem~\ref{ib:finite}.
\end{lemma}

\begin{proof}
Take \(b>N\). Restriction is injective on \(k\)-points. We also
require
\begin{equation}\label{ib:ambient-two}
           H^1(X,L^{-b})=H^2(X,L^{-b})=0.
\end{equation}
This holds for \(b\gg0\) by duality and Serre vanishing. In the
range \(n\geq4\), it holds for every \(b>N\). Indeed the maps
\[
 H^i(X,L^{-a-1})\longrightarrow H^i(X,L^{-a})
                      \longrightarrow H^i(Y,A^{-a})
\]
are exact in the middle. For \(a>N\) the first map is surjective
for \(i=1,2\), so downward induction gives the assertion.

Put \(D=bY\). Condition \eqref{ib:ambient-two} makes restriction
on structure-sheaf cohomology an isomorphism in degree one and
injective in degree two. To see the effect on families, let
\(R'\twoheadrightarrow R\) be a surjection of \(k\)-algebras
with square-zero kernel \(J\). Suppose we have a class on \(X_R\)
and a lift of its restriction to \(D_{R'}\). Here and below a
subscript denotes change of base. For \(Z=X,D\) the kernel of
the units map for \(Z_{R'}\to\Spec R'\) under reduction to \(R\)
is \(1+\OO_Z\otimes_k J\). Its cohomology is
\(H^i(Z,\OO_Z)\otimes_k J\). As in Proposition~\ref{ib:oort}
global units lift and pullbacks from the base split off.

The obstruction on \(X\) maps to zero on \(D\), so vanishes by
injectivity in degree two. Choose a lift. The difference on \(D\)
from the prescribed lift comes from a unique difference on \(X\)
by the degree-one isomorphism. This gives existence and uniqueness
for the relative lifting problem. The morphism is formally
\'etale, hence \'etale since both schemes are locally of finite
type over \(k\) \cite[Tag 02HM]{picard:Stacks}. Its kernel is
\'etale over \(k\) with just one \(k\)-point, so is trivial. An
\'etale monomorphism identifies the source with its open image.
Indeed it is an fppf covering of that image, and its local inverses
agree by the monomorphism property. When \(n\geq4\) the image
contains every \(k\)-point by Theorem~\ref{ib:finite}. A nonempty
closed complement in a scheme locally of finite type over \(k\)
would contain a \(k\)-point.
\end{proof}

\subsection{Which components extend?}

An open immersion of algebraic groups identifies the identity
components, since an open subgroup is also closed. In dimension
three it remains to determine which other components occur. We explain
why a torsion component cannot be missed once \(b\) is large.

\begin{theorem}[Grothendieck's comparison on a thick section]
\label{ib:thick-scheme}
In the smooth setting of this chapter the conclusions of
\cite[Remark 6.8]{ib:fga232} hold. For all sufficiently large \(b\)
restriction induces isomorphisms
\[
 \begin{aligned}
 P_X^\tau&\xrightarrow{\ \sim\ }P_{bY}^\tau &&(n\geq3),\\
 P_X&\xrightarrow{\ \sim\ }P_{bY} &&(n\geq4).
 \end{aligned}
\]
In characteristic zero the same assertions hold for \(b=1\).
\end{theorem}

\begin{proof}
The second assertion for high \(b\) is Lemma~\ref{ib:open}.
For the first we give the positive-characteristic step in some
detail. We use the weak Lefschetz argument of Antieau, Bhatt and
Mathew \cite[Definitions 5.1, 5.4--5.5 and Proposition 5.7]{ib:abm},
and the flat cohomology theorem of Cotner and Zavyalov
\cite[Theorem 3.3.5(ii)]{ib:cz}. Their Theorem~3.4.4 gives
the comparison on \(P^\tau\) directly once the Hodge condition
below holds. Here the open immersion lets us use only their
finite-coefficient comparison over the field.

Write \(B=L^b\) and \(D=bY\). The section \(h^b\) of \(B\)
defines \(D\) by a non-zero-divisor. Thus \(D\) is a local complete
intersection over the field, in particular syntomic, and its
complement is affine. Choose \(b\) so large that Lemma~\ref{ib:open}
applies and
\begin{equation}\label{ib:kodaira}
 H^j(X,\Omega^s_{X/k}\otimes B^{-r})=0
             \qquad(j+s<n,\ s\geq0,\ r>0).
\end{equation}
Only finitely many sheaves of differentials occur. By duality the
groups in question are dual to positive-degree cohomology of
\((\Omega^s_{X/k})^\vee\otimes\omega_X\otimes L^{br}\).
Serre vanishing applies simultaneously for all \(br\geq b\).
In the terminology of \cite{ib:abm}, \((X,B)\) is a Kodaira pair.

We verify that \(D\hookrightarrow X\) is a Hodge
\((n-1)\)-equivalence. Use cohomological indexing, write
\(\mathbb L_{D/k}\) for the cotangent complex, and take derived
exterior powers. For \(r\geq0\) the cone of
\begin{equation}\label{ib:kan}
 R\Gamma(X,\Omega^s_{X/k}\otimes B^{-r})
 \longrightarrow
 R\Gamma(D,\textstyle\bigwedge^s\mathbb L_{D/k}\otimes B^{-r}|_D)
\end{equation}
has zero cohomology below \(n-1-s\). The case \(r=0\) is the
required Hodge condition. For \(r>0\) the cone bound together
with \eqref{ib:kodaira} gives the same lower bound for the
target of \eqref{ib:kan}.

To prove these statements inductively, first restrict the ambient
forms to \(D\). The cone at this step is
\[
          R\Gamma(X,\Omega^s_{X/k}\otimes B^{-r-1})[1],
\]
which has the required bound. This proves the case \(s=0\).
For \(s>0\) the conormal triangle, with first term the line
bundle \(B^{-1}|_D\), gives a triangle
\[
 \textstyle\bigwedge^{s-1}\mathbb L_{D/k}\otimes B^{-1}|_D
   \longrightarrow \Omega^s_{X/k}|_D
   \longrightarrow \bigwedge^s\mathbb L_{D/k}
   \longrightarrow
   \bigl(\bigwedge^{s-1}\mathbb L_{D/k}\otimes B^{-1}|_D\bigr)[1].
\]
Indeed the filtration of the exterior power of the middle term
has only two graded pieces since the first term has rank one.
Equivalently, in the two-term presentation
\([B^{-1}|_D\to\Omega^1_{X/k}|_D]\) in degrees \(-1,0\),
the degree-zero term of the derived exterior power is
\(\Omega^s_{X/k}|_D\). The remaining terms have the successive
divided powers of the line in negative degrees, giving the last
complex in the triangle after division by this degree-zero
subcomplex. This works even when \(p\mid b\) and the conormal
differential of \(h^b\) is zero.
Twist by \(B^{-r}\) and take sections in the derived sense. The
cone for this second step has the asserted bound by the induction
hypothesis for \(s-1,r+1\), including the shift by one. The two
bounds give the bound for the composite.

Since \(n\geq3\), this gives a Hodge \(2\)-equivalence. The
finite-coefficient theorem just cited applies to a projective
syntomic ambient scheme of pure dimension at least three, with a
syntomic Cartier divisor, affine complement and this Hodge
condition. It gives an isomorphism in degree one of fppf cohomology
for every finite commutative \(k\)-group scheme. For a prime
invertible in \(k\) the input is the \'etale Lefschetz comparison.
In characteristic \(p\) their argument for \(p\)-power coefficients
uses the cotangent complex, which is why the calculation above
must allow a nonreduced \(D\). Take coefficients \(\mu_a\) for
any \(a>0\). Since the global units on both schemes are \(k^\times\),
which is divisible, the fppf Kummer sequences give
\[
                       \Pic(X)[a]\simeq\Pic(D)[a].
\]

Now take \(M\in P_D^\tau(k)\). There is an \(a>0\) for which
\(M^{\otimes a}\) belongs to \(P_D^0(k)\). The open immersion
identifies this last group with \(P_X^0(k)\). The latter is
divisible, so there is an \(N'\in P_X^0(k)\) whose \(a\)-th
power restricts to \(M^{\otimes a}\). The quotient of \(M\) by
\(N'|_D\) lifts as an \(a\)-torsion class. Thus \(M\) lifts to
\(P_X^\tau(k)\). The open immersion on these subgroups now misses
no closed points and is an isomorphism. This last step treats the
nilpotents in the Picard schemes by the lifting argument in
Lemma~\ref{ib:open}.

In characteristic zero, Kodaira--Akizuki--Nakano vanishing gives
\eqref{ib:kodaira} with \(B=L\)
\cite[Example 5.6(2)]{ib:abm}. On the smooth section it gives
the two vanishings of Corollary~\ref{ib:vanish} in their respective
dimension ranges. Hence restriction is injective on points and
\eqref{ib:ambient-two} holds for \(b=1\) if \(n\geq3\).
The same lifting and torsion arguments apply. When \(n\geq4\)
surjectivity on all points follows from Corollary~\ref{ib:vanish}.
\end{proof}

\paragraph{Where the vanishing is needed.}
For a full comparison by the argument of
\cite[Corollary 3.4.5]{ib:cz}, one must account for the difference
between vanishing on the ambient scheme and the hypothesis on the
section in \cite[XII, Corollary 3.6]{ib:sga2}. With the notation
\(D=V(h^b)\), the relevant terms for \(a>0\) are
\[
 H^2(X,B^{-a})\longrightarrow H^2(D,B^{-a}|_D)
  \longrightarrow H^3(X,B^{-a-1})
  \xrightarrow{h^b} H^3(X,B^{-a}).
\]
When the first group vanishes, the second is the kernel of the last
map. Ambient vanishing in degrees one and two by itself leaves that
kernel to be checked in this invocation of SGA~2. For \(n\geq4\)
and \(b\) sufficiently large the two third cohomology groups vanish
by duality and Serre vanishing. For the smooth section in
characteristic zero we have used vanishing directly on \(Y\).
These arguments establish the two cases needed here.

\section{Restriction to the reduced divisor}
\label{ib:reduced}

Return to the first three rows of Grothendieck's table
\cite[scan~97]{ib:montpellier57}. For \(Z=X,Y\) write
\(A_Z=(P_Z^0)_{\mathrm{red}}\), an abelian variety. The restriction
of \(P_X^\tau\) to \(P_Y^\tau\) has proper source, since the
source is a finite union of translates of \(P_X^0\).
Kweon asks separately whether this morphism is injective on
geometric points and whether it is a closed immersion for a smooth
hyperplane \cite[Question~7.7, p.~19]{ib:kweon}.
We use the numbering of Kweon's second arXiv text.
There are two schemes to compute here and a map between them.
For the first problem Kweon and Venkatesh
\cite[pp.~1, 21, 24--26, Theorems~6.10 and~6.16]{ib:kv}
give equations for \(P_Z^\tau\) and its group law. They
work with smooth connected projective varieties over a field
finitely generated over its prime field. After a large twist
they send a divisor to its complete linear system in a Hilbert
scheme. Addition of divisors then gives the graph of addition
on classes, after undoing one twist. A model for each of the
two groups leaves the question about restriction. We treat
this question for smooth ample divisors.

\begin{theorem}[The kernel on torsion components]\label{ib:kweon}
For \(n\geq2\) let \(K=\ker(P_X^\tau\to P_Y^\tau)\).
Then \(K\) is finite and its Cartier dual is connected. In
characteristic \(p>0\), \(K(k)\) is a finite \(p\)-group. In
characteristic zero \(K\) is trivial. For \(n\geq3\) the map
\(A_X\to A_Y\) is an isogeny, and
\(P_X^0(k)\to P_Y^0(k)\) is surjective.
\end{theorem}

\begin{proof}
We follow Kweon's proof \cite[Theorem 7.2]{ib:kweon} for the
finiteness and give the duality step in the form of Raynaud's
argument \cite[6.2.1--6.2.3]{ib:raynaud}, as in
\cite[Part A, R3u]{ib:picard-study}. For the isogeny compare
\cite[Proposition 3.199]{ib:tomeIA}.

Choose \(y\in Y(k)\) as base point. The homomorphism
\(\pi_1(Y,y)\to\pi_1(X,y)\) of \'etale fundamental groups is
surjective, and is an isomorphism if \(n\geq3\)
\cite[XII, Corollary 3.5]{ib:sga2}. Here the closed points of
\(X\) have depth \(n\), and in the second case the regular local
rings at closed points away from \(Y\) satisfy purity. For every
prime \(\ell\) invertible in \(k\) and \(r\geq1\), Kummer theory
identifies
\[
  \Pic(Z)[\ell^r]
  =H^1_{\mathrm{\acute et}}(Z,\mu_{\ell^r})
  =\Hom_{\mathrm{cont}}\bigl(\pi_1(Z,y),\mu_{\ell^r}(k)\bigr).
\]
Thus there are no nonzero points of order \(\ell\) in \(K\).
Its reduced identity component is an abelian subvariety of \(A_X\).
A positive-dimensional abelian variety has nonzero \(\ell\)-torsion,
so \(K\) has dimension zero. Being proper of finite type, it is
finite. This proves the claim on its points. In characteristic
zero a finite group scheme is \'etale, which finishes that case.

We explain why \(K\) contains no copy of \(\mu_p\) in positive
characteristic. The identification used by Raynaud is
\begin{equation}\label{ib:raynaud}
 \Hom(\mu_p,P_Z)\simeq H^1_{\mathrm{\acute et}}(Z,\ZZ/p).
\end{equation}
For our purpose it suffices to construct the map to the right,
compatibly with restriction, and verify that it detects zero.
A homomorphism on the left gives a rigidified line bundle on
\(Z\times\mu_p\). Its multiplicativity gives a commutative
extension over \(Z\)
\[
       1\longrightarrow\mathbf G_m\longrightarrow E
             \longrightarrow\mu_p\longrightarrow1
\]
on the bundle of nonzero frames. Indeed the tensor product
isomorphism over \(Z\times\mu_p\times\mu_p\) is unique with its
rigidification, so the associativity and symmetry diagrams commute.
The rigidified trivialization above the identity supplies the unit,
and the inverse follows from the pairing over mutually inverse
elements.

Splittings form an fppf torsor under
\(\Hom_Z(\mu_p,\mathbf G_m)\) taken as a sheaf, namely
the constant group \(\ZZ/p\). To check local existence, \(E[p]\)
surjects fppf locally onto \(\mu_p\), since a lift can be adjusted
by taking a \(p\)-th root in \(\mathbf G_m\) of its \(p\)-th power.
The kernel is \(\mu_p\), so \(E[p]\) is finite locally free by
descent. Its Cartier dual is an extension of \(\ZZ/p\) by
\(\ZZ/p\) killed by \(p\). A local lift of \(1\) splits the
dual extension and dualizing back gives the required local splitting.
The torsor is \'etale. A global splitting trivializes the original
bundle and hence gives the zero Picard morphism. Conversely the
zero morphism gives the trivial extension by uniqueness of the
rigidified multiplication. This proves the needed implication
in \eqref{ib:raynaud}. The inverse sends a torsor to the bundles
associated to its characters, as in \cite[Proposition 3.2]{ib:antei}.

The fundamental-group surjection makes restriction injective on
the right of \eqref{ib:raynaud}. Thus \(\Hom(\mu_p,K)=0\).
If \(K^\vee\) were disconnected, its group of components would
have a cyclic quotient of some prime order \(q\). Dualizing the
quotient would give \(\mu_q\subset K\), excluded for \(q=p\)
by this argument and for \(q\ne p\) by Kummer theory.
This proves connectedness of the dual.

If \(n\geq3\), restriction on the \(\ell^r\)-torsion groups above
is an isomorphism for every \(r\). The inverse limit under
multiplication by \(\ell\) is the Tate module of \(A_Z\).
Indeed the images of a compatible sequence in the finite
\(\ell\)-primary torsion of \(\NS(Z)\) are divisible there by
arbitrarily high powers of \(\ell\), so vanish. The Tate modules
have ranks \(2\dim A_Z\), whence the two dimensions agree.
The map \(A_X\to A_Y\) has finite kernel and closed image of
dimension \(\dim A_Y\), so is an isogeny. It is surjective on
points since \(k\) is algebraically closed.
\end{proof}

Connectedness of the dual is precisely what makes the finite
commutative kernel unipotent here. Indeed the algebra acting on
representations of \(K\) is \(\OO(K)^*=\OO(K^\vee)\), a local
algebra with residue field \(k\). Every simple representation
is consequently trivial. A composition series of the regular
representation gives a faithful upper unitriangular representation.
This still allows an \'etale subgroup \(\ZZ/p\) in characteristic
\(p\), whose dual \(\mu_p\) is connected. The marginal description
of the kernel as purely infinitesimal on scan~100 requires a further
argument about the particular section.

\begin{corollary}\label{ib:immersion-test}
Restriction \(P_X^\tau\to P_Y^\tau\) is a closed immersion if and
only if
\[
        K(k)=0 \qquad\text{and}\qquad H^1(X,L^{-1})=0.
\]
\end{corollary}
\begin{proof}
A closed immersion has trivial scheme kernel. Conversely the point
condition makes the finite scheme \(K\) connected. The tangent
calculation of Proposition~\ref{ib:tangent}, applied to the open
subgroups, gives \(K=0\). The morphism is then a monomorphism and
is proper since its source is proper and its target separated.
A proper monomorphism is a closed immersion.
\end{proof}

\subsection{Restriction when the divisor lifts}
\label{ib:fixed-model}

A condition on the divisor alone can settle both tests in
Corollary~\ref{ib:immersion-test}. This explains the answer
in Tome~I.A to an arithmetic question prompted by the boxed
entry on scan~97. For the question about primes one has a
fixed model. In the box one has a smooth pair over a field
\cite[scan~97]{ib:montpellier57},
\cite[\S\S3--4, 13 and 115]{ib:lefs-study}.

\Needspace{7\baselineskip}
\begin{proposition}[A test on the divisor for the scheme kernel]
\label{ib:section-kernel}
Suppose \(n\geq3\). If
\[
           H^1(Y,A^{-m})=0\qquad(m>0),
\]
then \(P_X\to P_{bY}\) is a monomorphism for every \(b\geq1\)
and \(P_X^\tau\to P_Y^\tau\) is a closed immersion.
If also \(n\geq4\) and \(H^2(Y,A^{-m})=0\) for every \(m>0\),
then \(P_X\to P_{bY}\) is an isomorphism for every \(b\geq1\).
\end{proposition}

\begin{proof}
Corollary~\ref{ib:vanish} gives injectivity on \(k\)-points
for \(b=1\). Use just degree one in the descending induction
of Lemma~\ref{ib:open}. In
\[
 H^1(X,L^{-m-1})\longrightarrow H^1(X,L^{-m})
              \longrightarrow H^1(Y,A^{-m})
\]
the first arrow is surjective for \(m>0\). Its source vanishes
for large \(m\) by duality and Serre vanishing. Thus
\(H^1(X,L^{-1})=0\), which kills the tangent kernel
by Proposition~\ref{ib:tangent}. This gives the closed immersion
on torsion components. The full kernel at \(b=1\) is locally of
finite type over \(k\) and has just one \(k\)-point. It lies
in the open subgroup \(P_X^\tau\), since a nonempty closed
complement would contain a \(k\)-point. It is therefore trivial.
For \(b>1\) its subgroup, the kernel for \(bY\), is trivial
as well. The last assertion is Lemma~\ref{ib:open} with \(N=0\).
\end{proof}

Suppose now that \(k\) has characteristic \(p>0\).
If \(Y\) lifts smoothly to the length-two Witt vectors \(W_2(k)\),
Raynaud's vanishing in Deligne and Illusie
\cite[Corollary 2.8(i), (2.8.2), pp.~257--258]{ib:di87}
gives
\[
 H^j(Y,\Omega^i_{Y/k}\otimes A^{-m})=0
       \qquad(m>0,\quad i+j<\min(p,n-1)).
\]
Here is why the strict inequality suffices even for a
high-dimensional divisor. Fix \(M=A^{-m}\). On the Frobenius
twist use the corresponding line \(M'\). Pullback by relative
Frobenius gives \(M^p\). If the groups with \(M^p\) vanish
in the indicated total degrees, the spectral sequence of the
de Rham complex pushed forward by Frobenius and tensored with
\(M'\) gives vanishing of its hypercohomology in those degrees,
by the projection formula. In degrees below \(p\) this
hypercohomology can be computed with the canonical truncation
below \(p\). The decomposition of the truncation
\cite[Theorem 2.1 and Lemma 2.9]{ib:di87} exhibits the groups
with \(M'\) on the twist as direct summands. Since \(k\) is
perfect this gives the vanishing with \(M\). Start with a
high \(p\)-power of \(M\), using Serre duality and Serre
vanishing. Deligne and Illusie credit the descending argument
to Szpiro \cite[Remarks 2.10(i)]{ib:di87}.

The first part of Proposition~\ref{ib:section-kernel} now
applies even for \(p=2\). For \(n\geq4\) and \(p\geq3\)
the second applies too. At \(p=2\) the displayed range
does not reach degree two. Neither a lifting of \(X\) nor a
lifting of \(A\) is used. For the very ample case on geometric classes see
\cite[Part K, 225, proof of A2Y]{ib:picard-study}.
The lifting arguments there and in
\cite[\S\S109, 111]{ib:lefs-study} use Langer's
vanishing for numerically flat coefficients with coefficient
\(\OO_Y\) \cite[Corollary 11.2, p.~2116]{ib:langer11}.
Langer's Theorem~11.3 on the \(S\)-fundamental group instead
assumes a lifting of the ambient variety.
For a Frobenius-split \(Y\), tensoring a splitting of
\(\OO_Y\to F_*\OO_Y\) by \(A^{-m}\) embeds \(H^j(Y,A^{-m})\)
in \(H^j(Y,A^{-pm})\). Iteration proves vanishing for
\(j<n-1\) in every positive characteristic. Compare the
quasi-\(F\)-split case in Proposition~\ref{ib:split-section}.

\paragraph{When the ambient variety lifts.}
There is a second way to make both tests in
Corollary~\ref{ib:immersion-test} vanish. Suppose \(X\) lifts
smoothly to \(W_2(k)\), with \(n\geq2\). Then
\(P_X^\tau\to P_Y^\tau\) is a closed immersion for
\emph{every} smooth ample \(Y\), without lifting \(Y\) or
its defining line bundle. For \(n\geq3\) the full Picard
scheme again has trivial kernel on every \(bY\).
For hyperplane sections compare Kweon
\cite[Theorem~7.4 and Question~7.7]{ib:kweon}.
We give the rank-one argument in
\cite[The ambient calculation]{ib:lift-choice} and
\cite[Chapter~7, When the surface lifts]{ib:height-IIA}.

Let \(P\) represent a \(k\)-point of \(P_X^\tau\).
Some power of \(P\) is algebraically trivial. Degree is
constant in a connected family on any projective integral
curve, so \(P\) and its inverse are numerically flat.
By Langer's Corollary~11.2
\cite[p.~2116]{ib:langer11}, applied in degree
\(1<\min(p,n)\),
\[
             H^1(X,P(-Y))=H^1(X,P^{-1}(-Y))=0 .
\]
There are two ways to get just the vanishing needed here
directly from \cite[Corollary~2.8, (2.8.2)]{ib:di87}.
For \(P\) in the kernel on points,
Theorem~\ref{ib:kweon} gives finite order. Hence suitable positive
powers of \(L\otimes P\) and \(L\otimes P^{-1}\) are ample,
so both bundles are ample and part~(i) applies. On a
surface one can dispense with finiteness. The two twists
have the same positive square and the same positive degrees
on curves as \(L\), which is precisely the numerical
hypothesis in part~(ii).

If \(P|_Y\) is trivial, lift a trivialization and its inverse
by the two vanishings. Their product on \(X\) is constant
and equals one on \(Y\). Thus \(P\) is trivial. Taking
\(P=\OO_X\) also kills the tangent kernel. This gives
the closed immersion, and for \(n\geq3\) the assertion on
the full kernel follows from Corollary~\ref{ib:exponent}
and the argument for \(bY\) above. When \(n=2\), lifting
\(Y\) alone would give vanishing only below degree one on
the curve. The nonvanishing in Theorem~\ref{ib:raynaud-all}
therefore rules out a smooth lift of the surface.
Whether \emph{every} smooth hyperplane section detects the
geometric points on torsion components without a lifting
hypothesis remains a separate question.

\paragraph{The fixed model.}
Let \(\mathcal X\) be smooth projective of relative dimension
\(n\geq3\) over a nonempty open \(S\) of \(\Spec\ZZ\).
Let \(\mathcal Y\) be a relatively ample effective Cartier
divisor smooth over \(S\). For every closed point \(p\in S\)
put \(k=\overline{\mathbf F}_p\). The map
\(\Spec W_2(k)\to\Spec\ZZ\) factors through \(S\), since
its only point maps to \(p\). Base change lifts the divisor.
On each component of the geometric fibre the foregoing proof
applies. Smoothness of \(\mathcal Y\) includes flatness,
so the divisor remains Cartier on each fibre. Each component
meets it by ampleness. Its pieces lift separately, since open
and closed subsets are unchanged by nilpotent thickening.
The Picard functor of the disjoint union is the product after
sheafification. Indeed a line bundle from the test scheme on
each piece becomes trivial on a common open cover. Thus at every \(p\in S\) the
geometric kernel scheme is trivial. For \(n\geq4\) at each
odd \(p\in S\) restriction is an isomorphism of Picard schemes.

The question in \cite[\S115]{ib:lefs-study} is whether,
for a very ample divisor and \(n\geq4\), the primes with
a nonzero kernel on geometric classes are detected by a set
of Frobenius elements in a finite abelian extension of \(\QQ\),
apart from finitely many primes. They form the empty set.
Take the extension \(\QQ/\QQ\), the empty subset of its
Galois group and the exceptional primes outside \(S\).
This is the fixed-model argument of GPT-6.3 Astra in
\cite[Chapter~14, \emph{Which primes can have a Picard kernel?}]{ib:ia-sign}.
The point of the descent in degree one above is that the
scheme assertion still follows if only the individual divisor
lifts. Nothing in the table requires such a lift.

\subsection{An abelian variety inside a Jacobian}
\label{ib:abelian-in-jac}

Over a global function field \(K\), a closed immersion of an
abelian variety \(A\) in a Jacobian \(J\) has an arithmetic
advantage. The rational points of \(J/A\) control the kernel on
torsors, including its part at the characteristic prime. This is
the embedding method mentioned by Milne
\cite[III, proof of Corollary~9.3, p.~296]{ib:milne-duality}.
For the passage up to isogeny see Geisser
\cite[proof of Corollary~5.4, pp.~21--22]{ib:geisser}.
Kahn \cite[Remark~9, p.~90]{ib:kahn-tate} uses a surjection
\(J\to A\), a map back whose composite on \(A\) is multiplication
by a positive integer, and cofinite type at the chosen prime.

We give the restriction argument from
\cite[proof of Proposition~13.2, pp.~62--63]{ib:openai-tate}.
It has the two tests in Corollary~\ref{ib:immersion-test}, here
for the identity component and a whole complete intersection.
The field of definition of the curve matters. The use of a
single curve for all modifications in Theorem~\ref{ib:common-jacobian}
below allows an extension of the ground field.

\begin{proposition}\label{ib:abelian-embedding}
Over an infinite field \(K\), let \(A\) be an abelian variety
of dimension \(g>0\). There is a smooth geometrically integral
complete intersection curve \(\Gamma\) through the origin of
\(X=A^\vee\) such that restriction gives a closed immersion
\[
           A=\mathbf{Pic}^0_{X/K}
              \longrightarrow J=\mathbf{Pic}^0_{\Gamma/K}.
\]
\end{proposition}

For context, Gabber treats embeddings in Jacobians
\cite[\S2]{ib:gabber}. Cadoret and Tamagawa
\cite[Theorem~1.2, Remark~1.3 and end of \S4]{ib:cadoret}
refer in particular to Gabber's Proposition~2.4(iii) and
Corollary~2.5. For principally polarized varieties over infinite
fields their theorem also bounds the genus in terms of the
dimension. Here we may take the degree as large as needed.

\begin{proof}
Use biduality \cite[Theorem~7.9]{picard:AbelianVarieties}.
For \(g=1\) take \(\Gamma=X\). Otherwise fix a very ample bundle
and take a sufficiently high power \(\OO_X(H)\). We require
\[
   H^a(X_{\bar K},\OO(jH))=0\qquad (a>0,\ j\ge1),
\]
possible by Serre vanishing. We also take the power at least
two. Sections vanishing at the origin span the cotangent space
there after a local trivialization. At any other geometric point
they separate first jets. Indeed multiply a section of the original
system vanishing at the origin but nonzero at the point by the
remaining system, which separates first jets there.

Choose \(g-1\) successive cuts through the origin. On a smooth
intermediate section of dimension \(d\), singularity at a fixed
geometric point off the origin imposes \(d+1\) linear conditions,
using the first jets just described. The incidence of singular
sections there has image of dimension strictly less than that of
the parameter space. At the origin singularity imposes \(d\)
conditions. We can therefore choose each section in a nonempty
open defined over \(K\), since \(K\) is infinite. This gives
a smooth complete intersection of dimension one through the
origin. Connectedness will follow from the same calculation as
injectivity on tangent spaces.

Work now over \(\bar K\). For any algebraically trivial line
bundle \(M\) on \(X_{\bar K}\),
\[
            H^a(X_{\bar K},M(-jH))=0\qquad(a<g,\ j\ge1).
\]
Indeed \(M^{-1}(jH)\) is a translate of \(\OO(jH)\). The map
\(x\mapsto t_x^*\OO(jH)\otimes\OO(-jH)\) to the dual is a
homomorphism by the theorem of the square and has finite kernel
by ampleness \cite[2.15--2.19]{ib:av-line}. Its image is closed
and has dimension \(g\), so is the entire dual. The vanishing
follows by duality since the canonical bundle is trivial.

In the Koszul resolution of \(M|_{\Gamma_{\bar K}}\), the
subcomplex \(M\) in degree zero gives the restriction map.
The quotient has terms that are sums of \(M(-jH)\) in degree
\(-j\), \(1\le j\le g-1\). Their cohomology contributes only
in total degrees \(\ge g-j\ge1\). Hence restriction is an
isomorphism on \(H^0\) and injective on \(H^1\).
For \(M=\OO\) the first assertion gives geometric connectedness
and hence, by smoothness, geometric integrality of \(\Gamma\).
The second gives injectivity on tangent spaces by
\cite[Theorem~5.11]{ib:kleiman}.

If \(M|_{\Gamma_{\bar K}}\) is trivial, then \(M\) has a nonzero
section. Its zero divisor has intersection zero with \(H^{g-1}\),
whereas every nonzero effective divisor has positive intersection.
Thus \(M\) is trivial. The geometric kernel has only the identity
point, and its maximal ideal is zero by the tangent calculation
and Nakayama's lemma. Triviality of the kernel descends to \(K\),
so we have a proper monomorphism and hence a closed immersion.
\end{proof}

\paragraph{The kernel on torsors.}
Now let \(K\) be a global function field. Write
\(\operatorname{Sha}(A/K)\) for the classes in \(H^1(K,A)\)
that are trivial over all completions. The fppf quotient
\(B=J/A\) is an abelian variety
\cite[4.38 and Example~4.40]{ib:av-quotient}. Thus
\[
   B(K)\longrightarrow H^1(K,A)\longrightarrow H^1(K,J)
\]
is exact. By Lang--N\'eron
\cite[Theorem~1]{ib:kahn-lang}, \(B(K)\) is finitely generated.
Indeed \(K\) is regular of finite type over its full field of
constants, and the trace has only finitely many points over
this finite field. Every \(A\)-torsor is smooth and acquires a
point over a finite separable extension. Restriction followed
by corestriction kills its class by the extension degree.
The image of \(B(K)\) is therefore finitely generated and
torsion, hence finite. The map
\[
        \operatorname{Sha}(A/K)\longrightarrow
        \operatorname{Sha}(J/K)
\]
has finite kernel. In particular finiteness for \(J\) implies
finiteness for \(A\). The finiteness input for Jacobians in
\cite[Proposition~13.2]{ib:openai-tate} uses a separate comparison
with the Brauer group of a surface. The restriction argument
proves the implication independently of that input.

\subsection{The N\'eron--Severi rows}

Read \(N\), \(TN\), \(LN\) in the table as the N\'eron--Severi
group, its torsion subgroup and the quotient by torsion. Denote
the latter two groups by \(T_Z\) and \(\Lambda_Z\). The rank
of \(\Lambda_Z\) is the Picard number \(\rho(Z)\).

\begin{proposition}\label{ib:ns}
Suppose \(n\geq3\). The restriction \(\Lambda_X\to\Lambda_Y\)
is injective. For \(n\geq4\) its cokernel is finite. The map
\(T_X\to T_Y\) is an isomorphism on each primary part of order
prime to the characteristic. There is an exact sequence
\[
 0\longrightarrow\ker(A_X(k)\to A_Y(k))
 \longrightarrow\ker(\Pic(X)\to\Pic(Y))
 \longrightarrow\ker(T_X\to T_Y)\longrightarrow0.
\]
The cokernel of \(\Pic(X)\to\Pic(Y)\) is that of
\(\NS(X)\to\NS(Y)\). For \(n\geq4\) it is an extension of the
cokernel on \(\Lambda\) by the cokernel on \(T\). In positive
characteristic both these last groups are killed by the power
of \(p\) in Corollary~\ref{ib:exponent}.
\end{proposition}

\begin{proof}
Use the two rows \(0\to A_Z(k)\to\Pic(Z)\to\NS(Z)\to0\)
for \(Z=X,Y\). Surjectivity on \(A_Z(k)\) in
Theorem~\ref{ib:kweon} shows that the kernel on \(\NS\) is the
image of the kernel on \(\Pic\) and identifies the two cokernels.
By Corollary~\ref{ib:exponent} and Theorem~\ref{ib:thick-scheme}
the kernel on \(\Pic\) is finite in every characteristic.
A class mapping to torsion in \(\NS(Y)\) therefore has some
positive multiple in a finite group, so is torsion in \(\NS(X)\).
This proves injectivity on \(\Lambda\) and the displayed kernel
sequence. Applying the snake lemma to \(0\to T_Z\to\NS(Z)\to
\Lambda_Z\to0\) gives the assertions on cokernels.

For \(\ell\) invertible in \(k\) the rows
\[
 0\longrightarrow A_Z[\ell^r](k)\longrightarrow
 \Pic(Z)[\ell^r]\longrightarrow T_Z[\ell^r]\longrightarrow0
\]
are exact by divisibility of \(A_Z(k)\). The middle map between
rows is bijective by Kummer theory. The first is injective and
the two groups have the same finite order by equality of the
dimensions. Thus the last map is bijective for every \(r\).
\end{proof}

This proves \(\rho(X)\leq\rho(Y)\) in dimension at least three
and equality in dimension at least four. The implication from
surjectivity on \(N\) to surjectivity on \(\Pic\) in the question
on scan~97 uses surjectivity on the identity components. In
positive characteristic, equality of ranks by itself detects
neither a finite index in the free quotient nor a missing torsion
class. The cancelled inequality in dimension two fails for the
Segre surface of Example~\ref{ib:two-sections}.

\subsection{Numerical classes and the last cut to a threefold}
\label{ib:numerical}

Let \(N^1(Z)\) denote Cartier divisors modulo numerical equivalence,
with integral coefficients. For \(Z=X,Y\) of dimension at least
two we have
\[
  N^1(Z)=\Pic(Z)/\mathbf{Pic}_{Z/k}^{\tau}(k)=\Lambda_Z .
\]
Here is the boundedness argument for the first equality
\cite[XIII, 3.13(iii) and Theorem 4.6(i),(iii),(vi),
pp.~641--647]{ib:sga6}. The degree on every integral curve is
constant in a connected algebraic family, by constancy of the
Euler characteristic there. Thus if a positive power is algebraically
trivial the degree is zero. Conversely, let \(D\) be numerically
trivial and \(H\) an ample class on \(Z\), of dimension \(s\).
The two numbers
\[
          D H^{s-1},\qquad D^2 H^{s-2}
\]
vanish since both pair \(D\) with a one-cycle. Already the
vanishing of these two numbers suffices. For all positive multiples
of \(D\) the first number is then bounded and the second bounded
below. The boundedness theorem, proved below as
Theorem~\ref{ib:two-coefficients}(1), puts the corresponding
line bundles in a family over a scheme of finite type. Two distinct
powers occur in the same connected component of the parameter
scheme. Their ratio is algebraically trivial.

Why keep track of the index in \(N^1\)? In reducing the Tate
conjecture for divisors over \(\mathbf F_p\) to lower dimension,
one wants all the rational divisor classes on a smooth section
of dimension at least three to come from upstairs. Kahn credits
Juan Felipe Castro C\'ardenas with raising the difficulty of
passing from a thick section to the reduced one
\cite[proof of Theorem~8, p.~90]{ib:kahn-tate}. Kahn there uses
a crystalline argument. His note~4, added in proof, refers to
the argument with units in \cite[Lemma~3, pp.~5--6]{ib:kahn-smash},
for which he thanks Yves Laszlo. This is precisely where a
bound on the exponent serves in place of vanishing on every layer.

\begin{corollary}\label{ib:numerical-cut}
Restriction \(N^1(X)\to N^1(Y)\) is injective for \(n\geq3\).
For \(n\geq4\) it is an isomorphism in characteristic zero.
In positive characteristic and this same range, its cokernel
is killed by every \(p^e\ge N+1\) as in Theorem~\ref{ib:finite}.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{ib:ns} to the two quotients just identified.
For the bound, choose a representative line bundle on \(Y\).
Its \(p^e\)-th power extends to \(Y_N\) since the obstruction
lies in \(H^2(Y,U_N)\), and hence to \(X\). In characteristic
zero take \(N=0\) by \eqref{ib:kodaira} on the smooth section.
\end{proof}

The dimension for the cokernel in this formulation of
\cite[Lemma~3]{ib:kahn-smash} matters. The following test comes
from \cite[section on the earlier reduction]{ib:tate-comparison}.
In the quadratic Veronese embedding of \(\mathbf P^3\), take the
hyperplane with equation \(x_0x_3-x_1x_2=0\) in the original
coordinates. The rank-one matrices give the Segre embedding
of \(\mathbf P^1\times\mathbf P^1\), smooth in every
characteristic. The generator of the ambient Picard group is
\(\OO_{\mathbf P^3}(1)\), even though the embedding uses its
square. It restricts to \(\OO(1,1)\). The ruling lines detect
both degrees, so on numerical classes the map is
\[
          \ZZ\longrightarrow\ZZ^2,\qquad a\longmapsto(a,a).
\]
Its cokernel is infinite cyclic. In Example~\ref{ib:two-sections}
the Segre surface itself was the ambient variety and the question
concerned the kernel.

\paragraph{The use in the reduction for one-cycles.}
The last cut required in \cite[Theorem~3, p.~6]{ib:kahn-smash}
goes from dimension four to three. If \(n=3\) one takes \(T=X\).
For \(n>3\), the input on moving cycles is the one in
\cite[Lemma~1]{ib:kahn-smash}, after Nori
\cite[proof of Proposition~5.3, p.~365]{ib:nori}. In that
construction one takes \(n-3\) equations in a sufficiently high
power of an ample system through the chosen support. They are
hyperplanes for the resulting embedding. We check the numerical
step for any smooth threefold \(i:T\hookrightarrow X\) cut out
scheme-theoretically by \(n-3\) such hyperplanes. The check does
not require smooth intermediate sections.

Write \(H\) for the hyperplane class, \(X_0=X\), and \(X_j\)
for the first \(j\) cuts. Each is a local complete intersection
of pure dimension \(n-j\). Indeed, inductively the previous
intersection is Cohen--Macaulay and pure. If the next equation
vanished on a component, the remaining hyperplanes would still
leave a subset of dimension at least four on it, by the projective
dimension theorem. Thus the equation misses every associated
point, proving the induction. In particular at closed points
of \(X_{j-1}\) the local rings are complete intersections of
dimension at least four, hence parafactorial, and of depth at
least four.

For \(m\) sufficiently large,
\[
   H^a(X_j,\OO_{X_j}(-mH))=0\qquad(a=1,2).
\]
Indeed in degree \(-b\) of the twisted Koszul resolution one
has copies of \(\OO_X(-(m+b)H)\), with \(0\le b\le j\).
By duality and Serre vanishing their cohomology contributes
only in total degrees at least \(n-b\ge3\). In characteristic
zero this holds for every \(m>0\) by \eqref{ib:kodaira} with
\(B=\OO_X(H)\) and \(s=0\). Thus
\cite[XII, Corollary 4.9(b) and Remark 4.10]{ib:sga2}
identifies \(\Pic(X_{j-1})\) with the Picard group of a
sufficiently thick \(X_j\) in \(X_{j-1}\). In characteristic
zero the section itself suffices. In positive characteristic
the units argument of Corollary~\ref{ib:exponent} kills each
successive cokernel by a power of \(p\). The product of these
powers kills the cokernel of the composite.

This proves surjectivity on \(N^1\) with rational coefficients.
For injectivity, a divisor \(D\) numerically trivial on \(T\)
has \(D H^{n-1}=D^2 H^{n-2}=0\) on \(X\), by the projection
formula and \([T]=H^{n-3}\). Apply the two-number criterion
above. In particular a rational basis of numerical divisors
restricts to a basis, as required for Kahn's compatible
projectors. One can see the implication for individual cycles
directly. If \(i_*\beta\) is numerically trivial for a rational
one-cycle \(\beta\) on \(T\), then
\[
           (i^*D)\cdot\beta=D\cdot i_*\beta=0
\]
for every divisor on \(X\). These tests exhaust the numerical
divisors on \(T\) over \(\mathbf Q\), so \(\beta\) is numerically
trivial. Thus this step of the threefold reduction uses precisely
the range of Corollary~\ref{ib:numerical-cut}.

\section{A fixed class on a varying hyperplane}
\label{ib:generic-section}

Let \(X\hookrightarrow\mathbf P^r_k\) be a fixed embedding.
Let \(S=(\mathbf P^r_k)^\vee\), let \(\Omega\) be an algebraic
closure of \(k(S)\), and let \(Y_{\bar\eta}\subset X_\Omega\)
be the geometric generic hyperplane section. The distinction at
the start of the argument on scans~99--100
\cite{ib:montpellier57} is between
\begin{align}
 H^1(X,\OO_X)&\longrightarrow
           H^1(Y_{\bar\eta},\OO_{Y_{\bar\eta}}),\label{ib:fixed-H1}\\
 H^1(X,\OO_X)\otimes_k\Omega&\longrightarrow
           H^1(Y_{\bar\eta},\OO_{Y_{\bar\eta}}).\label{ib:extended-H1}
\end{align}
A vector in the kernel of the second map may depend on the
hyperplane. Even in elementary linear algebra,
\((a,b)\mapsto a+tb\) is injective from \(k^2\) to \(k(t)\)
but kills \((-t,1)\) after scalar extension. The geometric
content of the manuscript is that the first map detects every
class defined over \(k\).
See the distinction and the linear example in
\cite[B05--B07]{ib:57-reading}.

\subsection{Three torsors in characteristic \texorpdfstring{\(p\)}{p}}

For this subsection let \(k\) have characteristic \(p>0\). We allow
\(X\) to be normal, integral and projective, of dimension \(n\geq2\),
as on scan~99. The geometric generic section is integral. Indeed
the general section is geometrically irreducible by Bertini
\cite[Lemma 37.32.3]{picard:Stacks}. The embedding is base-point
free and two hyperplanes may be taken to meet properly in codimension
two, with a third avoiding the generic point of a component of the
intersection. The generic section is smooth on the smooth locus
of \(X\) by \cite[Tag 0FD6]{picard:Stacks} applied there. The
singular locus has codimension at least two and its intersection
with the generic section has dimension at most \(n-3\).
Normality gives the depth condition \(S_2\) on \(X_\Omega\).
Thus the Cartier section satisfies \(S_1\) and, being generically
reduced, is reduced.

\paragraph{Reading the Frobenius formulas.}
For a proper integral \(Z\) over an algebraically closed field
of characteristic \(p\), write \(F\) for absolute Frobenius.
As in \eqref{ib:frobenius-sequence}, we work with sheaf
surjections. The exact sequences with maps \(F\) and \(F-1\) on the additive
group and the \(p\)-th power map on the multiplicative group give
\begin{align*}
 H^1_{\mathrm{fppf}}(Z,\alpha_p)
     &\simeq\ker(F:H^1(Z,\OO_Z)\to H^1(Z,\OO_Z)),\\
 H^1_{\mathrm{\acute et}}(Z,\ZZ/p)
     &\simeq\ker(F-1:H^1(Z,\OO_Z)\to H^1(Z,\OO_Z)),\\
 H^1_{\mathrm{fppf}}(Z,\mu_p)&\simeq\Pic(Z)[p].
\end{align*}
In each case the map on global sections preceding the connecting
homomorphism is surjective. On the Zariski site \(p\)-th powers
are injective on functions and on units because \(Z\) is reduced.
The first and third groups can therefore also be written as
the global sections of the sheaf quotients
\[
             \OO_Z/\OO_Z^p,\qquad
             \OO_Z^\times/(\OO_Z^\times)^p
\]
respectively. These are the formulas used below. In the transcription
of scan~100 the same superscript \(1-F\) occurs on both cohomology
groups, and the last quotient mixes functions and units. The two
exact sequences above those expressions on the sheet distinguish
the additive and multiplicative quotients. The third corollary
on scan~99 also gives \(X_\Omega\) as target. The argument about
restriction requires \(Y_{\bar\eta}\), as in the next corollary.
See the comparisons in \cite[Part~A, discussion following R3g]{ib:picard-study}
and \cite[\S\S25--33]{ib:lefs-study}.

For a concrete test of the two operators, take the cubic \(C\)
given by \(y^2z+yz^2=x^3\) in characteristic two
\cite[\S117]{ib:lefs-study}. The partial derivatives have no
common projective zero. In the exact sequence of this plane
cubic the boundary identifies \(H^1(\OO_C)\) with
\(H^2(\mathbf P^2,\OO(-3))\). The latter has basis \(1/(xyz)\)
in the \v Cech complex of the three coordinate opens.
If \(f\) is the equation of the cubic, the endomorphism
corresponding to Frobenius sends \(u\) to \(fu^2\). Indeed
squaring a local multiple \(fv\) gives \(f(fv^2)\).
Each term of \(f/(xyz)^2\) has at least one exponent
nonnegative, so vanishes in this cohomology group. Thus
\(\ker F\) has dimension one whereas \(\ker(1-F)=0\).
The two superscripts give different answers even on a smooth
proper curve.

\begin{lemma}[The incidence argument]\label{ib:incidence}
A nonzero differential in \(H^0(X_{\mathrm{sm}},\Omega^1_{X_{\mathrm{sm}}/k})\)
has nonzero restriction to the smooth part of the geometric generic
section in \(X_{\mathrm{sm}}\). The maps from \(X\) to
\(Y_{\bar\eta}\) on classes of \(\alpha_p\)-torsors and
\(\mu_p\)-torsors defined over \(k\) are injective.
\end{lemma}

\begin{proof}
The incidence variety of pairs \((x,H)\) with \(x\) smooth on
\(X\) and \(x\in H\) is a projective bundle over \(X_{\mathrm{sm}}\).
On the open where \(X\cap H\) is smooth of codimension one at \(x\),
the sheaf of relative differentials over \(S\) is locally free.
If the pulled-back form vanishes there on the geometric generic
fibre, it vanishes on the generic fibre by faithful flatness,
and hence on this entire integral open. Choose a closed point \(x\)
where the original form is nonzero and a tangent vector on which
it is nonzero. Since \(n\geq2\), the vector lies in some tangent
hyperplane. The embedding realizes this hyperplane by a linear
form vanishing at \(x\) with the prescribed nonzero differential
on \(T_xX\). This gives a pair in the open on which the relative
form is nonzero, a contradiction.

For an additive class take local equations \(z_i^p=b_i\), and
for a multiplicative class take \(z_i^p=u_i\) with \(u_i\) units.
The differences of the \(b_i\), respectively the ratios of the
\(u_i\), are locally \(p\)-th powers. Thus the forms \(db_i\),
respectively \(du_i/u_i\), glue on the smooth locus. They detect
the original class. Indeed the kernel of \(d:k(X)\to\Omega^1_{k(X)/k}\)
is \(k(X)^p\), as is seen on a \(p\)-basis over the perfect
ground field. If the glued form vanishes, the local functions
have \(p\)-th roots in \(k(X)\). Such roots are integral and so
are regular by normality, and the root of a unit is a unit.
Hence the original section of the sheaf quotient vanishes.
The forms pull back under restriction. Triviality on the geometric
generic section forces their vanishing there, so the first part
applies.
\end{proof}

\begin{proposition}[Classes over the ground field]\label{ib:ground}
The map \eqref{ib:fixed-H1} is injective. More generally, if \(G\)
is an affine commutative \(k\)-group scheme of finite type whose
reduced identity component is unipotent, then
\[
 H^1_{\mathrm{fppf}}(X,G)\longrightarrow
 H^1_{\mathrm{fppf}}(Y_{\bar\eta},G_\Omega)
\]
is injective.
\end{proposition}

\begin{proof}
We give the reduction of \cite[\S\S21--22, 24--26 and 128]{ib:lefs-study}
and \cite[Propositions~3.89 and 3.101]{ib:tomeIA}.
For a finite constant group, a connected finite \'etale cover
remains connected after extending the algebraically closed field,
and its pullback to the hyperplane is connected by
\cite[XII, Corollary 3.5]{ib:sga2} applied to the cover.
Indeed that cover is normal of dimension at least two, and
the pullback of the polarization under the finite map is ample.
Applied to the connected components of a torsor this detects
triviality. In particular it detects \(\ZZ/p\)-torsors.

Let \(W\) be the kernel of \eqref{ib:fixed-H1}. It is a \(k\)-space
stable under semilinear Frobenius. The first formula for torsors
and Lemma~\ref{ib:incidence} show that \(F\) is injective on \(W\).
Since \(k\) is perfect, it acts in a basis by
\(x\mapsto C(x_i^p)_i\) with \(C\) invertible. If \(s=\dim W>0\),
the equations \(x_i^p=(C^{-1}x)_i\) have \(p^s\) distinct solutions
over \(k\). Indeed their leading monomials in degree order are
pairwise coprime, so division gives the basis of monomials with
each exponent less than \(p\). The Jacobian is \(-C^{-1}\), hence
the resulting finite scheme is reduced. A nonzero solution would
give a nonzero Artin--Schreier class killed by restriction.
This proves \(W=0\).

The smooth connected unipotent subgroup has a filtration with
additive factors over \(k\). The finite commutative quotient has
a composition series with factors constant of prime order,
\(\alpha_p\) or \(\mu_p\)
\cite[XVII, 4.1.1--4.1.3]{ib:sga3},
\cite[proof preceding Corollary 3.3.4]{ib:cz}.
For an extension \(0\to H\to G\to Q\to0\), a class in the kernel
first maps to zero for \(Q\), hence lifts to a class for \(H\).
Its restriction is the boundary of a section of \(Q_\Omega\)
on \(Y_{\bar\eta}\). This section is constant since \(Q\) is
affine and \(Y_{\bar\eta}\) is proper integral. The point
of \(Q(\Omega)\) lifts to \(G(\Omega)\) since the fibre is a
nonempty scheme of finite type over an algebraically closed
field. The boundary therefore vanishes. Injectivity for \(H\)
finishes the induction.
\end{proof}

\paragraph{The hypothesis on the group.}
On scan~99 the displayed hypothesis is phrased in terms of
the absence of \(\mathbf G_m\) components. The English text
reads the subsequent reduction as referring to commutative
groups. The abbreviated French word there is uncertain
\cite[B06 and the reading of the reduction on scan~99]{ib:57-reading},
\cite[\S21]{ib:lefs-study}. The proof just given states
precisely the commutative hypothesis it uses. A different
reading, absence of multiplicative quotients with no
commutativity assumption, changes the answer even for a
smooth connected affine group.

\begin{example}\label{ib:sl2}
On \(\mathbf P^2\) a nontrivial \(\mathrm{SL}_2\)-torsor
becomes trivial along the geometric generic line
\cite[\S116]{ib:lefs-study}, \cite[Proposition~7.82]{ib:tomeIA}.
\end{example}

\begin{proof}
Choose a closed point \(z\). The ideal sequence and
\(H^1(\OO)=H^2(\OO)=0\) give
\[
 \operatorname{Ext}^1(I_z,\OO)
     =\operatorname{Ext}^2(k(z),\OO)=k .
\]
The last group is computed at \(z\), since the sheaf Ext
groups have point support. In the local ring \(R\) with
parameters \(a,b\), the Koszul sequence
\[
   0\longrightarrow R\xrightarrow{(-b,a)}R^2
       \xrightarrow{(a,b)}(a,b)\longrightarrow0
\]
represents a generator of
\(\operatorname{Ext}^1_R((a,b),R)=R/(a,b)\).
Every nonzero class differs from this generator by a unit.
Thus in a nonzero extension
\(0\to\OO\to V\to I_z\to0\) the middle term is free at
\(z\), and clearly locally free elsewhere. Its determinant
is trivial off \(z\), hence trivial on the plane by regularity
and codimension two. Yet \(h^0(V)=1\) since \(H^0(I_z)=0\).
After a choice of determinant trivialization, the oriented
frame torsor is therefore nontrivial.

Every line missing \(z\) gives an extension of \(\OO\) by
\(\OO\) on the line. It splits since \(H^1(\OO_{\mathbf P^1})=0\),
and a basis can be adjusted to the chosen determinant by
rescaling one vector. This applies to the geometric generic
line. Finally every character of \(\mathrm{SL}_2\) is trivial
on the two elementary additive subgroups, since the units in
\(k[t]\) are constants. They generate the group of \(k\)-points,
and these are dense in the reduced group. Hence there is no
nontrivial character.
\end{proof}

\paragraph{The hypothesis on the map.}
A marginal note on scan~99 raises the case of a given morphism
to projective space. Even dominance on its own does not
replace the embedding \cite[\S42]{ib:lefs-study}. In
characteristic zero take an elliptic curve \(C\) and a finite
map \(h:C\to\mathbf P^1\) of degree two. Take
\(C\times\mathbf P^1\to\mathbf P^1\) given by \(h\) on
the first factor. The inverse image of the geometric generic
point is two disjoint projective lines. Its first coherent
cohomology vanishes, whereas the source has
\(H^1(\OO)=H^1(C,\OO_C)\ne0\). Compare the non-dominant
example in \cite[Example~3.198]{ib:tomeIA}. Neither reading
specifies the additional hypotheses that one might impose on
the map or its image.

\subsection{From the generic point to an open set}

\begin{theorem}\label{ib:generic}
In characteristic \(p>0\), under the preceding normality hypotheses,
the geometric generic
kernel on \(P_X^\tau\) is finite, connected and unipotent.
Its tangent space is
\(H^1(X,L^{-1})\otimes_k\Omega\).
If \(X\) is smooth, there is a nonempty open in \(S\) over which
every geometric section is smooth and has these kernel properties.
Thus on this open restriction on \(P^\tau\) is injective on
geometric points, and is a closed immersion exactly when
\(H^1(X,L^{-1})=0\).
\end{theorem}

\begin{proof}
For the geometric generic kernel use
\cite[Part A, R3g and R3u]{ib:picard-study}. The proof of
Theorem~\ref{ib:kweon} for finiteness and connectedness of the
dual applies here. Normality gives properness of \(P_X^0\)
and depth at least two at closed points. The geometric generic
section is proper integral, which suffices for the unit and
rigidification arguments. No smoothness of that entire section
is needed.

Each geometric point in a finite kernel has finite order \(a\).
The scheme \(P_X^\tau[a]\) is finite over \(k\). Indeed it has
only finitely many components to consider, and in each with
an \(a\)-torsion point its reduced support is a translate of
the finite support of \(A_X[a]\). Every \(\Omega\)-point of this
finite \(k\)-scheme comes from \(k\). A nontrivial point in the
kernel would have a power of prime order. Kummer theory excludes
orders different from \(p\), and Lemma~\ref{ib:incidence} excludes
order \(p\) by the preceding descent to \(k\). Thus the kernel has
only the identity as geometric point. The tangent calculation is
that of Proposition~\ref{ib:tangent}, with constants \(\Omega\)
on both schemes after base change.

For the open-set assertion compare
\cite[Proposition 3.200]{ib:tomeIA}. On the smooth-member locus
\(S^\circ\), the universal section is projective and smooth over
the base with geometrically integral fibres. Its relative Picard
scheme is separated by \cite[Theorem 3.1]{ib:fga232}. The relative
kernel from \(P_X^\tau\times S^\circ\) is therefore closed in
a proper scheme of finite type over \(S^\circ\). It is finite over
the base since it is proper with finite geometric fibres. On
an affine open in the base let \(\mathcal J\) be the augmentation
ideal of its finite algebra. The geometric generic calculation
says \(\mathcal J^a=0\) on the generic fibre for some \(a>0\).
The module \(\mathcal J^a\) is finite, hence vanishes after shrinking
to a nonempty open. All geometric fibres there have just their
identity point. Apply Corollary~\ref{ib:immersion-test} after
each algebraically closed extension.
\end{proof}

This supplies the purely infinitesimal qualification on scan~100
and the general-section assertion for \(P^\tau(k)\) on scan~97.
It also explains the words \emph{sans partie fixe}. If a closed
subgroup of \(P_X^\tau\) over \(k\) becomes contained in the
generic kernel, it has only its identity point and is finite.
Every vector in its Lie algebra over \(k\) would vanish in
\eqref{ib:fixed-H1}. By Proposition~\ref{ib:ground} that Lie
algebra is zero, so the subgroup is trivial. Directions defined
only over \(\Omega\) need not descend in this way.

For smooth \(X\) and \(n\geq3\), Proposition~\ref{ib:ns} puts the
full kernel on points inside \(P_X^\tau(k)\). Hence on the same
open the full Picard group and the N\'eron--Severi group both
restrict injectively, and the identity components restrict
bijectively on points. In dimension two the full group can still
have the kernel of Example~\ref{ib:two-sections}.

\paragraph{Characteristic zero.}
Scan~100 suggests specialization. The specialization argument
is not developed on that leaf \cite[\S34]{ib:lefs-study}.
There is also a direct argument
for the normal variety of scan~99, as in
\cite[Proposition 3.89]{ib:tomeIA}. For every prime the
fundamental-group and Kummer arguments apply. They give a finite
kernel on \(P^\tau\) with no nonidentity points. Finite group
schemes in characteristic zero are \'etale by Cartier's theorem
\cite[Tag 047N]{picard:Stacks}, so the kernel and
its Lie algebra vanish. This proves injectivity even in
\eqref{ib:extended-H1}. The finite group factors in the proof of
Proposition~\ref{ib:ground} are now all constant. The same proof
by extensions handles \(G\). For the statement of the manuscript
and the issue of completing its first corollary compare
\cite[p.~110, section hyperplane g\'en\'erique]{ib:enonces}.

\section{Properness and descent across an open subset}
\label{ib:properness}

On passing from scan~100 to scan~101, one must specify the
components of the Picard scheme. The full scheme need not be
proper even for a normal projective curve. For \(\mathbf P^1\)
its components are indexed by all integral degrees. The assertion
about \(P^0\) in \cite[Theorem 2.1(ii)]{picard:FGA} also gives
properness of \(P^\tau\), since there are finitely many torsion
components. We give both arguments suggested by the notes, first
the one that avoids successive choices of sections.

\subsection{The punctured line}

\begin{lemma}\label{ib:depth-square}
Let \(j:U\hookrightarrow Z\) be a quasi-compact open immersion,
\(f:Z'\to Z\) faithfully flat and quasi-compact, and
\(U'=Z'\times_Z U\), with maps \(j':U'\hookrightarrow Z'\)
and \(g:U'\to U\). Suppose \(\OO_Z\simeq j_*\OO_U\) by restriction.
For the set \(\operatorname{Vect}\) of isomorphism classes of
finite rank vector bundles the square
\[
 \begin{array}{ccc}
  \operatorname{Vect}(Z)&\longrightarrow&\operatorname{Vect}(Z')\\
  \downarrow&&\downarrow\\
  \operatorname{Vect}(U)&\longrightarrow&\operatorname{Vect}(U')
 \end{array}
\]
is cartesian. The same is true of Picard groups. Consequently
injectivity, surjectivity or bijectivity of the bottom map on
Picard groups implies the respective property of the top map.
\end{lemma}

\begin{proof}
This is the square of \cite[scans~102--103]{ib:montpellier57}.
The formula for \(U'\) on scan~102 reads \(f^{-1}(X')\).
The square requires \(f^{-1}(U)\), as the arrows in it show.
Flat base change for the quasi-compact separated morphism \(j\)
gives \(f^*j_*F\simeq j'_*g^*F\) for any quasi-coherent \(F\)
on \(U\) \cite[Tag 02KH]{picard:Stacks}. Thus the structure-sheaf
condition holds on \(Z'\) as well, and conversely can be tested
there by faithful flatness. A local trivialization shows
\(E\simeq j_*j^*E\) for every vector bundle \(E\) on \(Z\).
By adjunction restriction is fully faithful, and likewise on
\(Z'\). This proves uniqueness of a preimage on isomorphism classes.

For existence take \(F\) on \(U\) and \(E'\) on \(Z'\) with
\(g^*F\simeq j'^*E'\). Put \(E=j_*F\). This is quasi-coherent,
restricts to \(F\), and satisfies
\[
             f^*E\simeq j'_*g^*F\simeq j'_*j'^*E'\simeq E'.
\]
Being finite locally free of the prescribed rank descends
faithfully flatly. The same construction respects an isomorphism
on \(U'\) chosen at the outset. In rank one this proves the
Picard assertion. A pullback of a bijection, injection or surjection
of sets has the respective property.
\end{proof}

The margin proposes replacing bundles by coherent sheaves.
Here is a precise form of that extension. Suppose \(Z,Z'\) are
locally noetherian. In the top row take coherent modules of depth
at least two at every point of the respective complements, and
in the bottom row take all coherent modules. The square is again
cartesian on isomorphism classes. Indeed, for coherent \(E\) the
depth condition is equivalent to \(E\simeq j_*j^*E\). In the
localization sequence its kernel and cokernel are the local
cohomology sheaves with support in the complement in degrees zero
and one. Their vanishing is the depth criterion, checked on affines
by the grade of the defining ideal on the module
\cite[see also Tag 0E9I]{picard:Stacks}. Hence pullback preserves
the condition by flat base change. Given compatible \(F,E'\)
as above, \(j_*F\) is of finite presentation by descent from
\(E'\), so coherent, and the same criterion applies. Compatibility
with \(E'\) supplies the coherence here. An arbitrary coherent
module on the open need not have coherent direct image.

\begin{proposition}[Laurent invariance]\label{ib:laurent}
Let \(Z\) be a locally noetherian normal scheme. Pullback induces
an isomorphism
\[
              \Pic(Z)\longrightarrow \Pic(Z[t,t^{-1}]).
\]
\end{proposition}

\begin{proof}
Evaluation at \(t=1\) is a left inverse. First suppose \(Z\)
is noetherian and integral. Write
\(q:Z[t,t^{-1}]\to Z\) for the projection. A line bundle upstairs
is represented by a Cartier divisor. On the generic fibre this
divisor is principal because \(k(Z)[t,t^{-1}]\) is a principal
ideal domain. Subtract the corresponding principal divisor upstairs.
Every remaining prime divisor is vertical. At its generic point,
flat going down shows that its image has codimension at most one,
hence exactly one. It is the entire inverse image of that prime
divisor of \(Z\), since this inverse image is integral of codimension
one. Its multiplicity under pullback is one, as a uniformizer
downstairs is still a uniformizer at its generic point upstairs.

The remaining divisor thus has Weil cycle \(q^*D\) for a Weil
divisor \(D\) on \(Z\). To see directly that \(D\) is Cartier,
restrict the Cartier divisor upstairs by \(t=1\). This section
has generic point outside the support, so the pullback is defined.
At each codimension-one point of \(Z\), the local equation upstairs
is a unit times the appropriate power of a uniformizer, by the
calculation just made and normality. Restriction therefore gives
exactly the coefficients of \(D\). The Cartier divisor obtained
downstairs pulls back to the original vertical divisor since
Cartier divisors inject into Weil divisors on a normal scheme.

This proof works for a locally noetherian integral \(Z\) as
well. One subtracts a single rational function on the generic
fibre, and the vertical support is locally finite. The calculation
at prime divisors and the section \(t=1\) commute with restriction
to affine opens. Finally the irreducible components of a locally
noetherian normal scheme are disjoint and open, so the assertion
follows component by component.
\end{proof}

For a normal variety over a perfect field one can also use precisely
the open subset of scan~101. Its smooth locus \(U\) contains all
codimension-one points, so normality supplies
\(\OO_Z=j_*\OO_U\). On the regular scheme \(U\) the vertical Weil
divisors in the proof are automatically Cartier. Apply
Lemma~\ref{ib:depth-square} with \(f=q\) to descend the conclusion
from \(U\) to \(Z\). On the punctured line we can evaluate at
\(t=1\), or at any other nonzero scalar. The zero section is
unavailable. The erratum
\cite[p.~303, correction to p.~12]{ib:fga236err} replaces the
line in the printed proof of \cite[p.~232]{picard:FGA} by the
punctured line.

\begin{corollary}\label{ib:proper-pic}
For a proper geometrically normal variety over a field the identity
component of the Picard scheme is proper.
\end{corollary}

\begin{proof}
We use Grothendieck's second proof \cite[Theorem 2.1(ii)]{picard:FGA}.
Compare \cite[Moduli Stacks, entries 54 and 60]{ib:agpic}.
Extend the field to its algebraic closure, since properness descends
and the identity component commutes with field extension.
We can treat the connected components of the variety separately.
Every map \(\mathbf G_m\to P_Z\) is constant by
Proposition~\ref{ib:laurent} and rigidification at a point of \(Z\).
The smooth connected group \((P_Z^0)_{\mathrm{red}}\) is an
extension of an abelian variety by a smooth connected affine group
by the Barsotti--Chevalley theorem. For the smoothness of the
affine group over our perfect field we use the proof of Rosenlicht
as given by Milne \cite[Theorem~5.1 and Notes~5.7]{ib:milne-bc}.
For Chevalley's argument by the Albanese map see
\cite{ib:chevalley} and \cite[Aside~5.6]{ib:milne-bc}.
If the affine group were nontrivial, it would contain a copy
of \(\mathbf G_m\) or \(\mathbf G_a\). Indeed a nontrivial torus
has a one-dimensional subtorus here, and in the absence of a torus
the group is unipotent, with a series of additive factors
\cite[XVII, 4.1.1 and 4.1.3]{ib:sga3}. Even a copy of
\(\mathbf G_a\) would give a nonconstant morphism from the open
punctured line. Thus the reduction is proper. The identity
component is separated of finite type over the field, and remains
universally closed since passing to this reduction changes no
underlying spaces after any base change.
\end{proof}

\subsection{Detection by finitely many curves}

The other argument in \cite[p.~232]{picard:FGA} uses a product
of Picard schemes of curves. A single section need not detect
all tangent directions, even when it detects all geometric points
of \(P_X^\tau\). Different sections can be used for different
directions. This explains the product at the end of scan~100.

\Needspace{9\baselineskip}
\begin{proposition}\label{ib:curves}
Let \(X\hookrightarrow\mathbf P^r_k\) be normal integral projective
over an algebraically closed field, of dimension \(n\geq2\).
There are finitely many smooth integral curves \(C_i\) obtained
by linear sections of \(X\) for which
\[
           P_X^\tau\longrightarrow\prod_i P_{C_i}^0
\]
is a closed immersion.
\end{proposition}

\begin{proof}
First, the geometric generic hyperplane section of a normal
variety in this setting is itself normal. Before extension from
\(k(S)\) to \(\Omega\), its local rings are localizations of those
of the incidence variety, a projective bundle over the normal
variety \(X\). They satisfy \(S_2\). This depth condition persists
under the algebraic extension of fields. Indeed the base change
is flat and integral with zero-dimensional fibres, so local
dimensions agree by going down and incomparability, and regular
sequences remain regular. The geometric section is smooth off the
intersection with the singular locus of \(X\), which has codimension
at least two in the section. Serre's criterion gives normality.

Make \(n-1\) successive geometric generic cuts, taking an algebraic
closure of the new parameter field at each step. The final curve
is normal over an algebraically closed field and hence smooth.
At each cut a nonzero class of \(H^1(\OO)\) over the preceding
field survives by Proposition~\ref{ib:ground} and its
characteristic-zero counterpart. Every nontrivial torsion line
bundle likewise survives. For this last assertion take a power of
prime order and use the Kummer and incidence arguments. We need
only one fixed class or line bundle at a time.

The choices of hyperplanes give the generic point of the product
of the parameter spaces after field extension. On a nonempty open
the intersections form a smooth projective family of geometrically
integral curves. Indeed one can first restrict to proper intersections
and use generic flatness, then shrink to smooth fibres by properness
and openness of smoothness. The generic fibre has just the constants
as global functions, so upper semicontinuity gives geometric
connectedness after shrinking. A fixed nontrivial torsion bundle
has degree zero on the curves and has no section on the geometric
generic curve. Vanishing of its space of sections therefore holds
on a nonempty open. For a fixed nonzero class of \(H^1(X,\OO_X)\)
its image is a section of the first higher direct image of the
structure sheaf of the family. After shrinking this sheaf is
locally free and commutes with base change by cohomology and base
change. The section is generically nonzero, hence nonzero on
a nonempty open. Choosing a \(k\)-point there gives a smooth
linear section detecting the prescribed class.

Starting with \(H^1(X,\OO_X)\), choose a nonzero vector in the
common kernel of the restrictions already selected, as long as
one remains. Each new curve reduces its dimension, so finitely
many choices give zero common tangent kernel. Each restriction
lands in \(P^0_{C_i}\), since a torsion degree is zero. The
scheme kernel in \(P_X^\tau\) is of finite type with zero tangent
space, hence finite \'etale. Its finitely many nonidentity points
are torsion. For each of them choose one further curve as above.
The final kernel is trivial, giving a monomorphism. It is proper
by Corollary~\ref{ib:proper-pic} and finiteness of the torsion in
\(\NS(X)\), so a closed immersion.
\end{proof}

The product of normal hyperplane sections on scan~100 is
obtained in the same construction. We can require the first
member \(Y_i\) of each flag ending at \(C_i\) to be normal
and integral. In fact the geometric generic hyperplane has
these properties by the first paragraph of the proof. After
generic flatness apply \cite[IV, 12.2.4(iv), (viii)]{ib:egaiv3}
to the projective family of sections. The additional condition
on the first member thus cuts out a nonempty open in the
parameter space of flags. The kernel of restriction to all
the \(Y_i\) is contained in the trivial kernel for all the
\(C_i\). Hence the map to \(\prod_i P_{Y_i}^\tau\) is again
a closed immersion.

There is no uniform choice of a hyperplane implicit in the first
step of this proof. The argument chooses the class before the
section. In positive characteristic the detection step uses
properness neither for \(P_X^0\) nor for the intermediate Picard
schemes. This gives another proof of properness. A monomorphism
of algebraic groups over a field is a closed immersion
\cite[Theorem~5.34]{ib:milne-groups}. Indeed it is an immersion
over a nonempty open meeting its image, and translates cover the
image. The image is closed since it is a constructible subgroup
and thus contains an open neighbourhood of the identity in its
closure. The Jacobians on the right are proper.

\section{One curve for all modifications of a model}
\label{ib:one-curve}

In the margin of the last leaf of a calculation on birational
invariance, Grothendieck draws a curve on a projective model of
a function field, with a second curve above it on a modification.
He asks for a direct proof that the genus bounds the dimension
of the Picard scheme of every normal proper model, avoiding both
fundamental group theory and properness of the Picard scheme
\cite[scans 75--77, especially the diagram on 77]{ib:montpellier29}.
The preceding leaf also asks for a bound on \(h^1(\OO)\).
We give the positive-characteristic argument of
\cite[B.2a--d and B.3]{ib:models-study} and
\cite[Theorem~B and \S4]{ib:birational}. The bound on coherent
cohomology comes first. The proof uses individual cyclic covers,
tested by Bertini's theorem. Properness of the Picard scheme
will enter only in passing to the assertion about group schemes.

There is a change from Proposition~\ref{ib:curves}. There we
could choose another curve whenever a tangent direction remained.
Here we choose a curve once, before specifying the modification.
This is possible over a larger field. Compare Kleiman's discussion
of the surface step in the induction by hyperplane sections
\cite[Remark~5.8]{ib:kleiman}. In that argument a finiteness
proof which uses properness of the source cannot itself establish
properness. We shall use differentials to obtain an injection on
coherent cohomology directly.

\subsection{The choice of the curve}
Let \(k\) be algebraically closed of characteristic \(p>0\).
Fix a normal projective integral variety \(M\) of dimension
\(d\geq2\) over \(k\), with very ample sheaf \(\OO_M(1)\).
Let \(j:U=M_{\rm reg}\hookrightarrow M\) be its smooth locus.
Write \(V=H^0(U,\Omega^1_{U/k})\).

\begin{lemma}\label{ib:uniform-cut}
Let \(E\) be an algebraic closure
of the function field of the product of \(d-1\) copies of the
linear system \(|\OO_M(a)|\). For all sufficiently large \(a\)
the geometric generic complete
intersection \(C\) is a smooth proper connected curve in \(U_E\)
with the following properties.
\begin{enumerate}
\item It misses \(Z_E\) for every closed \(Z\subset M\) of
codimension at least two defined over \(k\).
\item For every finite surjection \(N\to M\) over \(k\) with
\(N\) integral, \(N_E\times_{M_E} C\) is irreducible.
\item The restriction
\[
 V\otimes_k E\longrightarrow H^0(C,\Omega^1_{C/E})
\]
is injective.
\end{enumerate}
\end{lemma}

\begin{proof}
We follow \cite[Lemma~4.1]{ib:birational}. The key to choosing
the degree is the coherent reflexive sheaf
\(\mathcal F=j_*\Omega^1_{U/k}\). Indeed normality gives depth
at least two at every point of the complement, so the reflexive
extension theorem applies \cite[Tag 0EBJ]{picard:Stacks}. Take
\(m>0\) such that \(\mathcal F^\vee(m)\) is generated by \(r\)
global sections. Dualizing gives
\[
          \mathcal F\hookrightarrow
                         \OO_M(m)^{\oplus r},
\]
a locally split inclusion on \(U\). Take any \(a>m\).

Each successive general cut lowers the dimension of a fixed
\(Z\) by one until the intersection is empty. The bad tuples
form a closed set by properness. For each \(Z\) over \(k\)
the generic point lies outside that set. We have made no choice
of a closed point in the intersection of infinitely many opens.
In particular the curve misses \(M\setminus U\), and Bertini
smoothness on \(U\) applies at each cut since the system embeds
it \cite[Tag 0FD6]{picard:Stacks}.

For irreducibility pull the system back to \(N\). At every
step the map to the image is finite and the current dimension
is at least two. The system has no base points. Two members
can be chosen to cut in codimension two with nonempty
intersection, by cutting the projective image properly. A third
can avoid the generic point of a component of the intersection.
These are the hypotheses for geometric irreducibility in
\cite[Tag 0G4F]{picard:Stacks}. Start with \(N\), geometrically
integral over \(k\), and apply the result over the successive
fields of parameters. It is geometric irreducibility that
persists, even if a pullback acquires nilpotents. Taking \(N=M\)
gives connectedness of the smooth curve as well.

For the last assertion work first over the parameter field
before taking its algebraic closure. At each step the incidence
divisor over the previous integral variety is a projective
bundle over it, by generation of the system. Hence its generic
fibre over the parameter space is integral. It is nonempty
since the cut is ample in positive dimension. Later parameters
give purely transcendental extensions and preserve integrality.
Write \(M_i\) for the intersection after \(i\) cuts over the
common parameter field. For \(0\leq i<d-1\) the sequence
\[
  0\longrightarrow\OO_{M_i}(m-a)\longrightarrow
  \OO_{M_i}(m)\longrightarrow\OO_{M_{i+1}}(m)\longrightarrow0
\]
gives an injection on sections of \(\OO(m)\) into those on the
next cut. The first term has no sections by negativity. After
extension to \(E\) we therefore have injectivity all the way
from \(M_E\) to \(C\). Applying this to the \(r\) components
above detects every element of \(V\otimes_k E\) as a section
of \(\Omega^1_{U_E/E}|_C\). Finally the conormal sequence is
\[
 0\longrightarrow\OO_C(-a)^{\oplus(d-1)}
 \longrightarrow\Omega^1_{U_E/E}|_C
 \longrightarrow\Omega^1_{C/E}\longrightarrow0 .
\]
Again the first term has no sections. This gives the required
injection even on linear combinations with coefficients in \(E\).
\end{proof}

\subsection{A bound without the properness theorem}

\begin{proposition}\label{ib:all-h1}
For every proper birational morphism \(b:W\to M\) over \(k\)
with \(W\) normal and integral, the inverse of \(b_E\) is
defined along \(C\). The induced map \(i_W:C\to W_E\) gives
an injection
\[
 i_W^*:H^1(W,\OO_W)\otimes_k E\longrightarrow H^1(C,\OO_C).
\]
\end{proposition}

\begin{proof}
The isomorphism locus \(M^\circ\) contains every codimension-one
point of \(M\) \cite[Tag 0BFP]{picard:Stacks}. This gives the
lift by Lemma~\ref{ib:uniform-cut}(1). We record two consequences
of the construction, following \cite[Lemma~4.2]{ib:birational}.

First, a connected finite \'etale cover \(P\) of \(W\) over
\(k\) stays connected on \(C\). Indeed \(P\) is normal and
integral. Normalize \(M\) in \(k(P)\). This gives a finite
map \(N\to M\), since \(M\) is of finite type over a field.
Over \(M^\circ\) the two covers agree by uniqueness of
normalization. Thus the cover on \(C\) is irreducible by
Lemma~\ref{ib:uniform-cut}(2).

Second, a rational differential on \(W_E\) regular on
\((M^\circ\cap U)_E\) extends uniquely to \(U_E\). This is
extension across codimension at least two for a vector bundle
on a smooth scheme. Its extension belongs to \(V\otimes_k E\)
by flat base change, and is detected on the curve.

Identify the source of \(i_W^*\) with \(H^1(W_E,\OO_{W_E})\).
Its restriction kernel is stable under absolute Frobenius.
If the kernel is nonzero and Frobenius on it fails to be
injective, choose a nonzero class \(c\) in it killed by
Frobenius. For \(Z=W_E,C\) the quotient sheaf
\[
 \mathcal B_Z=F_*\OO_Z/\OO_Z,\qquad
                  \OO_Z\longrightarrow F_*\OO_Z,\quad f\longmapsto f^p
\]
has space of sections canonically identified with
\(\ker(F\mid H^1(Z,\OO_Z))\), since the constants are perfect.
Differentiate local representatives for \(c\). The resulting
rational differential is nonzero. Indeed a function in the
kernel of \(d\) at the generic point is a \(p\)-th power in
the function field, and its root is regular wherever the function
is regular by normality. Here \(W_E\) is normal since \(k\)
is algebraically closed. The differential is regular on the
common smooth open. It restricts to zero on \(C\), since the
class in \(H^0(C,\mathcal B_C)\) vanishes there. This contradicts
the second consequence.

In the remaining case Frobenius is bijective on the nonzero
kernel by perfection of \(E\). It has a nonzero fixed vector
by the semilinear calculation in Proposition~\ref{ib:ground}.
Artin--Schreier identifies the vector with a nontrivial
\(\ZZ/p\)-torsor on \(W_E\). It comes from \(W\) by
\cite[Tag 0A3P]{picard:Stacks}. Explicitly, the fixed vectors
of Frobenius on the original finite-dimensional cohomology are
the solutions of a finite system \(x=A x^{[p]}\), with brackets
denoting componentwise powers. Its Jacobian in the form
\(x-A x^{[p]}=0\) is the identity. Thus the solution scheme is
\'etale of finite type over \(k\), and all its \(E\)-points
are already over \(k\). A nontrivial torsor of prime order
under a constant cyclic group is connected. Otherwise the
components, permuted transitively, would all have degree one.
By the first consequence this torsor stays connected on \(C\).
But the fixed vector restricts to zero there and hence gives
the trivial torsor, a contradiction.
\end{proof}

\begin{corollary}\label{ib:all-bound}
Let \(K/k\) be a finitely generated extension of fields of
characteristic \(p>0\). There is a bound \(b(K/k)\) such that
every proper geometrically normal integral model \(X\) satisfies
\[
        \dim\mathbf{Pic}_{X/k}\leq h^1(X,\OO_X)\leq b(K/k).
\]
Over an algebraically closed field, in transcendence degree
at least two, the genus of a curve as in
Lemma~\ref{ib:uniform-cut} on any one normal projective model
of \(K\) is such a bound.
\end{corollary}

\begin{proof}
Over an algebraically closed field choose \(M\) once, for
instance by normalizing a projective closure of an affine model.
Normalize the closure of the graph of the birational map
\(M\dashrightarrow X\). The result \(W\) dominates both models
properly. For \(f:W\to X\), normality gives \(f_*\OO_W=\OO_X\).
Indeed the direct image is finite as a module by properness, and
its sections on any affine open lie in the common function field.
Leray therefore injects \(H^1(X,\OO_X)\) into \(H^1(W,\OO_W)\).
Proposition~\ref{ib:all-h1} proves the assertion in dimension at
least two. In dimension one take the genus of the unique normal
proper curve, and in dimension zero take zero.

For general \(k\), suppose at least one such model exists. In the
base change suggested on scan~76 the constants need attention
\cite[Theorem~4.3]{ib:birational}. Write \(k_0\) for the relative
algebraic closure of \(k\) in \(K\). Every element of \(k_0\)
belongs to each local ring of \(X\) by integrality, and properness
makes the global functions finite over \(k\). Hence
\(H^0(X,\OO_X)=k_0\). The extension \(k_0/k\) is separable since
\(X_{\bar k}\) is reduced and taking global functions commutes
with field extension. The geometric components are disjoint by
normality. Their indexing set is the set of factors of
\(k_0\otimes_k\bar k\), one for each embedding
\(\sigma:k_0\hookrightarrow\bar k\) over \(k\). In particular
each component is a model of the corresponding field
\[
 K_\sigma=\operatorname{Frac}
              (K\otimes_{k_0,\sigma}\bar k).
\]
This follows also by localizing the coordinate ring of a dense
affine open on that component. Sum the bounds for these fields.
Flat base change gives the desired bound over \(k\).
The tangent space of the Picard scheme after geometric base
change is the direct sum of the spaces \(H^1(\OO)\) of the
components. At the identity its dimension bounds the local
dimension, and translation gives the same bound everywhere
\cite[Theorem~5.11 and Corollary~5.13]{ib:kleiman}.
\end{proof}

This proves the bound asked for on scans 76--77. It depends
on a choice of model and degree. Even on the projective plane
the genus of a smooth plane curve of degree \(a\) is
\((a-1)(a-2)/2\). The choice is fixed for the proof, with no
claim that the genus itself is a birational invariant.

\paragraph{The half-rank calculation.}
We can also recover the formula proposed on scan~76. Let \(X\)
be proper, normal and integral over an algebraically closed
field \(k\) of characteristic \(p>0\). For \(\ell\ne p\), let
\(\Pi_\ell\) be the maximal abelian pro-\(\ell\) quotient of
its \'etale fundamental group. With \(A_X=(P_X^0)_{\rm red}\),
Kummer theory gives
\[
 T_\ell A_X
    \simeq\varprojlim_r\Pic(X)[\ell^r]
    \simeq\operatorname{Hom}_{\rm cont}
                       (\Pi_\ell,\ZZ_\ell(1)).
\]
The transition on the middle groups is multiplication by
\(\ell\), so finite component torsion disappears as in
Theorem~\ref{ib:kweon}. This accounts for both the dual and
the twist \cite[P12--P14]{ib:29-reading}. The group
\(\Pi_\ell/\ell\Pi_\ell\) is finite since its dual is the
finite group \(\Pic(X)[\ell]\) after choosing a primitive root
of unity. Lifts of generators generate \(\Pi_\ell\) topologically,
since a nonzero abelian pro-\(\ell\) quotient has a quotient of
order \(\ell\). Thus \(\Pi_\ell\) has the same rank as the
displayed dual. The latter is \(2\dim A_X\) by
\cite[Tag 03RP]{picard:Stacks}. Properness of \(P_X^0\) enters
this argument through the abelian variety \(A_X\).

At \(\ell=p\) the rank can be zero even in genus one. Consider
the cubic \(Y^2Z+YZ^2=X^3\) in characteristic two from
\cite[Proposition~9.6]{ib:birational}, or
\(Y^2Z=X^3-XZ^2\) in characteristic three from
\cite[P12]{ib:29-reading}. Both are smooth. In the first case
the partial derivatives are the squares of the three variables
up to permutation. In the second, the \(X\)-derivative forces
\(Z=0\) at a singular point, and the equation and \(Z\)-derivative
then force \(X=Y=0\). For either equation \(f=0\),
the boundary for the cubic identifies \(H^1(\OO)\) of the curve
with \(H^2(\mathbf P^2,\OO(-3))\). Frobenius on the latter
space in this identification sends the \v Cech generator
\(1/(XYZ)\) to
\[
                \frac{f^{p-1}}{(XYZ)^p}.
\]
Indeed lifting Frobenius to the divisor sequence raises the
middle term to the \(p\)-th power and on the left multiplies
the \(p\)-th power by \(f^{p-1}\), since the inclusion there
is multiplication by \(f\). Only a term with all exponents
negative survives in the top \v Cech quotient
\cite[Lemma~30.8.1]{picard:Stacks}. The coefficient of
\((XYZ)^{p-1}\) in \(f^{p-1}\) is zero in both cases. In
characteristic three the only \(X\)-exponent two in the square
comes from \((XZ^2)^2\). Thus Frobenius is zero on \(H^1(\OO)\).
Artin--Schreier gives no nontrivial \(\ZZ/p\)-torsor and
\(\Pi_p=0\). Each Picard scheme has dimension one.

\subsection{The map to the Jacobian}

\begin{theorem}\label{ib:common-jacobian}
With \(M,E,C\) as in Lemma~\ref{ib:uniform-cut}, every normal
proper modification \(W\to M\) over \(k\) gives a closed immersion
\[
       \mathbf{Pic}^{\tau}_{W/k}\times_k E
                    \hookrightarrow\mathbf{Pic}^0_{C/E}.
\]
The immersions commute with pullback between these modifications.
\end{theorem}

\begin{proof}
We use \cite[B.2d]{ib:models-study} and
\cite[Theorem~4.5]{ib:birational}. The map is induced by \(i_W\).
A line bundle with a positive power algebraically equivalent
to zero has degree zero on the curve. Thus the image lies in
the indicated open subgroup. By Proposition~\ref{ib:all-h1}
the kernel has zero tangent space. It is finite \'etale, by
translation and Nakayama's lemma as in Proposition~\ref{ib:curves}.
The source is proper by Corollary~\ref{ib:proper-pic} and
finiteness of the torsion of \(\NS(W)\).

A nontrivial kernel would have an \(E\)-point of prime order
\(\ell\). Such a point of the source descends to \(k\) since
\(\mathbf{Pic}_{W/k}^{\tau}[\ell]\) is finite. Indeed its support
in each component is empty or a translate of the support of
the \(\ell\)-torsion in the reduced identity component, an
abelian variety. The point thus gives a line bundle of order
\(\ell\) on \(W\) which becomes trivial on \(C\).
The associated Kummer torsor is nontrivial on \(W\) and trivial
on \(C\) since the two fields of constants are algebraically
closed. If \(\ell\ne p\), this contradicts connectedness on
the curve as in Proposition~\ref{ib:all-h1}.

If \(\ell=p\), local equations \(t^p=u\) for the torsor give a
rational differential \(du/u\), independent of the equation.
It is nonzero by the normality argument of Lemma~\ref{ib:incidence},
and regular on \(M^\circ\cap U\). Again it extends to \(U\).
Triviality on the curve would make this differential vanish on
\(C\), contradicting Lemma~\ref{ib:uniform-cut}(3). Thus the
kernel is trivial, giving a proper monomorphism and hence a
closed immersion. Compatibility follows from uniqueness of the
lift on the common isomorphism locus.
\end{proof}

Two qualifications explain the scope of this argument. Blowing
up a closed point of \(C\) in the smooth part of \(M_E\) gives a
modification over \(E\) whose isomorphism locus misses that point.
The avoidance assertion would fail if extended to all centres
over \(E\). Also, among proper geometrically normal models, any
one attaining the maximum of \(h^1(\OO)\) has constant first
cohomology under further such modifications, by the Leray
injection above. This does not settle the stabilization question
on scan~75. For example, the successive inclusions
\(\alpha_p\subset\alpha_{p^2}\subset\cdots\) have identical
tangent spaces and strictly increasing lengths. This distinction
already matters on scan~72, in the proposed passage from points
and tangent spaces to the birational invariance of the Picard
scheme \cite[\S3 and \S11.2]{ib:birational}.

\section{A subgroup killed by restriction}
\label{ib:infinitesimal}

Return to a specified effective ample divisor \(D\) on a smooth
connected projective variety \(X\) of dimension \(n\geq2\) over
an algebraically closed field \(k\) of characteristic \(p>0\).
Suppose \(H^0(D,\OO_D)=k\). Smooth connected divisors qualify.
We write \(K\) for the kernel of \(P_X^\tau\to P_D^\tau\).
The tangent space computation in Proposition~\ref{ib:tangent}
can be strengthened. A nonzero tangent direction in the kernel
leads to a subgroup of order \(p\) in the kernel, even if the
chosen direction does not itself generate such a subgroup.

Biswas and Holla used the failure of Kodaira vanishing in this
setting to study restriction of extensions of vector bundles
\cite[\S2, (2.4)--(2.7)]{ib:bh}. Langer describes the Frobenius
iterate which splits the extension and the corresponding flat
torsor \cite[Example~10.1]{ib:langer}. Cotner and Zavyalov
\cite[Example~3.3.6]{ib:cz} use the last nonzero iterate to
obtain a torsor under \(\alpha_p\). We combine this step with
the character calculation in \cite[\S6, proof of Theorem~A,
pp.~13--14]{ib:very-ample}. It yields a direct proof of the
group homomorphism criterion associated with
\cite[Theorem~7.6]{ib:kweon}. Compare also
\cite[Remark~3.221]{ib:tomeIA}.

\begin{proposition}\label{ib:alpha}
The following are equivalent.
\begin{enumerate}
\item \(H^1(X,\OO_X(-D))\ne0\).
\item There is a nontrivial \(\alpha_p\)-torsor on \(X\)
which becomes trivial on \(D\).
\item There is a closed immersion of group schemes
\(\alpha_p\hookrightarrow K\).
\end{enumerate}
\end{proposition}

\begin{proof}
A nonzero class in the first group maps to a nonzero class \(x\)
in \(H^1(X,\OO_X)\) restricting to zero on \(D\), by the
hypothesis on constants. The absolute Frobenius sends a local
equation of \(D\) to its \(p\)-th power. Consequently \(F^e x\)
comes from \(H^1(X,\OO_X(-p^eD))\). These groups vanish for
\(e\) large by Serre duality and Serre vanishing since \(n-1>0\).
Choose the last nonzero \(c=F^e x\). It is still in the kernel
and \(Fc=0\). As in Section~\ref{ib:one-basis}, the fppf sequence
\[
  0\longrightarrow\alpha_p\longrightarrow\mathbf G_a
    \xrightarrow{F}\mathbf G_a\longrightarrow0
\]
therefore gives the desired torsor. On both \(X\) and \(D\)
the map from \(\alpha_p\)-cohomology in degree one to coherent
cohomology is injective by surjectivity of Frobenius on \(k\).
This identifies the trivialization condition. Here the operator
is \(F\). Using \(F-1\) instead would detect a fixed vector.

Given such a torsor, let \(u_{ij}\) be its cocycle on a flat
cover. For \(t^p=u^p=0\) put
\[
                e(t,u)=\sum_{j=0}^{p-1}\frac{(tu)^j}{j!}.
\]
It is a unit, equal to one at \(t=0\). In the product
\(e(t,u)e(t,v)\), terms of total degree at least \(p\) in
\(u,v\) contain \(t^p\). The binomial formula on the remaining
terms gives \(e(t,u+v)\). Symmetry gives multiplicativity in
the other variable. The units \(e(t,u_{ij})\) thus descend the
trivial bundle to a line bundle on \(X\times\alpha_p\), with
\(t\) the coordinate of the parameter group. The second identity
gives a group homomorphism \(\alpha_p\to P_X\). Its image lies
in \(P_X^0\) since the source has only one point. A trivialization
of the torsor on \(D\) makes the restricted units a coboundary.

Modulo \(t^2\) the units are \(1+t u_{ij}\). Thus the tangent
class is precisely the nonzero image of the torsor in
\(H^1(X,\OO_X)\). The kernel in \(\alpha_p\) has zero tangent
space and is a local finite scheme with residue field \(k\).
Nakayama's lemma makes it trivial. The homomorphism is a finite
monomorphism and hence a closed immersion. Conversely such an
immersion gives an inclusion on tangent spaces. The divisor
sequence identifies \(\Lie K\) with \(H^1(X,\OO_X(-D))\)
and proves (1).
\end{proof}

\paragraph{Which morphisms are tested?}
For a smooth \(D\) the map on homomorphisms from \(\alpha_p\)
is therefore injective precisely when the negative first
cohomology vanishes. The step involving
\(\alpha_{p^r}\) in \cite[proof of Theorem~7.6]{ib:kweon}
requires the Cartier dual if one uses
\cite[Proposition~3.2]{ib:antei}. That proposition compares
pointed torsors under \(G\) with group homomorphisms from
\(G^\vee\). Already in characteristic two the dual algebra
of \(k[t]/(t^4)\) for the additive group has basis \(e_i\)
dual to \(t^i\), with
\[
           e_1^2=e_2^2=0,\qquad e_1e_2=e_3 .
\]
Indeed the multiplication constants are the binomial
coefficients of the additive coproduct. This dual has tangent
dimension two, whereas \(\alpha_4\) has tangent dimension one.
The last nonzero iterate in Proposition~\ref{ib:alpha} avoids
this change of group. The pairing \(e\) realizes self-duality
at height one.

There is also a difference between such homomorphisms and all
scheme-valued points \(P_X^\tau(\alpha_p)\). The latter include
constant maps. Their restriction is injective precisely when
\[
               K(k)=0 \quad\text{and}\quad
               H^1(X,\OO_X(-D))=0 .
\]
Indeed one must detect the constant maps, and
Proposition~\ref{ib:alpha} forces the vanishing. Conversely the
two conditions give a trivial kernel by
Corollary~\ref{ib:immersion-test}. Thus even in using
\(\alpha_p\) as test scheme one has to specify whether the maps
preserve the group structure. This qualification concerns the
use of the notation in \cite[\S2 and Theorem~7.6]{ib:kweon}.

\paragraph{The differential on the divisor.}
If \(D\) is smooth, condition (1) also forces a nonzero kernel
on global one-forms. Indeed on a smooth scheme \(Z\) over a
perfect field the construction with \(z_i^p=f_i\) gives a natural
injection
\[
        H^1_{\rm fppf}(Z,\alpha_p)
              \longrightarrow H^0(Z,\Omega^1_{Z/k}),
        \qquad [T]\longmapsto (df_i)_i .
\]
Compare the height-one calculation of Artin and Milne
\cite[Proposition~2.4]{ib:artin-milne} and the explicit
form in \cite[Proposition~3.163]{ib:tomeIA}. On an affine open
the equations exist because higher cohomology of the additive
group vanishes. Any change of local representative adds a
\(p\)-th power. If the differential is zero, the root exists
locally by the function-field and normality argument of
Lemma~\ref{ib:incidence}, applied on each component. The
resulting sections of the torsor agree because \(\alpha_p\)
has no nonzero section on a reduced open. This proves injectivity
without a projectivity assumption. Scaling a torsor by \(\lambda\)
multiplies the form by \(\lambda^p\). This is a semilinear map.
The argument from (1) to (2) and then to a nonzero form in the
kernel works over any perfect \(k\) for smooth projective
geometrically connected \(X\) and smooth ample \(D\) with
\(H^0(\OO_D)=k\). See also \cite[\emph{A differential obstruction
to a proposed Picard-point example}]{ib:polish} for this
formulation of the argument of \cite[Part~A, A-CZ346ii]{ib:picard-study}.

In the notation of \cite[Example~3.4.6(ii), pp.~1867--1868]{ib:cz}, the divisor
is called \(X\) and the ambient variety \(Y\). The pair from
Example~3.3.6 there has a nonzero kernel on \(H^1(\alpha_p)\).
When the divisor is smooth, naturality of the preceding injection
therefore precludes the additional isomorphism on global
one-forms in (ii). This is the observation of
\cite[Part~A, A-CZ346ii]{ib:picard-study}. The tangent conclusion
of (i) remains, as do the comparison results under Hodge
equivalence. The conditional case (ii) supplies no example of a
nontrivial kernel on \(p\)-torsion line bundles.

\subsection{Restrictions on a very ample example}
\label{ib:very-ample-bounds}

Suppose now that \(L\) is very ample on \(X\) and
\(H^1(X,L^{-1})\ne0\). Proposition~\ref{ib:alpha} applies to
every smooth connected member. To study existence one can
start with surfaces \cite[Part~A, A3r]{ib:picard-study}.
If \(n>2\), choose the largest \(a>0\) for which
\(H^1(X,L^{-a})\ne0\), which exists by duality and Serre
vanishing. On a smooth integral \(Y\in|L|\), the sequence
\[
  0\longrightarrow L^{-a-1}\longrightarrow L^{-a}
                        \longrightarrow L^{-a}|_Y\longrightarrow0
\]
injects this nonzero group into \(H^1(Y,L^{-a}|_Y)\).
Iterate with the very ample bundle \(L^a|_Y\). The polarization
can change at each step. This argument concerns the existence
of some example in dimension two.

\begin{proposition}\label{ib:nil-bound}
With these hypotheses,
\[
   \dim_k\bigcup_{e\geq1}
       \ker\bigl(F^e:H^1(X,\OO_X)\to H^1(X,\OO_X)\bigr)
                           \ \geq\ h^0(X,L).
\]
For a surface, \(h^0(X,L)\geq5\).
\end{proposition}

\begin{proof}
This is the very ample case of Enokizono's generalization of
Miyaoka vanishing \cite[Theorem~4.20]{ib:enokizono}. In that
theorem take the nef part to be the integral ample divisor
itself and the additional sum to be empty. General hyperplanes
cut out a smooth surface on which the ample divisor stays nef
and big. We give the multiplication argument of
\cite[proof of Theorem~4.17]{ib:enokizono} in this case.
See also \cite[Part~A, A3n]{ib:picard-study} and
\cite[\S8]{ib:very-ample}.

Every nonzero \(s\in H^0(X,L)\) has
\(H^0(\OO_{D_s})=k\) for \(D_s=V(s)\), even for a nonreduced
member. Here are details in the smooth ambient case, comparing
\cite[Proposition~3.11 and Corollary~3.13]{ib:enokizono}.
Cut down to a smooth surface one step at a time. At each
step write \(D\) for the current restriction of \(D_s\) and
choose a general member of a sufficiently high power of a very
ample bundle \(H\) on the current smooth variety. It meets
\(D\) properly. Indeed \(D\) is Cohen--Macaulay of dimension
\(d>0\), so avoiding its components suffices. For \(m\gg0\),
\[
 H^0(D,H^{-m}|_D)^\vee=H^d(D,\omega_D\otimes H^m|_D)=0
\]
by duality and Serre vanishing. Choosing the cut in \(|H^m|\)
therefore makes restriction on functions on \(D\) injective.

On a smooth surface write \(D=D_s\). In every decomposition
\(D=A+B\) into two nonzero effective divisors one has \(A B>0\).
Otherwise \(A^2=A D-A B>0\) and likewise \(B^2>0\), with both
classes in the positive cone determined by \(D\). The Hodge
index theorem then gives \(A B>0\). In particular the support
is connected. Subtract the constant value of a function on its
reduction. If the difference is nonzero, take a maximal
subdivisor \(A\) on which it is zero, so \(A\geq D_{\rm red}\)
and \(B=D-A>0\). The difference gives a section of
\(\OO_B(-A)\) nonzero on each reduced component of \(B\).
Indeed if it vanished on a component \(T\), it would vanish
as a function on \(A+T\), by the divisor sequence. Hence
\(-A T\geq0\) for each such \(T\), contradicting \(A B>0\).
This proves the assertion about functions.

Fix \(0\ne v\in H^1(X,L^{-1})\). The divisor sequence for
\(D_s\) now shows \(sv\ne0\) for every nonzero \(s\).
The linear map \(s\mapsto sv\) thus embeds \(H^0(X,L)\)
in \(H^1(X,\OO_X)\). Its image is killed by a high iterate
of Frobenius since \(F^e v\) lies in \(H^1(X,L^{-p^e})\).
This proves the dimension bound. If a surface had at most
four sections, its complete embedding would give a plane
or a hypersurface in \(\mathbf P^3\). Both have zero
\(H^1(\OO)\) by the cohomology of line bundles on projective
space and the hypersurface sequence, a contradiction.
\end{proof}

\begin{proposition}\label{ib:general-type}
Such a surface \(X\) is of general type. For its smooth minimal
model \(X_0\),
\[
 L^2\le
 \begin{cases}
 K_{X_0}^2, & p\geq3,\\
 \max\{K_{X_0}^2,K_{X_0}^2-3\chi(\OO_X)+2\},&p=2 .
 \end{cases}
\]
It has no smooth lifting to \(W_2(k)\).
\end{proposition}

\begin{proof}
We give the deduction in \cite[Part~A, A3s]{ib:picard-study}
and \cite[\S8]{ib:very-ample}. By duality \(H^1(X,\omega_X
\otimes L)\ne0\). Terakawa's vanishing theorem
\cite[Theorem~1.6(1)]{ib:terakawa} for a nef and big bundle
leaves two possibilities, general type or a quasi-elliptic
surface of Kodaira dimension one.

In the latter case the general fibre \(T\) is an integral
Gorenstein curve of arithmetic genus one with trivial dualizing
sheaf. Indeed it is a Cartier fibre, and its dualizing sheaf has
degree zero and a section by duality. A positive-degree bundle
on \(T\) has as many sections as its degree by duality and
Riemann--Roch. Degree at most two cannot embed it, since
a one-dimensional closed integral subscheme of \(\mathbf P^1\)
is \(\mathbf P^1\) itself. Thus \(L T\geq3\). The vanishing
theorem of Langer in Zhang's account
\cite[Theorems~1.4 and 3.1]{ib:zhang} applies to a nef and big
bundle when \(L T>2\) in characteristic two or \(L T>1\) in
characteristic three. These are the two quasi-elliptic
characteristics. This excludes the second possibility.

In general type the inequalities are the contrapositives of
\cite[Theorem~1.6(2)--(3)]{ib:terakawa}. Finally, if a smooth
lifting existed, Langer's vanishing for numerically flat
coefficients \cite[Corollary~11.2]{ib:langer} would apply with
coefficient \(\OO_X\), forms of degree zero and cohomology of
degree one, since \(1<\min(p,2)\). It would give
\(H^1(X,L^{-1})=0\).
\end{proof}

\subsection{The loss of degree in the Hasse--Witt polynomial}
\label{ib:degree-loss}

Apply the multiplication argument to the \emph{divisor}.
Return to a smooth ample \(Y\subset X\), with \(n\geq3\)
and \(A=L|_Y\) very ample. In the test on points of
\cite[Part K, 225]{ib:picard-study} one multiplies a cohomology
class by a section defining a smooth divisor on \(Y\).
By using all sections as in
\cite[proof of Theorem~4.17]{ib:enokizono}, one gets a
dimension bound that also applies to an infinitesimal kernel.

\Needspace{8\baselineskip}
\begin{proposition}[A lower bound for the kernel of Frobenius]
\label{ib:target-loss}
If the scheme kernel of \(P_X\to P_Y\) is nontrivial, there is
a largest \(a>0\) for which \(H^1(Y,A^{-a})\ne0\). Then
\[
 \dim_k\ker\bigl(F:H^1(Y,\OO_Y)\to H^1(Y,\OO_Y)\bigr)
       \ \geq\ h^0(Y,A^a)+h^1(Y,A^{-a})-1 .
\]
In particular a kernel of dimension less than \(h^0(Y,A)\)
for Frobenius suffices for restriction to be a monomorphism.
\end{proposition}

\begin{proof}
Proposition~\ref{ib:section-kernel} forces a nonzero negative
first cohomology group. Duality and Serre vanishing give
the maximum. Write \(U=H^0(Y,A^a)\), \(W=H^1(Y,A^{-a})\).
The multiplication
\[
               U\otimes W\longrightarrow H^1(Y,\OO_Y)
\]
has image killed by the \emph{first} Frobenius. Indeed
\(F(sv)=s^pF(v)\) and \(H^1(Y,A^{-pa})=0\). This choice of
\(a\) is the argument of \cite[Chapter~14,
\emph{A Frobenius condition that counts different primes}]{ib:ia-sign}.
The proof of Proposition~\ref{ib:nil-bound}, applied to
\((Y,A^a)\), gives \(sv\ne0\) whenever \(s,v\ne0\).
Here one needs Enokizono's argument for every member,
including a multiple member
\cite[proof of Theorem~4.17 and Theorem~4.20]{ib:enokizono}.

Now use Hopf's inequality. For the projective dimension
proof over \(\CC\) see Smith \cite[Lemma~3.6]{ib:smith-hopf}.
It works over our algebraically closed field as follows.
On the product of the spaces of lines in \(U\) and \(W\)
the equations \(sv=0\) cut out the empty set. In the Segre
embedding these are \(r\) linear equations, where \(r\)
is the rank of the multiplication. The affine cone has
dimension \(\dim U+\dim W-1\), and the equations cut it down
to its vertex. The height theorem gives the asserted lower
bound on \(r\). Finally multiplication by a fixed nonzero
section of \(A^{a-1}\) embeds \(H^0(Y,A)\) in \(U\).
\end{proof}

\paragraph{What the zeta function retains.}
Suppose the pair is defined over \(\mathbf F_q\), and take
\(k=\overline{\mathbf F}_q\). In the following polynomials
use the varieties over \(\mathbf F_q\). For \(Z=X,Y\) put
\[
   D_i(Z,t)=\det\bigl(1-tF_q\mid H^i(Z,\OO_Z)\bigr),
\]
where \(F_q\) comes from the \(q\)-power map. It is linear
over \(\mathbf F_q\). The difference
\(h^i(Z,\OO_Z)-\deg D_i(Z,t)\) is the dimension of the
nilpotent part. Indeed the kernel and image of a sufficiently
high iterate give a direct sum, with determinant polynomial
one on the kernel and of full degree on the image.
After scalar extension the iterated absolute Frobenius acts
by the same matrix with the scalars raised to a power of
\(q\). Since the scalar field is perfect this does not change
the dimensions of the kernels. Since \(F_q\) is a positive iterate of \(F\), the
nilpotent part after extension contains the whole kernel
of \(F\). Thus the loss of degree in
\(D_1(Y,t)\) is at least the bound in
Proposition~\ref{ib:target-loss} whenever restriction has a
nontrivial scheme kernel.

In fact the first factors of \(X\) and \(Y\) always agree
in the following range, as observed in
\cite[\S112]{ib:lefs-study}.
The kernel and cokernel of restriction on \(H^i(\OO)\)
are respectively a quotient of \(H^i(X,L^{-1})\) and
a subspace of \(H^{i+1}(X,L^{-1})\). The map on the
ideal of \(Y\) raising to the \(q^e\)-th power factors through
\(L^{-q^e}\). The corresponding cohomology in degrees
below \(n\) vanishes for large \(e\). Hence for \(i\leq n-2\)
Frobenius is nilpotent on both the kernel and the cokernel.
Multiplicativity gives \(D_i(X,t)=D_i(Y,t)\).

For a proper scheme \(Z\) over \(\mathbf F_q\) Katz's
congruence \cite[XXII, Theorem~3.1, (3.1.1)]{ib:katz-zeta}
gives the following identity in \(\mathbf F_q[[t]]\),
with \(z\) running over the closed points.
\[
 \zeta(Z,t)=\prod_z(1-t^{\deg z})^{-1}
    \equiv \prod_i D_i(Z,t)^{(-1)^{i+1}} \pmod p.
\]
Katz reduces the compactly supported form to projective
hypersurfaces by inclusion and exclusion
\cite[XXII, Lemmas~3.8--3.9]{ib:katz-zeta}. There he
identifies the operator in Dwork's calculation, after
reduction, with the transpose of the operator on top
cohomology computed by monomials
\cite[XXII, \S\S6.1--6.3]{ib:katz-zeta}. We shall see
that calculation for a cubic. For the pair the cancellation
just proved leaves
\[
 \frac{\zeta(X,t)}{\zeta(Y,t)}
  \equiv
  \left(\frac{D_{n-1}(X,t)}
             {D_{n-1}(Y,t)D_n(X,t)}\right)^{(-1)^n}
                  \pmod p .
\]
All denominators are units as power series. In particular
\(D_1\) disappears from this ratio whatever the restriction
kernel.

\Needspace{7\baselineskip}
\begin{example}[A degree drop with trivial restriction kernel]
\label{ib:fixed-cubic}
For the converse to the strict inequality
\(\deg D_1(Y,t)<h^1(Y,\OO_Y)\), consider the example from
Tome~I.A \cite[Chapter~14]{ib:ia-sign}.
Over \(\ZZ[1/6]\) take the smooth plane cubic \(E\) with
equation \(f=y^2z-x^3-z^3=0\). In \(X=E\times\mathbf P^3\)
use the smooth very ample divisor
\[
                    Y:\quad xu_0+yu_1+zu_2=0.
\]
The cubic is smooth by the partial derivatives, since
\(2\) and \(3\) are units. The displayed equation of \(Y\)
cuts out a Segre hyperplane. Projection makes it a projective
plane bundle over \(E\), since the three coefficients do
not vanish together. Restriction identifies the two summands
\(\Pic(E_k)\) and \(\ZZ\) of each geometric Picard group,
by pullback and the hyperplane line on the fibres
as in Proposition~\ref{ib:frame-fixed}. Indeed the fibre
degree is locally constant by constancy of the Hilbert
polynomial, and subtracting that degree times the hyperplane
class leaves a bundle from the base. The fixed-model
argument in Section~\ref{ib:fixed-model} also gives an
isomorphism on Picard schemes at each of these primes.

Over \(\mathbf F_p\) the projection identifies \(H^1(Y,\OO_Y)\)
with \(H^1(E,\OO_E)\) compatibly with Frobenius, since the
higher direct images of \(\OO\) vanish on a projective bundle.
In the cubic sequence the latter space is
\(H^2(\mathbf P^2,\OO(-3))\). Frobenius sends a class \(v\)
there to \(f^{p-1}v^p\), by the identity
\((fv)^p=f(f^{p-1}v^p)\). In the coordinate cover only the
monomial \(1/(xyz)\) of total degree \(-3\) has every
exponent negative. All other monomials come from a double
intersection. The Frobenius scalar is therefore the
coefficient of \((xyz)^{p-1}\) in \(f^{p-1}\), the
calculation of \cite[XXII, \S6.3]{ib:katz-zeta} in this case.
The required numbers of occurrences of the three terms
are \((p-1)/2,(p-1)/3,(p-1)/6\), in order.
They are integers precisely for \(p\equiv1\bmod6\), and
then the signed multinomial coefficient is a unit.
Thus \(D_1\) loses a degree for every \(p\equiv5\bmod6\).
Here \(h^0(Y,A)\ge4\) since \(A\) embeds a threefold.
The loss of one degree is therefore too small for a nontrivial
scheme kernel by Proposition~\ref{ib:target-loss}.
\end{example}

\section{Very ample sections on a finite cover}
\label{ib:roots}

Raynaud ends the description of his polarization with a question
\cite[Remarque~3, p.~278]{ib:raynaud78}. His sections generate
off the ramification section. Can the bundle exhibiting failure
of Kodaira vanishing be generated everywhere? Can it even be very
ample? The second question brings us back to a smooth hyperplane
as in cote~57. The advantage of working with \(H^1(L^{-1})\)
on a surface is that this group measures precisely the tangent
kernel, by Proposition~\ref{ib:tangent}.

There are two changes of polarization to make. On a cyclic surface
one can increase the coefficient of the ramification section to
get generation while keeping a nonzero cohomology class. Taking
a sufficiently high power would give an embedding but would also
annihilate the group by Serre vanishing and duality. Instead one
takes roots of the sections of that power on a second surface.
We first prove the assertion about roots in arbitrary dimension.

Bhatt takes roots of a basis to generate the pullback of a
semiample bundle in the proof of
\cite[Proposition~7.2, published version]{ib:bhatt-roots}.
The following form of that construction gives an embedding and
computes the cohomology. We follow \cite[Theorem~B and \S3]{ib:very-ample}
and, for the first application with ninth roots,
\cite[Part~A, A3]{ib:picard-study}.

\begin{theorem}\label{ib:roots-basis}
Let \(Q\) be generated by global sections on a smooth connected
projective variety \(S\) of positive dimension over an algebraically
closed field. Suppose \(Q^m\) is very ample, with \(m\geq2\)
invertible in the field. For a general basis \(s_1,\ldots,s_r\)
of \(H^0(S,Q^m)\), adjoining an independent \(m\)-th root of each
\(s_i\) gives a finite flat map \(\rho:Y\to S\) of degree \(m^r\).
The variety \(Y\) is smooth, connected and projective. The bundle
\(L=\rho^*Q\) is very ample. For \(j\geq0\) one has
\[
 H^j(Y,L^{-1})=
 \bigoplus_{0\leq a_1,\ldots,a_r<m}
 H^j(S,Q^{-1-a_1-\cdots-a_r}).
\]
\end{theorem}

\begin{proof}
For the \(i\)-th root take the algebra
\(\bigoplus_{a=0}^{m-1}Q^{-a}\), multiplying in the tensor algebra
and using \(s_i:Q^{-m}\to\OO_S\) whenever the sum of the exponents
reaches \(m\). The spectrum over \(S\) of the tensor product of
these \(r\) algebras is \(Y\). It has a tautological section
\(t_i\) of \(L\) with \(t_i^m=\rho^*s_i\) for each \(i\).
The underlying module is
\begin{equation}\label{ib:roots-module}
 \rho_*\OO_Y=\bigoplus_{0\leq a_i<m}Q^{-\sum a_i}.
\end{equation}
This proves finite flatness and the degree assertion. It gives the
cohomology formula by the projection formula and affineness of
\(\rho\). Since \(Q\) is ample and \(S\) has positive dimension,
every negative power has zero space of sections. Consequently
\(H^0(Y,\OO_Y)=k\), and \(Y\) is connected. It is projective
by finiteness. Over a point the same root construction would
give \(m\) distinct points.

Choose the basis so that at every point the sections vanishing
there have independent differentials in a local trivialization.
Indeed at each step apply Bertini \cite[Tag~0FD6]{picard:Stacks}
to all the smooth intersections already obtained, avoiding the
zero-dimensional ones, and avoid the span of the preceding
sections. The restrictions of the ambient system still give
embeddings. Failure of independence at a common zero of any
specified subset is a closed incidence condition with proper
projection to the parameter space. Thus the choices work on
a nonempty open of the space of bases. At a closed point of \(S\)
the equations of the passing divisors form part of a regular
system of parameters. In the completed local ring the root
equations replace these parameters by their roots, leaving a
power series ring. The remaining roots are taken of units and
give an \'etale extension since \(m\) is invertible. This proves
smoothness.

Use the \(t_i\) together with the pullbacks of a basis of
\(H^0(S,Q)\) to map \(Y\) to projective space. For any member
\(u\) of the latter basis, the open \(S_u\) where \(u\ne0\)
is an affine chart of the embedding by \(Q^m\), cut out by
\(u^m\ne0\). Its ring is generated by the \(s_i/u^m\).
On its inverse image the coordinate ring is
\[
 \OO(S_u)[z_1,\ldots,z_r]/(z_i^m-s_i/u^m)_{1\leq i\leq r},
 \qquad z_i=t_i/\rho^*u.
\]
It is generated over \(k\) by the \(z_i\) alone. These functions
are projective coordinate ratios for our map. Thus the map is
a closed immersion over each such chart, including at the
ramification points. The charts cover its image by generation
of \(Q\). Properness makes the immersion closed.
\end{proof}

The distinction between two covers is essential here. Taking
roots of homogeneous coordinates in projective space alone
gives a map of degree \(m^{r-1}\), as one sees on the torus
by dividing all coordinates by the first. The \(r\) independent
roots retain a simultaneous multiplication by \(\mu_m\).
The coordinates \(t_i\) alone identify an entire orbit under
that multiplication, whereas the coordinates \(\rho^*u\)
distinguish its members \cite[remark following Theorem~B's
proof]{ib:very-ample}.

\begin{corollary}\label{ib:roots-numbers}
Suppose \(h^1(S,Q^{-1})=1\) and \(H^1(S,Q^{-a})=0\) for
\(a\geq2\). Then
\[
 h^1(Y,L^{-1})=1,\qquad
 h^0(Y,L)=h^0(S,Q)+r,\qquad
 h^1(Y,\OO_Y)=h^1(S,\OO_S)+r .
\]
\end{corollary}
\begin{proof}
In the negative twist only the summand with all \(a_i=0\)
contributes. For the other two formulas, in addition to that
summand there are exactly \(r\) with \(\sum a_i=1\), by
\eqref{ib:roots-module}. Each of those contributes one.
\end{proof}

\subsection{Embedding the ruled surface and its cover}

To choose \(m\) explicitly we need two facts from
\cite[\S4]{ib:very-ample}. We use the convention that
\(\mathbf P_C(V)\) parametrizes line quotients.

\begin{lemma}\label{ib:ruled-embedding}
Let \(C\) be a smooth connected projective curve of genus \(g\)
over an algebraically closed field, let \(N\) have degree
\(\nu>0\), and let
\[
 0\longrightarrow\OO_C\longrightarrow V
                  \longrightarrow N^\ell\longrightarrow0
 \qquad(\ell>0)
\]
be an extension. Write \(\pi:P=\mathbf P_C(V)\to C\).
The bundle \(\OO_P(a)\otimes\pi^*N^b\) is generated for
\(a\geq0\) and \(b\nu\geq2g\). It is very ample for
\(a\geq1\) and \(b\nu\geq2g+1\).
\end{lemma}

\begin{proof}
Its direct image \(\Sym^aV\otimes N^b\) has a filtration with
quotients \(N^{b+j\ell}\), \(0\leq j\leq a\), obtained by
multiplying by the subline successively. Twist by \(-W\) for
a subscheme \(W\) of \(C\) of length one in the first case
or at most two in the second. Every quotient now has degree
greater than \(2g-2\). Its first cohomology vanishes by curve
duality \cite[Tag~0BS2]{picard:Stacks}, and so does that of the
filtered bundle. Since the projective bundle formula commutes
with this base change, all sections on \(P_W\) lift. On a
single fibre this already gives generation.

In the second case take any length-two subscheme \(Z\) of \(P\)
and use its scheme-theoretic image for \(W\). If \(W\) has
length one, \(\OO_{\mathbf P^1}(a)\) separates \(Z\).
If \(W\) has length two, \(Z\to W\) is an isomorphism by
injectivity on the two algebras of the same dimension. Thus
\(Z\) is a section over \(W\). Evaluation of the sections of
\(\OO_{P_W}(a)\) with the prescribed twist surjects on the
line along this section, by relative generation and affineness
of \(W\). This treats both pairs of points and tangent vectors,
so the bundle is very ample \cite[Tag~0E8T]{picard:Stacks}.
\end{proof}

\begin{lemma}\label{ib:finite-embedding}
Let \(\psi:S\to P\) be a finite morphism of projective schemes
over a field, with \(\psi_*\OO_S\) generated as an algebra by
an invertible subsheaf \(\mathcal M\). If \(B\) is very ample
on \(P\) and \(B\otimes\mathcal M\) is generated, then
\(\psi^*B\) is very ample.
\end{lemma}

\begin{proof}
On the affine open \(P_b\) of a nonzero section \(b\) of \(B\),
the functions \(s/b\) for \(s\in H^0(P,B)\) generate the ring.
The \(\sigma/b\) for \(\sigma\in H^0(P,B\otimes\mathcal M)\)
generate the module of sections of \(\mathcal M\) there.
These functions and module generators together generate the
ring of \(\psi^{-1}(P_b)\). By the projection formula they
are all ratios of sections of \(\psi^*B\) with denominator
\(\psi^*b\). The affine chart argument of
Theorem~\ref{ib:roots-basis} gives the assertion.
\end{proof}

\section{Which polarizations have nonzero negative cohomology?}
\label{ib:range}

We use the family \(Z_{a,b}\) introduced by Takayama
\cite[\S5, Proposition~27 and Theorem~28]{ib:takayama}.
Zheng \cite[\S\S2--3, especially Theorem~3.7]{ib:zheng}
computes the direct image with a separate term according to
the remainder of \(a\) modulo the covering degree. This
distinction is indispensable even for a single copy of the
ramification section. We give the precise range from
\cite[\S5]{ib:very-ample}. For the connection argument and the restriction to a singular
fibre see \cite[Part~A, A3f and A3R]{ib:picard-study}.

\subsection{The connection on the pulled-back extension}

Let \(k\) be algebraically closed of characteristic \(p>0\).
On \(C\) as in Lemma~\ref{ib:ruled-embedding}, let
\begin{equation}\label{ib:f-extensions}
 0\longrightarrow\OO_C\longrightarrow V\longrightarrow T
                      \longrightarrow0
\end{equation}
be nonsplit, with \(T\) a line bundle of positive degree.
Suppose it splits on pullback by absolute Frobenius \(F\).
The splitting of \(F^*V\) is unique since
\(\Hom_C(T^p,\OO_C)=0\).

\begin{lemma}\label{ib:connection}
For \(0\leq n<p\) and a line bundle \(A\) on \(C\) one has
\[
 \Hom_C(\Sym^nV,A)=0\quad\text{if }\deg A<n\deg T,\qquad
 \Hom_C(\Sym^nV,T^n)=k .
\]
In the second formula the quotient in \eqref{ib:f-extensions}
induces a generator.
\end{lemma}

\begin{proof}
For \(n=0\) use the degree criterion and connectedness.
On the Frobenius pullback of a bundle the transition matrices
are \(p\)-th powers, so differentiation in the pulled-back
frames defines a connection. In the splitting
\(F^*V=\OO_C\oplus T^p\) the first summand is horizontal.
The derivative of the splitting of the second, projected to
the first, gives an \(\OO_C\)-linear map
\[
                \beta:T^p\longrightarrow\Omega_C^1 .
\]
If this map vanished, the splitting would descend by Cartier
descent \cite[Theorem~5.1]{ib:katz70}. Indeed the quotient
map already respects the connections. A horizontal splitting
has coefficients of differential zero in Frobenius frames.
The function field of a smooth curve over the perfect field
\(k\) has kernel of \(d\) equal to its field of \(p\)-th powers,
as one sees in a separating parameter. The roots are regular
where their powers are regular and glue by uniqueness. This
would split \eqref{ib:f-extensions}, so \(\beta\ne0\).

For a map \(\varphi:\Sym^n V\to A\) write its horizontal
pullback in components \(\varphi_j:T^{pj}\to A^p\) for
\(0\leq j\leq n\). In the strict inequality the top component
vanishes by degree. On a local monomial with \(j\) factors
from the second summand the connection lowers \(j\) by one
with coefficient \(j\beta\), besides the derivative within
the same summand. If \(\varphi_j=0\), horizontality on this
monomial therefore forces \(j\beta\varphi_{j-1}=0\).
Descending from \(n\), each \(j\) used is invertible. This
kills every component. Frobenius pullback detects zero maps
here, as is also seen on matrices over the function field.

For \(A=T^n\) the top component is a scalar \(c\). Subtract
\(c^{1/p}\) times the canonical quotient from \(\varphi\).
The same descending argument kills the difference. This proves
both assertions. The restriction \(n<p\) occurs precisely at
the step with coefficient \(j\).
\end{proof}

\subsection{The direct images at the ramification section}

Take \(\ell\geq2\) dividing \(p+1\), put \(d=(p+1)/\ell\),
and suppose \(T=N^\ell\) with \(\deg N=\nu>0\). In
\(P=\mathbf P_C(V)\) write \(D\) for the section defined by
\(V\to T\). The image of \(1\) from the subline vanishes on
\(D\), so \(\OO_P(D)=\OO_P(1)\). The splitting
\(T^p\hookrightarrow F^*V\) followed by the map taking \(p\)-th
powers into \(\Sym^pV\) defines a section of
\(\OO_P(p)\otimes\pi^*T^{-p}\). Write \(G\) for its divisor.
It misses \(D\) because the composite on the quotient \(T^p\)
is the identity. On the affine line complement of \(D\) the
equation is \(w^p=h\) for a local function \(h\) on the base.
For now suppose \(G\) is smooth. We construct examples below.

As in Raynaud's construction \cite[\S2]{ib:raynaud78} and
Zheng's cyclic presentation \cite[\S2.3]{ib:zheng}, put
\[
  \mathcal M=\OO_P(-d)\otimes\pi^*N^p,\qquad
  \mathcal M^{-\ell}=\OO_P(D+G).
\]
Use the section of \(D+G\) as multiplication
\(\mathcal M^\ell\to\OO_P\) to form
\[
 \psi:S=\Spec_P\left(\bigoplus_{i=0}^{\ell-1}\mathcal M^i\right)
     \longrightarrow P,\qquad f=\pi\psi .
\]
The two branch curves are disjoint and smooth and \(\ell\)
is invertible. The local root equations give smoothness as in
Theorem~\ref{ib:roots-basis}. The summands with \(i>0\)
have negative degree on the fibres of \(\pi\), so that
\(H^0(S,\OO_S)=k\). The surface is connected and projective.
For \(E=(\psi^{-1}D)_{\rm red}\) one has
\[
 E\simeq C,\qquad \psi^*D=\ell E,\qquad
 E^2=D^2/\ell=(\deg T)/\ell=\nu .
\]

\begin{lemma}\label{ib:eigen}
For every integer \(a\),
\[
 \psi_*\OO_S(aE)=\bigoplus_{i=0}^{\ell-1}
 \mathcal M^i\left(\left\lfloor\frac{a+i}{\ell}\right\rfloor D\right).
\]
For \(a,b>0\) the line bundle
\(Z_{a,b}=\OO_S(aE)\otimes f^*N^b\) is ample.
\end{lemma}

\begin{proof}
At the generic point of \(D\) take a local equation \(u\)
and a generator \(z\) of the degree-one summand. Then
\(z^\ell/u\) is a unit. Thus a term \(c z^i\) may occur
exactly when
\[
            \ell v_D(c)+i\geq-a .
\]
The different characters have valuations in distinct classes
modulo \(\ell\), so cancellation cannot increase the least
valuation. Away from \(D\) the original algebra applies.
The condition at codimension one suffices by normality on
\(S\), proving the formula also for negative \(a\).

For ampleness, \(Z_{a,b}^{\ell r}\) is the pullback of
\(B=\OO_P(ar)\otimes\pi^*N^{b\ell r}\). For \(r\) large,
Lemma~\ref{ib:ruled-embedding} gives very ampleness of \(B\)
and generation of \(B\otimes\mathcal M\). Apply
Lemma~\ref{ib:finite-embedding}. This also explains the role
of the positive twist from the base. Indeed \(D\) itself has
intersection zero with \(G\), whereas
\(Z_{a,b}^2=(a^2+2ab)\nu\) and \(Z_{a,b}\cdot E=(a+b)\nu\).
\end{proof}

\begin{proposition}\label{ib:exact-range}
For positive integers \(a,b\),
\[
 H^1(S,Z_{a,b}^{-1})\ne0
 \quad\Longleftrightarrow\quad
 a<\ell\quad\text{and}\quad
 b\leq\ell-\max\{a,\lceil 2/d\rceil\}.
\]
\end{proposition}

\begin{proof}
Begin with \(0<a\leq\ell\). By Lemma~\ref{ib:eigen} the
\(i\)-th summand on \(P\) is
\[
 \OO_P(-id-\epsilon_i)\otimes\pi^*N^{ip-b},
 \qquad
 \epsilon_i=\begin{cases}1&i<a,\\0&i\geq a.\end{cases}
\]
Every direct image in degree zero on \(C\) vanishes, including
the one at \(i=0\). For \(id+\epsilon_i=1\) the first direct
image vanishes too. Otherwise put \(n_i=id+\epsilon_i-2\).
By the projective bundle formula, with \(\det V=T\)
\cite[Tag~01XX]{picard:Stacks}, the contribution to \(H^1\)
is
\begin{equation}\label{ib:range-term}
 \Hom_C(\Sym^{n_i}V,N^{ip-b-\ell}) .
\end{equation}
In fact the first direct image of \(\OO_P(-2-n_i)\)
is the dual of \(\Sym^{n_i} V\otimes\det V\).
Taking sections computes the required cohomology by Leray.
In this calculation \(0\leq n_i\leq p-d<p\).

Subtracting \(n_i\deg T\) from the degree of the target in
\eqref{ib:range-term} gives
\[
 \begin{cases}
  -(i+b)\nu,&i<a,\\
  (\ell-i-b)\nu,&i\geq a .
 \end{cases}
\]
Lemma~\ref{ib:connection} leaves only indices
\[
             a\leq i\leq\ell-b,\qquad id\geq2 .
\]
If any index remains, take \(i=\ell-b\). The target is then
\(T^{n_i}\) itself, so this summand is one-dimensional.
This gives the equivalence through \(a=\ell\) and gives
vanishing at that endpoint.

For all \(a>0\) the degree of \(Z_{a,b}^{-1}|_E\) is
\(-(a+b)\nu\). The sequence of \(E\) gives an injection
\[
       H^1(S,Z_{a+1,b}^{-1})\hookrightarrow H^1(S,Z_{a,b}^{-1}) .
\]
Hence vanishing propagates from \(a=\ell\) onwards without
any estimate on symmetric powers of degree at least \(p\).
\end{proof}

The range \(a\geq1\), \(1\leq b\leq\ell-1\) considered in
\cite[Theorem~28]{ib:takayama} is thus restricted by the
character of the allowed poles. In
\cite[Theorem~3.7, pp.~7--8]{ib:zheng} one can retain the
inequalities \(a\leq\ell-1\), \(b\leq\ell-a\) with just one
qualification in the present setting. If \(d=1\), \(a=1\)
and \(b=\ell-1\), the only candidate \(i=1\) has relative
degree \(-1\), hence no first direct image. In particular
one cannot use the equality case of Lemma~\ref{ib:connection}
there. These comparisons refer to the indicated preprints.

\begin{corollary}\label{ib:no-embedding}
For \(a,b>0\), no \(Z_{a,b}\) with
\(H^1(S,Z_{a,b}^{-1})\ne0\) is very ample.
\end{corollary}

\begin{proof}
By Proposition~\ref{ib:exact-range} we have \(a<\ell\).
On a geometric fibre of \(P\) translate the coordinate off
\(D\) so that \(G\) is given by \(w^p=0\). The cover away
from \(D\) has equation \(z^\ell=w^p\) up to rescaling by
a constant. Since \(p\) and \(\ell\) are coprime, its ring
is \(k[t^p,t^\ell]\) over a closed point. Indeed the images
of \(1,z,\ldots,z^{\ell-1}\) have distinct exponents modulo
\(\ell\) over \(k[t^\ell]\). The missing point \(\infty\)
lies on \(E\), is smooth by simple branching there, and
has a single preimage on the normalization \(\mathbf P^1_t\).
The section cuts it once.

On this fibre \(Z_{a,b}\) restricts to \(\OO(a\infty)\).
Its sections are spanned by the \(t^j\) for
\(j\in\langle p,\ell\rangle\) with \(j\leq a\), since distinct
powers have distinct pole orders at infinity. Every such \(j\)
is divisible by \(p\). On the smooth affine open with \(t\ne0\)
all ratios in any subsystem therefore have zero differential.
An embedding of the surface would induce an immersion there,
which is impossible.
\end{proof}

\paragraph{The more general cyclic degree.}
The fibre calculation only uses \((\ell,p)=1\) and
\(a<\ell\). It applies unchanged to the normalized covers
in Mukai \cite[Definition~2.1 and Proposition~2.3, pp.~522--523]{ib:mukai-journal}
as observed in \cite[Part~A, A3f]{ib:picard-study}. Indeed take
a divisor \(A=\ell A'\) on the base in Mukai's construction,
with nowhere vanishing normalized differential. Write
\(F_\infty\) for the section of the ruled variety. In the
notation of \eqref{ib:f-extensions}, \(T=\OO(A)\), and
Mukai's extension is obtained by twisting by \(T^{-1}\).
This leaves the projective bundle unchanged. For the branch
divisor one obtains
\[
 G-pF_\infty\sim-\pi^*(pA),\qquad
 G+mF_\infty\sim\ell\left(\frac{p+m}{\ell}F_\infty
                              -\pi^*(pA')\right)
\]
when \(m>0\) and \(\ell\mid p+m\). The negative base term
in both formulas follows from the inclusion of \(T^p\) used
above. We use the signs of the journal text
\cite[(7), p.~519, and the calculation before (9), p.~521]{ib:mukai-journal}.
These differ from \cite[pp.~5 and 7]{ib:mukai} and can
also be checked by restricting to \(F_\infty\).
The normal bundle there is \(T\), and \(G\) misses the section.
The root algebra thus uses
\(\OO(-(p+m)F_\infty/\ell)\otimes\pi^*\OO(pA')\) in
degree one before normalization.

Away from infinity a geometric fibre still has ring
\(k[t^p,t^\ell]\) over a closed point. At infinity
\(\gcd(m,\ell)=1\). After extracting an \(\ell\)-th root of a
unit \'etale locally, the equation is \(z^\ell=u^m\) for a
coordinate \(u\) transverse to the section. Normalization
adjoins \(t\) with \(u=t^\ell,\ z=t^m\). Indeed B\'ezout
gives \(t\) in the fraction field, and this finite extension
of rings is regular. It commutes here with restriction to the
fibre by the explicit coordinates. There is a single smooth
point at infinity. Mukai's ample divisor has coefficient
\(\ell-1\) at the reduced section, so the same failure of
immersion holds even when \(\ell\) does not divide \(p+1\).

\subsection{The curve and the omitted endpoint}

We spell out the construction of the extension in
\eqref{ib:f-extensions}. Tango relates its Frobenius kernel
to exact differentials \cite[Theorem~5(ii) and Lemma~12]{ib:tango}.
For the form on a curve see also
\cite[Theorem~1.2]{ib:mukai}. We use Raynaud's equality case
\cite[\S1, corollary and example]{ib:raynaud78}.

Let \(A\) be an effective divisor of positive degree on \(C\)
and \(x\) a rational function with
\(\operatorname{div}(dx)=pA\). Put \(T=\OO_C(A)\).
Write \(B_C^1\) for the image of
\(d:F_*\OO_C\to F_*\Omega_C^1\). Tensoring the exact sequence
of this image by \(T^{-1}\) gives
\[
 0\longrightarrow T^{-1}\longrightarrow F_*T^{-p}
 \longrightarrow B_C^1\otimes T^{-1}\longrightarrow0 .
\]
Since \(T^{-p}\) has negative degree, the boundary on sections
is injective. Its image is
\(\ker(F^*:H^1(C,T^{-1})\to H^1(C,T^{-p}))\).

Here are the local data, including the sign of the extension.
For a rational frame \(t_i\) generating \(T\) on \(U_i\),
the regular differential \(t_i^p\,dx\) is nowhere zero.
It admits a regular primitive \(h_i\) locally. Indeed at a
point subtract from \(t_i^p x\) the polar terms in a uniformizer.
Only powers divisible by \(p\) can occur among them, since
the derivative is regular. Hence the polar part is a \(p\)-th
power and we may shrink the open. Write \(t_i=g_{ij}t_j\).
The differences \(h_i-g_{ij}^p h_j\) have differential zero,
so on overlaps there are unique regular \(c_{ij}\) with
\[
        h_i-g_{ij}^p h_j=c_{ij}^p,\qquad
        c_{ik}=c_{ij}+g_{ij}c_{jk}.
\]
Keep a common first vector \(e_0\) and glue the other by
\(e_i=g_{ij}e_j+c_{ij}e_0\).
The resulting extension has subline spanned by \(e_0\)
and quotient \(T\). If it split, we could write
\(c_{ij}=u_i-g_{ij}u_j\). The \(h_i-u_i^p\) would define a
map \(T^p\to\OO_C\), hence vanish, contradicting
\(dh_i\ne0\). Its Frobenius pullback does split, by the
lifts \(e_i^{(p)}-h_i e_0^{(p)}\) of \(t_i^p\).
On \(P\setminus D\) in the affine coordinate \(w_i=e_i/e_0\)
the resulting curve \(G\) has equation \(w_i^p=h_i\).
The differential of this equation is \(-dh_i\), proving
the required smoothness. The map \(G\to C\) is finite flat
of degree \(p\) and radicial, so \(G\) is connected and integral.

For the data we shall need, take the smooth projective model of
\[
               y^p-y=x^{hp-1},\qquad h(p-1)>2 .
\]
The right hand side is not \(z^p-z\) in \(k(x)\), since its
pole order is prime to \(p\). The conjugates of a root differ
by elements of \(\mathbf F_p\), so the splitting field has
degree \(p\) and the equation is irreducible. On the affine
curve \(x\) is an \'etale coordinate. At any point over
infinity \(p\,v(y)=(hp-1)v(x)\), hence the ramification
index is divisible by \(p\). There is a unique such point,
with \(v(x)=-p\) and \(v(y)=1-hp\).
Put \(w=y/x^h\), \(v=1/x\) and \(c=h(p-1)\). Then
\[
 v+w v^c=w^p,\qquad
 dx=\frac{v^{c-2}}{1+cwv^{c-1}}\,dw .
\]
Here \(w\) is a uniformizer. We obtain
\begin{equation}\label{ib:artin-schreier}
 d_0=h(p-1)-2,\qquad
 \operatorname{div}(dx)=pd_0\infty,\qquad 2g-2=pd_0 .
\end{equation}

\begin{example}\label{ib:zheng-boundary}
Take \(p=3,\ h=3,\ \ell=4\), so that the curve is
\(y^3-y=x^8\), \(d_0=4\), \(d=1\), and \(N=\OO_C(\infty)\)
satisfies \(N^4=T\). This realizes the boundary above
\cite[\S5, last example]{ib:very-ample}. For \(a=1,b=3\)
the four summands on \(P\) are, omitting \(\pi^*\),
\[
 \OO_P(-1)N^{-3},\quad \OO_P(-1),\quad
 \OO_P(-2)N^3,\quad\OO_P(-3)N^6 .
\]
Thus
\[
 H^1(S,Z_{1,3}^{-1})=H^0(C,N^{-1})\oplus\Hom_C(V,N^2)=0
\]
by degree and Lemma~\ref{ib:connection}. All the branch
conditions hold here, since \(dx\) has divisor \(12\infty\).
\end{example}

\section{An infinitesimal kernel in every positive characteristic}
\label{ib:every-characteristic}

Take \(\ell=p+1\), so \(d=1\), and in
\eqref{ib:artin-schreier} choose
\[
 h=\begin{cases}8&p=2,\\p^2-2&p>2,\end{cases}
 \qquad
 \nu=d_0/\ell=
 \begin{cases}2&p=2,\\p(p-2)&p>2.\end{cases}
\]
The bundle \(N=\OO_C(\nu\infty)\) is generated by \(1\) and
\(x^{\nu/p}\), since the latter has its only pole at infinity
of order precisely \(\nu\). Now \(T=N^\ell\), so the preceding
construction applies. In characteristic two this is Raynaud's
cubic cover \cite[Remarque~3]{ib:raynaud78}. For odd \(p\)
he takes a double cover, and here the degree is \(p+1\).
We follow \cite[\S6]{ib:very-ample}.

\begin{proposition}\label{ib:generated}
The ample bundle \(Q=\OO_S(pE)\otimes f^*N\) is generated,
\(h^1(S,Q^{-1})=1\), and \(H^1(S,Q^{-r})=0\) for \(r\geq2\).
The power \(Q^{\ell^2}\) is very ample.
\end{proposition}

\begin{proof}
Ampleness follows from Lemma~\ref{ib:eigen}. The character \(i\)
of \(\psi_*Q\) gives
\[
 \OO_P\left(\left\lfloor p(1-i)/\ell\right\rfloor\right)
                    \otimes\pi^*N^{pi+1}.
\]
Only \(i=0,1\) contribute to \(f_*Q=N\oplus N^{p+1}\).
The first summand generates off \(E\). In the second, with
the notation of Lemma~\ref{ib:eigen}, a local generator
along \(D\) has factor \(z/u\) of order \(1-\ell=-p\)
along \(E\). This is a generator in \(\OO_S(pE)\) at each
point there, since \(G\) misses \(D\). Generation of
\(N^{p+1}\) gives generation along \(E\).

For \(a=p,\ b=1\), the interval of contributing indices in
Proposition~\ref{ib:exact-range} consists only of \(i=p\).
The group \eqref{ib:range-term} is then
\(\Hom_C(\Sym^{p-2}V,T^{p-2})=k\).
For \(r\geq2\), \(Q^r=Z_{pr,r}\) and \(pr\geq\ell\),
giving vanishing.

Finally \(Q^{\ell^2}=\psi^*B\) for
\(B=\OO_P(p\ell)\otimes\pi^*N^{\ell^2}\).
Since \(2g-2=p\ell\nu\),
\(\ell^2\nu-(2g+1)=d_0-3>0\). Thus \(B\) is very ample
and \(B\otimes\mathcal M=\OO_P(p\ell-1)\otimes
\pi^*N^{\ell^2+p}\) is generated by
Lemma~\ref{ib:ruled-embedding}. Apply
Lemma~\ref{ib:finite-embedding}.
\end{proof}

\begin{theorem}\label{ib:raynaud-all}
Over any algebraically closed field of characteristic \(p>0\)
there is a smooth connected projective surface \(Y\) with a
very ample line bundle \(L\) such that, for every smooth member
\(H\) of \(|L|\), the kernel
\[
           \ker(\mathbf{Pic}_{Y/k}\longrightarrow
                         \mathbf{Pic}_{H/k})
\]
has one-dimensional tangent space and contains \(\alpha_p\).
For \(r\geq2\) restriction to \(rH\) has zero tangent kernel.
\end{theorem}

\begin{proof}
Apply Theorem~\ref{ib:roots-basis} with \(m=\ell^2\) to the
pair in Proposition~\ref{ib:generated}. The integer \(m\) is
invertible. By the projection formula and \eqref{ib:roots-module}
one obtains, for every \(r\geq1\),
\[
 h^1(Y,L^{-r})=
 \sum_{0\leq a_i<m} h^1(S,Q^{-r-\sum a_i})
 =\begin{cases}1&r=1,\\0&r\geq2.\end{cases}
\]
Smooth members exist by Bertini and are connected by ampleness.
Apply Proposition~\ref{ib:tangent} to \(H\) and to \(rH\).
Here Frobenius already kills the first kernel on cohomology,
since it factors through \(H^1(Y,L^{-p})=0\).
Proposition~\ref{ib:alpha} supplies the subgroup.
\end{proof}

This is the construction of \cite[Theorem~A and \S7]{ib:very-ample4}
and \cite[Theorem~A]{ib:very-ample} with the effect of
thickening made explicit. For the homomorphism in the proof
we used the direct character argument of the latter text. The obstruction
to a closed immersion asked about in
\cite[Question~7.7]{ib:kweon} occurs already on the torsion
components. For a general smooth \(H\),
Theorem~\ref{ib:generic} gives injectivity on geometric points
of those components at the same time. For a specified \(H\)
the computation of \(h^1\) by itself leaves that latter question
open.

\subsection{The same calculation along the inseparable branch}
\label{ib:branch}

There is a second way to control the higher powers of \(Q\).
It gives a useful test even when the degree in a symmetric
power reaches \(p\) \cite[\S6.1]{ib:very-ample}. Keep
\(\ell=p+1\) and denote by \(\gamma:G\to C\) the restriction
of \(\pi\).

\begin{lemma}\label{ib:branch-hom}
For \(a\geq0\) and \(c\in\ZZ\) one has
\[
 c<(p-1)\ell,\quad c-\ell a<0
       \quad\Longrightarrow\quad
 \Hom_C(\Sym^aV,N^c)=0.
\]
Also \(h^0(C,\Sym^aV)=1\) for \(0\leq a<p\).
\end{lemma}

\begin{proof}
The section defining \(D\) trivializes \(\OO_P(1)\) on \(G\).
Restriction in degree \(a\) therefore gives
\(\Sym^aV\to\gamma_*\OO_G\), locally taking the monomials
to \(1,w_i,\ldots,w_i^a\). As \(w_i^p=h_i\), this is injective
for \(a<p\) and bijective at \(p-1\). The image contains \(1\).
Since \(G\) is smooth, connected and projective, this gives the
section count. For \(a<p\) the symmetrization pairing is perfect
because \(a!\) is invertible. Together with
\(V^\vee=V\otimes T^{-1}\) it gives
\[
 (\Sym^aV)^\vee\otimes N^c
  \simeq\Sym^aV\otimes N^{c-\ell a}
  \hookrightarrow\gamma_*\gamma^*N^{c-\ell a}.
\]
The right hand side has no sections if \(c-\ell a<0\).

For \(a\geq p\) apply \(\pi_*\) to the sequence of \(G\)
twisted by \(\OO_P(a)\). The left hand term on \(P\) has
fibre degree \(a-p\), so we obtain
\begin{equation}\label{ib:branch-sequence}
 0\longrightarrow T^p\otimes\Sym^{a-p}V
 \longrightarrow \Sym^a V
 \longrightarrow \gamma_*\OO_G\longrightarrow0 .
\end{equation}
By curve duality on \(C\), the projection formula and duality
on \(G\),
\[
 \Hom_C(\gamma_*\OO_G,N^c)
   =H^0(G,\omega_G\otimes\gamma^*(\omega_C^{-1}\otimes N^c)).
\]
Indeed both are dual to \(H^1(G,\gamma^*(\omega_C\otimes N^{-c}))\).
Here \(\omega_{P/C}=\OO_P(-2)\otimes\pi^*T\), so adjunction
and triviality of \(\OO_P(1)|_G\) give
\(\omega_G=\gamma^*(\omega_C\otimes T^{1-p})\).
The displayed bundle on \(G\) has degree \(p\nu(c-(p-1)\ell)\),
which is negative. Finally the Hom from the first term of
\eqref{ib:branch-sequence} replaces \((a,c)\) by
\((a-p,c-p\ell)\). The two strict inequalities persist,
and induction gives the result.
\end{proof}

For the second calculation put, for \(0\leq i\leq p\),
\[
 q_i=\left\lceil\frac{pr-i}{\ell}\right\rceil,\qquad
 n_i=i+q_i,\qquad c_i=pi-r-\ell .
\]
For \(r\geq1\) all \(n_i\geq1\). As in \eqref{ib:range-term}
the answer for \(H^1(S,Q^{-r})\) is the sum of
\(\Hom_C(\Sym^{n_i-2}V,N^{c_i})\) over \(n_i\geq2\).
For \(r\geq2\) one has \(q_i\geq1\) and
\[
 c_i\leq p^2-r-p-1<(p-1)\ell,\qquad
 c_i-\ell(n_i-2)=\ell-r-i-\ell q_i<0 .
\]
Lemma~\ref{ib:branch-hom} gives zero. For \(r=1\) the zero
index is absent and the same vanishing applies for \(0<i<p\).
For \(i=p\) the second difference is zero. The pairing in
degree \(p-2\) identifies the answer with
\(H^0(C,\Sym^{p-2}V)=k\), as required.

\subsection{The cubic cover in characteristic two}
\label{ib:cubic}

We give equations and the dimensions of the complete systems
in this case. Besides making the size of the cover explicit,
they show what goes wrong with symmetrization in degree \(p\).
We use \cite[Part~A, A3, steps 1--5]{ib:picard-study} and
\cite[Theorem~C and \S7]{ib:very-ample}.

Let \(P_0=(0,0)\), \(P_1=(0,1)\) on \(y^2+y=x^{15}\)
and put \(t=y/x^8\). The valuations at the two points over
zero and at infinity give
\[
 \operatorname{div}(t)=7P_0+\infty-8P_1,\qquad
 x+t^{-2}=t^{-1}x^{-7},\qquad dt=x^6dx .
\]
Indeed \(y\) has order \(15\) at \(P_0\), and
\(t^2=tx^{-8}+x^{-1}\). Thus \(g=7\) and \(N=\OO_C(2\infty)\).
A function regular off infinity is uniquely \(A(x)+yB(x)\)
for polynomials \(A,B\). Its two terms have different pole
parities, with pole orders in \(2\mathbf Z_{\geq0}\) and \(15+2\mathbf Z_{\geq0}\)
when nonzero. Hence \(1,x\) span \(H^0(N)\) and
\(1,x,x^2,x^3\) span \(H^0(N^3)\).

Use frames \((e_0,e_1)\) off infinity and \((v_0,v_1)\) off
\(P_0,P_1\) with
\[
              v_0=e_0,\qquad v_1=t^{-6}(e_1-t^{-1}e_0).
\]
The quotient is \(N^3\). The branch equation transforms by
\[
 e_1^2+xe_0^2=t^{12}(v_1^2+c v_0^2),\qquad
 c=t^{-12}(x+t^{-2})=t^{-13}x^{-7}.
\]
Since \(c\) has order one at infinity, this realizes the smooth
branch of the preceding construction. Here
\(\mathcal M=\OO_P(-1)\otimes\pi^*N^2\), and the cubic cover
has equations, in the chart \(e_0\ne0\) over the affine curve,
\[
             y^2+y=x^{15},\qquad z^3=w^2+x,\qquad w=e_1/e_0 .
\]
The relative coordinates on the two charts are related by
\(w=t^6(v_1/v_0)+t^{-1}\), \(z=t^4z_\infty\).

\begin{proposition}\label{ib:cubic-invariants}
On this surface \(Q=\OO_S(2E)\otimes f^*N\) satisfies
\[
 h^0(S,Q)=6,\qquad h^1(S,\OO_S)=9,\qquad h^0(S,Q^9)=556 .
\]
The cover of Theorem~\ref{ib:roots-basis} with \(m=9\) has
degree \(9^{556}\). On it \(h^0(Y,L)=562\),
\(h^1(Y,\OO_Y)=565\) and \(h^1(Y,L^{-1})=1\). The pair
\((Y,L)\) can be defined over a finite extension of \(\mathbf F_2\).
\end{proposition}

\begin{proof}
The splitting \(f_*Q=N\oplus N^3\) gives the six sections
\[
                    1,\ x,\ z,\ zx,\ zx^2,\ zx^3
\]
on the chart. The summands of \(\psi_*\OO_S\) have fibre degrees
\(0,-1,-2\). The first gives \(f_*\OO_S=\OO_C\) and the last
gives \(R^1 f_*\OO_S=N^4\otimes(\det V)^{-1}=N\). Leray
gives \(7+2=9\). For \(Q^{-1}\) the degrees are \(-1,-2,-2\),
with first direct images \(0,N^{-2},\OO_C\), hence one section.
For \(Q^{-r}\), \(r\geq2\), the dual filtration in each nonzero
first direct image has factors \(N^{2i-r-3-3j}\), \(0\leq i\leq2\),
\(j\geq0\). All exponents are at most \(1-r<0\).
This gives a third proof of the negative cohomology in this case.

For \(Q^9=\psi^*(\OO_P(6)\otimes\pi^*N^9)\), the three direct
summands on the curve are \(\Sym^aV\otimes N^b\) for
\(a=6-i,\ b=9+2i\), \(0\leq i\leq2\). Each filtration quotient
has degree \(2b+6j\geq18>2g-2\). Its first cohomology vanishes,
so Riemann--Roch gives the following section counts.
\[
 \begin{array}{c|c|c|c}
 i&(a,b)&\text{sum}&h^0\\ \hline
 0&(6,9)&\sum_{j=0}^6(12+6j)&210\\
 1&(5,11)&\sum_{j=0}^5(16+6j)&186\\
 2&(4,13)&\sum_{j=0}^4(20+6j)&160
 \end{array}
\]
Apply Corollary~\ref{ib:roots-numbers}. The six sections and
the \(556\) roots give the complete embedding. All data before
the choice of the basis descend to \(\mathbf F_2\). Formation of
the space of sections commutes with extension of fields.
The nonempty open of good bases therefore has a point over
\(\overline{\mathbf F}_2\), whose finitely many coordinates
lie in one finite extension. This suffices for the root equations
and the polarization.
\end{proof}

\paragraph{Recovering an ordered basis.}
Here is a finite specification of the sections used for the roots.
It gives the basis over \(\mathbf F_2\) of
\cite[Part~A, A3, step~4]{ib:picard-study}. In degree \(i\) of the
cyclic algebra write a section on the affine chart as
\(\sum_{j=0}^a A_j(x,y)w^jz^i\), with \(a,b\) as in the table.
After the changes of coordinates the coefficient of
\((v_1/v_0)^h z_\infty^i\), in the regular frame of the twist,
is
\[
            \sum_{j\geq h}\binom jh t^{2b+7h-j}A_j(x,y).
\]
Here \(2b=18+4i\) accounts for the base twist and the change
of \(z\). The bound \(j\leq6-i\) is regularity at the missing
section of the ruled surface, by the summands of the direct
image. Regularity of these coefficients at infinity forces
\(A_j\) to have pole order at most \(2b+7a-j\). Indeed for
\(h=a\) the bound is \(2b+6a\). If it holds for \(j>h\),
the corresponding terms have order at least \(-7(a-h)\).
The term \(t^{2b+6h}A_h\) must then have at least this order
too.

Take columns \(w^jx^ry^sz^i\) in lexicographic order of
\((j,s,r)\), with \(s=0,1\), \(r\geq0\),
\(2r+15s\leq2b+7a-j\). Set
\[
       x=t^{-2}u,\qquad y=t^{-15}u^8,\qquad
       u=1+t^{15}u^{-7}.
\]
The third identity follows from \(x+t^{-2}=t^{-1}x^{-7}\)
and determines a unique unit of constant term one. For each
\(h\) impose vanishing of every negative coefficient in
\[
 \sum_{j\geq h,r,s} c_{jrs}\binom jh
         t^{2b+7h-j-2r-15s}u^{r+8s}.
\]
The exponent outside the unit is at least \(-7a\). Thus at
most the first two powers of \(t^{15}\) beyond the constant
are needed. More explicitly, set \(q=t^{15}\). Since
\((u-1)u^8=qu\) and \(u^8\equiv1\bmod q^8\), one may use
\(u\equiv(1+q)^{-1}\bmod q^9\). The coefficient of \(q^k\)
in \(u^m\) for \(m>0\) in this range is
\(\binom{m+k-1}{k}\bmod 2\). For \(m=0\) use the constant
one. The constant term and \(k=1,2\) suffice for \(i=0,1\),
and \(k=1\) is the last possible term for \(i=2\).

Reduce the resulting binary matrix with the leftmost possible
pivot column at each step. For each free column in increasing
order take that variable equal to one, all other free variables
zero, and solve for the pivots. Concatenate in increasing \(i\).
The counts are
\[
 \begin{array}{c|rrr}
       i&\text{columns}&\text{rank}&\text{nullity}\\ \hline
       0&357&147&210\\
       1&291&105&186\\
       2&230&70&160
 \end{array}
\]
and the nullities also follow from the preceding proof, since
the equations are necessary and sufficient for regularity.
Writing the resulting basis as \(v_j\), one choice in
\cite[Part~A, A3, step~5]{ib:picard-study} is to use
\(s_i=\sum_j\lambda_{ij}v_j\) with all \(\lambda_{ij}\)
independent indeterminates. This gives the generic basis over
a rational function field. For a finite field of definition
one must choose a point of the open set in the proof of
Proposition~\ref{ib:cubic-invariants}. The linear equations for
sections alone impose no transversality condition on the basis.

\paragraph{The two surfaces.}
The cubic cover \(S\) has \(\omega_S=f^*N^5\).
Indeed the tame ramification formula gives
\(\omega_S=\psi^*(\omega_P\otimes\mathcal M^{-2})\),
since the local generator of the cyclic algebra vanishes once
on the reduced ramification divisor and the different has
multiplicity two. Use \(\omega_C=N^6\) and \(\det V=N^3\)
in the ruled surface formula. Thus \(Q^2=16\),
\(K_S\cdot Q=20\), and \(\chi(\OO_S)=\chi(\OO_C)-\chi(N)=-2\).
Here \(Q^2\) denotes the self-intersection. The equality
\(f_*\OO_S=\OO_C\) shows that the pluricanonical systems
have linear growth. The cuspidal geometric fibres have
arithmetic genus one, also by adjunction since their
self-intersection and canonical degree vanish. Hence \(S\)
is quasi-elliptic of Kodaira dimension one. On the other hand
\(Y\) is of general type by Proposition~\ref{ib:general-type}.
The cover changes the birational type, as observed in
\cite[\S8]{ib:very-ample}.

\begin{example}\label{ib:symmetric-dual}
For the bundle \(V\) of the cubic example,
\[
 h^0(C,(\Sym^2V)^\vee)=0,\qquad
 h^0(C,\Sym^2(V^\vee))=1 .
\]
Thus dualizing the symmetric power in \eqref{ib:range-term}
matters on the very curve in the construction
\cite[\S8, example on symmetric duals]{ib:very-ample}.
\end{example}

\begin{proof}
The map \(V\to\gamma_*\OO_G\) in the proof of
Lemma~\ref{ib:branch-hom} is an isomorphism here. Under this
identification the last map of \eqref{ib:branch-sequence} in
degree two is multiplication, split by \(v\mapsto 1\cdot v\)
into \(\Sym^2V\). Consequently
\(\Sym^2V=V\oplus N^6\). The bundle \(V^\vee\) has no sections.
Indeed \(H^0(N^{-3})=0\) and the connecting map from \(k\)
in the dual extension takes \(1\) to a nonzero class. This
proves the first assertion. For the second,
\[
  \Sym^2(V^\vee)=(V\otimes N^{-6})\oplus\OO_C .
\]
The two factors in the filtration of \(V\otimes N^{-6}\)
have negative degrees, proving the dimension one.

One can also recognize the algebra by Frobenius, as in the
calculation of \cite[\S8]{ib:very-ample}. Work over
\(\mathbf F_2\) before extension of scalars. In \(F_*\OO_C\)
write \(\xi,\tau\) for \(x,t\) on the source. Then
\((1,\xi)\) and \((1,\tau)\) are bases on the two base opens,
since \(dx\) and \(dt\), respectively, trivialize the
differentials there. In local parameters this is the basis
\(1,s\) over the squares of the completed local ring.
Coefficients from the base act by squaring, so
\(\xi=tx\cdot 1+x^{-3}\tau\), by the identity for \(t^2\).
Sending \(e_0,e_1\) to \(1,\xi\) takes \(v_1\) to
\[
     t^{-6}x^{-7}\cdot 1+t^{-6}x^{-3}\tau .
\]
The coefficients have orders eight and zero at infinity and
the second is a unit on the whole second open. This gives the
isomorphism \(V\simeq F_*\OO_C\) with its unit section. Over
\(k\) this description uses the relative Frobenius and its
twisted target.
\end{proof}

\section{The exponent in the vanishing criterion}
\label{ib:exponent-surface}

The negative twists used to detect a subgroup of the Picard
scheme enter two different questions. Given a nonzero class
\(c\in H^1(X,L^{-1})\), how far must one pull it back before
it vanishes? Given an integer \(m\), can one choose \(X,L\)
such that \(H^1(X,L^{-p^m})\) is still nonzero? In the first
question the surface, bundle and class are fixed. In the
second, even the base curve in the construction can vary.

\subsection{The degree of the integral cover}

Shepherd-Barron \cite[Theorem~1 and the construction on
pp.~245--246]{ib:shepherd} starts with a rank-two bundle
\(\mathcal E\) on a smooth projective surface such that
\(c_1^2>4c_2\). For the integral multisection in
\(\mathbf P(\mathcal E)\) he takes the least Frobenius
exponent giving instability. The quasi-section after this
pullback maps to the multisection in the original bundle.
For extensions by \(\OO_X\) the degree has the following
description, which also gives the formulas of
\cite[Lemmas~18--20, p.~257]{ib:shepherd} directly in the
ample case.

\begin{proposition}\label{ib:least-exponent}
Let \(X\) be a smooth connected projective surface over an
algebraically closed field of characteristic \(p>0\). Let
\(L=\OO_X(D)\) be ample and let a nonzero class \(c\) give
the extension
\[
 0\longrightarrow\OO_X\longrightarrow\mathcal E
   \longrightarrow L\longrightarrow0 .
\]
Let \(n\) be least with \(F^{n*}c=0\) and put \(q=p^n\).
The splitting defines an integral finite flat cover
\(\rho:Y\to X\) of degree \(q\) in the complement of the
section given by \(L\). It satisfies
\begin{align*}
 \omega_Y&\simeq\rho^*(\omega_X\otimes L^{1-q}),\\
 \chi(\OO_Y)&=q\chi(\OO_X)+
       \frac{q(q-1)}{12}\big((2q-1)D^2-3D\cdot K_X\big).
\end{align*}
Using the splitting at exponent \(n+r\), \(r>0\), gives
the divisor \(p^rY\) in that complement.
\end{proposition}

\begin{proof}
Existence of \(n\) follows as in Proposition~\ref{ib:alpha}
from Serre duality and Serre vanishing. Every splitting when
it exists is unique by negativity. Lift local frames of \(L\)
to \(e_i\) in \(\mathcal E\), so that
\(e_i=g_{ij}e_j+a_{ij}1\). On the affine line bundle of
quotients normalized to send \(1\) to \(1\), let \(w_i\) be
the image of \(e_i\). Then \(w_i=g_{ij}w_j+a_{ij}\).
A retraction onto \(\OO_X\) after \(n\) pullbacks is given by
functions \(b_i\) satisfying
\[
              b_i=g_{ij}^q b_j+a_{ij}^q .
\]
Consequently \(w_i^q=b_i\) defines a finite locally free
scheme of rank \(q\). If one \(b_i\) were a \(p\)-th power in
the function field, they all would be. Normality makes the
roots regular, and uniqueness gives the same transition law
at exponent \(n-1\). This contradicts minimality. Thus the
polynomial is irreducible at the generic point. Flatness
embeds each algebra over an integral affine open into its
generic fibre, proving integrality. At exponent \(n+r\) the
new functions must be \(b_i^{p^r}\) by uniqueness, giving
the asserted multiplicity.

The ambient affine line bundle has relative differentials
generated by \(dw_i\), with transition \(g_{ij}\).
The ideal of \(Y\) has transition \(g_{ij}^q\). Adjunction
therefore gives the dualizing sheaf in the statement, also
when \(Y\) is singular. Filter \(\rho_*\OO_Y\) by degree in
\(w_i\). Its graded pieces are \(L^j\), \(0\leq j<q\).
Summing
\(\chi(L^j)=\chi(\OO_X)+(j^2D^2-jD\cdot K_X)/2\)
gives the second formula.
\end{proof}

\paragraph{Instability and splitting.}
To compare the two minimal exponents, take an instability
sequence for \(F^{s*}\mathcal E\) with subline \(\OO_X(A)\)
and quotient \(I_W(B)\), where \(W\) has dimension at most
zero and \(A-B\) is in the positive cone containing the ample
classes. Put \(G=p^sD\). The composite of the subline with
\(L^{p^s}\) is nonzero. Otherwise it maps to \(\OO_X\),
which is impossible since
\(2A\cdot G>G^2>0\). Write \(A=G-\Delta\) with
\(\Delta\) effective, so \(B\sim\Delta\). As in
\cite[Lemma~16, p.~256]{ib:shepherd} the determinant and
second Chern class now give
\[
   G\cdot(G-2\Delta)>0,\qquad
   0=\Delta\cdot(G-\Delta)+\operatorname{length} W .
\]
In the second inequality after the substitution for \(G\)
in that proof, the first factor must thus be \(\Delta\).
For \(d=G^2,\ x=G\cdot\Delta\) the Hodge index theorem yields
\[
      d>2x\geq0,\qquad x\leq\Delta^2\leq x^2/d .
\]
If \(x>0\) this would give \(x\geq d\). Hence \(x=0\) and
\(\Delta^2=0\). The orthogonal complement of \(G\) is negative
definite modulo numerical equivalence, so \(\Delta\) is
numerically trivial. An effective nonzero divisor meets an
ample class positively. Thus \(\Delta=0\), also for nef and
big \(G\), and the sequence splits over \(L^{p^s}\).
Conversely such a splitting gives instability with positive
class \(G\). This explains why the least \(s\) here equals
the \(n\) of Proposition~\ref{ib:least-exponent}.

There is a useful check on the canonical term. With
\(C=A-B\) as in \cite[Corollary~5, pp.~247--248]{ib:shepherd},
the expression before the last equality of the proof is the
pullback of
\[
 K_X+(1-q^{-1})B+(q^{-1}-1)A
          =K_X-\frac{q-1}{q}C .
\]
Thus the minus sign of the statement belongs also in that
last equality, with the same convention on torsion and vertical
Cartier divisors. For \(C\sim qD\) this agrees with the
adjunction calculation. For both local computations see
\cite[\S9, canonical and index calculations]{ib:very-ample}
and, for the sign, \cite[comparison of Corollary~5]{ib:polish}.

\subsection{A surface of general type in characteristic five}

In the first preprint of Zheng \cite[Corollary~4.4 and proof,
p.~11]{ib:zheng}, the condition on a minimal surface of general
type is that \((p^e-1)D-K_X\) be nef and big for \emph{some}
positive integer \(e\). For any ample \(D\) this holds for
all sufficiently large \(e\). The proof uses the growth of
the Euler characteristic as the exponent in the covering
degree increases. Proposition~\ref{ib:least-exponent} shows
what happens to integrality in that step. The following
example from \cite[characteristic-five example for Corollary~4.4]{ib:polish}
and \cite[\S9]{ib:very-ample} determines the effect on the
vanishing assertion of that particular version.

\begin{example}\label{ib:five}
There is a smooth minimal projective surface \(S\) of general
type in characteristic five with \(Z\) and \(24Z-K_S\)
ample and \(H^1(S,\OO_S(-Z))\ne0\).
\end{example}

\begin{proof}
Take \(p=5,\ h=2\) in \eqref{ib:artin-schreier}. The curve
\(y^5-y=x^9\) has genus \(16\), and \(dx\) has divisor
\(30\infty\). Use \(N=\OO_C(\infty)\), \(T=N^6\),
\(\ell=6\) and \(d=1\). The extension constructed from \(dx\)
has smooth branch \(G\) by the equality of divisors, and the
cyclic algebra has generator bundle
\(\mathcal M=\OO_P(-1)\otimes\pi^*N^5\).
For \(F=f^*(\infty)\) and \(E\) as in Lemma~\ref{ib:eigen},
\[
          E^2=E\cdot F=1,\qquad F^2=0 .
\]
Since \(K_C\sim30\infty\) and \(\det V=N^6\), one has
\(K_P\sim-2D+36\pi^*(\infty)\), where \(D\) is the positive
section. Tame ramification yields
\[
 K_S\sim\psi^*\big(K_P+\tfrac56(D+G)\big)
      \sim\psi^*(3D+11\pi^*(\infty))=18E+11F .
\]
By Lemma~\ref{ib:eigen} this is ample. In particular \(S\)
is of general type and adjunction excludes exceptional curves
of the first kind. The same lemma applies to \(Z=E+F\) and
\(24Z-K_S\sim6E+13F\).

Here \(f_*\OO_S(-Z)=0\), and \eqref{ib:range-term} gives
\[
 R^1f_*\OO_S(-Z)
    =\bigoplus_{i=2}^{5}(\Sym^{i-2}V)^\vee\otimes N^{5i-7}.
\]
The quotient \(\Sym^3V\to T^3=N^{18}\) is a nonzero section
of the last summand. Leray proves the nonvanishing.
\end{proof}

Thus one can take \(e=2\) in the numerical condition of that
preprint and still have nonvanishing. The separate condition
in \cite[Theorem~22]{ib:shepherd} involves \((p-1)Z-K_S\)
itself, which has degree \(-14\) on \(F\) in this example.
Also \(Z\) has degree one on the cuspidal fibre. It is the
ample case that the example tests.

\subsection{High powers on varying surfaces}

For a fixed ample \(L\) on a fixed smooth projective surface,
\(H^1(L^{-j})=0\) for \(j\) sufficiently large. Zhang varies
the surface and the bundle to prescribe a nonzero group very
far along the sequence of powers
\cite[Example~2.4, Lemma~2.6 and Theorem~4.2]{ib:zhang-high}.
We give his construction in the notation of
Lemma~\ref{ib:eigen}. The local rank and the dualization in
the last step are clarified in \cite[\S9, comparison with
Zhang]{ib:very-ample}.

\begin{theorem}[Zhang]\label{ib:zhang-power}
For every \(m>0\) there is a smooth connected projective
surface \(X\) in characteristic \(p>0\) with an ample
line bundle \(H\) such that \(H^1(X,H^{-p^m})\ne0\).
\end{theorem}

\begin{proof}
Over an algebraically closed field fix \(m\), choose an odd
positive integer \(m_0\) and put
\[
 n=mm_0,\qquad P=p^n,\qquad
 \ell=p^m+1,\qquad d=(P+1)/\ell,\qquad M=P\ell .
\]
Here \(d\) is integral by the oddness of \(m_0\).
In \cite[Example~2.4]{ib:zhang-high} take the polynomial
\(Y^\ell\), so that the plane curve is
\[
              Y^M-X^{M-1}Y=Z^{M-1}X .
\]
In this equation \(X,Y,Z\) are homogeneous coordinates.
On \(X\ne0\) the derivative with respect to \(Y/X\)
is \(-1\), so \(z_1=Z/X\) is an \'etale coordinate.
The only remaining point is \(\infty=[0:0:1]\).
With \(x=X/Z,\ y=Y/Z\) we have
\(x(1+x^{M-2}y)=y^M\). Thus the curve is smooth also
at infinity with uniformizer \(y\) and \(v_\infty(x)=M\).
It is integral since any two plane components would meet.
Call it \(C\), and set
\[
       N=\OO_C((M-3)\infty),\qquad T=N^\ell .
\]
Adjunction gives \(\omega_C=T^P\). The orders alone would
not supply a lift through all \(n\) Frobenius steps.
The equation of \(C\) gives the needed identity
\[
  z_1=y^{M(M-3)}z_2+(y^{-\ell})^P,\qquad
  z_2=(x/y^M)^{M-2}y .
\]
Indeed \(1/x-1/y^M=x^{M-2}y/y^M\). Near infinity \(z_2\)
is a uniformizer, and on shrinking this open its differential
generates \(\omega_C\).

Inside \(F^n_*\OO_C\) take the rank-two subbundle \(V\)
locally spanned by \(1\) and \(z_i\), with base functions
acting by \(P\)-th powers. Since \(dz_i\) is a generator,
\(1,z_i,\ldots,z_i^{P-1}\) form a local basis, as one sees
after completing at each closed point and translating \(z_i\)
by a constant. Thus the multiplication map from \(\Sym^aV\)
is an isomorphism for \(a=P-1\). In the comparison in
\cite[\S2.2, p.~3]{ib:zhang-high}, this is the last injective
degree, since the rank of the source at \(a=P\) is \(P+1\).
The transition above gives the quotient \(V/\OO_C=T\).
Evaluation of \(F^{n*}V\) in \(\OO_C\) splits off the unit
and gives the disjoint branch with local equation \(w_i^P=z_i\).
This equation defines a smooth curve because \(dz_i\) never
vanishes on the open in question.

Write \(R=\mathbf P_C(V)\). The positive section \(D\) and
the branch just obtained have sum of class
\(\OO_R(P+1)\otimes\pi^*T^{-P}\). Form the cyclic cover
\(\psi:X\to R\) with
\(\mathcal M=\OO_R(-d)\otimes\pi^*N^P\) in degree one.
It is smooth and connected by the proof preceding
Lemma~\ref{ib:eigen}. With \(E\) the reduced inverse image
of \(D\), put \(f=\pi\psi,\ Q=\infty\), and
\[
                     H=\OO_X(E)\otimes f^*\OO_C(Q).
\]
Since \(H^{\ell(M-3)}=Z_{M-3,1}^{\ell}\), the ampleness
argument of Lemma~\ref{ib:eigen} applies unchanged.

Apply the valuation formula of that lemma to
\(-p^mE=-(\ell-1)E\). All degree-zero direct images on \(C\)
vanish. For \(i=\ell-1\) the bundle on \(R\) has relative
degree \(-id\), with \(id=P+1-d\geq2\). Relative duality
therefore gives the direct summand
\[
    (\Sym^{P-d-1} V)^\vee\otimes N^{(\ell-1)P-\ell}
                   \otimes\OO_C(-p^mQ)
                  \ \subset\ R^1 f_* H^{-p^m}.
\]
Dualize the symmetric power of \(V\twoheadrightarrow T\)
before taking sections. Since
\((\ell-1)P-\ell-\ell(P-d-1)=1\), this gives
\[
 H^0(C,N(-p^mQ))\hookrightarrow
 H^0(C,R^1 f_*H^{-p^m})=H^1(X,H^{-p^m}).
\]
It is the space of sections of the dual line bundle which
enters here. The original quotient in
\cite[proof of Theorem~4.2, p.~12]{ib:zhang-high} has the
opposite twist. Effectivity follows from the actual divisor
\((P\ell-3-p^m)\infty\), whose coefficient is at least
\((p^m)^2-3\geq1\). The injection supplies the required class.
\end{proof}

For the polarization used here the restriction to a geometric
fibre has degree one. The fibre is given off infinity by
\(z^\ell=w^P\) after translation, so the obstruction of
Corollary~\ref{ib:no-embedding} applies with \(P\) in place
of \(p\). In Theorem~\ref{ib:raynaud-all} the power \(r=1\)
is the only nonvanishing one, and that line bundle is very
ample. Only the latter claim immediately provides smooth
hyperplane sections with the indicated tangent kernel.

\subsection{Which vanishing survives blowing up?}

The least-exponent argument for a fixed ample divisor used
Serre vanishing. In reducing to a minimal surface one must
allow a nef and big divisor. What replaces the appeal to
Serre vanishing is itself a restriction argument, due to
Szpiro \cite[Proposition~2.1]{ib:szpiro} and Lewin-M\'en\'egaux
\cite[Proposition~2 and its proof, pp.~37--41]{ib:lewin}.
This also explains the role of all the components, including
their multiplicities, in that argument.

\begin{lemma}\label{ib:asymptotic}
Let \(L\) be nef and big on a smooth connected projective
surface \(X\) over an algebraically closed field of positive
characteristic. Then \(H^1(X,L^{-m})=0\) for \(m\gg0\).
\end{lemma}

\begin{proof}
First suppose \(D>0\) is any effective nef divisor of positive
square. By Ramanujam's numerical connectedness argument as
given in \cite[Lemmas~1 and 2, pp.~38--39]{ib:lewin},
\(H^0(D,\OO_D)=k\). Here are the details.
For a decomposition \(D=A+B\) into nonzero effective
divisors set \(d=D^2,\ x=D\cdot A\). We have \(0\leq x\leq d\)
and
\[
       A\cdot B=x-A^2\geq x-x^2/d .
\]
This is positive for \(0<x<d\). If \(x=0\), then \(A^2<0\)
by the index theorem since \(A\) meets an ample class
positively. For \(x=d\) apply the same argument to \(B\).
Thus the support is connected, and all functions on
\(D_{\rm red}\) are constant. If
\(D_{\rm red}\leq A<D\), take a prime component \(B_0\)
of \(D-A\) meeting \(A\) positively. Since
\[
  0\longrightarrow\OO_{B_0}(-A)\longrightarrow
  \OO_{A+B_0}\longrightarrow\OO_A\longrightarrow0
\]
has no sections on the left, the assertion follows by adding
one component at a time. This works also for \(pD\).

For every sufficiently large \(m\), Riemann--Roch gives
a divisor \(D\in|L^m|\). Indeed \(\chi(L^m)\) grows
quadratically and \(K_X-mc_1(L)\) has negative intersection
with \(L\), so \(H^2(L^m)=0\). Also
\(H^0(\Omega^1_X\otimes L^{-pm})=0\) for all these \(m\)
after increasing the bound. Embed \(\Omega^1_X\) in a sum of
copies of a fixed ample line bundle by generating its twisted
dual, and use the same intersection test. The differential
sequence of Frobenius, as in the construction after
Corollary~\ref{ib:no-embedding}, now gives an injection
\[
    H^1(X,\OO_X(-D))\longrightarrow H^1(X,\OO_X(-pD)).
\]
Indeed the kernel is a quotient of the sections of
\(B^1_X\otimes\OO_X(-D)\), which inject into the sections
of \(F_*(\Omega_X^1(-pD))\). Both cohomology groups inject
into \(H^1(X,\OO_X)\) by the calculation of constants.
Frobenius thus acts injectively on the kernel of restriction
from \(H^1(X,\OO_X)\) to \(D\).

If this kernel were nonzero, the semilinear argument of
Proposition~\ref{ib:ground} would give a nonzero fixed
vector. Artin--Schreier turns it into a connected \'etale
\(\ZZ/p\)-cover of \(X\) trivial over \(D\). The map on
constants \(t\mapsto t^p-t\) on \(D\) is surjective, as
required here. The pullback of \(D\) is effective, nef and of
positive square on the connected smooth covering surface. It
has only constant functions by the first paragraph. This
contradicts the splitting of the cover over \(D\).
\end{proof}

\begin{proposition}[Mukai]\label{ib:blowup}
For a smooth connected projective surface as above, the
vanishing of \(H^1(X,L^{-1})\) for \emph{every} nef and
big \(L\) is invariant under blowing up a point.
\end{proposition}

\begin{proof}
We follow \cite[Proposition~3.2, p.~529]{ib:mukai-journal}.
Let \(\pi:X'\to X\) be the blow-up. Then
\(\pi_*\OO_{X'}=\OO_X\) by normality and
\(R^1\pi_*\OO_{X'}=0\), a case of
\cite[Theorems~3.4--3.5]{ib:birational}. Locally, if the
ideal of the point in an affine neighbourhood with ring
\(A\) is generated by \(u,v\), the two affine charts have
rings \(A[v/u]\) and \(A[u/v]\). On their intersection
every Laurent polynomial in \(v/u\) is a sum of sections
from the two charts, proving the vanishing. Hence
\[
   H^1(X,L^{-1})\simeq H^1(X',\pi^*L^{-1}).
\]
The pullback of a nef and big bundle remains nef and big.
This proves descent of the vanishing. The journal proof uses
the inverse in all three groups of its first direction.
That is the convention needed also in reading
\cite[Proposition~3.2, p.~15]{ib:mukai}, as noted in
\cite[\S9, blow-up comparison]{ib:very-ample}.

Conversely, let \(D'\) be nef and big on \(X'\).
Write \(D'=\pi^*D-aE\), where \(E\) is exceptional and
\(a=D'\cdot E\geq0\). Intersecting with strict transforms
gives \(D\) nef, and \(D^2=(D')^2+a^2>0\).
For a nef and big divisor \(B\) on a smooth surface, the
kernel of
\[
  F^*:H^1(\OO(-B))\longrightarrow H^1(\OO(-pB))
\]
identifies with rational exact forms \(dh\) satisfying
\(\operatorname{div}(dh)\geq pB\). This is the argument of
\cite[(5)--(6), Proposition~1.5 and the following paragraph,
pp.~518--519]{ib:mukai-journal}. Both negative line bundles
have no sections, so the kernel is \(H^0(B^1_X(-B))\).
Locally the twists multiply rational forms by \(p\)-th
powers. A regular form exact in the function field is locally
exact. In \'etale coordinates, expand its rational primitive
in the basis of monomials with each exponent less than \(p\)
over the field of \(p\)-th powers. Differentiating with respect
to a coordinate detects the coefficient of every monomial
involving that coordinate. The same monomials are a basis over
the \(p\)-th powers of the regular functions, so all those
coefficients are regular \(p\)-th powers. The constant
monomial can be discarded. This proves the identification,
including when \(B\) itself is not effective.

A nonzero \(H^1(X',\OO(-D'))\) would give a nonzero class
killed at the next Frobenius step for some \(B=p^jD'\)
by Lemma~\ref{ib:asymptotic}. Its nonzero exact form would
satisfy the corresponding inequality for \(p^jD\) downstairs
by looking at each prime divisor on \(X\) through its strict
transform. This contradicts the assumed vanishing for the
nef and big divisor \(p^jD\).
\end{proof}

\paragraph{A bielliptic quotient.}
The argument on a surface of Kodaira dimension zero in
\cite[case 3(d), p.~530]{ib:mukai-journal} uses an elliptic
fibration. A quick test of what enters there is supplied by
the example in \cite[comparison of Mukai's case 3(d)]{ib:polish}.
Take elliptic curves \(E,F\) in characteristic five and
\(0\ne a\in E[2](k)\). Translation by \(a\) has no fixed
points. Thus the quotient
\[
       X=(E\times F)/\langle(e,f)\mapsto(e+a,-f)\rangle
\]
is smooth projective, with an \'etale double cover by the
product and a smooth elliptic fibration over
\(E/\langle a\rangle\). The canonical bundle becomes trivial
on the cover, so its square is trivial by the norm. This gives
a minimal bielliptic surface of Kodaira dimension zero.

For a prime \(\lambda\ne2,5\), pullback on
\(\mathbf Q_\lambda\)-cohomology identifies the cohomology
of \(X\) with the invariants by trace. On first cohomology
the two actions are \(+1\) and \(-1\), respectively, since
translation induces the identity on the Jacobian and inversion
acts by \(-1\). Both actions have degree one. Consequently
\(b_1(X)=2\), and in degree two the middle K\"unneth summand
contributes no invariants. The other two give \(b_2(X)=2\).
The value six in \cite[case 3(d), p.~16]{ib:mukai} and
\cite[case 3(d), p.~530]{ib:mukai-journal} thus counts the
dimension upstairs in this example. The vanishing argument
uses no such count. On a smooth general fibre the cotangent
sequence has outer terms of degree zero and a nef and big
divisor has positive degree by the index theorem. Hence a
positive power of that line bundle admits no nonzero map
to the cotangent bundle on the general fibre. Such a map
cannot exist globally either. The differential test and
Lemma~\ref{ib:asymptotic} give the vanishing as in
\cite[Proposition~3.3]{ib:mukai-journal}.

\section{What can be recovered from a formal neighbourhood?}
\label{ib:formal-comparison}

Theorem~\ref{ib:finite} made two passages. A compatible system on
the infinitesimal neighbourhoods gave a line bundle near the
divisor, and regularity then allowed extension to the whole
variety. Which of these steps can one expect for a general closed
subset? In cote~58 Grothendieck begins with an apparently smaller
problem. Can one recover a section of a vector bundle from its
formal restriction? The question in the margin of scan~33 asks
what the answer tells us about local rings even at points whose
closures miss the subset. We first give the answer for the
neighbourhood condition.

Let \(X\) be a locally noetherian scheme, \(Y\) a closed subset and
\(\mathfrak X\) the formal completion along \(Y\). One may give
\(Y\) its reduced structure. Replacing a defining ideal by another
with the same radical gives locally cofinal systems of powers.
For an open neighbourhood \(U\) of \(Y\) and a vector bundle
\(F\) on \(U\), let
\[
 c^i_U(F)\colon H^i(U,F)\longrightarrow
                H^i(\mathfrak X,\widehat F)
\]
denote comparison in sheaf cohomology. Bundles here are finite
locally free. The distinction between formal cohomology and an
inverse limit of ordinary cohomology groups will matter below.

\paragraph{The quantifier on the open set.}
In \cite[scans~33--36]{ib:montpellier58} the adjectives change
in the course of the argument. We follow the conditions themselves
\cite[notes N12--N15 and N18]{ib:58-reading},
\cite[scans~33--37]{ib:58-second},
\cite[\S84]{ib:lefs-study}. The published terminology is that
of \cite[X, \S2, before Example~2.1]{ib:sga2}.
\begin{itemize}
\item Weak \(LG\) on \(X\) asks that \(c_X^0(F)\) be an
isomorphism for every \(F\) on \(X\). The indexed condition
\((LG)_n\) asks for isomorphisms through degree \(n\) and an
injection in degree \(n+1\), again on \(X\).
\item \(\mathrm{Lef}(X,Y)\) requires weak \(LG\) on \emph{every}
open neighbourhood \(U\), for bundles on \(U\).
\item \(\mathrm{Leff}(X,Y)\) requires \(\mathrm{Lef}(X,Y)\)
and, for each formal vector bundle, an algebraization on
\emph{some} such \(U\).
\end{itemize}
Indeed the sections of \(E^\vee\otimes F\) are the maps
\(E\to F\). Thus the first comparison in degree zero is full
faithfulness, with the converse obtained by taking \(E=\OO_X\).
Under \(\mathrm{Lef}\), restriction from \(U\) to a smaller
neighbourhood is fully faithful by comparison with the same
formal Hom group. Under \(\mathrm{Leff}\) completion gives an
equivalence from the category of germs of bundles near \(Y\)
to formal bundles. A germ is represented on some neighbourhood,
and maps are taken up to further restriction. This describes the
limit in the diagram on scan~33. The equivalence on germs by
itself gives no comparison on a prescribed \(X\). Take two
disjoint points over a field and complete along the first.
Everything near that point is algebraic, but \((0,1)\) restricts
to zero.

\begin{lemma}[The first cohomology comparison]
\label{ib:first-comparison}
Weak \(LG\) is equivalent to \((LG)_0\).
\end{lemma}

\begin{proof}
Grothendieck's proof on scan~34
\cite[Remark~1]{ib:montpellier58},
\cite[\S85]{ib:lefs-study} uses an extension
\[
 0\longrightarrow F\longrightarrow E
   \xrightarrow{q}\OO_X\longrightarrow0
\]
representing a class in \(H^1(X,F)\). Indeed a cocycle glues
the local splittings by translation, and the difference of two
splittings is a section of \(F\). The middle term is a bundle,
and completion preserves the locally split sequence. If the class
vanishes formally, a formal section of \(\widehat E\) above
\(1\) lifts to a section \(s\) of \(E\). Since \(c_X^0(\OO_X)\)
is injective, \(q(s)=1\). This splits the extension on \(X\).
\end{proof}

\begin{proposition}[Depth away from the closed subset]
\label{ib:lef-depth}
Assume \(\mathrm{Lef}(X,Y)\). If
\(\overline{\{x\}}\cap Y=\varnothing\), then
\(\operatorname{depth}\OO_{X,x}\geq2\).
\end{proposition}

\begin{proof}
The suggestion to use sections with support occurs in
\cite[N16--N17]{ib:58-reading}. The argument of
\cite[\S122]{ib:lefs-study} localizes it by choosing \emph{two}
neighbourhoods. Put \(Z=\overline{\{x\}}\), choose an affine open
\(W\) containing \(x\), and set
\[
 U=X\setminus Z,\qquad V=U\cup W,\qquad
 T=V\setminus U=Z\cap W.
\]
Both \(V\) and \(U\) contain \(Y\). Comparison with
\(\mathfrak X\) identifies their rings of functions, and
Lemma~\ref{ib:first-comparison} gives injectivity of
\[
 H^1(V,\OO_V)\longrightarrow H^1(U,\OO_U)
\]
because the composite into formal cohomology is injective.
The sequence for sections with support
\[
 0\to H_T^0(V,\OO_V)\to\Gamma(V,\OO_V)\to\Gamma(U,\OO_U)
 \to H_T^1(V,\OO_V)\to H^1(V,\OO_V)\to H^1(U,\OO_U)
\]
therefore gives zero in both degrees with support. Since \(W\)
contains all of \(T\), excision gives \(H_T^i(W,\OO_W)=0\)
for \(i=0,1\) \cite[I, \S2, in particular Proposition~2.2]{ib:sga2}.
Write \(W=\operatorname{Spec}B\) and \(x=\mathfrak p\).
The closed subset \(T\) in \(W\) is \(V(\mathfrak p)\).
Localize at \(\mathfrak p\), for instance in the augmented
\v Cech complex of a finite set of generators of \(\mathfrak p\).
The result is
\[
 H^i_{\mathfrak p B_{\mathfrak p}}(B_{\mathfrak p})=0
 \qquad(i=0,1).
\]
The depth criterion \cite[III, Lemma~3.1 and Proposition~3.3]{ib:sga2}
gives the assertion.
\end{proof}

This answers the question on scan~33 with the neighbourhood
quantifier. It requires neither effectivity nor an ample sheaf.
For comparison, the argument with twists in
\cite[\S129]{ib:lefs-study} uses only \(X\) and \(X\setminus Z\)
when \(X\) is noetherian with an ample invertible sheaf \(L\).
The same sequence gives \(H_Z^i(X,L^m)=0\) for \(i=0,1\) and all
\(m\). If the quasi-coherent sheaf
\(\mathcal H_Z^0(\OO_X)\) were nonzero, a nonzero coherent
subsheaf would have a nonzero section after a large twist.
This contradicts the degree-zero vanishing. Once that sheaf
vanishes, the spectral sequence from sheaf to global cohomology
with support identifies \(\Gamma(X,\mathcal H_Z^1(\OO_X)\otimes L^m)\)
with \(H_Z^1(X,L^m)\). The same argument kills the sheaf in
degree one. Here the local cohomology sheaves are quasi-coherent
by the affine complex just used, and on a noetherian scheme a
quasi-coherent sheaf is the union of its coherent subsheaves.
The choice of \(V\) in the proposition removes the need to
produce global sections by twisting.

On the affine \(W\) in the proof we can also read both
vanishings directly on the thickenings. By
Theorem~\ref{ib:support-limit} every map
\(B/\mathfrak p^n\to B\) is zero, since its pullback by
a further quotient is zero. Every extension of
\(B/\mathfrak p^n\) by \(B\) splits after such a pullback.
These statements localize at \(\mathfrak p\), since a
free resolution with terms of finite rank computes the
two groups. They give the same depth conclusion.

\subsection{Which bundles must one test?}

\begin{lemma}[Testing on a family]
\label{ib:test-family}
Suppose every bundle \(F\) on \(X\) admits a locally split
embedding in a finite sum of bundles from a family \((L_a)\).
To prove \((LG)_n\) it suffices to check it for the \(L_a\).
To prove only the isomorphisms through degree \(n\), the
isomorphisms through that degree on the family suffice.
\end{lemma}

\begin{proof}
We give both steps of the induction on scans~34--35
\cite{ib:montpellier58}, following
\cite[N14]{ib:58-reading} and \cite[\S\S87 and 131]{ib:lefs-study}.
In
\[
  0\longrightarrow F\longrightarrow P\longrightarrow G
   \longrightarrow0
\]
take \(P\) to be such a sum. Then \(G\) is a bundle and the
completed sequence is exact. Use \(H^i\) for ordinary and
\(\widehat H^i\) for formal cohomology. Fix the test assumptions
through the desired range. Start with zero groups in negative
degree. At each \(i\geq0\) for which \(c_X^i(P)\) is injective,
suppose comparison is already an isomorphism through \(i-1\)
for all bundles.

If \(u\in H^i(F)\) dies formally, its image in \(H^i(P)\) is zero.
Write \(u=\partial v\) with \(v\in H^{i-1}(G)\). Formally \(v\)
comes from \(\widehat H^{i-1}(P)\). Lift this antecedent to
\(H^{i-1}(P)\). Its image equals \(v\) by injectivity for \(G\)
in degree \(i-1\), so \(u=0\). This proves injectivity for
\emph{all} bundles in degree \(i\).

If \(c_X^i(P)\) is also onto, take \(\hat u\in\widehat H^i(F)\)
and lift its image to \(w\in H^i(P)\). Its image in \(H^i(G)\)
is zero by the injectivity just proved. A lift of \(w\) to
\(H^i(F)\) therefore exists. Its formal image differs from
\(\hat u\) by a boundary from \(\widehat H^{i-1}(G)\), which
one can lift by induction. This gives surjectivity. Stop after
the second step in degree \(n\) for the shorter assertion,
or after the first in degree \(n+1\) for \((LG)_n\).
For \(n=-1\) only the first step at zero is needed.
\end{proof}

On a quasi-compact scheme a surjection from a sum of the
\(L_a^\vee\) onto \(F^\vee\) already comes from a finite subsum.
Indeed finitely many summands suffice locally and a finite cover
suffices globally. Dualizing gives the required embedding. The
test thus includes \(\OO_X\) alone for quasi-affine noetherian
\(X\) and sufficiently high powers of an ample \(L\) for
noetherian \(X\) \cite[Tag 01Q3]{picard:Stacks}. Without
quasi-compactness the finite reduction requires its own
justification. In particular the proof has made no interchange
of completion with arbitrary direct sums.

\begin{proposition}[Weak comparison and shrinking]
\label{ib:weak-near}
Let \(X\) be noetherian with an ample invertible sheaf \(L\).
The following are equivalent.
\begin{enumerate}
\item \(c_X^0(L^m)\) is an isomorphism for all sufficiently large \(m\).
\item Weak \(LG\) holds on \(X\).
\item \(\mathrm{Lef}(X,Y)\) holds.
\end{enumerate}
\end{proposition}

\begin{proof}
The first condition gives the second by Lemma~\ref{ib:test-family}.
We follow the proof of the boxed conclusion on scan~37
\cite[scans~36--37]{ib:montpellier58},
\cite[\S\S89--90]{ib:lefs-study}. Assume the second condition.
If \(x\) is associated to \(\OO_X\) with
\(Z=\overline{\{x\}}\) disjoint from \(Y\), the coherent ideal
of sections killed by the ideal of \(Z_{\mathrm{red}}\) is
nonzero. At \(x\) it contains a nonzero element killed by the
maximal ideal. This subsheaf of \(\OO_X\) is supported on \(Z\).
Twist by \(L^m\) until it has a nonzero section. This gives a
nonzero section of \(L^m\) vanishing formally, a contradiction.

Now let \(F\) be any bundle on \(U\supset Y\). A section zero
formally has zero germ along \(Y\) by Krull intersection in
each local ring there. If its image sheaf were nonzero, an
associated point of that sheaf would be an associated point
of \(F\), hence of \(\OO_U\). Its closure in \(U\) would miss
\(Y\), and so would its closure in \(X\), since \(Y\subset U\).
This contradicts the preceding paragraph. Thus \(c_U^0(F)\)
is injective for every such \(F\).

The restriction of \(L\) to the quasi-compact open \(U\) is
ample. Generate \(F^\vee\otimes L^m|_U\) by finitely many sections
for some large \(m\) \cite[Tag 01Q3, conditions (4) and (7)]{picard:Stacks}.
Duality embeds \(F\) in \(P|_U\), where \(P\) is a finite sum of
\(L^m\) on \(X\), with bundle quotient \(G\) on \(U\). A formal
section of \(F\) lifts in \(P\) on \(X\). Its image in \(G\)
has zero completion, hence is zero by injectivity for \(G\).
The lift on \(U\) thus lies in \(F\). This proves the third
condition, which implies the first on taking \(U=X\).
\end{proof}

In particular the associated-point test on scan~37 is already
useful before one has the depth conclusion. Its role is to give
injectivity on the new bundles. Both neighbourhood conditions
pass to a smaller neighbourhood, by restriction and by intersecting
domains of algebraization. For weak \(LG\) the note on scan~36
questions this passage in general
\cite[N15]{ib:58-reading}, \cite[\S88]{ib:lefs-study}.
The proof above uses two generation arguments. Merely knowing
that some bundles do not extend supplies no counterexample.

\begin{proposition}[The next degree]
\label{ib:next-degree}
For \(X,L\) as in Proposition~\ref{ib:weak-near}, suppose
\(c_X^n(F)\) is an isomorphism for all bundles \(F\), with
\(n\geq0\). Then \(c_X^{n+1}(F)\) is injective for all \(F\).
\end{proposition}

\begin{proof}
The question on scan~34 concerns the last clause in \((LG)_n\).
The insertion there suggests an injective resolution
\cite[scan~34, Remark~1]{ib:montpellier58}. A comparison
hypothesis on bundles need not apply to the terms or quotients
of such a resolution \cite[N13]{ib:58-reading}. The following
construction from \cite[\S86]{ib:lefs-study} kills one class at
a time within bundles.

Take \(u\in H^{n+1}(X,F)\) with zero formal image. Choose a
finite cover by affine opens \(X_{s_j}\) for
\(s_j\in\Gamma(X,L^{d_j})\), \(d_j>0\). By localization
\cite[Tags 09MR and 01XR]{picard:Stacks},
\[
 \varinjlim_{r,\ \cdot s_j} H^{n+1}(X,F\otimes L^{rd_j})
    = H^{n+1}(X_{s_j},F)=0.
\]
Indeed on affine charts trivializing \(L\) the direct system
localizes the module at the function representing \(s_j\).
This gives the pushforward from \(X_{s_j}\), whose inclusion
is affine. Cohomology of quasi-coherent sheaves commutes with
this filtered limit on \(X\). Some \(s_j^{r_j}\) therefore kills
\(u\) for each \(j\). Form the map
\[
 F\longrightarrow P=\bigoplus_j F\otimes L^{r_jd_j},
 \qquad v\longmapsto (s_j^{r_j}v)_j .
\]
On each open one component is invertible, so the quotient \(G\)
is a bundle. Since \(u\) dies in \(H^{n+1}(X,P)\) it is the
boundary of a class in \(H^n(X,G)\). The formal image of that
class has an antecedent in \(H^n(\mathfrak X,\widehat P)\).
The antecedent lifts to \(H^n(X,P)\), and
injectivity on \(H^n(X,G)\) proves \(u=0\), as in
Lemma~\ref{ib:test-family}.
\end{proof}

For \(n=0\) Lemma~\ref{ib:first-comparison} applies on every
locally noetherian \(X\). For \(n>0\) the argument just given
also applies whenever each class can be killed by a locally
split embedding into a bundle with bundle quotient. Whether
the implication holds in the full generality of the question
on scan~34 is left undecided here.

\subsection{Finite covers and line bundles}
\label{ib:covers-pic}

The next four leaves \cite[scans~38--41]{ib:montpellier58}
apply the comparison twice. For finite \'etale covers we can
pass directly from \(Y\) to \(\mathfrak X\). For line bundles
this passage is itself an extension problem. This difference
accounts for the instruction on scan~40 to introduce the
thickenings \(Y_m\) \cite[N19--N23]{ib:58-reading},
\cite[scans~38--41]{ib:58-second}.

\begin{proposition}[Components and fundamental groups]
\label{ib:formal-etale}
Injectivity of \(c_X^0(\OO_X)\) implies surjectivity of
\(\pi_0(Y)\to\pi_0(X)\). Bijectivity implies bijectivity.
Suppose \(\mathrm{Lef}(X,Y)\) holds and \(Y\) is connected
with geometric point \(\bar y\). For every open neighbourhood
\(U\), the map \(\pi_1(Y,\bar y)\to\pi_1(U,\bar y)\) of
\'etale fundamental groups is onto. Under
\(\mathrm{Leff}(X,Y)\) one has
\[
 \pi_1(Y,\bar y)\xrightarrow{\sim}
       \varprojlim_{U\supset Y}\pi_1(U,\bar y).
\]
\end{proposition}

\begin{proof}
We use the algebra argument in \cite[X, \S\S1--2]{ib:sga2},
\cite[\S\S60--62 and 91--93]{ib:lefs-study}.
A locally noetherian scheme is locally connected. A component of
\(X\) missing \(Y\) would give a nonzero idempotent restricting
to zero. Every open and closed decomposition of \(Y\) defines an
idempotent on \(\mathfrak X\) by using \(0\) on one part and
\(1\) on the other. If comparison is bijective, this lifts to
an idempotent on \(X\). Two components of \(Y\) in the same
component of \(X\) would therefore separate that component.
This proves the assertions on \(\pi_0\), including connectedness
of every \(U\) under the second set of hypotheses.

A finite locally free cover of \(U\) is described by a vector
bundle \(E\) with multiplication \(E\otimes E\to E\) and unit
\(\OO_U\to E\). These maps lift uniquely from the completion
of \(E\). Their identities, including associativity as an
equality of two maps from \(E^{\otimes3}\), hold by faithfulness.
The same reasoning applies to maps of algebras and to product
decompositions by idempotents. Thus on finite locally free covers
completion is fully faithful.

Finite \'etale covers of \(Y\) and \(\mathfrak X\) are equivalent
\cite[X, Proposition~1.1]{ib:sga2}. Indeed they lift uniquely
up to unique isomorphism with specified reduction across
each nilpotent thickening \cite[Tag 0BQB]{picard:Stacks}.
The compatible finite locally free algebras give the formal
algebra. Locally one lifts a basis successively over affine
thickenings, obtaining a basis in the limit. Under
\(\mathrm{Leff}\) algebraize its bundle on some \(U\), then its
algebra as above. The non-\'etale locus has closed image under
the finite map, disjoint from \(Y\), since the algebra is flat
and has \'etale fibres there. Remove that image. Any two
extensions with specified identification over \(Y\) are uniquely
isomorphic over their common domain compatibly with that
identification.

Full faithfulness on finite \'etale covers gives surjectivity on
fundamental groups \cite[Tag 0BN6]{picard:Stacks}. In fact, a
proper closed image would remain proper in some finite quotient,
so a transitive regular set for that quotient would become
disconnected. Under effectivity a finite continuous
\(\pi_1(Y,\bar y)\)-set comes from some \(U\). Thus every
nonidentity element is detected in one of the groups in the
limit, by applying this observation to a finite quotient
separating it from the identity. Surjectivity onto the limit
follows by compactness, since finitely many coordinates can be
handled on a common smaller neighbourhood.
\end{proof}

To replace the inverse limit by \(\pi_1(X,\bar y)\) one needs
control over extension across \(X\setminus U\). The purity
theorem in \cite[X, Theorems~3.4 and 3.10]{ib:sga2}, \cite[\S63]{ib:lefs-study}, gives this conclusion
under \(\mathrm{Leff}\) if at each point whose closure misses
\(Y\) the local ring is regular of dimension at least two or a
complete intersection of dimension at least three. In particular
the depth assertion of Proposition~\ref{ib:lef-depth} already
gives the dimension bound in the regular case. The lifting
argument from \(Y\) to \(\mathfrak X\) above is specific to
\'etale covers. On the formal disc the two free algebras
\(k[[t]][z]/(z^2)\) and \(k[[t]][z]/(z^2-t)\) have the same
special fibre. The second is \(k[[z]]\) by separating even
and odd powers, whereas the first has a nonzero nilpotent.

\begin{proposition}[Restriction in two stages]
\label{ib:formal-pic}
Let \(I\) define the closed subscheme \(Y\) and put
\(Y_m=V(I^{m+1})\), \(P_m=I^{m+1}/I^{m+2}\).
Under \(\mathrm{Lef}(X,Y)\) the first map in
\[
 \varinjlim_{U\supset Y}\Pic(U)\longrightarrow
 \Pic(\mathfrak X)\longrightarrow\Pic(Y_b)
\]
is injective, as are all transitions on the left. It is an
isomorphism under \(\mathrm{Leff}(X,Y)\). For \(b\geq0\)
the second map is injective if \(H^1(Y,P_m)=0\) for all
\(m\geq b\), and is an isomorphism if also \(H^2(Y,P_m)=0\)
for those \(m\).
\end{proposition}

\begin{proof}
We follow \cite[XI, Propositions~1.1 and 2.1, Corollary~2.2]{ib:sga2}
and \cite[\S\S94--95]{ib:lefs-study}.
Lift a formal isomorphism and its inverse on a common domain.
Both composites are identities by faithfulness. For surjectivity
on the left, a bundle algebraizing a formal line bundle has rank
one after restriction to the open rank-one locus containing \(Y\).

On the right use the exact sequence of sheaves on \(Y\)
\[
 0\longrightarrow P_m\xrightarrow{\,a\mapsto1+a\,}
   \OO_{Y_{m+1}}^\times\longrightarrow
   \OO_{Y_m}^\times\longrightarrow1 .
\]
The kernel on Picard groups is a quotient of \(H^1(Y,P_m)\)
and the obstruction to lifting belongs to \(H^2(Y,P_m)\).
In particular, under the first vanishing, a formal line bundle
trivial on \(Y_b\) is trivial on all subsequent levels. Moreover
global units then lift from each level to the next. Adjust the
successive trivializations by such lifts of units so they are
compatible. Their limit trivializes the formal bundle. Under
the second vanishing one can lift a line bundle from \(Y_b\)
one stage at a time with chosen identifications. These give a
formal line bundle, by lifting local bases over affine opens as
in the proof for finite covers. This last existence assertion
alone uses only the \(H^2\) condition.
\end{proof}

When \(Y\) is an effective Cartier divisor and
\(\Lambda=\OO_X(Y)|_Y\), one has \(P_m=\Lambda^{-m-1}\).
This gives the powers on scan~40 with \(b=0\). The two
vanishings are kept together in the present transcription of
part~(ii). There is some doubt about a stroke through the
first term \cite[N23]{ib:58-reading},
\cite[scan~40, Corollary~(ii)]{ib:58-second}. The roles of
the two hypotheses are separate in the proof. In particular
the isomorphism in Theorem~\ref{ib:finite} in dimension at
least four is obtained by taking \(b\) sufficiently large
and then extending from an open neighbourhood by regularity.

\begin{example}[Isomorphisms and arbitrary homomorphisms]
\label{ib:formal-maps}
The lemma on scan~41 goes on to speak of full faithfulness
and equivalence for invertible modules. Already on the formal
disc, the units \(1\) and \(1+t\) give distinct automorphisms
of the trivial line bundle with the same reduction to
\(\operatorname{Spec}k\). All the positive cohomology groups
above vanish. One can take \(X=\operatorname{Spec}k[[t]]\)
or the completion of the affine line at zero
\cite[N22]{ib:58-reading}, \cite[\S96]{ib:lefs-study}.
For full faithfulness on isomorphisms it suffices to add
\(H^0(Y,P_m)=0\) for \(m\geq b\) to the \(H^1\) vanishing.
Indeed the global units then lift uniquely, and once an
isomorphism exists all others differ from it by a unit.

For arbitrary homomorphisms from \(M\) to \(N\) the comparison
is on sections of \(M^\vee\otimes N\). The successive kernels
of the maps of sheaves are
\((M_0^\vee\otimes N_0)\otimes P_m\), as observed after
\cite[XI, Proposition~1.1]{ib:sga2}. Even for a plane \(Y\)
in \(\mathbb P^3\), where \(H^1(Y,\OO_Y(-j))=0\) for all
\(j>0\), the defining form gives a nonzero formal map
\(\OO\to\OO(1)\) vanishing on \(Y\). It survives modulo
\(I^2\) \cite[\S96]{ib:lefs-study}. The group assertion on
scan~40 does not require this stronger comparison.
\end{example}

\section{Flat families and the scope of formal comparison}
\label{ib:permanence}

The restriction arguments used the Picard functor on a section
and on its thickenings. To compare families one also needs
morphisms between sheaves, the equations defining their supports
and, ultimately, the schemes carrying them. The successive
formulations on scans~41--44 of cote~58
\cite{ib:montpellier58} distinguish three problems.
Can one transfer the cohomology comparison from the base to the
total space? Can one recover a morphism between two coherent
sheaves? Can one construct an algebraic family from a formal one?

The first formulation on scan~41, continued at the top of
scan~42, is cancelled. Its conclusion for a flat projective
morphism returns as Corollary~1 on scan~43, following
Corollary~2 on projective schemes. The theorem between these
two formulations allows a quasi-projective morphism and puts
properness on the support of a sheaf
\cite[N24--N27]{ib:58-reading}, \cite[scans~41--44]{ib:58-second}.
Two readings affect the statements below. In the insertion on
scan~42 the argument of \(f^{-1}\) itself carries a prime in the
transcription. We use \(Y'=f^{-1}(Y)\) as on scan~43. The
hypothesis and part~(ii) on scan~42 read ``flat over \(Y\)''.
The margin places the flatness hypothesis for the target of a
homomorphism over \(X\), and the algebraization on scan~43 is
flat over a neighbourhood \(U\) of \(Y\). We use flatness over
the base \(X\), or over \(U\) when working there. Flatness of
the restriction to \(Y\) alone would leave the comparison on
\(X\) without the required hypothesis.

Throughout this section \(X\) is noetherian with an ample
invertible sheaf, \(Y\subset X\) is closed with ideal \(I\), and
\(\mathfrak X\) denotes the completion. Let \(f:W\to X\)
admit an immersion in \(\mathbb P^r_X\), let \(Y'=f^{-1}(Y)\)
and put \(\mathfrak W=\widehat W_{Y'}\). We write \(W_U=f^{-1}(U)\).
For a formal sheaf, proper support over \(\mathfrak X\) means
properness of its closed support over \(Y\) on reduction
\cite[III, 5.2.6]{ib:ega31}. We use the adic
formal schemes here. The reductions are taken over
\(Y_m=V(I^{m+1})\), \(m\geq0\).

\subsection{The range of the comparison}

\begin{theorem}\label{ib:relative-range}
Suppose \((X,Y)\) satisfies \((LG)_n\), \(n\ge0\). For any
coherent \(G\) on \(W\) flat over \(X\) with support proper
over \(X\), the map
\[
       H^i(W,G)\longrightarrow H^i(\mathfrak W,\widehat G)
\]
is an isomorphism for \(i\le n\) and injective for \(i=n+1\).
\end{theorem}

\begin{proof}
We use the perfect complex argument of
\cite[pp.~73--74, permanence]{ib:enonces},
\cite[N26]{ib:58-reading} and \cite[\S97]{ib:lefs-study}.
For the sequence of applications through projective flat
schemes, see also \cite[From the layers to the neighbourhood,
nos.~97--101]{ib:booki}.
First reduce to projective space \(\pi:P=\mathbb P^r_X\to X\).
Choose an open \(V\subset P\) in which \(W\) is closed. Push
forward to \(V\) and extend by zero. Indeed the support is
closed in \(P\), since a morphism from a proper \(X\)-scheme to
a separated \(X\)-scheme is proper. Glue the pushforward on
\(V\) to zero on the complement of the support. The result
\(M\) is coherent, remains flat over \(X\), and this construction
commutes with completion. The cohomology is unchanged on both
sides, by the closed immersion and the open cover just used,
on whose overlap the sheaf vanishes.

The key is the \emph{lower} bound on the degrees of the
representative of \(R\pi_*M\). On any affine open of the base
the standard affine cover of projective space gives a complex
of flat modules in degrees \(0,\ldots,r\). Its tensor product
with an arbitrary module computes the cohomology after tensoring
\(M\) with the pullback of that module. Indeed all intersections
are affine and formation of sections there is tensor product
for this operation. Thus the Tor amplitude lies in \([0,r]\).
The cohomology sheaves are coherent by properness. In the
terminology of Illusie this is a perfect direct image
\cite[III, Proposition~4.8(a),(b), pp.~257--258]{ib:illusie-sga6}.
Crucially one may represent it \emph{on \(X\)} by
\[
               E^0\longrightarrow E^1\longrightarrow
                   \cdots\longrightarrow E^r
\]
with each \(E^j\) a vector bundle
\cite[II, Lemma~2.2.8 and Proposition~2.2.9(b),
pp.~173--175]{ib:illusie-sga6}. The negative powers of the
ample bundle supply the family in the global resolution theorem.
Local complexes by themselves would give no licence to apply a
hypothesis on global cohomology.

Let \(\lambda:\mathfrak X\to X\) be the completion map. The
canonical comparison
\[
 \lambda^*R\pi_*M\longrightarrow R\widehat\pi_*\widehat M
\]
is a quasi-isomorphism. Indeed the inverse image with extension
of scalars is flat here, by flatness of noetherian completion.
On cohomology the maps are exactly the isomorphisms from the
theorem on formal functions
\cite[III, 4.1.4--4.1.7]{ib:ega31}. Thus the two sides in the
theorem are computed by derived global sections of \(E^\bullet\)
and of its termwise completion, with their natural comparison.

For a bundle \(E\) the cone of
\(R\Gamma(X,E)\to R\Gamma(\mathfrak X,\widehat E)\)
has zero cohomology through degree \(n\). This uses the
injection in degree \(n+1\) even for the last vanishing.
Filtering the complex by its final segments puts the cone
for \(E^j\) in column \(j\). It contributes nothing in degrees
\(\le n+j\). Since \(j\ge0\), successive exact sequences give
vanishing through \(n\) for the total cone. This is precisely
the assertion.
\end{proof}

\paragraph{The complete affine base.}
There is a second comparison on
\cite[pp.~73--74, base compl\`ete]{ib:enonces}. Suppose \(A\)
is noetherian and complete and separated for a \(J\)-adic
topology. Let \(X\) be proper over \(\operatorname{Spec}A\),
\(Y=V(J\OO_X)\), and let \(W\) be proper over \(X\).
Now \(W\) itself is proper over \(\operatorname{Spec}A\). For
\emph{every} coherent \(G\) the modules \(H^i(W,G)\) are finite
and therefore \(J\)-adically complete. The two maps
\[
 H^i(W,G)\longrightarrow H^i(\mathfrak W,\widehat G)
      \longrightarrow\varprojlim_m H^i(W,G/J^{m+1}G)
\]
are isomorphisms in all degrees. For the second map and the
composite use \cite[III, Corollary~4.1.7]{ib:ega31}, which
also supplies the Mittag--Leffler condition. Neither flatness
nor a projective embedding of \(W\) is needed here. Theorem~\ref{ib:relative-range}
starts with a cohomology range for bundles on \(X\).

There is a corresponding difference for morphisms of sheaves.
Over this complete affine base and on a separated scheme of
finite type over it, properness of the \emph{intersection} of
the supports suffices for comparison of Hom for coherent
sheaves \cite[III, Corollary~5.1.3]{ib:ega31}. Indeed the
coherent sheaf of homomorphisms is supported on that intersection.
Completion commutes with its formation by finite presentation
and flatness. Give the support the scheme structure defined by
the annihilator and apply the preceding comparison in degree
zero on this proper scheme. For existence in the same complete
case Grothendieck's theorem
\cite[III, Theorem~5.1.4]{ib:ega31} identifies coherent sheaves
of proper support on the two sides. The following assertions
return to a general pair \((X,Y)\).

\begin{corollary}\label{ib:relative-Hom}
Assume \(\mathrm{Lef}(X,Y)\). For every open neighbourhood
\(U\) of \(Y\), every coherent \(F\) on \(W_U\) and every
coherent \(G\) on \(W_U\) flat over \(U\) with support proper
over \(U\), completion induces a bijection
\[
   \operatorname{Hom}_{W_U}(F,G)
        \longrightarrow
   \operatorname{Hom}_{\mathfrak W}(\widehat F,\widehat G).
\]
\end{corollary}
\begin{proof}
The margin on scan~42 suggests putting flatness only on \(G\).
Present \(F\) by vector bundles \(D_1\to D_0\to F\to0\).
Indeed \(W_U\) has an ample invertible sheaf, by restriction
from projective space over the ample base. Use high twists
to generate first \(F\), then the kernel. Completion preserves
this presentation. The Hom groups are the respective kernels
on sections for
\[
                  D_0^\vee\otimes G\longrightarrow
                  D_1^\vee\otimes G
\]
and its completion. Both terms are flat over \(U\) with proper
support. Apply Lemma~\ref{ib:first-comparison} and
Theorem~\ref{ib:relative-range} over \(U\), with \(n=0\).

For another description in the proper case, Grothendieck
\cite[III, 7.7.6--7.7.8]{ib:ega32} represents
\(\operatorname{Hom}(F,G\otimes f^*N)\) by
\(\operatorname{Hom}_U(Q,N)\) for a coherent \(Q\).
Apply this first with \(N=\OO_U\), then with \(N=\OO_{Y_m}\)
and pass to the limit. A presentation of \(Q\) by bundles on
\(U\) identifies the two kernels by \(\mathrm{Lef}\), as in
\cite[\S97]{ib:lefs-study}. This description explains why there
is a comparison for a fixed \(U\) even though a formal object
may need a smaller base for its construction.
\end{proof}

\subsection{Existence with proper support}

\begin{theorem}\label{ib:relative-existence}
Assume \(\mathrm{Leff}(X,Y)\). Let \(\mathfrak M\) be coherent
on \(\mathfrak W\), flat over \(\mathfrak X\), with support
proper over \(\mathfrak X\). On some \(W_U\) it is the
completion of a coherent sheaf flat over \(U\) with support
proper over \(U\). An identification of two such completions
lifts uniquely over the common domain of the two models.
\end{theorem}

\begin{proof}
We follow the projective presentation method of
\cite[III, 5.2.3--5.2.6]{ib:ega31} in the relative form of
\cite[\S98]{ib:lefs-study} and
\cite[Proposition~3.216]{ib:tomeIA}. The base now supplies
algebraizations of bundles on neighbourhoods. We first work on
the completion of \(P=\mathbb P^r_X\). As in
Theorem~\ref{ib:relative-range}, a closed immersion into an
open of \(P\) followed by gluing to zero suffices. Properness
on reduction makes the support closed in \(P_Y\), the underlying
space of \(\widehat P\). Use \(M_m\) for the reduction of the
extended formal sheaf over \(Y_m\), and \(\pi_m:P_{Y_m}\to Y_m\)
for the projection.

\paragraph{One twist for all orders.}
Choose \(a\) so that \(M_0(a)\) is relatively generated and
has zero higher direct images. This is possible on a finite
affine cover of \(Y\) by Serre's theorem
\cite[Tag 0B5T]{picard:Stacks}. By flatness and cohomology and
base change, the same vanishing and generation hold on every
fibre. To see the vanishing, on each affine of the base the
derived direct image is concentrated in degree zero and its
derived tensor product with a residue field computes fibre
cohomology \cite[Lemma~30.22.1]{picard:Stacks}. Its tensor
product can therefore have no positive cohomology. Generation
on the fibre also follows by restricting the evaluation map.

The \(M_m\) are flat over \(Y_m\), and their fibres are exactly
those just considered. Hence for every \(m\) the sheaf
\(E_{0,m}=(\pi_m)_*M_m(a)\) is locally free of finite rank and
its formation commutes with base change. Indeed locally the
perfect complex computing the direct image has, on each residue
field, cohomology only in degree zero. Over the local ring split
off pairs with a unit in the differential until all remaining
entries are in the maximal ideal. Reduction then gives a zero
differential, so only the degree-zero term remains. This proves
both assertions, using the same base change theorem. Compare
\cite[III, Corollaries~7.9.9--7.9.10]{ib:ega32}. Nakayama's
lemma on the fibres gives surjectivity of evaluation.

The \(E_{0,m}\) define a formal vector bundle \(\mathfrak E_0\).
Locally a frame at level zero lifts successively to frames,
using affine opens and the nilpotent transition ideals. The
evaluation \(\widehat\pi^*\mathfrak E_0(-a)\to\mathfrak M\)
is surjective. Its kernel is again flat over the formal base,
since both terms are flat there, and reduction preserves the
exact sequence. Repeat with that kernel and a twist \(b\ge a\)
to get a presentation
\[
  \widehat\pi^*\mathfrak E_1(-b)
          \longrightarrow\widehat\pi^*\mathfrak E_0(-a)
          \longrightarrow\mathfrak M\longrightarrow0 .
\]

\paragraph{The equations of the presentation.}
Algebraize \(\mathfrak E_0,\mathfrak E_1\) on a common
neighbourhood \(U\) by \(\mathrm{Leff}\). Let \(E_0,E_1\)
be the two bundles there. At each finite order the coefficients
of the first arrow are sections of the reduction of
\[
    E_1^\vee\otimes E_0\otimes
              \pi_*\OO_{P_U}(b-a).
\]
Here \(\pi_*\OO(b-a)\) is free on the monomials of degree
\(b-a\), compatibly with all base changes. The coefficients
give a formal section of this bundle. By \(\mathrm{Lef}\)
it lifts on \(U\). Take the cokernel \(M\) of the resulting
map on \(P_U\). Its completion is the extended \(\mathfrak M\).

\paragraph{The support and its scheme structure.}
Let \(Z\) be the scheme-theoretic closure of \(W\) in \(P\),
so \(W\) is open in \(Z\). Two closed subsets must be removed
\cite[N27 and N29]{ib:58-reading}. The support of the image
of the ideal of \(Z\) acting on \(M\) misses \(P_Y\), by exactness
of completion and Nakayama's lemma. The intersection of
\(\operatorname{Supp}M\) with the boundary \(Z\setminus W\)
also misses \(P_Y\). Both have closed images in \(U\) by
properness. Delete the two images. The first deletion ensures
that \(M\) is a sheaf on \(Z_U\), the second that it comes from
\(W_U\) with proper support. A condition on the set of points
alone would miss the first requirement.

\paragraph{Flatness.}
At a point above \(Y\), write \(A\to B\) for the local homomorphism
from the base to projective space, \(D\) for the stalk of \(M\) as a finite \(B\)-module and \(I\) also for the ideal in \(A\). All
\(D/I^mD\) are flat over \(A/I^m\) for \(m\ge1\). For any ideal
\(J\subset A\), an element of the kernel of \(J\otimes_A D\to D\)
therefore maps to zero in
\[
      (J/(J\cap I^m))\otimes_A(D/I^mD).
\]
By Artin--Rees, \(J\cap I^m\subset I^{m-c}J\) for some fixed
\(c\) and \(m\ge c\). Hence the element belongs to
\(I^{m-c}(J\otimes_A D)\) for every such \(m\). Krull intersection
gives zero, since \(J\otimes_A D\) is finite over \(B\) and
\(IB\) lies in the maximal ideal of \(B\). The ideal criterion proves
flatness. The nonflat locus is closed
\cite[Theorem~37.15.1]{picard:Stacks}, so its proper image can
again be deleted. This finishes existence. Apply
Corollary~\ref{ib:relative-Hom} on the intersection of the two
base neighbourhoods to the given isomorphism and its inverse.
\end{proof}

\begin{corollary}[Permanence for projective flat morphisms]
\label{ib:relative-permanence}
Suppose \(W\) is closed in \(P\) and flat over \(X\).
Each of \((LG)_n\), \(\mathrm{Lef}\), \(\mathrm{Leff}\)
for \((X,Y)\) implies the same condition for \((W,Y')\).
\end{corollary}
\begin{proof}
For \((LG)_n\) apply Theorem~\ref{ib:relative-range} to a
vector bundle on \(W\). For \(\mathrm{Lef}\) let \(V\)
be any open neighbourhood of \(Y'\) in \(W\) and \(D\) a
bundle on \(V\). With \(U=X\setminus f(W\setminus V)\)
we have \(Y\subset U\) and \(W_U\subset V\), by properness.
Corollary~\ref{ib:relative-Hom} compares sections on \(W_U\)
with formal sections. We still have to pass back to \(V\).

Every point \(w\) of \(V\setminus W_U\) lies over a point \(x\)
whose closure misses \(Y\), since \(X\setminus U\) is closed
and disjoint from \(Y\). By Proposition~\ref{ib:lef-depth}
there is a regular sequence of length two in the maximal ideal
of \(\OO_{X,x}\). It stays regular in \(\OO_{W,w}\) by flatness
and hence on the positive-rank stalks of \(D\). The local
cohomology criterion
\cite[III, Proposition~3.3]{ib:sga2} now gives
\[
          H^i_{V\setminus W_U}(V,D)=0\qquad (i=0,1).
\]
Indeed the local cohomology sheaves vanish in these two degrees,
so the local-to-global sequence gives the displayed vanishing.
Thus \(\Gamma(V,D)\to\Gamma(W_U,D)\) is bijective. This is the
extension step needed in the neighbourhood argument of
\cite[\S100]{ib:lefs-study}. Cofinality alone compares germs.

For \(\mathrm{Leff}\), a formal bundle on \(\mathfrak W\)
is flat over \(\mathfrak X\) and has proper support. Apply
Theorem~\ref{ib:relative-existence}. The resulting coherent
sheaf is locally free along \(Y'\), by faithful flatness of
local completion, or by lifting a frame and checking its kernel
and cokernel after completion. Delete from \(U\) the proper
image of the closed locus of failure of local freeness.
The remaining neighbourhood gives the required bundle.
\end{proof}

\subsection{Projective schemes and their graphs}

Corollary~2 on scan~43 turns from maps of modules to maps of
schemes. The two questions have different answers even for a
hyperplane in projective space. We follow the examples and the
graph argument of \cite[\S\S98--99 and 101]{ib:lefs-study}
and \cite[Correction~3.215 and Proposition~3.216]{ib:tomeIA}.

\begin{example}[Projection away from a point]\label{ib:projection}
Let \(X=\mathbb P^d_k\), \(Y=V(x_d)\) and
\(a=[0:\cdots:0:1]\), for \(d=2\) or \(3\).
On \(X\setminus\{a\}\) projection to \([x_0:\cdots:x_{d-1}]\)
defines a section of \(\mathbb P^{d-1}_X\). We obtain a
formal morphism between the completions of two projective flat
\(X\)-schemes, with source \(\mathfrak X\). It has no extension
over \(X\). Indeed the underlying map to \(\mathbb P^{d-1}_k\)
would restrict to the identity on the hyperplane. Its pullback
of \(\OO(1)\) must be \(\OO_X(1)\), by the Picard groups of
the two spaces. Thus \(d\) linear forms in \(d+1\) variables
would have no common projective zero, contrary to linear
algebra. Here the plane pair satisfies \(\mathrm{Lef}\), and
the threefold pair even satisfies \(\mathrm{Leff}\), by the
closed-point depths in
\cite[XII, Corollaries~2.4 and 3.4]{ib:sga2}.
\end{example}

\begin{proposition}\label{ib:formal-graph}
Assume \(\mathrm{Leff}(X,Y)\). A flat formal scheme with a
closed immersion into \(\widehat{\mathbb P^r_X}\) algebraizes
to a flat closed subscheme of \(\mathbb P^r_U\) on some
neighbourhood of \(Y\). For projective flat \(X\)-schemes
\(P,Q\) with projective embeddings there is a bijection
\[
  \varinjlim_{U\supset Y}\operatorname{Hom}_U(P_U,Q_U)
       \longrightarrow
        \operatorname{Hom}_{\mathfrak X}(\widehat P,\widehat Q).
\]
\end{proposition}
\begin{proof}
Apply Theorem~\ref{ib:relative-existence} on projective space to
the structure sheaf of the given formal closed subscheme, viewed
as a module on the ambient space. By
Corollary~\ref{ib:relative-Hom} the quotient map from the
structure sheaf of projective space algebraizes. Its cokernel
has zero completion. The support misses the fibres over \(Y\),
so after removing its closed image the map is surjective.
The kernel is an ideal. This recovers the ring structure as
well as the module, since the original formal quotient had
precisely the induced ring structure. Exactness of completion
identifies the resulting formal closed subscheme with the
prescribed one.

Given a formal map, take its graph in the completion of
\(P\times_XQ\), a closed formal subscheme since the target is
separated, and flat over \(\mathfrak X\) since the source is
flat. Apply the first assertion using a projective embedding
of the product. As in the support argument above, remove the
image of the support of the ideal of the product acting on
the resulting quotient. This gives
\(\Gamma\subset P_U\times_U Q_U\) scheme-theoretically.

The projection \(\rho:\Gamma\to P_U\) is proper. It is an
isomorphism on completion, in particular on reduction over
\(Y\). Its non-quasi-finite locus is closed and has proper
image in \(U\) disjoint from \(Y\). Remove that image. Now
\(\rho\) is finite \cite[Tag 02OG]{picard:Stacks}. The kernel
and cokernel of \(\OO_{P_U}\to\rho_*\OO_\Gamma\) are coherent
with zero completion, since finite pushforward commutes with
reduction at each order. Delete their closed images of support
on the base. We now have an isomorphism, and the other
projection gives the required map.

Finally two maps on a common neighbourhood have closed
equalizer in \(P_U\). If their completions agree, the ideal
of this equalizer has zero completion. Its support again has
proper image missing \(Y\). Thus the maps agree on a possibly
smaller neighbourhood, as required for injectivity.
\end{proof}

The margin on scan~43 suggests equipping the schemes with
faithful coherent sheaves flat over the base
\cite[N28]{ib:58-reading}. Faithfulness on the scheme means
that the annihilator is zero. It does not specify which maps
of sheaves should accompany a map of schemes. The argument
above uses the more specific datum of a quotient of the
ambient structure sheaf. It makes no claim about an
unspecified category of such pairs.

\subsection{Where the hypotheses enter}

The final remark on scan~44 questions the role of
quasi-projectivity, with a possible exception for the existence
of algebraic schemes in Corollary~2(ii). The suggestion of
dropping properness is cancelled
\cite[scan~44]{ib:58-second}, \cite[N30--N31]{ib:58-reading}.
The examples below distinguish failure of cohomology comparison
from failure of existence
\cite[\S\S102 and 120]{ib:lefs-study}. For the graph see also
\cite[Which formal objects algebraize?, no.~120]{ib:booki} and
\cite[Proposition~7.83]{ib:tomeIA}.

\begin{example}[A sheaf away from the hyperplane]
\label{ib:flat-needed}
Take the plane and line of Example~\ref{ib:projection} and
use \(f=\operatorname{id}_X\). The skyscraper \(k(a)\) at
the point off the line has proper support and restricts to
the zero sheaf on the line. It is even flat over the base
near the line. But the nonzero section \(1\) maps to zero on
completion. This also loses a map from the structure sheaf.
The target lacks flatness over \(X\).
\end{example}

\begin{example}[A formal graph with nonproper support]
\label{ib:nonproper-graph}
Let \(k\) have characteristic zero, \(A=k[[t]]\),
\(X=\operatorname{Spec}A\), \(Y=V(t)\). Here
\(\mathrm{Leff}(X,Y)\) holds. Every neighbourhood is the whole
base and a formal bundle has a frame by lifting a basis through
the reductions. Its matrices have entries in \(A\). On the
affine line over \(A\) completion already adds sections to
the structure sheaf. Write \(A\langle z\rangle\) for the
\(t\)-adic completion of \(A[z]\). It contains
\[
                 h(z)=\sum_{n\ge1}t^n z^{n!},
\]
a polynomial modulo every \(t^m\) but not a polynomial over
\(A\). Thus the degree-zero comparison can fail even for a
flat sheaf if its support is not proper.

On \(W=\mathbb A^2_A\) the formal coherent module
\[
       A\langle z,w\rangle/(w-h(z))\ \simeq\ A\langle z\rangle
\]
is flat over \(A\), being torsion-free over a discrete
valuation ring. The isomorphism follows by changing the variable
\(w\) by \(h(z)\) at each order. Its support reduces to an
affine line. It has no coherent algebraization even if the
algebraization is allowed to be an arbitrary module.

Indeed, set \(K=k((t))\). The series \(h\) is transcendental
over \(K(z)\). Otherwise characteristic zero lets one extend
\(d/dz\) to \(K(z,h)\) by differentiating the minimal
polynomial. All derivatives of \(h\) belong to a finite-
dimensional \(K(z)\)-space. Clearing denominators in a
dependence gives a nonzero operator
\[
                \sum_{j,b} a_{jb}z^b(d/dz)^j
\]
annihilating \(h=\sum c_i z^i\), with coefficients in \(K\).
For \(N\) large, the coefficient of \(z^N\) gives
\[
 \sum_{q=u}^{v}P_q(N)c_{N+q}=0,\qquad
 P_q(N)=\sum_{j-b=q}a_{jb}
                  \prod_{i=0}^{j-1}(N+q-i).
\]
For a fixed shift the nonzero summands have distinct degrees
in \(N\). Thus the largest occurring shift \(v\) has
\(P_v\ne0\). Beyond its finitely many integer roots a block
of \(v-u\) consecutive zeros forces every subsequent term to
vanish. If \(v=u\) the recurrence itself forces eventual
vanishing. The factorial gaps and the nonzero coefficients
\(t^n\) contradict both possibilities.

Finally suppose a finite \(A[z,w]\)-module \(M\) algebraized
the graph module. Its annihilator commutes with this flat
completion. Indeed take the kernel of the scalar action
\(A[z,w]\to\operatorname{Hom}(M,M)\), using finite presentation
to commute Hom with flat base change. Hence a nonzero
annihilator after completion requires a nonzero polynomial
in the original annihilator. Substitution of \(h(z)\) for
\(w\) makes that polynomial vanish, a contradiction.
\end{example}

These tests concern the indicated clauses of the coherent
theorem. In the proof of cohomology comparison it is the global
resolution on \(X\) that uses ampleness. For existence, a
projective embedding also supplies a uniform presentation by
twists. The question on scan~44 about removing these assumptions
extends beyond the conclusions proved here.

\section{Maps on a punctured spectrum}
\label{ib:punctured}

A line bundle on a punctured spectrum may have a trivialization
on every infinitesimal neighbourhood of a divisor, with the
trivializations compatible. When does this give a trivialization
on the punctured spectrum itself? The last assertion of
\cite[scan~46, numbered~45]{ib:montpellier58} concerns maps
between two coherent sheaves. Grothendieck puts a depth condition
on both of them at the closed points outside the divisor. He
then passes to the sheaf of homomorphisms. This step already
suggests how to dispense with the condition on the source.

Throughout this section \(A\) is a noetherian local ring with
maximal ideal \(\mathfrak m\), a quotient of a regular noetherian
ring. Take \(t\in\mathfrak m\) and assume \(A\) separated and
complete for the \(t\)-adic topology. Write
\[
 X=\operatorname{Spec}A,\quad Y=V(t),\quad
 P=X\setminus\{\mathfrak m\},\quad D=Y\cap P.
\]
Thus \(P,D\) are the \(X',Y'\) of the note. A hat denotes
completion along \(t=0\). We take the depth of a zero stalk to
be infinite. For \(\mathfrak p\in P\) distinguish the dimensions
\[
 d(\mathfrak p)=\dim A/\mathfrak p,\qquad
 \dim\overline{\{\mathfrak p\}}^{\,P}=d(\mathfrak p)-1.
\]
Indeed a chain in the second space can be prolonged by the
closed point of the first, and a chain of maximal length in
the first ends there.

\begin{theorem}[Comparison of maps]\label{ib:local-Hom}
Let \(F,G\) be coherent on \(P\). Suppose
\begin{equation}\label{ib:off-divisor}
 \operatorname{depth}G_{\mathfrak q}\geq2
 \quad\text{if }d(\mathfrak q)=1\text{ and }t\notin\mathfrak q.
\end{equation}
Then the natural map
\[
 \operatorname{Hom}_{P}(F,G)
 \longrightarrow
 \operatorname{Hom}_{\widehat P}(\widehat F,\widehat G)
\]
is bijective. In particular, if \(\mathcal O_P\) satisfies
\eqref{ib:off-divisor}, then
\(\operatorname{Pic}(P)\to\operatorname{Pic}(\widehat P)\)
is injective.
\end{theorem}

For the formulation with only \(G\) see
\cite[p.~74, comparaison des Hom hors de \(Y\)]{ib:enonces}.
The reduction there to \cite[Tag~0EJ7]{picard:Stacks} leaves
inequalities in completed local rings to be verified. We give
that verification below. First we give the proof from
Mich\`ele Raynaud's comparison theorem
\cite[I.1.1 and I.1.3, pp.~31--32]{ib:MR74}, following
\cite[N34, N79 and accompanying argument on local comparison]{ib:58-reading}.
A second proof explains the question mark on scan~48.

\begin{proof}
A finite presentation of \(F\) gives locally
\[
 0\longrightarrow H=\mathcal Hom(F,G)
 \longrightarrow G^a\longrightarrow L\longrightarrow0,
 \qquad L\subset G^b .
\]
Where \(G\) has depth at least two, a first regular element on
\(G\) acts injectively on \(L\). The depth lemma gives depth at
least two for \(H\). Exactness of noetherian completion on finite
modules gives \(\widehat H=\mathcal Hom(\widehat F,\widehat G)\)
by the same presentation \cite[Tag~00MB]{picard:Stacks}.
It suffices to compare sections of a coherent sheaf satisfying
\eqref{ib:off-divisor}.

For any such sheaf \(E\), we have
\begin{equation}\label{ib:off-depth}
 \operatorname{depth} E_{\mathfrak p}+d(\mathfrak p)\geq3
 \qquad (t\notin\mathfrak p).
\end{equation}
Only \(d(\mathfrak p)=2\) needs proof. In the two-dimensional
local domain \(B=A/\mathfrak p\), choose an element of the
maximal ideal outside the finitely many minimal primes over
\(tB\). These are all the height-one primes containing \(t\).
A minimal prime over the chosen element has height one and
avoids \(t\), by the principal ideal theorem. Its inverse
image \(\mathfrak q\) in \(A\) has \(d(\mathfrak q)=1\).
The depth inequality for localization
\cite[Tag~0FCC]{picard:Stacks} gives
\[
 2\leq\operatorname{depth} E_{\mathfrak q}
 \leq\operatorname{depth} E_{\mathfrak p}
        +\dim (A/\mathfrak p)_{\mathfrak q}
 =\operatorname{depth} E_{\mathfrak p}+1.
\]
The same prime avoidance in dimension at least two gives
a strict specialization still off \(V(t)\). Consequently the
points closed in \(P\setminus D\) are just the points closed
in \(P\) lying outside \(D\).

Here \(P\setminus D=\operatorname{Spec}A[1/t]\) is affine.
Raynaud's local comparison with \(n=2\) requires depth at
least \(2-\dim\overline{\{\mathfrak p\}}^{\,P}\) when this
closure meets \(D\), and depth at least two when it misses
\(D\). The first bound is \eqref{ib:off-depth}. In the
second case \(t\) cuts out just the closed point on
\(\operatorname{Spec}(A/\mathfrak p)\). The principal ideal
theorem gives \(d(\mathfrak p)=1\), so
\eqref{ib:off-divisor} applies. Raynaud's isomorphisms give
\[
 \Gamma(P,E)\ \xrightarrow{\ \sim\ }\
 \varprojlim_r\Gamma(P,E/t^rE)\
 \xleftarrow{\ \sim\ }\
 \Gamma(\widehat P,\widehat E).
\]
Apply this to \(H\). For line bundles the hypothesis on the
structure sheaf passes to either target. Lift the isomorphism
and its inverse. Uniqueness applied to the two composites proves
the assertion on Picard groups.
\end{proof}

\subsection{The modification at finitely many points}
\label{ib:punct-modification}

On scan~50 the closure of an associated point is expressly
taken in \(X'\). Its dimension matters because a component
of dimension one can obstruct coherence of the direct image
on scan~52. Here is the precise calculation. It also supplies
the open neighbourhood needed there. The condition that a
stalk have depth at least two need not itself describe an
open set. Even on a regular integral scheme the generic stalk
of the structure sheaf has depth zero.

\begin{lemma}\label{ib:punct-bad}
Let \(E\) be coherent on \(P\), and let \(W\) be either \(P\)
or \(P\setminus D\). Suppose that no associated point
\(\mathfrak p\) of \(E\) in \(W\) has \(d(\mathfrak p)=2\).
Then only finitely many points \(\mathfrak q\in W\) with
\(d(\mathfrak q)=1\) have \(\operatorname{depth} E_{\mathfrak q}<2\).
For this finite set \(B\), put \(i:P\setminus B\hookrightarrow P\).
Then \(i_*(E|_{P\setminus B})\) is coherent, has depth at least
two on \(B\), and the natural map to it from \(E\) has kernel
and cokernel supported on \(B\).
\end{lemma}

\begin{proof}
Write \(A\) as a quotient of a regular local ring \(R\) of
dimension \(e\), localizing the given presentation over
\(\mathfrak m\). Extend \(E\) to a finite module \(M\) on \(X\).
Indeed the pushforward from \(P\) is quasi-coherent and a
finite submodule suffices to generate its restriction on a
finite affine cover. For \(\mathfrak p\in P\) let \(p\) denote
the inverse image in \(R\). Where \(M_p\ne0\), the
Auslander--Buchsbaum formula gives
\[
 \operatorname{pd}_{R_p}M_p
 = e-d(\mathfrak p)-\operatorname{depth}E_{\mathfrak p}.
\]
Here regular local rings are catenary, their localizations
are regular, and depth is unchanged on passing to the quotient
acting on a module
\cite[\S\S10.110--111 and 47.21]{picard:Stacks}.

For \(e<2\) the assertion about finiteness is immediate.
Otherwise consider on \(W\) the union of the supports of
\(\operatorname{Ext}^{e-2}_R(M,R)\) and
\(\operatorname{Ext}^{e-1}_R(M,R)\). This is closed in \(W\).
It consists precisely of the nonzero stalks of projective
dimension at least \(e-2\). Indeed \(p\) has height at most
\(e-1\), and the last Ext in a minimal free resolution is
nonzero by reduction modulo the maximal ideal. In dimension
\(d(\mathfrak p)=2\) membership would force depth zero,
excluded by hypothesis. In higher dimension membership is
impossible. At \(d(\mathfrak p)=1\) this is exactly the
specified bad set. A closed subset of a noetherian space all
of whose points are closed is finite.

For coherence use \cite[VIII.2.1--3]{ib:sga2} in degree one.
It suffices that every point of \(P\setminus B\) specializing
in codimension one to a point of \(B\) have depth at least
one. Such a point lies in \(W\) and has \(d=2\) by catenarity.
Our exclusion of associated points gives the bound. More
explicitly, the support sequence is
\[
 0\longrightarrow\mathcal H^0_B(E)\longrightarrow E
 \longrightarrow i_*(E|_{P\setminus B})
 \longrightarrow\mathcal H^1_B(E)\longrightarrow0 .
\]
The last sheaf is coherent by the cited finiteness theorem.
Apply the sequence again to the direct image. The middle map
is now an isomorphism, so both support sheaves vanish, giving
the asserted depth.
\end{proof}

This proves in particular the last step on scans~50 and~52
when a coherent model has depth at least two at the closed
points of an open neighbourhood \(U\) of \(D\), as used there
\cite[N36--N38]{ib:58-reading}. Indeed \(P\setminus U\) is
finite by the principal ideal theorem. If an associated point
in \(P\setminus D\) had \(d=2\), the prime avoidance argument
above could avoid these finitely many closed points as well.
At the resulting closed point of \(U\), localization would
bound the depth by one. For an associated point on \(D\) with
\(d=2\), take any height-one prime in its local closure. This
again gives a closed point of \(U\) with depth at most one.
The proof of coherence thus applies to the whole complement
of \(U\). At every omitted point the direct image has depth
at least two.

\subsection{The question mark in the diagram of sections}
\label{ib:punct-regular}

On scan~48 the quotient by \(t\)-power torsion is denoted by
\(C'\) and appears as \(G'\) in the diagram. The comparison
of its sections carries a question mark
\cite[scan~48]{ib:montpellier58},
\cite[scan~48]{ib:58-second}, \cite[N35]{ib:58-reading}.
The regular case of \cite[IX.1.4--5]{ib:sga2} requires depth
two at \emph{all} closed points of \(P\), including those
on \(D\). The following argument supplies the passage to that
case. Compare the reduction in \cite[\S104]{ib:lefs-study}.

\begin{proof}[Second proof of Theorem~\ref{ib:local-Hom}]
As in the first proof it suffices to compare sections of \(E\).
Let \(K=\ker(t^r:E\to E)\) for \(r\) large enough for these
kernels to stabilize, and \(C=E/K\). The sheaf \(K\) lives on
a finite thickening of \(D\), so its ordinary and formal
cohomologies agree in every degree. The two exact rows
beginning with
\[
 0\longrightarrow\Gamma K\longrightarrow\Gamma E
 \longrightarrow\Gamma C\longrightarrow H^1(P,K)
\]
therefore reduce the question to \(C\), on which \(t\) acts
injectively. Outside \(D\) the sheaf \(C\) still satisfies
\eqref{ib:off-divisor}. It has no associated point with
\(d=2\) there by \eqref{ib:off-depth}, and none on \(D\)
by regularity of \(t\).

Use Lemma~\ref{ib:punct-bad} with \(W=P\). Now \(B\subset D\).
The resulting sheaf \(C_1=i_*(C|_{P\setminus B})\) still has
injective multiplication by \(t\), and depth at least two at
every closed point of \(P\). The kernel of \(C\to C_1\) is
zero since it would be killed by a power of \(t\). The
cokernel \(Q\) is killed by such a power. It is enough to
compare sections of \(C_1\), since the comparison for \(C\)
is then the comparison of the kernels of the maps to
\(\Gamma Q\).

For clarity, the last step of SGA~2 works as follows.
By \cite[VIII.2.3, applied on \(X\) at \(\mathfrak m\)]{ib:sga2},
the modules \(L^j=H^j(P,C_1)\) are finite over \(A\) for
\(j=0,1\). The sequence for multiplication by \(t^r\) gives
\[
 0\longrightarrow L^0/t^rL^0\longrightarrow
 \Gamma(P,C_1/t^rC_1)\longrightarrow L^1[t^r]
 \longrightarrow0 .
\]
On the last term the transition from \(r+1\) to \(r\) is
multiplication by \(t\). The torsion kernels stabilize in
the finite module \(L^1\), so a fixed number of transitions
kills their images. Passing to the limit gives \(L^0\) since
this finite module is \(t\)-adically complete. This proves
the required isomorphism.
\end{proof}

The order of the two operations is useful here. The first
sequence sketched on scan~48 allows a kernel of dimension
at most zero and a cokernel of dimension at most one, supported
on \(D\). The next depth expression lacks a numerical bound.
If the desired bound is two at every closed point, a component
associated to the original \(E\) of dimension one in \(P\)
and contained in \(D\) is an obstruction. Removing a
zero-dimensional kernel would preserve its associated point,
which would then be associated to the middle extension.
Localization bounds the depth there at any closed
specialization by one. For example take
\(A=k[[t,u,v]]\) and \(E=\mathcal O_D\). The comparison of
sections is immediate and the proposed depth improvement
with such a kernel is impossible. Taking out \(K\) first
allows the argument to work for this \(E\) too.

\paragraph{Rank-one modules on the intervening sheets.}
The typescript numbered 338 in cote~58 (scans~49 and~47,
in that order) gives the affine counterpart to the question
about trivializations. For a domain \(B\) with fraction field
\(K\), choose a basis at the generic point of an invertible
module. Its image in \(K\) is a fractional ideal \(J\).
The dual consists of the multipliers \(a\in K\) for which
\(aJ\subset B\). The evaluation map gives a finite expression
\(1=\sum_i a_i x_i\) with \(x_i\in J\) and \(a_i\) in the
dual. Conversely such an expression splits the surjection
\(B^r\to J\) given by the \(x_i\), via
\(x\mapsto(a_i x)_i\). Changing the generic basis multiplies
\(J\) by a nonzero scalar. Products of invertible ideals
compute tensor products, as one sees on local generators.
Even if the rank-one projective occurs initially
as a summand of an infinite free module, every nonzero
coordinate on this summand is nonzero on any fixed nonzero
element, as is seen over \(K\). That element has finite
support. Only finitely many coordinates occur, so the summand
is finite. The uncertain mark at the domain hypothesis on
scan~49 gives no reason for attributing an objection to the
writer \cite[N52]{ib:58-reading}.
This describes \(\operatorname{Pic}(\operatorname{Spec}B)\)
as invertible fractional ideals modulo principal ideals. On
\(P\) a global choice of generator still has to be justified.
Theorem~\ref{ib:local-Hom} gives such a justification from
compatible generators along the thickenings. The determinant
calculation on scans~53 and~51 belongs to a different
typescript, numbered 371 \cite[scans~47, 49, 51 and 53]{ib:58-second}.

\subsection{The quotient category and the formal image}
\label{ib:local-image}

Let \(\Phi\) be the family of closed subsets of \(P\) disjoint
from \(D\). By the principal ideal theorem applied at their
generic points, these are exactly the finite sets of closed
points of \(P\) outside \(D\). Let \(\mathcal C_\Phi\) be the
Serre subcategory of coherent sheaves supported on such sets.
Completion induces an exact, faithful, conservative functor
\begin{equation}\label{ib:serre-completion}
 \rho:\operatorname{Coh}(P)/\mathcal C_\Phi
 \longrightarrow\operatorname{Coh}(\widehat P).
\end{equation}
Indeed, exactness follows from Artin--Rees and the kernel
before taking the quotient is \(\mathcal C_\Phi\) by Nakayama
at the points of \(D\). In the quotient an exact functor
with zero kernel detects the image of each morphism and the
vanishing of its kernel and cokernel
\cite[\S103]{ib:lefs-study}, \cite[punctured spectrum]{ib:booki}.

A morphism in the quotient can be computed on a sufficiently
small neighbourhood of \(D\). More precisely its Hom group is
the direct limit of the Hom groups on these neighbourhoods.
Indeed the source subobject and target quotient used in a
Serre quotient become the given objects after shrinking.
Conversely the graph of a map on an open neighbourhood extends
to a coherent subsheaf of the direct sum on \(P\), by taking
the kernel of the map to the open pushforward of the quotient
by the graph. The projection to the source has kernel and
cokernel in \(\mathcal C_\Phi\). Two such maps coincide in the
quotient if they agree after shrinking, since their difference
has image supported in the complement.

\begin{example}[Failure of fullness]\label{ib:pole-series}
Take \(A=k[[t,y,z]]\), \(E=\mathcal O_{V(y)\cap P}\),
\(B=k[[t,z]]\), as in \cite[N39]{ib:58-reading}.
On the support of \(E\) the punctured divisor consists of
the single point \((t)\) of \(\operatorname{Spec}B\). The
endomorphism map of \eqref{ib:serre-completion} becomes
\[
 B_{(t)}\longrightarrow
 \varprojlim_r B_{(t)}/t^r B_{(t)}=k((z))[[t]].
\]
Indeed the neighbourhoods induce all neighbourhoods of that
point in the support, and at finite level inverting \(z\)
already gives \(k((z))[t]/(t^r)\). For \(a/b\) in the source,
write \(a=\sum a_nt^n\), \(b=\sum b_nt^n\) and
\(h=\operatorname{ord}_z b_0\). Its coefficients \(c_n\) satisfy
\[
 b_0c_n=a_n-\sum_{j=1}^n b_jc_{n-j}.
\]
Induction gives \(\operatorname{ord}_z c_n\geq-(n+1)h\).
Thus the series \(\sum_{n\geq0}z^{-n^2}t^n\) supplies a formal
endomorphism outside the image. At the point \((y,z)\) the
depth of \(E\) is one.
\end{example}

The revisions in the two margins on scan~46 leave several
possible readings of the dimension of an associated cycle
\cite[N32--N33]{ib:58-reading},
\cite[scan~46]{ib:58-second}. Scan~50 explains condition
\(c')\), extension to a coherent sheaf on \(\widehat X\).
It refers also to \(a),b)\), a third corollary and a set
\(T_1\) without giving their full statements
\cite[N37]{ib:58-reading}. We can describe exactly the classes
admitting a representative as in Theorem~\ref{ib:local-Hom}.
This answers a precise version of the question without
identifying the missing conditions.

\begin{theorem}\label{ib:local-equivalence}
The following full subcategories correspond by completion.
\begin{enumerate}
\item In the quotient in \eqref{ib:serre-completion}, take
the classes with no associated point outside \(D\) whose
closure in \(P\) has dimension one.
\item On \(\widehat P\), take the coherent sheaves extending
to a coherent sheaf on \(\widehat X\) and satisfying the
following condition. For \(y\in D\) write
\(B_y=\varprojlim_r\mathcal O_{X,y}/(t^r)\) and let \(N_y\)
be the inverse limit of the stalks of the reductions of the
formal sheaf. For each prime \(p\) of \(B_y\) avoiding \(t\),
require
\begin{equation}\label{ib:strict-depth}
 \operatorname{depth}_{(B_y)_p}(N_y)_p
     +\dim B_y/p+d(y)\ \geq\ 3 .
\end{equation}
\end{enumerate}
Every class in the first category has a representative
satisfying \eqref{ib:off-divisor}, unique up to unique
isomorphism over the given class.
\end{theorem}

This is the principal-ideal case of the comparison and
modification in \cite[Tags 0EJ7 and 0EJ8]{picard:Stacks}, with the
depth tests translated into the dimensions used on the two
sheets. In particular there is no condition on associated
points inside \(D\) for this equivalence.

\begin{proof}
Associated points with \(d=2\) cannot be lost by deleting
a finite set of closed points, so the first condition is
well defined. Apply Lemma~\ref{ib:punct-bad} with
\(W=P\setminus D\). The representative obtained belongs
to the given class and satisfies \eqref{ib:off-divisor}.
Conversely \eqref{ib:off-depth} excludes every associated
point in question. When the target satisfies
\eqref{ib:off-divisor}, so does the sheaf of homomorphisms.
Its sections extend uniquely across every member of \(\Phi\)
by vanishing of the first two local cohomology sheaves.
Consequently Hom in the quotient is ordinary Hom into this
representative. This proves uniqueness and, by
Theorem~\ref{ib:local-Hom}, full faithfulness.

Extension to \(\widehat X\) alone is equivalent to being
the completion of some coherent \(E\) on \(P\). In one
direction extend to \(X\) before completing. In the other,
a coherent module on the affine formal scheme
\(\operatorname{Spf} A\) is given by a finite \(A\)-module,
by completeness. Restrict its associated sheaf to \(P\).

We compare the two remaining conditions on such an \(E\).
For \(p\subset B_y\) as in the statement let
\(\mathfrak q\subset y\) be its contraction to \(A\).
Here \(N_y=E_y\otimes_{A_y}B_y\). For a nonzero stalk,
\begin{equation}\label{ib:depth-balance}
 \operatorname{depth}(N_y)_p+\dim B_y/p+d(y)
 =\operatorname{depth}E_{\mathfrak q}+d(\mathfrak q).
\end{equation}
This is the depth formula of \cite[Tag~0EHW]{picard:Stacks},
also used in its Proposition~52.28.7 for projective schemes.
For a direct proof use the regular local presentation \(R\to A\)
of the lemma. Localize \(R\) at the inverse image of \(y\),
obtaining \(R'\) of dimension \(e-d(y)\). Complete \(R'\)
at a lift of \(t\), obtaining \(R''\). This is again regular
local of the same dimension. Indeed the ideal of completion
is in the maximal ideal and the maximal-adic completions of
\(R'\) and \(R''\) coincide, since modulo each power of the
maximal ideal the lifted element is nilpotent. Moreover
\(B_y\) is the corresponding quotient of \(R''\).
For the prime \(p'\) over \(p\) in \(R''\), the map from
the localization of \(R\) at the inverse image of
\(\mathfrak q\) to \(R''_{p'}\) is flat and local.
A minimal finite free resolution remains minimal and exact.
Its length is therefore the same on both sides. By
Auslander--Buchsbaum it equals both
\[
 e-d(\mathfrak q)-\operatorname{depth}E_{\mathfrak q}
 \quad\text{and}\quad
 e-d(y)-\dim B_y/p-\operatorname{depth}(N_y)_p .
\]
This proves \eqref{ib:depth-balance}. A zero stalk gives no
restriction on either side.

A representative satisfying \eqref{ib:off-divisor} thus
gives \eqref{ib:strict-depth} by \eqref{ib:off-depth}.
Conversely, if a chosen algebraization had an associated
point \(\mathfrak q\) off \(D\) with \(d(\mathfrak q)=2\),
take a minimal prime \(y\) over \(\mathfrak q+(t)\).
It belongs to \(D\) and \(d(y)=1\). Faithful flatness
gives a prime \(p\) of \(B_y\) over
\(\mathfrak q A_y\). The right side of
\eqref{ib:depth-balance} is two, contradicting
\eqref{ib:strict-depth}. The modification already proved now
supplies the desired representative.
\end{proof}

\paragraph{The completed local rings in the comparison.}
In the notation of \cite[Tags 0EHC, 0EIW and 0EJ3]{picard:Stacks},
take \(I=(t)\), \(Z=\{\mathfrak m\}\).
The distance \(\delta_Z^Y(y)\) is \(d(y)\) by the catenary
local case of Lemma~52.18.1. The strict \((1,2)\)-inequalities
ask for the depth plus \(d(y)\) to exceed one or for the
left side of \eqref{ib:strict-depth} to exceed two.
Since \(\dim B_y/p\geq1\), these reduce to
\eqref{ib:strict-depth}. This proves the remaining inequalities
in the reduction on p.~74 of \cite{ib:enonces}. The principal
ideal has cohomological dimension at most one by the
one-element \v{C}ech complex. The regular presentation supplies
a dualizing complex \(\operatorname{RHom}_R(A,R)\)
\cite[\S\S47.15 and 47.21]{picard:Stacks}. The argument
applies to the stated mathematical comparison independently
of its formalization.

If a \(t\)-regular representative is required as on scan~50,
one needs \(t\) injective on the formal module as well.
Under this condition the representative of
Theorem~\ref{ib:local-equivalence} is already \(t\)-regular.
The kernel of \(t\) is supported on \(D\) and agrees with
its completion there. Such a representative has no associated
point on \(D\). Depth two at the closed points of \(D\) is
a further requirement. For example, on
\(\operatorname{Spec}k[[t,u,v]]\setminus\{(t,u,v)\}\)
the ideal sheaf of \(V(t,u)\) is \(t\)-regular and free
off \(D\). At \((t,u)\) it is the maximal ideal of a
regular local ring of dimension two, of depth one by the
sequence with residue-field quotient. Uniqueness prevents
raising this depth while keeping both its completion and
\eqref{ib:off-divisor}.

\section{Comparison and generation along a hyperplane}
\label{ib:formal-generation}

The cover of the notes on scan~28 names pairs \((X,Y)\).
The introduction on scans~30 and~31 puts two different
uses of completion side by side
\cite[scans~28, 30--32]{ib:montpellier58},
\cite[N09--N11]{ib:58-reading}. If \(f:X\to S\) is proper
over a locally noetherian base, \(I\) defines a closed
subscheme of \(S\) and \(F\) is coherent, formal functions
gives
\[
 (R^if_*F)^\wedge
   \simeq R^i\widehat f_*\widehat F
   \simeq \varprojlim_m R^if_*(F/I^{m+1}F).
\]
Here the completion upstairs is along the inverse image.
If \(S=\operatorname{Spec}A\) and \(A\) is noetherian and
\(I\)-adically complete, one has in addition an equivalence
on coherent sheaves
\cite[III.4.1.5--6 and 5.1.4--6]{ib:ega31},
\cite[\S\S55--56]{ib:lefs-study}, \cite[formal functions]{ib:booki}.
The primes on the spaces change roles on scan~30. In the
equivalence the algebraic objects are on the proper scheme,
before taking its closed fibre. For a hyperplane section of
a projective scheme over a field the ideal is on \(X\) itself.
The preceding formula over the base does not apply to that
ideal. The question becomes which degrees one can recover and
which formal sheaves algebraize.

\paragraph{Grauert's comparison.}
In May 1959 Grothendieck already connected a result of Grauert
on the completion of a nonsingular projective scheme along
a hyperplane section with the Lefschetz theorem for the
fundamental group \cite[\S8, p.~220, final Remark~2]{ib:fga182}.
The other ingredient he names is Lemma~6 on p.~216, lifting
covers across a nilpotent thickening. Compare
Proposition~\ref{ib:formal-etale}. The subsequent account
\cite[p.~299]{ib:fga182err} directs the reader to the 1962
seminar. In \cite[XII, \S2 and the remark following
Corollary~3.5]{ib:sga2} Grothendieck names the comparison
theorem after Grauert and explains how Grauert's proof in
the normal case led to the seminar. This identifies a
published account of the connection. The reference spaces
beside Grauert, Serre and the mention of 1958 on scan~31
are empty. Neither the missing references nor a date of
composition follow from these parallels
\cite[\S127]{ib:lefs-study}, \cite[scan~31]{ib:58-second}.

\subsection{Which cohomology groups stabilize?}

Let \(X\) be projective over a field, \(L\) ample,
\(t\in\Gamma(X,L)\), \(Y=V(t)\). Write \(F(a)=F\otimes L^a\)
and \(Y_m=V(t^{m+1})\) as in
Proposition~\ref{ib:formal-pic}.

\begin{proposition}\label{ib:projective-depth}
Let \(F\) be coherent, \(t\) regular on \(F\), and
\(\operatorname{depth}F_x\geq d\) at the closed points of
\(X\), with \(d\geq1\). Then
\[
 H^i(X,F)\longrightarrow H^i(Y_m,F|_{Y_m})
\]
is an isomorphism for \(i\leq d-2\) and injective for
\(i=d-1\), once \(m\) is sufficiently large. The same
conclusions hold for the map to \(H^i(\widehat X,\widehat F)\).
\end{proposition}

\begin{proof}
The negative-twist criterion of
\cite[XII.1.4]{ib:sga2} gives \(H^j(X,F(-a))=0\) for \(j<d\)
and \(a\) large. To see the precise role of the closed
points, choose \(h\) such that \(L^h\) gives an embedding
in \(\mathbf P^r\). For each \(0\leq b<h\), push
\(F(-b)\) forward to \(E\) on this projective space.
At a closed point of its support, depth is unchanged,
so \(E\) has projective dimension at most \(r-d\) there.
For \(j<d\) the coherent sheaf
\(\mathcal{E}\!xt^{r-j}(E,\omega_{\mathbf P^r})\) therefore
vanishes, since its support would otherwise contain a
closed point. For \(a=hm+b\), Serre duality and the
local-to-global Ext sequence give, for \(m\) large,
\[
 H^j(X,F(-a))^\vee
   \simeq \operatorname{Ext}^{r-j}(E,\omega_{\mathbf P^r}(m))
   \simeq H^0(\mathbf P^r,
     \mathcal{E}\!xt^{r-j}(E,\omega_{\mathbf P^r})(m)).
\]
The last step uses Serre vanishing for the finitely many
Ext sheaves. This also proves the converse criterion. For
large \(m\) the twists of each Ext sheaf are generated,
so vanishing in the indicated degrees forces the Ext
sheaves to vanish. At a closed point a minimal free
resolution detects its length by its last nonzero Ext,
giving depth at least \(d\).

Now apply cohomology to
\[
 0\longrightarrow F(-m-1)\xrightarrow{t^{m+1}}
 F\longrightarrow F|_{Y_m}\longrightarrow0.
\]
At the endpoint one needs just the vanishing in degree
\(d-1\). The cohomology groups at every finite level are
finite dimensional. Thus the images at each fixed level
stabilize. The inverse-limit sequence for cohomology
identifies \(H^i(\widehat X,\widehat F)\) with the inverse
limit of these groups, since the derived limit in degree
\(i-1\) vanishes. Equivalently, on a finite affine cover
of \(X\) the \v{C}ech complexes of the thickenings have
surjective transition maps on terms. The difference of
identity and shift on their product gives the inverse-limit
sequence, and its kernel complex computes formal cohomology.
\end{proof}

This is the depth-minus-two range on scan~31, with a choice
of depth convention as in \cite[XII.2.1--4]{ib:sga2},
\cite[\S\S57 and 132]{ib:lefs-study}. A less restrictive
comparison of the inverse limits can be made with depth
hypotheses only off \(Y\)
\cite[I.1.1--4]{ib:MR74}, \cite[Proposition~52.28.1]{picard:Stacks}.
For example in degree zero it suffices to have depth two
at closed points outside \(Y\). Indeed for any nonclosed
\(x\) there with one-dimensional closure, choose a closed
specialization still outside \(Y\), and use the localization
inequality to obtain depth at least one at \(x\).
These are the only nonvacuous bounds in
\cite[Lemma~52.28.2]{picard:Stacks}, which gives comparison
on every open neighbourhood. The proposition above gives
the additional stabilization at the individual levels.

\subsection{Lifting generators uniformly in the twist}
\label{ib:uniform-generation}

The second assertion on scan~31 starts with a bundle given
only on the completion. Its twist and the possible exception
of a finite set have left different readings
\cite[scan~31]{ib:58-second}. The heading on scan~54 leads to
two impressions of the end of a theorem on scans~57 and~61
\cite[N51]{ib:58-reading}. In both the typing ends just after
the beginning of Corollary~3.2. The comparison sign before
the depth bound is missing. On scan~57 the handwritten sum
has terms \(F_0(q-p)\), with \(q\) the twist and \(p\) the
filtration index. On scan~61 higher direct images occur in
the sum. We explain why the difference \(q-p\) permits a
single infinitesimal neighbourhood to control generation
for \emph{all} large twists.

\begin{theorem}[Generation on the completion]\label{ib:lift-generators}
Let \(X\) now be projective over a noetherian affine scheme
\(S=\operatorname{Spec}A\), \(L\) relatively ample,
\(Y=V(t)\) for \(t\in\Gamma(X,L)\).
Let \(\mathfrak F\) be coherent on \(\widehat X\), with
\(t\) regular on \(\mathfrak F\). Write \(F_m\) for its
reduction on \(Y_m\). Assume \(F_0\) flat over \(S\) and of
depth at least two at every closed point of every fibre
of \(Y\to S\), depth being taken on that fibre. Then
\(\Gamma(\widehat X,\mathfrak F(q))\) is finite over \(A\)
for every \(q\) and generates \(\mathfrak F(q)\) for all
large \(q\).
\end{theorem}

\begin{proof}
We use the graded argument of
\cite[XII.3.2--3]{ib:sga2} in terms of the individual
obstructions to lifting. By \cite[XII.1.5]{ib:sga2},
\[
 H^i(Y,F_0(l))=0\quad(i=0,1,\ l\ll0).
\]
Here one can pass to a very ample power by taking the finitely
many residue classes of \(l\) as above. In the relative
argument of XII.1.5 one obtains uniformity by stratifying
the base so that the Ext sheaves in projective space are
flat and commute with passage to the fibres. There are finitely
many strata by noetherian induction. Serre vanishing on them
gives the uniform bound in the duality calculation. Flatness
of \(F_0\) allows the resulting fibre vanishings in degrees
zero and one to be used on the base, by cohomology and base
change. In the other direction \(H^1(Y,F_0(l))=0\) for
\(l\gg0\) by Serre vanishing.

For \(p\geq1\) the exact sequence
\begin{equation}\label{ib:graded-layer}
 0\longrightarrow F_0(q-p)\xrightarrow{t^p}F_p(q)
       \longrightarrow F_{p-1}(q)\longrightarrow0
\end{equation}
shows for fixed \(q\) that the modules of sections stabilize
as \(p\) tends to infinity. Each is finite over \(A\). Their
limit gives the first assertion. This argument alone gives
a bound depending on \(q\), whereas for generation we must
choose the level before choosing the twist.

Fix \(l\) and take \(q=l+p\). Let \(B_p(l)\) be the image
of the connecting map of \eqref{ib:graded-layer} in
\(H^1(Y,F_0(l))\). Multiplication by \(t\) gives a map of
this sequence to the next one with \((p,q)\) replaced by
\((p+1,q+1)\). It is the identity on the left term under
the indicated identifications. Thus
\[
 B_1(l)\subseteq B_2(l)\subseteq\cdots
           \subseteq H^1(Y,F_0(l)).
\]
This chain stabilizes by noetherianity. Only finitely many
\(l\) have a nonzero last module, so there is a single
\(r\geq1\) such that \(B_p(l)=B_r(l)\) for every \(l\)
and every \(p\geq r\).

Take a section \(v\) of \(F_{p-1}(q)\) with \(p>r\).
Its obstruction is the obstruction of some section \(w\)
of \(F_{r-1}(q-p+r)\). Subtract \(t^{p-r}w\) from \(v\).
The result lifts to \(F_p(q)\), and on \(Y_{p-r-1}\) it
still equals \(v\). Start with any section of \(F_r(q)\)
and apply this operation successively. On every fixed
level the choices cease to change after finitely many steps.
Their stable values give a formal section with the prescribed
restriction to \(Y\). In particular
\[
 \operatorname{im}\bigl(\Gamma(\widehat X,\mathfrak F(q))
                        \to\Gamma(Y,F_0(q))\bigr)
 =
 \operatorname{im}\bigl(\Gamma(Y_r,F_r(q))
                        \to\Gamma(Y,F_0(q))\bigr).
\]
For \(q\) large, \(F_r(q)\) is generated by finitely many
sections. Lift their restrictions as just shown, then apply
Nakayama along \(Y\).
\end{proof}

In the relative form of \cite[XII.3.1]{ib:sga2} one assumes
that \(\mathfrak F\) is flat over \(S\) and \(t_s\) regular
on every \(\mathfrak F_s\). These imply the regularity and
flatness used in the theorem by the local criterion of
flatness. The depth test in the published statement is on
\(F_{0s}\). With an ample line bundle on the noetherian base
one obtains an algebraization by a coherent sheaf on \(X\).
The two impressions also mention flatness of the ambient
scheme and depth of its structure sheaf, with a handwritten
addition beside the depth condition
\cite[scans~57 and 61]{ib:58-second},
\cite[\S\S75--76]{ib:lefs-study}, \cite[relative generation]{ib:booki}. We keep the printed
hypotheses of SGA~2 separate from those incomplete lines.

\begin{corollary}\label{ib:effective-projective}
Over a field let \(Y\) be an effective ample Cartier divisor
on the projective scheme \(X\). If the depth of \(X\) at
closed points is at least two, then \(\mathrm{Lef}(X,Y)\)
holds. If in addition the depth at the closed points of
\(Y\), measured on \(X\), is at least three, then
\(\mathrm{Leff}(X,Y)\) holds.
\end{corollary}

\begin{proof}
For bundles on \(X\) apply Proposition~\ref{ib:projective-depth}
in degree zero. For a bundle \(H\) on \(U\supset Y\),
extend \(H^\vee\) coherently to \(X\) and present the extension
by two finite sums of twists of \(\OO_X\). Dualizing on
\(U\) writes \(H\) as a kernel of a map between restrictions
of such sums. Their sections on \(U\) are the sections on
\(X\), since the complement is proper and affine, hence
finite, and depth is at least two there. Comparison for \(H\)
follows by taking kernels, as in \cite[XII.2.4]{ib:sga2}.

Under the stronger hypothesis the depth on \(Y\) is at least
two at every closed point, by regularity of the equation.
For a formal bundle \(\mathfrak F\), apply
Theorem~\ref{ib:lift-generators} to obtain a surjection from a
sum of negative twists. The kernel is a bundle by local
splitting, and its reduction has the same depth bound. Apply
the theorem again to obtain a presentation. Each matrix
entry algebraizes by the degree-zero comparison. Taking the
cokernel on \(X\) gives the desired completion. Faithful
flatness of local completion shows that the cokernel is
locally free along \(Y\), so we can restrict to its open
locally free locus \cite[XII.3.4]{ib:sga2}.
\end{proof}

\subsection{Two formal lines on the plane}
\label{ib:plane-pair}

On a smooth projective surface the ambient depth at closed
points is two, but a smooth divisor has depth only one.
Does generation hold at least outside a finite set?
The bracketed qualification on scan~31 makes this a different
question. The example of \cite[\S121]{ib:lefs-study},
\cite[formal Picard group of the plane]{ib:booki} and
\cite[Proposition~7.84, pp.~401--402]{ib:tomeIA} rules out universal global
generation by applying the presentation argument to a line
bundle and to the kernel of a presentation. We first compute
the failure of generation for that line bundle itself.

Let \(X=\mathbf P^2_k\), \(Y=V(z)\), with coordinates
\([x:y:z]\). On \(x\ne0\) put \(s=y/x\), \(t=z/x\).
On \(y\ne0\) the coordinates are \(s^{-1}\), \(u=t/s\).
The rings of the two formal charts are \(k[s][[t]]\) and
\(k[s^{-1}][[u]]\), with overlap \(k[s,s^{-1}][[t]]\).
For a transition unit \(g\) on this overlap we write a
section after twist by \(d\) as
\begin{equation}\label{ib:plane-section}
 \sum_{m\geq0}a_m(s)t^m
   =s^d g\sum_{m\geq0}b_m(s^{-1})(t/s)^m .
\end{equation}

\begin{example}[A single base point]\label{ib:one-base-point}
Take \(g=1+t^2/s\) and denote the resulting line bundle by
\(M\). For every \(d\geq1\), the locus where the global
sections of \(M(d)\) do not generate is exactly
\([1:0:0]\).
\end{example}

\begin{proof}
The choice \(b_0=1\), \(b_m=0\) for \(m>0\) gives
\(s^d+s^{d-1}t^2\) on the first chart. It generates on the
second chart. For an arbitrary section the coefficient of
\(t^{2j}\), \(j\geq1\), gives
\[
 a_{2j}=s^{d-2j}b_{2j}+s^{d+1-2j}b_{2j-2}.
\]
Write \(c_j\) for the coefficient of \(s^{j-d}\) in \(b_{2j}\).
Comparing the coefficients of \(s^{-j}\) gives
\(c_j+c_{j-1}=0\). But \(c_{d+1}=0\), since \(b_{2d+2}\)
has no positive powers. Thus \(c_0=0\). This is exactly
the constant term of \(a_0=s^db_0\), so every section
vanishes in the fibre at \(s=t=0\).
\end{proof}

In fact the whole space of sections can be read off from
this argument. Let \(\sigma\) be the section of \(M(1)\)
given by \(s+t^2\) and \(1\) on the two charts. Then for
every integer \(d\)
\[
 \Gamma(\widehat X,M(d))
   = \sigma\cdot H^0(\mathbf P^2,\OO_{\mathbf P^2}(d-1)).
\]
Indeed the calculation of \(c_0\) works also for \(d=0\).
For \(d\leq0\) every section has zero restriction to \(Y\)
and is therefore divisible by \(z\). Iterating, with the
twist decreasing by one each time, gives zero by separation.
For \(d>0\) the restriction is divisible by \(y\) on the
line, since it vanishes at \([1:0:0]\). This is
\(\sigma|_Y\) times a binary form of degree \(d-1\).
Subtract \(\sigma\) times the same form on the plane.
The remainder is divisible by \(z\), and induction finishes
the calculation. The map given by \(\sigma\) is injective
on sections, since its chart expressions are nonzero in
domains and a polynomial section with zero completion is zero.
Thus the dimension is \(d(d+1)/2\) for \(d>0\), and on the
first formal chart the base ideal is \((s+t^2)\).

The same line bundle is trivial on \(Y_1\) and nontrivial
on \(Y_2\). Changes of frame trivializing it modulo \(t^3\)
would have equal nonzero constant terms, which we can take
to be one. In degree one one would have
\(a_1(s)=s^{-1}b_1(s^{-1})\), forcing both sides to vanish.
In degree two one would then need
\[
 s^{-1}\in k[s]+s^{-2}k[s^{-1}],
\]
which misses precisely this Laurent monomial. It represents
the nonzero class of \(H^1(Y,\OO_Y(-2))\). An algebraic
line bundle on a neighbourhood of \(Y\) extends over the
finite complement by taking the closure of a divisor on the
regular plane. Its degree on \(Y\) determines the extension.
An algebraization of \(M\) would have degree zero and be
trivial, a contradiction. This is the distinction between
maps and objects in
Corollary~\ref{ib:effective-projective}. The base point
calculation leaves open the weaker generation assertion
with a finite exceptional set.

\begin{example}[No sections after any twist]\label{ib:no-twist}
On the same two charts use the transition unit
\[
 g=1+\sum_{j\geq1}s^{-j^2}t^{2j^2}.
\]
The resulting formal line bundle \(N\) has
\(\Gamma(\widehat X,N(d))=0\) for every \(d\in\mathbf Z\).
\end{example}

\begin{proof}
The series is a unit since its constant term is one.
Suppose \(b_0\ne0\) in \eqref{ib:plane-section} and let
\(-h\) be its largest exponent in \(s\). In degree \(2n^2\)
the right side is
\[
 s^{d-2n^2}b_{2n^2}
       +\sum_{j=1}^n s^{d-2n^2+j^2} b_{2(n^2-j^2)} .
\]
The summand for \(j=n\) has a nonzero term of exponent
\(d-n^2-h\). All other summands have exponents at most
\(d-n^2-(2n-1)\). Choose \(2n-1>h\) and \(n^2>d\).
The indicated negative exponent cannot cancel and cannot
occur in \(a_{2n^2}\). Hence \(b_0=0\) and also \(a_0=0\).
Dividing by \(t\) on the first chart and \(u\) on the second
now gives precisely \eqref{ib:plane-section} with \(d-1\).
Repeating shows that every coefficient is zero.
\end{proof}

Thus even generation away from finitely many points can fail
with ambient depth two. The example works in every
characteristic. Indeed \(N\) and \(M\) agree through \(Y_7\).
For any prescribed \(b\geq2\) keep the term \(s^{-1}t^2\)
and start the remaining sum at any \(j_0\geq2\) with
\(2j_0^2>b\). The same proof for \(n>j_0\) applies
unchanged. Thus the restriction to any one prescribed
thickening of this line cannot, in general, decide whether
some twist has a nonzero formal section.

\paragraph{The plan and the two extension problems.}
The revised list on scan~32 passes from finiteness to local
and projective cases. It puts components, fundamental groups
and Picard groups together, then lists permanence, purity
and a last item on quasi-factorial rings and the Picard group
\cite[scan~32]{ib:montpellier58}, \cite[\S59]{ib:lefs-study}.
The distinguishing feature is the passage from a neighbourhood
to \(X\). For finite \'etale covers the local complete
intersection bound for purity is dimension at least three
\cite[X.3.4 and X.3.10]{ib:sga2}. For extending invertible
sheaves by parafactoriality the corresponding sufficient
bound is four \cite[XI.3.13]{ib:sga2}, \cite[\S64]{ib:lefs-study}. Even a factorial
discrete valuation ring needs care if one asks for
equivalence of categories of line bundles. The uniformizer
is a unit on the punctured spectrum and fails to lift as
a unit. We return to this issue for cones. The word
\emph{quasi-factoriel} in the outline does not specify a
condition on rational multiples of Weil divisors.

\section{Four questions about a neighbourhood of a hyperplane}
\label{ib:four-questions}

A line bundle which is known on every thickening of a hyperplane
gives compatible spaces of sections. Even when the bundle comes
from a neighbourhood \(U\), there are two problems with recovering
its sections on \(U\). A section can disappear on completion,
and a compatible family need have no common algebraic lift.
For higher cohomology the same two issues occur in each degree.

In cote~58, scan~56, Grothendieck asks when comparison is an
isomorphism (c). He puts three other questions before it.
When does cohomology vanish for large negative twists (a)?
When is the direct sum of the twisted groups finitely generated
(a$'$)? When does cohomology in a given positive degree vanish
for large positive twists (b)?
See \cite[scans~56, 58--60 and 62]{ib:montpellier58},
\cite[N40--N50]{ib:58-reading} and \cite[scans~56--62]{ib:58-second}.
We first follow his diagram and the arguments of
\cite[\S\S65--74]{ib:lefs-study} and
\cite[\emph{What a formal neighbourhood remembers}, Ext supports]{ib:booki}.
We then use both complements in the diagram to give a test
for (c) in a single degree. This will explain why the sufficient
condition drawn from (a) can be stronger than necessary, as
Grothendieck points out on scan~59.

Let \(X=\mathbf P^r_k\), \(r\geq1\), let \(S=k[x_0,\ldots,x_r]\)
and let \(Y=V(t)\) for a nonzero linear form \(t\). Write
\[
  Z=X\setminus U,\qquad j\colon U\hookrightarrow X,\qquad
  W=X\setminus Y.
\]
Thus \(Z\) is a finite set of closed points in the affine
space \(W\). In fact a closed subset of \(X\) disjoint from
\(Y\) is both affine and proper over \(k\). The two completions
we shall use are along \(Z\) and along \(Y\), respectively.
The first measures the effect of deleting points, the second is
the object of comparison. Let \(F\) be coherent on \(X\).
We omit restriction signs and write
\[
  E_i=\mathcal{E}\!xt^{r-i}_X(F,\omega_X),
  \qquad \omega_X=\OO_X(-r-1).
\]
Thus \(E_i\) is the manuscript's \(E^{r-i}\). We take negative Ext
groups to be zero and the depth of a zero stalk to be infinite.

\subsection{The map out of cohomology with supports}

For an arbitrary integer \(d\), write a part of localization as
\begin{equation}\label{ib:two-alpha}
\begin{aligned}
 H^i_Z(X,F(d))&\xrightarrow{\alpha_i(d)}
 H^i(X,F(d))\longrightarrow H^i(U,F(d))\\
 &\longrightarrow H^{i+1}_Z(X,F(d))
 \xrightarrow{\alpha_{i+1}(d)}H^{i+1}(X,F(d)).
\end{aligned}
\end{equation}
For comparison with the calculation in cote~125 see
\cite[\S15.1, the square for forgetting supports]{ib:IAduality}
and \cite[Lemmas~10.1--10.2, pp.~70--71]{ib:enonces}.
The latter calculation takes transposition as input and
considers vanishing \emph{above} a bound. Here we need
the map itself and vanishing \emph{below} a bound.

\begin{lemma}[The two dual arrows]\label{ib:dual-arrows}
The \(k\)-linear dual of \(\alpha_i(d)\) is
\begin{equation}\label{ib:dual-restriction}
 \Ext_X^{r-i}(F,\omega_X(-d))\longrightarrow
 H^0(X,E_i(-d))\longrightarrow
 \prod_{z\in Z}\widehat{E_i(-d)_z}.
\end{equation}
The first arrow is an isomorphism for \(-d\) large. For
all sufficiently large \(m\) the following criteria apply
to \(\alpha_i(-m)\).
\begin{enumerate}
\item It is injective precisely when each \(z\in Z\) is
isolated in \(\operatorname{Supp} E_i\cup\{z\}\).
\item It is surjective precisely when the closure of every
associated point of \(E_i\) meets \(Z\).
\item It is bijective precisely when
\(\operatorname{Supp} E_i\subseteq Z\).
\end{enumerate}
\end{lemma}

\begin{proof}
Use the projective pairing of
\cite[XII.1.1--2]{ib:sga2}. With a coherent first argument
\(A\) it gives
\[
 \Ext_X^i(A,F(d))^\vee
 \simeq\Ext_X^{r-i}(F,A\otimes\omega_X(-d)),
 \qquad (-)^\vee=\operatorname{Hom}_k(-,k).
\]
Indeed \(A\) has a finite locally free resolution on the
regular projective space. Apply duality to its dual complex
tensored with \(F(d)\), or pair by composition and the trace
on \(H^r(\omega_X)\). The construction respects maps of \(A\)
\cite[Lemma~57.4.1]{picard:Stacks}.

For an ideal \(\mathcal J\) defining \(Z\), take
\(A=\OO_X/\mathcal J^a\), \(a\geq1\). The direct limit
of the groups on the left before dualizing computes
\(H^i_Z(X,F(d))\) by \cite[II.6(b)]{ib:sga2}.
The quotient from \(\OO_X\) induces \(\alpha_i(d)\).
To compute the inverse limit on the right, resolve \(F\)
by finite locally free modules and apply sheaf Hom into
\(\omega_X(-d)/\mathcal J^a\omega_X(-d)\). Each term is
supported on a finite scheme, so global sections are exact
on these terms and their subquotients. All cohomology
spaces at each level are finite dimensional. The inverse
limit thus commutes with cohomology. On each stalk at \(Z\)
one obtains the completed Hom complex and completion is
exact on finite modules. Its cohomology is the completed
stalk in \eqref{ib:dual-restriction}. This construction
also gives the arrow in that formula. It takes a global
Ext class to its local classes and then completes them.
No rationality of the points of \(Z\) is required.
For \(-d\) large the higher cohomology of every twisted
Ext sheaf vanishes, proving the assertion about the
first arrow.

A completed stalk is finite dimensional over \(k\) precisely
when the stalk has finite length. This is the isolation
condition in (1). Indeed completion is faithfully flat,
and a finite-dimensional completed stalk is killed by
a power of the maximal ideal. In this case the parts of
\(E_i\) supported at the isolated points are direct summands,
so sections map onto the product. Conversely a quotient
of the finite-dimensional source is finite dimensional.

A section mapping to zero vanishes near each point of
\(Z\). If it is nonzero, the subsheaf it generates has an
associated point, also associated to the twisted \(E_i\),
with closure disjoint from \(Z\). Conversely, given such
a closure, the subsheaf of \(E_i\) of sections supported
on it is coherent and nonzero. Its sufficiently positive
twists have nonzero global sections. This proves (2).
For (3), under (1) any residual part away from \(Z\)
would supply just such sections.
\end{proof}

The word in the first chain on scan~56 matters. Its current
reading is \emph{injectif}, with a cancelled prefix of uncertain
reading \cite[scan~56]{ib:montpellier58}. Exactness gives
precisely injectivity when restriction in the preceding
degree is onto. To separate the alternatives in
\cite[N41]{ib:58-reading}, take \(F=\OO_X\), \(i=r\)
and a single omitted point \cite[\S66]{ib:lefs-study}.
A section of \(\omega_X(m)\) is determined by its germ there
since \(X\) is integral. Finite-dimensional spaces of global
sections cannot exhaust the completed stalk. Thus
\(\alpha_r(-m)\) is onto and has a nonzero kernel for large
\(m\). The last arrow on scan~59 has twist \(-m\) on
\emph{both} sides in the current reading, as required by
\eqref{ib:two-alpha}. This resolves the sign question of
\cite[N47]{ib:58-reading}, \cite[\S72]{ib:lefs-study}.

\subsection{Which twists enter finite generation?}

Fix \(i\geq0\). The three questions about twists can already
be answered in that one degree. We give this form first,
since moving to a range of degrees hides one of the conditions.

\begin{proposition}[One cohomological degree]\label{ib:one-degree}
The following conditions are equivalent.
\begin{enumerate}
\item \(H^i(U,F)\) is finite dimensional over \(k\).
\item \(R^ij_*(F|_U)\) is coherent.
\item Each \(z\in Z\) is isolated in
\(\operatorname{Supp} E_{i+1}\cup\{z\}\).
\item \(H^i(X,F(-m))\to H^i(U,F(-m))\) is onto for large \(m\).
\item The graded \(S\)-module
\(\bigoplus_{d\geq0}H^i(U,F(d))\) is finitely generated.
\end{enumerate}
Vanishing of \(H^i(U,F(-m))\) for large \(m\) is equivalent
to these conditions together with the requirement that the
closure of every associated point of \(E_i\) meet \(Z\).
Equivalently the module with \emph{all} \(d\in\mathbf Z\)
is finitely generated.
\end{proposition}

\begin{proof}
The kernel and cokernel of the boundary from \(H^i(U,F)\)
to \(H^{i+1}_Z(X,F)\) are finite dimensional by
\eqref{ib:two-alpha}. The supported group is the direct sum of
the local cohomology groups at the omitted points. Its dual
is the product of the completed stalks of \(E_{i+1}\) by
Lemma~\ref{ib:dual-arrows}. This proves (1) equivalent to (3),
for every fixed twist. The same lemma and exactness at
the supported group prove the equivalence with (4).
For \(i>0\) the sheaf \(R^ij_*(F|_U)\) equals
\(\mathcal H^{i+1}_Z(F)\). A quasi-coherent sheaf supported at
these points is coherent exactly when its stalks have finite
length. For \(i=0\) use instead
\begin{equation}\label{ib:hull-sequence}
 0\longrightarrow\mathcal H^0_Z(F)\longrightarrow F
 \longrightarrow j_*(F|_U)\longrightarrow
 \mathcal H^1_Z(F)\longrightarrow0.
\end{equation}
This proves (2) equivalent to (1), including the endpoint.

Assume (1). For \(i=0\), the nonnegative section module of
the coherent sheaf in (2) is finite over \(S\), by the
projective finiteness theorem. For \(i>0\), Serre vanishing
in degrees \(i,i+1\) on \(X\) identifies the groups on \(U\)
for \(d\) large with \(H^{i+1}_Z(X,F(d))\). Multiplication by
\(t\) is invertible between successive supported groups since
\(t\) trivializes \(\OO_X(1)\) on \(W\). Hence one
finite-dimensional piece generates the whole tail, and each
earlier nonnegative piece is finite dimensional. This proves
(5). Conversely a finite graded module has finite-dimensional
homogeneous pieces, in particular in degree zero.

For negative vanishing, exactness requires both surjectivity
of \(\alpha_i(-m)\) and injectivity of \(\alpha_{i+1}(-m)\).
These are precisely the additional requirement on \(E_i\)
and condition (3), by Lemma~\ref{ib:dual-arrows}. A finite
set of homogeneous generators gives a lower bound for
the degrees present. Conversely vanishing below a bound
leaves only finitely many finite-dimensional negative
pieces to add to (5).
\end{proof}

For the combined degrees the conditions take a simpler form.
They involve two different subsets of \(U\).

\begin{corollary}[Depth in the two regions]\label{ib:two-regions}
For \(n\geq0\), finite generation in nonnegative twists for
every \(0\leq i\leq n\) is equivalent to
\begin{equation}\label{ib:boundary-depth}
 \operatorname{depth} F_x>n+1
 \quad\text{at every closed }x\in U\cap V
\end{equation}
for some open neighbourhood \(V\) of \(Z\).
Finite generation in all integral twists for the same
degrees is equivalent to \eqref{ib:boundary-depth} together with
\begin{equation}\label{ib:interior-depth}
 \operatorname{depth} F_x>n
 \quad\text{at every closed }x\in U.
\end{equation}
The two bounds together characterize \(B_n\) of scan~58,
namely \(H^i(U,F(-m))=0\) for \(0\leq i\leq n\) and large \(m\).
\end{corollary}

\begin{proof}
At a closed point \(x\), depth greater than \(a\) means
\((E_b)_x=0\) for \(0\leq b\leq a\), by the minimal
resolution calculation of Proposition~\ref{ib:projective-depth}.
Moreover \(E_0\) has finite support, since at a nonclosed
point the regular local ring has dimension less than \(r\).
Thus the isolation tests for \(E_1,\ldots,E_{n+1}\) are
equivalent to \eqref{ib:boundary-depth}. One can remove from
\(X\) all components of the finitely many supports which miss
\(Z\). In the converse direction a component through \(z\)
of positive dimension would meet \(V\setminus Z\) in a
nonempty open subset containing a closed point.

For the other region use the exact sequence in consecutive
degrees, starting with the injection \(\alpha_0(-m)\).
Bijectivity of \(\alpha_i(-m)\) through \(n\) amounts to
vanishing on \(U\) below \(n\) and injectivity of
\[
  H^n(U,F(-m))\longrightarrow H^{n+1}_Z(X,F(-m)).
\]
By Lemma~\ref{ib:dual-arrows} this is, for large \(m\),
equivalent to \eqref{ib:interior-depth}. To get vanishing
also at \(n\), one needs in addition injectivity of
\(\alpha_{n+1}(-m)\). The isolation tests through \(n\)
already hold by bijectivity. The last test therefore
completes precisely \eqref{ib:boundary-depth}.
\end{proof}

\paragraph{Reading the two graded sums.}
The line \(A'_i\) on scan~59 and the lower group on scan~60
give the finite-dimensional criterion and its simultaneous
form \cite[\S\S72--73]{ib:lefs-study}.
The raised mark on the latter label is uncertain. Its circled
\(m\geq0\) gives exactly \eqref{ib:boundary-depth}.
The sum beside \(B_n\) on scan~58 also has \(m\geq0\).
Here the sign of the twist matters. The French and English
texts \cite[scan~58]{ib:montpellier58} give \(F(m)\).
The second reading \cite[scan~58, line~41]{ib:58-second}
gives \(F(-m)\). A short stroke touches the opening parenthesis.
The minus in the preceding line is separate. We retain both
possibilities, following the comparison in Tome~I.A
\cite[Chapter~3, \emph{Which twists detect depth?}]{ib:ia-sign}.
A fixed shift of grading would preserve finite generation.
We leave the purpose of \(S(-h)\) there undetermined.

With \(F(m)\) the last implication from \(B_n\) holds,
and the converse needs the additional condition
\eqref{ib:interior-depth}. With \(F(-m)\) multiplication
by a linear form sends degree zero to a missing degree.
For instance on the projective line it sends \(1\) to the
form itself. Tome~I.A gives the terms of this second sum a
module structure by taking the quotient
\[
  \left(\bigoplus_{d\in\mathbf Z}H^i(U,F(d))\right)
   \bigg/\left(\bigoplus_{d>0}H^i(U,F(d))\right).
\]
Thus every product crossing degree zero vanishes in the
quotient. For this action finite generation is equivalent
to vanishing in all sufficiently negative twists. A finite
set of generators bounds the degrees below. Conversely
Proposition~\ref{ib:one-degree} gives finite dimension of
each piece from that vanishing, and only finitely many
pieces remain. In the range through \(n\) we recover
\(B_n\), as with the sum over all integers. The manuscript
does not specify this quotient action.

The same distinction applies to
\cite[XII.5.6, p.~130]{ib:sga2}. With a finite complement over
a field, the two local conditions numbered \(1^\circ,2^\circ\)
there characterize the sum over \(\mathbf Z\).
For the displayed \(m\geq0\), condition \(2^\circ\) alone
is necessary and sufficient, just as in XII.5.2 with
\(m_0=-1\). This leaves XII.5.2 and the criterion for
positive vanishing in XII.5.5 unchanged. Indeed the proof
of XII.5.2 uses the spectral sequence for \(j\) and the
projective morphism. Under coherence through \(n\), Serre
vanishing leaves only the column of sections in these total
degrees for large twists. Our argument uses the finite
complement to work even in an isolated degree. The
calculation also applies to a closed projective subscheme
with its very ample sheaf, by pushing forward along the
embedding. This preserves the local depths, the spaces of
sections and all their higher cohomology.

For instance, on \(X=U=\mathbf P^1\), \(F=\OO_X\), the two
nonnegative modules for \(i=0,1\) are \(S,0\).
Yet \(H^1(X,\OO_X(-m))\) has the \(m-1\) Laurent classes
\(z^{-1},\ldots,z^{1-m}\) for \(m\geq2\) on the usual
overlap \cite[\S69]{ib:lefs-study},
\cite[Example~3.203, p.~198]{ib:tomeIA}.
Already for \(n=0\) take \(t=x_0\), \(Z=\varnothing\)
and \(F=k(p)\) at \(p=[1:0:\cdots:0]\).
The nonnegative module is \(S/(x_1,\ldots,x_r)\).
Every negative twist still has a section
\cite[N43]{ib:58-reading}. One can add \(\OO_X\) as
a summand if a nonzero restriction to \(Y\) is desired.

\subsection{Positive vanishing and the choice of extension}

The point of the brackets on scan~62 is that a property
of \(F|_U\) cannot by itself prescribe the depth of an
arbitrary extension at the missing points
\cite[N48--N50]{ib:58-reading}, \cite[\S74]{ib:lefs-study}.

\begin{proposition}[The conditions on the omitted points]\label{ib:omitted-points}
For fixed \(i>0\), the groups \(H^i(U,F(m))\) vanish for
all large \(m\) if and only if \(R^ij_*(F|_U)=0\), or
equivalently \(H^{i+1}_z(F_z)=0\) at each \(z\in Z\).
If \(F\to j_*(F|_U)\) is an isomorphism, simultaneous
vanishing in the range \(1\leq i\leq n\), \(n\geq1\),
is equivalent to
\[
 \operatorname{depth} F_z>n+1\qquad (z\in Z).
\]
\end{proposition}

\begin{proof}
Use the positive-twist isomorphism with supported cohomology
from the proof of Proposition~\ref{ib:one-degree}. It holds
whether or not that cohomology is finite dimensional.
The assumption on \(F\) removes local degrees zero and one
by \eqref{ib:hull-sequence}. The other vanishings account
for local degrees \(2,\ldots,n+1\). This proves the depth
criterion \cite[III.3.3 and XII.5.5]{ib:sga2}.
\end{proof}

These are \(C'_i\) and \(C_n\) respectively. In the range
on scan~62 we take the cohomology index \(i'\) to run over
the indicated \(0<i\leq n\). Without the bracketed
assumption, adding \(k(z)\) to any extension leaves all
groups on \(U\) unchanged and lowers any positive depth
at \(z\) to zero. This is the third location of a depth
test, distinct from both regions in
Corollary~\ref{ib:two-regions}.

\subsection{Comparison in one degree and for a range of degrees}

Write \(Y_a=V(t^{a+1})\) and let the hat on \(X\) or
\(F\) denote completion along \(Y\). Consider
\[
 c_i(d)\colon H^i(U,F(d))\longrightarrow
              H^i(\widehat X,\widehat F(d)).
\]
Under \(B_n\), if \(t\) is regular on \(F\), this is an
isomorphism for \(i<n\) and injective at \(n\), for each
\(d\). Indeed, for large \(a\), the cohomology sequence of
\[
 0\longrightarrow F(d-a)\xrightarrow{t^a}F(d)
   \longrightarrow F(d)|_{Y_{a-1}}\longrightarrow0
\]
on \(U\) gives these assertions at the finite level.
The finite-level groups on \(Y_{a-1}\) are finite dimensional
by properness. The inverse-limit argument in
Proposition~\ref{ib:projective-depth} thus applies in
\emph{every} degree, independently of \(B_n\) and of
regularity. See \cite[N44--N46]{ib:58-reading},
\cite[\S\S70--71]{ib:lefs-study} and
\cite[Correction~3.213 and Proposition~3.214, pp.~211--212]{ib:tomeIA}.

Using \(B_n\) here specifies the scope needed for this proof.
If the star on scan~58 refers only to the group marked by
a star on scan~56, that group imposes depth \(>n\) just near
\(Z\) in \(U\). Take two distinct lines \(Y,C\) on the
plane, omit a point on neither, and use \(F=\OO_C\).
This sheaf vanishes near the missing point, and \(t\) is
regular on it. But completion on \(C\) is at one rational
point, so \(c_0(0)\) is \(k\to k[[u]]\) with image the
constants. In degree zero even injectivity can fail for a
sheaf supported away from \(Y\), as for \(k(p)\) above.

We next compute the comparison without assuming negative
vanishing. In the proper case \(Z=\varnothing\), the
depth test away from \(Y\) is suggested by Mich\`ele
Raynaud's theorem \cite[I.1.1 and I.1.3]{ib:MR74} and the
argument on the affine cone in
\cite[Proposition~52.28.1]{picard:Stacks}. With a finite
set removed we have to account for which linear forms on
the affine open \(W\) already come from those points.
We spell out the deduction from the two dual arrows.
It uses only ordinary sections of coherent Ext sheaves
on \(W\) and their finite jets.

Let \(J\subset k[W]\) define \(Z\), taking \(J=(1)\)
for \(Z=\varnothing\). Use \(t\) to trivialize all twists
on \(W\), and write
\[
 \begin{aligned}
 D_i&=\Gamma(W,E_i),\\
 V_i(d)&=\operatorname{im}\bigl(
       \Ext_X^{r-i}(F,\omega_X(-d))\longrightarrow D_i\bigr).
 \end{aligned}
\]
The arrow restricts Ext to the affine open. Thus \(V_i(d)\)
is finite dimensional over \(k\), whereas \(D_i\) is finite
over \(k[W]\). The intersection \(\bigcap_{a\geq1}J^aD_i\)
consists of the sections vanishing on a neighbourhood
of \(Z\). This follows by completion at the finitely many
maximal ideals, or by the Krull intersection theorem on
their stalks.

\begin{theorem}[A test using both complements]\label{ib:two-complements}
For \(i\geq0\) the map \(c_i(d)\) is an isomorphism if and
only if
\begin{equation}\label{ib:jets-test}
 V_i(d)\cap J^aD_i=0,\qquad
 J^a D_{i+1}\subseteq V_{i+1}(d)
 \qquad\text{for some }a\geq1.
\end{equation}
For a fixed \(i\) it is an isomorphism for \emph{every}
twist if and only if
\[
 \bigcap_{a\geq1}J^aD_i=0,\qquad
 \operatorname{Supp}(E_{i+1}|_W)\subseteq Z.
\]
For \(n\geq0\), comparison in all degrees \(i<n\), with
injectivity in degree \(n\), for any one twist is equivalent to
\begin{equation}\label{ib:outside-depth}
 \operatorname{depth} F_x>n
 \quad\text{at every closed }x\in U\setminus Y.
\end{equation}
In particular the latter comparison then holds for all twists.
No regularity of \(t\) on \(F\) is required.
\end{theorem}

\begin{proof}
\emph{Comparison on the projective space.}
For \(T=X,U\) let \(K_T\) be the fibre of the comparison
of complexes
\[
 R\Gamma(T,F(d))\longrightarrow
 R\Gamma(\widehat X,\widehat F(d)).
\]
Thus we use the mapping cone shifted by \(-1\), so that
\(H^i(K_T)\) maps to \(H^i(T,F(d))\) just before
comparison in the long exact sequence.

We claim that
\begin{equation}\label{ib:full-dual}
 H^i(K_X)=\varprojlim_a H^i(X,F(d-a))=D_i^\vee,
\end{equation}
with transition maps on the left given by multiplication by
\(t\). Indeed take the sequences with kernels
\(t^a F(d-a)\subset F(d)\) and quotients
\(F(d)|_{Y_{a-1}}\). The derived limit of the complexes
of sections of the kernels gives \(K_X\). Concretely, on
a finite affine cover use the difference of identity and
shift on the product of the \v{C}ech complexes, taking its
fibre. This construction preserves the three-term exact
sequences. For the constant system and the system of
quotients the difference map is termwise onto and the
ordinary limits compute their cohomology complexes.
For the kernels, finite-dimensional cohomology kills the
derived limit term as well
\cite[Lemmas~20.37.1 and 20.37.4]{picard:Stacks}.

The maps \(F(d-a)\to t^aF(d-a)\) have kernels killed,
as an inverse system, by a bounded number of transitions.
In fact the subsheaves of \(F\) killed by successive powers
of \(t\) stabilize by noetherianity. If stabilization occurs
at \(b\), the transition of length \(b\) on these kernels
is zero. The same holds on cohomology, so both limit and
first derived limit vanish. This proves the first equality
of \eqref{ib:full-dual} even with \(t\)-torsion.

By projective duality the inverse system is dual to
\[
 \Ext_X^{r-i}(F,\omega_X(a-d))
 \xrightarrow{t}
 \Ext_X^{r-i}(F,\omega_X(a+1-d)).
\]
For large \(a\) these groups are sections of \(E_i(a-d)\).
Their direct limit is \(D_i\), since a section on \(W\)
extends after multiplying by a sufficiently high power of
\(t\) and any difference supported on \(Y\) dies in the
limit. One sees both facts by localization on a finite
affine cover and its overlaps. Taking the full vector space
dual proves the second equality. It also identifies the
map \(D_i^\vee\to H^i(X,F(d))\) with the transpose of the
arrow defining \(V_i(d)\).

\emph{Removing the finite set.}
The two comparisons have the same target. Localization
therefore gives an exact triangle
\begin{equation}\label{ib:two-fibres}
 R\Gamma_Z(X,F(d))\longrightarrow K_X
 \longrightarrow K_U\longrightarrow R\Gamma_Z(X,F(d))[1].
\end{equation}
In degree \(i\) its first map sends a supported class to
its compatible images in \(H^i(X,F(d-a))\), dividing by
\(t^a\) on the support. Indeed on \(W\) the kernel
\(t^aF(d-a)\) is \(F(d)\), and restriction to every
\(Y_{a-1}\) kills the supported complex. This describes
the map at each level of the construction above.

Put \(L=H^i_Z(X,F(d))\), a \(k[W]\)-module by excision.
By Lemma~\ref{ib:dual-arrows} its full dual is
\(\widehat D_i=\varprojlim_a D_i/J^aD_i\).
This identification respects multiplication by functions
on \(W\), as is seen on the finite schemes defined by \(J^a\).
The pairing of \(L\) with \(D_i\) just obtained is the
restriction of this pairing along \(D_i\to\widehat D_i\).
Indeed the transposes at every level are exactly
\eqref{ib:dual-restriction} with \(d-a\) in place of \(d\),
and their first arrows together exhaust \(D_i\).

Every element of \(L\) is killed by some \(J^a\), by the
direct-limit description of supported cohomology. For the
subspace \(L[J^a]\) so killed we have
\[
  L[J^a]^\vee=L^\vee/J^a L^\vee
    =\widehat D_i/J^a\widehat D_i=D_i/J^aD_i.
\]
For the first equality, write \(L[J^a]\) as the kernel of
the map to a finite sum of copies of \(L\) given by generators
of \(J^a\), and dualize over \(k\). The last equality is
noetherian completion for a finite module. Since the last
space is finite dimensional, dualizing back gives
\(L[J^a]=(D_i/J^aD_i)^\vee\). Consequently the supported map
into \(D_i^\vee\) is injective with image
\[
 L_i=\bigcup_{a\geq1}(D_i/J^aD_i)^\vee\subseteq D_i^\vee.
\]
In particular its image consists of forms determined
by some finite jets at \(Z\). This argument keeps the
full dual in \eqref{ib:full-dual} distinct from this
subspace. Applying injectivity in two consecutive degrees
in \eqref{ib:two-fibres} gives
\begin{equation}\label{ib:dual-quotient}
             H^i(K_U)=D_i^\vee/L_i.
\end{equation}

\emph{The two ends of comparison.}
Write \(\beta_i\colon D_i^\vee/L_i\to H^i(U,F(d))\) for the
map from the fibre. Its kernel is
\begin{equation}\label{ib:jets-kernel}
 \ker\beta_i=\bigl(V_i(d)^\perp+L_i\bigr)/L_i,
\end{equation}
where the perpendicular denotes annihilating linear
forms in \(D_i^\vee\). Indeed, on \(D_i^\vee\) the map
factors through \(H^i(X,F(d))\) with first kernel
\(V_i(d)^\perp\). The classes in that group which restrict
to zero on \(U\) are the images of supported cohomology,
hence exactly the images of \(L_i\).

On any finite-dimensional subspace \(V\subset D_i\),
restrictions of \(L_i\) are all the forms on \(V\)
vanishing on \(V\cap J^aD_i\) for sufficiently large
\(a\). The intersections stabilize inside \(V\), and a
form on the image of \(V\) in the finite quotient extends
linearly. Thus \(\beta_i=0\) precisely when
\(V_i(d)\cap J^aD_i=0\) for some \(a\).

Also \(\beta_i\) is injective precisely when
\(J^aD_i\subseteq V_i(d)\) for some \(a\). This inclusion
clearly suffices in \eqref{ib:jets-kernel}. Conversely
consider the descending images of \(J^aD_i\) in
\(D_i/V_i(d)\). If they are all nonzero and one is finite
dimensional, they stabilize at a nonzero space. A linear
form nonzero there contradicts injectivity. If they all
have infinite dimension, choose one vector in each,
linearly independent of those already chosen. A linear
form equal to one on all these vectors again contradicts
injectivity.

By exactness, \(c_i(d)\) is an isomorphism precisely when
\(\beta_i=0\) and \(\beta_{i+1}\) is injective. This gives
\eqref{ib:jets-test}, since either test persists when \(a\)
is increased. As \(d\) decreases, the \(V_i(d)\) increase
to \(D_i\) by the same localization used in
\eqref{ib:full-dual}. For \(d\) large positive,
\(V_{i+1}(d)=0\) by duality and Serre vanishing in
degree \(i+1>0\). Thus the second test for all twists
is exactly \(J^aD_{i+1}=0\) for some \(a\), equivalent
to the asserted support condition. This proves the
criterion in one degree for all twists.

Finally the range of isomorphisms with the endpoint
injection is equivalent to \(H^i(K_U)=0\) for \(i\leq n\),
by the long exact sequence. The quotient in
\eqref{ib:dual-quotient} vanishes precisely when
\(\operatorname{Supp}(E_i|_W)\subseteq Z\). Indeed such
support makes some \(J^aD_i\) zero. Otherwise choose a
closed point of the support outside \(Z\) and a nonzero
\(k\)-linear form on the fibre there. Every \(J^aD_i\)
maps onto that fibre. The resulting functional lies
outside \(L_i\). Applying the closed-point Ext criterion
on \(W\setminus Z\) now gives \eqref{ib:outside-depth}.
\end{proof}

\begin{example}[One twist and all twists]\label{ib:one-twist}
In the plane take \(U=X\), a rational point \(p\notin Y\)
and \(F=\mathcal I_p\). Then \(c_0(d)\) is an isomorphism
precisely for \(d<0\).
\end{example}

\begin{proof}
Completion along \(Y\) gives \(\widehat{\OO}_X\) before
twisting. By Proposition~\ref{ib:projective-depth} its
twisted sections are the ordinary sections of \(\OO_X(d)\).
Sections of \(F(d)\) are those vanishing at \(p\).
Thus for \(d\geq0\) one dimension is lost, detected by
\(t^d\), and for \(d<0\) both spaces vanish. In terms of
\eqref{ib:jets-test}, \(J=(1)\), \(D_0=0\) and \(D_1\) is
one dimensional at \(p\) by the two-variable Koszul
resolution of \(k(p)\). The edge map to \(D_1\) is dual to
the boundary from \(H^0(k(p)(d))\) to \(H^1(X,F(d))\)
by the sequence of the ideal of \(p\). It is onto exactly
when evaluation at \(p\) is zero.
\end{proof}

\paragraph{Why scan~59 needs less.}
For \(n=1\), depth at least two at closed points of \(U\)
suffices for comparison of sections in every twist. In fact
one may omit the points of \(Y\) from this depth test by
Theorem~\ref{ib:two-complements}. In the proper case
this is Raynaud's bound with her parameter equal to two.
More generally, on the regular ambient projective space,
\(\operatorname{depth} F_x+\dim\overline{\{x\}}>n\)
at all points off \(Y\) is equivalent to the corresponding
closed-point test there. For a nonzero stalk use
Auslander--Buchsbaum and
\(\dim\OO_{X,x}+\dim\overline{\{x\}}=r\).
The resulting upper bound on projective dimension can be
tested at closed points by localization. This explains
the match with \cite[I.1.1 and I.1.3]{ib:MR74} and
\cite[Proposition~52.28.1]{picard:Stacks} when \(Z\) is
empty.

For the strictness in scan~59 take \(U\) to be the plane
minus a point off the line and take \(F=\OO_X\)
\cite[\S71]{ib:lefs-study}. The depth at closed points is
two. Sections extend across the point by the local
cohomology sequence in degrees zero and one. They compare
with the completion for every twist. Yet \(B_1\) would
require depth at least three near the point in \(U\).
Equivalently \(E_2=\omega_X\) fails the isolation test.
Here the finite-level lifts which matter for comparison
are compatible families, and requiring the vanishing
of the entire negative tail of \(H^1\) asks more.

\begin{example}[First-order line bundles on the punctured plane]\label{ib:sum-product}
On that plane, with the omitted point \(p\) rational, comparison
in degree one is the inclusion
\[
  \bigoplus_{q\geq2}H^1(Y,\OO_Y(-q))\longrightarrow
  \prod_{q\geq2}H^1(Y,\OO_Y(-q)).
\]
It describes restriction of first-order deformations of the
trivial line bundle. In particular every finite truncation
of a formal deformation comes from \(U\), though the full
system need not do so.
\end{example}

\begin{proof}
Use coordinates \([t:x:y]\) with \(p=[1:0:0]\). Projection
from \(p\) identifies \(U\) with the total space of
\(\OO_Y(1)\). The fibre coordinates \(t/x,t/y\) give the
linear functions on this bundle, and \(Y\) is the zero
section. The affine projection sends the structure sheaf
to \(\bigoplus_{q\geq0}\OO_Y(-q)\). For \(Y_a\) only the
terms through \(q=a\) remain. Cohomology on the two
standard charts of \(Y\) commutes with the direct sum.
The projections of the finite sums give the displayed
comparison by inverse limit. In degree zero only the
constant term survives. For the interpretation in degree one,
over \(k[\epsilon]/(\epsilon^2)\) units reducing to one
are \(1+\epsilon f\) with additive group law, and
reduction on units is split. Thus on \(U\) and on each
\(Y_a\) the kernel on line bundle classes is \(H^1(\OO)\),
as in the calculation of Proposition~\ref{ib:tangent}.
Choose a nonzero Laurent class in every degree \(q\geq2\).
They give transition functions over the dual numbers on
the formal overlap and determine a point of the product
outside the sum. This is a calculation with line bundles
and their restrictions. It presupposes no representing
scheme for the Picard functor of \(U\).
\end{proof}

\section{The vertex, the zero section and the Picard group}
\label{ib:cone}

Does a line bundle on the affine cone \(C\) have to be
trivial? On scan~65 of cote~58 Grothendieck puts a double
question mark beside \(\Pic(C)=0\). Two pages later he
asks whether the Picard group of the bundle obtained by
replacing the vertex by \(X\) is just \(\Pic(X)\). For
a reduced projective scheme with only constant functions,
and the full section ring of a very ample bundle, these
two questions have the same answer. The condition is
seminormality. Local factoriality, mentioned in the margin,
is more than is needed. On the \emph{projective} cone the
hyperplane class alone generates the Picard group.

There are two complementary accounts. The diagram on
\cite[scan~65]{ib:montpellier58} has
\(\widehat C=\Spec S[z]\), whereas
\cite[scan~67]{ib:montpellier58} calls \(\widehat C\)
the projective cone. The former spectrum is the product
of \(\Spec S\) with an affine line. We use \(\Proj\) for the
latter construction. The notation of the primed and tilded
cones on scan~65 and the argument of \(\Pic\) in its second
box are uncertain \cite[N54--N55]{ib:58-reading},
\cite[scans~65 and 67]{ib:58-second}. In particular the
reading \(\ell\) in the second box does not determine a
scheme. The separate sequence in
\cite[scans~184--194]{ib:montpellier57} specifies the open
subsets and the local rings. For the readings on those
leaves see \cite[scans~184--192 and 193--194]{ib:57-cones}.
We follow the longer calculation for the maps,
without identifying every object of the earlier diagram
by conjecture. Compare \cite[\S\S77--83]{ib:lefs-study}
and \cite[the sections on the local Picard group and
on seminormality]{ib:booki}.

\subsection{Two charts and two signs}

Let \(X\) be projective over \(k\), with
\(\Gamma(X,\OO_X)=k\). Let \(L\) be very ample, and put
\[
 R=\bigoplus_{m\geq0}H^0(X,L^m),\qquad C=\Spec R,\qquad
 \overline C=\Proj R[z]\quad(\deg z=1).
\]
Here and below \(R\) is the \emph{full} section ring until
an explicit change of ring is made. It is finite over the
subalgebra generated by \(R_1\) and coincides with it in all
large degrees. Indeed embed \(X\) by the complete system of
\(L\) and apply Serre vanishing to the twisted ideal sheaf.
The ideal \(R_+\) defines the vertex \(a\) in the chart
\(D_+(z)=C\). In the convention that a vector bundle has
its given sheaf of sections, write
\[
 T_-=\operatorname{Tot}(L^{-1})=\Spec_X\bigoplus_{m\geq0}L^m,
 \qquad T_+=\operatorname{Tot}(L).
\]

Take \(P=\mathbf P_X(\OO_X\oplus L)\) in the convention of
one-dimensional quotients. The two quotients onto the
summands define sections \(i_0,i_\infty\) in that order.
There is a contraction \(f\) with the following charts.
\[
\begin{array}{c|c|c}
 \text{open in }P & \text{image in }\overline C & \text{map}\\ \hline
 P\setminus i_\infty(X)=T_- & C & \text{contract }i_0(X)\\
 P\setminus i_0(X)=T_+ & \overline C\setminus\{a\} &
                         \text{isomorphism}\\
 T_-\setminus i_0(X) & C\setminus\{a\} & \text{isomorphism}
\end{array}
\]
To see this directly, on the first chart the quotient is
normalized on \(\OO_X\), so its remaining coordinate is a
linear functional on \(L\). The functions on \(T_-\) form
\(R\). On the second chart the quotient is normalized on
\(L\), and the other coordinate is a vector in \(L\).
For \(s\in R_1\), the coordinate on \(D_+(s)\) over
\(X_s\) is \(z/s\). Indeed
\((R[z]_s)_0=(R_s)_0[z/s]\) and
\(\Spec(R_s)_0=X_s\). These charts and \(D_+(z)\)
cover by the large-degree assertion. On the common open
the nonzero vector and functional pair to one. The
tautological sheaf on \(\overline C\) is invertible, and
its pullback is \(\OO_P(1)\), as the trivializations by
\(z\) and by the \(s\)'s show.

The two references on scan~67 concern different assertions
\cite[N62--N63]{ib:58-reading}. In
\cite[II.8.7.5, p.~176]{ib:ega2} the condition
\(R_{m+1}=R_1R_m\) for large \(m\) makes the inverse image
of the vertex the zero section as a scheme. Here in a
frame given by \(s\), the function \(s\) on \(T_-\)
generates the ideal of that section. The identification
with the blow-up of the vertex uses II.8.7.7, p.~177,
with \(R_m=R_1^m\) for large \(m\), which holds here.
The contraction off the zero section and the equality
of structure sheaves on the affine chart are II.8.8.4
and II.8.8.6(i), pp.~179--181. In fact on that chart the
direct image is quasi-coherent and the map of global
sections is \(R\to\Gamma(T_-,\OO)=R\). The degree-zero
term is where the hypothesis on constants enters. On
the other chart the map is an isomorphism, so
\begin{equation}\label{ib:cone-push}
     \OO_{\overline C}\simeq f_*\OO_P .
\end{equation}

\begin{proposition}[The projective cone]\label{ib:projective-cone}
For this section ring
\[
 \Pic(\overline C)=\ZZ[\OO_{\overline C}(1)].
\]
No normality of \(X\) is required.
\end{proposition}

\begin{proof}
The revision in the middle of scan~67 replaces a single
Picard group by \(\Pic(X)\times\ZZ\)
\cite[scan~67]{ib:58-second}, \cite[\S79]{ib:lefs-study}.
Indeed a line bundle on \(P\) has locally constant fibre
degree by flatness and the Hilbert polynomial. The scheme
\(X\) is connected by the constants hypothesis. Twisting
by the negative of that degree makes all fibre restrictions
trivial. The direct image is then a line bundle by cohomology
and base change, since \(h^0=1,\ h^1=0\) on the fibres.
Evaluation is an isomorphism, as can be tested on the fibres.
This proves the projective bundle decomposition. Since
\(i_0^*\OO_P(1)=\OO_X\), its second summand is \(\ker i_0^*\).
By \eqref{ib:cone-push} and the projection formula, pullback
by \(f\) is injective on line bundle classes. Its image lies
in this kernel because the section maps to a point, and
contains the indicated generator by the chart calculation.
\end{proof}

\subsection{The role of seminormality}

We use the square and cube criterion. A reduced ring \(A\)
is seminormal if \(b^3=c^2\) in \(A\) implies
\((b,c)=(u^2,u^3)\) for some \(u\in A\).
Uniqueness follows on passage to the residue fields.
This is a local condition
\cite[Definition~29.48.1 and Lemmas~29.48.2--4]{picard:Stacks}.
We give the polynomial argument needed below. It explains
why the same conductor calculation can detect failure on
the cone itself.

\begin{lemma}[Polynomial invariance]\label{ib:polynomial-line}
For a seminormal noetherian ring \(A\), pullback gives
\(\Pic A\simeq\Pic A[w]\).
Consequently, for a locally noetherian seminormal scheme
and any line bundle on it, pullback to the total space
is an isomorphism on Picard groups.
\end{lemma}

\begin{proof}
We use the rank-one matrix proof of Coquand
\cite[Lemma~1.1, Theorem~1.3 and \S\S2--3]{ib:coquand}
of this direction of the Traverso--Swan theorem.
See \cite[Theorem~3.6, pp.~593--595]{ib:traverso} for
the finite-normalization case and
\cite[I.3.11--12]{ib:kbook} for the general criterion
and the units calculation.

It suffices first to work over a local \(A\). Write the
line module as the image of an idempotent matrix \(M(w)\).
After a constant change of basis \(M(0)\) has just a
single \(1\) in the upper left corner and zeros elsewhere,
since both summands at zero are free. Over the product
of the fraction fields of the irreducible components
there is a column \(f\) and a row \(g\) with
\[
     M=fg,\qquad gf=1,\qquad f_1(0)=g_1(0)=1.
\]
Indeed each polynomial ring over a field is principal.
A generator and the coordinate in this basis give the
two factors. The normalization at zero makes the factors
unique over any reduced coefficient ring where they exist,
since two bases differ by a polynomial unit and such
units are constant. The latter fact can be tested over
all residue fields.

Let \(B\) be the subalgebra generated over \(A\) by
the coefficients of \(f,g\). It is finite. To check
integrality on each component, take a valuation ring of
its fraction field containing the image of \(A\).
For a polynomial take the least valuation of its
coefficients. This value is additive under multiplication,
as is seen by dividing out a coefficient of least valuation
from each polynomial and reducing. Applying it to
\(f_1g_1\), both factors have value zero since their
constant terms are one. Now the entries \(f_i g_1\)
and \(f_1 g_j\) show that every coefficient is in the
valuation ring. The valuative criterion for integral
dependence gives the assertion on each component. Multiply
the finitely many monic equations after lifting their
coefficients to \(A\) to obtain one equation over \(A\).

The conductor \(I=\{a\in A:aB\subseteq A\}\) is radical
in \(B\). If \(v^2\in I\), the square and cube of \(vu\)
lie in \(A\) for every \(u\in B\). Seminormality and
uniqueness in the reduced ring \(B\) give \(vu\in A\),
hence \(v\in I\). If \(I\) is proper, localize at a
minimal prime over \(I\) in \(A\), then divide by the
localized \(I\). The base is a field and the extension
is reduced. Over the field the matrix has normalized
factors. By uniqueness their images are just the reductions
of \(f,g\). They generate the quotient algebra, which
therefore equals the field. Thus the original rings agree
after localization, since \(I\) is common to both.
Finiteness implies that the conductor localizes to the
conductor, a contradiction. Hence \(B=A\).

Over an arbitrary base trivialize the line bundle defining
the total space on affine opens. Given a line bundle upstairs,
divide it by the pullback of its restriction to the zero
section. The local calculation gives a trivialization over
the inverse image of a neighbourhood of each point, by
finite presentation. Normalize it to one on the zero
section. On overlaps such trivializations agree by the
polynomial unit calculation, proving both assertions.
\end{proof}

\begin{proposition}[The two questions on the affine chart]\label{ib:cone-sem}
Suppose \(X\) reduced, with the hypotheses of
Proposition~\ref{ib:projective-cone}. The following are
equivalent.
\begin{enumerate}
\item \(X\) is seminormal.
\item \(\Pic(X)\to\Pic(T_-)\) is surjective.
\item \(\Pic(C)=0\).
\item \(R\) is seminormal.
\end{enumerate}
Pullback in (2) is always split injective. For any reduced
finite type nonnegatively graded algebra \(A\) with \(A_0=k\),
one has \(\Pic A=0\) exactly when \(A\) is seminormal.
\end{proposition}

\begin{proof}
The zero section gives the retraction, as on scan~67.
Lemma~\ref{ib:polynomial-line} gives (1) implies (2).
For the step from (2) to (3) use the affine part of
\eqref{ib:cone-push}. It makes
\(\Pic(C)\to\Pic(T_-)\) injective. The image restricts
trivially to the zero section. This proves (3).

For the graded assertion use the contraction of the cone
\cite[1.6]{ib:chww}, \cite[N56]{ib:58-reading},
\cite[\S78]{ib:lefs-study}.
If \(A\) is seminormal, the two evaluations at zero and
one agree on \(\Pic A[w]\) by Lemma~\ref{ib:polynomial-line}.
Compose with pullback under \(a_m\mapsto w^ma_m\) for
\(a_m\) homogeneous of degree \(m\). One evaluation
factors through \(\Pic k=0\), the other is the identity.

For the converse apply the conductor argument in the proof
of \cite[I.3.11]{ib:kbook} directly on the cone. Choose
\(b,c\in A\) with \(b^3=c^2\) and no common square and
cube root in \(A\). In the product of the component fields
let \(u=c/b\) wherever \(b\ne0\) and \(u=0\) elsewhere.
Then \(u^2=b,\ u^3=c\). In \(B=A[u]\) the ideal \(I=bB\)
lies in \(A\), and \(\bar u\) in \(B/I\) has square zero
and lies outside \(A/I\).

We claim \(B^\times=k^\times\). For any point of \(\Spec A\)
over an algebraically closed extension \(K\) of \(k\),
the graded contraction gives a path \(\Spec K[w]\to\Spec A\)
from the vertex to the point. In \(K[w]\) the images of
\(b,c\) have a unique common square and cube root, by
normality. It gives a lift to \(B\). Indeed any relation
\(a+a'u=0\), \(a,a'\in A\), implies \(a^2=(a')^2b\) and
\(a^3=-(a')^3c\). These identities force the relation
after substitution of the root. The lift takes both
endpoints to the unique lifts of the endpoints, with
residue field \(k\) at the vertex. Every unit of \(B\)
is constant on each such path. It therefore agrees with
its value at the vertex at all geometric points, and
\(B\) is reduced.

Now \(A=B\times_{B/I} A/I\). Gluing the two free lines by
\(1+\bar u\) gives a nontrivial line over \(A\), since that
unit cannot be a product of units coming from the two
sides. For this use of conductor gluing see the finite
projective case of Milnor's patching theorem in
\cite[Theorem~2.2(iv) and Remark~2.3(b)]{ib:ferrand}.
In this rank-one case take pairs with the prescribed
relation modulo \(I\). Away from \(I\) this gives the
free line over \(B\). At a prime containing \(I\), localize
the square over \(A\). A lift of the gluing unit to the
finite algebra \(B\) is then a unit because every maximal
ideal over the localized base contains \(I\). Changing the
frame by it gives the trivial gluing. A global basis would
give compatible bases on both sides, exactly the forbidden
factorization. This proves the graded assertion, including
(3) implies (4).

Finally if \(R\) is seminormal, so is \(R_s\) for every
\(s\in R_1\). The degree-zero subring is a retract since
\(R_s=(R_s)_0[s,s^{-1}]\). The square and cube criterion
passes to retracts. The \(X_s\) cover \(X\), proving (1).
\end{proof}

In characteristic zero the more precise calculation
of Corti\~nas, Haesemeyer, Walker and Weibel
\cite[Proposition~1.5, pp.~4--5]{ib:chww}
identifies \(\Pic A\) for such a reduced graded algebra
with the additive quotient \(A^{\mathrm{sn}}/A\) of its
seminormalization by \(A\). They take the weight-one
part of reduced \(K_0\). In their exact sequence (1.4)
the term in degree zero for cyclic homology maps from
\(A\) to \(H^0_{\mathrm{cdh}}(A,\OO)=A^{\mathrm{sn}}\),
and ordinary cyclic homology vanishes in negative
degrees. Our argument uses only units and tests
vanishing in arbitrary characteristic. We do not use
the additive quotient formula in positive characteristic.

Thus in the setting of scan~67 the sufficient condition
in \cite[N64]{ib:58-reading} is necessary as well. In this
deduction the choice of the negative total space matters.
It has the contraction with structure sheaf
\eqref{ib:cone-push}. The argument does not assert necessity
for an arbitrary total space over a nonaffine base.

\begin{example}[The conductor on the cone of a cuspidal cubic]\label{ib:cone-cusp}
Let \(X\) be \(y^2z=x^3\) in the plane and \(L=\OO_X(1)\).
Then \(\Pic(C)\) is isomorphic to the additive group of
\(k[w]\). In the gluing description of \(\Pic(T_-)\) the
classes from \(C\) give \(w k[w]\), and the classes from
the conductor of \(X\) give the constant polynomials.
\end{example}

\begin{proof}
Use the projective example of \cite[\S83]{ib:lefs-study}
and \cite[Example~3.204]{ib:tomeIA}, keeping track also
of the vertex. As \cite[N57]{ib:58-reading} observes,
failure for the affine cusp alone would leave the
projective question open. The normalization is
\([s:t]\mapsto[s^2t:s^3:t^3]\). Near the cusp the map
of rings is \(k[v^2,v^3]\subset k[v]\), \(v=s/t\).
The conductor cuts out a point downstairs and the doubled
point \(v^2=0\) upstairs. Pull the conductor square back
to the total space, which is flat over \(X\). On these
two closed schemes its rings are
\(k[w]\) and \(k[w,v]/(v^2)\), where \(w\) evaluates the
frame \(t^3\) on a vector of \(L^{-1}\). Units of the
normalized total space come from \(\mathbf P^1\), by the
polynomial unit calculation, and are constants. Thus the
gluing units \(1+v f(w)\) give an additive subgroup
\(k[w]\) in \(\Pic(T_-)\). On the curve the same argument
gives \(1+v k\). In particular \(1+v w\) gives a nontrivial
class trivial on the zero section, so cannot be pulled
back from \(X\).

For the affine cone put
\[
 A=k[s^2t,s^3,t^3],\qquad B=k[s^3,s^2t,st^2,t^3].
\]
The plane equation and \(H^1(\mathbf P^2,\OO(m-3))=0\)
show that \(A=R\). In \(B\) a monomial belongs to \(A\)
precisely when its exponent of \(s\) is different from one.
Indeed for exponents at least two take zero, one or two
copies of \(s^2t\) according as the residue modulo three is
zero, two or one, then supply the rest with \(s^3\).
The available exponent of \(t\) has exactly the required
residue, so the remaining factor is a power of \(t^3\).
Thus the conductor consists of the monomials with
\(s\)-exponent at least two and their linear combinations.
Modulo this ideal the two rings are
\[
 k[w]\ \subset\ k[w,e]/(e^2),\qquad w=t^3,\quad e=st^2.
\]
The third Veronese ring \(B\) is normal. Indeed any
integral element in its fraction field belongs to
\(k[s,t]\) by normality there. Multiplying it by a nonzero
denominator in \(B\) preserves the decomposition by total
degree modulo three, so only residue zero occurs.
Hence \(\Pic B=0\) by Proposition~\ref{ib:cone-sem},
and \(\Pic k[w]=0\). Patching now gives the entire
\(\Pic A\) by the distinct units \(1+e f(w)\).
Under contraction \(e=v w\) on the normalized chart,
which gives exactly the subgroup asserted. This calculation
works over any field.
\end{proof}

\begin{example}[A missing section of a rational quartic]\label{ib:cone-quartic}
For the incomplete system
\([s:t]\mapsto[s^4:s^3t:st^3:t^4]\) on \(\mathbf P^1\),
the homogeneous coordinate ring \(A\) gives
\[
 \Pic(\Spec A)\simeq(k,+),\qquad
 \Pic(\Proj A[z])\simeq\ZZ\oplus(k,+).
\]
Thus the full section ring in
Proposition~\ref{ib:projective-cone} has a substantive role.
\end{example}

\begin{proof}
The two end charts recover \(t/s\) and \(s/t\), so this
is a closed embedding. In the full fourth Veronese \(B\)
the only monomial missing from \(A\) is \(s^2t^2\).
In degree two the sums of two indices in \(\{0,1,3,4\}\)
fill \([0,8]\), and induction adds the translates by
zero and four. The conductor is therefore \(A_+\),
giving quotients \(k\subset k[e]/(e^2)\). As above
\(\Pic B=0\), and the classes of \(1+ce\) give exactly
\(\Pic A\).

The finite map \(\Proj B[z]\to\Proj A[z]\) is an
isomorphism away from the vertex. At the vertex the conductor
square on the chart \(z\ne0\) compares a reduced point
and a doubled point. The kernel of pullback on Picard
groups is again \((k,+)\). Indeed a trivialization upstairs
and one on the reduced point glue by a unit of the doubled
point, modulo constants. The global functions upstairs
are \(k\) by \eqref{ib:cone-push} and the projective
bundle description. The local gluing on the affine chart
agrees off the vertex with the chosen trivialization,
so it gives the required line globally. The hyperplane
class pulls back to the generator upstairs and splits
the resulting sequence.
\end{proof}

\subsection{Which base changes kill the class on the cusp?}
\label{ib:affine-base}

The last question on \cite[scan~67]{ib:montpellier58} concerns
the Picard group of a specified total space. Return to the
neighbourhood of the cusp in Example~\ref{ib:cone-cusp},
where that space is a product with the affine line.
Over this neighbourhood we can also ask whether the
class disappears locally \emph{on the base}. As pointed out in \cite[N57]{ib:58-reading},
this question about an affine chart by itself would
leave the projective example unsettled. The notion
of a covering will matter. We follow the comparison in
\cite[section on cones and seminormality]{ib:booki} with
Drinfeld's question in Bhatt, Mathew and Vologodsky
\cite[\S3.1, pp.~17--18]{ib:sheared-witt}.

For a scheme \(S\) consider the presheaf on \(S\)-schemes
\[
  T\longmapsto
  \Pic(\mathbf A^1_T)/\Pic(T)
  \simeq\ker\bigl(0^*:\Pic(\mathbf A^1_T)\to\Pic(T)\bigr).
\]
The splitting is given by the zero section. The denominator denotes the image of pullback.
We shall distinguish this presheaf, its associated fppf sheaf, and
its maps to functors satisfying faithfully flat descent.

In the following calculation the gluing unit is the
character used by Arinkin and Mundinger
\cite[Example~4.3.1, pp.~25--26]{ib:arinkin-mundinger}
for the one-branch form of Gabber's example.
Proposition~\ref{ib:cusp-character-test} determines
when this line admits a trivialization compatible
with its group law. For the general square and cube
construction of Ribeiro and Rosengarten
\cite[Lemma~6.5]{ib:ribeiro-rosengarten} see
Proposition~\ref{ib:primitive-conductor}.
Here we ask only for a trivialization of the line.

\begin{example}[A class which survives fppf localization]\label{ib:affine-cusp}
Put \(A=k[v^2,v^3]\), \(a=v^2\), \(b=v^3\). On
\(\Spec A[w]\) take the line glued by \(1+v w\) in
the conductor square. For any \(A\)-algebra \(D\),
its class vanishes in \(\Pic(D[w])/\Pic(D)\) precisely
when the images of \(a,b\) in \(D_{\mathrm{red}}\)
are the square and cube of a single element.
In characteristic \(p>0\) a finite free cover of rank
\(p\) suffices. In characteristic zero no fppf cover of
\(\Spec A\) kills the class.
\end{example}

\begin{proof}
Use the gluing of \cite[I.3.10--12]{ib:kbook} and
compare Schanuel's polynomial in \cite[Appendix~1]{ib:coquand}.
The line is trivial at \(w=0\), so its relative class
vanishes exactly when the line itself is trivial.
Before giving explicit units in the flat case,
we prove the criterion in the generality of
Proposition~\ref{ib:primitive-conductor}, following
\cite{ib:cusp-comparison}. Write \(R,B=R[s]\) as
there, \(a=s^2,b=s^3\), and take any \(R\)-algebra
\(D\). Put \(C=D\otimes_R B\). The map
\(D_{\mathrm{red}}\to C_{\mathrm{red}}\) is injective,
since \(\Spec B\to\Spec R\) is integral and surjective
and remains so after base change.

If a frame exists, normalize it at \(w=0\). Its image
in the trivialization over \(C[w]\) is a unit of the form
\[
           (1+s w)f(w)+s^2 w^2 g(w),\qquad
           f,g\in D[w],\qquad f(0)=1.
\]
Indeed the two generators of \(M\) remain generators
by right exactness. Over \(C_{\mathrm{red}}\) the
unit must be \(1\), so its linear coefficient gives
\(s=-f_1\) there. By injectivity, the square and cube
of \(-f_1\) in \(D_{\mathrm{red}}\) are \(a,b\).

Conversely, any common root in \(D_{\mathrm{red}}\)
equals \(s\) in every residue field of \(C\). In a
field the square and cube determine their root uniquely.
The equality therefore holds in \(C_{\mathrm{red}}\).
By the same injection the root satisfies every relation
of \(s\) over \(R\). Thus \(R\to D_{\mathrm{red}}\)
factors through \(B\), where the line is trivial.
Lift a frame modulo the nilradical of \(D\) to the
invertible module over \(D[w]\). It generates in every
residue field and hence is a frame.

For the cusp take \(B=k[v]\), \(C=D\otimes_A B\),
\(D_0=D/(a,b)D\). When \(D\) is flat over \(A\), the
conductor square becomes
\[
                  D=C\times_{D_0[v]/(v^2)}D_0 .
\]
In particular \(D\to C\) is injective. To trivialize
the line we need polynomial units \(u\) over \(C\)
and \(h\) over \(D_0\) with
\(u=(1+v w)h\) in the common quotient. Dividing by
their values at zero we can suppose both constant
coefficients equal to one.

Let \(u_1,h_1\) be the coefficients of \(w\). Then
\(v-u_1\) and \(-h_1\) agree in the common quotient and
define \(c\in D\). Since \(u_1\) is nilpotent, the
image of \(c\) in \(C_{\mathrm{red}}\) is \(v\).
The injection \(D_{\mathrm{red}}\to C_{\mathrm{red}}\)
gives the required equations in \(D_{\mathrm{red}}\).

Conversely lift a solution to \(c\in D\) and write
\(\bar c\) for its image in \(D_0\). The element
\(v-c\) in \(C\) is nilpotent, since the two elements
agree in every residue field. Also \(\bar c\) is
nilpotent. Take
\[
 u=1+(v-c)w(1+v w),\qquad h=1-\bar c w.
\]
These are units. Modulo \(v^2\) the first becomes
\((1+v w)(1-\bar c w)\), as required. In characteristic
\(p\) take \(D=A[c]/(c^p-v^p)\), using \(v^p\in A\).
Here \(v-c\) has \(p\)-th power zero in \(C\).

In characteristic zero apply the norm argument of
Gabber's example as given by Rosengarten
\cite[Remark~2.2.16, pp.~29--31]{ib:ros-tate} and by
Bhatt, Mathew and Vologodsky
\cite[p.~18]{ib:sheared-witt}. Rosengarten glues two
lines along a doubled origin, using the character
\(\exp(\epsilon w)=1+\epsilon w\) there. The second
account uses the completed branches and the underlying
line bundle. Here there is just one branch.

Pass to the completion \(R=k[[v^2,v^3]]\) at the cusp.
The conductor square now has normalized ring \(k[[v]]\),
residue ring \(k\) and common quotient \(k[v]/v^2\).
Every positive power of our line is nontrivial. Indeed
its gluing unit \(1+n v w\) for \(n>0\) cannot be a ratio
of units from the two reduced polynomial rings, whose
units are constant in \(w\).

Every fppf covering of \(\Spec R\) admits a refinement
by a finite free surjective map. To see this, use
\cite[Lemma~37.48.2]{picard:Stacks}. An open
of \(\Spec R\) containing its closed point is the whole
scheme. The first finite locally free cover is a disjoint
union of spectra of local rings since \(R\) is complete
local \cite[Tag~04GG]{picard:Stacks}. On each choose an open of the intervening cover
containing its closed point, and take the indicated
second finite locally free cover there. Their disjoint
union is finite locally free of positive rank over \(R\).

If our class vanished on such a cover of rank \(n\),
the line itself would be trivial upstairs by restriction
at zero. Push down the trivialization along the base
change of that cover to \(\Spec R[w]\). The projection
formula identifies the two modules with the sum of
\(n\) copies of the line and a free module of rank \(n\).
Taking determinants contradicts the preceding calculation.
\end{proof}

Thus even the fppf sheaf retains the class in
characteristic zero. We next explain how replacing fppf
by fpqc changes the answer. In particular a faithfully flat
extension trivializing this line cannot be a filtered
colimit of faithfully flat algebras of finite presentation.
An isomorphism of two finitely presented modules and its
inverse descend to a finite stage. For this class the same is true
even if only relative triviality is assumed, by the
normalization at zero.

\begin{theorem}[Faithfully flat polynomial trivialization]\label{ib:affine-fpqc}
Every ring \(R\) has a faithfully flat algebra \(S\)
with seminormal reduction. Over such an \(S\), evaluation
at zero gives an isomorphism \(\Pic(S[w])\to\Pic(S)\).
Thus, after faithfully flat extension of \(R\), any
specified invertible \(R[w]\)-module becomes free.
\end{theorem}

This is \cite[Theorem~1.1]{ib:graded-pic}, the proof
produced by ChatGPT 6 Pro and contributed by Akhil
Mathew. The degree estimate in its Theorem~2.1 uses
Bhatt's work \cite[\S6]{ib:bhatt-cm}. We give the
argument, since it is precisely the square and cube
in Example~\ref{ib:affine-cusp} that explain the
choice of weights.

\begin{proof}
\emph{The degree estimate.}
Fix a prime \(p\). For \(P=\ZZ_p[x_1,\ldots,x_r]\),
\(r\geq2\), with positive integral weights \(d_i\),
let \(C\) be the union in a fixed algebraic closure of
its fraction field of the finite nonnegatively
integer-graded domain extensions of \(P\). The gradings
are compatible under forming composita. Indeed the
derivation sending \(x_i\) to \(d_i x_i\) and vanishing
on \(\QQ_p\) extends uniquely to this algebraic closure,
and every homogeneous element of degree \(j\) is an
eigenvector of eigenvalue \(j\). Distinct degrees are
therefore independent. The ring generated by two such
extensions is again finite and graded. The same argument
and transitivity show that replacing \(P\) by one of
these extensions does not change \(C\).

We claim that \(C/pC\) is free over \(P/pP\), with a
nonempty homogeneous basis in degrees strictly less
than \(\sum d_i\). First take all \(d_i=1\). On
\(X=\mathbf P^{r-1}_{\ZZ_p}\) take the integral closure
\(X^+\) in an algebraic closure of its function field,
and write \(L\) for the pullback of \(\OO(1)\). Then
\[
                  C=\bigoplus_{j\geq0}H^0(X^+,L^j).
\]
Indeed, for a finite graded extension \(H\), the \(x_i\)
cover \(\Proj H\) by standard opens since \(H/(x_1,\ldots,x_r)H\)
is bounded in degree. On each chart divide homogeneous
generators by the corresponding powers of \(x_i\).
This gives a finite surjective map from \(\Proj H\) to \(X\),
by lying over on these charts. The powers of \(x_i\)
identify the twists there with the pullbacks of
\(\OO_X(j)\), embedding \(H\) in the section ring
since it is a domain. Conversely the section ring
of any finite surjective integral cover is finite over
\(P\), by the projection formula and finite generation
for the coherent direct image
\cite[Tag~01YS]{picard:Stacks}. These embeddings agree
on using \(x_1\) as generic frame. Indeed a homogeneous
ratio of degree zero is algebraic over the degree-zero
field, by taking a homogeneous part of an algebraic
equation. The section ring formula follows by taking the
filtered union, using the finite affine cover and
its intersections for sections.

We recall the two inputs in this case of Bhatt's
theorem. Extending the constants first to the integral
closure of \(\ZZ_p\) in \(\overline{\QQ}_p\) leaves
\(X^+\) unchanged.
\begin{enumerate}
\item Bhatt takes compatible roots of \(L\) on \(X^+\)
and uses the ring of sections in all nonnegative
rational degrees
\cite[Lemma~6.6 and Notation~6.7]{ib:bhatt-cm}.
Modulo \(p\), systems of parameters of the local rings of
\(P/pP\) are regular sequences on that ring localized
over the same point
\cite[Theorem~6.24 and Corollary~6.25]{ib:bhatt-cm}.
This is the assertion over the original polynomial
ring in the corollary. One first gets the assertion
away from the vertex by comparison on the total space
of the line bundle. At the vertex Bhatt proves the
lower local cohomology vanishing by passing to the
limit over finite covers and roots. Applying regularity
also to powers of the parameters and taking the direct
limit of Koszul cohomology gives cohomology with support
in the maximal ideal concentrated in top degree.
Over the regular ring \(P/pP\) this gives flatness by
\cite[Lemma~2.9]{ib:bhatt-cm}. Projection to integral
degrees splits \(C/pC\) off as a \(P/pP\)-module.
\item On \(X^+\) modulo \(p\), \(L^j\) has no higher
cohomology for \(j\geq0\)
\cite[Proposition~6.12]{ib:bhatt-cm}. Here the comparison
is between the total space and its affinization, an
isomorphism away from the zero section. The comparison
on the zero section for \(\mathbf F_p\) and the passage
to structure sheaves modulo \(p\) in that proposition
give the assertion in each degree. Thus
\[
       H^r_{(x_1,\ldots,x_r)}(C/pC)_j
       =H^{r-1}(X^+_{p=0},L^j)=0 \quad (j\geq0).
\]
Indeed the homogeneous localization complex, starting
in degree one, is the \v Cech complex of the standard
cover, shifted by one. Sections on its affine intersections
are computed by homogeneous localization on finite covers
and passage to the limit. They commute with reduction
modulo \(p\) on these affines. Here we use \(r\geq2\).
\end{enumerate}

Lift a homogeneous vector space basis modulo the variables
to \(C/pC\). The map from the corresponding graded free
module is onto by induction on degree. By flatness the
kernel is zero modulo the variables, hence zero by the
same induction. Lying over gives \(C/pC\ne0\). A basis
element of degree \(s\) contributes in top local cohomology
its nonzero class divided by \(x_1\cdots x_r\), in degree
\(s-r\). Thus \(s<r\). For arbitrary \(d_i\), take
\(y_i^{d_i}=x_i\) with \(y_i\) of degree one. The new
polynomial ring has the same graded closure. As a module
over \(P\) it has the basis of monomials with exponents
between zero and \(d_i-1\). Adding their degrees to the
previous shifts gives the bound
\(r-1+\sum_i(d_i-1)=\sum_i d_i-1\).

Write \(B\) for the \(p\)-adic completion of \(C\).
It is flat over \(P\), with \(B/pB=C/pC\), by
\cite[Lemmas~5.7 and 5.15]{ib:bhatt-cm}. Indeed \(C\)
is \(p\)-torsion-free, hence its derived reduction
is the flat module just computed. The first lemma
identifies the derived and ordinary completions, and the
second gives ordinary flatness over the noetherian ring.
One can also lift each basis element homogeneously.
The resulting map of a graded free module to \(C\)
is an isomorphism modulo each \(p^n\) by induction on
\(n\), since both modules are \(p\)-torsion-free. It
therefore identifies their completions.

For \(z_0\in C\) homogeneous of degree at least
\(\sum d_i\) the estimate gives successive expressions
\[
         z_j=\sum_i x_i a_{ij}+p z_{j+1}
\]
with \(z_{j+1}\) of the same degree. Hence in \(B\)
\[
                 z_0=\sum_i x_i\sum_{j\geq0}p^j a_{ij}.
\]
The coefficient sums themselves converge, so no
closedness of the ideal of variables is needed.

\emph{Solving the cusp equation.}
Follow \cite[Corollary~2.2 and Proposition~3.1]{ib:graded-pic}.
Use independent variables \(a,b\) and set
\(A=\ZZ[a,b]\), \(\Delta=b^2-a^3\). For each prime
take the finite graded extension
\[
  \ZZ_p[a,t]\ \subset\
   \ZZ_p[a,b,t]/(b^2-a^3-t^6)\ \supset\
  \ZZ_p[a,b],\qquad \deg(a,b,t)=(2,3,1).
\]
Both extensions are free, by the monic equations. The
middle ring is a domain since \(a^3+t^6\) has a pole of
odd order at infinity in \(a\) over \(\QQ_p(t)\).
All three rings have the same graded closure. Denote
its \(p\)-adic completion by \(B_p\).

Apply the estimate for \(a,t\). Since \(3=2+1\),
we have \(b=ac_p+t e_p\) in \(B_p\). Modulo \(t\),
\[
                     a^2(c_p^2-a)=0 .
\]
Flatness over \(\ZZ_p[a,t]\) allows cancellation.
Hence \(c_p^2=a\) and \(c_p^3=b\) modulo \(t\).
On the other hand the estimate for \(a,b\) gives
flatness over \(\ZZ_p[a,b]\), and freeness of positive
rank modulo \(p\).

It follows that \(E=\prod_p B_p\) is faithfully flat
over \(A\). Each factor is flat over \(A\), and products
preserve flatness here since \(A\) is noetherian,
by Chase's theorem \cite[Tag~05CZ]{picard:Stacks}. Each maximal ideal of
\(A\) has positive residue characteristic
\cite[Tag~00GB]{picard:Stacks}. Projection to the factor
for that characteristic exhibits a nonzero fibre.
For \(c=(c_p)_p\) the two errors \(c^2-a,c^3-b\) have
sixth powers in \(\Delta E\), by \(t^6=\Delta\).
In particular, on making this one base change from
\(\ZZ[a,b]\) to the cusp \(k[v^2,v^3]\), the two
errors are nilpotent. Example~\ref{ib:affine-cusp}
then gives the two trivializing units on the cover.
The iteration that follows is needed to treat
all pairs, including those created by the extension.

\emph{Arbitrary coefficients.}
Starting with \(R\), make this faithfully flat extension
by base change simultaneously for every pair of elements,
taking the tensor product over the current ring. Repeat
countably many times and take the direct limit \(S\).
The possibly infinite tensor products are filtered
colimits over finite subsets. All maps remain faithfully
flat, since flatness passes to the limit and an equation
putting one in the extension of a proper ideal would
already hold at a finite stage. Every pair in
\(S_{\mathrm{red}}\) whose cube and square agree
lifts to a pair \(a,b\) at some stage. The next stage
supplies \(c\), and \(\Delta\) is nilpotent in \(S\).
Thus the two errors vanish in \(S_{\mathrm{red}}\).

Finally apply Traverso--Swan
\cite[I.3.11]{ib:kbook}. To see that
Lemma~\ref{ib:polynomial-line} suffices, first discard
nilpotents. Over an affine scheme a square-zero ideal
does not change the Picard group by the units sequence
and vanishing of higher cohomology of quasi-coherent
sheaves. This gives the same conclusion for any nil
ideal by taking the union of its finitely generated
subideals, which are nilpotent. Invertible modules
and their isomorphisms descend through filtered colimits
by finite presentation. For example, descend a projective
module and its dual by idempotent matrices. Descend also
the evaluation isomorphism of their tensor product with
the ring, together with its inverse.

In a seminormal ring every finitely generated
\(\ZZ\)-subalgebra is contained in a noetherian seminormal
subring. Indeed, starting from that subalgebra, adjoin
the common roots of pairs as above inside the given
ring, and iterate. Each adjunction gives an integral
extension inducing a homeomorphism on spectra with
unchanged residue fields. This follows by lying over
and uniqueness of the root in a field, where it is
either zero or \(b/a\). It persists for the union.
Thus the resulting reduced ring embeds in the product
of the fraction fields of the original irreducible
components. It lies in the normalization of the starting
ring, finite by \cite[Tags~0335 and 035S]{picard:Stacks},
so is itself finite over that ring. This proves the
assertion and permits passage to the filtered union in
the lemma. Evaluation at zero now gives the claimed
isomorphism. A finite cover by principal opens trivializes
the resulting line on \(S\). The product of the
corresponding localizations gives the final faithfully
flat extension.
\end{proof}

\begin{corollary}[The relative Picard sheaf of the affine line]\label{ib:affine-sheaf}
Over any scheme \(S\), every natural transformation
from the relative Picard presheaf of \(\mathbf A^1_S\)
to an algebraic space over \(S\) factors uniquely
through \(S\). The same holds for the associated fppf
sheaf. This sheaf is represented by an algebraic space
if and only if \(S\times_{\Spec\ZZ}\Spec\QQ\) is empty.
In that case it is the zero sheaf.
\end{corollary}

\begin{proof}
An algebraic space satisfies fpqc descent by Gabber's
theorem \cite[Proposition~66.17.1]{picard:Stacks}.
Thus on an affine test any image agrees with the image
of zero, since equality can be checked after the extension
in Theorem~\ref{ib:affine-fpqc}. Covering by affines gives
the assertion for arbitrary tests. The image of zero
over \(S\) gives the unique section inducing the map.
The same reasoning applies to maps from the fppf sheaf
by the universal property of sheafification. In particular
if the sheaf itself is an algebraic space, apply this to
its identity. The sheaf must be zero.

If there is a point with residue field \(k\) of
characteristic zero, use the test \(\Spec k[v^2,v^3]\)
over that point. The class in Example~\ref{ib:affine-cusp}
is nonzero after fppf sheafification, since equality
of two presheaf sections in the sheaf is equivalent to
their local equality.

In the other direction let \(\Spec R\) be an affine
test with \(R\otimes\QQ=0\). Some positive integer is
zero in \(R\), so by the Chinese remainder theorem we
can work on factors where a prime \(p\) is nilpotent.
Apply \cite[Corollary~3.4]{ib:sheared-witt}. Adjoin a
\(p\)-th root of each element by a monic equation,
repeat for the enlarged rings and pass to the union.
Its reduction is perfect of characteristic \(p\), hence
seminormal. Indeed if \(a^3=b^2\), write \(p=2i+3j\)
with \(i,j\geq0\). The \(p\)-th root of \(a^ib^j\)
has square \(a\) and cube \(b\), by Frobenius injectivity.
The given relative line is therefore pulled back from
its value at zero. This isomorphism descends to a finite
tower of the adjunctions, since only finitely many
coefficients occur, each depending on finitely many earlier
ones. Such a tower is a finite free cover. This proves
fppf local vanishing.
\end{proof}

For the original presheaf over \(\mathbf C\) with
scheme targets, the factorization answers the question
in \cite{ib:affine-question}. The arguments there by
Florian Adler and Nuno Hultberg also explain why passing
to reduced tests alone would be insufficient. Over a
noetherian local ring, two maps to a scheme agreeing
on every infinitesimal neighbourhood of the closed point agree
everywhere. They land in a common affine neighbourhood
of its image and one applies the Krull intersection
theorem. The relative line is trivial on all these
neighbourhoods by the nilpotent calculation over affines.
In particular even this system of tests would miss the
nonzero fppf class over the completed cusp.

Finally, Drinfeld's formulation in
\cite[Proposition~3.2 and question after Corollary~3.4]{ib:sheared-witt}
retains the \emph{trivialization} on the zero section.
The trivial such object has automorphism group
\[
  \widehat W_{\mathrm{big}}(R)
    =\ker\bigl(R[w]^\times\to R^\times\bigr)
    =1+w\sqrt{(0)}[w].
\]
The last equality follows by reducing modulo every prime
and by nilpotence of a finitely generated nil ideal.
The sheaf of normalized frames of any such line is
therefore a torsor under this group in the fpqc topology.
Indeed a frame after faithfully flat extension can be
normalized by dividing by its value at zero. Conversely
a torsor glues copies of the trivial object with its
chosen frame at zero, by faithfully flat descent for
invertible modules. These constructions are inverse,
including on morphisms. Thus the equivalence of groupoids
extends to arbitrary rings, whereas the fppf local
triviality in Corollary~3.4 requires a restriction.
In particular the distinction concerns the topology
on the \emph{coefficient} scheme, even though the
objects being trivialized are lines on its affine line.

\subsection{Divisors with proper support on a line bundle}

We now remove the vertex. On scan~185 of cote~57 the first
operation after removal is ordinary localization there. A
divisor which disappears under this localization need not
be empty on the punctured cone. Grothendieck takes its
closure in the projective cone to give it proper support.
The following calculation supplies the degree asserted on
scan~188, including for a singular support
\cite[scans~185--188]{ib:montpellier57},
\cite[scans~186--188, especially the note on rank]{ib:57-cones}.

\begin{lemma}[A divisor finite over the base]\label{ib:cone-proper}
Let \(X\) be a normal integral variety, \(M\) a line
bundle, \(p:E=\operatorname{Tot}(M)\to X\) its projection
and \(g\) its zero section. If a prime divisor \(D\) on
\(E\) is proper over \(X\), it is finite surjective over
\(X\) of some generic degree \(d\), and
\[
           D\sim d\,g(X),\qquad \OO_E(D)\simeq p^*M^d .
\]
In particular it is Cartier and is principal on
\(E\setminus g(X)\).
\end{lemma}

\begin{proof}
The morphism \(h:D\to X\) is both affine and proper,
hence finite. Equality of dimensions gives surjectivity.
For the square on scan~187 set \(E'=D\times_X E\).
The graph \(q:D\to E'\) is the tautological section
specified by the immersion \(D\hookrightarrow E\).
Its composite with \(h':E'\to E\) is that immersion.
The target at this point on the leaf is written \(X\).
The projection onto \(X\) gives \(h\), which can have
degree greater than one.

Write \(g'\) for the zero section on \(E'\).
In each frame the graph and \(g'\) have equations
\(w-u=0\) and \(w=0\), where \(u\) is the coordinate
of \(q\). These equations transform alike, and the ratio
\((w-u)/w\) is a rational function on \(E'\). Both
equations are monic, hence regular even when the base
of this new bundle is singular. Their cycles occur with
multiplicity one, as can be checked over \(k(D)\).
Push this principal divisor along \(h'\). Its pushforward
is the principal divisor of the field norm
\cite[Lemma~42.18.1]{picard:Stacks}. The graph maps
isomorphically to \(D\), while \(g'(D)\) has degree \(d\)
over \(g(X)\). Thus \(D-dg(X)\) is principal. The
tautological vector cuts out \(g(X)\) as the zero divisor
of a section of \(p^*M\). This proves the formula on all
of \(E\). In particular no extension of a divisor equality
from the regular part of \(D\) is needed.
\end{proof}

The remark about arbitrary rank in the margin of scan~188
does not specify a codimension. In rank \(r>1\) a prime
\emph{divisor} proper over \(X\) cannot occur, by finiteness
and dimension. There is a cycle version in codimension
\(r\). For any vector bundle \(E\) of rank \(r\) on an
integral variety \(X\), let \(Z\subset E\) be integral of
dimension \(\dim X\) and proper over \(X\). Then
\[
       [Z]=[k(Z):k(X)]\,[g(X)]
             \quad\text{in }\mathrm{CH}_{\dim X}(E).
\]
Indeed \(Z\to X\) is again finite surjective. For \(Z\)
different from the zero section, take the closure of
\[
       (z,t)\longmapsto(z,tz,t)
          \quad\text{in }(Z\times_X E)\times\mathbf P^1 .
\]
It is proper over \(E\), and over the affine parameter
line it is the closed graph, isomorphic to
\(Z\times\mathbf A^1\). On it \((t-1)/t\) has divisor
the difference of the fibres at one and zero. There
is no term at infinity. The map to its image in \(E\)
is generically finite, since over the generic point of
\(X\) the nonzero vector sweeps out a line and \(Z\) is
finite there. The same norm formula on this image gives
the stated rational equivalence. If \(Z=g(X)\) the
formula holds with degree one. Restricting to the
complement gives zero, exactly as for divisors.

\subsection{Two punctures before completion}

Put \(C^\times=C\setminus\{a\}\), \(A=\OO_{C,a}\) and
\(U_A=\Spec A\setminus\{a\}\). For this calculation we
can equally take the coordinate ring of any closed
embedding by a subspace of \(H^0(X,L)\). The ideal sheaf
argument above gives equality with \(R\) in all large
degrees. Thus on the complement of the vertex the same
two charts apply. At the vertex itself we will specify
when we need normality of the ring.

\begin{proposition}[The ordinary local comparison]\label{ib:ordinary-vertex}
Let \(X\) be normal integral projective of positive
dimension over \(k\), with \(\Gamma(X,\OO_X)=k\).
For \(L\) very ample and either cone just described,
pullback and restriction give isomorphisms
\[
\begin{array}{ccccc}
 \Pic(X)/\ZZ[L] &\xrightarrow{\ \sim\ }&\Pic(C^\times)
                          &\xrightarrow{\ \sim\ }&\Pic(U_A)\\
 \big\downarrow &&\big\downarrow &&\big\downarrow\\
 \operatorname{Cl}(X)/\ZZ[L]&\xrightarrow{\ \sim\ }&
 \operatorname{Cl}(C^\times)&\xrightarrow{\ \sim\ }&
 \operatorname{Cl}(U_A).
\end{array}
\]
The vertical maps are injective. For \(X\) locally
factorial they are isomorphisms. If \(A\) is normal,
the last lower group is \(\operatorname{Cl}(A)\).
\end{proposition}

\begin{proof}
Write \(q:C^\times\to X\) for the projection. Use the
nonzero vectors of \(L\) in \(T_+\), or equivalently
the nonzero functionals in \(T_-\). This choice changes
the sign of the class of the multiplicative torsor and
preserves the subgroup generated by it. The first arrow
of the upper row is the calculation of
\cite[scan~185]{ib:montpellier57} for regular \(X\), in
the normal form of \cite[\S81]{ib:lefs-study}.
Over each affine frame Proposition~\ref{ib:laurent}
identifies line bundles on the inverse image with
pullbacks. A line bundle upstairs can thus be trivialized
on such inverse images after refinement. On a nonempty
overlap a unit in the fibre coordinate is a base unit
times an integral power of the coordinate. This follows
over the function field by comparing highest and lowest
degrees, then over the open by invertibility. The exponents
form a cocycle of integers. It is a coboundary since all
the nonempty opens and their finite intersections contain
the generic point. Changing the frames by these powers
leaves base units, giving surjectivity. For a line on \(X\)
whose pullback is trivial, a trivialization upstairs has
one common exponent in the local coordinates since the
transition units downstairs have degree zero. Removing
the corresponding power of the tautological trivialization
leaves a trivialization downstairs. This proves the kernel
assertion.

For the first arrow on Weil classes repeat the generic
fibre argument of Proposition~\ref{ib:laurent}. After
subtracting a principal divisor, every prime left is the
inverse image of a prime divisor downstairs with multiplicity
one. A rational function with vertical divisor is a unit
on the generic Laurent fibre, hence is \(b w^m\) in a
rational frame with \(b\in k(X)^\times\). The divisor of
the rational coordinate \(w\) is the pullback of the
negative of the divisor of the frame. This gives exactly
the same kernel. The inclusions of Cartier classes into
Weil classes on the two normal schemes identify the
first two vertical arrows.

Every prime divisor on \(U_A\) comes by restriction
from \(C^\times\). Indeed the primes of the cone ring
contained in the vertex ideal keep their heights under
localization. The function field is unchanged. The kernel
on Weil classes is therefore generated by the primes
whose closures in \(C\) miss \(a\). This also explains
the neighbourhood description on scan~185. A line
bundle and an isomorphism of lines on \(U_A\) descend
to some punctured neighbourhood. Use a finite cover by
principal opens from generators of the vertex ideal,
descend the finitely presented modules and the gluing
maps, and clear the finitely many denominators outside
that ideal, including those for the inverse maps.

Close each of the disappearing primes in the projective
cone. The closure still misses the vertex since the
affine cone is open. It lies in \(T_+\) and is proper
over \(X\), being proper over \(k\) with \(X\) separated.
Lemma~\ref{ib:cone-proper} with \(M=L\) shows that its
class vanishes on \(C^\times\). This proves the second
lower isomorphism.

It remains to check which classes are Cartier after
localization. Let a divisor on \(X\) have pullback Cartier
on \(U_A\). For any \(x\in X\) the generic point of the
fibre of \(q\) over \(x\) belongs to \(U_A\). In fact
its closure in \(C\) contains the vertex, by scaling
the fibre to zero. At that point the local map from
\(\OO_{X,x}\) is faithfully flat. The divisorial module
of the pullback is the pullback of the divisorial module
of \(X\). Locally this follows by adjoining a Laurent
variable, since flat extension preserves the double dual
of a finite module here and the assertion holds in
codimension one. Invertibility descends along this local
map. Thus the original divisor is Cartier at every \(x\).
This identifies the upper right group inside the lower
one, proving the last upper isomorphism.

Finally a normal \(A\) has dimension \(\dim X+1\geq2\),
so removing its closed point changes neither the prime
divisors nor the relations between them. For the full
ring normality follows also from \(R=\Gamma(T_-,\OO)\),
since \(T_-\) is normal integral and its global ring is
the intersection of its local rings in the function field.
\end{proof}

In particular the identification with the divisor class
group on scans~188--189 uses the regularity of \(X\)
still in force on scan~185 and normality at the vertex.
For an arbitrary normal local ring only the Cartier
classes on the puncture enter the Picard calculation.
Compare \cite[\S3.1, pp.~466--467]{ib:kollar-loc}.
On scan~190 it is the class of the exceptional divisor
on the \emph{blow-up} which must be divided out. With
\(T_-\) above the affine cone its restriction to \(X\)
is \(L^{-1}\). Using the Picard group of the projective
cone itself in this quotient would already have lost the
whole \(\Pic(X)\) summand.

\subsection{The units and the morphisms of lines}\label{ib:cone-units}

On scan~66 of cote~58 the sequence with supports contains
one unstarred \(H^1(X,\OO_X)\) among groups with
multiplicative coefficients. A separate line on that
sheet has the additive vanishing as well. Following
\cite[N58--N59]{ib:58-reading} and
\cite[\S\S123--125]{ib:lefs-study}, we separate the two
calculations. Write \(S=\Spec B\) for a local scheme,
\(x\) for its closed point and \(V=S\setminus\{x\}\).
The inclusion \(J\subset A\subseteq B\)
and the quotients lower on the same sheet also suggest a
conductor square. For the calculation on a proper curve and the
two genus formulas there see Section~\ref{ib:curve-normalization},
especially \eqref{ib:curve-genus} and
Proposition~\ref{ib:curve-units}.
Locality is an assumption in the following interpretation
of \cite[scan~66]{ib:montpellier58}.

With \(G=\OO_S^\times\) on the Zariski site the support
sequence \cite[I, \S2]{ib:sga2} reads
\[
\begin{aligned}
 1\longrightarrow H^0_x(S,G)\longrightarrow B^\times
 &\longrightarrow \Gamma(V,G)\longrightarrow H^1_x(S,G)\\
 &\longrightarrow \Pic(S)\longrightarrow\Pic(V)
 \longrightarrow H^2_x(S,G)\longrightarrow H^2(S,G).
\end{aligned}
\]
The term following \(H^1_x\) is \(H^1(S,G)\). Every
open neighbourhood of \(x\) is \(S\), so global sections
on \(S\) are the exact stalk functor at \(x\). In
particular \(\Pic(S)=H^2(S,G)=0\), and
\[
       \Pic(V)\simeq H^2_x(S,G).
\]
The separate \(H^1(S,\OO_S)=0\) holds already by
affineness. It gives no such identification with the
group of line bundles.

For a noetherian local ring \(B\), parafactoriality
requires an equivalence on restriction to \(V\) of
the categories of lines with \emph{all} homomorphisms
\cite[XI.3.1--5]{ib:sga2},
\cite[IV.21.13.7--9, pp.~316--317]{ib:egaiv4}.
Since lines on \(S\) are free, essential surjectivity
means \(\Pic V=0\), and full faithfulness means
\(B=\Gamma(V,\OO_V)\). The latter equality is equivalent
to depth at least two by the additive support sequence,
whose kernel and cokernel here are \(H^0_x(S,\OO_S)\)
and \(H^1_x(S,\OO_S)\). This is where the additive
calculation enters.

A noetherian factorial local domain of dimension at
least two is normal, hence has this depth. A divisor of
a rational section of a line on \(V\) extends as a Weil
divisor by closure and is principal by factoriality.
Thus \(B\) is parafactorial. For \(B=k[[t]]\), both
Picard groups vanish but multiplication by \(1/t\)
on the puncture does not extend. Compare
\cite[Chapter~9, \emph{Parafactoriality and its dimension boundary}]{ib:tomeIA}
and \cite[\emph{A line bundle around a missing point}]{ib:booki}.

The heading on scan~32 includes quasi-factorial rings.
Neither it nor the diagram on scan~66 specifies the
intermediate condition in the implication to
parafactoriality, or the two conditions numbered one
and zero \cite[scans~32 and 66]{ib:montpellier58}.
There is a direct test of one possible reading.
For the second Veronese ring
\(k[s^2,st,t^2]\) localized at its vertex,
Proposition~\ref{ib:ordinary-vertex} gives
\[
        \operatorname{Cl}(B)=\Pic(V)
          =\Pic(\mathbf P^1)/\ZZ[\OO(2)]
          \simeq\ZZ/2\ZZ .
\]
Normality follows by the same grading argument as in
Example~\ref{ib:cone-cusp}. Every Weil divisor thus
has a positive multiple Cartier, so the ring is
\(\mathbf Q\)-factorial in the usual sense. The puncture
still carries a nontrivial line. This interpretation
would not give the second implication on scan~66.
The intended hierarchy remains undetermined.

The calculation with powers in the margin of scan~65
has a related qualification. In a ring an element whose
\(m\)-th power is a unit is itself a unit for \(m>0\).
For a rational function on a normal integral scheme
whose \(m\)-th power is a regular unit, apply integral
closedness to the function and its inverse. In particular
if \(g^m=u f^n\) with \(u\) a unit and \(n=mk\), it
applies to \(g/f^k\). The divisibility is automatic
if at some prime divisor \(f\) has order one, by taking
orders there. It is not automatic for arbitrary \(f\).
Already \(g=t,\ f=t^2,\ m=2,\ n=1\) on a trait show the
distinction. Nor does an arbitrary domain suffice for
the assertion about rational functions. In characteristic
two the square of \(1+t\) is a unit of
\(k[t^2,t^3]_{(t^2,t^3)}\), though \(1+t\) is absent
from that ring, as reduction modulo \(t^2\) in its
normalization shows.

\subsection{The vertex over a base}

The calculation recurs on \cite[scan~220]{ib:montpellier57},
now with \(f:X\to S\) projective over a locally noetherian
scheme and \(f_*\OO_X=\OO_S\). There are two points to
settle before applying it to the example on the next leaf.
The displayed affine spectrum has to be distinguished
from the projective scheme of a graded algebra, as on
scan~65 of cote~58. More importantly the vertex is now
a copy of \(S\). See \cite[scans~220--221]{ib:57-cones}
and \cite[\emph{Quadrics and their rulings}]{ib:booki}.

\begin{proposition}[The relative cone]\label{ib:base-vertex}
Let \(L\) be relatively very ample and take
\(\mathcal R=\bigoplus_{n\geq0} f_*L^n\) and
\(h:Y=\Proj_S\mathcal R[z]\to S\). Then
\[
  \Pic(S)\oplus H^0(S,\underline{\ZZ})
       \xrightarrow{\ \sim\ }\Pic(Y),\qquad
  (N,n)\longmapsto h^*N\otimes\OO_Y(n).
\]
Here \(n\) is locally constant. The same proof works
for a cone of a given embedding if the contraction has
direct image of its structure sheaf equal to \(\OO_Y\).
\end{proposition}

\begin{proof}
Over affine opens of \(S\) use the charts of
Proposition~\ref{ib:projective-cone}. The same eventual
equality of graded pieces follows from the relative
embedding and Serre vanishing there. The functions on
the negative bundle are exactly the sections of
\(\mathcal R\), by quasi-compactness and separatedness
of \(f\). Thus the contraction
\(g:P=\mathbf P_X(\OO_X\oplus L)\to Y\) has
\(g_*\OO_P=\OO_Y\). It follows that \(g^*\) on finite
locally free modules is fully faithful by applying the
projection formula to their sheaves of homomorphisms,
as suggested by the correction on scan~220. Compare
\cite[Lemma~2.7]{ib:kleiman}.

The fibre degrees over \(X\) are locally constant
and descend uniquely to \(S\). Indeed open and closed
pieces of \(X\) correspond to idempotents, which descend
by \(f_*\OO_X=\OO_S\), and \(f\) is surjective by
properness and that same equality. With \(\pi:P\to X\)
write \(g^*B=\pi^*F\otimes\OO_P(n)\) for \(B\in\Pic Y\).
On the contracted section this says
\[
                   F=f^*v^*B ,
\]
where \(v:S\to Y\) is the vertex section. This determines
\(B\) by full faithfulness, with \(N=v^*B\). Conversely
the displayed formula realizes every pair.
\end{proof}

Thus one gets the integer of scan~220 on a connected
base after taking out the lines from the base, or for
the absolute group if also \(\Pic(S)=0\). For a constant
cone over \(\mathbf P^1\), the vertex detects every twist
from \(\mathbf P^1\). Also degree-one generation of a given
coordinate ring alone cannot justify the asserted direct
image. Example~\ref{ib:cone-quartic} has that generation.

For the full cone over a field there is a further
consequence for the \emph{scheme} in the margin of
scan~221. The natural map
\[
 H^1(\overline C,\OO_{\overline C})\longrightarrow
 H^1(P,\OO_P)
\]
is injective by \eqref{ib:cone-push} and the beginning
of the Leray sequence. Restriction back along \(i_0\)
is an isomorphism from the right hand side to
\(H^1(X,\OO_X)\) by the cohomology of a projective
bundle. The composite factors through a point, so the
left hand side vanishes. The calculation of
Proposition~\ref{ib:projective-cone} persists over
every field extension by flat base change. Hence the
fppf Picard sheaf over \(k\) is the constant group
scheme \(\underline{\ZZ}\). Here is a direct argument
that the point calculation suffices in this case.

Given a line bundle in a family over a test scheme,
at any geometric point twist it back by its unique
hyperplane degree. On that fibre it is trivial and
has \(h^0=1,\ h^1=0\). The direct image near the
point is a line commuting with base change. Evaluation
is an isomorphism on the fibre, hence in a neighbourhood
of the fibre by Nakayama's lemma and properness.
These are the cohomology and base change steps of
\cite[Example~4.14]{ib:kleiman}. For an arbitrary
test scheme work locally and descend the finitely
presented data to a finitely generated base algebra
before applying them. Thus locally the original line
is a twist times a line from the base, and distinct
twists remain distinct on geometric fibres. Sheafifying
gives the assertion, including on nonreduced tests.
The vanishing is what justifies passing from the
group of geometric points to the constant scheme here.

\subsection{A closed part of the Picard scheme which is not proper}

On scan~221 a smooth quadric specializes to a cone.
The two rulings of the smooth geometric fibre give two
integers with a common hyperplane class. Only equal
pairs extend to the cone. This is the reverse change
in the number of degrees from the splitting of a conic
on scans~214--219. There two distinct extensions can
have the same generic class. See
Proposition~\ref{ib:split-conic} and
\cite[Example~4.14]{ib:kleiman}. Here some classes
have no extension at all.

\begin{example}[A degenerating quadric surface]\label{ib:cone-rulings}
Consider
\[
 S=\Spec\ZZ[\lambda],\qquad
 Q=V(x^2+y^2+z^2-\lambda t^2)\subset\mathbf P^3_S .
\]
Set \(S^\circ=D(2\lambda)\) and let \(D\to S^\circ\)
be the double cover \(d^2=-\lambda\). The relative
fppf Picard sheaf of \(Q/S\) is represented, as an
\(S\)-scheme, by
\[
         \coprod_{n\in\ZZ} S\quad\amalg\quad
         \coprod_{a<b,\ a,b\in\ZZ} D.
\]
Addition on \(S^\circ\) is componentwise in an ordering
of the rulings. The degree \(n\) from \(S\) corresponds
to \((n,n)\) there. Over every field of characteristic
different from two, each of the indicated copies of
\(D\) in the family over the parameter line is closed
and of finite type, and is not proper over that line.
\end{example}

\begin{proof}
We use the polynomial family so as to specify both
the trait and field cases of \cite[scan~221]{ib:montpellier57}
by base change. The second case on the leaf uses the
letter \(\xi\) where the complement of the first case
would refer to \(\lambda\)
\cite[scan~221]{ib:57-cones}. We calculate for the
actual parameter of the equation. For the distinctions
between a split surface, a nonsplit surface and a
diagonal form in characteristic two see also
\cite[\emph{Quadrics and their rulings}]{ib:booki}.

The equation is monic in \(x\), hence defines a flat
family by the graded free module description and
localization. Over every base the sequence of the
hypersurface, with ideal \(\OO(-2)\), gives direct
image \(\OO\) and vanishing higher direct images of
\(\OO_Q\) by projective space cohomology. In particular
the circled \(H^1=0\) holds throughout. By the evaluation
argument above, two actual lines with equal geometric
fibre class differ by a base line near that fibre.

In characteristic different from two at \(\lambda=0\)
the fibre is the projective cone over a smooth plane
conic. The coordinate ring is the full section ring
by the plane hypersurface sequence. Thus the hyperplane
generates its Picard group. Geometrically a ruling
through the vertex is not Cartier. Its restriction
away from the vertex cuts the base conic in a single
point, whereas all hyperplane powers have even degree
on that conic. In characteristic two every geometric
fibre is a double plane, since the quadratic form is
the square of a linear form. The ideal of the plane
in its double is square-zero and is \(\OO_{\mathbf P^2}(-1)\).
Its first and second cohomology vanish. The exact
sequence of units therefore identifies the Picard group
with that of the plane, again generated by the hyperplane.

On \(S^\circ\) adjoin \(i^2=-1,\ r^2=\lambda\) by
a finite \'etale cover. Write the equation as the
determinant of
\[
        \begin{pmatrix}
          x+i y & z+r t\\
          -z+r t & x-i y
        \end{pmatrix}.
\]
This linear change is invertible there. The Segre
parametrization identifies the quadric with
\(\mathbf P^1\times\mathbf P^1\). The two degrees
classify lines modulo base lines over a connected
test scheme by the projective bundle calculation.
Changing the sign of \(i\) transposes the matrix and
interchanges both rows and columns. Changing the sign
of \(r\) transposes it and conjugates by
\(\operatorname{diag}(1,-1)\). Each change exchanges
the two degrees. Their simultaneous change preserves
the ordering. Thus the ordering descends to exactly
the cover \(d=ir\). A diagonal pair descends by the
hyperplane line. Each unordered pair of distinct
integers gives a copy of the ordering cover.

This gives a map of the displayed disjoint union into
the Picard sheaf, since on the cover the pairs are
represented by the two factor twists and the indicated
classes agree on overlaps. The map is injective as
a sheaf. It is injective on geometric points and two
sections of this \'etale source over the same base
agree on an open wherever their values coincide.
For surjectivity one may first take an fppf cover to
represent the given class by a line. Over \(S^\circ\)
use the splitting cover. At any remaining point, the
fibre class is a hyperplane power. Comparing with this
power by evaluation gives equality modulo base lines
on an open neighbourhood, including all infinitesimal
directions. This proves representability and describes
the group law by descent. Each extra summand is open
and closed. Its image over a field of characteristic
different from two is the punctured parameter line,
which is not closed. This proves the properness assertion.
\end{proof}

There is still a difference between the two integers
in this sheaf and two actual ruling lines. Let \(B\)
be local with a chosen value of \(\lambda\). By
\cite[Theorem~2.5]{ib:kleiman}, \(\Pic(Q_B)\) injects
into the group of sections of the sheaf over \(B\).
Indeed if a line becomes a base line on a faithfully
flat cover, its direct image is invertible and the
evaluation map is an isomorphism by flat base change
and descent. Since \(B\) is local this line is trivial.
If \(2\lambda\) is a nonunit, only the hyperplane
powers occur. The same is true if \(2\lambda\) is a
unit but the ordering cover has no section.

Suppose now that \(2\lambda\) is a unit and that an
ordering has been chosen. Put \(F=Q_B\cap\{t=0\}\).
There is an isomorphism \(Q_B\simeq F\times_B F\)
taking \(F\) to the diagonal. Indeed on a splitting
cover the hyperplane \(t=0\) cuts out a smooth divisor
of type \((1,1)\). Its equation is a nonsingular
bilinear pairing, so each projection restricts to
an isomorphism on it. Use these two isomorphisms to
identify each factor with \(F\). On overlaps the two signs change simultaneously or
both are fixed, locally on each piece. In the first
case the two transposes cancel, leaving left and right
matrix multiplication. Thus the change acts separately
on the factors and cancels in each identification with
\(F\). This proves descent.

A class \((a,b)\) restricts to degree \(a+b\) on \(F\).
If \(F(B)\) is empty, this degree must be even. In fact
an odd degree could be twisted to one by the plane
hyperplane. A degree-one line on the conic identifies
it with the projective bundle of its rank-two module
of sections, as may be checked after splitting, and
that module is free over \(B\). Conversely the classes
\((2,0),(0,2)\) come from the plane hyperplanes on
the factors, and \((1,1)\) from \(Q_B\). They generate
all the pairs of even sum. When \(F\) has a section,
its Cartier divisor supplies degree one and every pair
occurs. For instance over \(\mathbf R\) with
\(\lambda=-1\), the ordering cover splits, yet the
plane conic has no real point. The Picard scheme has
both generators over \(\mathbf R\), while actual lines
give the subgroup of index two.

\section{Completion and henselization at the vertex}
\label{ib:formal-vertex}

Take a smooth plane quartic. In the punctured spectrum
of the local ring of its cone a class comes from the
quartic, modulo the hyperplane. After completion a copy
of the additive group of the field enters. It already
appears in the first neighbourhood of the exceptional
curve and persists on the puncture. It also occurs
over the henselization. The calculation on
\cite[scans~189--194]{ib:montpellier57} asks how to
detect the difference. Compare
\cite[\emph{A line bundle around a missing point}]{ib:booki}
for the quartic and \cite[\S\S77, 82]{ib:lefs-study}
for the distinction between the last arrows in the
cone diagrams.

We will use the theorem of existence for the proper
blow-up, and approximation for a quite different
comparison on the open. Danilov computes the class
group by passing to the exceptional divisor and its
successive neighbourhoods
\cite[\S2, p.~495, and \S\S3--4, p.~497]{ib:danilov68}.
In the notation of the manuscript this requires three
different spaces over the vertex. We keep track of the
maps, including the comparison for the Picard schemes
of the finite neighbourhoods.

\subsection{Base change and formal completion}

Keep \(X,L,C,a,A\) as in
Proposition~\ref{ib:ordinary-vertex}, and suppose now
that \(X\) is regular. Write \(E=T_-\) and \(J\)
for the ideal of the zero section in \(E\). If \(B\)
is \(A\), its henselization \(A^h\), or its completion
\(\widehat A\), let \(U_B\) denote the punctured spectrum
of \(B\) and put
\[
  Y_B=E\times_C\Spec B,\qquad
  E_n=(X,\OO_E/J^{n+1})\quad(n\geq0),\qquad
  \mathfrak E=E_{/X}.
\]
In particular the square on scan~189 uses the maps
\(E\to C\leftarrow\Spec A\). This is the order for
the fibre product, which appears with \(C\) and
\(\Spec A\) exchanged in the upper right corner there
\cite[scans~189--190]{ib:57-cones}. The blow-up commutes
with these flat base changes by the description by
powers of the ideal. On a frame the vertex ideal pulls
back to the principal ideal of the fibre coordinate.
Thus the exceptional divisor on each \(Y_B\) is \(X\),
and its neighbourhoods are the same \(E_n\), since the
Artinian local quotients of \(A\) are unchanged.
In particular
\[
     Y_{\widehat A}=Y_A\times_{\Spec A}\Spec\widehat A
     \quad\text{and}\quad
     (Y_{\widehat A})_{/X}\simeq\mathfrak E .
\]
The first space still has the open \(U_{\widehat A}\).
The second has underlying space \(X\). This distinction
is needed for the formal isomorphism on scan~190.

\Needspace{7\baselineskip}
\begin{proposition}[The exceptional divisor and its neighbourhoods]\label{ib:vertex-system}
With the indicated regularity assumption one has
\[
\begin{aligned}
 \Pic(U_{\widehat A})
   &\simeq \left(\varprojlim_n\Pic(E_n)\right)/\ZZ[L^{-1}],\\
 \Pic(U_A)&\simeq\Pic(X)/\ZZ[L].
\end{aligned}
\]
In the first line \(L^{-1}\) is pulled back from \(X\)
at every level. The natural map from the second group
to the first is split injective. The splitting is
restriction to \(E_0\) after extending over the blow-up
and passing to the indicated quotient.
\end{proposition}

\begin{proof}
The scheme \(E\) is regular. Localizing on \(C\)
preserves regularity. As \(A\) is essentially of finite
type over a field it is excellent. In particular
\(A\to\widehat A\) is flat with geometrically regular
fibres \cite[Definition~15.52.1 and \S15.54]{picard:Stacks}.
This property persists on passing to the finite type
charts of \(Y_A\). Each resulting local ring of
\(Y_{\widehat A}\) is regular by the local flat
criterion for regularity, applied to the base and
fibre. No smoothness assumption on the vertex is
implicit here. The exceptional divisor is integral,
and every component meets it by properness over the
local base. Disjointness of components of a regular
scheme makes \(Y_{\widehat A}\) integral. The same
reasoning applies to \(Y_A\).

A rational section of a line on the complement gives a
divisor whose closure is Cartier by regularity. Two
extensions differ by a multiple of the exceptional
divisor, by subtracting a principal divisor extending
their rational identification. Its line bundle is the
pullback of \(L^{-1}\), since the universal vector on
\(E\) cuts out the zero section. Its restriction there
has infinite order, as \(L\) is ample and \(X\) has
positive dimension. Thus we quotient by this same copy
of \(\ZZ\) on both sides. Compare
\cite[\S2, p.~495]{ib:danilov68} and
\cite[Example~4.1]{ib:kollar-loc}.

By properness over the complete noetherian ring
\(\widehat A\), Grothendieck's existence theorem
\cite[III.5.1.4--6]{ib:ega31} identifies lines on
\(Y_{\widehat A}\) with compatible lines on the
\(E_n\). Indeed the equivalence on coherent modules
preserves tensor products. A formal line and its
inverse therefore algebraize to inverse lines, by full
faithfulness. To pass to classes, use
\begin{equation}\label{ib:truncated-line}
   \OO_{E_n}=\OO_X\oplus L\oplus\cdots\oplus L^n
\end{equation}
with multiplication truncated after degree \(n\).
Every global unit at one level lifts to the next by
retaining its homogeneous terms. Its constant term
is already invertible. Hence isomorphisms between
levelwise isomorphic systems can be chosen compatibly,
adjusting a chosen isomorphism at each stage by a lifted
unit. Conversely, for a compatible sequence of classes
choose representatives and consecutive isomorphisms.
Their composites give the required system. This proves
the first formula.

The second formula is
Proposition~\ref{ib:ordinary-vertex}. A class from \(X\)
can be extended over both blow-ups by projection to \(X\).
The composite of pullback to the system and restriction
at level zero is the identity on \(\Pic X\), and takes
the exceptional class to the same class. This proves
the splitting and the inserted equivalence on scan~191.
\end{proof}

\subsection{The successive obstructions}

The conormal on scan~191 is \(J/J^2=L\). The normal
of the divisor has the opposite sign. We now calculate
the added classes from the positive twists alone. For
a \(k\)-algebra \(B\), in this calculation a variable
test algebra, put
\[
 K_n(B)=\ker\bigl(\Pic(E_n\times_k\Spec B)
                        \to\Pic(X\times_k\Spec B)\bigr).
\]
Write \(\mathbf V(W)\) for the additive group with
\(B\)-points \(W\otimes_k B\) for a finite-dimensional
\(k\)-space \(W\). Choose \(N\geq0\) so that both
\(H^1(X,L^n)\) and \(H^2(X,L^n)\) vanish for \(n>N\),
possible by Serre vanishing.

\begin{theorem}[The correction on completion]\label{ib:vertex-classes}
One has \(K_0=0\) and for \(n\geq1\) exact sequences
on affine tests
\[
 0\longrightarrow \mathbf V(H^1(X,L^n))
   \longrightarrow K_n\longrightarrow K_{n-1}
   \xrightarrow{\ \partial_n\ }\mathbf V(H^2(X,L^n)).
\]
In particular \(K_n\to K_{n-1}\) is an isomorphism for
\(n>N\). Each \(K_n\) is an affine geometrically connected
unipotent group scheme of finite type. There is a
canonical decomposition of groups
\[
   \Pic(U_{\widehat A})
      \simeq \Pic(U_A)\oplus K_N(k).
\]
For \(k\) of characteristic zero one has
\[
 K_N\simeq\prod_{n=1}^{N}\mathbf V(H^1(X,L^n)).
\]
For \(k\) of characteristic \(p>0\), multiplication by
\(p^e\) kills \(K_N\) whenever \(p^e>N\).
\end{theorem}

\begin{proof}
The group sequences over the field are the positive
layers of \cite[scans~191--193]{ib:montpellier57}.
Compare the theorem and corollary on
\cite[p.~497]{ib:danilov68} and the argument modulo
\(p\)-groups in \cite[Part C, local cone comparison]{ib:picard-study}.
To keep the assertion about connectedness separate from
one about abstract groups, take arbitrary affine tests.

The kernel of the map of unit sheaves at step \(n\) is
\(1+L^n_B\), with additive law because the last summand
in \eqref{ib:truncated-line} has square zero. Global units
still lift by the same calculation. The long exact
sequence now gives the asserted terms. In fact coherent
cohomology of \(L^n\) after tensoring by \(B\) is
\(H^i(X,L^n)\otimes_k B\), as one sees on a finite
affine cover with affine intersections. Pullback from
\(X_B\) splits off \(\Pic(X_B)\) compatibly at all levels.
In particular the obstruction on that whole summand is
zero. This proves exactness and stabilization. Together
with Proposition~\ref{ib:vertex-system} it also proves
the direct sum, since the divisor class belongs to the
split summand.

Inductively assume \(K_{n-1}\) represented by an affine
group of finite type. The natural obstruction is then a
morphism of group schemes. Its zero fibre \(Z\) is affine
of finite type. The universal element on \(Z\) has zero
obstruction, so it lifts over \(Z\) itself by exactness
on affine tests. Subtracting this lift identifies \(K_n\)
as a scheme over \(Z\) with
\[
                Z\times\mathbf V(H^1(X,L^n)).
\]
The lift need not respect the group law. This proves
representability inductively. Since the projection
onto \(Z\) is faithfully flat, this is an extension of
\(Z\) by a vector group. Use
\cite[6.45, Theorem~14.5 and Corollary~14.7]{ib:milne-groups}.
A subgroup of a unipotent group is unipotent by
restricting a faithful unitriangular representation.
Thus \(Z\) is unipotent by induction. In any nonzero
finite dimensional representation of \(K_n\), the
invariants of the vector kernel are nonzero. They are
stable and the action on them descends to \(Z\).
Taking \(Z\)-invariants gives a nonzero invariant of
\(K_n\). This proves unipotence without a reducedness
hypothesis on \(Z\).

For connectedness use the endomorphism of the truncated
algebra multiplying the summand \(L^j\) by \(t^j\).
Pullback defines a morphism
\(\mathbf A^1\times K_n\to K_n\). It is the identity
at one and sends every point to zero at zero. Over an
algebraic closure each closed point is thus in the
identity component. This proves geometric connectedness.
It does not prove smoothness.

Finally \(K_n(B)\) is also \(H^1\) of the multiplicative
sheaf \(1+J_B/J_B^{n+1}\) on \(X_B\), by the split
projection of the unit sheaves to \(\OO_{X_B}^\times\).
In characteristic zero the finite logarithm identifies
this sheaf with its additive ideal. Taking cohomology
gives the product formula. In characteristic \(p\),
\((1+u)^{p^e}=1+u^{p^e}\) is one if \(p^e>n\).
This gives the stated uniform bound on all tests,
including nonreduced ones.
\end{proof}

In particular the sufficient condition on scan~192
holds in every dimension. If \(H^1(X,L^n)=0\) for all
positive \(n\), no additional class occurs. The logarithm
makes this necessary in characteristic zero as well.
In every characteristic it is necessary for \(K_N\)
to be the trivial \emph{scheme}, since the tangent
space at its identity is
\(\bigoplus_{n=1}^N H^1(X,L^n)\). To see this, reduce
from the dual numbers to \(k\) on \(E_N\) and on \(X\).
Units lift constantly, so the first-order kernels are
the respective \(H^1\)'s of the structure sheaves.
Take the kernel of projection to the degree-zero piece.
In positive characteristic this tangent calculation
alone cannot prove necessity for bijectivity of the
map on abstract groups.

\subsection{The component group and the first plane example}

Consider first the schemes which the exceptional divisor
itself supplies. Over an algebraically closed field the
comparison in \cite[scan~193]{ib:montpellier57} for
these schemes has a simple description in any dimension.
Indeed pullback from \(X\) gives
\[
  \mathbf{Pic}_{E_N/k}=\mathbf{Pic}_{X/k}\times K_N .
\]
This follows already on the presheaves of classes on
affine tests, before passage to the fppf sheaves. Classes
from the test scheme map into the first factor and the
second factor is already a sheaf. Here the projective
Picard scheme of \(X\) exists by
\cite[Theorem~3.1]{ib:fga232}.
To quotient either scheme by \(\ZZ[L]\), choose one
component in each orbit of components. Translation by
\(L\) acts freely on components. Indeed on a fixed
integral curve in \(X\) the degree is constant on a
component and increases by a positive integer under
this translation. The disjoint union of the chosen
components therefore represents the quotient. Locally
on the test scheme one translates into the representative
component by a unique integer. These translations are
compatible on overlaps, which proves the assertion and
transports the group law to the union.

Consequently the two quotients have group of components
\(\NS(X)/\ZZ[L]\). Their identity components are
\(\mathbf{Pic}^0_{X/k}\) and
\(\mathbf{Pic}^0_{X/k}\times K_N\), respectively.
The map on \(k\)-points is the map on punctured Picard
groups of Proposition~\ref{ib:vertex-system}.
This gives a meaning to the comparison modulo the
connected component on the sheet. The functor which
deforms a line on the puncture itself requires a
separate calculation.

\begin{corollary}[Cones over curves]\label{ib:plane-degree}
Suppose \(X\) is a smooth geometrically integral
projective curve and \(d=\deg L\). Then \(K_N\) is
smooth with
\[
       \dim K_N=\sum_{n\ge1}h^1(X,L^n).
\]
The map \(\Pic(U_A)\to\Pic(U_{\widehat A})\) is
bijective if and only if all these summands vanish.
For a smooth plane curve with the plane embedding one
has
\[
       \dim K_N=\binom{d-1}{3}.
\]
Thus the comparison fails from degree four onwards.
The geometric component group in the preceding
description is \(\ZZ/d\ZZ\).
\end{corollary}

\begin{proof}
Here \(H^2(X,L^n)=0\) at every step
\cite[Proposition~6]{ib:danilov68}. Thus each projection
has the whole preceding group as image. The product
description in the proof of Theorem~\ref{ib:vertex-classes}
shows by induction that the underlying scheme is an
affine space of the indicated dimension. Positive
dimension gives more than one rational point over
\emph{any} field. Geometrically the degree map has
kernel the Jacobian and image \(\ZZ\). For instance
in large degree each fibre is the image of the
corresponding symmetric power by Riemann--Roch, hence
is connected. Translation by a point of the curve over
the algebraic closure carries the conclusion to all
degrees. Now divide by the class of degree \(d\).

The test on scan~192 is immediate from
\[
     h^1(X,L)=g-1-d+h^0(X,L).
\]
In particular \(d<g-1\) suffices for failure. For
the plane this gives \(d\geq6\), since
\(g-1=d(d-3)/2\). To decide the two intervening
degrees use adjunction and duality, as suggested by
the quartic in \cite[\emph{A line bundle around a missing
point}]{ib:booki}. Now
\[
     h^1(X,L^n)=h^0(X,\OO_X(d-3-n)).
\]
For \(n\geq1\) the degree on the right is below \(d\),
so these sections are exactly plane forms of that
degree. Indeed in the restriction sequence the kernel
on global sections vanishes and the intervening
\(H^1\) on the plane vanishes as well. Summing gives
\(\sum_{j=0}^{d-4}\binom{j+2}{2}=\binom{d-1}{3}\),
with zero for an empty sum. In degree four only
\(H^1(X,L)\simeq k\) remains, so the additional group
is \(\mathbf G_a\), also in positive characteristic.
\end{proof}

Thus in the curve example the added group is exactly
the smooth connected unipotent part of the second
identity component. A smooth connected unipotent group
has zero image in the Jacobian, since its image would
be both affine and proper, hence finite, and also
smooth and connected. This accounts for the second
qualification on scan~193
\cite[scans~192--194]{ib:57-cones}. Even in higher
dimension the exponent in
Theorem~\ref{ib:vertex-classes} controls the cokernel
on abstract groups in positive characteristic. It
does not require a separate bound for each class.

For comparison, if \(X\) is a smooth complete
intersection of dimension at least two with the
given embedding, then \(H^1(X,L^n)=0\) for every
integer \(n\) \cite[Proposition~7]{ib:danilov68}.
Indeed start with the vanishing of intermediate
cohomology on projective space and cut successively
by the equations in a regular sequence. For an
equation of degree \(b\), the two outside groups
bounding degree \(i\) on the section are the old
groups of degrees \(i,i+1\), with twists \(n,n-b\).
Both are intermediate if \(0<i<\dim X_{\rm section}\).
Here the comparison is an isomorphism even if some
of the obstruction spaces \(H^2(X,L^n)\) are large.

\subsection{Which arrow is an isomorphism?}

The question in \cite[scan~194]{ib:montpellier57}
concerns the \emph{second} arrow of
\[
  \Pic(U_A)\longrightarrow\Pic(U_{A^h})
              \longrightarrow\Pic(U_{\widehat A}).
\]
It has an affirmative answer far beyond the case of
the surface singularity on that page. The input is
Elkik's approximation theorem. We give the argument
for lines, to explain why an approximation modulo
a power gives an actual isomorphism on the puncture.
Compare \cite[III, \S1, Theorem~3, Lemma~5 and the
corollaries on p.~573]{ib:elkik} and
\cite[Part C, (C.1)]{ib:picard-study}.

\begin{theorem}[Elkik]\label{ib:elkik-open}
Let \((D,I)\) be a noetherian henselian pair,
\(F=\widehat D\) its \(I\)-adic completion and
\(V=\Spec D\setminus V(I)\). Then
\[
             \Pic(V)\xrightarrow{\ \sim\ }
                 \Pic(V\times_D\Spec F).
\]
\end{theorem}

\begin{proof}
Write \(V'\) for the open on the right. We may assume
\(V\) nonempty. We use \cite[II, Theorem~2 bis,
p.~560]{ib:elkik} in this form. For a finite type affine
\(D\)-scheme and an open in it smooth over \(D\),
suppose a section over \(F\) takes \(V'\) into that
open. For every \(n\) there is a section over \(D\)
agreeing modulo \(I^n\) and taking \(V\) into the same
open. No smoothness over the closed set is required.

First suppose that a line \(P\) on \(V\) becomes
trivial on \(V'\). Set \(G=\Gamma(V,P)\). By a finite
principal cover of \(V\) and flatness,
\(G\otimes_D F=\Gamma(V',P_F)\).
Choose a finite submodule \(M\subset G\) extending
\(P\). Indeed the direct image on the affine scheme
is quasi-coherent and one can clear denominators for
a finite set of generators on each member of the cover.
Enlarge \(M\) so that \(M\otimes F\) contains a
trivializing section \(e\) on \(V'\), using a finite
tensor expression for \(e\). Then
\[
      I^a(M\otimes F)\subset Fe\subset M\otimes F
\]
for some \(a\), since the finite quotient is supported
on \(V(IF)\). Thus \(Fe\) is the completion of a
submodule \(M_0\subset M\). Take the inverse image of
its reduction in \(M/I^aM\). In particular \(M_0\)
still extends \(P\).

The annihilator of \(e\) is exactly the kernel of
\(F\to\Gamma(V',\OO)\), hence is the extension of
\(H=\ker(D\to\Gamma(V,\OO))\) by flat base change.
Thus \(M_0\) and \(D/H\) have isomorphic completions.
For finite modules this implies an isomorphism here.
Indeed Hom commutes with the flat base change, so one
can lift the completed isomorphism modulo \(I\) to a
map over \(D\), and likewise in the reverse direction.
Both maps are onto by Nakayama since \(I\) lies in the
Jacobson radical. A surjective endomorphism of a
noetherian module is invertible, by stabilization of
the kernels of its powers. The composites thus give
the assertion. Restriction to \(V\) proves injectivity.

For surjectivity extend a line on \(V'\) to a finite
module on \(\Spec F\) as above and present it by a
matrix \(L:F^b\to F^q\), \(q\geq1\). On \(V'\) this
matrix has constant rank \(q-1\) in the scheme sense.
Locally it reduces by row and column operations to an
identity block and zeros, since the cokernel is free
of rank one. Write \(f(L)\) for the list of all
\(q\)-minors, possibly empty. Then \(I^a f(L)=0\) for
some \(a\). Over \(D\) take the scheme of matrices \(T\)
with equations \(I^a f(T)=0\), using finite generators
of \(I^a\). Over \(V\), where these are just the
maximal-minor equations, take the open on which some
\((q-1)\)-minor is a unit. The empty minor equals one.
This open is smooth over \(D\). After inverting the
minor the equations solve for the last row outside
its block by subtracting a linear combination of the
other rows. Elkik therefore gives a matrix over \(D\)
of the same rank on \(V\), as close to \(L\) as desired.

It remains to show that close enough really suffices.
Here is the finite determinacy argument for this rank,
following \cite[III, Lemma~5, pp.~570--573]{ib:elkik}.
Work over \(F\) and use \(I\) also for \(IF\). In the
module \(M\) of matrices of the given size set
\[
 K=\ker(df_L:M\to F^s),\qquad
 T=\operatorname{im}\bigl((P,Q)\mapsto PL+LQ\bigr),
\]
where \(s\) is the number of minors and \(P,Q\) are
square of sizes \(q,b\). On \(V'\) the two submodules
agree. In block form the derivative tests exactly
the entries outside both the identity rows and the
identity columns. All the remaining entries are
obtained by row and column operations to first order.
Hence \(I^c K\subset T\) for some \(c\).

Write the approximating matrix over \(F\) as \(L+B\)
with \(B\in I^n M\). Then \(f(L+B)-f(L)\) vanishes
on \(V'\) and lies in \(I^n F^s\). For all sufficiently
large \(n\) this difference is zero. Indeed the
\(I\)-power torsion of \(F^s\) is killed by a fixed
power and its intersection with \(I^n F^s\) vanishes
eventually by Artin--Rees. Taylor expansion gives
\(df_L(B)\in I^{2n}F^s\). Applying Artin--Rees to
\(\operatorname{im}(df_L)\subset F^s\) gives
\[
      B=B_0+B_1,\qquad B_0\in K,\quad
      B_1\in I^{2n-u}M
\]
for a fixed \(u\). In fact the derivative belongs to
\(I^{2n-u}\operatorname{im}(df_L)\) and we lift it
there. For \(n\geq u\), Artin--Rees for \(K\subset M\)
gives \(B_0\in I^{n-v}K\) with \(v\) fixed. Thus, for
\(n\geq v+c\), we have
\[
          B_0=PL+LQ,\qquad
          P,Q\equiv0\pmod{I^{n-v-c}} .
\]
Multiply \(L+B\) on the left and right by \(1-P\)
and \(1-Q\). For \(n\) large these are invertible,
and the result differs from \(L\) by a matrix in
\(I^{2n-w}M\), where \(w=\max(u,2v+2c)\). The rank
condition on the open persists. All the constants
concern the fixed \(L\) and fixed modules. Starting
above the bounds and \(w\), iterate with \(2n-w\)
in place of \(n\). The orders tend to infinity and
the two products converge to invertible matrices by
completeness. The resulting equality identifies the
completed cokernels. The approximating cokernel on
\(V\) is a line and pulls back to the given line, as
required.
\end{proof}

Apply the theorem to \(A^h\) with its maximal ideal.
The pointed \'etale neighbourhoods defining \(A^h\)
have the same Artinian quotients at the chosen point,
so its completion is \(\widehat A\). Consequently all
the extra classes of Corollary~\ref{ib:plane-degree}
already occur on the henselian puncture. A failure of
the first map to be onto says something about the
natural comparison. An abstract isomorphism unrelated
to that comparison is a separate question.

\begin{example}[A new divisor class after henselization]\label{ib:node-hensel}
There is a reason for keeping the cone hypothesis
in the comparison modulo \(p\)-groups. Consider the
example of \cite[Part C, (C.2)]{ib:picard-study}
over an algebraically closed field of characteristic
three,
\[
   A=\left(k[x,y,z,t]/(xy-z^2-t^2(1+t))\right)_{(x,y,z,t)}.
\]
It is a domain by primitivity and linearity in \(y\).
The partial derivatives cut out just the closed point
set-theoretically in this local scheme. Thus the
hypersurface is normal by the depth criterion, with
regular puncture. The ideal \((x)\) is prime since
\(1+t\) has odd order at \(-1\) in \(k(t)\), so
\(z^2+t^2(1+t)\) is irreducible. Inverting \(x\)
gives a localization of \(k[x,x^{-1},z,t]\).
Any divisor is then principal away from \((x)\), and
subtracting that principal divisor leaves a multiple
of the divisor of \(x\). Hence \(\Pic(U_A)=0\).

In the completion let \(s^2=1+t\) with \(s\equiv1\)
at the closed point, and take \(i^2=-1\) in \(k\).
The linear parts of \(u=z-its\), \(v=z+its\) are
independent. Solving degree by degree with the same
invertible linear matrix identifies
\[
       \widehat A=k[[x,y,u,v]]/(xy-uv).
\]
This is the completed cone of the Segre surface
\(\mathbf P^1\times\mathbf P^1\). Its Picard group
on the puncture is \(\ZZ^2/\ZZ(1,1)=\ZZ\), by the
projective bundle formula, the complete intersection
calculation and Proposition~\ref{ib:vertex-system}.
The plane \(x=u=0\) lies over a ruling and gives a
generator. By Theorem~\ref{ib:elkik-open} the arrows
on classes are therefore
\[
         0\longrightarrow\ZZ\xrightarrow{\ \sim\ }\ZZ.
\]
Depth three gives \(H^1(U_A,\OO)=0\), and likewise
after henselization and completion. There is no
positive dimensional connected group with this
tangent space to absorb the extra integer. This rules
out extending the cone calculation to arbitrary local
rings by simply taking the Picard groups of the
three opens. It places no such extension in the
manuscript, where scan~193 continues the discussion
of the cone.
\end{example}

\subsection{Families on the puncture}

There are two ways to vary the bundle, and they
measure different parts of the preceding answer.
In the local Picard functor of Boutot
\cite[Introduction, Theorem~1 and the preceding
definition]{ib:boutot}, \cite[3.3 and 3.5]{ib:kollar-loc},
let \((D,\mathfrak m,k)\) be a noetherian local
\(k\)-algebra with residue map the identity on \(k\).
For a \(k\)-algebra \(B\) take
\[
  D_B^h=(D\otimes_k B)^h_{\mathfrak m(D\otimes_k B)},
  \qquad
  V_D(B)=\Spec D_B^h\setminus V(\mathfrak m D_B^h).
\]
Here one henselizes along the \emph{whole} copy of
\(\Spec B\). The \'etale sheaf associated to
\(B\mapsto\Pic(V_D(B))\) is
\(\mathbf{Pic}^{\mathrm{loc}}_{D/k}\).
For depth at least two the unit is representable by
a closed immersion of finite presentation. If also
\(H^1(U_D,\OO)\) is finite dimensional over \(k\),
Boutot's representability theorem gives a group scheme
locally of finite type with this vector space as tangent
space. Here \(U_D\) denotes the ordinary puncture.

By contrast the families in ordinary algebraic
equivalence live on \(U_D\times_k T\), for smooth
connected parameter curves \(T\). The differences
of fibres at pairs of rational points generate
\(\Pic(U_D)_{\rm alg}\). Compare
\cite[18.18, 18.24--25 and 19.12]{ib:iib-local} and
\cite[\S4, pp.~6--7]{ib:ordinary-jac}. Even for a
henselian domain \(D\) the bases already differ
for \(T=\mathbf A^1\). If \(0\ne a\in\mathfrak m\),
the function \(1-at\) is a unit after henselization
along \(\mathfrak m D[t]\). On the ordinary product
its zero scheme is \(\Spec D[1/a]\), nonempty and
entirely over the puncture. This is the test of
\cite[18.25]{ib:iib-local}.

\begin{proposition}[Completion in families]\label{ib:parameter-completion}
For every \(D\) as above and every \(B\), the maps
\[
   \Pic(V_D(B))\longrightarrow\Pic(V_{D^h}(B))
       \longrightarrow\Pic(V_{\widehat D}(B))
\]
are isomorphisms. This applies before sheafification.
\end{proposition}

\begin{proof}
Use the common completion argument of
\cite[18.24]{ib:iib-local}. For \(B\) of finite type
the three henselized tensor products are noetherian
and their completions are canonically
\[
       C_B=\varprojlim_r (D/\mathfrak m^r)\otimes_k B .
\]
Indeed the tensor products before henselization are
finite type over the respective noetherian rings.
Henselization of a noetherian pair preserves each
quotient by a power of its ideal and remains noetherian
\cite[15.12.2--4, Tag 0EM7]{picard:Stacks}. The
induced maps on completions are the identity in
these coordinates. Theorem~\ref{ib:elkik-open}
identifies each Picard group by pullback with that
on \(\Spec C_B\setminus V(\mathfrak m C_B)\).

For general \(B\) take a filtered union of finitely
generated subalgebras. Henselization commutes with
this colimit \cite[15.12.5]{picard:Stacks}. The open
at each stage has a finite cover by inverting the same
generators of \(\mathfrak m\). On this cover and its
intersections describe the lines by idempotent
matrices, their duals and the inverse isomorphisms
for the tensor products with the duals. These data,
the gluing maps and their inverses, and all their
equations descend to a finite stage. The same holds
for an isomorphism of two such lines. Thus each Picard
group is the filtered colimit of the corresponding
groups at finite stages, proving the claim.
\end{proof}

In particular the three functors agree. In the case
of \cite[18.18]{ib:iib-local}, where the ring is
excellent normal strictly henselian of dimension at
least three with algebraically closed coefficient
and residue field \(k\), one obtains the comparison
of represented groups there. The presheaf assertion
has no such dimension hypothesis. Over algebraically
closed \(k\) sheafification leaves the value at \(k\)
unchanged, since \'etale covers of the point split.
This value is \(\Pic(U_{D^h})\), which accounts for
the difference between the first arrow on scan~194
and the first map in Proposition~\ref{ib:parameter-completion}.

\subsection{Which infinitesimal directions come from the blow-up?}

Return to the full section ring of a smooth connected
projective \(X\) over an algebraically closed field \(k\).
Its normality gives depth at least two at the vertex.
Write \(P\) for the quotient of
\(\mathbf{Pic}_{X/k}\times K_N\) by \(\ZZ[L]\)
constructed above, and \(G=\mathbf{Pic}^{\mathrm{loc}}_{A/k}\).
In this notation the two tangent calculations in
\cite[Example~4.2, (4.2.1)--(4.2.4)]{ib:kollar-loc}
can be compared by an actual map. We use the finite
neighbourhoods for the source, so no representability
assertion about the open total space of a line bundle
is needed.

\begin{proposition}[The two tangent spaces]\label{ib:tangent-cone}
There is a natural map \(P\to G\) inducing bijections
on points over algebraically closed extensions of \(k\).
On tangent spaces it is the inclusion
\[
    \bigoplus_{j\geq0} H^1(X,L^j)
        \longrightarrow\bigoplus_{j\in\ZZ} H^1(X,L^j).
\]
If \(\dim X\geq2\), the target functor is represented
and this is a closed immersion of group schemes
\(P\hookrightarrow G\) inducing an isomorphism on
reductions. In particular
\[
       \pi_0(G)(k)=\NS(X)/\ZZ[L].
\]
In characteristic zero and in this dimension range
\(P\to G\) is an isomorphism.
\end{proposition}

\begin{proof}
First construct the map on finite type affine tests.
A class in the projective Picard functor of \(X\) is
represented by a line modulo a pullback from the
parameter. Indeed a \(k\)-point supplies rigidification
and the only global functions after base change are
those of the parameter, so rigidified descent has no
automorphisms. For \(K_N\) we already have actual
classes. Together these give a class on \(E_N\) over
the test, which extends uniquely as a class to all
higher levels. Apply existence over \(C_B\) of the
preceding proof, with \(D=A\), to the proper
base change of \(E\to C\). Its thickenings over
the closed fibre are \(E_n\times_k\Spec B\).
The unit lifting argument of
Proposition~\ref{ib:vertex-system} still applies.
Restrict to the open away from the closed fibre and
apply the inverse of the pullback isomorphism in
Theorem~\ref{ib:elkik-open}. This construction is
functorial, since all the restrictions commute with
base change and the algebraized class is uniquely
determined by the system. Lines from the parameter
disappear upon sheafification, and \(L\) becomes
trivial on the open. Thus the map descends to \(P\).
The source is locally of finite type, so the maps on
its finite type affine charts glue to give \(P\to G\).

Over an algebraically closed extension \(k'\) the same
construction computes its value. Indeed \(A\otimes_k k'\)
is still noetherian, being a localization of a finite
type \(k'\)-algebra, and \(C_{k'}\) is the completed
local ring of the base changed cone. Compatibility
with a presentation of a point on a finite type chart
follows by pulling the systems to \(C_{k'}\). Theorem~\ref{ib:vertex-classes} over \(k'\) and Elkik's
isomorphism give the asserted bijection.

For the target tangent space use \(B=k[\epsilon]/(\epsilon^2)\),
over which \'etale covers again split. The common
completion here is \(\widehat A[\epsilon]/(\epsilon^2)\).
The units sequence is split and gives tangent space
\(H^1(U_{\widehat A},\OO)\). Already on \(C^\times\)
one has
\[
   H^1(C^\times,\OO)
      =\bigoplus_{j\in\ZZ} H^1(X,L^j)
\]
by the affine projection of the punctured line bundle.
A finite affine cover on \(X\) allows the direct sum
to pass through cohomology. This group is also the
second local cohomology of the affine cone at \(a\).
It is elementwise killed by powers of the vertex
ideal, so localization at the vertex and flat base
change to the completion leave it unchanged. Indeed
both operations commute with the finite localization
complex computing local cohomology and preserve each
quotient by a power of the ideal.

On the source, the discrete translations identify
components by isomorphisms. The tangent at zero is
therefore \(H^1(E_N,\OO)\), the sum in nonnegative
degrees by \eqref{ib:truncated-line} and the choice
of \(N\). To see the map, represent each homogeneous
summand by a cocycle on \(X\), viewed as functions
of that degree on the total space \(E\). Multiplying
by \(\epsilon\) and adding one gives descent data for
a line even on \(E\) over the dual numbers. Its
restriction to the finite levels gives the prescribed
tangent class, and on \(C^\times\) gives the same
cocycle in the Laurent algebra. Pulling to the
completed base proves the formula for the map.

For \(\dim X\ge2\) only finitely many negative
summands survive, by duality and Serre vanishing in
degree \(\dim X-1>0\). Boutot's theorem now applies.
The kernel of \(P\to G\) has just the identity as
geometric point and zero tangent space. It is
trivial by Nakayama at the identity. On identity
components this gives a closed immersion by
\cite[Theorem~5.34]{ib:milne-groups}. Here the
components are of finite type. Indeed the identity
component of a locally algebraic group over \(k\)
is open and irreducible
\cite[39.7.11 and \S39.8]{picard:Stacks}. For an
affine open neighbourhood \(W\) in it, \(WW^{-1}\)
contains every closed point by intersection of two
nonempty opens. The translates \(wW^{-1}\) for
\(w\in W(k)\) thus cover the component and the
quasi-compact image of \(W\times W\) under division
is the whole component.

Each component of \(P\) maps onto a translate of
this closed image. A geometric point over the generic
point of \(G^0\) lifts, so one such translate contains
the generic point. It fills \(G^0\) topologically.
Translating back, the image of \(P^0\) fills \(G^0\).
Injectivity on points then gives one component over
each component, and the closed immersions on them
give the asserted closed immersion and equality of
reductions. The component calculation follows. In
characteristic zero both groups are smooth by
Cartier's theorem \cite[Corollary~8.39]{ib:milne-groups}.
\end{proof}

Kodaira vanishing in characteristic zero eliminates
the negative terms for \(\dim X\ge2\)
\cite[Example~5.6(2)]{ib:abm}. Over fields of positive
characteristic the very ample examples in
Theorem~\ref{ib:raynaud-all} have a nonzero summand
at \(j=-1\). Thus even a bijection on all geometric
points here can miss tangent directions. For a curve
there are infinitely many nonzero negative summands,
by Riemann--Roch. In that case the quotient of the
Picard scheme of \(E_N\) used to interpret scan~193 accounts
for the classes over the field, but cannot represent
the local functor with this tangent space.

\subsection{Ordinary algebraic equivalence}

The ordinary answer can be read from exactly the
same thickenings. The argument for the completed
cone over \(\mathbf C\) in
\cite[18.54]{ib:iib-local} uses the logarithm and
K\"unneth formula to make the positive part of a
family constant. Affineness of \(K_N\) gives this
step in all characteristics.

\begin{proposition}[Ordinary families on a cone]\label{ib:ordinary-cone-family}
Keep \(X\) smooth connected projective of positive
dimension over an algebraically closed field.
For \(D=A,A^h,\widehat A\), let \(p_D:U_D\to X\)
be the map given by the punctured line bundle. Then
\[
  p_D^*:\Pic(X)_{\rm alg}\xrightarrow{\ \sim\ }
                        \Pic(U_D)_{\rm alg}.
\]
In particular the quotient of \(\Pic(U_{\widehat A})\)
by ordinary algebraic equivalence is
\[
             \bigl(\NS(X)/\ZZ[L]\bigr)\oplus K_N(k).
\]
\end{proposition}

\begin{proof}
Pullback preserves the specified families. On \(X\)
the differences along smooth connected curves give
the points of \(\mathbf{Pic}_{X/k}^0\).
Indeed they lie there by connectedness. Conversely
use the universal line rigidified at a \(k\)-point
on \(X\), restricted to the reduced identity
component, an abelian variety. Each of its points
is joined to zero by a chain of curves. For example
in dimension at least two cut by general hypersurfaces
of sufficiently large degree through the two points.
Away from them Bertini applies, and at the points
the linear terms can be prescribed independently.
Successive sections down to dimension one are
connected by the vanishing of \(H^1(\OO(-m))\)
for \(m\) large on each smooth intermediate variety,
by duality and Serre vanishing. In dimension one the
component itself suffices. The resulting differences
give all its points. No nonzero multiple of \([L]\)
belongs to this subgroup, by degree on a curve.
Thus pullback is injective by
Proposition~\ref{ib:vertex-system} and
Theorem~\ref{ib:elkik-open}.

For surjectivity it suffices to do the completed case.
Any ordinary family pulls back under completion to
an ordinary family and all three groups of classes
inject into the last. Let \(T\) be the smooth parameter
curve and extend it to a smooth projective curve
\(\overline T\) by normalization of a projective
completion. One can first split a difference over two
affine neighbourhoods at a common point of the two,
so only separated curves are needed.
The line on \(U_{\widehat A}\times T\) extends to
\(Y_{\widehat A}\times\overline T\) by closure of a
divisor, since this product is smooth over the regular
blow-up. Restrict its extension to \(E_N\times\overline T\).
The resulting map of \(\overline T\) to
\(\mathbf{Pic}_{X/k}\times K_N\) is constant in
the second factor. Indeed every global function on
\(\overline T\) is constant and \(K_N\) is affine.
The difference of the two fibres therefore comes
from the actual family on \(X\times\overline T\).
Theorem~\ref{ib:vertex-classes} identifies the
difference on the puncture with its pullback. This
proves the formula for the subgroup and then for the
quotient.
\end{proof}

For the smooth plane quartic this ordinary quotient is
\(\ZZ/4\ZZ\oplus(k,+)\). By contrast the component
group calculated from \(E_N\) is just \(\ZZ/4\ZZ\).
In \cite[18.55]{ib:iib-local} the Fermat quartic over
\(\mathbf C\) is also used with \(X=\mathbf P^q\times C_0\),
where \(C_0\) denotes that curve and \(q\ge1\).
For \(L=\OO(1)\boxtimes\omega_{C_0}\) the projective
quotient sends
\[
     (M,b)\longmapsto M\otimes\omega_{C_0}^{-b}
     \qquad(M\in\Pic(C_0),\ b\in\ZZ)
\]
by the projective bundle formula. The calculation
below gives \(K_N(k)=(k,+)^{q+1}\) and hence ordinary
quotient \(\ZZ\oplus(k,+)^{q+1}\). In this dimension
the local Picard scheme exists. Its group of components
is just \(\ZZ\).

The distinction matters in using
\cite[19.12]{ib:iib-local}. For the strict henselization
at a rational point of a normal local scheme essentially
of finite type over an algebraically closed field,
of dimension at least three with regular puncture,
the assertion there realizes points of closed abelian
subvarieties of the local Picard scheme by ordinary
algebraic equivalence. In the split cone example one
can see the assertion directly. An abelian subvariety
factors through the reduction of the identity component,
and every morphism of groups from it to the affine
factor is zero by properness. The remaining factor
comes from \(X\). This argument uses the projection of
the split cone. A realization of each point need not
supply one line on the product with the whole abelian
parameter. In fact for the split cone rigidification
on \(X\) already gives such a family by pullback.

For comparison \cite[Theorem~2 and \S5]{ib:ordinary-jac}
treats an excellent henselian normal local \(k\)-domain
of dimension at least three, with the given algebraically
closed residue and coefficient field \(k\) and regular
puncture. Their pair includes a nonzero principal section
in the maximal ideal with regular puncture. The
simultaneous conclusion on the source uses one
multiplication on the largest abelian subvariety.
The step from pointwise realization can be seen as
follows. Suppose every point of that subvariety is
an ordinary difference or a sum of such differences.
Compactify each parameter curve as above, extending
the family by regularity of the product. Rigidifying
on the curve and dividing by a fixed line of the fibre
degree gives a map of the puncture to the Jacobian.
Pullback from the Jacobian times its dual of the
Poincar\'e bundle then gives an actual family with
abelian parameter, homomorphic in that parameter.
By biduality its point differences include the original
one. The image of each parameter is an abelian
subvariety. A finite sum of maximal dimension contains
all the images, since adding another image would
otherwise increase the dimension. It therefore
equals the largest abelian subvariety. Take the tensor
product of the families on the product of those
finitely many parameters. The resulting surjection
of abelian varieties admits a right inverse up to
multiplication by a positive integer. Indeed take a
complement to the reduced connected kernel by Poincar\'e
reducibility and descend a multiplication killing the
finite kernel on this complement. Pulling back the
family along that inverse gives the assertion. This
last argument is conditional only on the indicated
point realizations. It does not construct those
realizations on a general puncture.

\subsection{A class killed by a hyperplane}

The product just considered also explains the two
computations of Bhatt and de Jong
\cite[Examples~1.31, 1.33 and 1.35, pp.~843--845]{ib:bdj}.
One is a tangent-space calculation. The other produces
actual classes on a completed puncture. Here we can
pass between the two directly by the first
neighbourhood. Let \(C_0\) be any smooth projective
connected nonhyperelliptic curve of genus \(g>1\)
over an algebraically closed field \(k\). Put
\[
 X=\mathbf P^q\times C_0,\qquad
 L=\OO(1)\boxtimes\omega_{C_0},\qquad q\ge1.
\]
Use the full section ring and write \(f=s\otimes t\)
with nonzero \(s\in H^0(\mathbf P^q,\OO(1))\),
\(t\in H^0(C_0,\omega_{C_0})\). The hyperplane
\(H=(f=0)\) on \(X\) may have multiple components.
Let \(U_{(f)}\) here denote its cone section
\(V(f)\cap U_{\widehat A}\).

\begin{example}[The first positive degree]\label{ib:product-vertex}
The group \(K_N\) identifies naturally with
\[
       \mathbf V\bigl(H^0(\mathbf P^q,\OO(1))
                  \otimes H^1(C_0,\omega_{C_0})\bigr).
\]
Its subgroup on the line
\(ks\otimes H^1(C_0,\omega_{C_0})\) gives a copy
of \((k,+)\) in the kernel of restriction
\(\Pic(U_{\widehat A})\to\Pic(U_{(f)})\).
\end{example}

\begin{proof}
For \(m>0\), K\"unneth gives
\[
 \begin{aligned}
 H^1(X,L^m)&=H^0(\mathbf P^q,\OO(m))\otimes
                  H^1(C_0,\omega_{C_0}^m),\\
 H^2(X,L^m)&=0 .
 \end{aligned}
\]
The curve factor on the first line vanishes for
\(m>1\) and has dimension one for \(m=1\), by duality.
Theorem~\ref{ib:vertex-classes} proves the assertion
on \(K_N\). Multiplication by \(t\) on \(H^1(C_0,\OO)\)
is onto \(H^1(C_0,\omega_{C_0})\), since its dual
takes \(1\) to \(t\). Hence the indicated line is the
image of
\[
           H^1(X,\OO_X)\xrightarrow{f}H^1(X,L).
\]
In the Laurent sum of
Proposition~\ref{ib:tangent-cone} this is the image
of multiplication by \(f\) on the whole group. Indeed
the negative degrees vanish by K\"unneth, even for
\(q=1\) since then the potential extra term contains
\(H^0(C_0,\omega_{C_0}^m)=0\) for \(m<0\). The
positive degree is killed. Thus restriction kills
the line on tangent spaces. Also the exact sequence
of multiplication by \(f\) gives a nonzero cokernel
of \(\widehat A/(f)\to H^0(U_{(f)},\OO)\), namely the
kernel of \(f\) on this first cohomology. Since
\(f\) is regular and the cone has depth at least two,
the quotient ring has depth exactly one.

To check the assertion for actual bundles, use the
closed subscheme of \(Y_{\widehat A}\) pulled back
from \(H\) under projection to \(X\). It is proper
over \(\widehat A\) and on the puncture gives \(U_{(f)}\),
since there the fibre coordinate is a unit. The
whole inverse image of the principal divisor on the
cone also contains the exceptional divisor. We need
only the subscheme pulled back from \(H\).
Its successive neighbourhoods over the vertex have
the truncated algebras \eqref{ib:truncated-line}
restricted to \(H\). On the first one the line of
classes under consideration vanishes by exactness of
\[
      0\longrightarrow\OO_X\xrightarrow{f}L
          \longrightarrow L|_H\longrightarrow0 .
\]
For \(m\ge2\) one has \(H^1(H,L^m|_H)=0\), by the
same sequence twisted by \(L^{m-1}\), since both
\(H^1(X,L^m)\) and \(H^2(X,L^{m-1})\) vanish.
Hence each further restriction to the preceding
level is injective on Picard groups. Triviality on
all levels gives triviality on the proper subscheme
by the unit lifting and existence argument above.
It follows on \(U_{(f)}\) as well. This supplies the
algebraic restriction step for the split example
without a smoothness hypothesis on \(H\).
\end{proof}

Over \(\mathbf C\) the exponential sequence is used
in \cite[Example~1.33]{ib:bdj}. Their formal calculation
in Example~1.35 uses \(q\ge3\) and reduction from a
ring of integers with finitely many primes inverted.
The calculation here is fibrewise and uses only positive
twists for the passage to actual classes. In
characteristic \(p>0\) the displayed line is killed by
\(p\). In characteristic zero it contains nontorsion
classes. In neither case does a nonzero class of this line arise from an ordinary
algebraically trivial difference, by
Proposition~\ref{ib:ordinary-cone-family}.

\section{Descent along a proper surjection}
\label{ib:variation-descent}

A class on a hyperplane can be tested after pulling back to
a projective cover. We shall need to know that a bound for the
bundles on the cover gives a bound for the original bundles,
including when the cover is not flat.

The letter of 18 July 1962 to Murre survives in two texts
\cite[scans 73--75 and 76--79, folios 72--78]{ib:montpellier57}.
Compare the reading in \cite[\S5.7]{ib:claude57}.
At the beginning Grothendieck puts three assertions together.
Pullback along a proper surjection reflects boundedness, as
does restriction to an ample section under a dimension
hypothesis. Taking roots of bounded families also gives bounded
families. The first assertion is the means of reducing the other
two to questions about projective schemes with integral geometric
fibres. Compare the order in \cite[(i)--(iv), pp.~303--304]{ib:fga236err}.
The last assertion answers the question in the margin of scan~310(4),
including powers divisible by a residue characteristic.

The second half of the letter asks for something stronger than
a bound on classes. For a line bundle on the covering scheme,
can one construct the scheme of its antecedents? The hypothesis
labelled (a) on scan~74 mentions two problems. On scan~77 the
second letter is cancelled. Only Problem~A is formulated on
these sheets. We use the question about flatness on scans~74--75
and 78--79 and the account in
\cite[\emph{Why a bounded family suffices} and
\emph{The equations for the image}]{ib:booki}.
For the questions in the letter compare also
\cite[items 618, 620--621 and 677]{ib:second-picard}.
We shall distinguish the affine scheme of possible identifications
from the part that gives effective descent.

\subsection{The flatness condition in the letter}

For \(Y\to B\) proper of finite presentation and \(F\) a
quasi-coherent module of finite presentation on \(Y\), the functor
\[
 T\longmapsto
 \begin{cases}
  \{*\}&F_T\text{ is flat over }T,\\
  \varnothing&\text{otherwise}
 \end{cases}
\]
is represented by a surjective monomorphism \(B_F\to B\) of
finite presentation. Here \(F_T\) means the ordinary pullback to
\(Y_T\). This is the universal flattening theorem, used in
\cite[XII, Lemma 4.5, p.~614]{ib:sga6xii}.
For the scheme and algebraic space versions see respectively
\cite[Lemmas 38.27.6(3) and 77.11.8(3)]{picard:Stacks}
and the application in \cite[Part E, E3]{ib:picard-study}.
The properness hypothesis gives the relative purity needed in
the proof by descending induction on the dimension in which
flatness is tested. Proper support prevents an associated point
over a generization from escaping the special fibre after
henselization. The induction represents the next flatness
condition over the preceding one, so represents their
intersection on arbitrary tests. This is the step needed
beyond generic flatness on a succession of reduced strata.

Every field-valued point lifts. The condition on a test with
nilpotents is significant. For example take \(Y=B=\Spec k[t]\)
and \(F=\OO_B/(t)\). On a local test ring \(R\) the module
\(R/tR\) is flat precisely when \(t\) is zero or a unit in \(R\).
Indeed the finitely presented flat quotient is free, hence has
rank zero or one and in the latter case the quotient map is an
isomorphism. The answer is \(V(t)\amalg D(t)\) over \(B\).
The point with \(t=\epsilon\) in
\(k[\epsilon]/(\epsilon^2)\) has no lift. The map is surjective
but no immersion. In the projective case in the letter, different
Hilbert polynomials separate the pieces of the flattening
stratification. No choice of a polarization enters the universal
property above.

\subsection{When a gluing gives a line bundle}

Let \(g:Y\to X\) be a surjection of proper schemes over an
integral noetherian \(S\). Put \(W=Y\times_X Y\) and denote by
\(p_1,p_2\) its projections and by \(h\) its map to \(X\).
Write \(P_X,P_Y\) for the fppf Picard sheaves over \(S\).
Assume for the moment that the geometric generic fibres of
\(X,Y\) are integral and that the sequence
\begin{equation}\label{ib:descent-functions}
 0\longrightarrow\OO_X\longrightarrow g_*\OO_Y
 \xrightarrow{p_1^*-p_2^*}h_*\OO_W
\end{equation}
is exact on the generic fibre. This is condition (b) on scan~77.
The assertion concerns sheaves on the target of \(g\).

\begin{lemma}[The effective part of the scheme of identifications]
\label{ib:effective-pic}
After restricting \(S\) to a nonempty open, \(g^*:P_X\to P_Y\)
is representable by quasi-affine morphisms of finite presentation.
\end{lemma}

\begin{proof}
We follow Raynaud's proof after Grothendieck, written by Kleiman
\cite[XII, Proposition 4.1 and Lemmas 4.2--4.6, pp.~609--615]{ib:sga6xii}.
For the French text of both expos\'es on finiteness we use
\cite[XII--XIII]{ib:sga6fr}.
Shrink \(S\) to make \(X,Y,W\) flat and the first two families
geometrically integral on fibres. Then \(X,Y\) have universally
only the functions of the base. Indeed the fibres have just the
constants, lifted by \(1\), so cohomology and base change in
degree zero applies. By coherence, properness and generic flatness
we may arrange that \eqref{ib:descent-functions} is exact and
that its final cokernel and all the higher direct images of
\(\OO_Y,\OO_W\) by \(g,h\), including degree zero, are flat
over \(S\). There are only finitely many degrees, as is seen by
covering the inverse images of finitely many affine opens of
\(X\) by finitely many affines. For the cokernel and the direct
images generic flatness is applied on \(X\) over \(S\).

These direct images commute with arbitrary change of base on
\(S\). Indeed, over affines of \(S,X\) the \v Cech complexes for
the indicated covers are bounded complexes of flat base modules.
Starting at the top, flatness of their cohomology makes boundaries
and cycles flat and the two defining short exact sequences remain
exact on tensoring. The same argument with the final cokernel
in \eqref{ib:descent-functions} makes that sequence universally
exact.

The assertion is local for the fppf topology on a test scheme
mapping to \(P_Y\), by descent of quasi-affine morphisms. Make
such a base change so that \(Y\) has a section \(y\) and the
class is represented by a line bundle \(L\), rigidified along
\(y\). Use \(g y\) to rigidify on \(X\). These sections are
available locally since \(Y\) is faithfully flat of finite
presentation. As in \S\ref{ib:families}, pullback of a rigidified
bundle representing an antecedent is then uniquely isomorphic
to the rigidified \(L\). We keep the notation \(S\) for the
test base. For the construction it suffices to take it noetherian.
On an affine test over an affine of the original base, the
section, bundle and marking descend to a finitely generated base
algebra by finite presentation. The construction below represents
a functor on all its base changes.

The functor of isomorphisms
\(\alpha:p_1^*L\longrightarrow p_2^*L\) on \(W\) is an affine
scheme \(I\) of finite presentation over \(S\). In fact each of
the two Hom functors is represented by a linear scheme since
\(W\) is proper flat of finite presentation. On affine opens this
follows by writing \(H^0\) after base change as the kernel of
the first map in a complex of finite free modules starting in
degree zero. Two inverse maps are specified by closed equations
on their composites \cite[XII, Lemma 2.4]{ib:sga6xii}.
Every antecedent gives an \(\alpha\). Conversely, on the base
of a proposed identification form
\[
 B=g_*L,\qquad C=h_*p_2^*L,\qquad
 d:B\longrightarrow C,\quad s\longmapsto
       \alpha(p_1^*s)-p_2^*s,\qquad N=\ker d .
\]
An antecedent \(M\) with the given identification necessarily
gives \(M=N\), by tensoring \eqref{ib:descent-functions} with
\(M\). Conversely, if \(N\) is invertible and \(g^*N\to L\)
is an isomorphism, then it gives the required identification.
Indeed local generators from \(N\) satisfy the equality defining
the kernel, and their pullbacks generate. The marking descends
along the section. In particular the cocycle condition follows
for these identifications.

To represent the test on \(N\), work over \(I\) with its
universal \(\alpha\).
\begin{enumerate}
\item Impose flatness over the parameter of all
\(R^i g_*L\) and \(R^i h_*p_2^*L\), recomputed on the test.
In descending order of \(i\), once all the higher groups are
flat, the next one commutes with base change. Indeed in the
complex argument above the boundaries in degree \(i+1\)
are now flat, so formation of the cycles in degree \(i\)
commutes with tensoring. Taking the quotient by the preceding
differential is right exact. Universal flattening on the proper
scheme \(X\) now applies in this degree.
\item Impose flatness of \(\coker d\) in the same way. The
cokernel already commutes with base change. The two short exact
sequences through \(\operatorname{im}d\) make \(N\) flat over
the parameter and compatible with every further base change.
\item Require \(N\) to be invertible and \(g^*N\to L\) to be
an isomorphism. These are open conditions. For the first, a
basis on a fibre lifts locally and the kernel of the lifted
surjection vanishes by flatness over the parameter and Nakayama's
lemma. For the second use the same test for the displayed map.
The images of the failure loci are closed by properness.
\end{enumerate}
The first two steps lose no effective identification, since for
\(L=g^*M\) the direct images and cokernel are the ones for
functions tensored with \(M\). Each step is represented by a
monomorphism of finite presentation, with the opens
quasi-compact locally on our noetherian parameter scheme.
Their composite is separated and quasi-finite, hence quasi-affine
by Zariski's main theorem. Composing with \(I\to S\) proves
the lemma.
\end{proof}

This explains the place of effectivity in
\cite[Moduli Stacks, entry 101]{ib:agpic}. Even if one first
imposes all cocycle equalities, a parameter space of gluing data
alone gives no bound on a subfunctor of effective data. It is
the finite presentation of the test on the kernel which supplies
the bound. The factorization just used is the monomorphism of
effective data followed by the affine morphism of identifications.
In reading the letters \(u,v\) in \(vu\) on scans~74 and~77
one must specify which space parametrizes the identifications.

\subsection{The successive equalizers}

\begin{lemma}[Finite factorization]\label{ib:equalizer-chain}
Let \(A\subset B\) be a finite extension of rings with \(A\)
noetherian. There is a chain
\(A=B_m\subset\cdots\subset B_1\subset B_0=B\)
in which each \(B_{i+1}\) is the equalizer of the two maps from
\(B_i\) to \(B_i\otimes_{B_{i+1}}B_i\). The construction
commutes with localization on \(A\).
\end{lemma}

\begin{proof}
Following \cite[XII, Lemma 2.6, pp.~603--604]{ib:sga6xii}, take
the equalizer in \(B_i\otimes_A B_i\) to define \(B_{i+1}\).
The relations for the tensor product over \(B_{i+1}\) already
hold, so the two tensor products agree. Localization preserves
the kernel of the difference. The closed supports of the finite
\(A\)-modules \(B_i/A\) decrease and therefore stabilize. If
their stable value is nonempty, localize at a generic point of
it. The tail of the chain modulo \(A\) now consists of submodules
of a module of finite length. It stabilizes too, say at \(C/A\).
Then \(C\otimes_A C=C\) by multiplication. Over the residue
field the dimension \(r\) of the nonzero finite algebra
\(C/\mathfrak m C\) satisfies \(r^2=r\). Its unit is a basis,
so Nakayama gives \(A=C\), contrary to the choice of the point.
\end{proof}

For a proper surjection of integral schemes with geometrically
integral generic fibres over \(S\), first use the Stein
factorization through \(\operatorname{Spec}_X g_*\OO_Y\).
The first arrow satisfies \eqref{ib:descent-functions} since
its direct image of functions is the structure sheaf. The
second is finite and schematically dominant. Apply
Lemma~\ref{ib:equalizer-chain} on a finite affine cover, repeating
the last algebra if a chain has terminated. The resulting schemes
are integral with geometrically integral generic fibre. Indeed
their algebras inject on each nonempty affine into functions
on the inverse image in \(Y\), also on the generic fibre after
extending the ground field. Field extension commutes with these
sections. All the arrows are surjective. Thus the lemma on effective
data applies successively, with a single shrinking for the finite
chain. An equality on functions for the original map is no
longer required.

\subsection{Unions and thickenings}

Two more operations suffice for passing from integral schemes
to arbitrary proper schemes. The two kernels that occur here
also explain why rigidity of a representative and existence of
a relative class are distinct.

\begin{lemma}[Two closed pieces]\label{ib:union-affine}
Let \(X\) be proper over a locally noetherian base and
\(X=X_1\cup X_2\) a scheme-theoretic union.
Suppose the pieces and their intersection
\(Z\) are proper and flat of finite presentation and each
\(X_i\) has just the constants on every fibre, with
\(H^0((X_i)_s,\OO)=\kappa(s)\). Then
\(P_X\to P_{X_1}\times_S P_{X_2}\) is affine of finite presentation.
\end{lemma}

\begin{proof}
Use \cite[XII, Proposition 2.3]{ib:sga6xii} and
\cite[Moduli Stacks, entry 48]{ib:agpic}. The sequence
\[
 0\longrightarrow\OO_X\longrightarrow
 \OO_{X_1}\oplus\OO_{X_2}\longrightarrow\OO_Z\longrightarrow0
\]
with difference as last arrow stays exact after every base
change. The image of \(Z\) on the base is open and closed. Off
it we have the product formula. On it, work fppf locally with a
section of \(Z\) and actual lines on the pieces, marked along
this section. Functions on each piece are universally the
functions of the base by cohomology and base change. The same
holds for \(X\) by the displayed sequence and the section.
Consequently the gluing map between the restrictions must take
one marking to the other, and there is no further equivalence
by automorphisms of the marked bundles. Such identifications
are cut out by a closed condition on the affine Isom scheme of
Lemma~\ref{ib:effective-pic}. They glue the lines by taking the
kernel of their difference on \(Z\). This kernel is locally
invertible, since near a point of \(Z\) the unit giving the
identification lifts to a unit on one piece and makes the two
local bases agree. Thus this is the required fibre, and affineness
and finite presentation descend.
\end{proof}

\begin{lemma}[The contribution of the units]\label{ib:nil-affine}
Let \(X_0\hookrightarrow X\) be a nilpotent immersion of proper
schemes over an integral noetherian base. On a nonempty open
of the base, \(P_X\to P_{X_0}\) is affine of finite presentation.
Over a field the assertion applies to every such immersion.
\end{lemma}

\begin{proof}
We give Oort's argument in the relative form of
\cite[XII, 3.1--3.2 and 3.5]{ib:sga6xii}, extending
Proposition~\ref{ib:oort}. In applying XII, 3.1(i) in the
proof of 3.5 we take the nilradical after extending the
generic field. An inseparable extension can enlarge it.
For example, if \(K=k(u)\) is purely inseparable of degree
\(p\) with \(u^p\in k\), the nilradical of
\(K[\epsilon]/(\epsilon^2)\) kills \((\epsilon)\), but after
extension to \(K\) the new nilpotent \(u\otimes1-1\otimes u\)
has nonzero product with \(\epsilon\).

Here and in the proof of Theorem~\ref{ib:raynaud-pullback}
one can make a finite extension
of the generic field. It spreads over an affine open to a
finite faithfully flat integral cover, by clearing denominators
in the multiplication table and shrinking. One may shrink
on that cover, since the image of the excluded closed set is
closed and misses the generic point. Affine morphisms of finite
presentation descend. Choose the extension so that the
reduced geometric components of the generic fibre and their
incidences are defined over it. On each connected component
of the resulting reduced generic fibre the functions are
the constants, by properness and geometric reducedness
and connectedness.

On this cover write \(J\) for the ideal of \(X_0\) in \(X\)
and \(\mathcal N\) for the nilradical of \(X\). Filter \(J\)
by \(\mathcal N^iJ\). For each successive thickening
\(Z\subset Z'\) the ideal \(I\) is now annihilated by the
nilradical of \(Z'\). In particular \(I^2=0\).
The idempotents of the reduced generic fibre lift uniquely
through all these thickenings and extend over an open of
the base. On each component the generic algebra of global
functions modulo nilpotents is still the field itself.

Write \(\pi\) for the structural maps. By shrinking further we
may suppose \(Z,Z'\) and \(I\) flat over \(S\), all the direct
images \(R^i\pi_*\) of their structure sheaves and of \(I\)
locally free and compatible with base change. Use generic flatness
and the complex argument of Lemma~\ref{ib:effective-pic}.
Also arrange that the cokernel \(E\) of the additive boundary
\[
 \delta:\pi_*\OO_Z\longrightarrow R^1\pi_*I
\]
is locally free. On each component, locally over an affine
base, choose a generic basis of functions on \(Z\) consisting
of \(1\) and nilpotents. Extend that basis after shrinking,
including the finitely many nilpotence relations. The nilpotent
generators annihilate \(I\), a relation preserved by base
change.

On any affine test over this open, every function on \(Z\)
is thus a sum \(a+b\) of a function from the base on each
component and a nilpotent \(b\) annihilating \(I\). A unit can
be written \(a(1+c)\) with \(a\) a unit of the first kind
and \(c\) of the second kind. For the boundary \(\partial\)
on units one has
\[
   \partial(a)=0,\qquad
   \partial(1+c)=\delta(c).
\]
Indeed local lifts of \(1+c\) have ratios whose differences
from \(1\) are the differences of the lifts of \(c\), since
\(c I=0\). Conversely every additive boundary \(\delta(a+b)\)
is \(\partial(1+b)\). This proves equality of the two images,
even though the additive and multiplicative boundaries as
maps are different.

Let \(\mathbf V(E)\) denote the vector group of sections of
\(E\). Sheafification of the units sequence now gives
\[
 0\longrightarrow \mathbf V(E)\longrightarrow P_{Z'}
 \longrightarrow P_Z\longrightarrow \mathbf V(R^2\pi_* I).
\]
The obstruction cuts out a closed subfunctor of finite
presentation. Over it the lifts form a torsor under
\(\mathbf V(E)\), hence an affine morphism of finite
presentation by flat descent. Compose the finitely many steps.
\end{proof}

In the field case in \cite[Moduli Stacks, entry 50]{ib:agpic}
the torsor description with the entire first cohomology group
requires the vanishing of the image of the units. This image
need not vanish even on a proper scheme. Let \(D\) be a smooth
projective elliptic curve over \(k\). Choose a nonsplit extension
\(0\to\OO_D\to F\to\OO_D\to0\) with class \(\xi\).
Form the split square-zero algebras \(\OO_D\oplus F\) and
\(\OO_D\oplus\OO_D\), with the quotient on second summands.
Their relative spectra give \(Z'\) and \(Z\), finite over \(D\).
The global unit \((1,1)\) of the latter has boundary \(\xi\)
with the convention of differences used for the extension.
The image is all of \(H^1(D,\OO_D)\), by using \((1,a)\)
for \(a\in k\). In fact the kernel on Picard sheaves is zero
in this example although this \(H^1\) has dimension one.
This is the proper counterpart of the distinction in
Proposition~\ref{ib:root-defect}.

\section{Bounded classes and roots}
\label{ib:variation-bounded}

We use boundedness in the sense of
\cite[XIII, 1.12--1.13 and 3.1--3.4]{ib:sga6}.
Over a fixed \(s\in S\) compare line bundles after embedding
their fields in a common extension of \(\kappa(s)\). A bounded
set of classes is one contained among the fibres of a line
bundle on \(X_T\) for some \(T\) of finite type over \(S\).
Here \(S\) is noetherian and \(X\) proper over \(S\). A coherent
sheaf giving the bound suffices. Stratify its parameter by generic
flatness for the sheaf and the family, then take the open on
which the fibre sheaf is invertible, as in the last step of
Lemma~\ref{ib:effective-pic}. We allow the empty parameter.
Finitely many bounds combine by disjoint union.

\begin{lemma}[Bounds and quasi-compactness]\label{ib:bound-qc}
If \(P_X\) is a scheme it is locally of finite presentation,
and bounded sets correspond to quasi-compact subsets of
\(\lvert P_X\rvert\). A morphism of represented Picard
functors is of finite type if and only if inverse images of
bounded sets are bounded.
\end{lemma}

\begin{proof}
The limit criterion for local finite presentation applies to
the fppf sheaf \cite[XIII, Lemma 3.1]{ib:sga6}.
On an affine inverse limit of affines, a class is given by
a line bundle after an fppf cover, with the two classes equal
on its double overlap. Take the cover affine of finite presentation
using openness and quasi-compactness. Equality on the overlap
means isomorphism after one more such cover. These covers descend
to a finite stage by the limit theorems for finitely presented
flat surjections, as do the bundle and the isomorphism by finite
presentation on quasi-compact quasi-separated schemes
\cite[IV, 8.5.2, 8.8.2, 8.10.5, 11.2.6 and 8.14.2]{ib:egaiv3}.
This proves surjectivity for the limit criterion. Apply the
same argument to a trivialization after a cover for injectivity.
There is no need to descend the isomorphism as a cocycle.

Over an algebraically closed field the covers of the field
split, so classes are isomorphism classes of lines. This gives
the stated correspondence of points, allowing common extensions.
A quasi-compact subset is contained in a finite union of affine
opens. Together these form an open \(V\) of finite type over
\(S\). An fppf cover of \(V\) carrying a representative of its
tautological class can be taken of finite type, giving a bound.
Conversely a bound gives a map \(T\to P_X\) whose image lies in
such a \(V\). Every subset of this noetherian open is
quasi-compact. Finally a morphism between the schemes in the
lemma is already locally of finite type, and quasi-compactness
can be tested over affine opens.
\end{proof}

\subsection{The polynomial on an integral fibre}

Grothendieck credits Mumford with the argument using all
coefficients and discusses the role of \(S_2\) in that argument
\cite[p.~306]{ib:fga236err}. Compare the qualification on
normality on scans~73 and~76 and the version with \(S_2\) in
\cite[Moduli Stacks, entry 103]{ib:agpic}. We give Kleiman's
regularity argument for the criterion using the entire polynomial.
This removes the depth condition for this purpose. Bounding
only the first two variable coefficients is a further problem.

\begin{proposition}[A finite set of Hilbert polynomials]
\label{ib:bound-fixed}
Let \(X/S\) be projective with geometrically integral fibres,
and choose a relatively ample invertible sheaf \(H\).
A set of classes of invertible sheaves on the geometric fibres
is bounded precisely when only finitely many polynomials
\(\chi(L\otimes H^t)\) occur.
\end{proposition}

\begin{proof}
For necessity, stratify the parameter of a bound so the
family is flat. Each Euler characteristic is constant on
connected pieces by \cite[III, 7.9.4]{ib:ega32}. Indeed the
alternating sum is the alternating sum of ranks in a complex
of finite locally free modules. There are finitely many pieces.
This argument applied to \(\OO_X\) also bounds the possibilities
for the polynomial of a fibre.

For sufficiency we may work over a finite affine cover of \(S\),
replace \(H\) by a very ample power and fix the two polynomials
of \(L\) and \(\OO\). We follow
\cite[XIII, 1.2--1.4, 1.11, 1.13, 2.3--2.5 and 2.11]{ib:sga6}.
We explain the uniform bound on regularity. Work on one geometric
fibre, of dimension \(r\). In dimension zero the fibre is a point.
In positive dimension the coefficient of
\(\binom{t+r-1}{r-1}\) in the difference of the two polynomials
is the degree \(d=L\cdot H^{r-1}\), writing products for
intersection numbers. Indeed restriction to successive general
hyperplanes takes backward differences, and on the resulting
integral curve the difference of the Euler characteristics is
the degree. Twisting by a fixed negative power, we may suppose
\(d\leq0\), since a twist by \(H\) adds the positive degree
\(e=H^r\). A nonzero section of \(L(-1)\) would give an effective
divisor, possibly zero, of degree \(d-e<0\).

For clarity, general sections here can be taken after extending
the algebraically closed field. Until the curve is reached they
can be taken integral. Indeed, for an integral variety of
dimension at least two in projective space, the incidence of
points and hyperplanes is integral, being a projective bundle
over the variety. Its generic fibre over the dual space is
integral and generically smooth, by taking a transverse
hyperplane at a smooth point. It is geometrically reduced,
since its function field is separably generated and the affine
coordinate rings still inject into the scalar extension of
that field. Geometric irreducibility follows from the incidence
of two distinct points on the same hyperplane
\cite[Lemma 37.32.3]{picard:Stacks}. Over the pairs of distinct
points this is again a projective bundle. Thus the square of
the generic section has just one component off the diagonal,
which contains no component since the section has positive
pure dimension. If the geometric generic section had several
components, the pairs on the same component and the pairs on
different components would give two distinct unions of components
defined over the generic field. The geometric properties spread
to an open after generic flatness
\cite[IV, 12.2.4]{ib:egaiv3}.

Write \(F=L\) on the fibre and \(G\) for the restriction to
one of these hyperplanes, regarded as sheaves on the ambient
projective space. In dimension one the restriction is on a
scheme of length \(e\). At each positive-dimensional step of
the flag the degree stays \(d\), so the vanishing at twist
\(-1\) just proved persists. From
\[
  0\longrightarrow F(t-1)\longrightarrow F(t)
        \longrightarrow G(t)\longrightarrow0
\]
we see by summation up the flag that \(h^0(F(t))\) is uniformly
bounded for every fixed \(t\geq-1\). At the last,
zero-dimensional step \(h^0=e\) for all twists.

Inductively let \(m\geq0\) be a common regularity bound for
\(G\), with \(m=0\) at the zero-dimensional step. Its polynomial
is fixed by the backward difference. Recall that \(m\)-regularity
means \(H^i(G(m-i))=0\) for \(i>0\). Such vanishings persist on
increasing \(m\), and sections in degrees \(t\geq m\) generate
those in degree \(t+1\) by linear forms. To see both assertions
one cuts by another hyperplane avoiding associated points.
The restricted sheaf is \(m\)-regular by the sequence. Induction
on dimension and the sequence give persistence upstairs. To
obtain generation in the next degree, express the restriction
by products downstairs, lift the sections of degree \(t\)
using \(H^1(G(t-1))=0\), and divide the remaining difference
by the cutting equation. The induction begins with a hyperplane
disjoint from finite support. Iterating and using generation
of high twists shows that \(G(t)\) itself is generated by
its sections for \(t\geq m\).

The sequence for \(F\) now gives \(H^i(F(t))=0\) for \(i\geq2\)
and \(t\geq m-i\), by comparison with the vanishing in high
degrees. Consequently
\[
 h^1(F(m-1))=h^0(F(m-1))-\chi(F(m-1))
\]
has a uniform bound \(b\). For \(t\geq m\) the dimension drops
from \(h^1(F(t-1))\) to \(h^1(F(t))\) by the dimension of the
cokernel of restriction on sections in degree \(t\). If the
drop is zero, restriction is surjective, hence remains so by
generation by linear forms on the hyperplane. The dimensions
then remain constant, hence are already zero by Serre vanishing.
This proves \((m+b)\)-regularity. Undoing the fixed twist
gives a common regularity bound for the original lines.

For a fixed sufficiently large \(a\), all the \(L(a)\) are
therefore generated by a fixed number \(N=\chi(L(a))\) of
sections. The projective Quot scheme of \(\OO_X(-a)^N\) with
the specified polynomial gives a bound. One may first stratify
to make \(X\) flat and then restrict to the open on which the
universal quotient is invertible. This proves sufficiency.
\end{proof}

\subsection{Passage to proper schemes}

\begin{theorem}[Generic representability and pullback]
\label{ib:raynaud-pullback}
For a surjection \(g:Y\to X\) of proper schemes over an
integral noetherian \(S\), there is a nonempty open over which
\(P_X,P_Y\) are separated group schemes locally of finite
presentation and \(g^*\) is quasi-affine of finite presentation.
Each Picard scheme can be taken to be a disjoint union of
quasi-projective opens of finite type.
\end{theorem}

\begin{proof}
This is \cite[XII, 1.1--1.3 and \S2]{ib:sga6xii}.
Take the base affine. We give the construction after a finite
faithfully flat cover of an open, and explain descent at the
end. First extend the generic field so the reduced irreducible
components of both schemes on the generic fibre become
geometrically integral. This is possible by descending the
finitely many reduced components over the algebraic closure,
including their covering property. Take their reduced closures
after spreading out the extension. Components not dominating
the base can be discarded after shrinking by properness.
We may suppose the chosen components flat with geometrically
integral fibres by generic flatness and
\cite[IV, 9.7.7 and 12.2.4]{ib:egaiv3}. If a family has empty
generic fibre it is empty after shrinking and its Picard sheaf
is trivial.

For one integral component \(C\), take a projective birational
cover \(D\to C\) by Chow's lemma \cite[II, 5.6.1]{ib:ega2},
using the reduced closure of the dense open of isomorphism.
Its generic fibre is again geometrically integral, by birationality
and geometric integrality of \(C_\eta\). Shrink for flatness
and geometric integrality of the fibres of \(D\). The existence
theorem \cite[Theorem 3.1]{ib:fga232} gives \(P_D\), separated,
covered by increasing opens each a disjoint union of
quasi-projective opens. We use its fppf form as in
\cite[XII, p.~596]{ib:sga6xii}. Fix the Hilbert polynomial
with respect to a very ample line. This specifies an open and
closed part by local constancy in flat families, tested on fppf
charts carrying a line. By Proposition~\ref{ib:bound-fixed}
and Lemma~\ref{ib:bound-qc} this part is quasi-compact.
It therefore lies in a single one of the increasing opens and
meets just finitely many of its pieces. It is quasi-projective.
Lemmas~\ref{ib:effective-pic} and~\ref{ib:equalizer-chain}
applied to \(D\to C\) now give \(P_C\) with the same properties,
since a quasi-affine scheme of finite type over a quasi-projective
scheme is quasi-projective.

For the reduced union, group its components by the connected
components of the geometric generic fibre. Different groups
are disjoint after shrinking. Within a group order the components
so each successive one meets the preceding union on the generic
fibre. Their intersections with these unions can all be made
flat by shrinking. Lemma~\ref{ib:union-affine} applies repeatedly.
Indeed a union so formed has just the constants universally,
by the same difference sequence and faithful flatness of each
nonempty intersection over the base. This gives an affine map
of finite presentation from the Picard scheme of the reduced
union to the product for the components. The same holds for
the whole scheme by Lemma~\ref{ib:nil-affine}. All extra
extensions and shrinkings concern only finitely many schemes.
This proves the assertion about the two Picard schemes over
the cover.

Now choose for each component \(C\) of \(X_{\rm red}\) a
component of \(Y_{\rm red}\) dominating it. The map factors
through \(C\) by reducedness. The composite of \(g^*\) and
restriction to the selected components of \(Y\) is quasi-affine
of finite presentation, by the result for \(X\) just proved
and the successive equalizers applied to these component maps.
The target of restriction from \(P_Y\) is separated over the
base and \(P_Y\) is separated too. The graph of \(g^*\) in
the fibre product over this target is closed. Projection of the
fibre product to \(P_Y\) is a base change of the composite.
This proves the required assertion on \(g^*\), with finite
presentation since the schemes are locally noetherian.

For descent let \(V\to S\) be the resulting finite faithfully
flat cover of the shrunken base. Its finite locally free
equivalence relation acts by the descent datum on either
Picard scheme over \(V\). Each orbit lies in an affine open.
In fact it meets finitely many of the quasi-projective pieces,
and in each one a finite set is contained in an affine open
since \(V\) is affine. There are invariant affine neighbourhoods
by \cite[Lemma 39.24.1]{picard:Stacks}. To recall the argument,
inside an affine \(W\) containing an orbit remove the saturation
of the complement, closed by finiteness. Take a principal open
\(D(f)\) of \(W\) inside the remaining invariant open and still
containing the orbit, by prime avoidance. On the invariant open
the norm along the source of the pullback of \(f\) by the target
is nonzero exactly where the whole orbit is in \(D(f)\).
Its nonvanishing locus is invariant and principal on \(D(f)\),
hence affine. Affine descent and gluing give a scheme, separated
by descent. To see the asserted decomposition downstairs, one
may use connected components upstairs. Each is open and closed
and quasi-projective of finite type. The saturation of one
component is open and closed since both projections are finite
locally free, and quasi-compact since they are finite. It
descends to a quasi-compact open and closed subscheme.
These saturations are disjoint or equal since each is a union
of components. The descended pieces are quasi-projective by
descent under finite locally free base change
\cite[II, 6.6.1]{ib:ega2}. Finally quasi-affineness and finite
presentation of the morphism descend by faithful flatness.
\end{proof}

For the extension to algebraic stacks compare Brochard
\cite[Theorem~2.3.2 and Corollaries~2.3.6--7, pp.~9--12]{ib:brochard-fin}.
For a surjection between proper finitely presented algebraic
stacks over an integral base he obtains, after shrinking,
a quasi-affine pullback of finite type on the Picard
\emph{functors}. A proper surjection from a scheme then gives
representability by schemes on a nonempty open. For pullback
on the Picard \emph{stacks} his general conclusion there is
finite type with affine diagonal. For example, pullback
from the dual numbers over a field to the residue field
kills the automorphism \(1+\varepsilon\) of the trivial
line. In the reduced case of his proof with geometrically
reduced and geometrically connected fibres, after shrinking,
the automorphisms on both sides are the same scalars.
The fibre over a line then maps by a monomorphism to
the scheme of identifications on the double product,
by the same equalizer argument as above.

Taking \(g\) to be the identity gives the existence assertion
of the second corollary on scans~74 and~78. Over a field this
is Murre's representability theorem. For the distinction between
his proof by a criterion on functors and the proof by relative
representability see \cite[p.~303, on Remark 6.6]{ib:fga232err},
\cite[Corollary 4.18.3 and discussion through Theorem 4.18.5]{ib:kleiman}
and \cite[Moduli Stacks, entries 49--53]{ib:agpic}.
Shrinking the base matters even for conics over a trait.
The split degeneration in Proposition~\ref{ib:split-conic}
loses separatedness and the nonsplit one in
Example~\ref{ib:nonsplit-conic} loses representability by a
scheme. Over a reducible base even a smooth proper family
can have a connected Picard component which is not of finite
type, as in Example~\ref{ib:conic-orbit}.

\begin{corollary}[Detection of bounds]\label{ib:proper-bound}
Let \(g:Y\to X\) be surjective between proper schemes over a
noetherian \(S\). A set of geometric classes on \(X\) is bounded
if and only if its pullback is bounded. If both Picard sheaves
are schemes, \(g^*\) is of finite type.
\end{corollary}

\begin{proof}
Pull back a bounding family for one direction. For the converse
apply Theorem~\ref{ib:raynaud-pullback} successively to the
reduced components of the base and to the remaining closed
subsets. Noetherian induction gives finitely many locally closed
pieces. On each, the inverse image of a quasi-compact open is
quasi-compact, so Lemma~\ref{ib:bound-qc} gives a bound. The
disjoint union of the parameters is of finite type over \(S\)
and gives the desired bound there. The last assertion follows
by the same lemma. This is the passage from
\cite[XII, Theorem 1.1]{ib:sga6xii} to
\cite[XIII, Theorem 3.5]{ib:sga6}, and proves the assertion
on subsets in \cite[Moduli Stacks, entries 101--102]{ib:agpic}.
\end{proof}

Brochard \cite[Definition~3.1.2, Remark~3.1.4 and
Propositions~3.2.2(ii)--3.2.3, pp.~12--15]{ib:brochard-fin}
tests quasi-compactness even in the absence of representing
spaces. After pullback to any quasi-compact scheme he requires
a quasi-compact scheme covering the resulting functor on
field-valued points up to field extension. For a proper finitely presented algebraic stack, pullback
along a surjection from another such stack and the positive
power maps on the Picard functor are of finite presentation
in this sense. For powers the step after pullback to a
projective scheme uses precisely the bound proved next.

\subsection{How to bound all the roots at once}

\begin{theorem}[The nonzero powers]\label{ib:bound-power}
For \(X\) proper over a noetherian \(S\) and \(n\ne0\), the
inverse image of a bounded set of classes under the \(n\)-th
power map is bounded. In particular \([n]:P_X\to P_X\) is
of finite type when \(P_X\) is a scheme.
\end{theorem}

\begin{proof}
We give Kleiman's argument
\cite[XIII, Theorem 3.6 and Lemma 3.7, pp.~635--636]{ib:sga6}.
See also \cite[Corollary 6.27 and Remark 6.28]{ib:kleiman}.
By Corollary~\ref{ib:proper-bound} we can replace \(X\) by
a projective scheme mapping properly and surjectively to it.
Indeed pullback commutes with taking powers, so a bound for
all roots upstairs bounds the pullbacks of all the roots we
seek. As in Theorem~\ref{ib:raynaud-pullback}, on finitely
many strata after finite surjective covers we may take the
disjoint union of the reduced components, flat with geometrically
integral fibres. The map from the union is proper surjective.
A bound for each of finitely many components gives a bound
on their disjoint union by taking the product of the parameter
schemes over the stratum. A bound after a surjective base
change of finite type gives one before it by composition of
the parameter maps, since we allow common extensions of fields.
In particular no flatness of the original family is required.

Suppose then that \(X/S\) is projective flat with geometrically
integral fibres, with a chosen very ample line \(H\).
Let \(L\) on \(X_T\) bound the given classes. On each connected
component of \(T\) all the integers
\[
  P(q,t)=\chi(L_u^{\otimes q}\otimes H_u^t),\qquad q,t\in\ZZ,
\]
are independent of \(u\) by \cite[III, 7.9.4]{ib:ega32}.
For \(M^n\simeq L_u\) over a common field put
\(Q_M(z,t)=\chi(M^{\otimes z}\otimes H^t)\).
This is a polynomial over \(\QQ\) of total degree at most the
fibre dimension, including for negative exponents. Indeed in
the group of coherent sheaves filtered by dimension of support,
tensoring by a line minus the identity lowers the filtration
by one. On each integral support the line is trivial on a
dense open, and localization gives the assertion there.
D\'evissage gives it on the whole group. Thus all mixed
differences of order greater than the dimension vanish, which
gives the polynomial by binomial interpolation.

We have \(Q_M(nq,t)=P(q,t)\) for all integers \(q,t\).
For fixed \(t\), the infinitely many distinct integers \(nq\)
determine the polynomial in \(z\), so
\[
          \chi(M\otimes H^t)=Q_M(1,t)=P(1/n,t).
\]
Here the right hand side uses the polynomial in \(q\). In
particular division occurs in \(\QQ\), even in characteristic
dividing \(n\). There are finitely many connected components
of \(T\). Apply Proposition~\ref{ib:bound-fixed} and
Lemma~\ref{ib:bound-qc}.
\end{proof}

Zero cannot be included. On the projective line the inverse
image of the unit under \([0]\) already contains every degree.
Finite type is also weaker than finiteness. In
Example~\ref{ib:power-cusp}, on a cuspidal cubic
in characteristic \(p\) the additive identity
component is contracted by \([p]\), so this power map is
neither quasi-finite nor open.

\subsection{The Frobenius in the other proof}

The comment in \cite[p.~306]{ib:fga236err} suggests using
the finite radicial case of pullback. Here is the factorization
needed for the characteristic \(p\) part of
\cite[Moduli Stacks, entry 106]{ib:agpic}. Over an
\(\mathbf F_p\)-scheme put \(X^{(p)}=X\times_{S,F_S}S\).
When \(P_X\) is a scheme, the diagram is
\[
 P_X\xrightarrow{F_{P_X/S}} P_X^{(p)}=P_{X^{(p)}}
        \xrightarrow{\,F_{X/S}^*\,}P_X .
\]
On a representative \(M\) over \(T\) the first arrow pulls
back by \(X_T^{(p/T)}\to X_T\) over \(F_T\). Following this
by pullback under \(F_{X_T/T}\) gives \(F_{X_T}^*M=M^{\otimes p}\).
This equality passes to the sheaves. Both relative Frobenii are
finite universal homeomorphisms. Indeed they are universal
homeomorphisms by the corresponding assertion for absolute
Frobenius and its base changes, and over an affine of the
base a finite set of algebra generators gives module generators
by monomials with exponents less than \(p\). This applies on
each affine chart and its twist, since the inverse image of the
twisted chart is the chart itself. Corollary~\ref{ib:proper-bound}
applies to the second arrow. Thus this argument too gives
finite type in characteristic \(p\).

For invertible \(n\), Theorem~\ref{ib:etale-power} assumes
flatness of the family. Even on that locus \'etaleness by
itself would leave quasi-compactness to prove. The polynomial
argument proves both the required bound and its independence
of flatness. This is the distinction between the two questions
beside (4) on \cite[scan 310]{ib:montpellier57}, also separated in
\cite[S27]{ib:57-pinch}, \cite[Part E, scan 310(4)]{ib:picard-study}
and \cite[item 253]{ib:second-picard}.

\subsection{The bound for the numerical subgroup}

\begin{corollary}[Bounded torsion components]\label{ib:bound-tau}
For a proper family over a noetherian base the geometric classes
in \(P_X^\tau\) are bounded. For a proper surjection \(g:Y\to X\)
between such families
\[
           P_X^\tau=(g^*)^{-1}(P_Y^\tau).
\]
If \(P_X\) is a scheme, \(P_X^\tau\) is an open subgroup of
finite type over the base. For a projective flat family with
geometrically integral fibres it is also closed.
\end{corollary}

\begin{proof}
Compare \cite[(v) and the preceding paragraph]{ib:fga236err},
\cite[XIII, 4.3 and 4.7]{ib:sga6} and
\cite[Moduli Stacks, entries 102 and 107]{ib:agpic}.
Over an algebraically closed field a class is in the indicated
subgroup precisely when all its powers form a bounded set.
Indeed the identity component is of finite type, so finitely
many translates give a bound for the powers of a class of
finite order modulo the identity component. Conversely a quasi-compact subset
meets only finitely many of the open components, so two powers
agree modulo the identity component. This proves the equivalence
by Lemma~\ref{ib:bound-qc}. Apply Corollary~\ref{ib:proper-bound}
over the field to get the inverse image assertion. Since the
subsheaf in question is specified on geometric fibres this
also proves the equality on arbitrary tests.

Thus for boundedness the reductions of
Theorem~\ref{ib:bound-power} apply once more. In the projective
flat geometrically integral case, write \(H\) for the very ample
line. A class \(L\) on a geometric fibre is in \(P_X^\tau\)
if and only if
\begin{equation}\label{ib:tau-all-polynomials}
 \chi(L^q\otimes H^t)=\chi(H^t)\qquad(q,t\in\ZZ).
\end{equation}
In one direction boundedness of the powers gives only finitely
many values for fixed \(t\), and the polynomial in \(q\) is
therefore constant. In the other direction
Proposition~\ref{ib:bound-fixed} bounds all the powers on that
fibre. Over the whole base \(\chi(H^t)\) ranges over just
finitely many polynomials. Apply the same proposition now to
all the classes with \(q=1\) in \eqref{ib:tau-all-polynomials}.
This proves the bound for the family.

On a connected chart carrying the universal line each equality
in \eqref{ib:tau-all-polynomials} holds everywhere or nowhere.
One can take locally noetherian fppf charts, so the common
condition is open and closed. This gives closedness in the
projective flat case just treated. In general, when \(P_X\)
exists as a scheme, openness follows from Grothendieck's
theorem on orders of components
\cite[Theorem 1.1]{picard:FGA}, proved for general groups in
Proposition~\ref{ib:component-order}. For quasi-compactness
use Lemma~\ref{ib:bound-qc}.
\end{proof}

\section{When pullback is affine}
\label{ib:variation-affine}

The note at the end of the theorem in the letter to Murre
asks about replacing quasi-affine by affine
\cite[scans 74 and 78]{ib:montpellier57}. The suggested examples
are a birational map in the smooth projective case and a finite
map in the normal projective case. The margin on scan~78
objects to the first suggestion for a smooth target.
The base proposed has dimension one. It matters whether we may
still restrict it to a nonempty open, as in the theorem of
the letter. Compare \cite[XII, 1.5--1.7]{ib:sga6xii}.

\begin{theorem}[Affine pullback over an open of a curve]
\label{ib:affine-curve}
Let \(S\) be integral noetherian of dimension at most one.
For any surjection \(g:Y\to X\) between proper \(S\)-schemes
there is a nonempty open of \(S\) over which \(g^*:P_X\to P_Y\)
is an affine morphism of finite presentation of separated
group schemes locally of finite presentation.
\end{theorem}

\begin{proof}
We use the kernel argument of
\cite[Part E, Theorem H11.G]{ib:picard-study} and
\cite[\emph{An affine pullback over a one-dimensional base}]{ib:variation-paper}.
Apply Theorem~\ref{ib:raynaud-pullback} and write
\(u=g^*\), \(K=\ker u\). The group \(K\) is quasi-affine of
finite presentation, hence its generic fibre is affine by
\cite[VI B, Proposition 11.11]{ib:bertin-vib}.
Indeed translations give a faithful linear action on its
algebra of functions. Each finite set in a comodule over a
field lies in a finite-dimensional subcomodule, by expanding
coactions in a basis and using coassociativity. Noetherianity
of the group then gives a faithful finite-dimensional
subrepresentation, by intersecting the kernels. The resulting
monomorphism into a general linear group is quasi-compact, hence
a closed immersion by \cite[VI B, Corollary 1.4.2]{ib:bertin-vib}.

A finite presentation for the coordinate algebra of \(K_\eta\)
spreads out, as do the isomorphism with its spectrum, the
inverse and the two identities. Shrink again for generic
flatness. Thus \(K\) is affine flat of finite presentation.
It suffices to do this for the kernel, even when the groups
on both sides have infinitely many components.

The translations of \(K\) on \(P_X\) give a free action of a
flat group of finite presentation. Its quotient \(Q=P_X/K\)
is an algebraic space by \cite[Tag 06PH]{picard:Stacks}. Here \(K\) need
not be open. The quotient map \(p:P_X\to Q\) is an fppf
torsor, affine of finite presentation by descent. The induced
map \(v:Q\to P_Y\) is a monomorphism since the two pullbacks
of a pair of local lifts agree exactly when the lifts differ
by \(K\). It is locally of finite presentation by descent from
\(u\) along \(p\). Above a quasi-compact open \(V\) of \(P_Y\),
the quasi-compact \(u^{-1}V\) surjects onto \(v^{-1}V\).
Consequently \(v\) is a separated quasi-finite morphism of
finite presentation, and \(Q\) is a scheme by
\cite[Tag 0418]{picard:Stacks}. On every fibre over \(S\)
the group monomorphism \(v_s\) is quasi-compact and locally
of finite type over the field, hence again a closed immersion.
In particular it is finite.

Here is the dimension argument of Raynaud
\cite[XVI, Lemma 4.2, pp.~521--522]{ib:raynaud-xvi},
in the integral case needed here. Test affineness above a point
\(y\) of \(P_Y\) mapping to \(s\) in \(S\), passing to the
spectrum \(B\) of the completed local ring at \(y\).
This suffices by faithfully flat descent over the local ring
and spreading out over a neighbourhood of \(y\) for a morphism
of finite presentation. If \(s\) is generic, use finiteness
on that fibre. Otherwise \(\OO_{S,s}\) is a one-dimensional
local domain. For any nonzero \(\pi\) in its maximal ideal
the inverse image in \(B\) of the generic point of \(S\) is
the principal open \(D(\pi)\).

The base change \(Q_B\) splits as a finite part and a part
missing the closed point of \(B\). Indeed embed it as an open
in a finite \(B\)-scheme by Zariski's main theorem. The latter
is a finite disjoint union of local schemes by henselianity.
A summand whose closed point is in the open lies entirely in
it. In the other summands the remaining open misses every
point above the closed point of \(B\). Its fibre over \(s\)
is closed in \((Q_B)_s\), hence finite over \(B_s\).
Its image is therefore closed in the local scheme \(B_s\) and
misses the closed point. It is empty. The remaining open lies
over \(D(\pi)\) and is finite there by finiteness of \(v_\eta\),
being open and closed in \(Q_B\). Thus both parts are affine.
This proves affineness of \(v\), hence of \(u=v p\).
\end{proof}

In dimension zero this proves the field assertion of
\cite[p.~307]{ib:fga236err} and
\cite[Moduli Stacks, entry 52]{ib:agpic}.
Quasi-compactness of \(v_s\) matters
\cite[remark following the proposition on affine pullback]{ib:variation-paper}.
For example the constant group \(\ZZ\) over \(\QQ\) maps
monomorphically to \(\mathbf G_m\) by \(n\mapsto 2^n\).
The image is dense and misses \(-1\), and the source is
not quasi-compact. Compare the additive example in
\cite[VI B, 1.4.3]{ib:bertin-vib}. In dimension one the
argument needs no bound on the dimension of \(P_Y\). It
asserts neither affineness over the original base before
shrinking nor a conclusion for bases of larger dimension.

\subsection{The normal case by the numerical quotient}

There is a second proof for the finite maps suggested in
the letter. It applies also to proper surjections between
projective families with geometrically normal generic fibres
\cite[Part E, Theorem H11.N]{ib:picard-study}.
It identifies a different use of dimension one.

After shrinking, the groups \(H=P_X^\tau\) and \(H'=P_Y^\tau\)
are open and closed and of finite presentation. In fact after a
finite faithfully flat extension over an open one may separate
the finitely many geometric generic components, which are
disjoint by normality, and make each family flat with
geometrically integral fibres. Apply
Corollary~\ref{ib:bound-tau} on each piece and descend.
The generic fibres of \(H,H'\) are proper, by
Corollary~\ref{ib:proper-pic} for their neutral components,
and translation over the algebraic closure for their finitely
many other components. We can make \(H,H'\) flat and proper
by shrinking once more. For properness, take a projective
closure of each quasi-projective group of finite type here
and remove the image of its boundary, which misses the generic
point. Quasi-projectivity follows from the decomposition in
Theorem~\ref{ib:raynaud-pullback} and quasi-compactness. That last shrinking for properness
cannot in general be omitted, even for normal geometric
fibres, as Theorem~\ref{ib:missing-sign} shows
\cite[Part E, H11.N]{ib:picard-study}.

The quotient by a flat open and closed subgroup of finite
presentation is a separated unramified scheme. Indeed the
diagonal of the quotient pulls back along the product of the
torsors to the inverse image of the subgroup by subtraction.
It is open and closed by descent, and one applies
\cite[Tag 0418]{picard:Stacks} to the resulting separated locally
quasi-finite space. See Proposition~\ref{ib:num-quotient} for the
role of each hypothesis. Thus \(Q=P_X/H\)
and \(Q'=P_Y/H'\) are separated unramified schemes and the
two projections are proper flat surjections of finite
presentation. The induced map \(w:Q\to Q'\) is a monomorphism
by the inverse image assertion of Corollary~\ref{ib:bound-tau}.
There is also a direct check on curves
\cite[\emph{Detection under a proper cover}]{ib:variation-paper}.
On a geometric fibre take an integral curve \(C\subset X_s\).
The closure, with reduced structure, of a closed point of
\(Y\times_X\Spec k(C)\) gives a proper integral curve \(D\)
over \(C\), with finite function field extension. Then
\[
 \deg_D(g^*L)=[k(D):k(C)]\deg_C L .
\]
Contracted curves have degree zero. Hence the degree criterion
\cite[XIII, Theorem 4.6]{ib:sga6} detects triviality on the
two sides. Injectivity on geometric points suffices here,
since the equalizer of two maps to the unramified \(Q\) is
open, so if it contains all points it is the entire test scheme.

Given a quasi-compact open of \(Q'\), pull it back first to
\(P_Y\), then to \(P_X\). The result is quasi-compact by
properness of the projection and finite presentation of \(u\),
and surjects onto the inverse image in \(Q\). Thus \(w\)
is quasi-finite and separated. On an affine open of \(Q'\)
its source embeds as a quasi-compact open in a finite scheme
over that affine. This time the target has dimension at most
one, by local quasi-finiteness over \(S\). The finite scheme
is affine of dimension at most one and every quasi-compact
open in it is affine \cite[Tag 09N9]{picard:Stacks}.
Thus \(w\) is affine. In the factorization
\[
 P_X\longrightarrow P_Y\times_{Q'}Q\longrightarrow P_Y
\]
the first arrow is proper by the graph criterion over \(Q\),
and quasi-affine by the graph criterion over \(P_Y\).
It is therefore finite. The second arrow is affine by base
change from \(w\).

In the smooth birational suggestion, affineness should not
be confused with invariance of the full group. Blowing up a
point of a smooth projective surface adds the exceptional class.
Every pullback has degree zero on the exceptional curve, whereas
the exceptional line has degree \(-1\) there. This also explains
why the statement over a base open in the letter cannot be
read as an isomorphism on component groups.

\section{Restriction and the two leading variable coefficients}
\label{ib:restriction-bounds}

Suppose a set of line bundles becomes bounded on an ample section.
Can one recover a bound on the ambient scheme? A hyperplane
difference of Hilbert polynomials loses the constant term. On a
surface that loss can be fatal. In higher dimension it leaves the
three highest coefficients intact, in the sense made precise below.

The plan in \cite[scans 65--67]{ib:montpellier57} puts the
equivalence criteria beside the finiteness theorems. Existence
over fields and relative existence lead into these questions.
The discussion of the square and the cube, including divisorial
correspondences, and the discussion of separation and properness
both lead towards duality. The altered order of duality and
Albanese, the question about Torelli for curves and the tentative
final entry on local Picard groups and progroups belong to this
plan. Its numbers are independent of the numbering of this book.
The question mark about excluding N\'eron and Igusa should be read
with the actual use of both names on scans~70--71.

\subsection{Effective representatives on a surface}

The argument headed with Matsusaka's name on scans~68--69
and the account in \cite[\emph{Why a bounded family suffices}]{ib:booki}
start with a smooth projective integral surface \(V\) over an
algebraically closed field. For the attribution see also
\cite[pp.~305--306, after (vii) and (viii)]{ib:fga236err},
which refers to the result of Matsusaka \cite{ib:matsusaka57}.
We give the argument of the manuscript, with the qualifications
on the inequalities from \cite[scan 68]{ib:57-plan},
\cite[item 617]{ib:second-picard} and the comparison in
\cite[\S\S5.5--5.6]{ib:claude57}.

\begin{proposition}[A single Hilbert scheme on the surface]
\label{ib:matsusaka-surface}
Let \(H\) be ample and \(K\) a canonical divisor on \(V\).
Suppose \(D\) satisfies
\[
  (D-K)H>0,\qquad
  \chi(\OO_V)+\tfrac12 D(D-K)>0 .
\]
Then every divisor numerically equivalent to \(D\) is linearly
equivalent to an effective divisor. These representatives can
all be taken nonzero if \(DH>0\). Numerically trivial lines
form a union of finitely many components of the Picard scheme.
This union is \(P_V^\tau\).
\end{proposition}

\begin{proof}
For \(\Delta\) numerically trivial, \(K-D-\Delta\) has negative
ample degree, so has no section. Serre duality and surface
Riemann--Roch give
\[
 h^0(D+\Delta)=\chi(\OO_V)+\tfrac12 D(D-K)+h^1(D+\Delta)>0.
\]
It is \(D+\Delta\) that inherits the two inequalities.
Take \(D=nH\) for one sufficiently large \(n\), after replacing
\(H\) by a very ample multiple. Then \(DH>0\). The sequence
of any divisor \(B\) so obtained gives
\[
 \chi(\OO_B(tH))=\chi(\OO_V(tH))-\chi(\OO_V((t-n)H)),
\]
since the numerical classes of \(B\) and \(nH\) agree. Take
the open of effective Cartier divisors on the projective Hilbert
scheme of this polynomial. Indeed on a flat universal family
the ideal is flat over the parameter and invertibility on the
fibre is an open condition, as in Lemma~\ref{ib:effective-pic}.
The universal Cartier divisor minus \(nH\) maps this open to
\(P_V\). Numerical equivalence is constant on connected pieces
by restriction to curves. Select the components on which the
difference is numerically trivial. This also proves the
quasi-compactness assertion about the parameter on scan~69.

The image meets only finitely many components of \(P_V\),
and contains representatives of every numerically trivial class.
The corresponding subgroup modulo \(P_V^0\) is thus finite.
Conversely a class torsion modulo \(P_V^0\) has degree zero
on every integral curve. This identifies the open and closed
unions of components, with their full scheme structures.
On a smooth surface the integral curves are Cartier divisors,
so the intersection pairing on the quotient by \(P_V^\tau\)
has zero radical, as asserted at the end of scan~69.
\end{proof}

There are three boundary cases. On the plane \(D=K\) has
\(\chi(K)=1\) and no section. The term \(h^0(K-D)\) survives.
On \(E\times\mathbf P^1\) for an elliptic curve \(E\), pull
back a nontrivial line of degree zero from \(E\). It has
no section, \((D-K)H>0\) and \(\chi(D)=0\), by the product
formula. These examples separate the two weak inequalities
on scan~68. Finally \(D=0\) on the plane satisfies both strict
inequalities. Its only effective representative is zero.
Thus the sign \(>0\) for the divisors themselves on scan~69
also merits attention. The choice \(nH\) avoids all three cases.

\subsection{The coefficient lost on restriction}

We use the numbering of \cite[pp.~303--306]{ib:fga236err}.
There is a close match with the unnamed list on scans~71--72.
The roles of the first three assertions are respectively pullback
by a proper surjection, restriction to an ample zero scheme and
a test on two coefficients. The later references to (v), (vi),
(vii) and (viii) match finiteness of \(P^\tau\), bounds for
N\'eron--Severi groups, testing by finitely many curves and
numerical equivalence. This gives a reading of the question
in (ii) without identifying the particular copy of the list
that Grothendieck had before him
\cite[scans 71--72]{ib:57-plan}, \cite[items 618 and 685]{ib:second-picard}.

Here is the argument of Kleiman
\cite[XIII, 2.7--2.11, 3.8--3.13]{ib:sga6}.
We give a version of the induction using uniform vanishing
on a bounded family in place of the explicit polynomials
of XIII, 2.9. Compare the passage from the original smooth
case \cite[Theorem 4.1]{picard:FGA} to the supplement and
\cite[Moduli Stacks, entries 96--98, 104--105 and 112]{ib:agpic}.

\begin{theorem}[Two coefficients and ample restriction]
\label{ib:two-coefficients}
Let \(S\) be noetherian and \(Y/S\) projective, with relatively
ample invertible sheaf \(H\).
\begin{enumerate}
\item Suppose the geometric fibres are integral of dimension
\(r\geq2\). For a class \(L\) on such a fibre put
\[
 \chi(L(t))=\sum_{i=0}^r a_i\binom{t+i}{i},\qquad
 e=H^r,\quad d=L H^{r-1},\quad b=L^2 H^{r-2},
\]
where \(L(t)=L\otimes H^t\) and the products use first Chern
classes. A collection of these classes is bounded precisely
when \(\lvert a_{r-1}\rvert\) is bounded and \(a_{r-2}\)
is bounded below. Equivalently, \(\lvert d\rvert\) is
bounded and \(b\) is bounded below. Equivalently again,
there is a single \(N\) such that \(H^N\otimes L\) and
\(H^N\otimes L^{-1}\) are ample throughout.
\item Drop the integrality assumption. Let \(X\) be the zero
scheme of a section of \(H\), with inclusion \(f:X\to Y\).
On every geometric fibre and for every irreducible component
\(W\) of that fibre of \(Y\), suppose each irreducible
component of \(W\cap X\) has dimension at least two.
A set of classes is bounded if and only if its restrictions
to \(X\) are bounded. In particular
\(f^*:P_Y\to P_X\) is of finite type if both are schemes.
\end{enumerate}
\end{theorem}

For dimension one in (1), the degree alone suffices by
Proposition~\ref{ib:bound-fixed}, and in dimension zero the
Picard group of the integral geometric fibre is trivial.
In (2) it suffices that every \(W\) have dimension at least
three. The section may vanish identically on some components
or even on entire fibres. No flatness is required.

\begin{proof}
A bound implies all three tests in (1). For the coefficients
and the intersections use the polynomial
\(\chi(L^q\otimes H^t)\) on the finitely many flat pieces of
a parameter, as in Theorem~\ref{ib:bound-power}.
Its part of degree \(r\) is \((qL+tH)^r/r!\) by the
intersection formula \cite[XIII, 2.1--2.3]{ib:sga6}.
For the ample twists, use relative ampleness over the
quasi-compact parameter on the line and its inverse.
In turn the two ample twists give
\[
  -Ne<d<Ne,\qquad b+2Nd+N^2e>0
\]
by positivity of mixed intersections of ample classes.
Here \(e=a_r\) has only finitely many values, by considering
the structure sheaf. It suffices to prove sufficiency of
the coefficient and intersection tests.

We can replace \(H\) in (1) by a positive power, chosen
very ample. On intersections this scales \(d,b\) by fixed
positive factors. On coefficients the substitution \(t\mapsto mt\)
acts triangularly with diagonal \(m^i\), as is seen by
comparing powers of \(t\). This explains also the equivalence
with the ordinary monomial coefficients, including the direction
of the one-sided bound. The relation between degree and
the first variable coefficient is
\[
             d=a_{r-1}(L)-a_{r-1}(\OO).
\]
We may twist \(L\) by a fixed power of \(H\) to make \(d\leq0\).
Indeed on replacing \(L\) by \(L(j)\) the two intersection
numbers become \(d+je\) and \(b+2jd+j^2e\), and the binomial
coefficients of the Hilbert polynomial become
\[
                a_i(L(j))=\sum_{h=0}^{r-i}
                  \binom{j+h-1}{h} a_{i+h}(L).
\]
Apply \(i\) backward differences and evaluate at \(-1\)
to see the formula, valid also for negative \(j\). In
particular each test is invariant under a fixed twist.
For this and the surface estimate compare
\cite[XIII, 2.7--2.10]{ib:sga6} and the two readings of
the formulas in \cite[XIII, pp.~628 and 630]{ib:sga6fr}.

\emph{The surface step.}
Even without normality, bounded \(\lvert d\rvert\) gives a
uniform upper bound on \(\chi(L)\). To see this, choose a
general integral hyperplane curve \(C\) in each fibre, as in
Proposition~\ref{ib:bound-fixed}. The restrictions \(L_C\)
are bounded. Apply the curve case to the family of hyperplane
sections over the integral-fibre locus of the incidence
family, stratifying for flatness. This parameter is of finite
type by \cite[IV, 9.7.7 and 12.2.4]{ib:egaiv3}.
In particular their genera are bounded.
Choose a common \(m>0\) so that \(H^1(C,L_C(t))=0\) for
\(t\geq m\). This follows from boundedness and relative
Serre vanishing on flat pieces, or from the regularity proof
of Proposition~\ref{ib:bound-fixed}.
The exact sequence
\begin{equation}\label{ib:general-cut-sequence}
 0\longrightarrow L(t-1)\longrightarrow L(t)
              \longrightarrow L_C(t)\longrightarrow0
\end{equation}
gives \(H^2(L(m))=0\) by comparison with sufficiently high
twists. The dimensions \(h^0(L(m))\) are bounded by summing
the bounds on \(h^0(L_C(t))\) in this sequence, starting at
a fixed twist of negative degree on the surface. Thus
\(\chi(L(m))\le h^0(L(m))\) is bounded above. Undo the
twist using \(\chi(L(t))-\chi(L(t-1))=d+te+\chi(\OO_C)\).
The argument used only bounded absolute degree and therefore applies also to
\(L^{-1}\).

Now \(a_0=\chi(L(-1))\), so a lower bound on \(a_0\) bounds
\(\chi(L)\) below. A lower bound on \(b\) does the same,
because
\[
                \chi(L)+\chi(L^{-1})=b+2\chi(\OO).
\]
Indeed the second difference of the quadratic in \(q\)
at \(q=0\) is \(b\). Thus in either case the entire Hilbert
polynomial has only finitely many possibilities. This proves
(1) on surfaces by Proposition~\ref{ib:bound-fixed}.

\emph{Normal ambient fibres.}
Suppose \(r\geq3\), and suppose (1) proved in dimension
\(r-1\). First take geometrically normal integral fibres of
dimension \(r\). For the moment impose the coefficient test.
On each geometric fibre choose an integral hyperplane section
\(A\) satisfying \(S_2\). Indeed in the incidence proof in
Proposition~\ref{ib:bound-fixed} the total incidence variety
over that fibre is normal as a projective bundle over a normal
variety. Its generic fibre over the dual projective space is
normal by localization, hence \(S_2\). By generic flatness
and \cite[IV, 12.2.4(i),(viii)]{ib:egaiv3} there is a
nonempty open of integral \(S_2\) sections. We may choose
a rational point of this open over the algebraically closed
field of the fibre.

The coefficients of \(L_A\) are \(a_{i+1}\) by
\eqref{ib:general-cut-sequence} with \(A\) in place of
\(C\). Hence the \(L_A\) are bounded by induction, applied
to the universal family of the sections just used over its
finite type strata. We explain why the lost constant is
controlled. For a line \(F\) on a projective \(S_2\) integral
variety of dimension at least two,
\[
                     H^1(F(-n))=0\quad(n\gg0).
\]
Indeed embed in \(\mathbf P^v\) and view \(F\) as a sheaf
there. The sheaf \(\mathcal{E}\!xt^{v-1}(F,\omega_{\mathbf P^v})\)
vanishes at all closed points by depth and Auslander--Buchsbaum.
Now apply the projective duality and Serre vanishing argument
of Lemma~\ref{ib:dual-arrows}.

For \(F=L_A\) this vanishing holds with a \emph{uniform}
threshold \(n_0\geq1\). For each \(n\), vanishing is open
on flat parameter pieces by semicontinuity. These opens for
\(n\geq1\) cover the points representing our selected lines,
and a finite number suffice since the parameter is noetherian.
Vanishing at one such \(n\) persists for larger \(n\), since
on an integral hyperplane of \(A\) the restriction of
\(L_A(-n)\) has negative degree. Thus the exact sequence
gives an injection
\(H^1(L_A(-n-1))\hookrightarrow H^1(L_A(-n))\).
Take the largest of the finitely many indices.

Consequently
\[
       H^1(L(-n-1))\longrightarrow H^1(L(-n))
             \quad(n\geq n_0)
\]
is an isomorphism by the same sequence and \(d\leq0\).
On each ambient fibre the groups vanish for large \(n\)
by the depth argument. This proves vanishing already at
\(n_0\). Choose \(m\geq0\) a uniform regularity bound on
\(L_A\). As in Proposition~\ref{ib:bound-fixed}, cohomology in
degrees at least two vanishes for \(L(m)\), and \(h^0(L(m))\)
is bounded. Now also
\[
       h^1(L(m))\leq\sum_{t=1-n_0}^{m}h^1(L_A(t))
\]
is bounded, by semicontinuity on the finite type parameter
of the restrictions. We have bounded \(\chi(L(m))\) in both
directions. The backward differences take only finitely many
polynomials as values, and the value at \(m\) fixes the
constant of summation. Proposition~\ref{ib:bound-fixed}
proves the coefficient criterion for the normal fibres.

\emph{An arbitrary ample section.}
We next prove (2) in ambient dimensions at most \(r\),
using the normal case just obtained. Pullback always preserves
a bound. In the converse direction we may work stratum by
stratum on the base, and on a finite faithfully flat cover
of each stratum. A bound there gives one downstairs by
composing the parameter maps. We may further pull back on
\(Y\) along a finite surjection by
Corollary~\ref{ib:proper-bound}, taking the scheme inverse
image of \(X\). The restriction of a line upstairs will then
still belong to a bounded family.

Here are details of the reduction in
\cite[XIII, 3.8--3.10]{ib:sga6}. Over an integral base
work first over its geometric generic point. Form the disjoint
union of the normalizations of the reduced irreducible
components of the geometric generic fibre of \(Y\).
This gives a finite surjection since the schemes are of
finite type over a field. It descends to a finite field
extension and spreads out over a finite faithfully flat
cover of a nonempty open, as in the proof of
Theorem~\ref{ib:raynaud-pullback}. One can spread the
finite algebra, with its unit and product, by finite
presentation. Its support is all of \(Y\) after shrinking,
as the constructible image on the base of the missing
locus omits the generic point. Use generic flatness and
\cite[IV, 12.2.4]{ib:egaiv3} to keep each summand flat with
geometrically normal integral fibres of fixed dimension.
Shrink downstairs to accommodate all these choices by
finiteness of the cover. Noetherian induction deals with
the complement.

The pullback of \(H\) is ample on these pieces. On each
generic component the section either vanishes identically
or cuts an ample divisor, with the additional possibility
of missing a zero-dimensional component. These cases persist
after shrinking, by constructibility of the image of the
nonvanishing locus and by properness in the disjoint case.
The first case gives the identity, and in the last case the
geometric Picard group is zero. In the remaining case the
ambient dimension \(h\) is at least three. Indeed a nonzero
section of an ample line on a positive-dimensional proper
integral variety must vanish somewhere and cuts in pure
codimension one. Apply the dimension hypothesis to the
original geometric generic component. Finiteness and
surjectivity on this component preserve dimension.

Return here to the actual polarization \(H\), pulled back
to the chosen normal piece, before taking a very ample power.
The section is regular on each of its geometric fibres.
The polynomial of the restriction is exactly
\[
             \chi(L(t))-\chi(L(t-1))
                 =\sum_{i=0}^{h-1}a_{i+1}\binom{t+i}{i}.
\]
It takes finitely many values as a polynomial, by flat
stratification of a bound on the restrictions. In particular
\(a_h,a_{h-1},a_{h-2}\) are bounded since \(h-2\geq1\).
The normal case in dimension \(h\), with the change of
polarization already justified, gives a bound on the lines.
Combine the bounds on the disjoint summands by taking the
fibre product of the finitely many parameters over their
common base. This proves (2), including its last assertion
by Lemma~\ref{ib:bound-qc}. For ambient dimensions at most
two only the identity and the zero-dimensional case occur.

\emph{Return to the integral fibres.}
For either numerical test in (1), take one general integral
hyperplane on each geometric fibre for the very ample
polarization. On this hyperplane the coefficient test passes
down by the backward difference and the intersection test
by the projection formula. Induction therefore bounds the
restrictions over the family of hyperplanes. Apply (2) over
that parameter to the base change of \(Y\) and its universal
section. The ambient dimension is \(r\geq3\). A bound there
gives one on the original family by composition, since each
class was tested on a chosen section. This completes the
induction.
\end{proof}

\Needspace{7\baselineskip}
\begin{example}[The direction of the inequality]\label{ib:direction}
The word \emph{major\'es} in
\cite[Theorem 4.1, part \(b''\), p.~243]{picard:FGA} calls
for attention because the divisors in the theorem need not
be effective. For the two rulings \(A,B\) on
\(\mathbf P^1\times\mathbf P^1\), put \(H=A+B\),
\(D_m=m(A-B)\). Then
\[
  D_m H=0,\quad D_m^2=-2m^2,\quad
  \chi(\OO(D_m+tH))=(t+1)^2-m^2 .
\]
Thus upper bounds on both numbers allow infinitely many
polynomials \cite[Moduli Stacks, entry 98]{ib:agpic}.
Bounding both numbers in absolute value works. One can
dispense with the upper bound on the second, by
Theorem~\ref{ib:two-coefficients}. Requiring just an upper
bound on the first, even with the second fixed, would also
lose information. Take \(-mA\) for \(m\geq0\).
The diagonal of bidegree \((1,1)\) sees the trivial line
from every \(D_m\). This exhibits the failure of (2) for
an ample curve on a surface, even with all schemes smooth.
\end{example}

\subsection{The map over an open of the base}

\begin{lemma}[A normal component and any ample divisor]
\label{ib:normal-any}
Let \(V\) be a normal integral projective variety over
an algebraically closed field, of dimension at least two,
and \(D\) an effective ample Cartier divisor. The kernel
of \(P_V^\tau\to P_D^\tau\) is finite with connected Cartier
dual. In dimension at least three this is also the full
scheme kernel of \(P_V\to P_D\).
\end{lemma}

\begin{proof}
Compare \cite[XIII, 3.11--3.12]{ib:sga6}. The zero scheme of
the section need not be integral. In applying the argument
with global units, pass first to \(D_{\mathrm{red}}\).
For every connected finite \'etale cover of \(V\) the
inverse image of \(D\) is connected. Indeed the cover is
normal and integral, and the divisor pulls back to an
ample Cartier divisor \(B\). For \(a\gg0\) the degree-zero
and degree-one cohomology of \(\OO(-aB)\) vanish by
negativity and the depth argument above, using a very ample
multiple. Thus \(H^0(\OO_{aB})=k\), which gives the
connectedness. This proves surjectivity on \'etale fundamental
groups even for \(D_{\mathrm{red}}\). It also gives
\(H^0(D_{\mathrm{red}},\OO)=k\), since a proper connected
reduced scheme over this field has only constant functions.

The proof of Theorem~\ref{ib:kweon} now applies to the
restriction to \(D_{\mathrm{red}}\). Its inputs are properness
of \(P_V^0\) by Corollary~\ref{ib:proper-pic}, finite type
of \(P_V^\tau\) by Corollary~\ref{ib:bound-tau}, the two
constant-function assertions and the surjection just proved.
Kummer excludes prime-to-characteristic torsion and the
rigidified splitting argument excludes \(\mu_p\) in
characteristic \(p>0\). The kernel for \(D\) is a closed
subgroup of this finite group and its Cartier dual is a
quotient of a connected group, hence connected.

In dimension at least three the full kernel is of finite
type by Theorem~\ref{ib:two-coefficients}(2). Each geometric
point in the kernel has all its powers in this quasi-compact
subscheme, so is in \(P_V^\tau\). Since the latter is open,
the entire kernel factors through it.
\end{proof}

\begin{theorem}[The two maps on scan 72]\label{ib:ample-maps}
Under the hypotheses of Theorem~\ref{ib:two-coefficients}(2)
we have
\[
       (f^*)^{-1}(P_X^\tau)=P_Y^\tau .
\]
If \(S\) is integral, on a nonempty open the two maps
\[
 P_Y\longrightarrow P_X,\qquad
 P_Y/P_Y^\tau\longrightarrow P_X/P_X^\tau
\]
are quasi-affine of finite presentation between separated
schemes. The second is a monomorphism. If \(\dim S\leq1\)
both maps can be made affine on such an open.
\end{theorem}

\begin{proof}
The assertion about the inverse image follows by testing
all powers on each geometric fibre as in
Corollary~\ref{ib:bound-tau}. This gives a monomorphism of
the quotient sheaves, since differences of local lifts are
tested by that equality. For the first map follow
\cite[XIII, 3.8, pp.~637--639]{ib:sga6}.
Shrink \(S\) for existence and separation of the Picard
schemes by Theorem~\ref{ib:raynaud-pullback}. As in the
proof of Theorem~\ref{ib:two-coefficients}, after a finite
faithfully flat cover of an open take the finite surjection
\(Y'\to Y\) by families with geometrically normal integral
fibres, and put \(X'=X\times_Y Y'\). Make all four Picard
schemes separated and locally of finite presentation by
shrinking again. Consider the square
\[
\begin{array}{ccc}
 P_Y &\xrightarrow{\ u\ } & P_X \\
 {\scriptstyle a}\big\downarrow && \big\downarrow{\scriptstyle c}\\
 P_{Y'} &\xrightarrow{\ u'\ } & P_{X'} .
\end{array}
\]
The two vertical arrows can be taken quasi-affine of finite
presentation by Theorem~\ref{ib:raynaud-pullback}. The
bottom arrow is of finite type by
Theorem~\ref{ib:two-coefficients}(2), since the normal
summands have the three alternatives in its proof.
Its geometric kernels are finite by Lemma~\ref{ib:normal-any}
on summands with a proper nonempty cut, and trivial on
the others. Thus it is quasi-finite by translation.
Being separated, it is quasi-affine by Zariski's main theorem.
Consequently \(cu=u'a\) is quasi-affine. Since \(c\) is
separated, the graph of \(u\) over \(P_{X'}\) is closed in
\(P_Y\times_{P_{X'}}P_X\). Projection of this product to
\(P_X\) is quasi-affine by base change. Descend along the
finite faithfully flat cover. All these finite type separated
maps are of finite presentation since their targets are locally
noetherian.

For the quotients, the two torsion-component subgroups
are open of finite type, and can be taken flat by generic
flatness. They can also be taken closed. Indeed for each of
\(X,Y\) separately, spread out the reduced geometric generic
components as in Theorem~\ref{ib:raynaud-pullback}. We have
a proper surjection from their disjoint union over a finite
faithfully flat cover of an open. The families on that union
are projective flat with geometrically integral fibres. On
them closedness holds by Corollary~\ref{ib:bound-tau}. The
same corollary identifies the required subgroup with the
inverse image, and closedness descends. Hence we have separated
unramified quotient schemes by Proposition~\ref{ib:num-quotient}.
Their projections from \(P_Y,P_X\) are fppf torsors under
groups of finite presentation, in particular quasi-compact.

Above a quasi-compact open of the second quotient, first
take its inverse image in \(P_X\) and then in \(P_Y\).
Both are quasi-compact. The latter surjects onto the
inverse image in the first quotient. This proves the
missing quasi-compactness for the monomorphism. It is
locally of finite type over a locally noetherian target,
so is quasi-finite, separated and of finite presentation.
Again apply Zariski's main theorem.

Finally for \(\dim S\leq1\) apply the proof of
Theorem~\ref{ib:affine-curve} to \(u\). After the initial
quasi-affineness step that proof uses only a homomorphism
of separated group schemes locally of finite presentation,
quasi-affine of finite presentation over the target.
For the quotient map between the two numerical groups use
the same argument with trivial kernel. This includes the
field assertion in \cite[p.~307]{ib:fga236err}.
\end{proof}

In particular the injection on numerical lattices in
\cite[scan 71]{ib:montpellier57} follows over the geometric
field. The relative assertion used a bound \emph{before}
passing to the quotient. A monomorphism alone cannot provide
it, even if the group schemes are separated unramified with
free geometric fibres of rank at most one.

\begin{example}[A monomorphism on discrete fibres]\label{ib:degrees-missing}
Take \(S=\mathbf A^1_{\QQ}\) and \(s_i=(t-i)\) for \(i>0\).
In the constant group \(\ZZ_S\) keep the entire zero copy of
\(S\) and in each other copy take \(\coprod_{i>0}s_i\) with
its indicated map. The resulting disjoint union maps
monomorphically to \(\ZZ_S\), since in the fibre product
only equal indices and equal points meet. It is a separated
unramified group scheme. Add by the indices on each product
of summands, using \(s_i\to S\) when the sum is zero.
The group identities follow from the monomorphism.
Both torsion-component subgroups are their zero sections,
open and closed and flat over \(S\). The inverse image of
the copy indexed by \(1\) has no finite subcover by its point
summands, even after restriction to any nonempty base open.
Here each fibre map is a closed immersion. This is a test
of the proposed implication on group schemes, without any
claim that the source occurs as a Picard quotient.
\end{example}

\section{Which closed parts of the Picard scheme are proper?}
\label{ib:restriction-proper}

Over a field, numerical triviality bounds a set of components.
In a family, properness asks in addition for extensions along
traits. The question following \cite[Corollary 2.4]{picard:FGA}
separates three cases. One can ask for extension on every closed
part of finite type, on the neutral locus, or on all torsion
components. The ruling on scan~221 obstructs the first. The
behaviour on the other two is different.

\subsection{The neutral locus over a normal family}

\begin{lemma}[Descent of the reduced neutral group]\label{ib:red-descent}
Let \(G\) be a commutative group scheme locally of finite type
over \(k\). Suppose \(G^0_{\bar k}\) has no closed subgroup
isomorphic to \(\mathbf G_a\). Then \((G^0)_{\mathrm{red}}\)
is a smooth connected closed subgroup, and its formation
commutes with every field extension. For the Picard scheme of
a proper geometrically normal \(k\)-scheme it is an abelian
variety, also over an imperfect field.
\end{lemma}

\begin{proof}
Use Grothendieck's schematic image
\cite[Proposition 3.1 and Corollary 3.2]{picard:FGA},
\cite[p.~303]{ib:fga236err}. For the reduction to a finite
infinitesimal quotient see \cite[Groupoid Schemes, entry 5,
and Moduli Stacks, entries 60--61 and 100]{ib:agpic}.
Here is a direct way to see the factorization needed for the
image. Replace \(G\) by \(G^0\), which is of finite type
and geometrically connected. Over \(\bar k\) its reduction
\(H\) is a smooth subgroup. Indeed products of reduced schemes
of finite type over this perfect field are reduced, and
translation moves the smooth locus to the entire group.
As in Lemma~\ref{ib:torsion-dense}, the absence of an additive
subgroup makes \(H\) an extension of an abelian variety by a
torus. In particular every positive multiplication is
surjective on \(H\).

In characteristic zero the group is already smooth
\cite[Tag 047N]{picard:Stacks}. In characteristic \(p>0\),
let \(I\) be the nilradical on \(G_{\bar k}\) and
\(i\colon H\hookrightarrow G_{\bar k}\) the inclusion.
The map
\[
  I/I^2\longrightarrow i^*\Omega^1_{G_{\bar k}/\bar k}
\]
is injective. Locally the quotient by \(I^2\) admits a
section of the projection to the quotient by \(I\), by
smoothness of \(H\). Taking the difference with the resulting
projection onto the split summand gives a derivation into
\(I/I^2\) that is the identity on the ideal. Now the differential
of \([p]\) vanishes, by translation from the identity.
Pullbacks of sections of \(I\) therefore lie in \(I^2\).
Iteration and nilpotence show that some \([p^a]\) factors
through \(H\). Its schematic image equals \(H\), since the
restriction to \(H\) is surjective and \(H\) is reduced.

The schematic image of the same multiplication over \(k\)
commutes with flat base change, by quasi-compactness
\cite[Tag 081I]{picard:Stacks}. It is therefore a smooth
closed subgroup over \(k\) with the full underlying space,
hence the reduction. Its smoothness ensures that it stays
the reduction over any field extension. For the Picard
assertion use Corollary~\ref{ib:proper-pic} over \(\bar k\)
on each connected component. A proper group contains no
closed additive group, and a smooth connected proper group
over a field is an abelian variety.
\end{proof}

\begin{lemma}[A proper component through a section]\label{ib:proper-section}
Let \(W\to S\) be separated and locally of finite type over
a locally noetherian scheme, with a section \(e\). Suppose
the connected component of \(e(s)\) in \(W_s\) is proper.
Over an open neighbourhood of \(s\) the union of the fibre
components through the section is closed, and with its
reduced structure is proper.
\end{lemma}

\begin{proof}
For a morphism of finite presentation this is
\cite[IV, 15.6.8 and 15.7.9]{ib:egaiv3}. For the passage
to locally finite type compare the proof of 15.6.9 and
\cite[More on Morphisms, entries 8 and 24]{ib:agpic}.
Take the base affine about \(s\) and a quasi-compact open
\(V\) of \(W\) containing the specified proper component.
Shrink the base so the section lies in \(V\). Then \(V\)
is of finite presentation over the base.

Here is the local argument for \(V\). Over the henselization
at \(s\) the specified component of the closed fibre extends
to an open and closed proper subscheme of \(V\)
\cite[Tag 0CT9]{picard:Stacks}. The mechanism is Stein
factorization for a proper scheme, followed by lifting the
corresponding idempotent over the henselian ring. In the
quasi-projective case one takes a projective closure first.
The selected component is open and closed in its special
fibre by openness of \(V\) and properness of the component.
The lifted part misses the boundary, since its intersection
with the boundary is proper with empty closed fibre. For a
general separated \(V\) use Chow's lemma. Apply this argument
to the inverse image of the component under the proper
surjection from a quasi-projective scheme. The lifted part
and its complement have closed images. Their intersection
is proper with empty closed fibre, so the images give the
required decomposition downstairs.

The decomposition and properness descend to some \'etale
neighbourhood of \(s\), by finite presentation and
\cite[IV, 8.8.2 and 8.10.5(xii)]{ib:egaiv3}. We may shrink
it so the section lies in the proper summand \(V'\).
Write the Stein factorization of \(V'\) as
\(V'\to B\to S'\) over this neighbourhood. The desired
locus in \(V'\) is the inverse image of the image of the
section in \(B\). Indeed \(B\) is finite over \(S'\)
and the first map has geometrically connected fibres.
Thus the locus is closed and proper with its reduced
structure. The selected components commute as sets with
base change, since each is connected and has a rational
point \cite[Tag 055M]{picard:Stacks}. The assertion descends
to the open image of \(S'\), by \'etale descent of closedness
and properness. Reduction commutes with the \'etale pullback.

Finally the resulting locus in \(V\) is closed in \(W\)
over this open, by properness and separatedness of \(W\).
In each fibre it is also open in the component of \(W\)
through \(e\), being a component of the open \(V\) in
a locally noetherian fibre. Connectedness now gives the
whole component. This last step prevents the choice of
\(V\) from losing part of a nearby fibre.
\end{proof}

\begin{proposition}[Normal fibres and the neutral locus]\label{ib:normal-neutral}
Let \(X\to S\) be proper and flat with geometrically normal
fibres over a locally noetherian scheme. Suppose the fppf
Picard sheaf is represented by a scheme \(P\). Then \(P\)
is separated, and the union of the fibrewise identity
components is closed in \(P\) and proper over \(S\) with its
reduced structure. The locus \(P^\tau\) is open and closed
and of finite type over \(S\). Also \(P^\rho\) is closed,
and so is \(P^\sigma\) in equal characteristic.
\end{proposition}

\begin{proof}
See \cite[Theorem 1.1 and Corollary 2.3]{picard:FGA}
and \cite[Moduli Stacks, entry 62]{ib:agpic}.
Recall the conventions of Section~\ref{ib:variation-components}
for the three orders. The representing scheme is locally
of finite type, since the Picard functor commutes with
filtered affine limits. To check separatedness test a
discrete valuation ring, and pass to its strict henselization,
which is faithfully flat. The finite part of the Stein
factorization of the family is \'etale, by properness,
flatness and geometric reducedness
\cite[Tag 0E0D]{picard:Stacks}. It splits. The family is a
finite disjoint union of families with geometrically
connected normal fibres, hence geometrically integral fibres.
The Picard sheaf is the product of those of the summands,
as is seen by sheafifying the product of the absolute
Picard groups. For each summand the Picard sheaf is separated
\cite[Tag 0DNJ]{picard:Stacks}. This proves uniqueness in
the valuative test, as required by \cite[Tag 0207]{picard:Stacks}.

Apply Corollary~\ref{ib:proper-pic} to the fibres and
Lemma~\ref{ib:proper-section} to \(P\) with the unit section.
Proposition~\ref{ib:component-order} gives the closedness
and openness assertions. For finite type apply
Corollary~\ref{ib:bound-tau} on noetherian base opens.
\end{proof}

Only the support of the neutral locus has been used here.
Taking the reduced induced structure need not even give
the neutral group scheme on a single nonreduced Picard
fibre. A section over a reduced trait whose generic point
lies on that support does factor through it, by schematic
density. If \(X\) has geometrically connected fibres and a
section, the extended Picard class is represented by a line
bundle. Indeed the fibres have just the constant functions
geometrically, so functions come universally from the base,
and rigidification along the section gives effective descent.

\subsection{Extending a divisor in codimension three}

\begin{theorem}[Proper closed parts]\label{ib:proper-pieces}
Under the hypotheses of Proposition~\ref{ib:normal-neutral},
assume in addition that the geometric fibres are local
complete intersections, smooth at points of codimension
at most two. Then every closed subscheme of \(P\) of
finite type over \(S\) is proper over \(S\). In particular
this holds for a proper smooth family with represented
Picard sheaf, and for each summand in a decomposition
of \(P\) as a disjoint union of schemes of finite type
over \(S\).
\end{theorem}

\begin{proof}
Grothendieck gives the smooth argument in
\cite[Theorem 2.1(i), p.~231]{picard:FGA} and the extension
in Remark~2.2. The divisor in the last step on p.~231 is
on \(X\), where factoriality is needed. We use the
codimension argument in \cite[Moduli Stacks, entries
55--57 and 59]{ib:agpic}. There is a distinction between
proving factoriality of a local ring on the total space
and proving that one particular divisor is Cartier.

First take \(S=\Spec R\) for a discrete valuation ring
with fraction field \(K\) and uniformizer \(\pi\).
The assumptions on the geometric fibres imply normality
by the Cohen--Macaulay property and regularity in codimension
one. The total space is normal as well. At a special point
the local ring is a complete intersection, since it is flat
over the regular ring \(R\) with complete intersection
fibre \cite[Tag 09Q7]{picard:Stacks}. At a point of height one
over the closed point, the special fibre is regular, so the
total space is regular there. Indeed lift generators of
the maximal ideal modulo \(\pi\) and add \(\pi\), using
the dimension drop by one for the nonzerodivisor \(\pi\).
On the generic fibre we already have normality. This gives
both conditions in Serre's criterion throughout.

Take a line bundle on the generic fibre. Choose a rational
trivialization on each component and close the prime divisors
of the resulting Cartier divisor with their coefficients.
This gives a Weil divisor \(D\) on \(X\), since flatness
excludes vertical components of \(X\). It is Cartier at
all points of height at most three. On the generic fibre
this holds by construction. At the remaining such points
the local dimension on the special fibre is at most two.
The smoothness assumption makes the fibre regular there
and the generator argument again proves regularity on \(X\).

If \(D\) fails to be Cartier, take the generic point \(x\)
of a component of the noninvertibility locus of the
reflexive sheaf \(\OO_X(D)\). The local ring \(A=\OO_{X,x}\)
is a complete intersection of dimension at least four.
By \cite[XI, Theorem 3.13(ii)]{ib:sga2} it is parafactorial.
The restriction of the sheaf to the punctured spectrum
is invertible by the choice of \(x\), hence trivial there.
Reflexivity on the normal scheme extends the trivialization
across the closed point. This contradiction proves that
\(D\) is Cartier. The induction underlying the Samuel
criterion \cite[XI, Corollary 3.14]{ib:sga2} has thus
been applied to a divisor already Cartier on the generic
fibre. A singular point of height three on that fibre
need not be regular on the total space.

Return to the general base and let \(Z\subset P\) be
closed and of finite type over \(S\). For the valuative
criterion take any discrete valuation ring \(R\) over
\(S\) and a \(K\)-point of \(Z\) above the given generic
point. This is a relative class. Some finite field
extension \(K'/K\) makes it the class of an actual line
bundle, by taking a closed point of a finitely presented
fppf cover on which there is one. Choose a valuation ring
\(R'\) over \(R\) in \(K'\). It is again discrete since
its value group contains that of \(R\) with finite
index, and
\(R'\) is faithfully flat over \(R\). Apply the divisor
argument over \(R'\). The resulting point of \(P(R')\)
factors through \(Z\) by schematic density. On
\(R'\otimes_R R'\) the two pullbacks agree after inverting
\(\pi\), and therefore agree everywhere by flatness over
\(R\) and separatedness of \(P\). Faithfully flat descent
gives the point of \(Z(R)\), necessarily unique. Apply
\cite[Tag 0208]{picard:Stacks}.
\end{proof}

\begin{corollary}[Projective pieces]\label{ib:projective-pieces}
Let \(S\) be noetherian, \(X/S\) projective and flat with
geometrically integral fibres, and fix a relatively very
ample line bundle \(H\). If the geometric fibres are local
complete intersections smooth in codimension at most two,
then \(P\) exists and each Hilbert polynomial piece \(P^Q\)
and the subgroup \(P^\tau\) are projective over \(S\).
\end{corollary}

\begin{proof}
Compare \cite[Theorem 3.1]{ib:fga232},
\cite[Corollary 2.4 and Theorem 4.1]{picard:FGA} and
\cite[Moduli Stacks, entries 96 and 99]{ib:agpic}.
For the smooth case see also
\cite[Corollary 4.2]{picard:FGA}. The fibre hypotheses
imply geometric normality. Recall from the proof of Theorem~\ref{ib:raynaud-pullback}
that \(P\) exists and is covered by increasing opens
each a disjoint union of quasi-projective schemes over
\(S\). The locally constant polynomial of a line in a
flat family gives the open and closed condition
\(\chi(L\otimes H^t)=Q(t)\), which descends from a cover
carrying a line. By Proposition~\ref{ib:bound-fixed} and
Lemma~\ref{ib:bound-qc} this piece is quasi-compact.
The same is true of the open and closed \(P^\tau\) by
Proposition~\ref{ib:normal-neutral}. For either piece one
term of the increasing cover thus suffices, and within it
only finitely many summands are needed. This gives
quasi-projectivity, since a finite disjoint union admits
a relatively ample line obtained by using one on each
summand. Properness follows from
Theorem~\ref{ib:proper-pieces}, so quasi-projectivity gives
projectivity \cite[Tag 0BCL]{picard:Stacks}.
\end{proof}

\subsection{A ruling which disappears}

The boundary in \cite[Remark 2.2]{picard:FGA} can be
seen directly from Example~\ref{ib:cone-rulings}. Take
\(R=k[[u]]\) with \(k\) algebraically closed of
characteristic different from two and write
\[
            x_0x_1-x_2^2+u^2x_3^2=0 .
\]
This is the example of \cite[Moduli Stacks, entries
58--59]{ib:agpic}. Indeed write \(x_0=x+iy,\ x_1=x-iy\),
\(x_2=iz,\ x_3=t\), where \(i^2=-1\), and substitute
\(\lambda=-u^2\) in the earlier family. The ordering
cover splits over the punctured trait. Consequently each
ordered pair of unequal degrees gives a whole open and
closed copy of the generic point in \(P\). Each such copy
is of finite type over the trait and fails properness.
The geometric special fibre is a normal complete intersection
with its singular point in codimension two.

There is a second way to see the obstruction for \((1,0)\).
On the generic fibre its degree against the hyperplane
is one, and on the cone every such degree is even. For
the latter calculation resolve the vertex by the ruled
surface
\(\mathbf P_{\mathbf P^1}(\OO\oplus\OO(2))\), in the
quotient convention. The tautological system maps it to
the cone by the three quadratic coordinates on the base
and the remaining constant coordinate. Its section \(C\)
from the quotient onto \(\OO\) contracts to the vertex.
The normal line of \(C\) is \(\OO(-2)\), and a fibre
\(F\) meets \(C\) once. A pulled-back line \(aC+bF\)
has zero intersection with \(C\), so \(b=2a\). The
hyperplane pulls back to \(C+2F\), by restriction to \(F\)
and to \(C\). Hence its intersection with the pulled-back
line is \(2a\). Constancy of the Hilbert polynomial would
preserve degree, even after extending the trait.

The ruling \((1,0)\) has infinite order in the component
group. In this example \(P^\tau\) is just the identity
section. To decide the question after Corollary~2.4 of
\cite{picard:FGA} one needs a disappearing class of
\emph{finite} order. Section~\ref{ib:variation-sign} gives
one of order two.

\chapter{Reduction, models and deformation}
\label{ib:reduction}

An elliptic curve over a discretely valued field gives a sequence
of finite group schemes, its kernels of multiplication by \(p^n\).
Suppose the whole sequence extends over the valuation ring as a
\(p\)-divisible group. Does the elliptic curve itself have good
reduction? The note at the head of scan~37 of cote~6 asks this
when \(j\) is integral \cite{ib:montpellier6}. In residue
characteristic \(p>0\) the answer is yes, even without the
qualification on \(j\). There is a second question once the group
has a torus. What exactly should extend?

\section{Good reduction with unchanged ranks}
\label{ib:unchanged}

In the typescript on N\'eron models and \(p\)-divisible groups,
the corollary begins on one sheet and ends on the next
\cite[scans 50--51, typescript pp.~3--4]{ib:montpellier100}.
The group in the hypothesis lives over the generic point. A
correction puts the characteristic condition on the residue
field. A marginal note asks for the meaning of good reduction.
We leave the authorship of the typescript open. For the English
texts see \cite[cote 6, scans 33--37, and cote 51, scans 2--6]{ib:archive-en}
and \cite[scans 48--53]{ib:en100}.

Let \(R\) be a discrete valuation ring with fraction field \(K\)
and residue field \(k\) of characteristic \(p>0\). Consider a
semiabelian variety with its exact sequence
\begin{equation}\label{ib:seqsemi}
  0\longrightarrow T_K\longrightarrow E_K\longrightarrow A_K
   \longrightarrow 0 .
\end{equation}
Here \(T_K\) is a torus of rank \(r\) and \(A_K\) an abelian
variety of dimension \(g\). We ask for an extension of the
\emph{sequence} to an extension of an abelian scheme by a torus
over \(R\). Both numbers \(r,g\) then stay fixed. For instance,
when \(r=0\) a N\'eron identity component with a torus of positive
rank in its otherwise semiabelian special fibre does not suffice.
Over a \(p\)-adic field compare Matev
\cite[Definition 4.1.3 and Lemma 4.1.15]{ib:matev}.
We use commutative groups and exactness of fppf sheaves.

\begin{theorem}[Good reduction of a semiabelian variety]
\label{ib:good-semi}
The following are equivalent.
\begin{enumerate}
\item Sequence \eqref{ib:seqsemi} extends as above.
\item \(T_K\) extends to a torus and \(A_K\) to an abelian scheme.
\item \(E_K[p^\infty]\) extends to a \(p\)-divisible group over \(R\).
\end{enumerate}
In the third condition no filtration of the extending group is
prescribed.
\end{theorem}

We give the argument of GPT-6 Astra
\cite[no.~50]{ib:cote100-study},
\cite[Theorem 1.2 and \S5]{ib:formal5}. The recovery of the torus
from the third condition is the point at issue. The proof will
also explain why taking closures level by level needs a further
argument. For the use of this criterion beside Raynaud's extension
theorem see also Tome~II.A, \S6.1 \cite{ib:neron-IIA}.

\subsection{Flat closure on a trait}

The opening proposition under the names of Shimura and Koizumi
\cite[scans 3--6, Proposition 1 and Corollaries 1--4]{ib:montpellier51}
begins with an arbitrary quasi-coherent module. This generality
explains both the product assertion needed for a group law and
the limitation of the argument. Neither the module nor the
ambient scheme needs to be flat. See the treatment by GPT-6 Astra
in \cite[nos.~45162--45164, \emph{Flat closure without ambient
flatness}]{ib:checks51} and the affine calculation in
\cite[\emph{Saturating the ideal of a generic subgroup}]{ib:booki}.

\begin{lemma}\label{ib:trait-closure}
Let \(X/R\) be a scheme and \(\mathcal F\) a quasi-coherent module
on \(X\). Each quasi-coherent quotient of \(\mathcal F_K\) extends
uniquely as an \(R\)-flat quasi-coherent quotient of \(\mathcal F\).
This construction respects external tensor products over \(R\) and
flat base change, with the generic open pulled back as well.
In particular the schematic closure of a closed subgroup of the
generic fibre of an \(R\)-group scheme is its unique flat closed
subgroup extension inside that scheme.
\end{lemma}

\begin{proof}
On an affine open let \(M\) be the module and write the quotient
as \(M[1/\pi]\twoheadrightarrow Q\), where \(\pi\) is a
uniformizer. Take
\[
  M\big/\ker\bigl(M\longrightarrow Q\bigr).
\]
Its formation commutes with localization, and the image in \(Q\)
has no \(\pi\)-torsion. Thus it is flat over \(R\). It is the
smallest quotient inducing the given one, since the kernel of any
such quotient lies in the displayed kernel. Equality holds for every
flat quotient by injectivity of localization at \(\pi\) on that
quotient. Equivalently, on scan~4 Grothendieck divides the smallest
quotient by its \(\pi\)-torsion and invokes minimality.
For the same assertion and the largest subsheaf giving the
generic kernel see Grothendieck
\cite[Lemma 3.7]{ib:hil61}, in the proof of projectivity
of the quotient scheme.

Flat base change preserves this kernel. On a product of two
affines the external tensor product of the image modules is again
a flat quotient with the required generic fibre, hence is the
prescribed image. Apply this to quotients of the structure sheaf.
The product of two flat closures is the closure of the product.
The inverse image of the closure under multiplication contains
the product of the generic subgroups, hence its closure. The same
argument applies to inverse and identity. The subgroup over \(R\)
in the conclusion on scan~6 is thus \(H\), the closure, where the
sheet repeats the generic symbol \(H'\). See the reading of
GPT-6.2 Astra \cite[scan 6 and Remark R1]{ib:reading51}.
\end{proof}

For \(\mathcal F=\mathcal O_X\) the kernel is the ideal of a
closed subscheme. The construction remembers its entire generic
scheme structure. But intersections need not commute with the
construction. This already matters for the kernel of a homomorphism
on the special fibre. Compare the finite map to the closure in
Proposition~\ref{igusa:closure}.

\subsection{A kernel that acquires a finite summand}

The following example is due to Zink and Messing, as reported by
de Jong \cite[p.~225]{ib:djerr}. It concerns Lemma~2.1(iii) and
the semistable filtration in Definition~2.2 of
\cite{ib:djhom}. One must require the sheaf kernel and cokernel
in that definition to be \(p\)-divisible groups over the base.
The extension theorem for homomorphisms remains available.

\begin{example}\label{ib:zm-kernel}
Over \(R=k[[t]]\), with \(k\) algebraically closed of characteristic \(p\),
there is a homomorphism of \(p\)-divisible groups whose fppf
kernel on the generic fibre is a \(p\)-divisible group and whose
kernel on the special fibre has a direct summand \(\alpha_p\).
\end{example}

\begin{proof}
Take a supersingular elliptic curve over \(k\), with
\(p\)-divisible group \(D\). Its Frobenius kernel gives
\(i:\alpha_p\hookrightarrow D\). Indeed this kernel has rank \(p\)
and is connected, and so is its Cartier dual, the kernel of
Verschiebung \cite[Corollaries 1.3(ii) and 2.2]{ib:oda69},
since \([p]=VF\) by \eqref{ib:versch-products}
and the only geometric \(p\)-torsion point is the identity.
A nonzero tangent vector of the dual is a nonzero primitive
element of the coordinate ring of the kernel, by dualizing
the derivation identity at the augmentation. Such a vector
exists by Nakayama's lemma. The primitive element has zero
\(p\)-th power, so gives a nonzero homomorphism to
\(\alpha_p\). Its image is all of \(\alpha_p\), since a proper
nontrivial subgroup would have ideal \((x^j)\) with \(1<j<p\),
incompatible with the binomial expansion of
\((x\otimes 1+1\otimes x)^j\). Equal ranks now give an
isomorphism. Compare Example~\ref{ib:ns-wild} for the change
of the Frobenius kernel in a family.

Write \(D'=D/i(\alpha_p)\). Over \(R\) take the embedding
and the homomorphism
\[
 \begin{split}
 j:\alpha_{p,R}&\longrightarrow D_R^2,\qquad
       a\longmapsto (i(a),i(ta)),\\
 \gamma:D_R^2/j(\alpha_{p,R})&\longrightarrow D'_R,\qquad
       [(x,y)]\longmapsto [y].
 \end{split}
\]
The scalar \(t\) acts on the source \(\alpha_{p,R}\) of \(i\).
The first projection identifies the graph with \(i(\alpha_{p,R})\),
so it is a closed finite flat subgroup.

Here is the finite-level justification for both quotients.
If a finite locally free \(C\subset P[p^a]\) lies in a
\(p\)-divisible group \(P\) of height \(h\) over our trait or field,
the inverse image of \(C\) under multiplication by \(p^n\)
in \(P[p^{a+n}]\) is a torsor over \(C\) under \(P[p^n]\).
Its quotient by translation by \(C\) is precisely
\((P/C)[p^n]\). The affine quotient theorem
\cite[Tag 03BM]{picard:Stacks} applies to this finite locally
free equivalence relation. The resulting invariant algebra is
finite over the noetherian base as a submodule of a finite module,
and flat by faithfully flat descent. Dividing the ranks gives
\(p^{nh}\). Multiplication by \(p\) on \(P/C\) is locally
surjective, and every section locally comes from a finite level.
These are the required \(p\)-divisible groups.

Before dividing out the graph, the kernel of the map to \(D'_R\)
is \(D_R\times i(\alpha_{p,R})\). Over \(K\) subtract
\(j(t^{-1}b)\) from \((x,i(b))\). Each class has a unique
representative with second coordinate zero. Over \(k\) the
graph lies entirely in the first factor. Consequently
\[
 \ker(\gamma_K)\simeq D_K,\qquad
 \ker(\gamma_k)\simeq D'\times\alpha_p .
\]
The last summand is killed by \(p\) and is nonzero as an fppf
sheaf. Multiplication by \(p\) on the special kernel therefore
fails to be surjective.
\end{proof}

The ranks here refer to finite flat group schemes.
In particular the extra factor has rank \(p\), although over
every extension field it contributes only the identity. At level
\(p^n\) the two kernels of the restrictions of \(\gamma\) have
ranks \(p^{nh}\) and \(p^{nh+1}\) for \(h=\operatorname{ht}D\).
Thus the special kernel at this level cannot be the fibre of
the flat closure of the generic one.

\subsection{The multiplicative subgroup}

We use the full faithfulness theorem of Tate and de Jong.
Over an integrally closed noetherian domain \(B\) with fraction
field \(L\), restriction induces a bijection
\begin{equation}\label{ib:hom-bt}
 \operatorname{Hom}_B(P,Q)\ \xrightarrow{\ \sim\ }\
 \operatorname{Hom}_L(P_L,Q_L)
\end{equation}
for \(p\)-divisible groups \(P,Q\) over \(B\).
See Tate \cite[Theorem 4, pp.~180--181]{Tate67} for
\(\operatorname{char}L=0\) and de Jong
\cite[Theorem 1.1 and Corollary 1.2]{ib:djhom},
\cite[Theorem 2, p.~261]{ib:djicm}. On a trait in equal
characteristic \(p\) the crystalline full faithfulness theorem
assumes a \(p\)-basis. For the assertion on groups one can pass
to a complete discrete valuation ring with algebraically closed
residue field as in Tate's reduction, where such a basis exists.
Indeed membership of the coefficients of a generic map of finite
free Hopf algebras in the valuation ring can be tested after this
extension. For the normal base the same test at all primes of
height one suffices, locally trivializing the finite projective
modules. Compatibility and the Hopf identities can all be tested
generically. This is a theorem for the \emph{system} of levels.
It says nothing about extending an arbitrary map given at just
one level.

\begin{proof}[Proof of Theorem~\ref{ib:good-semi}]
Clearly 1 implies 2. Under 1, write \(T,E,A\) for the extending
groups. Multiplication by \(p^n\) gives
\[
 0\longrightarrow T[p^n]\longrightarrow E[p^n]
 \longrightarrow A[p^n]\longrightarrow 0 .
\]
Indeed, lift a torsion section locally to \(E\) and subtract
a local \(p^n\)-th root in \(T\) of its multiple. The middle term
is a torsor over the last under the first, hence finite locally
free of rank \(p^{n(r+2g)}\). Multiplication by \(p\) is locally
surjective on both ends of the original extension, hence also in
the middle. This proves 3, as in
\cite[Lemma 1.4.6]{ib:matev}.

\emph{From 3 to the torus in 2.}
Let \(M/R\) extend \(E_K[p^\infty]\). Choose a finite separable
extension \(L/K\) splitting \(T_K\), and take the integral closure
\(B\) of \(R\) in \(L\). Choose a \(K\)-basis in \(B\) by clearing
denominators. Traces of integral elements against this basis are
integral and lie in \(K\), hence in \(R\). Nondegeneracy of the
trace pairing places \(B\) inside the finite free trace dual of
the span of the basis over \(R\). Thus \(B\) is finite free of
positive rank over \(R\), even without an excellence hypothesis.
It is a normal semilocal domain.

Dualize the inclusion of the split toric \(p\)-divisible group.
By \eqref{ib:hom-bt} its dual extends to
\[
 q:M_B^\vee\longrightarrow
           (\mathbf Q_p/\mathbf Z_p)^r_B .
\]
At level \(n\), the map \(q_n\) is generically faithfully flat by
Cartier duality. On the right each element of
\((\mathbf Z/p^n\mathbf Z)^r\) specifies an open and closed copy
of \(\operatorname{Spec}B\). The inverse image of that copy is
open and closed in \(M_B^\vee[p^n]\), hence finite locally free
over \(B\). Its rank is positive generically and constant because
\(B\) is connected. Thus \(q_n\) is faithfully flat. Dualizing
back gives compatible closed immersions
\[
   \mu_{p^n,B}^{\,r}\ \hookrightarrow\ M_B[p^n].
\]
This check on components is the extra step which makes the argument
work despite Example~\ref{ib:zm-kernel}.

Take the schematic closure \(U_n\) of \(T_K[p^n]\) in \(M[p^n]\).
It is finite flat, and by Lemma~\ref{ib:trait-closure} its base
change to \(B\) is precisely the subgroup just obtained. In
particular each \(U_n^\vee\) is finite \'etale. The exact sequences
\[
  0\longrightarrow U_m\longrightarrow U_{m+n}
       \xrightarrow{[p^m]} U_n\longrightarrow0
\]
hold by faithfully flat descent from \(B\). The maps are restrictions
of those of \(M\), as can be checked on the generic fibre by
flatness of the sources. Thus \(U=\bigcup U_n\) is a
\(p\)-divisible subgroup of height \(r\).

We still have to recover an \emph{integral} character lattice.
Let \(X=X^*(T_K)\) and let \(\rho\) be its Galois action. Since
the image of \(\rho\) is finite, one can choose \(n\) so large
that reduction modulo \(p^n\) separates all its matrices. This
also takes care of \(p=2\), where reduction modulo 2 alone
would identify \(1\) and \(-1\). On the geometric generic fibre
\(U_n^\vee\) gives \(X/p^nX\) with its action. Take a connected
finite \'etale Galois cover of \(\operatorname{Spec}R\) splitting
\(U_n^\vee\). Its generic fibre is connected by normality, and
the action on \(X\) already factors through the group of the
cover by the choice of \(n\). Descend the split torus along this
cover with the given action on characters. Equivalently, descend
the group algebra of \(X\), with coproduct \(e^x\mapsto e^x\otimes
e^x\). This gives \(T/R\) with the prescribed generic fibre.

\emph{From 3 to the abelian scheme in 2.}
Set \(P=M/U\) as an fppf sheaf. There is an equality
\[
  P[p^n]=M[p^n]/U_n .
\]
For a section on the left lift locally to \(M\). Its \(p^n\)-fold
multiple belongs to \(U\), so subtract from the lift a local
\(p^n\)-th root of that multiple in \(U\). This proves surjectivity,
and the kernel is \(U[p^n]=U_n\). As in
Example~\ref{ib:zm-kernel} the quotient on the right is finite
locally free, here of rank \(p^{2ng}\). Divisibility passes to
\(P\) and \(P_K=A_K[p^\infty]\). The good reduction theorem for
abelian varieties \cite[IX, 5.10--5.11]{ib:sga7ix},
\cite[Theorem 3, p.~261]{ib:djicm} now gives \(A/R\).
We explain this step in \S\ref{ib:raynaud-abelian} below.

\emph{From 2 to 1.}
For a torus \(T\) and an abelian scheme \(A\), pushing out by
characters gives the Barsotti--Weil isomorphism
\[
 \operatorname{Ext}^1_R(A,T)
    \simeq \operatorname{Hom}_R(X^*(T),A^\vee)
\]
of \cite[VIII, 3.7, (3.7.1), pp.~263--264]{picard:SGA7}.
See also \cite[Proposition 1.4.7]{ib:matev}. On a finite
\'etale splitting cover the generic class is a tuple of points
of \(A^\vee\) over the fraction fields of the components.
Properness extends each over every local ring at a closed point
of the cover. The resulting sections glue by separatedness
and keep the transformation rule under a change of basis of
characters, since the rule holds generically. Descent gives
the required homomorphism and hence the extension. It is
represented by a scheme, since its torsor over \(A\) is under
an affine group. The identification with \eqref{ib:seqsemi}
is unambiguous once the end terms are identified, since
\(\operatorname{Hom}(A_K,T_K)=0\) by properness and geometric
connectedness of \(A_K\).
\end{proof}

For the entire group, the model obtained in the last step has
\(p\)-divisible group canonically identified with the given
\(M\) by \eqref{ib:hom-bt}, applied to the generic identification
and its inverse. In particular this recovers the prescribed
generic inclusion of the toric subgroup.

\begin{example}[What geometric points lose]\label{ib:torus-points}
Let \(K=k((t))\) in characteristic \(p\), with \(k\)
algebraically closed. Every torus has zero Tate module formed
from \(p\)-power torsion of geometric points, since the same
holds for \(\mathbf G_m\)
\cite[remark after the proof in \S5]{ib:formal5}. Yet the
norm-one torus of a ramified separable quadratic extension
cannot extend to a torus over \(k[[t]]\). Its character lattice
is \(\mathbf Z\) with the nontrivial automorphism acting by
\(-1\), whereas a torus over this strictly henselian ring is
split. For \(p\ne2\) take the extension by \(\sqrt t\). For
\(p=2\) use \(x^2-x=t^{-1}\). An element of negative valuation
in \(K\) has \(x^2-x\) of even negative valuation, and integral
elements cannot give \(t^{-1}\). This separable quadratic
extension is ramified, since a root has valuation \(-1/2\).
Thus in characteristic two the action on the characters
modulo \(2\) is trivial, while modulo \(4\) it detects the twist. Even for rank one the passage to geometric
points discards the obstruction to good reduction.
\end{example}

\section{Maps to a N\'eron model}
\label{ib:raynaud-abelian}

The characteristic restriction in the proof on scans~49--50 of
cote~100 has a precise source. One needs \eqref{ib:hom-bt} twice,
first with an \'etale target, then with the finite part of the
torsion of a smooth group. The second use is where full faithfulness
in equal characteristic is particularly valuable. We first treat
the abelian case needed for Theorem~\ref{ib:good-semi}. In
\cite[IX, 5.8--5.9.1, pp.~382--383]{ib:sga7ix} Grothendieck
attributes the extension theorem, including a more general
formulation, to Raynaud. The proof given there treats semistable
reduction. For the French reading and the English text of
Expos\'e~IX see \cite{ib:sga7fr,ib:sga7en}.

An abelian variety \(A_K\) has a N\'eron model \(\mathcal A\), a
smooth separated group over \(R\) with the following property.
Every map \(Y_K\to A_K\) from the generic fibre of a smooth
\(R\)-scheme extends uniquely to \(Y\to\mathcal A\)
\cite[IX, \S1]{ib:sga7ix}. In this case the model is of finite
type. Write \(\mathcal A^0\) for the open subgroup with connected
fibres. In the semistable case its special fibre is an extension of
an abelian variety by a torus, whose rank we denote by \(b\).
For \(H\) a \(p\)-divisible group the finite schemes \(H[p^n]\)
need not be smooth. A map out of \(H\) means a compatible system
of homomorphisms out of these schemes.

\subsection{The connected part of the source}

\begin{lemma}[Extension at one level]\label{ib:neron-level}
Suppose \(R\) henselian. Let \(M\) be finite flat over \(R\),
a group scheme with connected part \(N\) and \'etale quotient
\(M/N\). Let \(\mathcal G\) be a N\'eron model locally of finite
type. A homomorphism \(u:M_K\to\mathcal G_K\) extends if its
restriction to \(N_K\) extends.
\end{lemma}

\begin{proof}
This is the assertion of Lemma~1 on scan~48
\cite{ib:montpellier100}. The question about commutativity in
the margin concerns the product map. The formula \(u(m)g\)
defines a homomorphism on the direct product precisely when the
image of \(u\) is central, as one sees by commuting the two
factors. In particular with \(u\) the identity of the constant
symmetric group \(S_3\) the anti-graph need not even be a subgroup.
Indeed two noncommuting transpositions \(a,b\) give the second
coordinate \(a^{-1}b^{-1}\ne (ab)^{-1}\) in the product.
See \cite[nos.~47 and 49]{ib:cote100-study}.

Use instead the contracted product as in the account by
GPT-6.3 Astra in Tome~II.A, \S6.1 \cite{ib:neron-IIA}.
For \(v:N\to\mathcal G\) extending the restriction, form the
fppf quotient
\[
  Q=(M\times_R\mathcal G)/N,\qquad
  (m,g)\cdot n=(mn,v(n)^{-1}g).
\]
It is an algebraic space by \cite[Tag 06PH]{picard:Stacks}, since
\(N\) is flat of finite presentation and acts freely. Over
\(M/N\) it is a right \(\mathcal G\)-torsor, trivialized by
the cover \(M\to M/N\). Thus \(Q\) is smooth over \(R\).
On \(Q_K\) the formula \([m,g]\mapsto u(m)g\) is well defined.
Apply the N\'eron property on an \'etale scheme atlas. Uniqueness
on the double overlap descends the resulting morphism. Restrict
along \(m\mapsto[m,1]\). This extends \(u\) and is a homomorphism
by separatedness and schematic density of the generic fibre of
\(M\times_R M\). The same argument gives uniqueness on \(M\).
In the commutative case compare the pushout in
\cite[IX, Lemma 5.9.2, pp.~384--385]{ib:sga7ix}.
\end{proof}

For \(M=H[p^n]\) the connected part means the open and closed
lift of the identity component of its special fibre. Henselianity
lifts the idempotents of the finite algebra. The subgroup identities
follow since on a finite scheme an open and closed condition
holding on the special fibre holds everywhere. The quotient is
finite flat by \cite[Tag 03BM]{picard:Stacks} and \'etale by its
special fibre. These parts at successive levels form a
\(p\)-divisible group \(H^0\). To see exactness of the multiplication
sequences first work over an algebraic closure of \(k\). There a
finite commutative group scheme is the product of its connected
part and the reduced subgroup, by translating the identity
component to each point. Both factors are functorial, so the
sequences on connected parts are exact. This descends to \(k\).
The multiplication maps between the lifted parts are faithfully
flat as well. Indeed locally on the target lift a basis of the
finite source algebra modulo \(\pi\). Nakayama gives generators,
and the kernel of this presentation reduces to zero by flatness
of the source over \(R\). It vanishes again by Nakayama.
This suffices at all closed points, and the kernels of multiplication
are the indicated lower levels by the same component decomposition. More explicitly, the
preimage of the identity in \(H^0[p^{m+n}]\) under \([p^m]\)
is its intersection with \(H[p^m]\). This open and closed
part of \(H[p^m]\) reduces to the identity component, so equals
the chosen lift.

\subsection{The finite part of the target}

\begin{proposition}[Raynaud]\label{ib:neron-ss}
Assume \(R\) henselian and \(A_K\) semistable.
Every homomorphism \(H_K\to A_K\) from the generic fibre of a
\(p\)-divisible group over \(R\) extends uniquely to
\(H\to\mathcal A\). Its image lies in \(\mathcal A^0\).
\end{proposition}

\begin{proof}
Here are the two extensions in the proof of
\cite[IX, 5.9 and 5.11]{ib:sga7ix}. The distinction between
henselian and complete bases in applying IX, 5.6 is also used in
Tome~II.A, \S6.1 \cite{ib:neron-IIA}. Multiplication by \(p^n\) on \(\mathcal A^0\)
is quasi-finite and faithfully flat by the fibre criterion, using
the two semiabelian fibres. Let \(F_n\) be the finite part of
\(\mathcal A^0[p^n]\), the open and closed summand containing
the whole special fibre in the henselian decomposition of a
separated quasi-finite scheme \cite[IX, 2.2.3]{ib:sga7ix}.
The complementary summand misses the special fibre. Thus every
map from a finite \(R\)-scheme into \(\mathcal A^0[p^n]\)
factors through \(F_n\). In particular the multiplication maps
and inclusions restrict to these parts. They form a
\(p\)-divisible group \(F\) of height \(2g-b\), since on the
special fibre the torus contributes \(b\) and the abelian part
\(2(g-b)\). Exactness lifts just as for \(H^0\) above.

By Lemma~\ref{ib:neron-level} it suffices to extend the restriction
to \(H^0\), since the individual extensions then agree at
successive levels by uniqueness. Consider the composite
\[
 H^0_K\longrightarrow A_K[p^\infty]
       \longrightarrow A_K[p^\infty]/F_K .
\]
Over the fraction field of the completion of \(R\), the last
group extends to an \'etale \(p\)-divisible group by the
semistable orthogonality theorem and its consequence
\cite[IX, 5.2 and 5.6]{ib:sga7ix}. Indeed \(\mathcal A^0\)
commutes with this base change by IX, 3.3, and the two summands
defining \(F_n\) still give the finite part there. Now
\eqref{ib:hom-bt} extends the composite over the completion.
It must vanish. At every level the inverse image of the identity
is open and closed and contains the connected special fibre.
Vanishing descends to \(K\). Therefore the first arrow factors
through \(F_K\). A second application of \eqref{ib:hom-bt},
over \(R\) itself, extends this factorization to \(H^0\to F\).
This gives the required extension on the connected part.

Finally the map on the special fibre from \(H_k\) to the finite
component group is zero. Its image is divisible and killed by
a fixed integer. Thus the extension takes values in
\(\mathcal A^0\), as claimed.
\end{proof}

\subsection{The abelian criterion}

\begin{corollary}\label{ib:good-abelian}
For any \(R\) as in \S\ref{ib:unchanged}, an abelian variety
\(A_K\) has good reduction if and only if \(A_K[p^\infty]\)
extends to a \(p\)-divisible group over \(R\).
\end{corollary}

\begin{proof}
Necessity follows by taking the kernels of multiplication in
the abelian scheme. We give the converse of
\cite[IX, 5.10--5.11, pp.~385--386]{ib:sga7ix} using
\eqref{ib:hom-bt} in either characteristic. Compare also
\cite[Criterion 2.5]{ib:djhom}. Write \(H\) for an extending
group. Pass to the strict henselization, which suffices by
the criterion of N\'eron, Ogg and Shafarevich
\cite[IX, 2.2.9]{ib:sga7ix}. In the semistable case
Proposition~\ref{ib:neron-ss} extends the generic inclusion to
\(H\to\mathcal A^0\). Each level factors through \(F_n\).
On the generic fibre the composite to \(A_K[p^n]\) is the
prescribed isomorphism, so
\[
  p^{2ng}\le \operatorname{rk} F_n=p^{n(2g-b)} .
\]
Hence \(b=0\). The abelian identity component on the special
fibre implies good reduction by IX, 2.2.9.

In general take a finite Galois extension \(L/K\) giving
semistable reduction \cite[IX, 3.6]{ib:sga7ix}, with valuation
ring \(B\). The preceding argument over \(B\) gives an abelian
scheme \(\mathcal B\). The Galois action extends semilinearly
to this model by its N\'eron property. By \eqref{ib:hom-bt}
the generic identification extends uniquely to
\(H_B\simeq\mathcal B[p^\infty]\), automatically equivariantly.
The residue extension is purely inseparable since the base is
strictly henselian. Thus the Galois group acts trivially on every
special \(p^n\)-kernel of \(\mathcal B\).

These kernels detect an endomorphism even in characteristic \(p\).
On the special abelian variety the differential of \([p]\)
vanishes. Thus \([p^n]^*\) carries the ideal of the origin locally
into its \(2^n\)-th power. The kernels contain every infinitesimal
neighbourhood of the origin in turn. Two endomorphisms agreeing
on all kernels have equalizer ideal zero at the origin by the
Krull intersection theorem. They agree everywhere by integrality.
The induced action on the special abelian variety is therefore
trivial. For \(\ell\ne p\), specialization on the finite \'etale
\(\ell^n\)-kernels is an isomorphism on geometric points.
It follows that inertia acts trivially on \(T_\ell A_K\).
Apply IX, 2.2.9 once more.
\end{proof}

In particular the extra hypothesis on \(j\) in the question of
cote~6 is unnecessary. The full torsion schemes are what
allow the last argument to work even when their geometric
points do not detect any tangent directions.

\subsection{The brackets on the first page}
\label{ib:raynaud-margin}

Two marginal notes on scan~48 of cote~100 have different scopes.
The question about commutativity concerns a step in the proof of
Lemma~\ref{ib:neron-level}. The brackets concern the theorem
itself. The note says one can dispense with the assumption that
the generic fibre is semiabelian. Scans~52--53 supply the reduction. We give
the argument in a form that also distinguishes two assertions
about descent on scan~50.

\Needspace{8\baselineskip}
\begin{theorem}[Raynaud]\label{ib:neron-general}
Let \(R\) be a discrete valuation ring, \(K\) its fraction field
and \(p\) any prime. Let \(\mathcal G\) be a N\'eron model
locally of finite type of a smooth algebraic group \(G_K\).
For a \(p\)-divisible group \(H/R\), restriction induces a bijection
\[
  \operatorname{Hom}_R(H,\mathcal G)
   \longrightarrow \operatorname{Hom}_K(H_K,G_K).
\]
Here \(G_K\) may be noncommutative.
\end{theorem}

\begin{proof}
For the general statement and the qualification on the
characteristic see \cite[IX, 5.9.1 and 5.11]{ib:sga7ix}.
We follow the image argument in \cite[scans 52--53]{ib:montpellier100},
as developed in \cite[nos.~46, 48, 51--54 and 66]{ib:cote100-study}.
For descent we use the observation at the end of the proof in
Tome~II.A, \S6.1 \cite{ib:neron-IIA}, applying the norm directly
to a smooth extension by a torus.

Separatedness and flatness at each level give uniqueness. When
\(p\) is invertible in \(R\) these levels are \'etale, so the
mapping property applies. Suppose that the residue characteristic
is \(p\). We may pass to the strict henselization by
\cite[\S10.1, Proposition~3]{picard:BLR}. Indeed two pullbacks
of an extension to the double overlap agree after inverting a
uniformizer, hence agree by flatness. Faithfully flat descent
applies level by level.

\emph{The image.}
Let \(u_K:H_K\to G_K\) be given. The scheme-theoretic images
of the finite levels commute in pairs since any two levels lie
in a common one. Their centralizers in \(G_K\) are closed.
One can impose commutation with a finite scheme by setting
the coefficients of the equations for equality to zero in a
basis of its algebra. This decreasing sequence of centralizers
stabilizes by noetherianity. Each image lies in the stable
centralizer and commutes with it. In particular the schematic
closure of the union of the images is commutative. Indeed
commutation extends from the union to its closure in each
variable since products over \(K\) preserve schematic density.
The same reasoning with multiplication and inversion shows
that the closure is a subgroup.
We may take the identity component \(C\) of this closure.
The component group is finite and \(H_K\) is divisible by
every positive integer as an fppf sheaf. Indeed multiplication
by an integer prime to \(p\) is invertible on every level, and
\([p]\) is surjective on the sheaf.

The insertion on scan~52 gives two alternatives. The first
takes \(p=\operatorname{char}K\). The second assumes that
\(K\) is perfect and that the target has no additive subgroup
isomorphic to \(\mathbf G_a\). The first argument actually
covers every field of positive characteristic.
Indeed, in characteristic \(q>0\), Brion
\cite[version 3, Lemma~5.6.1 and Theorem~5.6.3(1)]{ib:brion-sab}
gives a largest semiabelian subvariety \(E_K\subset C\) with
\(C/E_K\) of finite exponent. Hence the map factors through
\(E_K\). This works over an imperfect field and for any \(p\).
It also explains the large power in the first case on scan~52.
Write an exponent as \(q^a m\), with \(q\nmid m\). The image
of \([q^a]\) on \(C/E_K\) is connected and lies in the
kernel of \([m]\). That kernel is finite \'etale, since it is
of finite type and its geometric tangent spaces vanish.
Thus \([q^a]C=E_K\) as fppf images, by surjectivity on \(E_K\).
Connectedness here matters. Without the preliminary passage
to \(C\) the parenthetical suggestion on scan~52 would include
a nontrivial constant cyclic group of order prime to \(q\),
which survives every such power.

In characteristic zero the connected commutative group \(C\)
is an extension of an abelian variety by a product of a torus
and a vector group \cite[(5.3.3) and the discussion
of vector extensions, pp.~47--48]{ib:brion-sab}. The vector group vanishes. In fact
for a uniformizer \(\pi\), an inclusion
\(i:\mathbf G_{a,K}\hookrightarrow G_K\) would give,
for every \(j\geq0\), a map \(t\mapsto i(\pi^{-j}t)\) extending
over \(\mathbf A^1_R\) by the N\'eron property. Differentiating
at zero puts every \(\pi^{-j}di(1)\) in the same finite free
Lie lattice. This contradicts \(di(1)\ne0\). Compare
\cite[\S10.1, Proposition~8]{picard:BLR}. Here take \(E_K=C\).

In the notation of scan~53 the inclusion \(H_K\hookrightarrow G_K\)
of the semiabelian subgroup extends from its smooth N\'eron
model \(H\) to \(G\). This gives the target of the arrow
written \(H\to K\) there. Such a model exists by
\cite[\S10.2, Theorem~2]{picard:BLR}, since even after field
extension the semiabelian group contains no additive group.
A homomorphism from the additive group to the abelian quotient
is constant since it extends by properness to the projective
line and an abelian variety has no rational curves. The same
holds for a homomorphism to a torus by the units of the polynomial
ring over a splitting field. We return to our notation in
which \(H\) denotes the source.

\emph{A smooth group after extension of the field.}
By Lemma~\ref{ib:neron-level} it suffices to extend \(u_K\)
on \(H^0_K\). Write \(E_K\) as in \eqref{ib:seqsemi}.
Take a finite Galois extension \(L/K\) splitting the torus and
making \(A_L\) semistable \cite[IX, 3.3 and 3.6]{ib:sga7ix}.
Its valuation ring \(B\) is finite free over \(R\). Indeed
integral elements lie in the trace dual of the span of a
\(K\)-basis consisting of integral elements of \(L\), and henselianity makes the
normalization local. Nondegeneracy of the trace pairing gives
the finite bound, and torsion freeness gives freeness. Let \(\mathcal A^0\) be the identity
component of the N\'eron model of \(A_L\) over \(B\).
Push out by each coordinate of the split torus. By
\cite[VIII, 7.1(a), p.~299]{picard:SGA7} each resulting
extension by the multiplicative group extends uniquely up to
unique isomorphism over \(\mathcal A^0\), since the obstruction
is a character of its trivial special component group.
Their fibre product is a smooth extension \(\mathcal E\)
of \(\mathcal A^0\) by \(\mathbf G_m^r\) with generic fibre \(E_L\).

For the finite part \(F_n\) of \(\mathcal A^0[p^n]\) used in
Proposition~\ref{ib:neron-ss}, take its inverse image \(D_n\)
in \(\mathcal E[p^n]\). The correction by a root in the torus
in the proof of Theorem~\ref{ib:good-semi} gives
\[
 0\longrightarrow\mu_{p^n}^r\longrightarrow D_n
       \longrightarrow F_n\longrightarrow0 .
\]
Thus \(D_n\) is finite flat and the multiplication sequences on
the ends give a \(p\)-divisible group \(D\) in the middle.
The quotient \(E_L[p^\infty]/D_L\) identifies with
\(A_L[p^\infty]/F_L\). As in Proposition~\ref{ib:neron-ss},
over the completion the map from the connected part to this
quotient vanishes by \eqref{ib:hom-bt}. It vanishes already
over \(L\). The second use of \eqref{ib:hom-bt} therefore gives
a map \(H^0_B\to D\to\mathcal E\) over \(B\).

\emph{Descent from a multiple.}
Put \(W=\Res_{B/R}\mathcal E\). This is a smooth separated
scheme by \cite[\S6.4, Theorem~1 and \S7.6, Theorem~4 and
Proposition~5]{picard:BLR}. Indeed \(\mathcal E\) is a smooth
separated group of finite type over a trait, hence quasi-projective.
The generic norm \(W_K\to E_K\) becomes addition on the
conjugate factors over \(L\). This addition is Galois invariant
because \(E_K\) is commutative. Compose with \(E_K\hookrightarrow G_K\)
and use the N\'eron property on \(W\). Composing the resulting
homomorphism with the adjoint \(H^0\to W\) gives a homomorphism
\(v:H^0\to\mathcal G\) whose generic fibre is
\(u_K\circ[d]\) on \(H^0_K\), where \(d=[L:K]\).
There is no norm on the possibly noncommutative target in
this construction.

Write \(d=p^a m\) with \(p\nmid m\). Precompose \(v\) with
the automorphism \([m]^{-1}\) of \(H^0\). The resulting map
kills \(H^0[p^a]\) generically, hence everywhere by flatness.
It descends across the fppf epimorphism
\([p^a]:H^0\to H^0\), whose kernel is exactly \(H^0[p^a]\).
The descended map has generic fibre \(u_K|_{H^0_K}\) by
surjectivity. Lemma~\ref{ib:neron-level} now gives the extensions
on all levels, compatible by uniqueness.
\end{proof}

\subsection{The stronger assertion on the third page}
\label{ib:raynaud-factor}

Lemma~3 on scan~50 puts the multiple on a different group.
Write \(\mathcal N,\mathcal N'\) for the N\'eron models of
\(E_K,E_L\) and \(G_1\) for the schematic closure of the
diagonal copy of \(E_K\) in \(\Res_{B/R}\mathcal N'\).
Then \(G_1\) is flat. The canonical \(f:\mathcal N\to G_1\)
is its group smoothening
\cite[\S10.1, Proposition~4, pp.~290--291]{picard:BLR}.
The assertion is the existence, for some \(c\geq0\), of
\[
  G_1\xrightarrow{\ g\ }\mathcal N\xrightarrow{\ f\ }G_1,
  \qquad f g=[p^c]_{G_1}.
\]
Given this, the diagram on scan~50 starts with a map
\(u_1:H^0\to G_1\), obtained by adjunction and flatness at each
level from \(H^0_B\to\mathcal E\to\mathcal N'\), where the
last map extends the identity by smoothness. The composite \(gu_1\)
kills \(H^0[p^c]\), which gives the same cancellation as above.
The full norm on the closure, however, would give a factorization
of \([p^a m]\). One cannot simply invert \([m]\) on \(G_1\).
Even on a torus this need not be an automorphism.

For the proof of the stronger assertion see GPT-6.3 Astra,
Tome~II.A, \S6.1, \emph{Maps to a N\'eron model}, under
\emph{Descent and Lemma~3 of scan~50} \cite{ib:neron-IIA}.
The obstruction to using the full norm here is identified in
\cite[no.~65]{ib:cote100-study}. The typescript refers back
to a seminar for its proof. We do not identify that proof with
the following argument.

In the strictly henselian Galois case just used, let \(P\) be
the kernel of the action of \(\Gamma=\operatorname{Gal}(L/K)\)
on the cotangent line of \(B\). The residue extension is purely
inseparable. Thus the action on the line is linear, with image
of order prime to \(p\). An element of \(P\) acts trivially on
each graded piece of \(B\). If its order is prime to \(p\), it
acts trivially modulo every power of the maximal ideal by
induction. Indeed, for a difference first visible in degree \(i\),
iteration multiplies the difference in that degree by the order.
Consequently \(P\) is a \(p\)-group, say of order \(p^c\).

Put \(B_0=B^P\) and let \(\mathcal N_0\) be the N\'eron model
of \(E_{L^P}\) over \(B_0\). Evaluation gives \((G_1)_B\to\mathcal N'\).
Use adjunction to \(B_0\), then the norm on the generic fibre of
\(\Res_{B/B_0}\mathcal N'\), extended to \(\mathcal N_0\) by
smoothness of the Weil restriction. For these locally finite
type models see the affine neighbourhood argument on
p.~291 of \cite{picard:BLR}. The resulting map on
\((G_1)_{B_0}\) is generically \([p^c]\), hence equivariant
under \(J=\Gamma/P\) by flatness. Here the semilinear action
on \(\mathcal N_0\) extends uniquely by the mapping property.
The adjoint lands in
\[
  Y=(\Res_{B_0/R}\mathcal N_0)^J .
\]
This is the fixed point argument of Edixhoven
\cite[Proposition~3.4 and Theorem~4.2]{ib:edix-tame}.
The latter theorem treats abelian varieties. Here, in a
square-zero lifting problem for a fixed point, the lifts in
the smooth ambient scheme form locally an affine space under
the tangent module with coefficients in the ideal. The average
of the translates of a lift is defined since \(|J|\) is a
unit, and supplies a fixed lift. Thus \(Y\) is smooth. Its
generic fibre is \(E_K\) by Galois descent. The identity
extends to \(Y\to\mathcal N\), giving \(g\). Equality with
\([p^c]\) after composition with \(f\) follows on the whole
flat closure from equality on its generic fibre.

For the finite flat extension of traits in the wording of
scan~49, Tome~II.A also treats passage to a Galois closure
and the possible purely inseparable step. In the latter the
two pullbacks of evaluation agree modulo the nilpotent ideal
of the diagonal in the tensor square of the field extension.
At each successive square-zero step their difference is
tangent-vector valued and is killed by \([p]\). This accounts
for the additional power. The evaluation map on the closure
is essential to this argument. A generic isomorphism alone
does not give it.

\section{Good reduction of a quotient}
\label{ib:quotient-good}

Let \(R\) again be a discrete valuation ring, now with no
restriction on either characteristic. Suppose that \(B_K\) is
an abelian subvariety of an abelian variety \(A_K\) with good
reduction. Does \(B_K\) have good reduction? Can we still see it
as an abelian subvariety after reduction? The gap between these
questions is the subject of
\cite[scans 9--13]{ib:montpellier51}. For the English text see
\cite[cote 51, scans 9--13]{ib:archive-en}.

Koizumi and Shimura start with a surjective homomorphism
\cite[\S6, Theorem 4, pp.~200--204]{ib:ks59}. In their language
one can find a model of the target without defect over the
place, up to birational equivalence over the ground field.
They separate the isogeny from the case of a regular extension
of function fields. In the latter case the specialization
calculation of Proposition~8 and the construction of
Proposition~9 give birational group data. Their Theorems~3
and~2 pass from these data to a group model and back to the
ground field. Their example on p.~205 concerns the second
question. Its special cycle has multiplicity \(p\).

In the letter of 13 August 1964 Serre observes that over his
local field with perfect residue field the first assertion,
even for a map \(B_K\to A_K\) with finite kernel, follows from
the injection on Tate modules for \(\ell\) different from the
residue characteristic. Indeed inertia acts trivially on the
submodule too. He asks for Grothendieck's proof. The reply of
16 August, \S1, credits Koizumi and Shimura and gives the
quotient argument indicated in the margin of scan~11
\cite[pp.~191, 194 of the English text online]{ib:gs64}.
It works even when the kernel is nonreduced.

\begin{theorem}[Koizumi and Shimura, Grothendieck]
\label{ib:ks}
Let \(A\) be an abelian scheme over \(R\). Every surjective
homomorphism \(u_K:A_K\to C_K\) of abelian varieties extends
to a faithfully flat homomorphism \(u:A\to C\) of abelian
schemes. Its kernel is the flat closure of \(\ker u_K\).
If \(u_K\) is an isogeny, so is \(u\), of the same degree.
In particular the special fibres are then isogenous.

Good reduction is invariant under isogeny. It passes to
abelian subvarieties and holds for an abelian variety if and only
if it holds for all its simple factors up to isogeny over \(K\).
\end{theorem}

\begin{proof}
Put \(H=\overline{\ker u_K}\subset A\). By
Lemma~\ref{ib:trait-closure} it is a proper flat closed subgroup.
The projectivity invoked on scan~9 holds over the discrete
valuation ring. Indeed \(A\) is smooth with connected fibres over
a normal base and has an affine open through the closed identity
meeting both fibres. Apply
\cite[\S6.6, Theorem 2(d)]{picard:BLR}, or see
\cite[\S1, p.~3]{picard:ACM}.

Apply Gabriel's quotient theorem
\cite[V, Theorem 7.1(ii),(iv)]{ib:gabriel-v} to the two arrows
\[
  A\times_R H\rightrightarrows A,\qquad
  (a,h)\longmapsto a,\ a+h .
\]
The first is proper and flat. Together the arrows give a
closed immersion into \(A\times_R A\), since their image
is the inverse image of \(H\) by subtraction. They form an
equivalence relation. Thus the fppf quotient \(C=A/H\) is a
separated scheme of finite presentation over \(R\), its
formation commutes with base change, and \(A\to C\) is proper
and faithfully flat of finite presentation. The group structure
descends because \(A\) is commutative. The relation identifies
the kernel with \(H\).

Flatness over \(R\) descends along \(A\to C\), and universal
closedness follows by taking inverse images of closed sets
under this surjection after each base change. Each geometric
fibre is connected as the image of a connected scheme and
reduced by faithful flatness. A reduced group of finite type
over an algebraically closed field is smooth, by translating its
nonempty smooth locus. Hence \(C/R\) is smooth. Its generic
fibre identifies with \(C_K\) by the given map, since a
surjection of abelian varieties is faithfully flat. One can
also see the latter flatness by generic flatness followed by
translation over an algebraic closure.

For an isogeny of degree \(m\), the generic kernel is killed
by \(m\) by Deligne's theorem
\cite[\S1, pp.~4--5]{ib:tate-oort}. Its closure lies in the
finite locally free group \(A[m]\), and is therefore finite flat
of rank \(m\). The quotient map is an \(H\)-torsor, hence finite
locally free of rank \(m\) as well. In the notation of scans~9--10
the group called \(\Gamma\) is \(H\). The special quotient is
\(A_k/H_k\). The generic kernel \(\Gamma'\) alone has no
base change from \(K\) to \(k\). Compare the finite case in
\cite[Proposition 2.3.15]{ib:robert}.

An isogeny admits an isogeny in the reverse direction, since
multiplication by \(m\) factors through the quotient. For an
abelian subvariety \(B_K\) choose a complement \(D_K\) up to
isogeny. Addition gives an isogeny \(B_K\times D_K\to A_K\).
Thus the product has good reduction and its projection onto
\(B_K\) gives the assertion by the first part. Products of
abelian schemes give the converse assertion about the simple
factors.

For clarity, the complement is available over \(K\) itself.
With \(i:B_K\hookrightarrow A_K\) and an ample line bundle \(L\)
on \(A_K\), take the reduced identity component of the kernel of
\[
     A_K\xrightarrow{\phi_L} A_K^\vee
                 \xrightarrow{i^\vee} B_K^\vee .
\]
Its dimension is at least \(\dim A_K-\dim B_K\), and its
intersection with \(B_K\) is finite since the restriction of the
composite is \(\phi_{i^*L}\). Over an imperfect field the
smoothness of this reduced component needs care. See Milne
\cite[Proposition 12.1 and the three lemmas following it,
pp.~19--20, with an argument of Qing Liu]{ib:milne-storrs}.
Over a separable closure take the reduced closure of the
prime-to-characteristic torsion of the geometric abelian
subvariety in question. These points are separably rational
since they belong to finite \'etale groups. They are dense
by counting torsion on the identity component of their closure.
Indeed, for arbitrarily large integers \(n\) prime to the
characteristic and the component number, this component must
contain all \(n^{2d}\) points of order dividing \(n\) on the
\(d\)-dimensional subvariety. It has dimension at least \(d\).
The closure stays reduced after extending the field, since on
each affine its functions inject by evaluation into a product of
copies of the separably closed field, and this injection persists
over an algebraic closure. Thus the geometric reduced identity
component is defined over the separable closure. Its invariance
under Galois descends it to \(K\). This gives the required
abelian subvariety \(D_K\).
\end{proof}

\subsection{The two projectors}

Here is the other route on scan~11. It explains how much of
the theorem already follows from the isogeny case. Given
\(u_K\), take the reduced identity component of its kernel and
a complement as above. The restriction of \(u_K\) to the
complement is an isogeny onto \(C_K\). In particular we may
replace \(A_K\) by an isogenous product with \(C_K\) an actual
factor. This replacement matters. If \(e^2=e\) only in the
rational endomorphism algebra, clearing a denominator gives
\((ne)^2=n(ne)\).

The product now has an abelian model by the isogeny case.
On it the complementary projections extend by the N\'eron
mapping property of abelian schemes over a discrete valuation ring
\cite[Example 3.1.8 and Proposition 3.1.9]{ib:robert}. Products of
smooth schemes are smooth, so uniqueness preserves the group
laws as well as the relations. Write the endomorphisms as
\(P,Q\). Then
\[
   P+Q=1,\qquad P^2=P,\qquad Q^2=Q,\qquad PQ=QP=0.
\]
The square of the second generic projector in the first
display of scan~11 must be the second projector for the
argument to work, as in the next display
\cite[Remark R2]{ib:reading51}. Addition and \(x\mapsto(Qx,Px)\)
identify the model with \(\ker P\times_R\ker Q\).
Each factor is proper and of finite presentation and a retract
of a smooth scheme, hence smooth. Indeed lift locally to the
product across a square-zero immersion and project back.
Its geometric fibres are connected as images of the product.
Both factors are therefore abelian schemes. For the passage
between the two arguments compare
\cite[\emph{Detecting good reduction}]{ib:booki} and
\cite[Theorem 3.1.10 and its corollary]{ib:robert}.

\subsection{The special cycle of an embedded abelian variety}

Let \(i_K:B_K\hookrightarrow A_K\) be the inclusion of an
abelian subvariety. Write \(B\) for its abelian model, \(h:B\to A\)
for the unique extension, and \(H\subset A\) for the flat closure.
The test on scan~12 concerns \(B\to H\), where the last part of
the sheet writes \(B\to B'\) with \(B'\) the generic variety
\cite[scan 12 and Remark R3]{ib:reading51}. We spell it out,
keeping the multiplicity in the example of Koizumi and Shimura
\cite[p.~205]{ib:ks59}. For the length calculation compare
\cite[Tag 0EAA, calculation of multiplicities]{picard:Stacks}.

\begin{proposition}\label{ib:ks-cycle}
The map \(h\) induces a finite surjection \(B\to H\).
Let \(N=\ker h_k\) and \(Z=h_k(B_k)\), the schematic image
formed over \(k\). Then \(Z\) is an abelian subvariety,
\(N\) is finite and
\[
   (H_k)_{\mathrm{red}}=Z,\qquad
   [H_k]=\operatorname{rk}_k(N)\,[Z].
\]
The following conditions are equivalent.
\begin{enumerate}
\item \(H\) is an abelian scheme.
\item \(h\) is a closed immersion.
\item \(N\) is trivial.
\end{enumerate}
In positive residue characteristic \(p\) the rank of \(N\) is
a power of \(p\). In residue characteristic zero \(N\) is trivial.
\end{proposition}

\begin{proof}
The ideal of \(H\) pulls back to zero on \(B_K\) and hence on
\(B\), by flatness. Any closed subscheme containing the image
contains \(B_K\), thus also its closure. This proves the
schematic image assertion over \(R\), and properness gives
surjectivity onto \(H\).

The complement used in Theorem~\ref{ib:ks} gives a
homomorphism \(r_K:A_K\to B_K\) with \(r_Ki_K=[m]\) for
some \(m>0\). Compose an isogeny in the reverse direction
to addition with projection onto \(B_K\). Extending over \(R\)
gives \(rh=[m]\), so \(\ker h\subset B[m]\). The map \(h\)
is proper with finite fibres, hence finite. The quotient
\(B_k/N\) is an abelian variety by the same quotient argument.
Its induced map to \(A_k\) is a proper monomorphism, hence a
closed immersion. This identifies it with \(Z\). Since \(B\to H\)
is surjective and \(B_k\) reduced, \(Z=(H_k)_{\mathrm{red}}\).

Let \(\eta\) be the generic point of \(Z\).
The local ring \(D=\mathcal O_{H,\eta}\) is a one-dimensional
domain. Indeed \(H\) is the schematic closure of an integral
scheme and \(\eta\) is minimal over \((\pi)\). Put
\(D'=(h_*\mathcal O_B)_\eta\), viewing \(h\) as a map to \(H\).
Then \(D'/D\) is a finite module of finite length, since
inverting \(\pi\) gives equality. Multiplication by \(\pi\)
on this module has kernel and cokernel of equal length.
On \(D\) and \(D'\) it is injective. The kernel-cokernel
sequence gives
\[
  \operatorname{length}_D(D/\pi D)
  =\operatorname{length}_D(D'/\pi D')
  =[k(B_k):k(Z)]=\operatorname{rk}_k(N).
\]
Here finite pushforward commutes with reduction, and the last
degree is the degree of the \(N\)-torsor \(B_k\to Z\).
This calculates the cycle, including inseparable degree.

If \(H\) is abelian, the inverse on the generic fibre extends
by the N\'eron property of \(B\). Thus \(B\to H\) is an
isomorphism. A closed immersion has trivial kernel. Conversely,
if \(N=0\), the identity section of the finite scheme \(\ker h\)
is an isomorphism on both fibres. The augmentation of its algebra
splits the unit, and Nakayama's lemma kills the complementary
summand. Thus \(h\) is a proper monomorphism, hence identifies
\(B\) with \(H\).

For every prime \(\ell\) invertible in \(R\) the map on
\(\ell\)-torsion is an injection of finite \'etale groups on the
generic fibre. It is still an injection on the special fibre,
as is seen over the strict henselization. Thus \(N[\ell]=0\).
To see the consequence for its rank, write \(m=\ell^a m'\)
with \(\ell\nmid m'\). The subgroup \(N\subset B_k[m]\)
then lies in \(B_k[m']\), whose rank is prime to \(\ell\).
Ranks multiply in finite group scheme quotients.
\end{proof}

One can apply Proposition~\ref{igusa:closure} to \(H\)
itself when \(R\) is complete of mixed characteristic with
algebraically closed residue field and \(e\le p-1\).
Indeed \(H\) is proper and flat with connected closed fibre,
and its generic fibre is \(B_K\). The map to \(H\) there is
the one just constructed, by uniqueness on the flat source.
Thus \(N\) is then \'etale, killed by \(p\), and trivial
if \(e<p-1\). Without this restriction \(N\) can be
infinitesimal even though both \(B\) and \(A\) are abelian
schemes.

\begin{example}[Koizumi and Shimura]\label{ib:ks-pair}
Take two finite flat subgroups \(\Gamma_1,\Gamma_2\) of \(B\)
whose generic intersection is the identity. Write \(q_i\)
for the quotient by \(\Gamma_i\). Scan~13 takes
\[
  A=(B/\Gamma_1)\times_R(B/\Gamma_2),\qquad h=(q_1,q_2).
\]
Its kernel is the scheme-theoretic intersection, by the
universal property of the product
\cite[Remark R13]{ib:reading51b}. The generic map is a proper
monomorphism. If both special subgroups equal a group \(F\)
of rank \(p\), then both special quotients identify canonically
with \(B_k/F\). The schematic image of \(h_k\) is the diagonal
\(\Delta\) in its square. The fibre of the schematic image
over \(R\) has cycle \(p[\Delta]\).

For the elliptic example of \cite[p.~205]{ib:ks59}, start with
a supersingular elliptic curve over an algebraically closed
field \(k\) of characteristic \(p\). Lift a smooth Weierstrass
equation to \(W(k)\), and make a finite extension of fraction
fields to split the generic \(p\)-torsion, replacing the ring by
its integral closure. The closures of two distinct lines in
\((\mathbf Z/p)^2\) are finite flat of rank \(p\). Each special
subgroup is supported at the origin since the special curve
has no geometric point of order \(p\). A smooth curve has
just one length-\(p\) subscheme supported at a given rational
point, cut out by the \(p\)-th power of the maximal ideal.
Thus both special subgroups are the kernel of relative
Frobenius, and the common quotient is \(B_k^{(p)}\).
For a different use of the same two quotients, with a dual
on the second factor, see Example~\ref{ib:ns-wild}.

The oblique addition on scan~13 proposes moving a subspace
in a Lie algebra with zero \(p\)-operation. The numeral for
the dimension is uncertain. A line suffices. Here is the
realization in \cite[\emph{Two subgroups can collide in a
special fibre}]{ib:booki} and
\cite[\emph{Moving height-one subgroups}]{ib:checks51}.
Over \(R=k[[t]]\) take the constant square \(B=E_R^2\) of a
supersingular elliptic curve. Inside its Frobenius kernel
\(\alpha_{p,R}^2\) take
\[
     \Gamma_1:\ y=0,\qquad \Gamma_2:\ y=tx .
\]
Both are subgroups because the two coordinates are primitive.
The intersection has ring
\[
         R[x]/(x^p,tx)
            =R\oplus\bigoplus_{j=1}^{p-1}(R/tR)x^j
          \quad\text{as an \(R\)-module}.
\]
It has length one on the generic fibre and length \(p\) on
the special fibre. Again the cycle is \(p[\Delta]\).
The second graph is exactly the subgroup used on the
\(p\)-divisible group in Example~\ref{ib:zm-kernel}.
\end{example}

\section{Which closed subgroups extend?}
\label{ib:subgroup-locus}

The problem on scans~7--8 of cote~51 is a problem about
\emph{families}. Given a flat family of closed subschemes
of a group, on what subscheme of the base does it become
a family of subgroups? On scans~14--16 Grothendieck applies
the answer to extension from the generic point
\cite[Proposition 2 and the theorem on scan 15]{ib:montpellier51}.
For the English texts see \cite[cote 51, scans 7--8, 14--16]{ib:archive-en}.

\begin{proposition}\label{ib:subgroup-hilb}
Let \(S\) be locally noetherian and \(G/S\) a separated group
scheme of finite type. Suppose the Hilbert functor of proper
flat closed subschemes of finite presentation is represented
by a scheme locally of finite type over \(S\). The subfunctor
of subgroup schemes is represented by a closed subscheme \(M\).
The finite subgroup locus is open and closed in \(M\).
The smooth and the abelian subgroup loci are open.

If \(G\) is proper, \(M\to S\) is essentially proper in the
sense of \cite[IV, 18.10.20]{ib:egaiv4}. Thus for every discrete
valuation ring over \(S\), each point over its fraction field
extends uniquely over the ring. In particular any decomposition
of the Hilbert scheme into disjoint open subschemes of finite type
over \(S\) gives a decomposition of \(M\) into proper schemes
over \(S\).
\end{proposition}

\begin{proof}
Over the Hilbert scheme \(T\), let \(Z\hookrightarrow G_T\) be
the universal family, with ideal \(I\). Take the three maps
\[
  e:T\longrightarrow G_T,\qquad
  \iota:Z\longrightarrow G_T,\qquad
  \mu:Z\times_T Z\longrightarrow G_T
\]
given by the unit, inverse and product. For each of these maps
\(a:W\to G_T\), require \(a^*I\to\mathcal O_W\) to vanish.
Formation of this map commutes with base change. Each \(W\to T\)
is proper, flat and of finite presentation. Consequently its
universal vanishing condition is closed and of finite presentation
on \(T\). This is the proper case of the containment assertion
announced by Grothendieck
\cite[XI, Remark 6.12]{ib:sga3xi}. See Murre
\cite[Theorem 3, p.~255]{ib:murre} and the proof by vanishing
of a module map in \cite[Tag 083M]{picard:Stacks}, applied to
the finitely presented flat target \(\mathcal O_W\) and the
finite type source \(a^*I\). Intersect the three closed loci.
On every test scheme the factorizations are unique and the
group identities follow from those on \(G\).

Scan~8 writes the last two conditions. The empty family would
satisfy both. The unit test disposes of it, as pointed out in
\cite[no.~45166]{ib:checks51} and
\cite[\emph{Imposing the subgroup equations on a Hilbert family}]{ib:booki}.
Equivalently, if one requires every fibre to be nonempty,
\(Z\to T\) is an fppf cover. Over this cover multiply the
tautological element by its inverse and descend the resulting
factorization of the unit.

The dimension of the fibres of the universal group on \(M\)
is locally constant by \cite[VI B, Proposition 4.2 and Corollary 4.3]{ib:bertin-vib},
since flatness and finite presentation imply universal
openness. Dimension zero is equivalent to finiteness here by
properness. The nonsmooth locus has closed image, again by
properness. On the smooth locus the number of geometric connected
components is locally constant. Indeed for a proper smooth family
it is the dimension of \(H^0(\mathcal O)\) on the fibres, hence
upper semicontinuous. Lower semicontinuity follows by separating
the points of the finite Stein factor \'etale locally and using
openness on the resulting pieces
\cite[Tag 03GX, connected components in Stein factorization]{picard:Stacks}.
Geometric connectedness there gives exactly abelian schemes.
Thus the abelian locus is even closed \emph{within the smooth
locus}.

For proper \(G\), take the flat closure over a discrete valuation
ring. It is proper, of finite presentation and a subgroup by
Lemma~\ref{ib:trait-closure}. That lemma also gives uniqueness.
An extension stays in the same open and closed piece as its
generic point. On each such piece of finite type this is the
valuative criterion for properness. For projective \(G\) one
can simply take the pieces of fixed Hilbert polynomial
\cite[Theorem 3.2 and \S4]{ib:hil61}.
\end{proof}

\subsection{Tangent vectors at a smooth subgroup}

The word \emph{s\'eparables} in the line defining \(N_1\) on
scan~14 matters. We follow the underline in the English and
French texts, reading the condition on geometric fibres as
reducedness, hence smoothness here. The earlier reading
\cite[scan 14, line 16, and B14]{ib:reading51b} takes the stroke
as a deletion. The preceding qualification on characteristic
is too faint for a secure reading. We give both tests. For
all subgroups the infinitesimal graphs in
\cite[no.~45174]{ib:checks51} already distinguish the two maps
from the dual numbers given by \(y=0\) and \(y=\epsilon x\)
inside \(\alpha_p^2\). Indeed \(\epsilon x\ne0\) in
\(k[\epsilon,x]/(\epsilon^2,x^p)\). Neither subgroup is smooth.

\begin{proposition}\label{ib:subgroup-tangent}
Let \(A\) be a smooth proper commutative group over an
algebraically closed field \(k\) and \(H\subset A\) a smooth
closed subgroup. Put \(V=\operatorname{Lie}(A)/\operatorname{Lie}(H)\).
Then the tangent space to the subgroup functor at \(H\) is
\[
    \operatorname{Hom}_{k\text{-groups}}(H,V_{\mathrm{add}})
       =\operatorname{Hom}_{\mathbf Z}(\pi_0(H)(k),V).
\]
Here \(V_{\mathrm{add}}\) is the vector group of \(V\).
In particular this space vanishes for a connected subgroup,
and in characteristic zero for every such subgroup.
\end{proposition}

\begin{proof}
The Hilbert tangent space is
\(\operatorname{Hom}_{\mathcal O_H}(I/I^2,\mathcal O_H)\)
for the ideal of \(H\) in \(A\)
\cite[Proposition 5.1, Corollary 5.3 and the closed
subscheme case following it]{ib:hil61}.
One way to see the formula is to lift a local equation \(f\in I\)
to \(f+\epsilon g\) in the deformed ideal. Flatness of the
quotient over the dual numbers gives intersection with
\(\epsilon\mathcal O_A\) equal to \(\epsilon I\), so
\(f\mapsto -g\bmod I\) is well defined and factors through
\(I/I^2\). Conversely this rule specifies exactly the lifts
in the ideal and gives the same intersection, hence flatness.

Translation trivializes the normal bundle as \(H\times V\).
Write the section as \(v:H\to V_{\mathrm{add}}\). Locally lift
points of \(H\) to the deformation, which is smooth by flatness
and smoothness of its fibre. In translation coordinates the
normal displacement of a lift at \(x\) is \(v(x)\), and a
lift in the ambient group belongs to the deformation precisely
when its normal displacement is \(v(x)\), by the equation just
given. The differential of the group law adds the displacements
because \(A\) is commutative. Thus the product condition says
\[
                     v(x+y)=v(x)+v(y).
\]
This test works with the two universal points on \(H\times H\)
and is an identity of morphisms. More explicitly the pulled-back
equations of the deformed subgroup on the deformed product lie
in its square-zero ideal, identified by flatness with
\(\mathcal O_{H\times H}\). Their coefficients are the
conormal pairings with the difference of the two sides. The
identity and inverse tests now follow. Finally every component
is proper, connected and reduced, so a map from it to an
affine space is constant. This gives the second equality.
\end{proof}

\begin{example}\label{ib:subgroup-moves}
Take an ordinary elliptic curve \(E\) over an algebraically
closed field of characteristic \(p>0\) and a point \(P\) of
order \(p\). For \(D=k[\epsilon]/(\epsilon^2)\), write
\(\epsilon v\in E(D)\) for the infinitesimal point at the
identity corresponding to a nonzero tangent vector \(v\).
Then
\[
   (\mathbf Z/p)_D\longrightarrow E_D,\qquad
             m\longmapsto m(P+\epsilon v)
\]
is a homomorphism, since the differential of \([p]\) is zero.
It is a closed immersion, being a disjoint union of closed
sections distinct already on the special fibre. The resulting
finite \'etale subgroup differs from the constant lift.
In the latter the only section reducing to \(P\) is \(P\).
For \(p=2\) take \(Q\) and \((0,1)\) of
\eqref{ib:shear-curves} \cite[Part D, D1]{ib:picard-study}.
Thus even the smooth subgroup locus can be ramified in positive
characteristic. For a smooth proper commutative ambient group
the abelian subgroup locus is unramified in every characteristic.
Indeed its geometric points correspond to connected smooth
subgroups, so Proposition~\ref{ib:subgroup-tangent} gives zero
relative tangent space at each of them.
\end{example}

\subsection{Rational sections and branches}

The bracketed lemma on scan~16 is the finite case of a
principle in EGA. The formulation there explains the word
\emph{geometrically} in the main text of scan~15. It also
lets us use the Hilbert hypothesis as it stands, without
assuming a decomposition into pieces of finite type.

\begin{lemma}[Grothendieck and Dieudonn\'e]\label{ib:branch-section}
Let \(S\) be locally noetherian, integral and geometrically
unibranch, with field of functions \(K\). If \(X\to S\) is
unramified and essentially proper, then
\(X(S)\to X(K)\) is a bijection.
\end{lemma}

\begin{proof}
See \cite[IV, 18.10.19--20, pp.~167--168]{ib:egaiv4}.
There the closure of the rational section is \'etale over the
base by 18.10.2(iii), using injectivity on local rings. A
separated birational \'etale map is locally an isomorphism
in this setting by 18.10.18, and essential properness ensures
that the closure meets every fibre.

Here is the local argument for the bijection. Separatedness
follows from the uniqueness in the valuative criterion
\cite[IV, 18.10.20]{ib:egaiv4}. Fix a nongeneric point of \(S\)
and pass to the strict henselization \(D\) of its local ring.
This is a noetherian domain. Indeed geometric unibranchness
gives a unique minimal prime, and the \'etale neighbourhoods
of a reduced scheme are reduced
\cite[IV, 18.8.15]{ib:egaiv4}. Let \(L=\operatorname{Frac}D\).
Choose a discrete valuation ring dominating \(D\) with field
\(L\) \cite[Tag 00PH]{picard:Stacks}. Extend the given \(L\)-point
to that ring and write \(x\) for the image of its closed point
in \(X_D\).

Since \(X_D\) is locally quasi-finite, \(\mathcal O_{X_D,x}\)
is a finite \(D\)-algebra by the henselian decomposition on
an affine neighbourhood \cite[Tag 04GH]{picard:Stacks}.
Its closed fibre is the residue field of \(D\), by
unramifiedness and separable closedness. Thus the unit
generates the algebra over \(D\) by Nakayama's lemma. The map
from \(D\) is injective, since its composite into the valuation
ring is injective. This gives a section over \(D\) inducing the
prescribed point over \(L\). The two pullbacks to the tensor
square of \(D\) over the local ring agree. They agree after
passing to \(K\), and the tensor square is flat over the local
ring. Use separatedness and faithfully flat descent, then spread
out over an open neighbourhood by local finite presentation.
The resulting sections agree on overlaps by the same generic
density argument. This also proves uniqueness.
\end{proof}

\begin{theorem}\label{ib:subgroup-extension}
Let \(S\) be as in Lemma~\ref{ib:branch-section}, over \(\mathbf Q\).
Let \(A\) be a proper smooth commutative group scheme over \(S\)
with Hilbert scheme locally of finite type over \(S\).
Each closed subgroup of \(A_K\) extends uniquely to a flat
closed subgroup of \(A\). The extension is proper and smooth.
If the generic subgroup is connected it extends as an abelian
scheme.
\end{theorem}

\begin{proof}
Every geometric fibre of the universal subgroup in
Proposition~\ref{ib:subgroup-hilb} is smooth by Cartier's
theorem \cite[VI B, Corollary 1.6.1]{ib:bertin-vib}.
By flatness the universal subgroup is smooth. By
Proposition~\ref{ib:subgroup-tangent} all relative tangent
spaces at geometric points of its parameter scheme vanish.
Hence \(M\to S\) is unramified. Apply Lemma~\ref{ib:branch-section}.
The number of geometric components is locally constant as in
Proposition~\ref{ib:subgroup-hilb}. A connected group of finite
type over a field is geometrically connected, since the
geometric identity component is invariant under descent.
\end{proof}

Thus one gets the conclusion for a connected normal locally
noetherian base of characteristic zero in the theorem on
scan~15, and its geometrically unibranch variant. The margin
calls a proper flat group with separable fibres
\emph{multiabelian}. Connectedness is needed for the word
\emph{abelian} at the top of scan~14. For instance \(E[2]\)
on an elliptic curve over a field of characteristic zero is
smooth with four geometric components. Also the characteristic
condition here is on all residue fields. The mixed characteristic
case of Example~\ref{ib:ks-pair} has characteristic zero at the
generic point.

\begin{example}[Two failures of extension]\label{ib:two-branches}
The two examples come from
\cite[\emph{Two subgroups can collide in a special fibre}
and \emph{Branches can disagree}]{ib:booki}. They distinguish
the hypothesis in the body of scan~15 from the shorter one in
the margin and in the lemma on scan~16
\cite[questions Q15a and Q16]{ib:reading51b}.

First take the local ring
\(D=\mathbf R+t\mathbf C[[t]]\subset D'=\mathbf C[[t]]\).
It is noetherian since it is finite over \(\mathbf R[[t]]\).
Its normalization \(D'=D[i]\) is local, finite and unramified
over \(D\), as it is a quotient of the finite \'etale algebra
\(D[T]/(T^2+1)\). The fraction fields agree since \(i=(it)/t\).
The rational section cannot extend. On the residue fields
that would give a retraction of \(\mathbf R\hookrightarrow\mathbf C\).
There is one point above the closed point but two geometric
points.

For the reduced-base question on scan~15 take over \(\mathbf C\)
the integral nodal curve
\[
          S:\quad y^2=x^2(x+1),\qquad x+1\ne0 .
\]
Its normalization has coordinate \(u\ne0\), with
\(x=u^2-1\), \(y=ux\). The finite \'etale double cover \(T\)
given by \(r^2=x+1\) splits generically. On \(T\) take the
constant square of an elliptic curve \(E\) and let the involution
act by \((r,a,b)\mapsto(-r,b,a)\). This descends to an abelian
scheme on \(S\). Indeed the external product of the same very
ample line bundle on the two factors has the interchange
linearization, so its projective embedding descends by descent
of the space of sections and of the homogeneous ideal.
The group operations descend with it.

Take the first-factor subgroup on the generic sheet \(r=y/x\),
hence the second factor on the other sheet. It descends
generically. On the normalization the two lifts to \(T\)
are \(r=u\) and \(r=-u\). Any flat closed extension pulled
back along the first lift must be the first factor everywhere,
and along the second must be the second factor. This follows
by flatness over the normalizing curve and generic density.
At \(u=1\) on the first lift and \(u=-1\) on the second we
obtain the same point \(x=y=0,\ r=1\) of \(T\). The two required
subgroups there differ. Hence the extension does not exist.
For a related gluing by a shear in an extension of abelian
schemes see Bertolin \cite[Remark 1.3.4]{ib:bertolin}.
\end{example}

Commutativity in the marginal generalization has a role too.
If one allows all proper smooth groups, take an elliptic curve
\(E/\mathbf C\) embedded as a smooth plane cubic. On its affine
cone \(S\) let \(A\) be the constant group
\(E\rtimes\{\pm1\}\), with \(-1\) acting by inversion. This is
projective, and \(S\) is normal by the hypersurface criterion
and smoothness off the vertex. Projection to \(E\) defines a
point \(P\) over the function field. The element \((P,-1)\)
has order two. A flat closed extension of its subgroup would
be finite \'etale of rank two by
Proposition~\ref{ib:subgroup-hilb} and Cartier's theorem.
The complement of the identity section would be a section,
extending \(P\) over the vertex. Restriction to every ruling
line would give its own constant value there, which is
impossible.

\subsection{The underlying space and the homomorphism scheme}

The last question of scan~15 asks for a largest abelian
subscheme of a proper group \(G\) in characteristic zero,
with the same underlying space. The bracketed requirement
leaves no room to change \(G\). Indeed a closed immersion of
an abelian scheme \(B\hookrightarrow G\) with that support
induces an isomorphism on each fibre by Cartier's theorem.
Flatness of \(B\) makes the ideal sequence left exact on every
fibre. Thus the ideal vanishes by Nakayama over a locally
noetherian base. The question with that requirement has a
positive answer precisely when \(G\) is already abelian.

Even with a reduced base and connected fibres the dimension
may jump. In a constant elliptic scheme over
\(\mathbf C[[t]]\), with identity ideal \(I\), take the
subscheme cut out by \(tI\). It is a subgroup, since the
pullback of \(I\) under multiplication lies in the sum of the
two identity ideals, and inversion preserves \(I\). Its generic
fibre is the identity and its special fibre is the elliptic
curve. The largest abelian subgroup here is the identity,
with smaller support. Conversely, for a reduced locally
noetherian base, connected fibres and locally constant
dimension suffice by Cartier and
\cite[VI B, Corollary 4.4]{ib:bertin-vib}.
This separates the support requirement from the mere existence
of a maximal subgroup.

\begin{corollary}\label{ib:hom-extends}
Let \(S\) be as in Lemma~\ref{ib:branch-section}, in arbitrary
characteristic. For abelian schemes \(A,B\) over \(S\)
restriction gives a bijection
\[
  \operatorname{Hom}_{S\text{-groups}}(A,B)
         \longrightarrow
  \operatorname{Hom}_{K\text{-groups}}(A_K,B_K).
\]
\end{corollary}

\begin{proof}
This is the assertion suggested on scan~16 for abelian schemes.
For the representing scheme and the use of EGA see Bertolin
\cite[Proposition 1.3.1 and proof of Proposition 1.3.5]{ib:bertolin}.
The latter proposition concerns orders of extensions. It is
the extension of a generic homomorphism \(q\) satisfying
\(p q=[n]\), for the projection \(p\) of an extension, that
concerns us here.

We recall the argument. Graphs form an open subfunctor of
the Hilbert functor of \(A\times_S B\)
\cite[\S4(c)]{ib:hil61}. The graph is a subgroup exactly
for a homomorphism. The preceding closed conditions apply also
on an \'etale presentation of the Hilbert space, and descend.
Bertolin uses the separated Hilbert algebraic space and
the representability of separated locally quasi-finite
algebraic spaces by schemes. For local quasi-finiteness and
unramifiedness, at a geometric point the graph is a connected
smooth proper subgroup. Its normal displacements satisfying
the group law vanish by Proposition~\ref{ib:subgroup-tangent}.
Equivalently, two lifts have the same restrictions to every
prime-to-characteristic torsion level, as in Bertolin's proof.
Essential properness is precisely extension and uniqueness
over a discrete valuation ring, by the N\'eron property.
Now apply Lemma~\ref{ib:branch-section}. For projective \(A,B\), fix a relatively
very ample line bundle on their product. A fixed Hilbert
polynomial of the graph gives a finite scheme over \(S\).
Indeed the graph locus with this polynomial is of finite type
locally over the base, and the extension over a trait has
the same polynomial by flatness of its graph. Use
quasi-finiteness and the valuative criterion. The entire scheme need not be finite.
Already for \(A=B\) of positive dimension all integer
multiplications are distinct.
\end{proof}

The adjective changes between the opening and closing lines of
the remark on scan~16. The inserted prefix for a possibly
disconnected group is struck through in the first line.
Here are the distinctions for proper smooth commutative groups.

Over an integral normal locally noetherian base, homomorphisms
of such groups still extend. Write \(A^0,B^0\) for the open and
closed identity components, which are abelian schemes. Indeed
the relative identity component is open by
\cite[VI B, \S3 and Corollary 4.4]{ib:bertin-vib}. Locally for
the \'etale topology take sections meeting each of the finitely
many geometric components of a chosen fibre, one the identity.
Their translates of the open identity component cover the group
near that fibre by properness. Since the component number stays
constant, the translates remain disjoint, giving closedness too.
The component groups are therefore finite \'etale.

For a given \(f_K:A_K\to B_K\), extend its restriction on
identity components to \(g:A^0\to B^0\) by
Corollary~\ref{ib:hom-extends}. Take \(n>0\) annihilating the
component group of \(A\). Then \(g[n]_A:A\to B\) extends
\([n]_B f_K\). Multiplication by \(n\) on \(B\) is finite,
since it is proper and has finite geometric fibres by translation
on each component. Pull this finite morphism back along
\(g[n]_A\). Its section over \(A_K\) given by \(f_K\) extends
over \(A\) by normality. In fact \(A\) is smooth over a normal
scheme, and on each integral component the closure of the section
is finite birational. Generic density on \(A\) and on
\(A\times_S A\) gives uniqueness and the group law.

For a disconnected source the unramifiedness argument itself
can fail. In characteristic \(p\),
\(\underline{\operatorname{Hom}}(\mathbf Z/p,E)=E[p]\)
has nonzero tangent space for every elliptic curve \(E\).
Even extension can fail over a geometrically unibranch base.
To see this use the first Weierstrass equation of
\eqref{ib:shear-curves} \cite[Part D, D1]{ib:picard-study}
with parameter \(t^2\), now over
\(D=k[[t^2,t^3]]\) for \(k\) algebraically closed of
characteristic two. This complete local domain is strictly
henselian, hence geometrically unibranch. The discriminant
\(1+t^6\) is a unit. The point
\[
             (x,y)=(t^{-2},t^{-3})
\]
has order two over the fraction field. It lies on the curve
and is fixed by \(y\mapsto y+t^2x+1\). Over the normalization
\(k[[t]]\) it extends as \([t:1:t^3]\). Any extension over
\(D\) must therefore land in the middle projective chart and
have first coordinate \(t\), which is absent from \(D\).
This gives a homomorphism from the constant group of order two
on the generic fibre which fails to extend.

\section{A curve that generates the abelian variety}
\label{ib:curve-reduction}

Grothendieck now starts with a projective model of \(X_K\)
and a rational map from \(X_K\) to an abelian variety \(A_K\).
He would like to find good reduction of \(A_K\) in a curve on
the model \cite[scan 17]{ib:montpellier51}. The next leaf
applies the proposition to the Albanese. See the English texts
\cite[cote 51, scans 17--18]{ib:archive-en}. The words about the
ambient space of the curve on scan~17 have two readings, \(V\)
and \(X\), where \(V\) denotes the valuation ring
\cite[reading question on scan~17 and Remark R18]{ib:reading51b}.
We take a curve in \(X\) over \(V\), written \(R\) here.
There are two geometric questions on the leaf. Why does the
curve still generate? Which map on abelian varieties does
this make surjective?

For the application see the formulation in
\cite[p.~110]{ib:enonces} and \cite[p.~124]{ib:enonces-four},
which adds normality of the generic fibre and singles out
existence and generation. Compare the discussion of descent
in \cite[nos.~45178--45179]{ib:checks51}.
Chung \cite[Theorem 1.1]{ib:chung} proves good reduction of
the Albanese and Picard varieties for geometrically normal,
geometrically connected projective generic fibre and
geometrically \(R_1\) special fibre. He also proves
\emph{semiabelian} reduction when nodes in the sense of his
Definition~2.1 are allowed in codimension one. These have
separable residue field \(L\) over \(k\) and completed strict
henselization \(L^{\rm sep}[[a,b]]/(ab)\) as \(k\)-algebra.
In the proof on
pp.~29--30 he cuts by a hypersurface of high degree. The
vanishing of \(H^1(X_K,\OO_{X_K}(-m))\) for \(m\gg0\)
gives an injection on tangent spaces to the Picard schemes.
Consequently the restriction on Picard varieties has finite
kernel, and induction applies.

We follow the other map in the notes. In passing from a
rational map to its restriction we shall use the fact that a
complete intersection curve meets every divisor, even one
chosen \emph{after} the curve. This allows us to dispense
with normality of \(X_K\) for the proposition on scan~17.

\subsection{The choice over a discrete valuation ring}

Let \(X\) be projective and flat over a discrete valuation
ring \(R\), with fraction field \(K\) and residue field \(k\).
Suppose \(X_K\) is geometrically integral of dimension
\(d\geq1\). Suppose the nonsmooth locus of \(X_k/k\) has
dimension at most \(d-2\). Thus the smoothness required here
is geometric, including when \(k\) is imperfect.

\begin{lemma}\label{ib:trait-cut}
Let \(A_K\) be an abelian variety and \(u:X_K\dashrightarrow A_K\)
a rational map. After passing to the strict henselization of
\(R\), there is a smooth projective curve \(C/R\) with
geometrically connected fibres, cut out on \(X\) by \(d-1\)
hyperplanes in a given projective embedding, such that \(u\)
is defined along \(C_K\).
\end{lemma}

\begin{proof}
Write \(R,K,k\) also for the rings and fields after the
extension. In particular \(k\) is infinite. The special
fibre has pure dimension \(d\). Indeed flatness makes the
integral generic fibre schematically dense, and each component
of the special fibre has codimension one in \(X\) by the
principal ideal theorem. Apply the dimension formula over
the discrete valuation ring. Compare
\cite[Remark 5.2]{ib:chung}.

By flatness the relative smooth locus cuts out the smooth
locus on both fibres. The complement on the generic fibre
also has dimension at most \(d-2\). Otherwise the closure
of a component of larger dimension would specialize inside
the bad locus with that dimension, by the same dimension
formula and properness. At every codimension-one point of
\(X_K\) the local ring is therefore a discrete valuation
ring. Properness of \(A_K\) extends \(u\) over this ring,
and finite presentation spreads the extension to a
neighbourhood. Let \(U\) be the part of the smooth locus
of \(X_K\) where \(u\) is defined. We have
\(\dim(X_K\setminus U)\leq d-2\).
For \(d=1\) take \(C=X\). In this case and below geometric
connectedness of the special fibre follows from that of the
generic fibre for a proper smooth family, by the finite
\'etale Stein factorization \cite[Tag 0BUN]{picard:Stacks}.

For \(d\geq2\) take \(d-1\) hyperplanes on the special
fibre. A general tuple misses the bad locus and cuts
transversally everywhere else. Here is the dimension count
of Bertini's theorem \cite[Tag 0FD6]{picard:Stacks} for
these simultaneous conditions. Work geometrically, with
\(r=d-1\). Containment of a specified point imposes \(r\)
conditions on the tuple. Over the bad locus we recover at
most \(d-2\) parameters. At a smooth point, once the
values vanish, the differentials can be prescribed freely
by the embedding. Dependence of \(r\) covectors in dimension
\(d\) has codimension \(d-r+1=2\). For instance, a prescribed
linear relation imposes \(d\) conditions and the relation
varies in \(\mathbf P^{r-1}\), with a unique relation up to
scale at rank \(r-1\). Thus here we lose \(r+2>d\)
parameters before varying the point. Both exceptional
images have closures of smaller dimension, and the good
open contains a \(k\)-point.

Keep this special tuple fixed. Lift its members one at
a time, imposing at each step geometric irreducibility of
the generic section and proper cutting of each remaining
component of \(X_K\setminus U\) inside the previous
section. The latter condition includes missing any remaining
isolated points. Each requirement contains a nonempty open
in the generic parameter space. For irreducibility apply
\cite[Tag 0G4F]{picard:Stacks} to the previous geometrically
irreducible projective scheme of dimension at least two.
The hyperplanes have no base points. Two successive proper
cuts have a component of codimension two, by the projective
dimension theorem and the height theorem, and a third
hyperplane can miss its generic point. These three choices
can be made over the infinite field \(K\).

Each prescribed residue class of hyperplanes meets this
open, by Ghosh and Krishna \cite[Lemmas 6.2--6.3]{ib:gk-bertini}.
Indeed normalize a unit coordinate to one. The other
coordinates can run through products of infinite sets
\(b_i+\pi R\), where \(\pi\) is a uniformizer. A polynomial
over \(K\) vanishing on such a product is zero by induction
on the number of variables. This is the lifting step in
Chung's Theorem~5.8 \cite[pp.~27--28]{ib:chung}.
He also treats finite residue fields directly, allowing
higher degrees.

Let \(C\) be the intersection over \(R\). It is smooth of
relative dimension one at every point of the special fibre,
by the relative differential criterion on the smooth part of
\(X/R\). The complement of this open condition on \(C\) is
closed and proper over \(R\), hence empty. The generic
intersection is geometrically irreducible, and lies in
\(U\) by the dimension drops. This proves the lemma.
\end{proof}

\subsection{Generation and transposition}

\begin{proposition}[The generating map on scan 17]
\label{ib:generating-map}
Keep the assumptions on \(X/R\). Suppose that over
\(\overline K\) the image of \(u\) on its domain is contained
in no translate of a proper abelian subvariety of \(A_K\).
Then \(A_K\) has good reduction over \(R\).
\end{proposition}

\begin{proof}
Good reduction can be checked over the strict henselization.
For a prime \(\ell\) invertible in \(R\), the absolute Galois
group of its fraction field acts on \(T_\ell A_K\) through
the very inertia action tested in
\cite[IX, Corollary 2.2.9(i),(v), pp.~335--336]{ib:sga7ix}.
Triviality there gives good reduction over \(R\). So work
over the strictly henselian ring and take \(C\) as in
Lemma~\ref{ib:trait-cut}.

We first prove generation over \(\overline K\). Keep the
open \(U\) of the proof of Lemma~\ref{ib:trait-cut}. Suppose the
image of the curve lies in a coset of \(B\subsetneq A_{\overline K}\).
Let \(q\) be the quotient by \(B\). Then \(q u\) takes a
single value \(b\) on \(C_{\overline K}\), but takes a
different value at some point of \(U_{\overline K}\).
In a projective embedding of the quotient, choose a
hyperplane through that other value missing \(b\). Its
pullback is a nonempty effective Cartier divisor on
\(U_{\overline K}\), since this open is integral and the
map does not land in the hyperplane. The closure \(D\) of
any component has dimension \(d-1\). In the embedding of
\(X\) used to choose the curve we therefore have
\[
  D\cap C_{\overline K}
    =D\cap H_1\cap\cdots\cap H_{d-1}\ne\varnothing .
\]
Indeed each hyperplane meets every positive-dimensional
projective component and lowers dimension by at most one.
All these final intersection points lie in the domain
\(U_{\overline K}\), where the divisor misses the curve.
This contradiction proves generation for every quotient
at once. Compare Milne \cite[Theorem 10.1, pp.~33--35]{ib:milne-jac},
who cuts in the abelian variety itself and uses connectedness
on finite covers.

Choose a section \(x\) of \(C/R\). There is a rational point
on the smooth special fibre over the separably closed residue
field, by taking an \'etale chart to the affine line and a
rational value in its open image. Smoothness and Hensel's
lemma lift the point. Put \(v=u|_{C_K}\) and
\(J_K=\Pic^0_{C_K/K}\). With \(a_x(y)=[y-x]\), the pointed
map \(y\mapsto v(y)-v(x)\) induces
\[
  h:J_K\longrightarrow A_K,\qquad
  h([y-x])=v(y)-v(x).
\]
See \cite[Proposition 6.1]{ib:milne-jac} or
Corollary~\ref{ib:det-abel}. In genus zero the pointed map
is constant by the same correspondence with the zero
Jacobian. The image of \(h\) is an abelian subvariety and
by generation it is the whole target. The two transpositions
in the notes are accounted for by
\[
  v^* = a_x^* h^\vee:A_K^\vee\longrightarrow J_K,\qquad
  h=(v^*)^\vee\big((a_x^*)^\vee\big)^{-1}
\]
under biduality. Translation by \(v(x)\) acts trivially on
classes in the dual. This formula keeps the sign of the
Abel map in Chapter~\ref{ib:picard}.

Finally \(J_K\) has good reduction, since \(\Pic^0_{C/R}\)
is an abelian scheme \cite[\S\S9.3--9.4]{picard:BLR}.
Theorem~\ref{ib:ks} applied to \(h\) proves the assertion.
\end{proof}

The cancelled injectivity on scan~17 deserves attention.
Generation gives a surjection on the Jacobian side. Even
for a smooth elliptic curve in characteristic \(p\),
\(v=[p]\) generates and its pullback on the dual has kernel
\(E^\vee[p]\), of rank \(p^2\). For a supersingular curve
this kernel has just one geometric point. Thus testing
injectivity on points would miss precisely the obstruction
in this example.

\subsection{Which Picard group has good reduction?}

Scan~18 adds geometric irreducibility of \(X_K\). A suffix on
\(\Pic^0\) in the statement is cancelled. The proof uses a
prime, explaining that the indicated subgroup is abelian and
has the same underlying space. It defines the Albanese as the
dual of this subgroup. We give first the assertion that does
not need equality of underlying spaces.

\begin{theorem}[The application on scan 18]\label{ib:alb-good}
Let \(X/R\) be flat and projective with geometrically
integral generic fibre of dimension \(d\), and special fibre
smooth outside a closed set of dimension at most \(d-2\).
Let \(B\) be the largest abelian subvariety of
\(P=\Pic^0_{X_K/K}\).
Then \(B\) and the Albanese variety \(B^\vee\) have good
reduction. If \(X_K\) is normal, then \(B=P_{\rm red}\).
\end{theorem}

\begin{proof}
The zero-dimensional case has \(X_K=\Spec K\) and \(P=0\).
For \(d>0\), use Laurent and Schr\"oer
\cite[Theorem 7.2, Theorem 10.2 and Corollary 10.5]{picard:LaurentSchroer}.
The maximal abelian subvariety exists and commutes with
extension of fields. One gets the same \(B\) using \(\Pic^\tau\),
since an abelian subvariety is connected. Global functions on
the proper geometrically integral \(X_K\) are the constants,
universally over \(K\). Thus the Albanese torsor has group
\(B^\vee\). We recall why the resulting map generates.

Pass again to the strict henselization, using the inertia
criterion as above. The smooth locus of the special fibre is
nonempty. A rational point in it lifts to a section by flatness
and the smooth fibre criterion followed by Hensel's lemma.
Write \(x\) for the generic point of this section over the
extended field. Proposition~\ref{ib:alb-pair} applied to the
inclusion \(i:B\hookrightarrow P\) gives the pointed map
\[
  f:(X_K,x)\longrightarrow(B^\vee,0),\qquad f^*=i
       \quad\text{on }(B^\vee)^\vee=B .
\]
This is universal for pointed maps to abelian varieties.
Indeed the image of the dual of any such target in \(P\)
is an abelian subvariety, as a quotient of an abelian variety
by a closed subgroup. Hence the pullback factors uniquely
through \(B\), and the factorization criterion of
Proposition~\ref{ib:alb-pair} applies.

If after extension to \(\overline K\) the image lay in a
translate of a proper abelian subvariety, the translate
would contain zero. The quotient map \(q\) to the positive
dimensional quotient would have \(q f=0\), also as a morphism
since \(X_K\) is geometrically reduced. On duals this gives
\(i q^\vee=0\), impossible since \(i\) is a monomorphism and
biduality recovers the nonzero \(q\). Thus
Proposition~\ref{ib:generating-map} applies. It gives good
reduction of \(B^\vee\), and a polarization and
Theorem~\ref{ib:ks} give good reduction of \(B\).

Finally if \(X_K\) is normal it is geometrically normal
here. Smoothness in codimension at most one was proved in
Lemma~\ref{ib:trait-cut}. The condition \(S_2\) persists
on passage to \(\overline K\), since the extension is flat
and integral with zero-dimensional fibres, as in the proof
of Proposition~\ref{ib:curves}. Apply Serre's criterion.
Corollary~\ref{ib:proper-pic} now gives properness of \(P\).
Over \(\overline K\) its reduction is a smooth connected
proper group and hence the maximal abelian subvariety.
Formation of \(B\) commutes with this extension, so \(B\)
is a reduced closed subscheme with the whole support of
\(P\). This proves the claimed equality already over \(K\).
\end{proof}

This proves in particular the good reduction assertion in
\cite[Theorem 1.1]{ib:chung}. His argument with nodal sections
uses in addition the semistable Jacobian theorem
\cite[\S9.7, Corollary 2]{picard:BLR} and stability of
semiabelian reduction under passage to abelian subvarieties
and isogenies. The curve of Lemma~\ref{ib:trait-cut} was
chosen to miss a set of codimension at least two. Such an
argument cannot remove a divisor of nodes.

\begin{example}[The prime on the Picard group]\label{ib:prime-pic}
Even a smooth family can have \(P\ne P_{\rm red}\). Take the
constant family of the surface \(X_0\) of
Theorem~\ref{igusa:flat-picard} over \(k[[t]]\) in
characteristic two. The finite flat map to \(F_0^\vee\)
in that theorem gives dimension one at the origin. The
tangent space there is \(H^1(X_0,\OO_{X_0})\), of dimension
two. Both calculations persist over \(k((t))\).

Even the reduction can be too large when \(X_K\) fails
\(S_2\). Over an algebraically closed field identify two
distinct points of \(\mathbf P^2\) to one reduced point.
Ferrand's construction \cite[Theorem 5.4 and Proposition
5.6]{ib:ferrand} gives an integral surface, projective by
Proposition~\ref{ib:pinch-finite}, smooth off that point.
On the punctured spectrum at the point, a function on the
normalization taking values zero and one on the two branches
does not extend. Such a function exists on an affine open
containing both points by the Chinese remainder theorem.
This proves the failure of depth two.

A line on the surface is a line on the plane together with
an identification of its two fibres. In the kernel of
pullback this identification is a scalar, unaffected by
a common change of trivialization. This works fppf locally
over each test scheme by patching of invertible modules in
the conductor square as in Proposition~\ref{ib:pinch-finite}.
Thus the kernel sheaf is \(\mathbf G_m\). Since the Picard
scheme of the plane is the constant \(\mathbf Z\), we have
\(P=\mathbf G_m\) and \(B=0\) for the generic fibre of the
constant family. Here there is no abelian subscheme with
the same support.
\end{example}

\begin{example}[Flatness and the meaning of generation]
\label{ib:constant-generator}
The proposition of scan~17 specifies flatness. The theorem
on scan~18 proceeds by reference to it. To see the need to
retain that hypothesis, put \(R=\mathbf C[[t]]\) and consider
the cubic
\[
  F=Y^2Z-X(X-Z)(X-tZ).
\]
Its generic fibre \(E\) has
\[
 j(E)=2^8\,\frac{(1-t+t^2)^3}{t^2(1-t)^2},
 \qquad \operatorname{ord}_t j(E)=-2 .
\]
Indeed \(c_4=16(1-t+t^2)\) and
\(\Delta=16t^2(1-t)^2\) in this equation.
An elliptic scheme over \(R\) has integral \(j\), since
the embedding by three times the zero section gives a
Weierstrass equation with unit discriminant. Indeed the
spaces of functions with poles of orders at most \(n\)
at zero, for \(n>0\), are free of rank \(n\) and commute
with reduction by Riemann--Roch and base change. Lift a
basis adapted to pole orders \(0,2,3\) and normalize the
leading coefficients using a parameter at zero. At order
six the squares and cubes of the last and middle functions
have the same leading coefficient. Their difference expands
in orders \(0,2,3,4,5\), giving the equation. Reduction is
the smooth plane cubic given by the same linear system.
Thus \(E\) has bad reduction. Yet \(tF=0\) in
\(\mathbf P^2_R\) has smooth geometric fibres, the generic
elliptic curve and the whole special plane. Its generic
Albanese is \(E\).

The same curve distinguishes generation by points from
generation by differences. The group \(E(K)\) has a point
\(a\) of infinite order. Indeed for every
\(c\in\mathbf C\setminus\{0,1\}\) there is a point with
affine coordinate \(X=c\), by lifting a square root of
\(c^2(c-1)\) with Hensel's lemma. There are uncountably
many choices and only countably many torsion points. The
constant map \(\mathbf P^1_K\to E\) with value \(a\)
generates a Zariski dense subgroup by its values alone.
Its differences are zero. With two disjoint copies of
\(\mathbf P^1_R\) and values \(0,a\) even the differences
between components generate a dense subgroup. Both sources
have good smooth models. These examples explain the
translate condition and the use of geometric irreducibility
in the divisor argument.
\end{example}

\section{Can the Picard varieties be put together?}
\label{ib:subgroup-picard}

In \cite[scans 19--22]{ib:montpellier51}, with English texts
in \cite[cote 51, scans 19--22]{ib:archive-en}, the generic
abelian variety has been extended over a discrete valuation
ring. The problem is now to extend its \emph{inclusion} into
the Picard scheme. Grothendieck approaches this as a Hilbert
problem. He marks the proof as limited to characteristic zero.
The step left on the last leaf is to control the kernel on
the special fibre. See also
\cite[Remark R22]{ib:reading51b},
\cite[nos.~45180--45183]{ib:checks51} and
\cite[\emph{Trying to follow the abelian part}]{ib:booki}.

The wording on scan~19 says to take the union of the connected
components of the fibres. Taken literally this gives the
whole Picard scheme, already \(\mathbf Z\) for the projective
line over a field. We take the components \emph{through the
unit}, as in the reference to \(\Pic^0\) on scan~21 and in
Grothendieck's published Theorem~3.3
\cite[pp.~237--238]{picard:FGA}. For the unspecified
ambient group \(G\) in the definition of the functor we
take the Picard scheme after base change. On scan~19 the conditions
on flatness and the fibres have been struck through. We give
the hypotheses for each step. Smoothness in codimension one
alone would leave the pinched plane of
Example~\ref{ib:prime-pic}.

Let \(S\) be locally noetherian and \(X/S\) projective and
flat with geometrically integral fibres. Write \(P=\Pic_{X/S}\).
Assume each \(P_s^0\) is proper, for instance if all fibres of
\(X\) are geometrically normal
(Corollary~\ref{ib:proper-pic}). The representing scheme \(P\)
is separated and locally of finite type, and \(P^\tau\) is
an open and closed subgroup of finite type, quasi-projective
over noetherian affine opens of \(S\). See
\cite[\S4, Main Theorem, and \S6, theorem on finiteness of the
torsion component]{ib:kleiman}, or use
Theorem~\ref{ib:tau-closed} below and the increasing open
cover in the proof of Corollary~\ref{ib:projective-pieces}.
The support \(P^0\) is closed, and proper in the reduced
induced structure by Lemma~\ref{ib:proper-section}. We use
this last fact only for closed sets and for maps from
reduced schemes. Even over a reduced base the reduction
of a product need not be the product of the reductions.

\Needspace{11\baselineskip}
\subsection{The Hilbert problem on scans 19 and 20}

\begin{theorem}[Grothendieck]\label{ib:parameter-pic}
For an \(S\)-scheme \(T\), consider closed abelian subschemes
of \(P_T\) whose geometric fibres are the reductions of the
neutral components. This functor is represented by a
surjective monomorphism \(M\to S\) of finite type.
Such a subgroup exists over \(S\) if and only if it exists
over every
\[
           \Spec(\mathcal O_{S,s}/\mathfrak m_s^{n+1}),
               \qquad s\in S,\quad n\geq0 .
\]
If \(S\) is reduced one can instead test over every discrete
valuation ring over \(S\).
\end{theorem}

\begin{proof}
We detail the argument of
\cite[Theorem 3.3(i)--(ii)]{picard:FGA} and
\cite[Moduli Stacks, entries 76--79 and 81]{ib:agpic},
especially the boundedness needed on scan~20.

Work over a noetherian affine open of \(S\).
Use the Hilbert scheme of \(P^\tau\), formed by taking a
projective closure and the open of proper families missing
the boundary. The open is obtained by excluding the closed
image of the incidence with that boundary. Every candidate
lies in \(P^\tau\), and a closed subgroup there is closed
in \(P\). Proposition~\ref{ib:subgroup-hilb} imposes first
the subgroup condition and then the abelian condition.
For the universal abelian subgroup \(J\) thus obtained, the
last condition on a geometric fibre is precisely
\[
                      \dim J_{\bar t}=\dim P_{\bar t}.
\]
Indeed \(J_{\bar t}\) is reduced and connected and lies
in the irreducible identity component. This gives the
openness asserted in the notes. The left side is locally
constant, the right side is upper semicontinuous by
evaluation at the unit, and the left side never exceeds the
right. This constructs \(M\), locally of finite type.

Over a field, the reduced geometric identity component
descends to an abelian subvariety by
\cite[Proposition 3.1 and Corollary 3.2]{picard:FGA}.
For the proof by the image of multiplication, valid also
over an imperfect field, see the start of
Section~\ref{ib:variation-picvar}. Thus every field point
of \(S\) lifts over its own field. Rigidity in the form of
Lemma~\ref{ib:picvar-factor} applies to any two candidates
over any \(T\), even nonreduced. Each inclusion factors
through the other. Hence \(M\to S\) is a monomorphism.
In particular its field fibres are spectra of the given
fields as schemes. This step uses more than uniqueness
on geometric points.

Here is a way to prove finite type without bounding the
Hilbert polynomials in advance. Over each reduced irreducible
closed subset of the base the section at the generic point
extends over a nonempty open by local finite presentation.
A section of a monomorphism is its inverse. Thus the
inverse image of this open is quasi-compact. By noetherian
induction on the remaining closed subsets, treating their
finitely many irreducible components separately, \(M\) is
quasi-compact. In this argument one can reduce every closed
subset since nilpotent thickening does not change the
topology. This proves finite type.
In particular only finitely many Hilbert polynomials occur
over the affine open. Quasi-compactness of the neutral support
in the ambient scheme alone would not give this bound.

A section over the displayed local quotients, for every
\(n\), gives a section over the completed local ring. Indeed
the sections are automatically compatible by uniqueness
and land in one affine neighbourhood of the lifted closed
point. Pass to the inverse limit of the ring maps there.
The section descends by faithful flatness of completion,
since its pullbacks agree by the monomorphism. It spreads
from the local ring over an open neighbourhood by finite
presentation. These sections glue.

For the other test, the lift over any discrete valuation
ring agrees generically with any prescribed lift there.
Since \(M\to S\) is separated and of finite type over a
locally noetherian base, this is the valuative criterion for
properness. A proper monomorphism is a closed immersion.
A surjective closed immersion into a reduced base is an
isomorphism. The converse implications follow by pullback.
\end{proof}

One can restrict the last test to complete discrete
valuation rings with algebraically closed residue field,
as in \cite[Theorem 3.3(ii)]{picard:FGA}. Indeed extend
a discrete valuation ring to one of this kind and descend
the unique section by faithful flatness. To see the
existence of such an extension, adjoin algebraic residue
field generators successively, lifting a monic irreducible
polynomial at each step. The resulting finite free algebra
has a field as quotient by the old uniformizer, hence is
local with that uniformizer generating its maximal ideal.
It has dimension one, hence is a discrete valuation ring.
At limit stages the union still has the same uniformizer
and value group, and at the end completion preserves the
residue field.

\paragraph{The characteristic-zero margin.}
Suppose \(S\) is a \(\mathbf Q\)-scheme. Then \(P^0\)
itself is open in \(P\) and smooth and proper over \(S\),
so \(M=S\). Indeed \(P_s\) is smooth by Cartier's theorem
and its neutral component is proper. Apply
Theorem~\ref{ib:smooth-density} at every \(s\), the
neighbourhood criterion of \cite[3.5, p.~239]{picard:FGA}.
One needs no reducedness of \(S\) here. Openness of a
subscheme alone would not prove smoothness of its projection
to \(S\). The example with ideal \(tI\) preceding
Corollary~\ref{ib:hom-extends} is already an open subgroup
of itself, with all fibres smooth and connected.

\paragraph{The two questions about properness.}
If the geometric fibres of \(X\) are local complete
intersections smooth in codimension at most two,
Corollary~\ref{ib:projective-pieces} gives projective
Hilbert polynomial pieces and projective \(P^\tau\) over
a noetherian base with a chosen projective embedding.
For geometrically normal fibres alone both answers can
be negative. In Theorem~\ref{ib:missing-sign} over
\(S=\Spec\mathbf C[[t]]\) the torsion locus is the disjoint
union of \(S\) and the generic point. If \(P\) were a
disjoint union of proper opens, a point in the second
summand would extend within its proper open, and the
extension would lie in \(P^\tau\) since it is closed. This
is impossible. Thus neither properness of the neutral
support nor finite type of the other pieces suffices.
The formal question in the margin concerns a different
base problem. See the algebraization questions in
Sections~\ref{ib:formal-curves} and~\ref{ib:proper-contraction}.

\Needspace{11\baselineskip}
\subsection{Extending the inclusion over a trait}

\begin{theorem}[The map on scans 21 and 22]\label{ib:trait-map}
Keep the assumptions of Theorem~\ref{ib:parameter-pic},
with \(S=\Spec R\) a trait. Let \(\eta,s\) be its generic
and closed points. Write \(A_\eta,A_s\) for the abelian
varieties underlying \(P_\eta^0,P_s^0\) respectively, and
\(p\) for the characteristic exponent of \(\kappa(s)\).
Then \(A_\eta\) has an abelian model \(H/S\). The inclusion
extends uniquely to a homomorphism
\[
                        h:H\longrightarrow P .
\]
Its special fibre induces an isogeny \(H_s\to A_s\) with
kernel of \(p\)-power order. Over the trait the following
are equivalent.
\begin{enumerate}
\item The special isogeny is an isomorphism.
\item The map \(h\) is a closed immersion.
\item The canonical abelian subscheme of \(P\) exists.
\item It exists over every infinitesimal neighbourhood
of the closed point.
\end{enumerate}
\end{theorem}

For smooth \(X/S\) see Grothendieck
\cite[Remarques 3.4, pp.~238--239]{picard:FGA}.
In the mixed-characteristic setting of Raynaud
\cite[\S4.0 and Theorem 4.1.3, pp.~130--134]{degree:Raynaud}
the normality of the special fibre is important. He
smoothens the schematic closure and controls the
homomorphism by a lemma on finite flat group schemes.
In the setting of Proposition~\ref{igusa:closure}, with
absolute ramification index \(e\leq p-1\), the kernel
is \'etale and killed by \(p\), and vanishes for
\(e<p-1\). On the Albanese side the dual kernel in the
borderline case is of multiplicative type. Compare Li and
Liu \cite[Proposition 4.1, Theorem 4.2, Corollary 4.6 and Remark 4.8]{picard:LiLiu}
for a pointed smooth proper formal scheme in mixed
characteristic with perfect residue field. They use
prime-to-\(p\) cohomology for the isogeny and identify the
Dieudonn\'e module of its kernel by prismatic cohomology
for the finer assertion. For example their Albanese kernel
is killed by \(p\) for \(e<2(p-1)\).

We shall need neither a ramification bound nor smoothness
of \(X/S\) for the stated equivalences. Proposition~\ref{ib:picvar-trait}
below proves them once \(H,h\) are given and \(P^\tau\)
is proper. Here we construct \(H,h\) and use only properness
of the neutral components. In particular the argument will
apply in the presence of the missing component just described.

\begin{proof}
First the dimension which concerns Grothendieck in the
margin of scan~21 is constant. Indeed the proper neutral
components contain no additive group. By
Corollary~\ref{ib:pic-sigma} the structure map is universally
open along them. Apply Proposition~\ref{ib:dimension-test}
to get
\[
                 \dim A_s=\dim A_\eta=g .
\]
For a family of reduced fibres with an additive direction
this argument would fail, as in
Section~\ref{ib:variation-double}.

\emph{The model.}
For geometrically normal fibres Theorem~\ref{ib:alb-good}
already gives \(H\). Here is an argument using the proper
neutral support, following the first step of Schr\"oer's
proof \cite[Proposition 4.1, p.~14]{picard:Schroeer}
and the proof of Proposition~\ref{igusa:closure}.
Let \(Y\) be the flat closure of \(A_\eta\) in \(P^\tau\).
It is an integral closed subgroup by
Lemma~\ref{ib:trait-closure}. Since \(P^0\) is closed with
proper reduction, \(Y\) is proper. Its geometric special
fibre has dimension \(g\) by flatness over the trait
and is supported in the irreducible neutral component.
Thus its reduction there is the whole abelian variety
\(A_{\bar s}\). We have used equality of dimension to
identify the support, with no assertion of reducedness
of \(Y_s\).

For every prime \(\ell\) invertible in \(R\), \(Y[\ell^n]\)
is proper. On either geometric fibre it has zero tangent
space at the unit, since the differential of multiplication
is the invertible scalar \(\ell^n\). Translation gives the
same result at every geometric point of the kernel.
It is therefore finite, with reduced geometric fibres of
order \(\ell^{2ng}\), counted on the abelian varieties.
The finite coordinate module has the same generic rank
as the dimension of its reduction modulo the uniformizer.
It is free, so \(Y[\ell^n]\) is finite \'etale. By
\cite[IX, 2.2.9(v bis)]{ib:sga7ix} we have good reduction.
This gives \(H\), uniquely with its generic identification.
It leaves open whether \(Y\) itself is smooth.

\emph{The homomorphism.}
Scan~21 names Murre and Chow. The current transcription
reads \emph{connexion lin\'eaire} with the adjective inserted.
We need no identification of the precise theorem intended
there. Use the graph argument of Claude Fable 5.2 in
Proposition~\ref{igusa:closure}(1), also
\cite[Proposition 23(1), pp.~26--27]{ib:igusa23}.
Take the flat closure \(\Gamma\subset H\times_S Y\) of
the graph of \(H_\eta\simeq A_\eta=Y_\eta\). It is an
integral closed subgroup, proper over \(S\). Its projection
to \(H\) is surjective since its closed image contains
the generic fibre. Both special fibres have dimension \(g\),
so this projection has finite kernel on that fibre. Indeed
all its nonempty geometric fibres there are translates of
the kernel. It follows that \(\Gamma\to H\) is proper and
quasi-finite, hence finite. It is birational and \(H\)
is normal by smoothness over the trait. Thus the projection
is an isomorphism.

The other projection gives \(h\), with image all of \(Y\)
by properness and density. Uniqueness follows from flatness
of \(H\) and separatedness of \(P\). The special map factors
through \(A_s\) by geometric reducedness of \(H_s\), and
is an isogeny by surjectivity and dimension. In particular
\(N=\ker h\) is proper and quasi-finite over \(S\), hence
finite. At this stage the generic fibre of \(N\) has order
one. Its special order has still to be determined.

\emph{The change of word on scan~22.}
For \(n\) invertible in \(R\) the notes replace
\'etaleness of \(P[n]\) by unramifiedness. This is enough.
Indeed the tangent calculation above gives unramifiedness
for the torsion of any group scheme locally of finite
type here, and \(H[n]\) is finite \'etale. Over a strict
henselization a geometric point of \(N_s\) of order \(n\)
lifts to a section of \(H[n]\). Its image in \(P[n]\)
agrees with zero on the closed point. The diagonal of
an unramified morphism is open, so the two sections agree
everywhere. The generic inclusion now makes the lifted
section zero. By the primary decomposition of a finite
commutative group scheme, a prime-to-\(p\) part would
be \'etale and detected by such points. This proves the
\(p\)-power assertion. In fact Theorem~\ref{ib:etale-power}
gives \'etaleness here. The argument has no need for
properness of \(P[n]\).

\emph{The embedding.}
Under (1) the augmentation ideal of the finite algebra
of \(N\) has zero special fibre, since the augmentation
is split. Nakayama gives \(N=0\) as a group. Hence \(h\)
is a proper monomorphism, proving (2), and we already
know the support required in (3). Conversely under (3)
the canonical subgroup is an abelian model of \(A_\eta\).
It is uniquely isomorphic to \(H\) by the N\'eron property.
The two maps to \(P\) agree on the generic fibre, hence
everywhere. This proves (1). The equivalence of (3) and
(4) follows from Theorem~\ref{ib:parameter-pic}, since
over the generic point the required subgroup exists.
\end{proof}

The proof also determines the missing step in the proposed
properness of \(M\). Every generic point in the valuative
test has a unique candidate. The abstract abelian scheme
extends, and so does the map. A lift to \(M\) requires the
special kernel to vanish. When \(p=1\) this is automatic.
For \(p>1\) it can fail even for \(X/S\) smooth and \(S\)
reduced.

\subsection{Kernels on a nonreduced base}

Scan~22 ends with a question on kernels and images, especially
over a nonreduced base. It includes \emph{multiabelian}
groups, in the terminology of the margin on scan~15. The last
word is \emph{ou}. No second alternative is specified on that
sheet. We treat smooth proper commutative groups, allowing a
finite group of components, and then compute the equations
for an example with connected source and target.

Let \(f:L\to D\) be a homomorphism over a locally noetherian
base \(S\), with \(L\) smooth and proper and \(D\) separated
and locally of finite type. Write \(K=\ker f\).
The following criterion is due in this form to Achter,
Casalaina-Martin and Wise
\cite[Theorem (A), Theorem 1.1 and Proposition 1.2]{ib:acw}.
The schematic image is a smooth proper subgroup if and only
if \(K\) is flat. When this holds the image commutes with
arbitrary base change. If \(L\) is an abelian scheme the
image is then an abelian scheme too. In particular, we can
use the criterion both for maps into abelian schemes and for
the map into \(P\) in Theorem~\ref{ib:trait-map}.

Indeed for a flat kernel form the fppf quotient \(L/K\)
as a scheme by \cite[Theorem 1.1]{ib:acw}. It maps by a
monomorphism to \(D\). The quotient map is a torsor
under \(K\), so faithfully flat of finite presentation.
Properness of the quotient follows by surjectivity from \(L\)
for universal closedness, by the monomorphism for separatedness
and by descent for finite type. Since \(D\) is separated, the
monomorphism is proper, hence a closed immersion
\cite[Tag 04XV]{picard:Stacks}. Thus the quotient gives the
schematic image after every base change. Flatness descends
to it and the geometric fibres are reduced by faithful
flatness, hence smooth by translation. Geometric connectedness
passes to the quotient as well. Conversely if the image is
a smooth proper subgroup, the induced surjection is flat.
On each geometric fibre over \(S\) this follows by generic
flatness and translation on the smooth image. Now use the
fibre criterion \cite[Tag 039B]{picard:Stacks} and pull back
along the unit.

\Needspace{8\baselineskip}
\begin{proposition}[Achter, Casalaina-Martin and Wise]
\label{ib:kernel-add}
Suppose further that \(D\) is smooth and that \(L,D\) are
commutative. If
\[
             \operatorname{Hom}(K_{\bar s},\mathbf G_a)=0
                   \quad\text{for every geometric point }\bar s,
\]
then \(K\) is flat. If also the geometric kernels are smooth,
then \(K\) is smooth.
\end{proposition}

\begin{proof}
For abelian schemes these are
\cite[Theorems 6.1 and 3.1]{ib:acw}. The obstruction in
their Proposition~6.7 applies to smooth commutative groups.
We give a proof with local equations in the proper-source
case. The equations use the tangent space to the
\emph{image on the closed fibre}, which can be larger than
the image of the tangent map.

It suffices to prove flatness over Artinian local rings.
Indeed for a local ring \(A\) of \(S\) with maximal ideal
\(\mathfrak m\) and a local ring \(C\) of \(K\) over it,
suppose \(C/\mathfrak m^n C\) flat over \(A/\mathfrak m^n\)
for all \(n\). For any ideal \(J\subset A\), the kernel
of \(J\otimes_A C\to C\) maps to zero in
\[
      (J/(J\cap\mathfrak m^n))\otimes_A C
\]
for every \(n\). By Artin--Rees it therefore lies in every
power of \(\mathfrak m\) times \(J\otimes_A C\) and is zero
by Krull intersection. This gives the ideal criterion.
Compare \cite[Lemma 1.3]{ib:acw}.

Proceed by induction through a small extension \(A'\to A\)
of Artinian local rings. Write \(k\) for the residue field
and \(I\) for the kernel, annihilated by the maximal ideal
of \(A'\). Use primes for objects over \(A'\), no primes for
their restrictions to \(A\), and subscript zero over \(k\).
Suppose \(K\) flat over \(A\). Let \(B\subset D_0\) be the
image of \(f_0\). By the field case of the criterion, \(B\)
is smooth and \(L_0\to B\) faithfully flat.

Choose functions \(b_1,\ldots,b_d\) near the unit of \(D'\)
vanishing on the unit section and restricting to regular
parameters of \(B\) at zero. Lift parameters from \(B\)
to \(D'\) and subtract their values at the section. Shrink
the neighbourhood so that their common zero on \(B\) is
just the reduced origin. On its inverse image in \(L'\)
put
\[
                   W'=V(f'^*b_1,\ldots,f'^*b_d).
\]
Its closed fibre is \(K_0\), with its scheme structure,
and these equations are a regular sequence there in
\(L_0\), by flatness over \(B\). Thus \(W'\) is flat over
\(A'\) by \cite[Tag 0470]{picard:Stacks}. The inclusion
\(K\subset W\) becomes equality over \(k\). Since \(K\)
is flat, reduction preserves the injection of its ideal,
and Nakayama gives \(W=K\).

Consequently \(f'\) on \(W'\) is zero modulo \(I\).
The difference from zero is a section on \(K_0\) of
the constant vector bundle with fibre
\(\Lie D_0\otimes_k I\), since flatness identifies
\(I\OO_{W'}\) with \(\OO_{K_0}\otimes_k I\).
On \(W'\times W'\) the images of both factors are
infinitesimal at zero. Each \(b_i\) takes on their sum
the sum of its values, because the terms of degree at least
two vanish in \(I^2\). Thus addition lands in \(W'\),
and the same calculation with inversion gives a subgroup.
Here \(W'\) is closed even in \(L'\), since its support
\(K_0\) is closed there. The unit belongs to \(W'\) by
construction.
The difference section is a homomorphism of group schemes
\[
                  K_0\longrightarrow
                  (\Lie D_0\otimes_k I)_{\rm add}.
\]
Indeed the group law on infinitesimal points is addition
and the product \(W'\times W'\) is flat too. The image
lies in the common kernel of the \(db_i\), which projects
isomorphically to
\((\Lie D_0/\Lie B)\otimes_k I\).
Our hypothesis kills the homomorphism after passage to
an algebraic closure, hence over \(k\). Therefore
\(W'=K'\), proving flatness. Conversely, for a flat
\(K'\) the same equality follows by Nakayama and the
difference section vanishes. The smoothness assertion
now follows by the fibre criterion for smoothness.
\end{proof}

In characteristic zero the hypothesis holds for any proper
commutative kernel on the geometric fibre. By Cartier's
theorem it is smooth. Any homomorphism to an additive group
is constant on each proper connected component, and the
finite group of components has order invertible in the field.
In positive characteristic this reasoning still works for
a smooth kernel with component group of order prime to the
characteristic.

\Needspace{8\baselineskip}
\begin{example}[A moving component]\label{ib:moving-component}
Take \(A'=k[t]/(t^2)\) for \(k\) algebraically closed of
characteristic two, and a supersingular elliptic curve \(E\)
with \(j:\alpha_2\hookrightarrow E\). Send the generator of
the constant group \((\mathbf Z/2)_{A'}\) to \(j(t)\).
This is a homomorphism whose special kernel is smooth, equal
to the entire constant group. The two components of the kernel over \(A'\)
are \(\Spec A'\) and \(\Spec k\). In the preceding proof
\(B=0\), so there are no \(b_i\) and the difference sends
the generator to the nonzero vector \(dj(1)\otimes t\).
The schematic image in \(\alpha_2\) has equation \(tz=0\),
as one sees by evaluating at \(0\) and \(t\). This exhibits
both failures of flatness. Compare the moving immersion
of Example~\ref{ib:subgroup-moves}, where the two sections
have different reductions.
\end{example}

\subsection{The parameter scheme in the second chart}

There is a useful interpretation of the flat closure \(Y\)
in the proof of Theorem~\ref{ib:trait-map}. Fakhruddin and Srinivas
\cite[\S4, p.~132, items 1 and 2]{ib:fs08} study proper flat
groups over a discrete valuation ring with abelian generic
fibre. Their first observation for positive residue
characteristic is that such a group is an abelian scheme
if it is normal.
They use a map from the N\'eron model and prime-to-\(p\)
torsion. Here the map \(H\to Y\) is finite since it is proper
and quasi-finite on both fibres. It is birational, so \(H\)
is the normalization of \(Y\). Consequently in
Theorem~\ref{ib:trait-map} one can add the condition that
\(Y\) be normal. In one direction \(h\) then identifies
\(H\) with \(Y\). In the other a closed immersion from \(H\)
has image \(Y\) by schematic density. Their second observation
uses a nonflat intersection of an abelian subscheme with
the kernel of an isogeny. It gives the following test of the
last question on scan~22.

\Needspace{8\baselineskip}
\begin{example}[A surjective monomorphism which is not proper]
\label{ib:two-strata}
Let \(R=k[[t]]\) with \(k\) algebraically closed of
characteristic two, \(S=\Spec R\). For the smooth projective
threefold family \(X_2/S\) of Theorem~\ref{ib:picvar-graphs}
the parameter scheme of Theorem~\ref{ib:parameter-pic} is
\[
           M=\Spec k((t))\ \amalg\ \Spec k\longrightarrow S .
\]
In particular the component supported at the closed point
is reduced. For the other chart \(X_1/S\) it is \(M=S\).
\end{example}

\begin{proof}
We use the Picard calculation of GPT-6 Astra
\cite[Moduli Stacks, entries 69 and 84]{ib:agpic},
proved in Theorem~\ref{ib:picvar-graphs}. Here are the data
needed to calculate \(M\). Let \(E_x,E_y\) be two copies of
the constant supersingular elliptic curve \(y^2+y=x^3\)
and use an isomorphism \(j:\alpha_2\to E[F]\) on both
copies, as in Example~\ref{ib:zm-kernel}. Put
\[
 \begin{gathered}
 D_2=(E_x\times E_y)/\Gamma_2,\\
 \Gamma_2:\ \alpha_2\lhook\joinrel\longrightarrow E_x\times E_y,
 \quad c\longmapsto(j(c),j(tc)),
 \end{gathered}
\]
and denote the quotient map by \(q_2\). The involution
\(i=(1,-1)\) descends to \(D_2\). The elliptic scheme \(U\)
is the dual of the quotient of the ordinary elliptic curve
\(Q_R\) of \eqref{ib:shear-curves} by its indicated section
of order two. With \(D_2^i\) the fixed point scheme we have
\[
 \begin{gathered}
 P^\tau_{X_2/S}\simeq U\times D_2^i,\\
 w:U\times E_x\longrightarrow U\times D_2^i,\quad
          (a,x)\longmapsto(a,q_2(x,0)).
 \end{gathered}
\]
On each geometric fibre the image of \(w\) is the
reduced neutral group. Its scheme-theoretic kernel is
\[
       K=\Spec R[c]/(c^2,tc)
\]
via \(c\mapsto(0,j(c))\). In particular \(w\) is the map
of Theorem~\ref{ib:trait-map} after the generic identification.
Its special kernel is \(\alpha_2\).

Let \(T\to S\) be arbitrary. If the canonical abelian
subscheme \(J\) exists over \(T\), then \(w_T\) factors
through it by Lemma~\ref{ib:picvar-factor}. The induced
map to \(J\) is proper with finite fibres, and flat by
the fibre criterion for flatness
\cite[Tag 039C]{picard:Stacks}, applied to the isogenies
on geometric fibres. Both abelian schemes are finitely
presented over \(T\), so this works for arbitrary \(T\).
The map is finite and of finite presentation, hence
finite locally free. Thus
\(\OO_T\oplus(\OO_T/t\OO_T)c\), the algebra of the kernel,
is locally free. Locally at a point above the closed
point of \(S\) the second summand must be free of rank
one. Since it is killed by \(t\), the section \(t\) is
zero locally there. Therefore \(T\) is the disjoint union
of the open where \(t\) is a unit and the open where \(t\)
vanishes locally. This is precisely factorization through
the displayed disjoint union. Conversely, on each of
those opens we can pull back the field solution. Uniqueness
gives the claimed representation. In the first chart the
graph has coordinates \((j(tc),j(c))\), so its intersection
with \(E_x\times0\) is trivial over \(S\) itself and the
construction gives the required subgroup there.
\end{proof}

Compare the different parameter in
Theorem~\ref{igusa:criterion}. For a marked deformation of
the Igusa surface over an Artinian local ring, the lifting
equation is \(Q=0\) on the double cover. In the chart above
it is the flatness of \(\OO_T/t\OO_T\) that detects the
subgroup. For tests supported at the closed point this
says exactly \(t=0\).

\Needspace{8\baselineskip}
\begin{proposition}[Images on every thickening]\label{ib:image-thick}
With the same notation let \(v:E_x\to D_2\) send \(x\) to
\(q_2(x,0)\), and let \(Z\) be its schematic image.
For \(m\geq1\) set \(R_m=R/(t^m)\) and let \(Z_m\) be the
schematic image formed \emph{after} this base change.
Inside \(E_x\times E_y\) and its base changes one has
\[
\begin{aligned}
 q_2^{-1}(Z)&= E_x\times j(\alpha_{2,R}),\\
 (q_2)_{R_m}^{-1}(Z_m)
   &= (E_x)_{R_m}\times
      j\big(\Spec R_m[z]/(z^2,t^{m-1}z)\big).
\end{aligned}
\]
Thus \(Z\) is flat. The natural inclusion
\(Z_m\subset Z_{R_m}\) is strict for every \(m\).
For \(m>1\) the image \(Z_m\) is nonflat.
\end{proposition}

\begin{proof}
This gives the equations for the phenomenon in
\cite[Examples 4.12--4.13 and Remark A.2]{ib:acw}.
Pulling back along the finite faithfully flat \(q_2\)
commutes with forming the schematic image. Indeed on
affines flat pullback preserves kernels, and one computes
functions on the inverse image by an equalizer on a finite
affine cover. This argument also applies over \(R_m\).
The pulled-back morphism is
\[
 E_x\times\alpha_2\longrightarrow E_x\times E_y,\qquad
        (x,c)\longmapsto(x+j(c),j(tc)),
\]
since two lifts differ by an element of \(\Gamma_2\).
Changing the first coordinate in the source removes
\(j(c)\) there. It remains to take the schematic image
of multiplication by \(t\) on \(\alpha_2\), with coordinate
map \(z\mapsto tc\). Over \(R\) this map of algebras is
injective. Over \(R_m\) it has kernel \((t^{m-1}z)\)
in \(R_m[z]/(z^2)\). This ideal has length one even for
\(m=1\). The quotient has length \(2m-1\), and for
\(m>1\) its reduction modulo \(t\) has length two.
It cannot be free in those cases. Flatness can be tested after the faithfully
flat cover by \(q_2\) and after taking the product
with the smooth surjective elliptic factor. This proves
all the assertions.
\end{proof}

Here \(Z_m\) is a subgroup even when nonflat. The extra
equations in the inverse image are additive, so the unit,
inverse and product factor there. These factorizations
descend by faithful flatness. The same calculation works on
any affine test \(\Spec A\to S\). In \(A[z]/(z^2)\)
the ideal to impose on the second factor is
\[
                        (\operatorname{Ann}_A(t))z .
\]
Thus formation of \(Z\) commutes with this base change
exactly when \(t\) acts injectively on \(A\). The kernel
of \(v\) always commutes with base change. For \(w\)
take the product of the image with \(U\), by flat base
change. Over the trait this is exactly the flat closure
\(Y\) of Theorem~\ref{ib:trait-map}, since the image is
flat with the required generic fibre. In particular it
is a proper flat group with abelian generic fibre whose
normalization is \(U\times E_x\).

\paragraph{The obstruction on the first thickening.}
In the proof of Proposition~\ref{ib:kernel-add} applied
to \(v\) over \(R_2\), the special image is
\(E_x^{(2)}\times 0\) in \(E_x^{(2)}\times E_y\).
The tangent map of \(v\) on this fibre is zero.
Projection to \(E_x^{(2)}\) lifts over the base, since
\(F\) on the first factor kills \(\Gamma_2\).
Use the pullback of a parameter there for \(b_1\).
Then \(W'=E_x[F]\), and on this group
\[
                v(j(c))=q_2(0,-j(tc)).
\]
Modulo \(t^2\) the difference section in the normal
direction is therefore the homomorphism
\(c\mapsto -dj(c)\otimes t\), where \(dj\) is applied
to the scalar coordinate \(c\). It is nonzero on
\(\alpha_2\), although it vanishes on every point over
a field. This explains why geometric points alone miss
the obstruction.

The degree test also identifies \(M\) for the other
threefold in Theorem~\ref{ib:shear-three}. In that
construction the homomorphism into the Picard scheme
is an isogeny onto the required group on each geometric
fibre, of degrees two and four. The kernel algebra is
\(R^2\oplus(R/tR)^2\) as a module by
Lemma~\ref{ib:shear-kernel}. After an arbitrary base change
a candidate again forces this algebra to be locally free.
Each of the two cyclic summands must then be locally free.
The same decomposition of the test scheme follows, so the
parameter scheme is again \(\Spec k((t))\amalg\Spec k\).
This is the degree argument of
\cite[Part D, D3]{ib:picard-study} and
\cite[check of D3]{ib:checks51} applied to the full family.
The two constructions have different generic kernels but
the same answer to the Hilbert problem on scans~19--20.

\section{Purity for a torsor and for its group}
\label{ib:two-purities}

If the group is given on the whole base, one can tell
at the prime divisors whether its torsor extends. If
the group itself has to be extended, one can miss the
obstruction even by testing every prime divisor of a
regular surface. Both assertions will involve the
kernel of an isogeny. In the first it is a finite flat
group on the base. In the second one may only have
such a group away from the closed point.

These are the two uses of purity on the last sheet of
\cite[scan~23, folio~22]{ib:montpellier51}, with English
text in \cite[cote~51, scan~23]{ib:archive-en}.
See \cite[B23a--b, E23 and R23]{ib:reading51b} and
\cite[nos.~45184--45187 and 45204]{ib:checks51}.
We take \(S\) regular, integral and noetherian, with
field of functions \(K\). Cohomology in degree one
classifies fppf torsors. For a smooth group the
torsors already have sections \'etale locally.

\subsection{Projectivity and the translations}

In (a) the word is \emph{pr\'eab\'elien}. There is
no definition on the sheet. We treat a proper smooth
family \(P/S\) whose geometric fibres are abelian
varieties with the origin forgotten. These are families
of para-abelian varieties in the sense of Laurent and
Schr\"oer \cite[Definition 4.2]{picard:LaurentSchroer}.
We allow \(P\) initially to be an algebraic space.
We read the parenthesis in (a) provisionally as
Nakai--Shimura.
We leave its bibliographical reference undetermined.
The projectivity argument below uses the specialization
of an ample class, as in Murre's account of Grothendieck's
results \cite[p.~258]{ib:murre}. Over a regular base
one can extend a divisor itself.

\Needspace{8\baselineskip}
\begin{proposition}\label{ib:translation-projective}
The translations of \(P\) form an abelian scheme \(G\),
and \(P\) is a \(G\)-torsor. It is projective over
\(S\), with a single relatively ample line bundle.
It becomes trivial as a torsor over a finite locally
free surjective cover. One can take a finite \'etale
surjective cover if the order of its class is invertible
on \(S\).
\end{proposition}

\begin{proof}
First identify the translations without a polarization.
By Laurent and Schr\"oer \cite[Proposition 4.3,
Corollaries 4.5--4.7 and Theorem 5.3]{picard:LaurentSchroer}
there are sections \'etale locally, and a section
makes the family an abelian scheme in a unique way with
that origin. The local groups of translations agree on
overlaps, since a change of origin is effected by a
translation. Intrinsically, in the automorphism sheaf
these are the automorphisms acting identically on
\(\Pic^\tau_{P/S}\). Indeed translations act trivially
there. On choosing an origin, compose any such
automorphism with a translation so that it fixes the
origin. It is then a group homomorphism, and is the
identity by biduality. This also works over nonreduced
test schemes. The cited theorem gives representability
of \(G\) by a scheme. That the action makes \(P\) a
torsor can be checked after choosing the origin.

For \emph{any} abelian scheme \(A\) over \(S\) we have
\begin{equation}\label{ib:regular-sections}
                 A(S)\ \xrightarrow{\ \sim\ }\ A(K).
\end{equation}
We recall the proof of Bosch, L\"utkebohmert and
Raynaud \cite[\S8.4, Corollary 6, p.~234]{picard:BLR}.
The dual \(A^\vee\) and its bidual identification are
available without a relative polarization, as in
\S\ref{ib:eval}. A generic section is represented by a
line bundle on \(A_K^\vee\), using the zero section
to rigidify. Close up a divisor representing it.
The total space \(A^\vee\) is regular by smoothness
and integral by openness and integrality of the generic
fibre. Thus the closure with the given multiplicities
is Cartier. The resulting section of the relative
Picard sheaf lies in \(A\) everywhere. Indeed \(A\)
is proper and the Picard space separated, so the
inclusion is closed. Factoring through a closed
subspace can be checked at the generic point of a
reduced integral base. Separatedness gives uniqueness.
For a different proof over an excellent base see
Bhatt \cite[Proposition 4.2 and Remarks 4.3--4.5]{ib:bhatt-group},
who kills the map on first cohomology from the
abelian fibre to the exceptional fibre by purity
of the fundamental group.

The same bijection holds for sections of every
\(A\)-torsor. Trivialize it over an \'etale cover
and apply \eqref{ib:regular-sections} component by
component. The components of the cover and of its
double overlap are regular and dominate \(S\), so
uniqueness gives descent. Applying this to the torsor
of equivariant isomorphisms gives full faithfulness
of restriction, in particular
\begin{equation}\label{ib:regular-injection}
          H^1(S,A)\ \lhook\joinrel\longrightarrow\ H^1(K,A_K).
\end{equation}
This is part (c), cf.\ Bouthier, \v{C}esnavi\v{c}ius and
Scavia \cite[(3.2.1.1)]{ib:bcs-constant}.
Every class on the right is killed by a positive
integer. The smooth nonempty torsor has a point over
a finite separable extension. The sum of the conjugate
points gives a rational point on the sum of as many
copies of the torsor as the degree of the extension.
Here addition of torsors is change of group on the
product by the addition map. In particular for
\([P]\) of order \(n\), the fppf exact sequence
\[
  0\longrightarrow G[n]\longrightarrow G
    \xrightarrow{[n]}G\longrightarrow 0
\]
gives a lift to a \(G[n]\)-torsor. It is finite
locally free and surjective and trivializes \(P\).
If \(n\) is a unit it is \'etale.

We give the global ampleness argument. Choose a very
ample line bundle on \(G_K\) and extend it to \(L\)
on \(G\) by closing up a divisor as above. Write
\(\lambda_L:G\to G^\vee\) for the map
\(a\mapsto[t_a^*L\otimes L^{-1}]\). Its generic
fibre is an isogeny. An isogeny in the reverse direction
giving multiplication by some \(m>0\) on composition
extends by Corollary~\ref{ib:hom-extends}. The composite
is still multiplication by \(m\), since the generic
fibre is schematically dense. Thus on every geometric
fibre the kernel of \(\lambda_L\) is finite. Also
\(h^0(L_s)>0\) on every fibre by semicontinuity.
These two properties together imply ampleness
\cite[Theorem 7.1 and Proposition 9.1]{ib:milne-storrs}.
The section condition matters. On an elliptic curve
a line bundle of degree \(-1\) too induces an
isomorphism to the dual. By \cite[III, 4.7.1]{ib:ega31},
\(L\) is relatively ample.

Finally trivialize the pushout of \(P\) by \([n]\).
The natural map into this pushout gives
\[
               u:P\longrightarrow G,\qquad
               u(x+a)=u(x)+na.
\]
It is finite locally free, as is seen on trivializing
\(P\). Thus \(P\) is a scheme and \(u^*L\) is relatively
ample. Compare Theorem~\ref{ib:schematic-change} for
change of group over a general base, and
Example~\ref{ib:cone-torsor} for the importance of
regularity.
\end{proof}

\subsection{Which cover trivializes the torsor?}

In (b) the qualification after \emph{principal
homog\`ene} is \emph{isotrivial}. There are three
different assertions one might use here. The finite
flat assertion holds globally by the proposition.
For finite \'etale covers, the distinction between
local and global in Demazure \cite[4.1.1 and
4.1.3(ii)]{ib:demazure24} is essential.

\Needspace{8\baselineskip}
\begin{corollary}\label{ib:local-trivial}
Every point of \(S\) has an open neighbourhood on
which \(P\) is trivialized by a finite \'etale
surjection.
\end{corollary}

\begin{proof}
Work near the given point \(s\), with a projective
embedding. On the smooth projective fibre of dimension
\(g\) choose \(g\) hyperplanes whose intersection with
it is nonempty, transverse and finite. This choice
can be made over a finite separable extension of
\(\kappa(s)\). Indeed the good tuples form a
nonempty open of the product of dual projective
spaces by Bertini over the algebraic closure
\cite[Tag 0FD6]{picard:Stacks}, applied successively.
Nonemptiness of each cut follows from projectivity
and positive dimension. The open has a point over
the separable closure since that field is infinite.
For \(g=0\) take the whole fibre.

Lift the minimal polynomial of a primitive element
to a monic polynomial near \(s\), and invert the
discriminant. This gives a finite \'etale cover
with precisely the chosen field over \(s\). Lift
the coefficients of the hyperplanes near this fibre.
The intersection in \(P\) over the cover is proper
and \'etale along the entire fibre by the relative
Jacobian criterion. We may shrink on the original
base throughout, since both the cover and the
projective family are proper. Thus the intersection
is proper and \'etale, hence finite \'etale, and
its image contains a neighbourhood of \(s\).
The resulting finite \'etale surjection has a
tautological point of \(P\) over it.
\end{proof}

\Needspace{8\baselineskip}
\begin{example}[A torsor of order two]\label{ib:graph-torsor}
Over a supersingular elliptic curve in characteristic
two, a torsor under a constant elliptic curve can be
split by Frobenius and by no finite \'etale surjection.
\end{example}

\begin{proof}
Use the graph in Example~\ref{ib:two-strata} with
a fixed scalar in place of its parameter. Over an
algebraically closed field \(k\) of characteristic
two let \(E:y^2+y=x^3\) and \(j:\alpha_2\to E[F]\)
be as there. Identify \(E^{(2)}\) with \(E\) by this
equation over \(\mathbf F_2\). Choose \(c\) with
\(c^4\ne c\), for instance a root of \(X^3+X+1\).
Form
\[
  P_c=(E\times E)/\{(j(z),j(cz)):z\in\alpha_2\},
  \qquad
  P_c\longrightarrow E^{(2)},\quad [(x,y)]\longmapsto F(x).
\]
Here \(x,y\) denote points of the two curves. For the
quotient construction see the proof of
Theorem~\ref{ib:picvar-graphs} and
\cite[\S3]{ib:moret22}. Translation on the second
factor makes this an \(E\)-torsor. Indeed base change
by \(F\) gives the trivial torsor with section
\(x\mapsto[(x,0)]\). Its class is the pushout of the
Frobenius torsor by a homomorphism
\(\alpha_2\to E\), so is killed by two.

If there were a section, it would have the form
\(x\mapsto[(x,f(x))]\) after this base change, with
\[
                   f(x+j(z))=f(x)+j(cz).
\]
The equality must hold on \(E\times\alpha_2\).
Subtract \(f(0)\). Rigidity
\cite[Theorem 2.1 and Corollary 3.6]{ib:milne-storrs}
makes \(f\) an endomorphism with tangent scalar \(c\).
But every endomorphism of this curve is defined over
\(\mathbf F_4\). In fact the tangent line to the cubic
at \((a,b)\) has slope \(a^2\) and its third point
has coordinates
\[
          (a^4,b+a^2(a^4+a))=(a^4,b^4).
\]
Thus the fourth-power Frobenius is \([-2]\).
By naturality \(F^2 f=f^{(4)} F^2\), and \([-2]\)
commutes with \(f\). Cancelling the faithfully flat
\(F^2\) gives \(f=f^{(4)}\). On the tangent line
in coordinates over \(\mathbf F_2\) this gives
\(c=c^4\), a contradiction.

Every connected finite \'etale cover of \(E^{(2)}\)
has odd degree. It is an elliptic curve by
Riemann--Hurwitz and becomes an isogeny on choosing
an origin above zero. Compare \cite[Remark 15.3]{ib:milne-storrs}.
If the degree were even, its kernel would contain
a point of order two. Successive division by two
on the source would produce points of unbounded
two-power order, all mapping to zero, since
inversion on \(E\) fixes only the origin on geometric
points. This contradicts finiteness of the kernel.
Now summing a section over the sheets of a splitting
cover of odd degree would annihilate the class by that
degree. The sum descends since permutations of the
sheets preserve it. This proves the assertion.
\end{proof}

Here it is the \emph{torsor} whose triviality is at
issue. Its translation group was constant from the
start. The example uses exactly the graph that made
the scheme structure of the kernel visible in
\S\ref{ib:subgroup-picard}.

\subsection{Testing a fixed group's torsor at the prime divisors}

In (c) ``good reduction'' of a torsor can be tested by
extension as a torsor under the given group. There is
also a seemingly weaker reading. If one has a smooth
proper model with geometric fibres as in (a), the
translation group of the model is identified with the
given abelian scheme by Corollary~\ref{ib:hom-extends},
applied in both directions. The original action identifies
the two generic groups by translations. Indeed over a
splitting field it becomes the usual translation action.

\Needspace{8\baselineskip}
\begin{theorem}[Purity for a fixed abelian scheme]
\label{ib:fixed-purity}
Let \(G\) be an abelian scheme over \(S\).
Restriction from \(S\) to any open \(V\) containing all
points of codimension at most one is an equivalence on
\(G\)-torsors. For a \(G_K\)-torsor there is a largest
open \(U\) of extension. Each irreducible component
of \(S\setminus U\) has codimension one. In particular
one has an injection
\begin{equation}\label{ib:divisors-classes}
 \frac{H^1(K,G_K)}{H^1(S,G)}
 \ \lhook\joinrel\longrightarrow\
 \bigoplus_{D\in S^{(1)}}
 \frac{H^1(K,G_K)}{H^1(\OO_{S,D},G)}.
\end{equation}
\end{theorem}

This is the abelian scheme case in
\cite[(4.2.0.1)]{ib:bcs-constant}.
Moret-Bailly uses the passage to a finite group in
genus one \cite[pp.~489--490, Lemma 2]{ib:mb-purity}.
His proof first extends the elliptic curve over a
strictly local base using a prime-to-characteristic
level structure and the affine moduli scheme, then
extends the torsor. In higher dimension we assume
the group given. For clarity we include the flat
purity argument since \'etale purity alone would
leave out an essential part of the assertion.

\begin{proof}
Full faithfulness holds even over \(K\), by the proof
of \eqref{ib:regular-injection}. A \(G_V\)-torsor has
finite order \(n\), again by that proof over \(V\).
Lift it to a torsor under \(G[n]_V\). If the lift
extends as a \(G[n]\)-torsor, changing the group
back to \(G\) does what is needed. There need be no
preferred lift.

We explain the step for any finite locally free
group \(H/S\). We follow the proof of Moret-Bailly's
lemma given by Marrama
\cite[Theorems 5--6, pp.~432--434]{ib:marrama}
and by \v{C}esnavi\v{c}ius and Scholze
\cite[Theorem 7.1.3]{ib:cs-purity}.
Let \(j:V\to S\) be the inclusion. Write \(B\)
for the coordinate algebra of \(H\) and \(C\)
for that of the torsor on \(V\). It is finite locally
free by descent. Extend \(C\) to the coherent
reflexive module \(M=j_*C\), with the induced algebra
structure. Indeed take any coherent extension locally
and pass to its double dual. A reflexive module on
this regular base is the direct image of its restriction
across a complement of codimension at least two
\cite[Tag 0EBJ]{picard:Stacks}.

Here is the point at which the torsor structure
controls flatness. Over \(V\) one has the isomorphism
of \(C\)-algebras
\[
  C\otimes C\ \longrightarrow\ C\otimes B_V,\qquad
             a\otimes b\longmapsto(a\otimes1)\rho(b),
\]
where \(\rho\) is the coaction and the first factor
gives the algebra structures. Apply
\(\mathcal{H}om_C(-,C)\) to obtain
\[
   \mathcal{H}om_{\OO_V}(B_V,C)
                    \simeq \mathcal{E}nd_{\OO_V}(C).
\]
Adjunction along \(j\) gives on \(S\)
\[
      \mathcal{H}om_{\OO_S}(B,M)
                    \simeq \mathcal{E}nd_{\OO_S}(M).
\]
In fact maps to \(M\) on any open correspond exactly
to maps to \(C\) over its intersection with \(V\).
This use of the dual of the torsor isomorphism avoids
assuming that \(M\otimes M\) is reflexive.

Use now Auslander's freeness theorem
\cite[Theorem 1.3]{ib:aus-purity} in the form stated
in \cite[Theorem 5]{ib:marrama}.
Over a regular local ring a finite reflexive module
whose endomorphism module is a direct sum of copies
of it is free. The hypothesis holds at every point
by trivializing \(B\) as a module. Hence \(M\) is
locally free of the positive rank of \(C\).
All structure maps, the torsor isomorphism and its
inverse now extend between locally free modules,
and their identities hold by density. This gives
the required torsor over \(S\). The identical
extension of maps of algebras gives full faithfulness
for \(H\) as well.

Finally, a generic torsor spreads out over a dense
open. For instance spread out a finite separable
splitting field to a finite \'etale cover there
and spread out the translations giving the
descent datum, shrinking for the cocycle identity.
Take the union of all opens of extension, keeping
the generic identification. On overlaps the comparison
isomorphisms extend uniquely, hence satisfy descent.
A point belongs to this union exactly when the torsor
extends over its local ring. In this direction use
finite presentation to spread out the local torsor
and its action, or its \'etale trivializations and
descent datum. Thus if a component of the complement
had codimension at least two we could remove all
the other components from \(S\) and extend across it
by the equivalence just proved. This contradicts
maximality. There are only finitely many components,
so the displayed map takes values in the direct sum.
Vanishing there gives \(U=S\).
\end{proof}

This interprets ``codimension one at every point''
in (d) as purity of the closed subset. Its closed
points need not have height one in \(S\). In the
display we read the first pair \(K/G\) by comparison
with \((K,G)\) in (c). The right end of the local
denominator is incomplete. Formula~\eqref{ib:divisors-classes}
uses local rings. The index on \(K\) in the circled
term has been read both as \(D\) and as \(v\).
Passing to a completed field \(K_v\)
requires a further argument.

\subsection{The circled quotient and completion}

Let \(R\) be a discrete valuation ring, now with fraction
field \(K\), residue field \(k\) and completion
\(\widehat R\) with fraction field \(\widehat K\).
Let \(G/R\) be an abelian scheme. The arrow from the
circled term on scan~23 points to a note on invariance
under completion. Two comparisons suffice to explain
how far this can be used.

\Needspace{8\baselineskip}
\begin{proposition}\label{ib:completed-classes}
The natural map
\begin{equation}\label{ib:local-comparison}
  \frac{H^1(K,G)}{H^1(R,G)}
   \longrightarrow
  \frac{H^1(\widehat K,G)}{H^1(\widehat R,G)}
\end{equation}
is injective. For \(R\) henselian it is an isomorphism.
For arbitrary \(R\) it induces an isomorphism on
\(n\)-torsion for every \(n>0\) invertible in \(R\).
In fact this last group on either side is canonically
\[
           \operatorname{Hom}_{k\text{-groups}}(\mu_n,G_k[n]).
\]
\end{proposition}

\begin{proof}
\emph{The henselian comparison.}
Milne \cite[I, Remark 3.10(a), pp.~47--48]{ib:milne-duality}
uses approximation of cocycles when \(R\) is excellent
henselian and \(k\) finite. In that case the two integral
groups vanish by Corollary~\ref{ib:lang-finite} on the
special fibre and henselian lifting for smooth torsors.
The smooth group result of Gabber, Gille and Moret-Bailly
\cite[Proposition 2.5.3(2)]{ib:ggm} gives
\[
                  H^1(K,G)\simeq H^1(\widehat K,G)
\]
for henselian \(R\) with neither further hypothesis.
Their use of smoothness is worth recalling. A finite
separable extension splitting a given torsor over
\(\widehat K\) descends to a finite separable \(L/K\)
by Krasner's lemma. Put \(W=\operatorname{Res}_{L/K}G_L\).
The quotient \(W/G_K\) by the diagonal copy becomes a
product of \([L:K]-1\) copies of the group after
separable extension. It is smooth, so its \(K\)-points
are dense in its \(\widehat K\)-points
\cite[2.5.1--2.5.2]{ib:ggm}. By the exact sequence
of the quotient and Shapiro's lemma the given class
comes from one of the latter points. Its class is
constant on an open neighbourhood, since the smooth
projection from \(W\) maps a neighbourhood of zero
onto a neighbourhood of zero over \(\widehat K\).
Thus the class already comes from a \(K\)-point.
The same approximation applied to a smooth torsor
with a point after completion gives injectivity.

On the integral side both groups identify by reduction
with \(H^1(k,G_k)\), by Demazure
\cite[8.1(iii), 8.1.2--8.1.7]{ib:demazure24}.
The affine neighbourhood hypothesis there holds by
projectivity over the affine local base. In detail the
torsor of isomorphisms is smooth, so a special
isomorphism lifts. For existence, lift a finite
separable splitting field to a finite \'etale cover
of \(R\). The scheme of \v{C}ech one-cocycles is
smooth. After splitting the cover into \(r\) sheets,
the translations from the first sheet to the others
give the scheme \(G^{r-1}\), since every remaining
transition is their difference. Lift the special
cocycle by henselianity and descend. This proves the
henselian assertion.

\emph{An arbitrary discrete valuation ring.}
Write \(R^h\) for the henselization, \(K^h\) for
its fraction field. Its completion is \(\widehat R\).
Thus we can replace both hats on the right of
\eqref{ib:local-comparison} by superscripts \(h\).
Here is the gluing argument, including the obstruction
to surjectivity. In the rest of this paragraph take
\'etale cohomology. For an affine \'etale neighbourhood
\(V\) of the closed point with \(V_k=\operatorname{Spec}k\),
use the square formed by \(V\) and the generic open of
\(\operatorname{Spec}R\). The Mayer--Vietoris sequence gives
\[
\begin{aligned}
 H^1(R,G)&\longrightarrow H^1(K,G)\oplus H^1(V,G)
       \longrightarrow H^1(V_K,G)\\
       &\longrightarrow H^2(R,G)
       \longrightarrow H^2(K,G)\oplus H^2(V,G).
\end{aligned}
\]
Indeed the sequence of free abelian sheaves on the sheaves
represented by \(V_K\), the two covering objects and the base, with
opposite signs at the first arrow, is short exact.
On a geometric stalk over the generic point the
generic open contributes a singleton. Over the closed
point \(V\) contributes a singleton. Apply derived Hom
into \(G\). This is the stalk argument of
\cite[Tag 08GS]{picard:Stacks} with abelian sheaves.

These neighbourhoods are cofinal in those defining
\(R^h\), since we may remove the other points over
the closed fibre. Pass to the filtered colimit.
In degree one this gives the groups over \(R^h\)
and \(K^h\) by finite presentation of the torsors,
trivializations and isomorphisms. By exactness the
kernel in \(H^1(K,G)\) of passage to the right-hand
quotient is \(H^1(R,G)\), as desired. Moreover the
cokernel of \eqref{ib:local-comparison} is the subgroup
of \(H^2_{\mathrm{\acute et}}(R,G)\) of classes zero
both over \(K\) and over some such \(V\).

\emph{The part of invertible order.}
Put \(N=G[n]\), a finite \'etale group. 
Take a strict henselization \(R^{\rm sh}\) with residue
field \(k^{\rm sep}\) and write \(L\) for its fraction
field. Restriction embeds the henselian quotient in
\(H^1(L,G)\). Indeed an integral torsor splits over
\(R^{\rm sh}\) by smoothness. Conversely, if it is the
generic torsor that splits over \(L\), it splits already
over a finite unramified Galois extension of \(K^h\).
Its translation cocycle extends over the corresponding
finite \'etale cover of \(R^h\) by properness of \(G\).
The cocycle identity persists by separatedness.
Descent gives an integral torsor.

Now \(G(L)=G(R^{\rm sh})\) is \(n\)-divisible since
\([n]\) is finite \'etale surjective. Thus Kummer gives
\[
  H^1(L,G)[n]=H^1(L,N)
     \simeq\operatorname{Hom}_{k^{\rm sep}\text{-groups}}
              (\mu_n,N_{k^{\rm sep}}).
\]
For the last isomorphism work from right to left.
Send a homomorphism to the pushout of the \(n\)-th
root torsor of a uniformizer, lifting the homomorphism
uniquely over \(R^{\rm sh}\). Indeed \(N\) there is
a product of copies of \(\mu_n\), and valuation
identifies \(L^*/L^{*n}\) with \(\ZZ/n\) since
every unit has an \(n\)-th root. The construction is
independent of the uniformizer and equivariant for
\(\operatorname{Gal}(k^{\rm sep}/k)\).
It gives an injection of either \(n\)-torsion group
in the proposition into the indicated group over \(k\).
This order of the argument avoids assuming that an
\(n\)-torsion class modulo integral classes starts
with a representative of order dividing \(n\).

To lift \(\phi:\mu_n\to N_k\) already over \(K\),
consider the finite \'etale \(R\)-scheme of
homomorphisms from \(\mu_n\) to \(N\). This is finite
\'etale because it is so after splitting both groups.
It has a \(k\)-point \(b\) specified by \(\phi\).
Use the connected component through \(b\), say
\(\operatorname{Spec}B\), with tautological homomorphism
\(\Phi\). This is a finite \'etale surjective cover
of \(\operatorname{Spec}R\). Choose \(z\in B\) of
valuation one at \(b\) and a unit at every other
closed point, by the Chinese remainder theorem.
Over the fraction field of \(B\) take the pushout
of the \(n\)-th root torsor of \(z\) by \(\Phi\).
Sum over the sheets to get its corestriction to
\(H^1(K,N)\), and push to \(G\).

After pullback to \(R^{\rm sh}\) the cover splits
into copies of the base. Exactly one sheet lies over
\(b\), because \(b\) is rational. On the generic
point of every other sheet the root torsor splits.
The one surviving term gives precisely \(\phi\).
This proves surjectivity on \(n\)-torsion and supplies
a representative killed by \(n\).
\end{proof}

In particular one can put the completed quotients on
the right of \eqref{ib:divisors-classes} without
losing injectivity. This conclusion needs no
restriction on the orders. In residue characteristic
\(p>0\) the proof leaves the surjectivity of
\eqref{ib:local-comparison} on the \(p\)-primary
part for general nonhenselian \(R\) undecided. In particular
one cannot use the splitting into \'etale sheets
for \(G[p]\).

\paragraph{A nonhenselian case in all orders.}
For the local ring of a number field at a finite place
one has an isomorphism in \eqref{ib:local-comparison}.
Indeed the map on the numerators is surjective by
Creutz \cite[Theorems 1.3 and 5.7]{ib:creutz}.
This use of the theorem permits the order of the
global representative to increase.

Here is the point of passing through higher orders
in his proof. Fix a prime \(\ell\), a place \(v\)
and a local class killed by \(\ell^a\). By finite
duality in the form of \cite[Proposition 5.4]{ib:creutz},
at level \(b\ge a\) the obstruction to a lift of
order dividing \(\ell^b\) is the pairing with the
\(\ell^b\)-Selmer classes of the dual variety
locally zero away from \(v\). Such a class gives
at \(v\) a point of the dual modulo \(\ell^b\).
For \(b\) sufficiently large all these points
vanish modulo \(\ell^a\), so pair trivially with
the given class.

Indeed, as in \cite[Lemma 5.8]{ib:creutz}, take
the maps of Selmer groups induced on the torsion
by multiplication by \(\ell^{b-a}\). If there
were nonzero images at level \(a\) for arbitrarily
large \(b\), finiteness would give compatible
classes at all levels, locally zero off \(v\),
with nonzero component at level \(a\). To see this,
pass to a constant nonzero image at level \(a\),
then successively to constant images at each
higher level. These would give a nonzero class
in Galois cohomology with coefficients in the
Tate module, supported at \(v\). This contradicts
the strong Hasse principle
\cite[I, Proposition 6.22 and proof, p.~90]{ib:milne-duality}.
The transition maps on the local point quotients
are reduction by Kummer, proving the assertion.
Here a single fixed support suffices. For the
distinction between surjectivity in the limit
and at a prescribed level see also
\cite[Theorem 1.4 and \S5.3]{ib:creutz}.

\subsection{Extending the group itself}

The last question on scan~23 asks for the analogous
purity theorem for good reduction of abelian schemes.
Here an abelian variety over \(K\) has a largest
open of good reduction, by spreading out and
Corollary~\ref{ib:hom-extends}. This corollary
extends the comparison isomorphisms together with
their inverses. It is the codimension assertion that
changes.

For elliptic curves it still holds. We recall the
argument of Moret-Bailly \cite[p.~489]{ib:mb-purity}.
One can work at a generic point of a component of
the bad locus of codimension at least two. This gives
a regular local ring \(R\) of dimension at least
two and an elliptic curve over the punctured spectrum
\(U\). Work first over the strict henselization.
Choose an integer \(n\ge3\) invertible in \(R\).
The scheme of full level \(n\) structures extends
as a finite \'etale cover by purity
\cite[X, 3.4]{ib:sga2}, so has a section. The fine
moduli scheme of elliptic curves with this level
structure is affine. Hence the classifying map
extends, since functions extend across the missing
point. This gives a model with its origin. To descend,
one may spread out to a pointed \'etale neighbourhood.
The isomorphism on the punctured spectrum spreads out
with it by finite presentation and quasi-compactness.
On the double overlap it extends componentwise by
Corollary~\ref{ib:hom-extends}, and similarly the
cocycle identity persists. Descent is effective, for
the triple of the zero section supplies an invariant
relatively very ample divisor. Thus the original
component cannot occur. Together with
Theorem~\ref{ib:fixed-purity} this also treats
torsors in genus one.

In higher dimension it is useful to isolate just
what has to go wrong with an isogeny. We give the
argument used by Vasiu and Zink
\cite[Lemmas 20 and 27]{ib:vz-purity}. In the
following \(R\) is regular local of dimension at
least two, \(S=\Spec R\) and \(U\) is its punctured
spectrum.

\Needspace{8\baselineskip}
\begin{lemma}\label{ib:bad-inclusion}
Suppose \(A/S\) is an abelian scheme and
\(i:D\to A\) a homomorphism from a finite locally
free commutative group killed by \(n>0\). Suppose
\(i_U\) is a closed immersion. The generic fibre
of \(A_U/i_U(D_U)\) has good reduction over
\(S\) if and only if \(i\) is a closed immersion.
\end{lemma}

\begin{proof}
When the map is a closed immersion we can form
the quotient. For this construction over \(S\) or
\(U\) use the projectivity of \(A\) and the free action by a finite
locally free group of translations
\cite[Tag 07S7]{picard:Stacks}. The relation is closed,
so the quotient is separated. Universal closedness and
geometric connectedness follow by surjectivity,
flatness and finite presentation by descent.
The geometric fibres are reduced by faithful flatness
of the quotient map, hence smooth by translation over
an algebraically closed field. Thus the quotient is
an abelian scheme.

Conversely, let \(B/S\) be a model of the generic
quotient. The quotient map and the map in the reverse
direction induced by \([n]\) extend by
Corollary~\ref{ib:hom-extends} to \(f:A\to B\) and
\(g:B\to A\), with \(gf=[n]_A\) and \(fg=[n]_B\).
Thus \(f\) has finite kernel and is surjective on
every geometric fibre. It is finite by properness
and flat by the fibre criterion
\cite[Tag 039B]{picard:Stacks}, since the geometric
fibre maps are isogenies. Its kernel \(C\) is finite
locally free. Over \(U\), \(B\) agrees with the given
quotient, so \(i_U\) identifies \(D_U\) with \(C_U\).
Both this isomorphism and its inverse extend uniquely
on the finite free coordinate algebras. Indeed their
matrix entries extend by depth at least two and their
identities persist by density. The resulting immersion
\(D\simeq C\hookrightarrow A\) agrees with \(i\) by
flatness of \(D\) and separatedness of \(A\).
\end{proof}

\Needspace{8\baselineskip}
\begin{example}[A punctured regular surface]\label{ib:punctured-pencil}
Over \(R=k[[u,v]]\) with \(k\) algebraically closed
of characteristic two there is an abelian surface
with good reduction everywhere off the closed point
and no good reduction at that point.
\end{example}

\begin{proof}
Use Gabber and Vasiu's variation on Moret-Bailly's
example \cite[p.~491, note 1]{ib:gv-purity}, here
on the abelian schemes themselves.
For \(E\) and \(j\) as in Example~\ref{ib:graph-torsor}
take
\[
  D=\alpha_{2,R},\qquad A=E_R^2,\qquad
           i(z)=(j(uz),j(vz)).
\]
Where \(u\) is invertible the image is the graph with
slope \(v/u\). Where \(v\) is invertible it is the
other chart, with slope \(u/v\). These are the two
charts used in Theorem~\ref{ib:picvar-graphs},
after substitution for the parameter in the equations
of the pencil \cite[\S3]{ib:moret22}.
At the closed point \(i\) is zero. Apply
Lemma~\ref{ib:bad-inclusion}.
\end{proof}

One can also see the obstruction on the coordinate
algebra of \(D\). In \(E[F]^2\simeq\alpha_2^2\)
the schematic closure of the generic subgroup has
algebra
\[
           R[uz,vz]=R\oplus (u,v)z\subset R[z]/(z^2).
\]
Indeed this subalgebra is torsion-free with the
required generic fibre. Put \(\mathfrak m=(u,v)\). The
special fibre algebra is \(k\oplus(\mathfrak m/\mathfrak m^2)z\),
of dimension three over \(k\). Its square-zero summand
maps to zero in \(k[z]/(z^2)\). The image of the special fibre map
\(i_k\) has length one and the required flat
closure would have rank two.

\paragraph{The same obstruction in mixed characteristic.}
The Raynaud--Gabber example as treated by Vasiu
and Zink \cite[pp.~572 and 594--595, Theorem 28(ii)]{ib:vz-purity}
has base
\[
               R=W(k)[[u,v]]/(p-(uv)^{p-1}),
\]
where \(k\) is perfect of characteristic \(p>0\).
The defining equation has linear term \(p\), so
this is a regular local surface with parameters \(u,v\).
We explain the argument, keeping track of the
direction of Cartier duality as in
\cite[\S C.5, final remark on the subgroup]{ib:motivic-purity}
and Tome~II.B, Chapter~29 \cite{ib:surface-IIb}.

In the notation of \cite[Lemma 27, p.~594]{ib:vz-purity}
one starts with \(H\to D\) surjective as fppf sheaves
on \(U\) alone. For finite flat commutative groups,
the dual inclusion over \(U\) is
\[
                    D_U^\vee\hookrightarrow H_U^\vee.
\]
Thus in the opening of the proof one interchanges
\(H\) and \(D\) in the dual construction. Embed
\(H^\vee\) into an abelian scheme \(A\) and divide
\(A_U\) by \(D_U^\vee\). If the dual map were a
closed immersion on \(S\), Cartier duality would
make the original map an epimorphism there. Hence the
composite \(D^\vee\to A\) is not a closed immersion.
Lemma~\ref{ib:bad-inclusion} applies and gives exactly
the obstruction needed in Theorem~28.

For clarity, the embedding here is Raynaud's theorem
in Berthelot, Breen and Messing
\cite[Theorem 3.1.1, pp.~110--112]{ib:bbm}.
See also Cotner \cite{ib:cotner-embedding} and
\cite[proof of Proposition 3.1]{ib:bhatt-group}.
Here is how the argument uses the Picard functor.
For any finite flat commutative \(F\) over this
local base, make \(F^\vee\) act on projective space,
freely outside a locus of fibre codimension at least
two. One may take sufficiently many copies of a
faithful linear representation containing a trivial
summand. Indeed on tuples spanning the representation
a projective stabilizer acts as a scalar, necessarily
one by the trivial summand. This works over schemes
by using an invertible maximal minor. The deficient
rank locus has codimension \(m-r+1\) for \(m\)
vectors in dimension \(r\), so \(m\ge r+1\)
suffices.

Take the finite quotient and a very ample power of
the norm bundle as in \cite[Theorem 4.1 and \S5]{ib:gabriel-v}.
On the free open the quotient is smooth by faithfully
flat descent from projective space. For infinite
residue field cut the quotient by general hyperplanes
on the closed fibre to get a smooth curve avoiding
the bad locus. Lift the hyperplanes. Properness and
the Jacobian criterion give a smooth projective
curve \(X/S\) contained in the free quotient.
Its inverse image \(Y\) is an \(F^\vee\)-torsor
and a relative complete intersection in projective
space. On fibres the defining forms have positive
degrees and cut in the expected dimension by
finiteness. The Koszul argument of
Lemma~\ref{ib:ci-trivial} gives
\(\OO_S\simeq (Y\to S)_*\OO_Y\) universally.
For this equality alone, dimension one suffices,
since the resolution in \(\mathbf P^N\) has length
\(N-1\). This gives geometric connectedness of \(Y\)
and hence of \(X\).

Now Lemma~\ref{ib:trivial-character} embeds
\(F=(F^\vee)^\vee\) in \(\Pic_{X/S}\).
Its image lies in the Jacobian since the degree
group is torsion-free. This is a closed immersion
by properness. For finite residue field make the
hyperplane choice after finite separable extension
and lift the field to a finite \'etale local algebra
as in Corollary~\ref{ib:local-trivial}. Take the
Weil restriction of the resulting Jacobian. After
splitting the cover this gives a product of abelian
schemes, with the product polarization, and the map
is an embedding on every factor. This proves the
required assertion with \(F=H^\vee\).

Here are the actual modules of
\cite[Theorem 28(ii), p.~595]{ib:vz-purity}.
Use \(\bar S=k[[u,v]]\) with Frobenius \(\sigma\).
For \(H,D\) take the free modules \(\bar S^2,\bar S\)
with maps to their Frobenius pullbacks given by
\[
  \Gamma=\begin{pmatrix}u^{p-1}&0\\0&v^{p-1}\end{pmatrix},
  \qquad \tau=(uv)^{p-1}.
\]
Both cokernels are killed by \(\tau\) and the maps
vanish at the origin. These are nilpotent Breuil
modules killed by \(p\) for the frame with equation
\(p-(uv)^{p-1}\). The row \((v,u)\) is a morphism
since
\[
                   (v^p,u^p)\Gamma=(uv)^{p-1}(v,u).
\]
Use the covariant equivalence and fibre formula
\cite[p.~578, (5) and the paragraphs following it]{ib:vz-purity}
for connected finite flat groups. This restriction
to connected groups includes \(p=2\). At a point
over \(p\) the row on the Dieudonn\'e modules over
the perfected residue field is obtained by the
Frobenius base change of (5). It is surjective at
each of the two height-one points and zero at
the closed point. Over a perfect field the Dieudonn\'e
equivalence is exact. Thus at the height-one points
the dual group map is a closed immersion on the
fibre, hence over the local ring by Nakayama on
coordinate algebras. This gives it also at the
generic point. On the connected open where \(p\)
is invertible, a map of finite \'etale groups
injective at the generic point is injective
everywhere, by \'etale local constancy. This
accounts for all of \(U\), whereas at the closed
point the dual map kills the nontrivial source.

There is a concrete comparison at \(p=2\), due to
GPT-6 Astra \cite[\S C.5]{ib:motivic-purity}.
In the example with two elliptic curves in
\cite[Chapter 29, \emph{An order-two subgroup with
nonflat closure}]{ib:surface-IIb}, the constant group
of order two with coordinate \(t^2+t=0\) maps to
the product of the two curves by the pair of local
parameters \((vt,ut)\). The algebra of the closure
is \(R\oplus(u,v)t\), now with \(t^2=-t\). The same
length three as in Example~\ref{ib:punctured-pencil}
appears, although the group being mapped into the
surface is now \'etale even at the closed point.
In both examples the group extends and the
inclusion degenerates.

\paragraph{A sufficient hypothesis for good reduction.}
For a regular local ring \((R,\mathfrak m)\) of mixed
characteristic \((0,p)\), of dimension \(d\ge2\),
Vasiu and Zink \cite[Theorem 3 and Corollary 4]{ib:vz-purity}
give extension from the punctured spectrum when
\(p\notin\mathfrak m^p\). More generally, suppose
that with \(C(k)\) a Cohen ring of the residue field
one has
\[
 \widehat R=C(k)[[x_1,\ldots,x_d]]/(h),\qquad
 \bar h\notin (x_1^p,\ldots,x_d^p)
                     +(x_1,\ldots,x_d)^{2p-2}.
\]
Gabber and Vasiu \cite[Theorem 1.1 and \S\S6--7]{ib:gv-purity}
prove that a \(p\)-divisible group over the fraction
field extending at every height-one point extends
over \(R\). In particular a \(p\)-divisible group
on the punctured spectrum extends. The uniqueness
on overlaps here concerns \emph{all} the finite
levels. For a group given on the punctured spectrum
one can use part~(b) of their theorem directly.
For abelian schemes this gives extension by
\cite[Proposition 23]{ib:vz-purity}.

The latter implication uses the \(p\)-divisible group
along the exceptional fibre, where a prime-to-\(p\)
Tate module alone need not detect variation. In the
proof of Vasiu \cite[Proposition 4.1 and Remark 4.2]{ib:vasiu04}
one works after reduction to a principally polarized
family with level, over a complete strictly local base.
One takes the normalized closure of the graph in
a toroidal compactification. Prime-to-\(p\) level
structures of arbitrarily high order and the
N\'eron--Ogg--Shafarevich criterion exclude the
boundary in codimension one. Its inverse image,
if nonempty, would contain a divisor. On the connected
reduced exceptional fibre the polarized \(p\)-divisible
group is now constant, by comparison with the pullback
of the given extension. Serre--Tate theory makes
the classifying map constant on the formal
neighbourhoods \emph{in that fibre}. It follows
that the image of the fibre is a point. Then the
map takes values in an affine neighbourhood of
that point by properness over the local base.
Functions on the modification come from the normal
base, giving the desired factorization.

In dimension two this applies directly to the
question on the sheet. A generic abelian variety
with good reduction in codimension one already
has a model on the punctured spectrum by the
largest-open argument. For a higher-dimensional
base the local extension test has to be available
at the generic points of all remaining components
of the bad locus. In the Raynaud--Gabber surface
the monomial \((uv)^{p-1}\) has order \(2p-2\).
It is precisely the last summand in the excluded
ideal that catches this example.

\chapter{Algebraization, Picard variation and Brauer}
\label{ib:variation}

Suppose that a line bundle on a special fibre has \(n\)-th power
extending over the base. Can the line bundle itself be extended?
If \(n\) is invertible, a choice of isomorphism on the special
fibre determines how to lift the root through each infinitesimal
neighbourhood. On passing to classes, even uniqueness at the first
neighbourhood requires some care. On passing to families, one must
also ask whether a class on a fibre comes from a relative class on a
neighbourhood. These questions meet in the study of the components
of the Picard scheme.

\section{Roots of an invertible sheaf}
\label{ib:variation-roots}

At the end of one list of questions Grothendieck asks separately for
bijectivity and for an isomorphism on restricting \(\Pic^\tau\) to a
hyperplane section
\cite[scan 309, folio 308, (h)]{ib:montpellier57}.
See \S\ref{ib:three-comparisons} for the distinction. Under the
smoothness and ampleness assumptions of Theorem~\ref{ib:kweon}
the kernel is finite with connected Cartier dual. In dimension at
least three we also have surjectivity on geometric points of the
identity components. This still leaves the other components to
consider. The superscript in the second target on the sheet is
uncertain. We use only the first displayed question here.

The next sheet asks whether multiplication by \(n\) on the relative
Picard scheme is universally open. Beside it Grothendieck singles
out integers prime to the residue characteristics
\cite[scan 310, folio 309, (4)]{ib:montpellier57}.
This qualification leads to the stronger conclusion of
\'etaleness in \cite[Theorem 2.5, p.~233]{picard:FGA}.
The subsequent question on flatness of the neutral component and
the reference to the modular family of Igusa's surface
\cite[scan 311, folio 310]{ib:montpellier57}
lead in a different direction. The infinitesimal groups in
Chapter~\ref{igusa:chapter} occur precisely at a residue
characteristic one cannot invert. For the readings of these sheets
see \cite[S25--S27 and S33--S35]{ib:57-pinch},
\cite[\S4.9]{ib:claude57}, \cite[Part E, discussion of scans
309--311]{ib:picard-study} and \cite[items 251--252]{ib:second-picard}.

\subsection{The last infinitesimal neighbourhood}

Grothendieck's existence argument
\cite[Lemma 2.6, p.~233]{picard:FGA} can be seen in a single
step. Let \(A\) be a local Artinian ring with maximal ideal
\(\mathfrak m\), residue field \(k\) and
\(\mathfrak m^{\nu+1}=0\), where \(\nu\geq1\). Put
\(V=\mathfrak m^\nu\). If \(X'\) is flat over \(A\) and
\(X=X'\times_A A/V\), the ideal of \(X\) is
\(\mathcal O_{X_k}\otimes_k V\). Indeed, tensoring the inclusion
\(V\hookrightarrow A\) with the structure sheaf preserves injectivity,
and \(\mathfrak m V=0\). The exact sequence of units identifies
the obstruction to lifting a line \(B\) on \(X\) with a class in
\(H^2(X_k,\mathcal O_{X_k})\otimes_k V\). If \(B^{\otimes n}\)
extends, \(n\) kills this class. For \(n\) invertible in \(k\)
it vanishes. The difference between the \(n\)-th power of any
lift and the prescribed extension comes from
\(H^1(X_k,\mathcal O_{X_k})\otimes_k V\). Divide a preimage by \(n\)
and subtract its image from the lift.

Here the choice of a preimage matters. The following more precise
form of the calculation is due to the study of first order
thickenings in \cite[More on Morphisms, entries 2--3]{ib:agpic}.
Compare \cite[Chapter 3, \emph{Roots, projective bundles and
identity components}]{ib:iafactor}.

\begin{proposition}[The ambiguity of a root class]\label{ib:root-defect}
Let \(Y\subset Y'\) be a square-zero thickening with ideal \(I\),
let \(n\geq1\) be invertible on \(Y\), and let \(r\) denote
restriction. Put
\[
 D=\operatorname{im}\bigl(\Gamma(Y,\mathcal O_Y^\times)
        \xrightarrow{\partial}H^1(Y,I)\bigr).
\]
There is a canonical exact sequence
\[
 0\longrightarrow D/nD\longrightarrow\Pic(Y')
 \xrightarrow{u\mapsto(nu,r(u))}
 \{(a,b)\in\Pic(Y')\times\Pic(Y)\mid r(a)=nb\}
 \longrightarrow0 .
\]
In particular, restriction on \(n\)-torsion is onto with kernel
\(D/nD\).
\end{proposition}

\begin{proof}
On the common topological space the map \(x\mapsto1+x\) identifies
\(I\) with the kernel of restriction on units. Units lift locally,
so the long exact sequence \cite[Tag 0C6R]{picard:Stacks} gives
\[
 0\longrightarrow H^1(Y,I)/D \xrightarrow{j} \Pic(Y')
   \xrightarrow{r}\Pic(Y)\xrightarrow{\delta} H^2(Y,I).
\]
Multiplication by \(n\) is invertible on \(I\), hence on both
cohomology groups before taking the quotient. Since
\(n\delta(b)=\delta(r(a))=0\), choose \(v\) with \(r(v)=b\).
Write \(a-nv=j(\bar h)\), \(h\in H^1(Y,I)\). Then
\(v+j(\overline{h/n})\) maps to \((a,b)\).
The kernel consists of the \(j(\bar c)\) with \(nc\in D\). Its
map to \(D/nD\) sends \(j(\bar c)\) to the class of \(nc\).
Its inverse sends \(d\) modulo \(nD\) to \(j(\overline{d/n})\).
Taking \(a=0\) gives the assertion on torsion.
\end{proof}

Thus in the first order argument for
\cite[Lemma 37.4.2, Tag 0C6S]{picard:Stacks} the vanishing needed
for injectivity is that of \((H^1(Y,I)/D)[n]\). The stated
bijection holds precisely when \(D=nD\) in this case. It holds,
for instance, when all global units lift. The same issue arises in
the general argument there with \(1+I\) in place of \(I\).
Invertibility of the power map on the kernel sheaf gives divisibility
of its cohomology. The image of the boundary on units can be much
smaller.

\begin{example}[A unit whose boundary generates a lattice]\label{ib:root-unit}
Let \(E\) be an elliptic curve over an algebraically closed field
\(k\) of characteristic zero and \(Y=E\times_k\mathbf G_m\).
Represent \(0\ne\alpha\in H^1(E,\mathcal O_E)\) by a cocycle
\(a_{ij}\) on an affine cover. On each product chart take the
trivial thickening over \(k[\epsilon]/(\epsilon^2)\). Glue by the
identity on the elliptic factor and on \(\epsilon\), with
\[
                    t_j=t_i(1+\epsilon a_{ij}).
\]
The cocycle identity follows by adding the \(a_{ij}\).
The ideal is \(\epsilon\mathcal O_Y\). Since \(E\) is proper and
geometrically connected and smooth, the global functions on \(Y\)
are \(k[t,t^{-1}]\). Its units are \(c t^m\) with \(c\in k^\times\)
and \(m\in\mathbf Z\). Constants lift. With the boundary given by
the ratio of the \(j\)-th lift to the \(i\)-th, the boundary of \(t\)
is the pullback of \(\alpha\), still nonzero by restriction to \(t=1\).
Consequently \(D=\mathbf Z\alpha\) after identifying \(\alpha\)
with its pullback. For \(n>1\) the class of \(\alpha/n\) gives a
nontrivial line of order \(n\) trivial on \(Y\)
\cite[More on Morphisms, entry 2]{ib:agpic}.
\end{example}

\subsection{Keeping the isomorphism}

\begin{lemma}[Lifting a specified root]\label{ib:root-pair}
Let \(Y\subset Y'\) be a nilpotent thickening and let \(n\geq1\)
be invertible on \(Y\). Fix a line \(A\) on \(Y'\), a line \(B\)
on \(Y\), and an isomorphism \(\beta\colon B^{\otimes n}\to A|_Y\).
There is a line \(C\) on \(Y'\) with isomorphisms
\(C|_Y\simeq B\) and \(C^{\otimes n}\simeq A\) inducing \(\beta\).
Between any two such lifts there is a unique isomorphism respecting
both identifications.
\end{lemma}

\begin{proof}
As in \cite[More on Morphisms, entry 3]{ib:agpic}, first take a
square-zero ideal \(I\). Locally choose a basis for \(B\) and lift
its \(n\)-th power under \(\beta\) to a basis of \(A\). Taking a
free line with these two prescribed identifications solves the local
problem. Given two solutions, locally lift the comparison of their
reductions. Its \(n\)-th power differs from the required comparison
by \(1+h\) for \(h\in I\). Multiplying the lift by
\(1-h/n\) removes this discrepancy, and the correction is unique
since \((1+x)^n=1+nx\) for \(x\in I\). The local comparisons
therefore agree on overlaps. Their composites on triple overlaps
are the required comparisons by the same uniqueness. Glue the
solutions and both identifications. Iteration along the powers of
a nilpotent ideal proves the lemma.
\end{proof}

In Example~\ref{ib:root-unit} changing the isomorphism on \(Y\)
by the unit \(t\) changes the lifted class by a generator of
the ambiguity group, up to sign. Indeed the comparisons between
the two local free lines must take \(n\)-th roots of the ratios
\(t_j/t_i\), giving \(1+\epsilon a_{ij}/n\) in one direction.
This explains how the two assertions about uniqueness coexist.

\subsection{Two applications to torsion}

The two applications of \cite[Tag 0C6S]{picard:Stacks} to purely
inseparable extensions and to regular models of curves retain their
conclusions. They illustrate two different reasons. In the first,
one can carry along a trivialization of the power. In the second,
the boundary image has the required divisibility.

\begin{corollary}[Purely inseparable extension]\label{ib:root-insep}
Let \(X\) be a quasi-compact and quasi-separated scheme over a
field \(k\) of characteristic \(p>0\), with
\(\Gamma(X,\mathcal O_X)=k\). If \(k'/k\) is purely inseparable
and \(n\geq1\) is prime to \(p\), then
\[
             \Pic(X)[n]\xrightarrow{\ \sim\ }\Pic(X_{k'})[n].
\]
\end{corollary}

\begin{proof}
Follow the descent of a pair in \cite[Tag 0CD5]{picard:Stacks}.
If a line becomes trivial, flat base change on global sections
shows that its space of sections over \(k\) is one-dimensional.
A basis generates after extension of the field and hence before
extension by faithful flatness.

In the other direction choose a line \(L\) on \(X_{k'}\) and a
trivialization of \(L^{\otimes n}\). Both descend to a finite
subextension by finite presentation
\cite[Tags 01ZR and 0B8W]{picard:Stacks}. Thus take \(k'/k\)
finite. The ideal of the diagonal in \(k'\otimes_k k'\) is generated
by the differences of two copies of finitely many generators, each
difference killed by a power of Frobenius. It is nilpotent. On
\(X_{k'\otimes_k k'}\) the two pullbacks with their trivializations
are lifts of the same specified root on the diagonal. By
Lemma~\ref{ib:root-pair} there is a unique comparison reducing to
the identity and respecting the trivializations. The same argument
for three tensor factors verifies the cocycle identity. Faithfully
flat descent of the line and its power isomorphism finishes the proof.
\end{proof}

\begin{corollary}[Restriction to a reduced special fibre]\label{ib:root-model}
Let \(R\) be a discrete valuation ring with fraction field \(K\),
residue field \(k\) and uniformizer \(\pi\). Let \(X\) be a regular
proper model of a smooth projective curve \(C/K\) with
\(H^0(C,\mathcal O_C)=K\). Put \(Y=(X_k)_{\mathrm{red}}\).
For \(h\geq1\) invertible in \(k\), restriction
\(\Pic(X)[h]\to\Pic(Y)[h]\) is injective.
\end{corollary}

\begin{proof}
In the proof of \cite[Tags 0C61 and 0CAE]{picard:Stacks} we
need injectivity from each \(X_m=X\times_R R/(\pi^m)\) to \(Y\).
Filter \(X_m\) by powers of the ideal of \(Y\), nilpotent since
\(X_m\) is noetherian and has underlying space \(Y\). Each
successive ideal \(I\) is square-zero and is a module on \(Y\).
If \(k\) has characteristic \(p>0\), every subgroup of
\(H^1(Y,I)\) is killed by \(p\). In particular multiplication
by \(h\) is bijective on \(D\) by B\'ezout's identity.

Suppose that \(k\) has characteristic zero. The algebra of global
functions on \(Y\) is finite over \(k\) by properness and reduced,
hence a product of finite separable extensions. On a connected
component choose a primitive element and lift its monic minimal
polynomial to \(R[T]\). The element lifts uniquely as a root of
this polynomial to each successive neighbourhood. Indeed, the
derivative is a unit along \(Y\), so local lifts exist by the
square-zero Taylor formula and agree by uniqueness. The components
are open and closed throughout. Thus any unit on \(Y\) lifts
throughout, by expressing it as a polynomial in the primitive element
on each component and lifting the coefficients. For a unit on an
intermediate neighbourhood, divide by such a lift of its reduction.
The remaining unit reduces to \(1\), hence has a unique \(h\)-th
root reducing to \(1\), again by the square-zero formula in
successive layers. At the next step its boundary is consequently
divisible by \(h\) in the image of the boundary. This proves
\(D=hD\). Proposition~\ref{ib:root-defect} applies at each step
in either characteristic.

Let \(L\) be in the kernel of the asserted map. We have proved
\(L|_{X_m}\) trivial for all \(m\). To pass to a compatible system,
put \(M_m=H^0(X_m,L|_{X_m})\). These are finite length \(R\)-modules.
At each fixed level the descending chain of images from higher levels
stabilizes. The stable images map onto one another, as one sees by
using a common sufficiently high level for each consecutive pair.
The image in \(H^0(Y,L|_Y)\) also stabilizes and contains a generator,
since each \(L|_{X_m}\) has a generator. Lift such a generator
successively in the stable images. Formal functions
\cite[III.4.1.5--6]{ib:ega31} identifies \(\varprojlim M_m\)
with the \(\pi\)-adic completion of the finite module \(H^0(X,L)\).
Choose an actual section with the same residue modulo \(\pi\).
It generates along \(Y\). Its failure to generate would be a
nonempty closed subset of \(X\) with closed image in
\(\Spec R\) missing the closed point, which is impossible.
\end{proof}

The proof uses compatible sections only at the end. Triviality on
each neighbourhood separately is enough to start the stabilization
argument. For roots on a varying base the next step is different.
We have to lift sections of a sheaf whose values need only be
represented by lines locally.

\section{Power maps on the relative Picard scheme}
\label{ib:variation-powers}

Let \(f\colon X\to S\) be a proper flat morphism of schemes of
finite presentation. On the big fppf site of \(S\) let \(P\) be
the sheaf associated to \(T\mapsto\Pic(X_T)\), where
\(X_T=X\times_S T\). One obtains the same sheaf by dividing first
by pullbacks from \(T\), since a line on \(T\) is locally trivial.
In cohomological notation \(P=R^1 f_*\mathbf G_m\).
For a class \(\zeta\) on \(T\) and a root of its restriction to a
closed subscheme \(T_0\), there may be no line on \(X_T\)
representing \(\zeta\) over the given base. Even after localizing,
Proposition~\ref{ib:root-defect} indicates why a proof of
\'etaleness needs more than the calculation of the obstruction
to extending one line.

\begin{theorem}[Grothendieck's power map]\label{ib:etale-power}
Suppose \(P\) is represented by an algebraic space over \(S\).
Then \(P\) is locally of finite presentation over \(S\).
For a nonzero integer \(n\), the map \([n]\colon P\to P\)
is \'etale over the open of \(S\) where \(n\) is invertible.
There its kernel is the \'etale sheaf \(R^1 f_*\mu_{|n|}\), and
this description commutes with arbitrary base change.
\end{theorem}

The point at which one tests \'etaleness in
\cite[Theorem 2.5, p.~233]{picard:FGA} belongs to the source
of the power map, thus to \(P\). The print places \(x\) in
\(X\). We give the proof by proper base change from
\cite[Moduli Stacks, entry 63]{ib:agpic}. It also explains why
no hypothesis on universal formation of global functions is needed
for the asserted lifting property.

\begin{proof}
For a directed inverse system of affine \(S\)-schemes, the schemes
obtained by base change of \(X\) are quasi-compact and
quasi-separated, the transition maps are affine and the limit is
the corresponding base change to the limit of the affines. A line,
an inverse, the evaluation isomorphism and isomorphisms between
such data descend to finite stages by finite presentation
\cite[Tags 01ZR and 0B8W]{picard:Stacks}. Thus the Picard group
presheaf commutes with these limits in the sense that the direct
limit of its values gives its value on the inverse limit.
So does its fppf sheafification \cite[Tag 049O]{picard:Stacks}.
The limit criterion for algebraic spaces gives local finite
presentation of \(P\) over \(S\), hence also of \([n]\)
\cite[Tags 04AK and 05WT]{picard:Stacks}.

Invert \(n\) on the base and use inversion to take \(n>0\).
First we show that the power map on \(U=f_*\mathbf G_m\) is onto
as a sheaf, even for the \'etale topology. Take a unit on \(X_T\)
and pass to a strict henselization \(A\) at a geometric point of
an affine open in \(T\). By Stein factorization in its integral
form \cite[Tag 03H2]{picard:Stacks}, the algebra
\(\Gamma(X_A,\mathcal O_{X_A})\) is integral over \(A\). The
unit and its inverse therefore generate a finite \(A\)-algebra.
This algebra is a product of henselian local rings, with residue
fields finite over a separably closed field and hence separably
closed. In each factor the residue of the unit has a simple
\(n\)-th root, which lifts by Hensel's lemma. The root descends
to an \'etale neighbourhood of the geometric point. Indeed global
sections commute here with flat base change, by the equalizer for
a finite affine cover with quasi-compact overlaps, and the root
and its equation involve only finitely many elements. This proves
the claim about \(U\).

Apply \(f_*\) and its higher derived functors to the Kummer sequence.
The portion concerning \(U\) gives the isomorphism on the left in
\[
 P[n]\ \simeq\ R^1 f_*\mu_n,\qquad
 P/nP\ \lhook\joinrel\longrightarrow\ R^2 f_*\mu_n ,
\]
where the quotient on the right is a sheaf quotient. Compare
\eqref{ib:relative-kummer} for a curve. Surjectivity on \(U\)
has replaced the use of constant global functions in that setting.

For \(q=1,2\), put \(F_q=R^q f_{\mathrm{\acute et},*}\mu_n\)
on the small \'etale site of \(S\). We claim that the big fppf
higher image on a test \(g\colon T\to S\) has value
\[
                       \Gamma(T_{\mathrm{\acute et}},g^{-1}F_q).
\]
To see this, start with the presheaf
\(T\mapsto H^q_{\mathrm{fppf}}(X_T,\mu_n)\).
Its values agree functorially with \'etale cohomology since
\(\mu_n\) is finite \'etale \cite[Tag 0DDU]{picard:Stacks}.
Sheafifying on the small \'etale site of each \(T\) gives
\(R^q(f_T)_{\mathrm{\acute et},*}\mu_n\), identified with
\(g^{-1}F_q\) by proper base change for torsion coefficients
\cite[Tag 095T]{picard:Stacks}. These identifications commute
with further pullback. This computes the big \'etale
sheafification since \'etale covers of \(T\) and their iterated
intersections lie in its small site. The displayed rule is already
an fppf sheaf \cite[Tag 0DDL]{picard:Stacks}. The fppf
sheafification therefore gives exactly this rule. In particular
both higher images take the same values on \(T\) and on a
nilpotent thickening of \(T\), by invariance of the small \'etale
site \cite[Tag 039R]{picard:Stacks}.

Now let \(T_0\subset T\) be a square-zero thickening and let
\(\zeta\in P(T)\), \(\xi_0\in P(T_0)\) satisfy
\(n\xi_0=\zeta|_{T_0}\). The obstruction in \(R^2 f_*\mu_n\)
vanishes on \(T_0\), hence on \(T\). Thus fppf locally on \(T\)
there is a root \(\xi\) of \(\zeta\). On the corresponding
pullback of \(T_0\) the difference \(\xi_0-\xi|_{T_0}\) belongs
to \(P[n]\), so it lifts uniquely. Add the lift to \(\xi\).
Any two corrected roots agree, since their difference in \(P[n]\)
restricts to zero. Consequently they glue to a unique root on
\(T\) inducing \(\xi_0\). Formal \'etaleness and local finite
presentation give \'etaleness \cite[Tag 0616]{picard:Stacks}.
The base change assertion follows from the description of \(F_1\).
\end{proof}

\subsection{When all functions come from the base}

There is also a proof staying closer to the infinitesimal argument
of \cite[Lemma 2.6]{picard:FGA}. It applies when \(S\) is an
algebraic space, \(X\) a scheme, \(f\) proper, flat and finitely
presented, and for every scheme \(T\to S\) the natural map
\[
           \mathcal O_T\longrightarrow(f_T)_*\mathcal O_{X_T}
                      \quad\text{is an isomorphism}.
\]
In this case \(P\) is an algebraic space locally of finite
presentation \cite[Tags 0D2C and 0DNI]{picard:Stacks}. For
representability one can acquire a section by the fppf base
change \(X\to S\). The map is surjective by the hypothesis on
functions at fields. After this change the Picard functor is
given by lines rigidified along a section, and representability
descends as in the proof of Tag 0D2C. We give the separate
infinitesimal proof of \'etaleness in
\cite[Moduli Stacks, entry 113]{ib:agpic} with the role of
global units made explicit.

Use affine \(T_0\subset T\) as in the theorem. A section of \(P\)
comes from a line \'etale locally. Indeed the Picard stack is a
gerbe over \(P\), hence smooth and surjective. A smooth scheme
presentation gives smooth covers over the tests, with local
sections in the \'etale topology
\cite[Tags 0DME, 0DN8 and 055U]{picard:Stacks}.
An \'etale cover of \(T_0\) lifts across the thickening
\cite[Tag 039R]{picard:Stacks}. Thus after \'etale localization
both \(\zeta\) and \(\xi_0\) are represented by lines. The difference
between the restriction of the first and the \(n\)-th power of
the second is pulled back from \(T_0\)
\cite[Tag 0D27]{picard:Stacks}. Trivialize it after further
Zariski localization, keeping the tests affine.

On these tests every unit on \(X_{T_0}\) comes from \(T_0\)
and lifts to \(T\). Thus \(D=0\) for \(X_{T_0}\subset X_T\),
and Proposition~\ref{ib:root-defect} gives a root class as
required. To see uniqueness in \(P\), represent the difference
of two lifts by a line after the same kind of localization.
Its restriction and its \(n\)-th power are pulled back from
\(T_0\) and \(T\), respectively. Trivialize both base lines
locally. The kernel in Proposition~\ref{ib:root-defect}
vanishes, so the difference vanishes locally and hence globally.
This proves descent of the solutions and formal \'etaleness.
The hypothesis on functions enters twice, in recognizing the
pullbacks and in lifting units.

\subsection{Which power maps are open?}

An \'etale morphism is universally open. Thus
Theorem~\ref{ib:etale-power} answers the prime-to-characteristic
part of question~4 on scan~310. When \(P^\tau\) is open, it also
answers the question on that subgroup, by restricting both source
and target. It gives local finite presentation. To conclude finite
type one needs quasi-compactness as well.

\begin{example}[A vertical component]\label{ib:power-vertical}
The margin at question~4 considers a general group scheme with
proper geometric torsion components or, more generally, with no
additive subgroup in the geometric identity components.
For a smooth commutative group scheme over the base, multiplication
by an invertible integer is indeed \'etale. At the identity its
relative differential is multiplication by that integer.
Translation after base change gives the same assertion everywhere,
and the differential criterion between smooth schemes applies.

For a test of the fibrewise condition alone, vary the characteristic
in the construction of
\cite[More on Morphisms, entry 13]{ib:agpic}. Let \(\ell\) be
prime, \(k\) a field in which \(\ell\) is invertible, and
\(S=\Spec k[t]\). Inside the constant group
\((\mathbf Z/\ell\mathbf Z)_S\) retain the whole zero copy of \(S\)
and just the closed point \(t=0\) on each other copy. This is a
closed subgroup scheme \(G\). On a pair of components of
\(G\times_S G\) for which at least one index is nonzero, the map to
the base already factors through \(t=0\). Thus addition factors
through \(G\), as do inversion and the identity. All geometric
fibres are finite \'etale. Multiplication by \(\ell\) takes an open
singleton of nonzero index to the point \(t=0\) of the zero copy.
That point is not open in \(G\). This tests the group-scheme
argument only. The proper family giving rise to \(P\) in
Theorem~\ref{ib:etale-power} provided an additional cohomological
base change argument.
\end{example}

\begin{example}[The power divisible by the characteristic]\label{ib:power-cusp}
Over an algebraically closed field \(k\) of characteristic \(p>0\)
let \(C\) be the projective cubic \(y^2z=x^3\). Its normalization
is \(\mathbf P^1\). At the cusp the affine rings are
\(k[t^2,t^3]\subset k[t]\), with conductor \(t^2k[t]\).
For a test algebra \(A\), the units contributed by the conductor
square, modulo units from the cusp, are
\[
            (A[t]/(t^2))^\times/A^\times
               \xrightarrow{\ \sim\ }(A,+),\qquad
                a+bt\longmapsto b/a .
\]
The remaining scalar units of the normalization have trivial image
in this quotient. Proposition~\ref{ib:curve-units} and the degree
on the normalization therefore give
\(\Pic^\tau_{C/k}=\Pic^0_{C/k}=\mathbf G_a\).
Multiplication by \(p\) factors through zero and fails to be open.
This gives a Picard example without normality
\cite[items 252 and 255]{ib:second-picard}.
\end{example}

There are infinitely many nonzero sections of order \(p\) over
\(k\) in Example~\ref{ib:power-cusp}, and just one irreducible
component. In particular the question about sections discussed in
\cite[S30]{ib:57-pinch} and \cite[Part E, scan 310]{ib:picard-study}
is distinct from question~6 on the sheet. The latter asks about
the number of \emph{irreducible components} and mentions normality.
The sketch with a bracket marked \(p\) near the preceding question
does not specify a family or its gluing.

A further distinction concerns the words beside Howard's name at
the foot of the sheet. They concern \emph{multiplicativity} of
\(\Pic^\tau\) and compatibility with specializations
\cite[scan 310, end]{ib:montpellier57}. Compare the product of two
schemes in (g) on scan~309. The length of a finite group scheme,
the number of its geometric components and the length at the
identity are three other invariants. We will keep the specialization
calculations for them in \cite[Part E, E4.H]{ib:picard-study}
separate from the attribution on the sheet.

\section{Components and open maps}
\label{ib:variation-components}

The questions on the relative group separate into three. Is the
chosen union of components open in the group? Is the group open
over the base at the points of that union? Is the restriction to
the union open over the base? They occur in
\cite[scan 309, (a$''$), (c), (f), and scan 310, (1)--(4)]{ib:montpellier57}.
The distinction matters even for finite groups. We use
Grothendieck's notation from \cite[\S1, pp.~222--224]{picard:FGA}.

Let \(G\to S\) be a commutative group scheme locally of finite
type over a locally noetherian scheme. Write \(G^0\) for the union
of the identity components of the fibres, initially as a subset.
For a point \(x\) over \(s\) take the order \(\nu(x)\) of the
component containing a geometric lift of \(x\) in the geometric
component group. This is the least positive \(m\) with
\([m]x\in G_s^0\), or infinity if none exists. Indeed the identity
component is geometrically irreducible and commutes with field
extension \cite[Tag 0B7R]{picard:Stacks}. Thus the order is
independent of the lift. For \(p(s)\) the characteristic exponent
of \(\kappa(s)\), the subsets in question are
\[
\begin{aligned}
 G^\tau   &=\{x\mid \nu(x)<\infty\},\\
 G^\sigma &=\{x\in G^\tau\mid \gcd(\nu(x),p(s))=1\},\\
 G^\rho   &=\{x\in G^\tau\mid \nu(x)=p(s)^a
                                      \text{ for some }a\geq0\}.
\end{aligned}
\]
In characteristic zero \(p(s)=1\), so the last locus on that fibre
is just the identity component. All three are unions of components
on each fibre. A point on a torsion component can itself have
infinite order. In particular we must distinguish \(G[n]\)
from \([n]^{-1}(G^0)\).

\subsection{Openness inside the group}

\begin{proposition}[Orders of components]\label{ib:component-order}
The subset \(G^0\) is locally constructible and quasi-compact
over \(S\). The subset \(G^\tau\) is an open subgroup scheme.
On each quasi-compact open in \(G^\tau\) the orders divide a
single integer and the order strata are constructible.
Both \(G^\sigma\) and \(G^\rho\) are locally constructible.
If \(G^0\) is closed then \(G^\tau\) and \(G^\rho\) are closed,
as is \(G^\sigma\) if the characteristic exponent is constant.
\end{proposition}

\begin{proof}
We give the argument of \cite[Theorem 1.1 and Lemmas 1.2 and
1.4]{picard:FGA} with the finite bound made explicit as in
\cite[More on Morphisms, entries 6--7 and 10--11]{ib:agpic}.

Work first over an affine open of \(S\). Over the generic point
\(\eta\) of each irreducible closed subset of \(S\) the identity
component is open, closed and quasi-compact. After giving that
closed subset its reduced structure we can find a quasi-compact
open \(H\) of the restricted group with generic fibre precisely
that component. Indeed, cover the component by finitely many
opens of the group whose intersections with the generic fibre
lie in the component. We can take the opens affine. Shrink the
base about \(\eta\) to put the unit in \(H\) and make the inverse
and product on \(H\) land in \(H\). The bad loci for these maps
have constructible images missing \(\eta\), since \(H\) and
\(H\times_S H\) are of finite type on this stratum. Shrinking
again makes the fibres geometrically connected
\cite[Tag 055G]{picard:Stacks}. Each is an open subgroup, hence
also closed in its fibre by translation over the algebraic
closure, and equals the identity component. Noetherian induction
gives finitely many locally closed strata of the base with the
same description. This proves both assertions for \(G^0\).
The use of finite type on a stratum avoids a finiteness assumption
on the whole group. Compare \cite[Tag 055P]{picard:Stacks} for
the finite presentation case.

Consider a section \(a\) over a noetherian base. If \(a(s)\) lies
on a torsion component, its multiples belong to finitely many
translates of \(G_s^0\). Choose a quasi-compact open \(W\) of \(G\)
containing all these translates. For any generalization \(t\)
of \(s\), all the multiples of \(a(t)\) then lie in \(W_t\).
The latter is quasi-compact and meets only finitely many components,
since the components of \(G_t\) are open. Subtract two distinct
multiples in one component. This gives a positive multiple in
\(G_t^0\). Thus \(a^{-1}(G^\tau)\) is stable under generalization.
On any irreducible closed subset it is either empty or contains
the generic point. In the latter case one fixed multiple of \(a\)
lands in \(G^0\) at that point and hence on a dense open by
constructibility. Induction on the complement proves
constructibility of \(a^{-1}(G^\tau)\), which is therefore open.
Apply this to the diagonal section after base change to \(G\),
working on noetherian opens there. This proves openness of
\(G^\tau\). The subgroup assertion follows fibrewise since the
target condition is open.

On a quasi-compact open \(W\subset G^\tau\), the sets
\(E_m=W\cap[m]^{-1}(G^0)\) are constructible and cover \(W\).
They are open in the constructible topology, which is compact
\cite[Tag 0901]{picard:Stacks}. A finite subcover gives a common
multiple of all orders, by taking the least common multiple of
its indices. The stratum of order \(m\) is \(E_m\) with \(E_d\)
removed for each proper divisor \(d\) of \(m\). On that stratum
the condition for \(G^\sigma\) is invertibility of \(m\). For
\(G^\rho\) it is automatic for \(m=1\), impossible if \(m\)
has two prime factors, and otherwise given by the vanishing
of the unique prime divisor of \(m\) in the residue field.

If \(G^0\) is closed, the order at a specialization divides the
original finite order. This gives stability under specialization
of \(G^\tau\) and of \(G^\sigma\) in constant characteristic.
For \(G^\rho\), a point of characteristic zero starts with order
one, and a point of positive characteristic can specialize only
in that characteristic. Thus \(G^\rho\) is stable under specialization
even in mixed characteristic. Local constructibility now proves
the asserted closedness.
\end{proof}

\begin{corollary}[The primary locus inside the group]\label{ib:primary-inside}
Suppose the characteristic exponent is a constant \(p\) and all
power maps \([m]\) with \(m\) prime to \(p\) are open. Then
\(G^\rho\) is open in \(G\).
\end{corollary}

\begin{proof}
At \(x\in G^0_s\) choose a quasi-compact open \(W\subset G^\tau\)
containing \(G_s^0\). Take the prime-to-\(p\) part \(m\) of a
common multiple from Proposition~\ref{ib:component-order}.
Then \([m](W)\subset G^\rho\). It is open and contains \(x\).
Indeed \([m]\) is surjective on \(G_s^0\). Over an algebraic
closure one can work on its smooth connected reduction, where
the differential of \([m]\) is invertible. Its image is an open
subgroup and so is the whole group. For \(x\in G^\rho\) apply
this construction at \([p^a]x\in G^0\) and take the inverse image
of the neighbourhood by \([p^a]\). This is Grothendieck's argument
\cite[Theorem 1.1(iv), p.~227]{picard:FGA}, also given in
\cite[More on Morphisms, entry 12 and Groupoid Schemes,
entry 2]{ib:agpic}.
\end{proof}

\begin{example}[Three changes of components]\label{ib:three-jumps}
Here are the tests of \cite[Remark 1.9]{picard:FGA}, with the
variants in \cite[More on Morphisms, entries 16--18]{ib:agpic}.

\emph{A nonseparated group with separated fibres.}
Glue copies of \(\Spec k[t]\), indexed by a discrete abelian
group \(H\), along their common \(D(t)\). Addition of the indices
and inversion give a group scheme over the line. The maps agree
on all overlaps because the generic open is common to every
copy. The identity locus is the zero copy, and \(G^\tau\) is the
union of copies indexed by torsion elements. Every nonempty union
of copies is open and dense. Taking \(H=\mathbf Z\) gives the
example in which neither locus is closed. The group is connected,
yet its fibre over zero has infinitely many components.

\emph{Coalescing sections.}
Over a discrete valuation ring of characteristic \(p>0\) with
uniformizer \(t\), the kernel of \(x\mapsto x^q-tx\) on
\(\mathbf G_a\), \(q=p^r>1\), is finite free of rank \(q\).
The geometric generic fibre is the additive group of
\(\mathbf F_q\). The special fibre has equation \(x^q=0\).
Here \(G^0=G^\sigma\) as sets is the closed zero section and
fails to be open. After adjoining the coefficients in
\(\mathbf F_q\) and \(u\) with \(u^{q-1}=t\), the sections
\(x=au\), \(a\in\mathbf F_q\), all meet. In particular the
underlying set of the zero section in the special fibre does
not determine its connected group scheme.

\emph{Changing the characteristic exponent.}
On a mixed characteristic trait with closed point \(s\) of
characteristic \(p>0\) and generic point \(\eta\), take
\(G=\mu_p\times(\mathbf Z/p\mathbf Z)\). On the geometric
generic fibre the component group has order \(p^2\). On the
special fibre the first factor is connected and the second
remains constant. Writing \(e\) for the unit section gives
\[
      G^\rho=e(S)\cup G_s,\qquad
      G^\sigma=e(S)\cup G_\eta .
\]
The first set is not open, since a nonzero index on the special
fibre has generalizations outside it. The second is not closed,
since the generic fibre is dense by flatness.
\end{example}

\subsection{Openness over the base}

For a subset \(Z\subset |G|\), universal openness of \(G\to S\)
\emph{along} \(Z\) means that, after every base change \(S'\to S\),
the image of any open neighbourhood of a point over \(Z\) is a
neighbourhood of its image. For universal openness of the
\emph{restriction} we take the intersection of that open with
the inverse image of \(Z\) before projecting. The latter condition
implies the former. It makes sense even when \(Z\) carries no
specified scheme structure. For a locally closed subset with its
induced reduced structure the test is precisely universal openness
of the resulting morphism. Nilpotents leave the underlying subsets
unchanged after all base changes. Compare
\cite[IV.14.1.1 and 14.3.3]{ib:egaiv3} and
\cite[Remark 1.6]{picard:FGA}.

\begin{lemma}[Density in a component]\label{ib:torsion-dense}
Let \(G\) be as above over an algebraically closed field \(k\)
and suppose \(G^0\) contains no copy of \(\mathbf G_a\).
Fix \(n>1\) invertible in \(k\). On each component whose order
divides some \(n^h\), the points killed by some power of \(n\)
are dense.
\end{lemma}

\begin{proof}
This is the density argument in
\cite[Corollary 1.5, p.~228]{picard:FGA} and
\cite[More on Morphisms, entry 20]{ib:agpic}.
The smooth connected reduction \(H=(G^0)_{\mathrm{red}}\) is
an extension of an abelian variety \(A\) by a torus \(T\).
Indeed the smooth connected affine kernel in the
Barsotti--Chevalley theorem
\cite[Theorem 5.1]{ib:milne-bc} has trivial unipotent radical,
since a nontrivial smooth connected unipotent group over \(k\)
contains \(\mathbf G_a\) by a split filtration
\cite[XVII, 4.1.1 and 4.1.3]{ib:sga3}. A connected commutative
reductive group is a torus.

For a prime \(\ell\mid n\), the union of the \(\ell^a\)-torsion
is dense in \(T\). In split coordinates a Laurent polynomial
vanishing on every such grid vanishes identically, by induction
on the number of coordinates. In \(A\), the reduced closure of
the corresponding union is a closed subgroup. If its identity
component has dimension \(b\) and it has \(c\) components, it
contains at most \(c\ell^{2ab}\) points of \(A[\ell^a]\), by
translation on each component it meets. In fact it contains all
\(\ell^{2a\dim A}\) of them
\cite[Lemmas 39.9.8--9 and Proposition 39.9.11]{picard:Stacks}.
Thus \(b=\dim A\). Every such torsion point lifts to one of the
same order in \(H\), since a lift can be adjusted by dividing its
multiple in \(T(k)\). The closure of the torsion in \(H\) contains
\(T\) and projects onto \(A\). Indeed its image is a dense
constructible subgroup, hence contains an open and equals \(A\).
It follows that the closure is \(H\).

If \(x\) is a \(k\)-point of the component under consideration,
\([n^h]x\in H(k)\) for some \(h\). Multiplication by \(n^h\)
is surjective on \(H(k)\) by the extension just used. Subtract
a preimage to get a torsion point on the same component. Translation
by that point proves the assertion.
\end{proof}

\begin{theorem}[Openness from power maps]\label{ib:open-powers}
Suppose no geometric identity component contains \(\mathbf G_a\).
Let \(n>1\) be invertible on \(S\) and suppose \([n]\) is
universally open. Then the restriction to
\[
                 Z_n=\bigcup_{h\geq0}[n^h]^{-1}(G^0)
\]
is universally open over \(S\), and \(G\to S\) is universally
open along \(Z_n\). If the hypothesis on \([n]\) holds for each
\(n>1\) on the open of \(S\) where \(n\) is invertible, the
two conclusions hold for \(G^\sigma\).
\end{theorem}

\begin{proof}
In the proof of \cite[Corollary 1.5]{picard:FGA} keep the
kernels inside the subset being projected. Compare
\cite[More on Morphisms, entries 14, 20, 23 and 28--29]{ib:agpic}.
Each \(K_h=G[n^h]\to S\) is universally open by pulling back the
iterate of \([n]\) by the unit section. Make an arbitrary base
change and let \(W\) be open in the new group, meeting \(Z_n\)
over a point \(s\) of the new base. By
Lemma~\ref{ib:torsion-dense} on a geometric fibre, \(W\) meets
some \(K_h\) over \(s\). The image of \(W\cap K_h\) is an open
neighbourhood of \(s\) contained in the image of \(W\cap Z_n\).
This gives both conclusions for \(Z_n\). At a point of \(G^\sigma\)
take \(n\) equal to its component order if this exceeds one,
and otherwise take any prime invertible at the point. Invert \(n\)
on the base. The point now belongs to \(Z_n\subset G^\sigma\),
so the same neighbourhood works.
\end{proof}

In particular the proof for this restricted map on subsets uses
neither closedness of \(G^0\) nor constancy of the residue
characteristic. The separate assertion of
\cite[Theorem 1.1(iii)]{picard:FGA} starts with universal openness
along \(G^\sigma\) and closedness of \(G^0\), without assuming
the existence of the dense kernels. In constant characteristic
closedness also lets one speak of the reduced closed subscheme
on \(G^\sigma\).

\begin{corollary}[Picard components]\label{ib:pic-sigma}
Let \(X\to S\) be proper and flat with \(S\) locally noetherian,
and suppose \(P=\Pic_{X/S}\) is represented by a scheme. If the
geometric identity components of \(P\) have no additive subgroup
\(\mathbf G_a\), both \(P\) along \(P^\sigma\) and the restriction
to \(P^\sigma\) are universally open over \(S\).
Geometrically normal fibres of \(X\) suffice. In constant
characteristic \(P^\rho\) is open in \(P\), even without the
condition on additive subgroups.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{ib:etale-power}, then
Theorem~\ref{ib:open-powers} and
Corollary~\ref{ib:primary-inside}. For normal fibres after field
extension use Corollary~\ref{ib:proper-pic} on each connected
component. A proper algebraic group over a field cannot contain
a closed subgroup isomorphic to \(\mathbf G_a\).
\end{proof}

The last clause of the corollary following
\cite[Lemma 2.6, p.~233]{picard:FGA} also speaks of universal
openness of \(P^\rho\to S\) in equal characteristic. The argument
by the two group results cited there needs a further step for
this assertion \cite[Moduli Stacks, entries 64--65]{ib:agpic}.
Take the construction of Example~\ref{ib:power-vertical} now
over \(S=\Spec k[[t]]\) in characteristic \(p>0\), with group
of indices \(\mathbf Z/p\mathbf Z\). Equivalently the subgroup
of \(\mathbf G_a\) has equations \(tx=0\) and \(x^p-x=0\).
Here every prime-to-\(p\) power map is an automorphism,
\(G^\sigma=e(S)\), and \(G^\rho=G\). A nonzero index gives
an open singleton over the closed point. Thus the group argument
cannot supply openness over \(S\) on the primary part. For a
Picard scheme that conclusion does follow when \(P^\tau\to S\)
is flat, since it is then locally of finite presentation and open
after all base changes, and \(P^\rho\) is open in it. The example
uses only a group scheme. For a smooth projective family
whose Picard scheme exhibits this distinction see
Proposition~\ref{ib:vertical-primary}.

\subsection{Fibre dimension and the identity component}

\begin{proposition}[The dimension test of Bertin]\label{ib:dimension-test}
For a group scheme \(G\) locally of finite presentation over a
scheme \(S\), \(d(s)=\dim G_s\) is upper semicontinuous. For a
fixed \(s\) the following conditions are equivalent.
\begin{enumerate}
\item The function \(d\) is constant on a neighbourhood of \(s\).
\item \(G\to S\) is universally open at every point of \(G^0_s\).
\item It is universally open at every point of a neighbourhood of
the identity in \(G^0_s\).
\item After any base change \(S'\to S\), for each \(s'\) over
\(s\) the image of \(W\cap (G_{S'})^0\) is a neighbourhood of
\(s'\) whenever \(W\) is open in \(G_{S'}\) and meets \(G^0_{s'}\).
\end{enumerate}
\end{proposition}

\begin{proof}
We follow Bertin \cite[VI B, 4.1--4.2]{ib:bertin-vib} in the
Gille--Polo edition. The fourth condition and the argument from
the first to the fourth are due to Gabber, loc.\ cit., notes 29
and 30. The argument applies also to a scheme with a section,
equidimensional fibres and geometrically irreducible components
through the section. In the group case translation on geometric
fibres gives equidimensionality and the identity component is
geometrically irreducible. Evaluate the upper semicontinuous
function \(x\mapsto\dim_x G_{f(x)}\) at the section to get
upper semicontinuity of \(d\). Its level sets are locally
constructible by finite presentation
\cite[IV.13.1.3 and 9.9.1]{ib:egaiv3}.

The fourth condition implies the second and the second implies
the third. Under the third the generic point of \(G^0_s\)
is a point of universal openness. For each generalization \(t\)
of \(s\), \cite[IV.14.3.13, (a) implies (b$'$)]{ib:egaiv3}
gives \(d(t)\geq d(s)\). In the valuative proof of that result
one passes to a valuation ring realizing the specialization.
A component through the generic point of the selected special
component dominates the valuation spectrum by openness. It
contains the whole selected component on the closed fibre, so
the dimension formula for the dominating component gives the
inequality. Upper semicontinuity gives the reverse inequality.
A locally constructible set containing every generalization of
\(s\) contains a neighbourhood of \(s\). Applying this to the
level set of \(d(s)\) gives the first condition.

Assume now the first condition and make any base change. We may
again write \(S,s,G\) for the new objects. The dimension is still
constant near \(s\). Let \(W\) meet \(G^0_s\), so it contains its
generic point \(\eta_s\). Over an affine neighbourhood of \(s\)
choose an affine neighbourhood \(U\) of the section at \(s\).
Shrink the base to a principal open so that \(U\) contains the
section, restricting \(U\) accordingly. In each fibre \(U\cap G^0_t\) is a nonempty
open of an irreducible component which is also open and closed.
Hence it is precisely the connected component through the section
in \(U_t\). Since \(U\) has finite presentation over the base,
\(U\cap G^0\) is locally constructible
\cite[Tag 055P]{picard:Stacks}. Take an affine open \(V\)
about \(\eta_s\) inside \(W\cap U\). The image of \(V\cap G^0\)
is locally constructible by Chevalley's theorem.

For each generalization \(t\) of \(s\), the closure \(Z\) of the
generic point \(\eta_t\) of \(G_t^0\), with reduced structure,
contains the section at \(s\), since it contains the section at
\(t\). Apply upper semicontinuity of fibre dimension to \(Z\)
at these points. The dimension of \(Z_s\) at the section is at
least \(d(t)=d(s)\). Its intersection with \(G_s^0\) therefore
contains this entire irreducible component. In particular
\(\eta_s\in Z\) and \(\eta_t\in V\). The constructible image
just obtained contains every such \(t\), and hence is a
neighbourhood of \(s\). This proves the fourth condition.
\end{proof}

The neighbourhood in the third condition is essential. The
wording of (i bis) in the 1970 printing is discussed in
\cite[VI B, 4.2, note 28]{ib:bertin-vib} and in the English
edition \cite[VI B, note to 4.2]{ib:sga3-en}. At the unit point
alone, the section ensures openness after every base change.
In \(\mathbf G_a\) over \(\Spec k[t]\), the equation \(tx=0\)
defines a closed subgroup whose dimension jumps from zero to one.
The point at \(x=t=0\) is on the unit section. Any neighbourhood
in its special fibre contains points with \(x\ne0\), where
\(D(x)\) projects to \(t=0\) alone.

In the situation of Corollary~\ref{ib:pic-sigma}, the dimension
of the Picard fibres is therefore locally constant. Without the
condition on additive subgroups we still have upper semicontinuity
\cite[Corollary 2.7]{picard:FGA}. Compare
\cite[More on Morphisms, entries 21--23 and Moduli Stacks,
entry 66]{ib:agpic}. A single point on the section suffices to measure the dimension.
The argument for its constancy uses openness on the component. The separate question of flatness involves
its scheme structure.

\subsection{Projecting the prime-to-characteristic locus itself}

We can now return to the version of
\cite[Theorem 1.1(iii), pp.~226--227]{picard:FGA} in which
one knows openness along the subset and has no density hypothesis.
The following proof uses Grothendieck's decomposition by relatively
prime integers and Gabber's fourth condition in
Proposition~\ref{ib:dimension-test}. It supplies the passage
through the identity component in
\cite[More on Morphisms, entry 19]{ib:agpic}.

\begin{proposition}[Restriction of the projection]\label{ib:sigma-restriction}
Let \(G\) be a commutative group scheme locally of finite type
over a locally noetherian base \(S\). If its projection is
universally open along \(G^\sigma\), the restriction to \(G^\sigma\)
is universally open as a map on subsets. In particular, if \(G^0\)
is closed and the characteristic exponent constant, this applies
to the reduced closed subscheme on \(G^\sigma\).
\end{proposition}

\begin{proof}
Fix \(x\in G^\sigma\) over \(s\) and a quasi-compact open
\(U\subset G^\tau\) about \(x\). Let \(N\) be the common bound
for divisibility in Proposition~\ref{ib:component-order}. Write
\(N=p^a m\) where \(p=p(s)\) and \(m\) is invertible at \(s\).
For \(p=1\) take \(a=0\). Restrict the base to the open where
\(m\) is invertible. Choose \(u,v\in\mathbf Z\) with
\(up^a+vm=1\). Then
\[
 [up^a](U)\subset G^\sigma,\qquad [vm]x\in G_s^0.
\]
Indeed \(m\) kills every component in the first image, while
\(\nu(x)\) divides \(m\). Both assertions persist at lifts of \(x\)
after any base change.

Make such a base change and keep the same notation. If \(W\) is
an open neighbourhood of \(x\) in the group, take its preimage
under
\[
            U\times_S G\longrightarrow G,\qquad
                    (z,y)\longmapsto[up^a]z+y .
\]
This preimage contains the point \((x,[vm]x)\) defined over
\(\kappa(x)\). Intersect with the locus where the second entry
is in the identity component of its fibre. Projection to \(U\)
has image containing a neighbourhood of \(x\), by the fourth
condition of Proposition~\ref{ib:dimension-test} applied after
base change to \(U\). Indeed the hypothesis gives the second
condition at all base points. The resulting neighbourhood maps
to a neighbourhood of \(s\) by openness of the ambient group
along \(G^\sigma\). This last neighbourhood lies in the image of
\(W\cap G^\sigma\), as required.
\end{proof}

\section{How far smoothness and flatness extend}
\label{ib:variation-smooth}

In (2) on scan~310 the margin refers to Mumford. On scan~311 the
implication under consideration starts with flatness of the
identity component. Grothendieck gives the precise positive
propagation statement in \cite[1.11--1.12 and 2.10(i)]{picard:FGA}.
It concerns points of the total space. Even when the union
\(P^0\) carries no specified relative group scheme structure,
it makes sense to ask for flatness of \(P\) there.

\begin{proposition}[Translation and division]\label{ib:smooth-translate}
Let \(G\to S\) be a group scheme locally of finite presentation,
and let \(W\) be its flat locus or its smooth locus.
Put \(U=e^{-1}(W)\). Then \(U\) is open and \(W\) is an open
subgroup scheme over \(U\), containing all sections over \(U\)
and the identity components of all fibres over \(U\).
If \(G\) is commutative and its prime-to-residue-characteristic
power maps are \'etale on their respective invertibility loci,
then \(W\) contains \(G^\sigma|_U\).
\end{proposition}

\begin{proof}
We use the translation over the locus itself in
\cite[Groupoid Schemes, entries 3--4]{ib:agpic}.
The two loci are open, both are flat over \(S\), and their
formation commutes with flat base change
\cite[Tags 0399, 047C and 02V4]{picard:Stacks}. Over \(W\)
the locus for the second factor in \(W\times_S G\) is consequently
\(W\times_S W\). Translation by the universal point
\((w,g)\mapsto(w,wg)\) preserves it. Inversion also preserves
\(W\). Applying multiplication to \((w,w^{-1})\) shows that the
image of \(W\) lies in \(U\). This proves the subgroup assertion.
Translations by sections over \(U\) preserve the locus and take
the unit to the sections. In each geometric fibre over \(U\)
the open subgroup is closed as well, by its cosets. Hence it
contains the identity component. Finally, if
\(x\in G^\sigma|_U\), take \(n=\nu(x)\). Then \([n]x\in W\)
and \([n]\) is \'etale at \(x\), so the composite to \(S\)
is flat, respectively smooth, at \(x\).
\end{proof}

For the represented relative Picard scheme of a proper flat
family of finite presentation, Theorem~\ref{ib:etale-power}
supplies the last hypothesis. Thus the propagation from the unit
to \(P^\sigma\) is valid over nonreduced bases as well. Translation
also accounts for a section lying outside \(P^\sigma\).
A geometric point on a special fibre need not be the value of
such a section.

\subsection{From reduced geometric fibres to relative smoothness}

\begin{proposition}[The reduced-base criterion]\label{ib:smooth-reduced}
Let \(G\to S\) be a group scheme locally of finite type over a
locally noetherian scheme. Suppose \(G\to S\) is universally open
along a union of components of \(G_s\), and that \(G_s\) is
geometrically reduced. If \(\mathcal O_{S,s}\) is reduced,
\(G\to S\) is smooth at the points of these components.
If the selected components include \(G_s^0\), the set \(G^0\)
is a neighbourhood of \(G_s^0\) even without the assumption
on the local ring.
\end{proposition}

\begin{proof}
For the first conclusion we use
\cite[IV.11.8.1 and 15.2.2--3]{ib:egaiv3}, as in
\cite[More on Morphisms, entries 30--31]{ib:agpic}.
At a point \(x\) in the selected union all generic points of
components of the fibre through \(x\) are in the same union.
For the structure sheaf, the valuative criterion for flatness
over the reduced noetherian local ring reduces the problem to
local maps to discrete valuation rings \(A\). Let \(B\) be the
local ring of \(G_A\) at any point above \(x\) over the closed
point of \(\Spec A\), and \(\pi\) a uniformizer. The special
fibre ring \(B/\pi B\) is reduced. Each generic point of a
component of the special fibre through the chosen point maps to
a generic point of a component of \(G_s\) through \(x\), by flat
field extension. Hence the projection to the trait is open at
those generic points.

If \(\pi\) belonged to a minimal prime of \(B\), the corresponding
component would be vertical. In a noetherian affine neighbourhood,
its generic point has a neighbourhood missing every other
component. This would give an open meeting only the special
fibre at a point of required openness. Thus \(\pi\) avoids all
minimal primes. Each element killed by a power of \(\pi\) belongs
to all minimal primes, so vanishes in the reduced ring \(B/\pi B\).
Writing it as \(\pi b\) gives another such element \(b\).
Iteration and Krull intersection force the original element to
vanish. This proves torsion freeness and hence flatness over \(A\).
It follows that \(G\to S\) is flat at \(x\). A geometrically
reduced group locally of finite type over a field is smooth,
as is seen over the algebraic closure by translating its smooth
open \cite[Tags 047N and 047P]{picard:Stacks}. The fibre
criterion for smoothness gives the result.

For the neighbourhood assertion one may pass first to \(S_{\mathrm{red}}\).
This leaves the underlying spaces, the fibres and the selected
sets unchanged, and universal openness persists. By the first
part the morphism is smooth along \(G_s^0\). Choose a quasi-compact
open in its smooth locus with special fibre exactly \(G_s^0\),
over an affine open about \(s\). This is possible because the
component is open and quasi-compact in the fibre. Shrink the base
to keep the section in the open. By
\cite[IV.15.6.4--5]{ib:egaiv3}, for a flat morphism of finite
presentation with a section the union of the components through
the section is a neighbourhood of a geometrically reduced such
component. Applied to our open this gives a neighbourhood inside
\(G^0\), since a connected subset containing the unit in the
smaller fibre lies in the identity component of the larger one.
Compare \cite[Corollaries 1.7--1.8]{picard:FGA} and
\cite[More on Morphisms, entries 9 and 32]{ib:agpic}.
\end{proof}

Consequently if the geometric Picard fibres are reduced with
no \(\mathbf G_a\) in the identity components, \(P^0\) is open
and over a reduced locally noetherian base \(P\) is smooth along
\(P^\sigma\). Here the family is proper flat and the Picard
scheme is assumed to exist, as in Corollary~\ref{ib:pic-sigma}.
This is the assertion at the end of
\cite[Remark 2.9]{picard:FGA}, with the reduced-base proof in
\cite[Moduli Stacks, entry 68]{ib:agpic}. The argument using
valuation rings cannot see nilpotents of the base.

\subsection{The obstruction on an arbitrary base test}

Grothendieck's next criterion
\cite[Proposition 2.10(ii), pp.~235--236]{picard:FGA} uses
\(H^2\) of the structure sheaf. Here smoothness of one geometric
fibre would give too little. In the proof considered in
\cite[Moduli Stacks, entry 70]{ib:agpic}, lifting over small
extensions of residue-field algebras tests the fibre. Translation
inside that fibre still gives only fibrewise information. We use
the relative test of Bosch, L\"utkebohmert and Raynaud
\cite[8.4, Proposition 2, p.~232]{picard:BLR}, displaying why
the obstruction vanishes even for a module which is not flat
over the base. For the Artinian local test with an algebraically
closed residue field and the \'etale Picard functor see also
\cite[Proposition 5.19]{ib:kleiman}.

\begin{theorem}[Vanishing of the relative obstruction]\label{ib:relative-smooth}
Let \(f\colon X\to S\) be proper, flat and of finite presentation,
and suppose \(P=\Pic_{X/S}\) is represented by a scheme.
If \(H^2(X_s,\mathcal O_{X_s})=0\), there is an open
neighbourhood \(U\) of \(s\) such that \(P_U\to U\) is smooth.
In particular, for a family of curves with these hypotheses
\(P\to S\) is smooth.
\end{theorem}

\begin{proof}
Over a locally noetherian base the exchange argument is
\cite[III.7.7.5(I)--(II) and 7.7.10]{ib:ega32}. Vanishing on
the fibre makes the exchange map to degree two on that fibre
surjective, so the functor in degree two is right exact locally
and is given by tensoring with its value on the structure sheaf.
This value is coherent and vanishes at \(s\) by Nakayama's lemma.

For the general case take, near \(s\), a bounded finite free complex
\(K^\bullet\) representing \(Rf_*\mathcal O_X\) and computing all
base changes \cite[Tag 0B91]{picard:Stacks}. To see directly the
strength of the vanishing, split off elementary complexes of the
form \(A\xrightarrow{1}A\) in consecutive degrees over the local
ring \(A=\mathcal O_{S,s}\). A unit matrix entry gives such a
summand by row and column operations, since both neighbouring
differentials compose to zero with the given one. When all
remaining differentials have entries in the maximal ideal,
the terms modulo that ideal are the fibre cohomology groups.
The remaining term of degree two is zero. The finitely many
basis changes and splittings hold over an affine neighbourhood
\(U\) of \(s\). Thus we may take \(K^2=0\) there. In particular
for any affine \(T=\Spec B\to U\) and any \(B\)-module \(J\),
\[
 H^2(X_T,\mathcal O_{X_T}\otimes_B J)
      = H^2(K^\bullet\otimes_{\mathcal O(U)}J)=0 .
\]
Indeed a finite affine cover of \(X_U\) with affine intersections
gives a bounded complex of flat \(\mathcal O(U)\)-modules, since
\(f\) is separated and flat. Its tensor with \(J\) computes the
left side, and its derived tensor is computed also by
\(K^\bullet\). This proves the assertion for arbitrary \(J\).

Let \(T_0\subset T\) be defined by an ideal \(J\) of square zero
and take \(\xi_0\colon T_0\to P\) over \(U\). We explain the
localization needed to get a line representing it. Properness,
flatness and finite presentation make the Picard stack algebraic
\cite[Tag 0D04]{picard:Stacks}. Since \(P\) is the sheafification
of the isomorphism classes \cite[Tag 0D26]{picard:Stacks},
locally in the fppf topology any section has an object above it,
and any two objects above that section become isomorphic locally.
Thus the map to \(P\) is a gerbe and is smooth and surjective
\cite[Tag 0DN8]{picard:Stacks}. As in
\S\ref{ib:variation-powers}, we may represent \(\xi_0\)
by a line after an \'etale cover of \(T_0\), lift the cover to
\(T\), and use affine opens there. None of this requires equality
of global functions with those on the base.

On each of these tests the ideal of \(X_{T_0}\) in \(X_T\) is
\(\mathcal O_{X_T}\otimes_B J\) by flatness. The obstruction to
lifting the line belongs to the group just shown to vanish.
It follows that \(\xi_0\) lifts \'etale locally on \(T\).
For completeness, differences of lifts are derivations with
values in \(J\). They form the quasi-coherent module
\[
           \mathcal{H}\!om_{\mathcal O_{T_0}}
              (\xi_0^*\Omega^1_{P/U},\widetilde J)
\]
on \(T_0\). Formation of this module commutes with \'etale
localization since \(\Omega^1_{P/U}\) is finitely presented by
Theorem~\ref{ib:etale-power}. Conversely adding a derivation to a
lift gives a lift since products in \(J\) vanish. The differences
on overlaps are a cocycle for this module. It is a coboundary by
faithfully flat descent of modules on the affine \(T_0\) (use a
finite affine \'etale cover). Adjusting the lifts by that
coboundary makes them agree. They descend to a lift on \(T\).
The infinitesimal criterion \cite[Tag 02H6]{picard:Stacks} now
gives smoothness. On a curve coherent cohomology in degree two
vanishes by dimension.
\end{proof}

\subsection{What the tangent space measures}

\begin{corollary}[The fibre criterion]\label{ib:h1-smooth}
For a proper scheme \(X\) over a field \(k\) with Picard scheme
\(P\), one has
\[
              \dim P\leq h^1(X,\mathcal O_X)
\]
with equality exactly when \(P\) is smooth. Equality holds in
characteristic zero.
\end{corollary}

\begin{proof}
The identification \(T_eP=H^1(X,\mathcal O_X)\) in
\cite[Proposition 2.10(iii)]{picard:FGA} is the one used in
Proposition~\ref{ib:tangent}. See also
\cite[8.4, Theorem 1]{picard:BLR},
\cite[Theorem 5.11]{ib:kleiman} and
\cite[Moduli Stacks, entry 71]{ib:agpic}.
Here is the passage to the sheaf in the general field case.
The split sequence of units for the dual numbers gives a
natural map from \(H^1(X,\mathcal O_X)\) to the kernel of
\(P(k[\epsilon]/(\epsilon^2))\to P(k)\). Multiplication of
\(1+\epsilon a\) adds the coefficients, and scaling \(\epsilon\)
gives the scalar action. Both vector spaces commute with field
extension. Over an algebraic closure, a class on the field or
on its dual numbers is represented by a line, by the gerbe
argument above and strict henselianity. Two lines representing
the same class are isomorphic already on these tests. Indeed,
their quotient becomes trivial after a faithfully flat extension.
The module of global sections of the quotient then becomes free
of rank one over the algebra of global functions on the
base-changed \(X\), by flat base change. It is therefore invertible
over the original algebra of global functions and its evaluation
map is an isomorphism by descent. That algebra is Artinian, so
the module is free. This proves the identification.

After passage to the algebraic closure the local dimension at
the unit is \(\dim P\), and equality with tangent dimension is
regularity there. Translations give regularity everywhere and
smoothness descends. For characteristic zero apply Cartier's
theorem \cite[Tag 047N]{picard:Stacks}.
\end{proof}

This criterion concerns a single fibre. The difference matters
for the reference to Igusa on scan~311. Grothendieck reports
a failure of flatness on the primary part in
\cite[Remark 2.9]{picard:FGA}. The marked deformations in
Theorem~\ref{igusa:flat-picard} have a specified special fibre
\((E_0\times F_0)/\langle(-1,t_P)\rangle\) with
\(0\ne P\in F_0[2](k)\) in characteristic two. Over the Artinian
local \(W(k)\)-algebras considered there their torsion Picard
scheme is finite locally free of rank eight over \(F^\vee\)
and is flat over the base. The obstruction in
Theorem~\ref{igusa:infinitesimal-obstruction} concerns the lift
of an abelian subscheme. The mention of the modular family on
the sheet does not identify a counterexample to flatness among
those deformations.

\section{Smoothness near a smooth Picard fibre}
\label{ib:variation-density}

The equality in Corollary~\ref{ib:h1-smooth} can sometimes take
the place of the vanishing of \(H^2\). The conclusion changes.
Even if the identity component varies smoothly, a line bundle of
infinite order modulo algebraic equivalence can be confined to
a special fibre. Which part of the group can one reach from the
identity?

Grothendieck treats a proper identity component in
\cite[Theorem 3.5 and Corollaries 3.6, 3.8 and 3.9,
pp.~239--241]{picard:FGA}. There are two entries numbered 3.8.
The remark concerns cohomology. The corollary concerns
\(P^\sigma\). Compare the argument by deformation in
\cite[Moduli Stacks, entries 85--88 and 91--92]{ib:agpic}.
We give a proof using the torsion points of the single smooth
fibre. Their lifts detect relations in every successive quotient
of the maximal-ideal filtration of the base.

\begin{lemma}[Flatness detected on a reduced fibre]\label{ib:dense-flat}
Let \(R\) be a noetherian local ring with residue field \(k\)
and maximal ideal \(\mathfrak m\). Let \(B\) be a noetherian
\(R\)-algebra with \(B_0=B/\mathfrak m B\) reduced.
Suppose given \(R\)-algebra maps \(B\to D_i\) with all \(D_i\)
flat over \(R\), such that the images of their special fibres
are together dense in \(\Spec B_0\). Then \(B\) is flat over
\(R\) at every point of the special fibre.
\end{lemma}

\begin{proof}
For each \(d\geq 1\) consider the surjection
\[
  (\mathfrak m^d/\mathfrak m^{d+1})\otimes_k B_0
       \longrightarrow \mathfrak m^d B/\mathfrak m^{d+1}B .
\]
For \(D_i\) in place of \(B\) this map is an isomorphism by
flatness. Expand an element of the kernel in a \(k\)-basis of
\(\mathfrak m^d/\mathfrak m^{d+1}\). Each coefficient maps to
zero in every \(D_i/\mathfrak mD_i\), hence vanishes on a dense
set and is zero by reducedness. Thus the displayed map is an
isomorphism. The successive flatness criterion
\cite[\S10.99, Lemma 10.99.9(2)]{picard:Stacks} gives flatness
of \(B/\mathfrak m^r B\) over \(R/\mathfrak m^r\) for all \(r\).

Here is the last step, as in the proof of
\cite[\S10.99, Lemma 10.99.7]{picard:Stacks}.
Let \(C=B_x\) at a point of the special fibre and take an
ideal \(J\subset R\). By flatness modulo \(\mathfrak m^r\),
an element of the kernel of \(J\otimes_R C\to C\) maps to zero in
\[
    \bigl(J/(J\cap\mathfrak m^r)\bigr)
         \otimes_{R/\mathfrak m^r}(C/\mathfrak m^r C).
\]
It thus lies in the sum of the image of
\((J\cap\mathfrak m^r)\otimes_R C\) and
\(\mathfrak m^r(J\otimes_R C)\).
By Artin--Rees this sum lies in
\(\mathfrak m^{r-c}(J\otimes_R C)\) for some fixed \(c\)
and all large \(r\). The intersection is zero by Krull's
intersection theorem for the finite module over the noetherian
local ring \(C\). The ideal criterion proves flatness.
\end{proof}

\begin{theorem}[Torsion and smoothness]\label{ib:smooth-density}
Let \(f\colon X\to S\) be proper and flat with \(S\) locally
noetherian. Suppose the fppf Picard sheaf is represented by a
scheme \(P\). Assume at \(s\in S\) that
\[
    P_s\text{ is smooth},\qquad
    P_{\bar s}^0\text{ contains no copy of }\mathbf G_a .
\]
The second condition holds in particular if \(P_s^0\) is proper.
There is an open neighbourhood \(U\) of \(s\) over which
\(P\to S\) is smooth at every point of \(P^\sigma\).
Over \(U\) the identity components form a smooth open subgroup
scheme of finite type. If \(P_s^0\) is proper and the identity
components lie in a separated open neighbourhood over the base,
this subgroup is an abelian scheme after shrinking \(U\).
\end{theorem}

\begin{proof}
Work first over \(R=\mathcal O_{S,s}\). Take any
\(x\in P_s^\sigma\). This union of components is open in the
special fibre. We may choose \(W=\Spec B\) open about \(x\) in
\(P_R\) with \(W_s\subset P_s^\sigma\), since that fibre is
closed over the local base. The algebra \(B\) is noetherian and
\(W_s\) is geometrically reduced. For every integer \(n>1\)
invertible in \(R\) the kernel \(P_R[n]\) is \'etale over \(R\),
by base change along the unit in Theorem~\ref{ib:etale-power}.
Take all affine opens of \(P_R[n]\times_{P_R} W\) for the tests
\(\Spec D_i\) of Lemma~\ref{ib:dense-flat}.

Over an algebraic closure of \(\kappa(s)\), on a component of
order \(m\) meeting \(W_{\bar s}\), take \(n>1\) divisible by
\(m\) and prime to the characteristic exponent. It is a unit in
\(R\). Lemma~\ref{ib:torsion-dense} gives density there using just
the kernels for \(n,n^2,\ldots\). Intersecting with \(W_{\bar s}\)
and projecting down gives the required density on \(W_s\).
Hence \(P\) is flat at \(x\). Smoothness there follows from
finite presentation locally and the smoothness of the fibre.

In particular the unit over \(s\) lies in the smooth locus.
Pull back that open by the unit section to get \(U\).
Proposition~\ref{ib:smooth-translate} now gives the assertion
on \(P^\sigma\) over all of \(U\). Every fibre over \(U\) is
smooth over its field by translation over the algebraic closure.
As the structural map is smooth along the identity components,
Proposition~\ref{ib:smooth-reduced} gives openness of \(P_U^0\).
The subgroup property follows on fibres and quasi-compactness
from Proposition~\ref{ib:component-order}.

For the last assertion apply
\cite[15.7.11]{ib:egaiv3} to \(P_U^0\to U\). It is separated,
of finite presentation, has geometrically connected fibres and
has a section, so the identity of \(U\) serves as the covering
in that corollary. Properness of the fibre at \(s\) therefore
gives properness over a neighbourhood. This finishes the proof.
\end{proof}

Kleiman's Proposition~5.20 \cite[pp.~47--48]{ib:kleiman}
assumes smooth neutral fibres of the same dimension and obtains
relative smoothness over a reduced base. Here the torsion kernels of invertible order
supply the information about nilpotents. No constancy
of the dimension was assumed. For the properness assertion it
suffices to have a separated open around the neutral locus,
for instance the quasi-projective open in the hypotheses of
\cite[Theorem 3.3(ii), p.~237]{picard:FGA}.
In that open the resulting inclusion is closed by properness.
If \(P\) is separated over \(S\) it is closed in \(P\) as well.
This last step uses separatedness of the target of the inclusion.

\begin{corollary}[Two consequences for the neutral group]\label{ib:smooth-thick}
With \(f,S,P\) as in Theorem~\ref{ib:smooth-density}, suppose
the neutral locus lies in a separated open over \(S\).
If \(S_0\subset S\) is defined by a nilpotent ideal and
\(P_{S_0}^0\) is an open abelian subscheme, then \(P^0\) is an
open abelian subscheme and restricts to \(P_{S_0}^0\).
If instead all residue characteristics are zero and the geometric
neutral fibres contain no \(\mathbf G_a\), then \(P^\tau\to S\)
is smooth, even without the separated neighbourhood.
\end{corollary}

\begin{proof}
In the first case every fibre of \(P\) has proper smooth
identity component, hence is smooth by geometric translation.
Apply the theorem about each point. The open subschemes agree on
overlaps since their underlying sets agree. The same argument
identifies the restriction to \(S_0\), including its scheme
structure. For the proof in characteristic zero via
the conormal module and the contrasting behaviour of a
line on a quartic see Theorem~\ref{ib:conormal-pic} and
Example~\ref{ib:quartic-line}. For the comparison over a reduced base see
\cite[More on Morphisms, entry 25]{ib:agpic}. In the
second case use Cartier's theorem on the fibres,
then \(P^\sigma=P^\tau\) and the openness of \(P^\tau\) in \(P\).
\end{proof}

The first assertion uses representability of the entire Picard
sheaf on \(S\). Grothendieck's Remark~3.7
\cite[p.~240]{picard:FGA} also addresses existence starting with
the neutral functor on the smaller base. Smoothness of an
already represented group alone does not construct such a
representative.

\subsection{Base change for the first cohomology group}

In \cite[Corollary 3.6]{picard:FGA} the tangible consequence is
a statement about coherent cohomology. Bosch, L\"utkebohmert and
Raynaud \cite[8.4, Theorem 1(a), pp.~231--232]{picard:BLR}
identify the Lie algebra under cohomological flatness in dimension
zero. We spell out the passage to the fppf sheaf in the
represented case of \cite[Moduli Stacks, entry 87]{ib:agpic},
so that there is no assumption about the Picard group of an
affine test scheme.

\begin{proposition}[Cohomology along the unit]\label{ib:lie-base}
For \(f,S,P\) as in Theorem~\ref{ib:smooth-density}, on any
open over which \(P\) is smooth along the unit there is a
canonical isomorphism
\[
  R^1 f_*\mathcal O_X
     \ \simeq\ (e^*\Omega^1_{P/S})^\vee .
\]
In particular the left side is finite locally free and commutes
with arbitrary base change on this open.
\end{proposition}

\begin{proof}
Replace \(S\) by that open. For an affine \(S\)-scheme \(T\),
write \(T[\epsilon]\) for the split square-zero thickening by
\(\mathcal O_T\). The splitting of units by pullback and the
map \(a\mapsto 1+\epsilon a\) give
\[
 \begin{aligned}
 H^1(X_T,\mathcal O_{X_T})
   &\simeq\ker\bigl(\Pic(X_{T[\epsilon]})\longrightarrow\Pic(X_T)\bigr)\\
   &\longrightarrow \ker\bigl(P(T[\epsilon])\longrightarrow P(T)\bigr).
 \end{aligned}
\]
We show that the second arrow too is an isomorphism.

Suppose a line \(L\) in the first kernel has zero relative class.
It becomes trivial after a faithfully flat affine cover of
\(T[\epsilon]\), by sheafification and local triviality of lines
from the base. Put \(A=\Gamma(X_T,\mathcal O_{X_T})\).
The algebra of global functions on \(X_{T[\epsilon]}\) is
\(A[\epsilon]\). Flat base change for sections, applied on the
cover, shows by descent that \(M=\Gamma(X_{T[\epsilon]},L)\)
is invertible over \(A[\epsilon]\) and its pullback by the map
to \(\Spec A[\epsilon]\) evaluates isomorphically onto \(L\).
The reduction of \(M\) is free. Indeed pull the evaluation back
to \(X_T\) and take sections. For a finite projective \(A\)-module
this recovers the module, by taking a direct summand of a finite
free module, and \(L|_{X_T}\) is trivial. Lifting a generator
now trivializes \(M\) over \(A[\epsilon]\) and hence \(L\).
This proves injectivity.

Conversely, take a section of the second kernel. As in the
proof of Theorem~\ref{ib:relative-smooth} it is represented by
a line \'etale locally on \(T[\epsilon]\). We may use the split
extensions \(T_i[\epsilon]\) of affine \'etale tests over \(T\),
by invariance of the \'etale site under nilpotent thickenings.
On \(X_{T_i[\epsilon]}\) tensor such a line by the inverse of
the pullback of its own reduction. This leaves its relative class
unchanged and puts it in the first kernel. The resulting classes
in \(H^1(X_{T_i},\mathcal O)\) agree on overlaps by injectivity.
They descend, since flat base change identifies these groups
with the sections of the pullback of
\(R^1 f_{T,*}\mathcal O_{X_T}\). This proves surjectivity.

The construction is natural in affine \(T\) and linear by scaling
\(\epsilon\). The second kernel is the space of sections on \(T\)
of the dual of the pullback of \(e^*\Omega^1_{P/S}\). This module
of differentials along the unit is finite locally free by
smoothness. The first group is
\(\Gamma(T,R^1 f_{T,*}\mathcal O_{X_T})\) by affineness.
Taking open affines first on \(S\), then on an arbitrary base
change, gives the assertion. Naturality identifies the comparison
with the usual pullback map on cohomology.
\end{proof}

\subsection{The mixed obstruction in the deformation argument}

One can now see where the same \(H^1\) enters the proof sketched
in \cite[pp.~239--240]{picard:FGA}. Consider a small extension
of Artinian local rings \(B\to A\) with kernel \(I\) annihilated
by the maximal ideal and residue field \(k\). Let \(X_B/B\)
be proper and flat with a section and universally only base
functions. Suppose its neutral Picard scheme over \(A\) is an
abelian scheme \(G_A\). Take a Poincar\'e line on
\(X_A\times_A G_A\) trivial on both axes. Denote the
special fibres by \(X_0,G_0\). For a chosen abelian lift of
\(G_A\), the obstruction for the line is in
\(H^2(X_0\times_k G_0,\mathcal O)\otimes_k I\).
It restricts to zero on the two axes, where the line lifts
trivially. By K\"unneth the remaining summand is
\[
 H^1(X_0,\mathcal O)\otimes_k H^1(G_0,\mathcal O)\otimes_k I
       \simeq H^1(G_0,\mathcal T_{G_0/k})\otimes_k I .
\]
Here the tangent bundle is trivialized by translation and the
differential of the classifying map \(G_0\to P_k\) at zero is
the identification in Corollary~\ref{ib:h1-smooth}.
See \cite[Tags 0C6R and 0BED]{picard:Stacks} for the two
cohomological calculations.

The effect of changing a lift is essential to this identification
\cite[Moduli Stacks, entry 85]{ib:agpic}.
On affine overlaps in \(G_0\) the gluing changes by \(1+v_{ij}\),
where \(v_{ij}\) is a \(k\)-derivation with values in
\(\mathcal O_{G_0}\otimes_k I\). On a cover trivializing the line,
a transition function \(u\) becomes \(u+v_{ij}(u)\).
The ratio contributes \(v_{ij}(u)/u\) in additive notation.
On the \(X_0\) factor these ratios represent the derivative of
the classified line in the direction \(v_{ij}\). Indeed this is
the split-units calculation above with the two pullbacks differing
by that derivation. Translating the tangent spaces to zero thus
sends the cocycle \(v_{ij}\) to its own class in the mixed
summand, up to reversing all the gluing maps. Consequently if
one can vary the abelian lift by every class in the right-hand
space, precisely one change of deformation class cancels the
obstruction. This is the use of unobstructed deformation of the
abelian scheme in Grothendieck's sketch. Local representatives
of a Picard class alone do not supply a global normalized line
on the product. The proof by torsion in
Theorem~\ref{ib:smooth-density} requires neither a choice of
such a line nor a choice of abelian lift.

\section{Torsion in the N\'eron--Severi group}
\label{ib:variation-ns}

The last paragraph of \cite[\S3, Remark 3.10, p.~241]{picard:FGA}
asks how to count torsion in a family. On a geometric fibre
over an algebraically closed field \(k\) put
\[
  A=(P^0_{\bar s})_{\mathrm{red}},\qquad
  C=\NS(X_{\bar s})_{\mathrm{tors}}
     =P^\tau_{\bar s}(k)/P^0_{\bar s}(k).
\]
When \(P^\tau_{\bar s}\) is proper, \(A\) is an abelian variety.
The finite quotient group scheme \(P^\tau_{\bar s}/A\) has
geometric points \(C\). Indeed \(A(k)=P^0_{\bar s}(k)\) and
every nonempty fibre of the quotient map has a \(k\)-point.
Its length also counts the infinitesimal neighbourhood of each
point. For a finite group scheme over \(k\) the length is the
number of points times the length at the identity, by translation.
This separates the two questions even when \(A=0\).

\begin{theorem}[Torsion of invertible order]\label{ib:ns-invertible}
Let \(S\) be connected and locally noetherian, \(X\to S\)
proper and flat, \(P\) its fppf Picard scheme. Suppose
\(P^\tau\) is proper over \(S\). For any prime \(q\) invertible
on \(S\), the abstract isomorphism type of the \(q\)-primary
part of \(\NS(X_{\bar s})_{\mathrm{tors}}\) is independent of
the geometric point \(\bar s\). If all residue characteristics
are zero the same holds for the entire torsion subgroup.
\end{theorem}

\begin{proof}
We use the kernel calculation of
\cite[Moduli Stacks, entry 93]{ib:agpic}, implementing
Grothendieck's suggestion to apply his Theorem~2.5 directly.
For each \(m\geq1\), multiplication by \(q^m\) on \(P^\tau\)
is \'etale by Theorem~\ref{ib:etale-power} and openness of
\(P^\tau\) in \(P\). Its graph is closed since the target is
separated, and projection from the product to the target is
proper since the source is proper. Thus this multiplication
is proper and \'etale, hence finite \'etale. Its kernel \(K_m\)
is finite \'etale of constant rank \(r_m\) on \(S\).
Set \(r_0=1\).

On a geometric fibre the group \(C\) is finite since the proper
scheme \(P^\tau_{\bar s}\) has finitely many components. There
is an exact sequence of abstract groups
\[
  0\longrightarrow A(k)[q^m]\longrightarrow K_m(k)
       \longrightarrow C[q^m]\longrightarrow 0 .
\]
Indeed if \(y\) represents a component killed by \(q^m\),
then \(q^m y\) lies in \(A(k)\). Choose \(z\in A(k)\) with
\(q^m z=q^m y\). The representative \(y-z\) belongs to the
kernel. Divisibility and the number of torsion points of \(A\)
follow from \cite[Tag 03RP]{picard:Stacks}. Thus for \(g=\dim A\)
we have
\[
                r_m=q^{2mg}\,\# C[q^m].
\]
The rank here counts geometric points because \(K_m\) is
\'etale. No smoothness of \(P^0_{\bar s}\) was used.

Compare two fibres. For \(m\) large enough to kill both primary
parts by \(q^m\), the quotient \(r_{m+1}/r_m\) gives \(q^{2g}\)
in both. Hence \(g\) is the same. Write the primary part as a
sum of cyclic groups of orders \(q^{a_i}\), \(a_i>0\). For
every \(m\geq1\) the formula now gives
\[
 \log_q(r_m/r_{m-1})-2g
    =\sum_i\bigl(\min(m,a_i)-\min(m-1,a_i)\bigr)
    =\#\{i\mid a_i\geq m\}.
\]
Successive differences recover the multiplicity of each
exponent. In residue characteristic zero one may repeat the
argument at every prime and take the primary decomposition.
\end{proof}

The proof compares isomorphism types. It provides no distinguished
identification of the groups at two points. In the first sentence
of Remark~3.10 Grothendieck assumes the whole Picard scheme
proper. The second sentence uses properness of \(P^\tau\),
which suffices throughout the proof above. For example, for
the projective line the component of degree zero is the whole
torsion locus and is a copy of the base. The other components,
one for every nonzero degree, prevent the full Picard scheme
from being quasi-compact over any nonempty affine base.

For the residue prime \(p\), even on an abelian variety the
kernel of \([p^m]\) has length \(p^{2mg}\) while its group of
points has order \(p^{mf}\) for the \(p\)-rank \(f\)
\cite[Tag 03RP(5)--(8)]{picard:Stacks}. Thus the step from
rank to points has lost its justification. The two questions
in Remark~3.10 concern the group of points of the component
quotient and the length of the quotient by the reduced neutral
abelian variety. The failure of the counting argument does not
by itself decide either of them. Theorem~\ref{ib:vertical-two}
and Proposition~\ref{ib:vertical-primary} below give the
two fibre calculations. The comparison following the latter
also treats a finite flat torsion group.

\section{Two degrees on a reducible conic}
\label{ib:variation-conic}

On \cite[scans 214--219, folios 213--218]{ib:montpellier57}
Grothendieck first computes the possible extensions of a line
bundle. The reasoning from the putative local ring of a Picard
point is crossed out on scan~218. The negative in Lemma~f on
scan~217 is cancelled. In its place the last two sheets describe
a gluing and end by anticipating that it represents the functor.
The point of the example is that uniqueness over a local base
with a \emph{specified special value} is compatible with many
extensions of the \emph{same generic value}. We follow the
divisors on these sheets, the trait calculations of
\cite[Remark 3.2]{ib:fga232},
\cite[Moduli Stacks, entry 115]{ib:agpic} and
\cite[\emph{The two degrees on a reducible conic}]{ib:booki}
and the proof on variable bases in
\cite[Example 4.14, pp.~31--33]{ib:kleiman}. For the readings
of the cancelled argument and of the restriction maps see
\cite[scans 214--219, S214--S218]{ib:57-cones} and
\cite[items 632--633]{ib:second-picard}.

\subsection{The vertical divisor and the two sections}

Let \(k\) be any field, \(S=\Spec k[t]\), \(U=D(t)\),
\(o=V(t)\), and let
\[
           X=V(xy-tz^2)\subset\mathbf P^2_S,\qquad
           f\colon X\longrightarrow S .
\]
The polynomial is primitive and linear in \(x\) over
\(k[t,y,z]\), hence prime. In particular its quotient ring is
torsion free over \(k[t]\), giving flatness by localization and
taking the degree-zero part. The partial derivatives in \(x,y,t\)
are \(y,x,-z^2\), so any singularity of the affine hypersurface
is on \(x=y=z=0\), outside the projective charts. This explains
the exception at the augmentation locus in Lemma~a. In the
affine cone the locus runs over the whole \(t\)-line. The
total space \(X\) is regular, including at the point where
\(f\) fails to be smooth.

Over \(U\) the map
\([u:v]\mapsto [u^2:tv^2:uv]\) identifies
\(\mathbf P^1_U\) with \(X_U\) by the quadratic Veronese
embedding and a change of coordinates. Over \(o\) let
\(Y_1=V(y)\), \(Y_2=V(x)\) in the special plane. They are
lines meeting at \(p=[0:0:1]\). The sequence
\[
  0\longrightarrow\mathcal O_{X_o}
   \longrightarrow\mathcal O_{Y_1}\oplus\mathcal O_{Y_2}
   \xrightarrow{\mathrm{difference\ at\ }p} k(p)
   \longrightarrow0
\]
gives \(h^0=1,\ h^1=0\), as on all the other fibres.
The same is true after field extension. A line on the special
fibre is determined by its two degrees. The scalar identifying
the fibres at \(p\) can be absorbed in one of the two
trivializations there. This is the tree case of the normalization
calculation in \S\ref{ib:curve-normalization}.

Near their intersection, on the chart \(z=1\), the two divisors have equations \(y=0\)
and \(x=0\) in the regular plane \(xy=t\). Thus each cuts a
simple point on the other. The sum is \(\operatorname{div}(t)\).
The two sections \(s_1=[1:t:1]\) and \(s_2=[t:1:1]\) land
in the smooth locus. Each is a Cartier divisor there and is
closed in \(X\). The restrictions of the four divisor classes
are consequently
\[
\begin{array}{c|rr|r}
 &\deg_{Y_1}&\deg_{Y_2}&\deg_{X_\eta}\\ \hline
 Y_1&-1& 1&0\\
 Y_2& 1&-1&0\\
 s_1& 1& 0&1\\
 s_2& 0& 1&1
\end{array}
\]
where \(\eta\) is the generic point. In particular the
self-restriction in Lemma~d on scan~215 has degree \(-1\),
as in its statement. The positive \(1\) at the end of the
calculation would give the degree on the other component.
The two sections constructed on scan~216 give the classes
required in Lemma~c. The table keeps their classes distinct
from the vertical ones.

There is a split exact sequence
\[
   0\longrightarrow\mathbf Z\xrightarrow{1\mapsto[Y_1]}
     \Pic(X)\xrightarrow{\deg_\eta}\mathbf Z\longrightarrow0 .
\]
Indeed \(\Pic(X_U)=\mathbf Z\) since \(k[t,t^{-1}]\) is
principal, and \(s_1\) gives degree one. A trivialization on
\(X_U\) gives a rational section with divisor supported on
\(Y_1\cup Y_2\). The divisors \(Y_1,Y_2\) have opposite classes
and the table shows that \([Y_1]\) has infinite order.
The restriction in the kernel calculation on scan~217 thus has
target \(\Pic(X_U)\). The group \(\Pic(U)\) itself is zero.
The two vectors \((-1,1),(1,0)\) give a basis of
\(\mathbf Z^2\), so restriction \(\Pic(X)\to\Pic(X_o)\)
is an isomorphism, and the degree away from \(o\) is the sum.

\subsection{The gluing on every test scheme}

\begin{proposition}[The split conic]\label{ib:split-conic}
For each \(d\in\mathbf Z\), take copies \(S_{a,b}\) of \(S\)
indexed by the pairs with \(a+b=d\). Identify any two distinct
copies along \(U\) by the identity. Write \(P_d\) for the result.
Then the fppf Picard sheaf of \(X/S\) is represented by
\[
                      P=\coprod_{d\in\mathbf Z}P_d .
\]
Addition on charts adds degree pairs. For every local
\(k[t]\)-algebra \(A\) with closed point \(u\) of \(\Spec A\),
restriction from \(\Pic(X_A)\) to \(\Pic(X_u)\) is bijective.
\end{proposition}

\begin{proof}
On \(S_{a,b}\) take the class of
\(L_{a,b}=\mathcal O_X(a s_1+b s_2)\).
These classes agree on \(U\) for fixed sum, so give a map
from the displayed scheme to the Picard sheaf. It suffices to
prove local existence and uniqueness of a preimage. Any
relative class over \(T\to S\) has a representative \(L\)
after an fppf cover. At a point \(u\in T\) over \(o\) take the
two degrees of \(L_u\). Over \(U\) choose any pair with the
required sum. The line
\[
                     M=L\otimes L_{a,b,T}^{-1}
\]
is trivial on \(X_u\).

Near \(u\) the pushforward of \(M\) is a line and commutes
with base change, and its evaluation is an isomorphism.
Indeed the fibre has \(H^1(M_u)=0\) and \(H^0(M_u)=\kappa(u)\).
In the cohomology and base change calculation
\cite[III.7.7.5 and 7.7.10]{ib:ega32} one may split off the
surjective differential onto the last term of the two-term
complex for the curve. Evaluation is then an isomorphism on
the fibre. Remove from \(T\) the \emph{image} of its failure
locus, closed by properness. For an arbitrary affine test one
can first descend \(L\), its inverse and their identification
under tensor product to a finitely generated \(k[t]\)-subalgebra
of its ring. At the image of \(u\) the same fibre calculation
holds by field extension, and the resulting neighbourhood pulls
back. This proves the assertion even for nonreduced tests.

Consequently a neighbourhood of \(u\) maps to \(S_{a,b}\)
with the prescribed relative class. Two such choices at a point
over \(o\) have the same pair by the fibre calculation. At
a point over \(U\) they have the same sum and the charts are
identified. This proves uniqueness of the maps on a neighbourhood
of every point, since each chart maps isomorphically to \(S\).
The local maps descend and give the claimed representation.
Tensor product proves the rule for addition.

If \(T=\Spec A\) is local, the neighbourhood just constructed
for an actual line at the closed point is all of \(T\).
The line from the base is free. Every possible special value
occurs by the same \(L_{a,b}\), proving the last assertion.
\end{proof}

In particular the map \((*)\) of scan~214 must have units
also on the right to yield the groups of Corollary~4. With
the additive structure sheaf printed in the transcription
the target is zero. With units it is \(\mathbf Z^2\) over
\(o\) and \(\mathbf Z\) elsewhere, and the conclusion of
Lemma~e on scan~217 needs neither regularity nor completeness
of the local base in this example. Distinct indices in the
gluing on scan~218 have intersection \(U\). For identical
indices the intersection is the entire chart.

\subsection{Which components are of finite type?}

The opening of \cite[\S4, pp.~241--242]{picard:FGA} returns
to the conic. On the special fibre twisting the normalization
sequence by \(L_{a,b}(m)\) gives
\[
               \chi=(a+m+1)+(b+m+1)-1=2m+d+1 .
\]
On every smooth fibre the hyperplane has degree two and the
same polynomial results. Hence the locus of that polynomial
is exactly \(P_d\), an irreducible scheme since every chart
has the same dense open \(U\). It is a connected component
of \(P\). The chart cover has no finite subcover, since each
origin lies on only one chart. In particular the closure of
a single generic point is not quasi-compact
\cite[Moduli Stacks, entry 95]{ib:agpic}.
For the variant with two \emph{disjoint} lines in
\cite[Example 6.23]{ib:kleiman} there is no subtraction at
a node, so the constant term is \(d+2\). The same failure of
boundedness holds for a fixed sum.

In the split conic both geometric component groups are torsion
free, and the Picard scheme is \'etale, chart by chart. Thus
\[
            P^\tau=P^0=S_{0,0}\ \subsetneq\ P_{d=0}.
\]
The left side is an open abelian subscheme of relative dimension
zero, proper over \(S\). Its image in \(P\) is not closed,
since its closure is \(P_{d=0}\). This is the separatedness
issue following Theorem~\ref{ib:smooth-density} and in
\cite[Remark 1.9]{picard:FGA}. In the convention requiring a
\emph{closed} subgroup in the full group
\cite[Moduli Stacks, entries 76, 78 and 86]{ib:agpic}, even a
quasi-projective neighbourhood of the neutral locus does not
suffice for that conclusion. Here the neighbourhood can be
\(S_{0,0}\) itself, while the required support is not closed.
The map \(f\) even has universal equality of functions with
the base, by the calculation of \(H^0,H^1\) above.

On \cite[scans 309(a)--(a$''$) and 310(8)]{ib:montpellier57}
the first two questions have the letter \(X\). We read it
there for the space under study, as in
\cite[S16--S18 and S32]{ib:57-pinch}. A proper source over
a noetherian base would itself be noetherian. The conic gives
negative answers for a disjoint decomposition of the Picard
scheme into finite type opens, quasi-compactness of closures,
and closedness of \(P^\tau\) without further hypotheses.
It also distinguishes two readings of (8)
\cite[Part E, discussion of scans 309--310]{ib:picard-study}.
The opens \(P_d\) are stable under \(P^\tau\). Stability
alone does not assert that a piece is one orbit. Here there
is no partition into open copies of \(P^\tau\), or even into
open \(P^\tau\)-torsors over \(S\). Each such torsor would
be \(S\), since the group is trivial. A partition into opens
cannot split the connected \(P_d\).

\begin{proposition}[The implications on scan 309]\label{ib:conic-closure}
For a commutative group scheme \(G\) locally of finite type
over a noetherian \(S\), a disjoint union decomposition into
open subschemes of finite type implies quasi-compactness of the
closure of every quasi-compact subset. It suffices to test
closures of points. Either closure condition implies closedness
of \(G^\tau\).
\end{proposition}

\begin{proof}
A quasi-compact subset lies in finitely many of the open and
closed pieces, whose union is noetherian and closed. For the
point test, cover a quasi-compact subset by finitely many
noetherian affine opens. Its closure in their union has
finitely many irreducible components. The closure in \(G\)
is the union of the closures in \(G\) of their generic points.

Suppose now that \(x\) lies in the closure of \(G^\tau\).
Since \(G^\tau\) is open and \(G\) locally noetherian, \(x\)
is a specialization of a point \(y\in G^\tau\). Indeed one
can use the generic points of the finitely many components
meeting this open in an affine neighbourhood of \(x\).
All multiples of \(y\) lie in the image of finitely many
geometric components of its fibre. Each of these is
quasi-compact, being a translate of the neutral component.
Take the union \(Z\) of the closures in \(G\) of these images,
with its reduced structure. It is quasi-compact by hypothesis. Every multiple of \(x\)
lies in \(Z\) by continuity. The scheme \(Z\) is of finite
type over \(S\), so its geometric fibre at the image of \(x\)
meets only finitely many components of the geometric group.
Apply this to the multiples of one geometric lift of \(x\).
Two have the same component, hence their difference belongs
to the neutral component. This proves \(x\in G^\tau\).
\end{proof}

For a projective flat family with geometrically integral fibres
over a noetherian base, use a single relative very ample line.
The open and closed Hilbert-polynomial loci of the Picard scheme
are then of finite type \cite[Theorem 6.20]{ib:kleiman}.
Each connected component is closed in one of these loci and open
by local noetherianity \cite[Corollary 6.25]{ib:kleiman}.
This is the positive side of the question raised in
\cite[Remark 3.3]{ib:fga232}. The erratum
\cite[p.~303]{ib:fga232err} credits Mumford. Grothendieck
distinguishes the use of all coefficients from a bound on
just two, and discusses the depth condition in the argument,
in \cite[pp.~304 and 306]{ib:fga236err}. The global choice
of polarization in this reasoning matters
\cite[Remark 6.26]{ib:kleiman}. The conic has such a choice and
exhibits the role of irreducibility. For the opposite change of
degrees, in which some generic classes cease to extend, see the
quadric of Example~\ref{ib:cone-rulings}.

\begin{example}[An infinite orbit on a product of elliptic curves]\label{ib:conic-orbit}
The first implication of Proposition~\ref{ib:conic-closure}
cannot be reversed, even for an abelian scheme. We give the
gluing in \cite[Remark 3.3, pp.~149--150]{ib:fga232} and
\cite[Moduli Stacks, entry 116]{ib:agpic}.

Let \(E\) be an elliptic curve over an algebraically closed
field. Put \(A=E\times E\) and \(u(x,y)=(x,y+x)\).
If \(D=E\times\{0\}\), then \((u^n)^*D\) is the graph of
\([-n]\). Its intersection with \(D\) has degree \(n^2\)
for \(n\ne0\), since the scheme intersection is \(E[n]\).
This computation includes inseparable multiplication. The
self-intersection of \(D\) is zero by translation. Hence no
nonzero power fixes the numerical class of \(D\). Applying
the inverse of either power shows that all orbit classes are
distinct, including the ones indexed by \(n\) and \(-n\),
which the single number \(n^2\) cannot distinguish.

Take for \(S\) two smooth irreducible curves meeting transversally
in two points \(a,b\), for instance a line and a smooth conic
with two distinct intersections. Set \(V=S-\{a\}\) and
\(W=S-\{b\}\). They are connected, whereas \(V\cap W\)
has two connected components. Glue the constant family with
fibre \(A\) over \(V\) and \(W\) by the identity on the first
component and \(u\) on the other. The result is a proper smooth
group scheme \(X\) with geometrically connected fibres, projective
on the two opens. Its Picard scheme is obtained by the dual
gluing, using pullback in the opposite direction.

Consider the open and closed union of fibre components indexed
by the orbit of \([D]\). On the two opens the \(n\)-th component
has coordinates \(M\in\Pic^0_{A/k}\) via
\[
                    M\longmapsto (u^n)^*(\mathcal O_A(D)\otimes M).
\]
Choose the direction of the gluing of Picard schemes so that
the transition is \(u^*\). The overlap maps in these coordinates
are \((n,M)\mapsto(n,M)\) and \((n,M)\mapsto(n+1,M)\).
Thus the orbit piece is \(Z\times_k\Pic^0_{A/k}\), where
\(Z\) glues integer-indexed copies of \(V,W\) by the two
indicated index maps. Starting at an index over \(V\) and
crossing the two overlap components successively reaches the
next index. This proves connectedness, since each copy of
\(V\) or \(W\) times \(\Pic^0_{A/k}\) is connected. The orbit
piece is therefore a connected component. Its fibre over
\(a\) has infinitely many open and closed copies of
\(\Pic^0_{A/k}\), ruling out finite type.

On each of \(V,W\), however, any point lies in an open and
closed piece of finite type, a fixed Picard component times the
base open. To compute the closure of a point in the whole
scheme, restrict it to the two opens. On each one the
intersection is empty if the point is absent, and otherwise
is the closure there. It is quasi-compact in both cases,
hence so is the global closure. The point test proves the
assertion about all quasi-compact subsets. This example also
shows why taking the connected component does not commute
with restricting to a base open.
\end{example}

\section{The numerical sheaf and its diagonal}
\label{ib:variation-quotient}

In the construction on \cite[scans 275--277]{ib:montpellier57}
a multiple of a numerically trivial class on a fibre can be
deformed to zero. This removes the torsion in the component
group. Over an algebraically closed field the quotient on
points for proper \(X\) is
\[
  \Pic(X)/P^\tau(k)
       =\NS(X)/\NS(X)_{\mathrm{tors}} .
\]
For the degree criterion see \cite[XIII, Theorem 4.6]{ib:sga6}
and the boundedness argument in \S\ref{ib:numerical} in the
projective case. The distinction from quotienting by the neutral
group matters precisely when the group \(C\) of
\S\ref{ib:variation-ns} is nonzero
\cite[P04--P06]{ib:57-pinch}. The construction recurs on
scans~309(b) and 310(9). For the modern term \emph{numerical
sheaf} we follow Laurent and Schr\"oer
\cite[\S3]{picard:LaurentSchroer}. A numerical class in this
group need not be ample.

\subsection{From classes to cosets}

Write \(P\) for the fppf Picard sheaf, \(H=P^\tau\) for the
subsheaf defined by the geometric fibre condition and \(Q=P/H\)
for the fppf quotient. There are two operations on scan~275.
First take classes modulo the ones satisfying that condition.
A surjective base change detects the condition, since every
geometric fibre can be tested after a further algebraically
closed field extension and the neutral component commutes with
such extension. Thus the map on these presheaf quotients is
injective for a surjective base change. Next sheafify. Now a
class can be given by lines after an fppf cover whose two
pullbacks differ by a fibrewise numerically trivial line.
There is no requirement that the lines themselves descend.
This gives \(Q\), since every section of \(P\) is locally a
line class and the criterion on their differences is local
\cite[\emph{A polarization and the line which induces it}]{ib:booki}.

Suppose \(H\subset P\) is an open immersion of algebraic spaces.
For \(c\in Q(T)\), its inverse image \(P_c\) in \(P_T\) is
a translate of \(H_T\) locally for the fppf topology. Thus it
is an open subspace by descent, with simply transitive
\(H_T\)-action, locally trivial for that topology. Conversely
such a subspace gives a section of \(Q\), by taking the images
of local sections, which agree on overlaps. It is a trivial
torsor exactly when \(c\) lifts to \(P(T)\). The ambient space
for the translates on scan~276 has to be \(P_T\). A nonzero
coset cannot be contained in \(H_T\). Even for a projective
line the degree-one and degree-zero copies of the base are
disjoint.

\begin{proposition}[The quotient under flatness]\label{ib:num-quotient}
Suppose \(P\) is a commutative group algebraic space locally
of finite presentation over a scheme \(S\), and \(H\) an open
subgroup flat over \(S\). The fppf quotient \(Q\) is an
unramified algebraic space locally of finite presentation over
\(S\), and \(P\to Q\) is an fppf \(H\)-torsor. The quotient is
separated over \(S\) if and only if \(H\) is closed in \(P\).
In this case \(Q\) is a scheme.
\end{proposition}

\begin{proof}
This is the argument of Laurent and Schr\"oer
\cite[Lemma 1.1, Proposition 1.2 and Theorem 3.1]{picard:LaurentSchroer}
with the closed case as in \cite[Part E, H6]{ib:picard-study}.
The translations give a free action and \(H\to S\) is flat
and locally of finite presentation. The theorem on free
actions \cite[Tag 06PH]{picard:Stacks} gives the quotient as
an algebraic space and the asserted torsor. Local finite
presentation of \(Q\to S\) descends on the source
\cite[\S74.16, Lemma 74.16.1]{picard:Stacks}.
Under \(P\times_S P\to Q\times_S Q\) the inverse image of
the diagonal is the inverse image of \(H\) by the difference
map
\[
          P\times_S P\longrightarrow P,\qquad
                   (x,y)\longmapsto x-y.
\]
It is open, hence the diagonal is open by fppf descent of
open immersions. This gives unramifiedness. If \(H\) is
closed, the same descent gives a closed immersion. Conversely
pull that relation back by \(x\mapsto(x,0)\) to recover \(H\).
Finally an unramified morphism is locally quasi-finite. A
separated locally quasi-finite algebraic space over a scheme
is a scheme \cite[Tag 0418]{picard:Stacks}.
\end{proof}

This proves the assertion under flatness and closedness at the
end of scan~277 when the Picard sheaf is an algebraic space
locally of finite presentation. In particular the assertion
applies to a proper flat morphism of finite presentation
cohomologically flat in degree zero with flat closed \(P^\tau\)
\cite[Theorems 2.1 and 3.1]{picard:LaurentSchroer}.
One can even dispense with a scheme representing all of \(P\)
in the proof. Starting without any such algebraicity input is a
further question on the sheet.

The margin of scan~276 asks about finite type. Only local
finite presentation of the flat group is needed for the
torsor assertion. The map \(P\to Q\) is of finite type if
\(H\to S\) is of finite type, by descent from the trivial
torsor. Conversely pull it back along the identity. More
generally a surjective flat homomorphism locally of finite
presentation with kernel \(H\) already represents the sheaf
quotient by its target, since it is an epimorphism locally for
the fppf topology and the relation is the one in the proof.

In Corollary~2 on scan~277 the group \(P\) is exhausted by
increasing \(H\)-stable quasi-projective opens and \(H\) is
proper and flat. In particular \(P\) is separated, since the
products of each open with itself cover \(P\times_S P\)
and the diagonal is closed on each. Properness makes the
inclusion of \(H\) closed by the graph argument. The proposition
therefore gives a separated unramified scheme. This supplies
the quotient step used for pullback between normal families in
\cite[Part E, Theorem H11.N]{ib:picard-study}, on the open
where the numerical subgroups are proper and flat and both
Picard groups are separated. Proper neutral
fibres and torsion-free geometric N\'eron--Severi groups alone
give no such separatedness argument, as the split conic shows.

Over a field, \(P^\tau\) is an open and closed subgroup, and
the quotient is a separated \'etale group scheme. After passage
to an algebraic closure, its geometric points give the free
abelian group in the opening formula. To see the surjectivity
on points, a fibre of the torsor over such a point has a
section after a nonempty fppf cover of the field and the
cover itself has a rational point. Over the original field one
must retain the action of the absolute Galois group. The
assertion does not identify rational points of an arbitrary
sheaf quotient with the quotient of rational points.

\subsection{Exchanging the components}

\begin{example}[Mumford's conic and the quotient]\label{ib:nonsplit-conic}
Let \(k\) have characteristic different from two and take a
nonsquare \(a\in k^*\). Over \(S=\Spec k[[t]]\) take
\[
            X=V(x^2-a y^2-tz^2)\subset \mathbf P^2_S .
\]
Then \(P\) is an algebraic space, \(P^\tau\) is the trivial
group \(S\), and \(Q=P/P^\tau\) is not a scheme.
\end{example}

\begin{proof}
The real case with \(a=-1\) is Mumford's example, reported
in \cite[\S0(a), p.~221]{picard:FGA} and proved in
\cite[Example 4.14]{ib:kleiman}. For the quadratic extension
and the application to the quotient see
\cite[Moduli Stacks, entry 72]{ib:agpic},
\cite[Part E, Theorem E4.Q]{ib:picard-study} and
\cite[\emph{Eight ways numerical classes can vary}]{ib:booki}.

Put \(k'=k(\sqrt a)\). Over the finite \'etale cover
\(S'=\Spec k'[[t]]\) change coordinates to
\(u=x+\sqrt a\, y,\ v=x-\sqrt a\, y\). We obtain
\(uv=tz^2\), the base change of the split conic of
Proposition~\ref{ib:split-conic}. This also proves flatness
and geometric reducedness of all fibres. The representing
scheme over \(S'\) has descent datum exchanging the two
entries of the degree pair. This follows by restriction to
the two lines, which the involution exchanges. Descent along
this single fppf cover is effective for algebraic spaces
\cite[Tag 0ADV(1)]{picard:Stacks}. The descended space
represents the prescribed Picard sheaf since the fppf
Picard sheaf commutes with base change.

Take the origins of the charts indexed by \((1,-1)\)
and \((-1,1)\). They have the same image downstairs. If
that image had an affine open neighbourhood, its pullback
by the finite cover would be affine and contain both
origins. The two chart sections over the local scheme \(S'\)
would both factor through this affine, since each does so
at the closed point. They agree at the generic point, so
separatedness of the affine over \(S'\) and reducedness of
the trait force equality. Their special values are distinct.

The equality \(P^\tau_{S'}=S'_{0,0}\) as schemes descends
to \(P^\tau=S\). Hence taking the quotient leaves \(P\)
unchanged. Its identity is open and fails to be closed,
as is already seen on \(S'\).
\end{proof}

Thus flatness of the numerical subgroup alone does not force
a scheme quotient on scan~309(b). The example has a reducible
geometric special fibre. It leaves intact the closed-subgroup
criterion on scan~277, and it does not address the additional
requirement that the full Picard sheaf itself be a scheme.

\subsection{Ample classes and their rays}
\label{ib:ample-classes}

On \cite[scans 279--281, folios 278--280]{ib:montpellier57}
Grothendieck returns to the quotient for a projective flat
family \(f:X\to S\) over a locally noetherian base, with
\(f_*\OO_X=\OO_S\) universally and with Picard scheme \(P\).
We take the condition on functions in this universal sense
throughout this discussion. The margin about Matsusaka
questions the need for some of the hypotheses. The cancellations
in the text separate two operations
\cite[P07--P08, S06]{ib:57-pinch},
\cite[items 205 and 209]{ib:second-picard}.
The notation for polarization gives way in several places to
that for a N\'eron class. The old terminology survives in the
descent argument. Relative ampleness enters separately at the
foot of scan~280.

In modern notation the two groups on a test scheme \(T\) are
\[
  \operatorname{N\acute er}'(X_T/T)
    =\operatorname{im}\bigl(\Pic(X_T)\longrightarrow Q(T)\bigr),
  \qquad
  \operatorname{N\acute er}''(X_T/T)=Q(T).
\]
Here we use fppf descent. For covers of locally noetherian
schemes, flat maps of finite type as on the sheet are locally
of finite presentation. Both groups carry disjoint unions of
tests to products. There is an injection
\[
  Q(T)\hookrightarrow
     \prod_{t\in T}\NS(X_{\bar t})/\NS(X_{\bar t})_{\rm tors}
\]
with one algebraic closure chosen at each point. Indeed a
section vanishing on these fibres lifts locally to lines, and
each lift satisfies precisely the defining condition for \(H\).
In particular \(Q(T)\) is torsion-free. The equality test on
the fibre product of the two covers on scan~280 follows as
well. One compares the two lines there modulo \(H\), even
when neither line comes with descent isomorphisms.

For the scheme interpretation of scan~280, keep the flatness
hypothesis on \(H\). If \(P\) is separated over \(S\) and
\(H\) is proper over \(S\), the graph argument above gives
closedness, so Proposition~\ref{ib:num-quotient} applies.
Properness of \(H\) alone cannot supply its flatness
(Theorem~\ref{ib:vertical-two}).

\begin{proposition}[The ample locus]\label{ib:ample-locus}
A section \(a\in Q(T)\) has a largest open of \(T\) on which
it is locally represented in the fppf topology by relatively
ample lines. This open commutes with every change of test
scheme. It consists of the points where one, equivalently
every, geometric representative is ample. Thus the positive
part \(Q^+\) on scan~281 is open in \(Q\), with inverse
image \(P^+\) in \(P\). The map \(P^+\to Q^+\) is an
epimorphism of sheaves.
\end{proposition}

\begin{proof}
First work over an algebraically closed field. Let \(A\)
be ample and let \(M\) have class in \(H\). Grothendieck's
argument in \cite[(viii) d]{ib:fga236err} uses the boundedness
of all powers of \(M\). Indeed \(H\) is quasi-compact by
Corollary~\ref{ib:bound-tau}. Take a finite family of affine
fppf charts covering it, carrying lines \(B\) representing
the tautological Picard class. Such charts exist by
sheafification and openness of flat maps locally of finite
presentation. On each chart \(A^n\otimes B\) is relatively
very ample for all sufficiently large \(n\), by
\cite[II, 4.6.11--12]{ib:ega2}. Use a common bound. For
each such \(n\), specialize at a point above the class of
\(M^n\). One may take a rational point since the ground field
is algebraically closed. Hence \((A\otimes M)^n\) is very
ample, proving ampleness of \(A\otimes M\).

For a line \(L\) on a proper scheme of finite presentation
over \(T\), the locus of ampleness on the fibres is open
and \(L\) is relatively ample there
\cite[III, 4.7.1]{ib:ega31},
\cite[IV, 9.6.4--5]{ib:egaiv3}.
Recall how the argument passes from a single fibre to a
neighbourhood. For a noetherian local base with maximal ideal
\(\mathfrak m\) and ample closed-fibre restriction, take a
coherent \(F\) on the total space. The graded pieces
\[
       \mathfrak m^jF/\mathfrak m^{j+1}F
\]
admit a \emph{single} bound for the vanishing of their higher
cohomology after tensoring by \(L^n\). Their sum is finite
as a module over the pullback of the associated graded ring
of the base. Equivalently it is coherent on the product of
the closed fibre with the affine spectrum of that ring. Apply
Serre vanishing there and use the affine projection back to
the fibre, as in \cite[III, 2.4.1 and 4.7.1]{ib:ega31}.
Successive extensions now give vanishing on all the
thickenings for the same \(n\). Formal functions and
finiteness give vanishing on the local family, since the
completed higher cohomology modules are zero.

In particular, taking the ideal of the closed fibre for
\(F\) lifts the sections giving a closed immersion by a high
power on that fibre. Spread these finitely many sections out.
The failure of generation has closed image by properness,
so after shrinking they give a morphism \(j\) to projective
space. Shrink again to remove the image in the base of its
non-quasi-finite locus. Now \(j\) is proper and quasi-finite,
hence finite. The cokernel of \(\OO\to j_*\OO\) vanishes
on the chosen fibre by finite base change, and therefore
near it by Nakayama and properness of projective space.
This gives a closed immersion there. The passage to a
general base is local on an affine test. Descend the proper
scheme and line to a noetherian stage of finite presentation
and pull the resulting open back. Ampleness on a fibre is
invariant under extension of its field, as one also sees
from very ampleness of a power by flat base change of
sections and descent of closed immersions. Compare
\cite[Tag 0D2S]{picard:Stacks}.

Apply this open-locus assertion to the local lifts of \(a\).
By the first paragraph the opens agree on overlaps. They
descend because an fppf cover is jointly surjective and open.
The geometric test gives the base change assertion, and the
local lifts prove the last two statements.
\end{proof}

\begin{example}[Two obstructions in degree one]\label{ib:real-degree}
On a smooth projective geometrically integral curve over
\(\mathbf R\), degree identifies \(Q\) with the constant
group \(\ZZ\). This can be checked over \(\CC\), where
each degree is attained and the kernel is the Jacobian.
In both examples below \(1\) thus belongs to
\(Q^+(\mathbf R)\).

For the conic \(x^2+y^2+z^2=0\) the Jacobian vanishes, so
\(1\) lifts uniquely to \(P(\mathbf R)\). An actual line
of degree one would have a nonzero section by
Riemann--Roch. Its zero divisor would give a real point.

For the double cover of \(\mathbf P^1_{\mathbf R}\)
given by
\[
                       y^2=-(x^4+1)
\]
there is no lift even to \(P(\mathbf R)\). Use coordinates
\(u=1/x,\ v=y/x^2\) at infinity, so that \(v^2=-(1+u^4)\).
The curve has no real point. It is smooth of genus one by
the four simple branch points and the degree-two genus
formula. A lift would give a conjugation-invariant line
\emph{class} of degree one on the complex curve. By
Riemann--Roch its linear system consists of one point, which
would have to be fixed by conjugation. This is the degree-one
torsor of \S\ref{ib:marked} in the simplest possible genus.
\end{example}

\begin{proposition}[Powers and positive rays]\label{ib:ample-rays}
Suppose some geometric fibre has positive dimension.
Then \(Q^+(S)\) is closed under addition and has no zero.
Its equivalence classes on scan~281 are the positive rational
rays of the cone it generates with positive rational
coefficients in \(Q(S)\otimes\QQ\).

Suppose also that \(S\) is quasi-compact. For \(a\in Q^+(S)\)
and \(b\in Q(S)\) both \(na+b\) and \(na-b\) are positive
for all sufficiently large \(n\). In fact every line
representing either class after any base change is then
relatively very ample. Such lines exist fppf locally.
\end{proposition}

\begin{proof}
Tensor products of ample lines are ample, and the trivial
line is not ample on a positive-dimensional proper fibre.
If \(a,a'\) are positive, the equation \(na=n'a'\) for
positive integers \(n,n'\) is equivalent to positive rational
proportionality, by torsion-freeness. Conversely clearing
denominators on any ray gives a positive integral sum.

On the quasi-compact base take an fppf cover by finitely many affines
carrying lines \(A,B\) lifting \(a,b\), respectively.
Then \(A\) is relatively ample. Already
\cite[II, 4.6.11--12]{ib:ega2} gives a common bound on this
cover for \(A^n\otimes B^{\pm1}\). To include all other
representatives, take over each of these affines the finite
family of affine fppf charts of \(H\) used in the proof of
Proposition~\ref{ib:ample-locus}, now for the relative
group. These exist by Corollary~\ref{ib:bound-tau}, since
a quasi-compact locally noetherian scheme is noetherian.
On each such chart let \(M\) represent the universal
class in \(H\). Apply the same result to
\[
                         A^n\otimes(B^{\pm1}\otimes M).
\]
There are only finitely many bounds.

Indeed, after pullback to the cover for \(A,B\), any
representative differs from \(A^n\otimes B^{\pm1}\) by
a line whose class gives a map into \(H\). Pull back the
charts along this map. The two representatives of the
difference agree up to a line from the base after further
fppf localization, by the definition of the Picard sheaf.
Very ampleness is unchanged by such a twist. For descent
use the evaluation of the direct image and the associated
map to its projectivization \cite[II, 4.4.4--5]{ib:ega2}.
The direct image commutes with flat base change. Surjectivity
of evaluation and the closed immersion property both descend
by faithful flatness, using properness to turn
the local immersions into closed immersions
\cite[Tags 02KH and 02L6]{picard:Stacks}.
\end{proof}

If all fibres are zero-dimensional, zero itself is positive,
as one sees already with \(X=S\). The qualification on the
absence of an identity on scan~281 is thus necessary.
For a quasi-compact base the second assertion gives a precise
sense in which points lie in the interior. Each point of
the rational cone is on a small open rational segment in
every prescribed nonzero direction in \(Q(S)\otimes\QQ\).
Clear denominators and use \(a\pm b/n\), then convexity.
The word for openness is cancelled on the sheet and the
following adjective is uncertain. This argument needs no
choice of topology on an infinite-dimensional space.

The ray loses information even over a field. In the
convention of Corollary~\ref{ib:det-abel} a line of degree \(d\)
on an elliptic curve gives \(d\) times the principal
polarization, since its ratio with \(\OO(d[0])\) is
translation-invariant. Degrees one and two give distinct
homomorphisms on the same ray. Degree minus one still
gives an isomorphism but lies outside the ample cone
\cite[\emph{A polarization and the line which induces it}]{ib:booki}.

\Needspace{8\baselineskip}
\begin{example}[No uniform very ample multiple]\label{ib:ample-family}
Let \(S\) be the disjoint union of one copy of
\(\Spec\CC\) for each \(g\geq2\). On that component take
the curve \(C_g\) of bidegree \((2,g+1)\) on
\(\mathbf P^1\times\mathbf P^1\) given by
\[
           U^2F_{g+1}(u,v)+V^2G_{g+1}(u,v)=0
\]
with simple disjoint zero sets for the two binary forms.
The second projection is a double cover with
\(2g+2\) simple branch points, \'etale off them. The curve
is smooth, since the local equation
at a ramification point is a square equal to a uniformizer
times a unit. The branch points ensure connectedness and
the genus formula gives genus \(g\). The Segre embeddings
give a closed immersion of the whole family in
\(\mathbf P^3_S\). Thus even the projective ambient
dimension stays fixed. All fibres are geometrically
integral, the family is flat and universally has only
base functions, and the Picard scheme exists componentwise.

The minimum degree of a very ample line on \(C_g\) is
\(g+3\). Compare Park's classification by factorization
with respect to the double cover
\cite[Theorems 2.3 and 3.1(3)]{ib:park-hyp}. Here one
only needs the following argument. For a very ample \(L\)
of degree \(d\), its direct image by the double cover is a
rank-two bundle generated by global sections. Indeed the
cover is finite flat, and the sections separate each
length-two fibre, including the ramified ones. A quotient
of a trivial bundle on \(\mathbf P^1\) has vanishing
\(H^1\), so \(h^0(L)=d+1-g\). An embedding of a curve of
genus at least two needs at least three sections. If there
were just three, we would have a smooth plane curve of
degree \(g+2\) and genus \(g(g+1)/2>g\). Thus \(d\geq g+3\).
The Segre line has degree \(g+3\).

Now \(Q(S)=\prod_{g\geq2}\ZZ\) by degree, and the pullbacks
of \(\OO(1)\) from the second factors represent the positive
class \(a=(2,2,\ldots)\). Any equivalent class has constant
degree, so none can be represented even locally on every
component by very ample lines. Moreover \(b=(g)_{g\geq2}\)
is positive and \(a-\epsilon b\) leaves the cone for every
positive rational \(\epsilon\). Local noetherianness alone
therefore gives neither uniform assertion.
\end{example}

\section{The number of components over the base}
\label{ib:variation-count}

The margin of \cite[scan 310, (4)]{ib:montpellier57} asks
about finite type of the power map. Under properness over
a noetherian base, Theorem~\ref{ib:bound-power} answers this
for every nonzero power of the represented Picard functor
\(P\). The group \(P^\tau\) is open and quasi-compact by
Corollary~\ref{ib:bound-tau}.
This proves finite type in question~5 on scan~310 in the
represented noetherian case. It also gives finiteness of the
number of irreducible components in question~6 under these
hypotheses. It says nothing about a finite number of torsion
sections, as Example~\ref{ib:power-cusp} shows. For the distinction
between properness of this subgroup and its closedness in the
full group see Proposition~\ref{ib:split-conic}.

There are two further distinctions. The word \emph{Non}
follows the mention of normality in (6). In the setting of
Corollary~\ref{ib:bound-tau} finiteness of the number of
irreducible components holds even without normality. The
assertion about points of order \(n\) considered in
\cite[S30]{ib:57-pinch} and \cite[item 255]{ib:second-picard}
would have a different answer. Also the parenthesis in (5)
linking finite type with properness requires a valuative
assertion. Already for the cuspidal cubic the subgroup
\(\mathbf G_a\) is of finite type without being proper.

The bracket in (6) asks for finiteness of the number of
irreducible components over a suitable nonempty open of
each irreducible closed \(S'\subset S\). In the represented
proper case with \(S\) noetherian this follows on all of
\(S'\) by base change. Here is why the converse as a criterion
for general groups would need more. For a morphism locally
of finite type over a noetherian base it would suffice to
have \emph{quasi-compactness} over such opens. Indeed
noetherian induction then expresses the source as a finite
union of quasi-compact subspaces. Counting irreducible
components does not give that argument.

\begin{example}[One extra origin at each of infinitely many points]
\label{ib:many-origins}
The example in \cite[Part E, the two marginal notes on scan 310]{ib:picard-study}
takes \(S=\mathbf A^1_{\QQ}\), \(s_i=(t-i)\) for positive
integers \(i\). Give the \(i\)-th point a second origin by
adjoining a copy \(S_i\) of \(S\) to \(S_0=S\) along the
complement of \(s_i\). Do this for every \(i\), keeping the
other origins distinct. The resulting scheme \(G\) is
\'etale over \(S\), with section \(e\) on the first chart.
Its generic point is dense in every chart, hence in \(G\).
Its chart cover has no finite subcover.

Give \(G\) the following law over \(S\). Add the zero chart
to any chart by the identity. Add a chart to itself by \(e\).
On \(S_i\times_S S_j\), \(i\ne j\) both positive, use the
section from \(S_i\) off \(s_j\) and that from \(S_j\) off
\(s_i\). On the common open these are \(e\). At every
geometric point this is the group law on the trivial group
or on \(\ZZ/2\), with the extra origin the nonzero element.
These fibre calculations verify agreement on overlaps and
all group identities as morphisms, since equalizers of maps
into an \'etale scheme over \(S\) are open. Inversion is the
identity. Thus \(G=G^\tau\), but \(G\) is not of finite type.
The bracketed count holds over the whole line and over every
closed point. The example concerns the general group question.
No realization as a Picard scheme is used.
\end{example}

\section{Rank, torsion and finitely many test curves}
\label{ib:variation-rank}

The underlined answer to question~7 on
\cite[scan 310]{ib:montpellier57} concerns an upper bound
for the rank. On scan~71 the formulation includes a bound
for the order of the torsion subgroup. The two bounds come
from different arguments. Neither would imply constancy
\cite[S31 and E08]{ib:57-pinch},
\cite[items 256, 259 and 618]{ib:second-picard}.
We first identify the quotient on which degree tests see
the rank.

\begin{proposition}[The tests for numerical equivalence]
\label{ib:num-criteria}
Let \(X\) be proper over a field \(k\), and \(L\) invertible
on \(X\). The following conditions are equivalent.
\begin{enumerate}
\item Some positive power of \(L_{\bar k}\) is algebraically
trivial.
\item \(\chi(F\otimes L)=\chi(F)\) for every coherent \(F\)
on \(X\).
\item The same equality holds for the structure sheaves of
all closed integral curves in \(X\).
\item On the normalization of every such curve the degree
of \(L\) is zero.
\end{enumerate}
For \(X\) projective with ample \(H\), an equivalent condition
is that \(H\otimes L^j\) be ample for every \(j\in\ZZ\).
If \(X\) is also irreducible it is equivalent to require
\[
           \chi(L^j\otimes H^t)=\chi(H^t)
                       \qquad(j,t\in\ZZ).
\]
\end{proposition}

\begin{proof}
These are the tests in \cite[(viii)]{ib:fga236err}
and \cite[XIII, 4.5--4.6]{ib:sga6}. Compare
\cite[Moduli Stacks, entries 110--111]{ib:agpic}.
Under (1) the powers of \(L\) are bounded after extension
to the algebraic closure, by Corollary~\ref{ib:bound-tau}.
Tensor the family giving a bound with the pullback of \(F\).
The result is flat over the parameter since we are over a
field. Its Euler characteristics take finitely many values.
The polynomial \(\chi(F\otimes L^j)\) is therefore constant,
by the difference argument in Theorem~\ref{ib:bound-power}.
Euler characteristic is unchanged by extension of the field.
This proves (2), hence (3). For a normalization \(\nu\) of
an integral curve \(C\), the cokernel of
\(\OO_C\to\nu_*\OO_{\widetilde C}\) has finite length.
Tensoring by \(L\) does not change its Euler characteristic.
Thus the difference in (3) is the degree in (4), with
degrees of closed points taken over \(k\).

Condition (4) persists over \(\bar k\). Indeed an integral
curve there descends to a finite extension \(k'/k\) and
maps finitely onto an integral curve in \(X\). Measured
over \(k\), the degree upstairs is the generic degree of
this finite map times the degree downstairs. It is also
\([k':k]\) times the degree computed over \(k'\).
The assertion follows from the projection formula.
We may now take \(k\) algebraically closed. Pull back to
a projective cover by Chow's lemma, then to the disjoint
union of its reduced irreducible components. Degrees remain
zero on curves, including contracted curves. On an integral
projective component \(V\) of dimension \(r\geq2\) take
an ample \(A\). Both
\[
          L A^{r-1},\qquad L^2 A^{r-2}
\]
vanish since the other factors give one-cycles against
which to test \(L\). Theorem~\ref{ib:two-coefficients}
bounds all powers on \(V\). On a curve use degree and
Proposition~\ref{ib:bound-fixed}, and on a point there
is nothing to check. Corollary~\ref{ib:proper-bound} gives
a bound downstairs, proving (1).

If \(H\otimes L^j\) is ample for every \(j\), its degree
on each curve is positive for both signs of \(j\), giving
(4). Conversely, the bound on all powers gives a single
\(n>0\) such that \(H^n\otimes L^m\) is ample for every
\(m\), by relative ampleness on the parameter. Take
\(m=nj\) and descend ampleness from the algebraic closure.

Finally (2) gives the polynomial identity by iteration.
For the converse let \(X\) be irreducible of dimension
\(r\). In the part of total degree \(r\), the coefficients
of \(jt^{r-1}\) and, for \(r\geq2\), \(j^2t^{r-2}\)
give the two intersection numbers above, up to positive
factorials, with \(A=H\). They vanish. After extension
to \(\bar k\) these numbers are the sums on the reduced
geometric components with their positive generic lengths,
by additivity of the leading part of the polynomial.
The values on those components agree. Indeed the components
are conjugate, first over a separable closure by transitivity
on the minimal primes over the generic point, and then
unchanged topologically by purely inseparable extension.
The line bundles are defined over \(k\). Hence the relevant
numbers vanish on each component, and the same boundedness
argument gives (1). For \(r=0\) the scheme is finite and
has trivial Picard group. This explains the irreducibility
qualification in the last test. For a reducible curve
the total degree alone can cancel, as in
Proposition~\ref{ib:split-conic}.
\end{proof}

For the open and closed condition in
Corollary~\ref{ib:bound-tau} one can in fact use a finite
test on each piece of constant fibre dimension \(r\).
Equality on \(0\leq j,t\leq r\) implies equality of the
two polynomials, by interpolation in each variable over
\(\QQ\). See \cite[(ix)]{ib:fga236err}. This does not
test whether \(L\) itself belongs to the identity component.

\subsection{Uniform bounds without a choice of surface}

\begin{theorem}[Uniform N\'eron--Severi bounds]\label{ib:ns-rank}
Let \(X\to S\) be proper of finite presentation, with \(S\)
quasi-compact. The geometric N\'eron--Severi groups are
finitely generated. Their ranks and the orders of their
torsion subgroups are bounded independently of the geometric
point. On any one geometric fibre \(V\), for each prime
\(\ell\) invertible there, one has
\[
 \operatorname{rank}\NS(V)\leq
       \dim_{\mathbf F_\ell} H^2_{\mathrm{\acute et}}(V,\mu_\ell).
\]
\end{theorem}

\begin{proof}
For the theorem over a noetherian base see
\cite[(vi)]{ib:fga236err} and \cite[XIII, 5.1--5.3]{ib:sga6}.
The formulation on scan~71 follows by taking a finite affine
cover of \(S\). On each affine descend the proper morphism
of finite presentation to one over a finitely generated
\(\ZZ\)-algebra \cite[IV, 8.8.2 and 8.10.5(xii)]{ib:egaiv3}.
Every geometric fibre in question is a geometric fibre
of this model. Thus assume the base noetherian.

For torsion use noetherian induction. On a nonempty open
of an integral reduced stratum the Picard scheme exists
by Theorem~\ref{ib:raynaud-pullback}. Its subgroup \(P^\tau\)
is of finite type by Corollary~\ref{ib:bound-tau}. The number
of geometric connected components of a fibre of this subgroup
is precisely the order of the torsion in \(\NS\).
It is constructible by \cite[IV, 9.7.9]{ib:egaiv3}.
Taking finitely many such strata proves the bound, without
assuming relative representability over the whole base.

For the free quotient Kleiman cuts to surfaces, as described
below. Here is a direct argument using the finite-level
Kummer maps. It also explains why detection by degrees
suffices for \emph{finite generation}, whereas finite rank
of an abstract abelian group would not suffice.

Work on one geometric fibre \(V\). Put
\[
 \Lambda=\Pic(V)/P_V^\tau(k),\qquad
 m=\dim_{\mathbf F_\ell}H^2_{\mathrm{\acute et}}(V,\mu_\ell),
\]
where \(k\) now denotes its algebraically closed ground field.
To bound \(m\), use the theorems of Artin on proper base
change and finiteness
\cite[XII, 5.1(iii), XIII, 3.2 and XIV, 1.1]{ib:artin-proper}
in the French text \cite[XII--XIV]{ib:sga4fr}.
On \(S[1/\ell]\) the sheaf \(\mu_\ell\) on the source
is constructible and killed by \(\ell\). Its second direct
image is constructible and the stalk at each geometric point
is the indicated cohomology group. Its dimension is bounded
on the noetherian open. Two opens suffice, for \(\ell=2,3\).

For every \(n>0\) the exact sequences of roots of unity and
the Kummer sequence give
\[
 \# H^2_{\mathrm{\acute et}}(V,\mu_{\ell^n})\leq\ell^{nm},
 \qquad
 \Pic(V)/\ell^n\Pic(V)\hookrightarrow
                H^2_{\mathrm{\acute et}}(V,\mu_{\ell^n}).
\]
The estimate follows by induction using consecutive exponents,
since in a three-term exact sequence the order in the middle
is at most the product of the other two orders.

Choose \(a\) independent elements of \(\Lambda\) and lift
them to lines. By Proposition~\ref{ib:num-criteria} one
can choose \(a\) integral curves such that the square matrix
of degrees has determinant \(D\ne0\). Indeed on the rational
span of the chosen classes the curve forms have zero common
kernel and therefore span the dual. Modulo \(\ell^n\) the
columns generate a group of order at least
\(\ell^{na-v_\ell(D)}\), by diagonalizing the integral
matrix over \(\ZZ_\ell\). This group is an image of the
subgroup generated by the lines modulo \(\ell^n\).
Consequently \(na-v_\ell(D)\leq nm\) for every \(n\),
so \(a\leq m\).

Choose now a maximal independent family. The same degree
map embeds \(\Lambda\) into \(\ZZ^a\), since the classes
span rationally and \(\Lambda\) is torsion-free. A subgroup
of \(\ZZ^a\) is free of finite rank. Its extension by the
finite torsion subgroup is finitely generated. This proves
all the assertions.
\end{proof}

\begin{corollary}[Exactly as many curves as the rank]\label{ib:ns-tests}
For a proper scheme \(V\) over an algebraically closed field,
let \(a=\operatorname{rank}\NS(V)\). There are \(a\) integral
curves in \(V\) such that a set of line bundles is bounded if
and only if the absolute values of its degrees on their
normalizations are bounded. No smaller number of degree
tests suffices.
\end{corollary}

\begin{proof}
Use the curves from the last paragraph of the proof.
A bounded image in \(\ZZ^a\) is finite. Thus the classes
lie in finitely many translates of \(P_V^\tau\), which is
quasi-compact. Conversely degree is constant on connected
components, and a bounded family meets only finitely many
of them. For fewer tests the map on the free quotient has
nonzero kernel. The powers of any lift of a nonzero element
of this kernel are unbounded. The empty test applies when
\(a=0\).
\end{proof}

Compare \cite[(vii)]{ib:fga236err}, \cite[XIII, 5.4]{ib:sga6}
and \cite[Moduli Stacks, entries 108--109]{ib:agpic}.
These curves detect the quotient \emph{by} the torsion
components. The curves in Proposition~\ref{ib:curves} serve
a different purpose. They detect the group scheme
\(P_V^\tau\) itself under the normality and dimension
hypotheses there.

\subsection{The two boxes on scan 70}

On a smooth projective integral surface \(V\) over an
algebraically closed field let \(g=\dim P_V\) and
\(e=\deg c_2(T_V)\). In the notation of the scan \(g\)
is the letter \(p\). If one puts \(b_1=b_3=g\) in the
alternating sum on the page, the first box indeed gives
\(b_2=e-2+2g\). This checks the arithmetic within the page
\cite[scan 70]{ib:57-plan}. For the inequality in the
second box, Igusa takes \(B_1=B_3=2g\) at the outset
\cite[p.~724, \S1]{ib:igusa60}. The resulting assertion is
\begin{equation}\label{ib:igusa-number}
             \rho(V)\leq b_2=e-2+4g .
\end{equation}
See \cite[\S5.6]{ib:claude57} and \cite[item 619]{ib:second-picard}.
The dimension in this formula is unchanged by reducing
\(P_V^0\). Its tangent dimension need not agree with it.

Here is the numerical step in Igusa's proof by a pencil
\cite[pp.~724--726, \S\S2--3]{ib:igusa60}.
Write \(h\) for the genus of a general member, \(\alpha\)
for the number of nodal fibres and \(\beta\) for the number
of base points of his pencil. The differential calculation
gives \(e=\alpha-\beta-4h+4\). Blowing up the base points
adds \(\beta\) to the rank. On the generic Jacobian, after
dividing the rational points by those coming from the Picard
variety of \(V\), the rank is \(\rho+\beta-2\). The two
classes lost correspond to degree on the generic curve and
the vertical fibre class, since the fibres are irreducible.

For all sufficiently large primes \(\ell\) invertible in
the field, Igusa
uses the inertia lines \(v_i\) in the \(\ell\)-torsion of
the Jacobian. Put \(W=\bigoplus_i v_i\) and let \(U\)
denote the \(2g\)-dimensional constant part of that torsion.
The differences of successive inertia translates define a
map on the Jacobian torsion to \(W\) with kernel \(U\).
The product relation on the inertia generators makes the
sum of the differences zero. The sum map from \(W\) onto
the Jacobian torsion modulo \(U\) is surjective. Here is
the pairing argument on p.~725. If \(y\) pairs trivially
with \(U\) and every \(v_i\), then for every torsion
vector \(z\) it pairs trivially with \(z-\sigma_i z\),
where \(\sigma_i\) is the corresponding inertia generator.
Invariance and perfection of the Weil pairing give
\(\sigma_i^{-1}y=y\). These generators generate the Galois
group in Igusa's lemma, so \(y\) is rational. Write \(M\)
for the rational sections and \(N\) for the constant part.
Since \(\ell\) avoids the order of the torsion in \(M/N\),
one has \(y\in N[\ell]=U\). The restricted pairing is
nondegenerate for these primes, since the polarization
restricts to an isogeny on the constant abelian subvariety
and \(\ell\) can be taken prime to its degree. Thus \(y=0\).

After dividing by the differences, the kernel of the sum
modulo \(U\) has dimension
\(\alpha-2(2h-2g)\). Taking the same differences on
\(\ell\)-division points of rational sections gives the
injection from the rational points modulo \(\ell\) into
that kernel. These geometric inputs of Igusa give
\[
             \rho+\beta-2\leq\alpha-2(2h-2g).
\]
Substitution yields \eqref{ib:igusa-number}. We give the
cohomological proof too, so no construction of this pencil
or inertia calculation is required below.

\begin{proposition}[Picard and Betti numbers]\label{ib:igusa-betti}
For \(V\) as above, put
\(b_i=\dim_{\QQ_\ell}H^i_{\mathrm{\acute et}}(V,\QQ_\ell)\)
with \(\ell\) invertible in the field. Then
\eqref{ib:igusa-number} holds.
\end{proposition}

\begin{proof}
Use Kleiman's argument
\cite[XIII, Proposition 5.2 and Remark 5.3]{ib:sga6}.
Choose the degree matrix of Theorem~\ref{ib:ns-rank}
of size \(\rho\). Its entries are the pairings of divisor
classes with curve classes in degree two by compatibility of
cycle classes with intersection and trace. Its determinant
stays nonzero over \(\QQ_\ell\), giving the inequality.
This uses rational cohomology. A bound by the dimension of
cohomology modulo \(\ell\) alone would not give that bound.

For the equality, \(b_0=b_4=1\) and \(b_3=b_1\) by Poincar\'e
duality. Kummer identifies \(H^1(V,\ZZ_\ell(1))\) with
the Tate module of the Picard variety, as in the proof of
Theorem~\ref{ib:kweon}. The finite torsion of \(\NS\) contributes
nothing to this inverse limit. Thus \(b_1=2g\).
Finally, the normal bundle to the diagonal is \(T_V\), so
its self-intersection is \(e\). In the K\"unneth decomposition
the class of the diagonal is
\[
              \sum_{i,j} u_{ij}^\vee\otimes u_{ij},
\]
where the \(u_{ij}\) form a basis in degree \(i\) and
\(\int_V u_{ij}u_{ih}^\vee=\delta_{jh}\). We suppress the
Tate twists by choosing compatible roots of unity. The
formula follows by pairing with exterior products, since
restriction to the diagonal is cup product. Restricting this
class itself and taking trace gives \(\sum_i(-1)^i b_i\),
the sign coming from exchanging the two factors in each
cup product. This proves the formula.
\end{proof}

The reduction on scan~71 and in
\cite[XIII, 5.1]{ib:sga6} can now be read in order.
Pass to a projective cover and the reduced geometric components.
The induced map of free numerical groups is injective by
Corollary~\ref{ib:bound-tau}. Cut each component of dimension
at least three by successive general hyperplanes down to an
integral surface. At each step Theorem~\ref{ib:ample-maps}
preserves injectivity. On a curve one degree suffices.
On a surface, pull back to a smooth projective resolution,
using the proper-surjection criterion again. In the relative
argument one chooses the sections and the resolution over the
geometric generic field of a stratum, descends the finite
presentation data to a finite extension and spreads out
over a cover of an open as in
Theorem~\ref{ib:two-coefficients}. Smoothness and surjectivity
persist after shrinking by properness and constructibility.
The second Betti number of the smooth proper family is locally
constant where \(\ell\) is invertible by smooth proper base
change. The finite-level proof above avoids the resolution
step and gives a bound on the original proper family.

\begin{example}[Two checks on the factor of two]\label{ib:surface-count}
On \(E\times\mathbf P^1\) for an elliptic curve \(E\),
one has \(e=0\) by the tangent bundle formula, \(g=1\) and
\(\rho=2\) by the projective bundle formula. The first
box on the scan gives zero, whereas \(b_2=2\).

The product of two isogenous complex elliptic curves with
complex multiplication in \cite[\S5.6]{ib:claude57} gives
\(e=0,\ g=2,\ \rho=4\). Indeed, after removing pullbacks
from the two axes, a line bundle trivialized along them
is a pointed map from the first curve to the dual of the
second, by the representing property. It is a homomorphism
by rigidity, and the homomorphism is constant in a connected
family by the same rigidity. Conversely each such homomorphism
gives a line by pullback of the Poincar\'e bundle. Thus the
two degrees contribute two to the rank and the homomorphisms
another two, since composing with an isogeny identifies the
rational homomorphism space with an imaginary quadratic field.
The first box gives two, whereas \(b_2=6\).
\end{example}

\subsection{What specialization preserves}

The second question in \cite[E08]{ib:57-pinch} concerns
the torsion itself. Here is the distinction between an
invertible prime and the residue characteristic in
Maulik and Poonen's argument
\cite[\S3, especially Proposition 3.6]{ib:maulik-poonen}.

\begin{proposition}[Specialization of divisor classes]\label{ib:ns-special}
Let \(X\to S\) be smooth proper with \(S\) noetherian.
If \(s\) is a specialization of \(t\), one can choose a
specialization
\[
       \NS(X_{\bar t})\longrightarrow\NS(X_{\bar s})
\]
which, after inverting the characteristic exponent of
\(\kappa(s)\), is injective with torsion-free cokernel.
In particular the rank cannot decrease, and for each prime
\(\ell\) invertible at \(s\) the map induces an isomorphism
on the \(\ell\)-primary torsion.
\end{proposition}

\begin{proof}
Choose a trait realizing the specialization, and an extension
of its valuation to an algebraic closure of the fraction field
\cite[X, Appendix 7.17.1--3 and 7.17.7]{ib:sga6special}.
For equal points use the identity. The geometric groups
are unchanged on enlarging algebraically closed fields,
since they are groups of components of Picard schemes locally
of finite type and each component is geometrically connected.
We can thus work on the trait, even if the new residue field
is larger. The choice of trait can matter.

A geometric generic line descends to a finite extension.
Use the local discrete valuation ring in this extension
selected by the valuation. The smooth total space is regular.
Represent the line by a Cartier divisor and close the prime
divisors with their coefficients. This gives an extension
since regular local rings are factorial. Different extensions
differ by a vertical divisor. Near each component of the smooth
closed fibre it is a multiple of the divisor of the uniformizer,
and the components are disjoint. The restrictions to the
special fibre are therefore isomorphic. This is the construction
of \cite[X, Appendix 7.8]{ib:sga6special}. It commutes with
further extensions, giving a homomorphism of geometric Picard
groups.

For passage to components one may now use finite generation
directly. The algebraically trivial points form a divisible
group because the reduced neutral group of the smooth proper
geometric fibre is an abelian variety. Indeed use
Corollary~\ref{ib:proper-pic} on each normal component and
surjectivity of every positive multiplication on an abelian
variety over an algebraically closed field. The image of
this divisible group in the finitely generated special
N\'eron--Severi group is zero.

Write \(V_t,V_s\) for the two geometric fibres. At an
invertible prime, Kummer on either \(V=V_t,V_s\) gives
\[
  0\longrightarrow\NS(V)\otimes\ZZ_\ell
   \longrightarrow H^2_{\mathrm{\acute et}}(V,\ZZ_\ell(1))
   \longrightarrow T_\ell H^2_{\mathrm{\acute et}}(V,\mathbf G_m)
   \longrightarrow0.
\]
Indeed the quotient of \(\Pic(V)\) modulo \(\ell^n\)
equals that of \(\NS(V)\) by divisibility. The transition
on these quotients is surjective, and on the torsion in
the last group it is multiplication by \(\ell\). Thus
inverse limits are exact here. The last module is torsion-free,
since a compatible system killed by \(\ell\) is zero at
every index.

By smooth proper base change the two middle groups are
identified. We use \cite[XVI, 2.1--2.3]{ib:artin-smooth}
with the \emph{locally constant} constructible coefficients
\(\mu_{\ell^n}\), as in the reading of XVI, 2.2 in
\cite[XVI]{ib:sga4fr}. Mere constructibility would not suffice,
even for the identity and a skyscraper sheaf at a closed
nonopen point. The identification respects the first Chern
classes because a line on the total space gives a section
of the second direct image at each finite level
\cite[X, (7.13.4)--(7.13.5)]{ib:sga6special}.
This proves compatibility integrally in codimension one,
before the rationalization in (7.13.10).

Thus specialization tensored with \(\ZZ_\ell\) is injective,
and its cokernel embeds in the last module for \(V_t\).
Using all invertible primes proves the assertion by finite
generation. A torsion element downstairs has zero image in
the torsion-free cokernel after this tensor product, giving
the asserted isomorphism on primary torsion.
\end{proof}

\begin{example}[The two branches give different maps]\label{ib:ns-branches}
Grothendieck suggests a projective smooth family of abelian
surfaces at an ordinary double point
\cite[X, Appendix 7.17.7]{ib:sga6special}. We write out the
descent so that both maps have the same source and target.

Let \(k\) be algebraically closed, put \(q=t(t-1)\) and take
\(S=\Spec A\), where
\[
  A=\{f\in k[t]\mid f(0)=f(1)\}=k+qk[t].
\]
The normalization is the affine line. Indeed \(k[t]\) is
finite over \(k[q]\), and inverting \(q\) gives the same
ring on both sides. The two points above the node \(s\)
given by \(qk[t]\) are \(0\) and \(1\). Consider
\(T=\Spec B\), where
\[
 B=\{(f,g)\in k[t]^2\mid f(0)=g(1),\ f(1)=g(0)\}.
\]
The diagonal inclusion makes \(B\) finite over \(A\)
since it is already finite over \(k[q]\). The two copies
of the normalization meet over the node, so \(T\) is
connected. Off the node it is a split double cover.
To check the cover at the node, complete the defining
exact sequences for the two rings, with last maps the
differences of the indicated values. Completion is exact
on these finite modules, and \(k[t]\) completes to
\(k[[t]]\times k[[t-1]]\) by the Chinese remainder theorem.
Thus \(\widehat A_s\) consists of the pairs of series with
equal constants. For \(B\), pairing the first branch of
each line with the second branch of the other line gives
two copies of this very ring. The involution interchanging
\(f,g\) interchanges the copies. By faithful flatness of
completion the cover is an \'etale torsor under the constant
group of order two, also in characteristic two.

On \(T\) take the constant surface \(E\times E\) for an
elliptic curve \(E/k\). Make the involution act by exchanging
the factors. The descent is effective and projective. Indeed
embed \(E\) by the triple of the origin and use the Segre
embedding. The exchange is linear on the tensor square,
so one descends a vector bundle and the invariant homogeneous
ideal inside its projective bundle. The group operations
descend, and smoothness and geometric connectedness are
checked on \(T\). This gives an abelian scheme \(X/S\).

Use the first line of \(T\) to identify the geometric generic
fibre with \(E\times E\), and the lift \(f(0)=g(1)\) of the
node to identify the special fibre. Along \(t=0\) on this
line the constant divisor \(E\times\{0\}\) specializes to
itself. Along \(t=1\) on the same line it reaches the other
lift. In the chosen coordinates descent therefore gives
\(\{0\}\times E\). These classes differ, as intersection
with the first axis gives respectively zero and one.
Both traits realize the same specialization of points of
the integral curve \(S\). In Example~\ref{ib:conic-orbit}
one instead sees transport around a circuit in a reducible
base.
\end{example}

\subsection{A class which becomes divisible}

In \cite[scans 289--290, folios 288--289]{ib:montpellier57}
Grothendieck takes the product of two elliptic curves, one
written as a dual. A divisor class has a \(p\)-th part in
the special fibre but none in the geometric generic fibre.
Neither N\'eron--Severi group has torsion. The torsion is in
the \emph{cokernel} of specialization. As GPT-6 Astra
observes in \cite[\emph{A N\'eron--Severi class becomes
divisible}]{ib:booki}, the next sheet explains why a
finite defect can be lost on taking a Tate module.
Compare the question
about the torsion of the groups themselves on scan~311 and
\cite[Remark~3.10]{picard:FGA}.

First consider the question of
\cite[I01]{ib:57-pinch} for a specified class. One can
decide closedness without representing the entire group of
components or assuming that it is locally constant.

\begin{proposition}[Where a class is divisible]\label{ib:ns-divisible}
Let \(X/S\) be proper and flat with geometrically normal
local complete intersection fibres, smooth at every
point of codimension at most two in the fibre. Let \(S\) be locally noetherian and suppose that
the fppf Picard sheaf is represented by a scheme \(P\).
For \(m>0\), multiplication by \(m\) on \(P\) is finite.
For a section \(L\) of \(P\), the points \(s\) at which
the class of \(L_{\bar s}\) in \(\NS(X_{\bar s})\) is
divisible by \(m\) form a closed subset. It is also open
over the locus where \(m\) is invertible.
\end{proposition}

\begin{proof}
Use Kleiman's bound on roots
\cite[XIII, Theorem~3.6]{ib:sga6} and Grothendieck's
extension argument \cite[Theorem~2.1 and Remark~2.2]{picard:FGA}.
Work locally on \(S\), which we may take noetherian.
Over an affine open \(W\) in the target the inverse image
is of finite type over \(W\) by Theorem~\ref{ib:bound-power}.
It is a closed subscheme of \(P_W\), by the graph
description and separatedness
(Proposition~\ref{ib:normal-neutral}). The scheme \(W\)
is noetherian since \(P\) is locally of finite type.
Theorem~\ref{ib:proper-pieces} over \(W\) gives properness.

On a geometric fibre a nonempty fibre of the power map is
a translate of the kernel. In the reduced neutral group
multiplication by \(m\) is an isogeny, by
Corollary~\ref{ib:proper-pic} and the structure of smooth
connected proper groups over an algebraically closed field.
The kernel therefore has dimension zero at the identity
and, by translation, at every closed point. Properness and
quasi-finiteness give finiteness
\cite[Tag~02LS]{picard:Stacks}.

A root modulo algebraic equivalence gives an actual
geometric root, since any discrepancy is a point of the
reduced neutral group and can be divided by \(m\). Thus the
set in question is the image of the finite scheme
\[
             S\times_{L,P,[m]}P\longrightarrow S .
\]
This scheme is \'etale where \(m\) is invertible by
Theorem~\ref{ib:etale-power}, giving openness there.
\end{proof}

This image on underlying spaces answers a question
about geometric fibres. It need not supply a root over the base, even
when it is the entire base. For instance in
Example~\ref{igusa:elliptic-tangent} the nonzero point
of order two lifts to the elliptic curve over the dual
numbers by smoothness, though it does not lift as a point
of order two. Equivalently, if \(x\) is any such lift,
the point \(2x\) reduces to zero but cannot be twice a
point reducing to zero. This last assertion concerns a
\emph{prescribed} root. For failure of all roots take instead
the constant elliptic curve over the dual numbers and any
nonzero tangent vector at its origin, regarded as a section.
Every point is a constant point plus a tangent vector, and
doubling kills the tangent vector in characteristic two.
View the curve as the degree-zero part of its own Picard
scheme. A square root would have degree zero.

\paragraph{The two isogenies.}
Write \(Y=\Spec V\) for the trait, with generic point \(1\)
and closed point \(0\) of characteristic \(p>0\).
Here \(V\) is a discrete valuation ring.
For an abelian scheme \(X/Y\) take two finite locally free
subgroup schemes \(F,G\) and put
\[
  \alpha:X\to A=X/F,\qquad \beta:X\to B=X/G .
\]
These are abelian schemes. Indeed \(X\) is projective
over the normal base \(Y\) \cite[\S1, p.~3]{picard:ACM}.
The two free actions by translations thus have scheme
quotients, with quotient maps finite locally free torsors
\cite[Tag~07S7]{picard:Stacks}. Flatness and local finite
presentation descend. Each diagonal is a closed immersion,
since its pullback by the product of the covering maps is
the closed orbit relation. Properness follows by universal
closedness of the cover over \(Y\) and surjectivity.
The geometric fibres are connected and reduced by the
faithfully flat cover, hence smooth as group schemes.
In the example \(X\) is an elliptic curve. The flatness
hypothesis specifies how the two generic subgroups are to
be continued across the closed point.

The sign in the third hypothesis on folio~288 matters
\cite[R03]{ib:57-pinch}.
The English text and the French transcription have inclusion
there. On the sheet we read an equality with \(G_1\) and
an overwritten index on \(F\), as in
\cite[\S4.4]{ib:claude57} and \cite[P10]{ib:proof-pic-lef}.
In the proposed realization \(pF=0\) and \(G_1\ne0\).
The factorization uses just \([p]F\subseteq G\), which
is also the condition indicated at the top of folio~289.
Over a trait its generic version suffices by flatness of
\(F\) and closedness of \(G\). For the generic pair keep
condition (i), \(F_1\not\subseteq G_1\). The inclusion
near the beginning of folio~289 would make the generic
class divisible as well. Finally the target of \(u_0\)
in the divisibility assertion on folio~288 is \(B_0\),
as one sees from the triangle defining \(u\). The text
at this point has \(F_0\).

\begin{lemma}[Division on the product]\label{ib:ns-criterion}
Let \(m\geq1\) and suppose \([m]F\subseteq G\). Write \(u:A\to B\) for
the unique homomorphism such that
\[
                       u\alpha=[m]\beta .
\]
Over any \(Y\)-scheme \(T\), the following conditions are
equivalent.
\begin{enumerate}
\item \(F_T\subseteq G_T\).
\item \(u_T\in m\Hom_T(A_T,B_T)\).
\item \(u_T\) kills \(A_T[m]\).
\item The class in the relative Picard scheme of
\(C_T=A_T\times_T B_T^\vee\) given by
\((u_T,1)^*\mathcal P_B\) has an \(m\)-th root over \(T\).
Here \(\mathcal P_B\) is the Poincar\'e bundle on
\(B\times_Y B^\vee\), and \((u_T,1)\) acts on the two
factors separately.
\end{enumerate}
The condition is represented by a closed subscheme of
\(Y\). It is equivalent also to divisibility of the cross
class in the relative N\'eron--Severi sheaf over \(T\).
\end{lemma}

\begin{proof}
For the quotient argument compare
\cite[E04--E05 and D09]{ib:57-pinch},
\cite[P10]{ib:proof-pic-lef} and
\cite[\S4.4]{ib:claude57}. Descent of \([m]\beta\)
along \(\alpha\) gives \(u\). If \(F_T\subseteq G_T\),
descend \(\beta_T\) itself to \(v\). Then \(u_T=mv\).
Conversely, from \(u_T=mv\) we get a homomorphism
\(v\alpha_T-\beta_T:X_T\to B_T[m]\). It is zero. Indeed
the target is affine over \(T\) and \(X_T\) has universally
only base functions, so the map factors through the base
and is determined at the origin. Hence \(F_T\subseteq G_T\).
Factoring through \([m]:A_T\to A_T\), an fppf quotient by
its kernel, proves the equivalence with the third condition.

For the last condition apply Theorem~\ref{ib:corr-product}
to \(C=A\times_Y B^\vee\). Subtracting the pullbacks of
the restrictions to the two axes leaves a normalized class.
It gives a pointed map \(A_T\to\Pic_{B_T^\vee/T}\) landing
in \(B_T\). Indeed on each geometric fibre the image is
connected and contains zero, and this fibrewise condition
defines the dual abelian scheme
(\S\ref{ib:eval}, \cite[Corollary~4.6]{picard:LaurentSchroer}).
The map is additive by the cube argument of
\S\ref{ib:corr-pairs}. The inverse construction pulls back
the Poincar\'e bundle. These operations are additive and
commute with base change. Hence a root projects to a
division of \(u_T\), and a division gives an actual line
whose class is a root.

Since the neutral part comes from the two axes, the same
calculation after quotienting gives a split decomposition
of fppf sheaves
\[
  \NS_{C/Y}\simeq\NS_{A/Y}\oplus\NS_{B^\vee/Y}
               \oplus\underline{\operatorname{Hom}}_Y(A,B).
\]
Here the Hom sheaf consists of group homomorphisms.
Even if the individual components of a section of the
quotient sheaf can be represented by lines only locally,
the homomorphism in its third component is defined
over the test itself. Division of the cross class in this
sheaf therefore gives exactly the same criterion. On
geometric fibres this computes ordinary divisor classes.
The second factor on folio~289 is written with \(B\).
In the elliptic example one can identify \(B\) with its
dual by the origin polarization.

Finally take the ideal of \(G\) in \(X\) and map it into
\(\OO_F\). Locally on \(Y\), take all coefficients of its
image in a basis of the finite free algebra of \(F\).
The ideal generated by the coefficients is independent of
the basis, and vanishes after a base change precisely when
\(F_T\subseteq G_T\). Indeed one is testing the zero map
from the restricted ideal to \(\OO_F\), and the algebra
of \(F\) commutes with base change. These ideals therefore
give the desired closed subscheme.
\end{proof}

\begin{example}[The two elliptic quotients]\label{ib:ns-wild}
For each prime \(p\) and each \(r\geq1\), in both equal
characteristic \(p\) and mixed characteristic \((0,p)\),
there is an abelian surface over a complete discrete
valuation ring for which the cokernel of specialization
of the geometric N\'eron--Severi groups contains an element
of order \(p^r\). The surface is \(A\times B^\vee\) as
on scan~290. For the use of \(A\times B\) and the multiplicity
of the special cycle compare Example~\ref{ib:ks-pair}. One can take \(A,B\) to have isomorphic
supersingular special fibres.
\end{example}

\begin{proof}
The construction for \(r=1\) is Grothendieck's, with the
subgroup conditions just explained. Claude Opus~5.5
\cite[\S4.4]{ib:claude57} gives the closure argument.
We make the base extensions explicit and apply the same
argument at level \(m=p^r\).

Take an algebraically closed field \(k\) of characteristic
\(p\). First choose an elliptic curve over \(k[[t]]\)
with ordinary generic fibre and supersingular special
fibre. In characteristic two use
\[
                        y^2+txy+y=x^3 .
\]
This is the first curve of \eqref{ib:shear-curves} below
\cite[Part D, D1]{ib:picard-study}. Its discriminant is
\(1+t^3\), and a point other than the origin is fixed by
inversion precisely if \(tx+1=0\). There is such a point
geometrically just on the generic fibre.

For odd \(p\), use the Hasse invariant of the Legendre
family in the form recalled by Adolphson and Sperber
\cite[p.~1]{ib:legendre-hasse}, who refer to Igusa.
Write \(d=(p-1)/2\). For \(y^2=x(x-1)(x-\lambda)\) the
coefficient is
\[
                  H(\lambda)=(-1)^d
                         \sum_{i=0}^d\binom di^2\lambda^i .
\]
Here is the calculation over the field of either fibre.
For \(D=Y^2Z-X(X-Z)(X-\lambda Z)\), the cubic sequence
identifies \(H^1(\OO_E)\) with \(H^2(\mathbf P^2,\OO(-3))\).
Frobenius on the latter in this identification raises a
\v Cech representative to its \(p\)-th power and multiplies
by \(D^{p-1}\), since \(D^p=D\,D^{p-1}\). On the generator
\(1/(XYZ)\) only the coefficient of \((XYZ)^{p-1}\) in
\(D^{p-1}\) survives. To get the power \(Y^{p-1}\) choose
\(d\) factors \(Y^2Z\). Since
\(\binom{p-1}{d}=(-1)^d\) in the field, there remains the
coefficient of \(X^dZ^d\) in
\((X-Z)^d(X-\lambda Z)^d\), as displayed.

After linearizing Frobenius by the field twist, this is
the differential of pullback on the dual curves, hence
of Verschiebung under the origin polarizations
\cite[Proposition~7.34]{picard:AbelianVarieties}.
See also Corollary~\ref{ib:pic-power}.
Indeed tangent vectors to the Picard scheme are represented
by transition functions \(1+\epsilon a_{ij}\), and pullback
acts on their coefficients. Relative Frobenius is radicial
of degree \(p\) and its composite with Verschiebung is
\([p]\). Thus one gets \(p\) geometric points in \(E[p]\)
if \(H\ne0\), and just one otherwise, since a degree \(p\)
isogeny with zero differential is purely inseparable.
Now \(H\) has degree \(d>0\), \(H(0)=(-1)^d\), and
\(H(1)=(-1)^d\binom{2d}{d}=1\) in \(k\).
Take \(\lambda=\lambda_0+t\) for any root \(\lambda_0\).
The resulting cubic is smooth, since both \(\lambda\) and
\(\lambda-1\) are units.

In mixed characteristic lift the coefficients of the smooth
special Weierstrass equation to \(W(k)\), keeping its unit
discriminant. In either construction denote the elliptic
scheme by \(X\). On the geometric generic fibre in
characteristic zero choose two distinct coordinate summands
in \(X[m]\simeq(\ZZ/m)^2\). In equal characteristic take
\(F_1\) to be the kernel of the \(r\)-fold relative
Frobenius and \(G_1\) the cyclic group generated by a
geometric point of exact order \(m\). Such a point is
obtained by lifting a nonzero point of order \(p\) successively
under \([p]\). The first group is connected of length \(m\),
the second \'etale of length \(m\). The choices are defined
over a finite extension of the fraction field, possibly
inseparable. Replace the ring by its integral closure in that
extension. It is again a complete discrete valuation ring
with residue field \(k\).

In \(X[m]\) take scheme-theoretic closures \(F,G\) of the
two groups. They are finite flat of rank \(m\), since their
coordinate rings are finite torsion-free modules over the
valuation ring. The group operations restrict by schematic
density, also on the products by flatness. The two closed
fibres must coincide. Indeed \(X_0[m]\) is supported at
the origin, and on a smooth curve there is only one
subscheme of given positive length supported at a given
rational point. The ideal in its local ring is the
corresponding power of the maximal ideal.

The two abelian quotients have relative dimension one,
since the quotient maps are finite and surjective.
Their special fibres are canonically identified and
supersingular. In fact a geometric point of
order \(p\) there would lift under the isogeny to a point
killed by \(pm\) on \(X_0\).

Use \(u\) of Lemma~\ref{ib:ns-criterion}. Identifying the
two special quotients, one has \(u_0=[m]\).
On the geometric generic fibre \(u_1\) is not divisible
even by \(p\). Otherwise \(u_1=pw\) would imply
\(w\alpha_1=[p^{r-1}]\beta_1\), by the same cancellation
as in the lemma. This requires
\([p^{r-1}]F_1\subseteq G_1\). In characteristic zero
the summands meet only at zero, and in characteristic \(p\)
the left side is a nontrivial connected group, since the
kernel of \(r\)-fold Frobenius on an ordinary elliptic curve
has multiplicative type and is geometrically \(\mu_{p^r}\).
Indeed its Cartier dual is the kernel of iterated
Verschiebung, \'etale and cyclic of order \(p^r\)
\cite[Corollary~1.3(ii)]{ib:oda69}. Cyclicity follows from
the order \(p\) of the group of geometric points killed by
\(p\) on the twisted elliptic curve.

Write \(w_0\) for the cross class given by the identity of
the common special quotient. Formation of the Poincar\'e
bundle commutes with specialization. Thus the cross class
\(\bar u_1\) specializes along this trait to \(p^r w_0\).
Specialization is injective here by
Proposition~\ref{ib:ns-special}, since the geometric
generic N\'eron--Severi group is torsion-free
\cite[Corollary~7.25]{picard:AbelianVarieties}. If
\(p^{r-1}w_0\) were the specialization of a class \(w\),
we would have \(pw=\bar u_1\), which the cross projection
excludes. This gives the asserted order.
\end{proof}

\paragraph{How far the root extends.}
For a calculation on nonreduced bases, set \(p=m=2\) in
the first family, \(V=k[[s]]\), \(t=s^{2a}\), \(a\geq1\).
The second subgroup on the generic fibre has nonzero point
\[
                     (x,y)=(s^{-2a},s^{-3a}) .
\]
In coordinates \(z=x/y,\ w=1/y\) at infinity it is the
section \((s^a,s^{3a})\). The equation
\(w+tzw+w^2=z^3\) makes \(z\) a parameter. In the completed
local ring \(V[[z]]\) the two closures have equations
\[
                       F:\ z^2=0,\qquad
                       G:\ z(z-s^a)=0 .
\]
The first is the Frobenius kernel. The second cuts out the
union of the two sections, since the product of their ideals
is their intersection here. Indeed a multiple of \(z\)
vanishing at \(s^a\) has its other factor vanishing there.
Both groups are finite over the complete base with closed
fibre supported at the origin. Their coordinate rings are
already complete at the closed point, so these presentations
compute the groups over \(V\). In the free algebra of \(F\)
the second equation becomes \(-s^a z\). The closed subscheme
of Lemma~\ref{ib:ns-criterion} is therefore
\(\Spec V/(s^a)\). It is also the scheme-theoretic
image of the scheme of roots in Proposition~\ref{ib:ns-divisible},
applied to the product. The product is projective over
the trait with geometrically integral fibres, so its Picard
scheme exists \cite[Theorem~3.1]{ib:fga232}. Indeed the universal root
forces factorization through this closed subscheme and
the descended homomorphism gives a root over it. In
particular all these families have
the same two answers on geometric fibres. On
\(V/(s^b)\) the root exists exactly for \(b\leq a\).

\paragraph{A different source of the same torsion.}
Maulik and Poonen \cite[Example~3.12]{ib:maulik-poonen}
use an elliptic curve with complex multiplication and
\emph{ordinary} reduction. In their example \(p\) splits in
the imaginary quadratic field, and a \(p\)-isogeny
passes from the maximal order \(\mathcal O\) to the order
\(\ZZ+p\mathcal O\) on the geometric generic fibre. On the
special fibre the two curves have the same endomorphism
order \(\mathcal O\). Indeed the degree \(p\) quotient there
is a Frobenius twist in one direction or the other. The
connected kernel gives relative Frobenius, and for the
\'etale kernel apply this to the dual isogeny. Frobenius
twisting over a perfect field preserves the endomorphism
ring. For the square of the second curve the cross projection
of Lemma~\ref{ib:ns-criterion} identifies the defect with
the inclusion of orders. The two degree summands specialize
isomorphically. Thus the cokernel has order \(p\), even
though the ranks agree. This is a different pair of fibres
from the ones on scan~289.

For the comparison with higher powers see Christensen
\cite[\S1.1, pp.~3--4]{ib:christensen18}. In the same
split situation an order \(\ZZ+p^r\mathcal O\) specializing
into \(\mathcal O\) gives a cyclic quotient of order
\(p^r\), as is seen on a basis \(1,\omega\) of \(\mathcal O\).
The calculation concerns geometric endomorphisms. A
bound on the exponent in a fixed equal-characteristic
family over a suitable open is a separate question.
For example, the lifting assertion of
\cite[Theorem~1.0.4, proof for projective families on
pp.~17--18]{ib:christensen18} concerns a smooth proper
morphism of finite type schemes over an algebraically
closed field \(k\) of characteristic \(p\). On some dense
open there is to be one \(N\) for the traits
\(\Spec k[[t]]\) in that open. For a line on the closed
fibre, if its \(p^n\)-th power extends for \(n\geq N\),
its \(p^N\)-th power extends. The projective argument
passes through a bound for the cokernel on logarithmic
Hodge--Witt classes, then uses Morrow's lifting criterion
\cite[Theorem~3.4(ii) and Corollary~3.7]{ib:morrow-log}.
Here the total space and closed fibre are regular,
\(k[[t]]\) is complete and finite over its ring of
\(p\)-th powers, and properness makes the formal lift
effective. Compare the formulation by powers of the line
in \cite[Theorem~2]{ib:dejong-artin}. There the input
is a lift of the integral crystalline class, crystalline
direct images are locally free crystals of finite rank,
and \(H^1(\OO)\) and \(H^0(\Omega^1)\) of the closed
fibre vanish. The proof lifts the \(p^2\)-th power,
using the crystalline ideal to measure the obstruction
on successive square-zero thickenings. The elliptic
products do not satisfy these vanishings.
Example~\ref{ib:ns-wild} varies the quotient
with \(r\) and retains the supersingular point. It gives
no lower bound on such an open.

There is also a rational question. In Ambrosi's
\cite[Definition~1.4.2.1, Theorem~1.4.2.2 and \S3.2]{ib:ambrosi21}
the comparison defining an NS-generic point is made
after tensoring the geometric groups with \(\QQ\).
For a smooth projective family over a smooth geometrically
connected variety over a finitely generated field, openness
of the image of the fundamental group of the point in
the monodromy image on \(H^2_{\mathrm{\acute et}}(-,\QQ_\ell(1))\),
with \(\ell\) invertible, suffices. In positive characteristic
the proof spreads the family out over a finite field
and transfers the condition to a comparison of Frobenius
eigenspaces, permitting the use of Morrow's variational
theorem for divisor classes. A finite index such as the
one between the two quadratic orders is invisible in
this comparison.

\subsection{Which Tate module detects a direct factor?}
\label{ib:ns-tate}

On \cite[scans 291--292, folios 290--291]{ib:montpellier57}
the subscript and superscript have opposite variances.
We follow them here. Put \(D=\QQ_p/\ZZ_p\). For a
\(p\)-primary torsion abelian group \(M\), the two functors
are
\[
  T_p(M)=\Hom(M,D),\qquad
  T^p(M)=\varprojlim_n M[p^n]=\Hom(D,M).
\]
The first description on the sheet also writes \(T_p(M)\)
as the inverse limit of \(\Hom(M[p^n],D)\) under restriction.
Indeed \(M\) is the union of the subgroups \(M[p^n]\).
For \(T^p(M)\) the transition from \(n+1\) to \(n\) is
multiplication by \(p\), since \(p^{-(n+1)}\) represents
a point of \(D\) whose multiple by \(p\) is represented
by \(p^{-n}\). In particular the \(T_\ell\) in the
Kummer sequence above has the \emph{superscript} variance
of this sheet. Compare \cite[D01--D03]{ib:57-pinch},
\cite[P8--P9]{ib:proof-pic-lef} and
\cite[\S4.5]{ib:claude57}. In Oda's notation
\cite[Definitions~3.5--3.8, Proposition~3.9(i),(iv),(vii),
pp.~82--84]{ib:oda69}, after forgetting the operators and
taking the Witt ring of \(\mathbf F_p\), his \(D(M)\)
corresponds to \(T_p(M)\) here and his \(T_p M\) to
\(T^p(M)\). We spell out the elementary argument, including
the finite part.

\begin{proposition}[The two modules on folio 290]\label{ib:ns-modules}
The following are equivalent for \(M\).
\begin{enumerate}
\item \(M[p]\) is finite.
\item \(M\) embeds in \(D^n\) for some finite \(n\).
\item \(M\simeq F\oplus D^\rho\) with \(F\) finite
and \(\rho\) finite.
\end{enumerate}
On these groups \(T_p\) gives an anti-equivalence with
finitely generated \(\ZZ_p\)-modules, and composition gives
a natural isomorphism
\[
 T^p(M)\ \xrightarrow{\ \sim\ }\
              \Hom_{\ZZ_p}(T_p(M),\ZZ_p).
\]
After killing finite groups, \(T^p\otimes_{\ZZ_p}\QQ_p\)
gives an equivalence with finite-dimensional
\(\QQ_p\)-vector spaces.
\end{proposition}

\begin{proof}
A \(p\)-power torsion element has a canonical action of
\(\ZZ_p\) through the appropriate finite quotient. All
additive maps respect this action. Divisible \(p\)-primary
groups are injective as abelian groups. Indeed, given
a map on a subgroup, to extend it to one further generator
one need only solve the equation given by its least
positive multiple already in the subgroup, if any. This
is possible by divisibility. A maximal such extension
therefore has the whole group as domain.

Embed \(M[p]\) in \(D^n[p]\) using a basis. Extend to
\(M\to D^n\) by injectivity. Its kernel is zero since any
nonzero \(p\)-primary subgroup meets \(M[p]\) nontrivially.
Conversely an embedding gives finiteness. More generally
if \(M\) is divisible, choose a basis of \(M[p]\), of any
cardinality, and lift each basis vector successively under
multiplication by \(p\). This gives a map from the direct
sum of as many copies of \(D\) to \(M\). It is injective
by the same argument. Its image is divisible, hence splits
off, and the complement has zero \(p\)-torsion, so vanishes.
Together with the primary decomposition of a torsion
group this proves the opening assertion on folio~290.

Every endomorphism of \(D\) is given by compatible scalars
modulo \(p^n\), hence by a unique element of \(\ZZ_p\).
For \(M\subseteq D^n\) the module \(T_p(M)\) is a quotient
of \(\ZZ_p^n\) by injectivity of \(D\). Let \(K\) be the
kernel. Its common annihilator in \(D^n\) is exactly \(M\).
In fact a nonzero class of \(D^n/M\) has a character
nonzero on it, first on its cyclic subgroup and then by
extension. Consequently evaluation identifies
\[
        M=\Hom_{\ZZ_p}(T_p(M),D).
\]
The structure theorem over \(\ZZ_p\) gives the third
description of \(M\). Conversely, on finite cyclic modules
and on \(\ZZ_p\) evaluation into the double dual with
values in \(D\) is an isomorphism, and hence on all finite
sums of these. This proves the anti-equivalence. The
largest divisible subgroup \(M^0\) is intrinsic. The
integer \(\rho\) is the \(\mathbf F_p\)-dimension of \(M^0[p]\) and the
finite quotient \(M/M^0\) determines the isomorphism
class of \(F\), without a preferred splitting.

Composition \(D\to M\to D\) is the claimed pairing. It
gives the indicated isomorphism on \(D\) and on finite
groups, hence on \(M\). In particular \(T^p\) forgets
exactly the finite summand. In fact for a finite
\(p\)-group \(F\) every component of a compatible system
belongs to \(p^aF\) for all \(a\), hence is zero. This
applies in particular to the finite quotient of quadratic
orders above. The inclusion itself is
still detected by tensoring the two \emph{orders} with
\(\ZZ_p\), since the index there is still \(p^r\).
These two operations have different effects.

Exactness of \(T^p\) already fails for
\[
 0\longrightarrow D[p]\longrightarrow D
                   \xrightarrow{p}D\longrightarrow0 .
\]
On lattices the last map becomes multiplication by \(p\)
on \(\ZZ_p\). It becomes invertible over \(\QQ_p\).
In general discard the finite summands by inverting maps
with finite kernel and cokernel. Between sums of \(D\)
the maps are matrices over \(\ZZ_p\). A square matrix
has finite kernel and cokernel on these groups exactly
when its determinant is nonzero, by diagonal reduction.
A rectangular matrix with that finiteness property must
likewise have equal source and target ranks. Every rational
matrix is an integral matrix divided by a power of \(p\),
and equality is checked after clearing denominators.
This proves the assertion about the quotient category.
Exactness there also follows from exactness of \(T_p\)
and duality of finite-dimensional vector spaces.
\end{proof}

\begin{corollary}[Testing a direct factor]\label{ib:ns-factor}
Let \(f:M\to N\) be a homomorphism between divisible
\(p\)-primary groups of finite corank and let \(H\) be
a \emph{nonzero} finite abelian \(p\)-group. The following
conditions are equivalent.
\begin{enumerate}
\item \(T_p(f)\) is injective with free cokernel.
\item \(T_p(f)\otimes H\) is injective.
\item \(T_p(f)\bmod p\) is injective.
\item \(T^p(f)\) is surjective.
\item \(f\) has a right inverse.
\item \(M[p]\to N[p]\) is surjective.
\end{enumerate}
One may add that \(\Hom(H,M)\to\Hom(H,N)\) is surjective.
\end{corollary}

\begin{proof}
Reduce the matrix of \(T_p(f)\) over the discrete valuation
ring \(\ZZ_p\) to Smith form. The first three conditions
each say that every source basis vector has a diagonal
entry and all those entries are units. In the tensor test
a missing entry or a nonunit kills a copy of \(H[p]\),
which is nonzero. The transpose matrix on the dual
lattices gives the fourth condition. Splitting the inclusion
and using the anti-equivalence gives the fifth and its
converse. Restriction identifies \(T_p(M)/p\) with the
dual of \(M[p]\) with values in \(D[p]\), as one sees
on each copy of \(D\). This gives the sixth condition.
Finally a right inverse lifts every map out of \(H\).
Conversely write \(H\) as a sum of cyclic groups. Lifting
all maps from one summand of order \(p^b\) gives
surjectivity on \(p^b\)-torsion, and multiplication by
\(p^{b-1}\) gives it on \(p\)-torsion by divisibility.
\end{proof}

In (i bis) of folio~291 the test group can also be allowed
to range over \emph{all} finite abelian \(p\)-groups.
With a single group \(H=0\) the tensor test would accept
even the zero map \(D\to D\). Dropping divisibility would
raise another difficulty. The map \(0\to\ZZ/p\) is
surjective on the covariant Tate modules but has no right
inverse. Even for divisible groups mere surjectivity of
\(f\) does not suffice, as multiplication by \(p\) on
\(D\) shows.

For the geometric distinction return to the ordinary
generic fibre of Example~\ref{ib:ns-wild} in characteristic
\(p\). The connected subgroup \(F_1\) has only the identity
as a geometric point. Testing its inclusion in \(G_1\)
on points would predict a root on the generic fibre.
The restriction of \(\beta_1\) to \(F_1\) is nonzero
as a morphism to \(B_1[p^r]\) and zero on geometric
points. Compare
\cite[D04]{ib:57-pinch}, \cite[Corollary~5.11]{ib:oda69} on the full \(p\)-kernel
and the discussion of cote~54 in \S\ref{ib:shear}.

\section{A torsion class with no specialization}
\label{ib:variation-sign}

On \cite[scan 309, (d)]{ib:montpellier57} the question is
finite type. On scan~310, (5), properness occurs on the
same line, and the insertion in the next line gives the
smooth case of the projectivity question
\cite[S28--S29]{ib:57-pinch}. The overwritten number on the
following line is uncertain. Its mathematical question is
whether universal openness would suffice in a normal family.
We separate these assertions without assigning the negative
marginal answer to any one of them.

For the smooth projective family with geometrically connected
fibres, Corollary~\ref{ib:projective-pieces} gives the
projectivity of \(P^\tau\) over a noetherian base
\cite[Corollary 4.2]{picard:FGA},
\cite[Exercise and Answer 6.18]{ib:kleiman}.
For a proper flat family with geometrically normal fibres
and represented Picard scheme, over a locally noetherian
base, Proposition~\ref{ib:normal-neutral} gives finite type.
If the geometric N\'eron--Severi groups are torsion-free,
\(P^\tau\) has exactly the neutral support. It is then also
proper. Indeed its reduction has that property and reduction
does not affect universal closedness. This proves the
qualification about torsion on scan~310 in this sense.

\begin{theorem}[The missing sign character]\label{ib:missing-sign}
Put \(R=\mathbf C[[t]]\), \(S=\Spec R\) and \(\eta=D(t)\).
There is a flat projective family \(X/S\) with geometrically
integral normal surface fibres and a section for which
\[
            P^\tau_{X/S}\simeq S\amalg\eta
                        \ \subset\ (\ZZ/2\ZZ)_S .
\]
Here the identity has all of \(S\) as its summand.
In particular \(P^\tau_{X/S}\) is separated, \'etale,
of finite presentation and universally open over \(S\).
It is not proper.
\end{theorem}

The construction and the failure to extend the generic
line are from \cite[Part E, E4.N]{ib:picard-study}.
For the computation of the whole fppf sheaf see
\cite[\S\S1, 3 and 6]{ib:variation-paper} and the two
calculations in \cite[N]{ib:sign-comparison,ib:sign-audit}. Compare
\cite[item 254]{ib:second-picard} and the question following
\cite[Corollary 2.4]{picard:FGA}. The feature to watch is
that the cover has a regular total space and the quotient
map acquires fixed points. We first explain the vanishing
used on the cover.

\subsection{The complete intersection upstairs}

\begin{lemma}[The numerical group of a complete intersection]
\label{ib:ci-trivial}
Let \(Z\subset\mathbf P^n_S\) be a closed subscheme flat and finitely presented
over \(S\), with geometric fibres global complete intersections
of dimension at least two. Then \(P^\tau_{Z/S}=0\) as an
fppf sheaf.
\end{lemma}

\begin{proof}
Over an algebraically closed field the assertion is
\cite[Theorem 1.1.8(iii)]{ib:cz}. The Koszul resolution
gives \(H^0(\OO_Z)=k\) and \(H^1(\OO_Z)=0\), since the
negative terms of the resolution have only top cohomology
on projective space and the length is at most \(n-2\).
Consequently the Picard scheme is unramified at its unit,
so the neutral group is trivial. It suffices to exclude
torsion in the group of actual lines. In the proof of
Cotner and Zavyalov the Hodge comparison for a complete
intersection and the flat Lefschetz theorem identify
\(H^1_{\mathrm{fppf}}(-,\mu_\ell)\) on \(Z\) and the ambient
space for every prime, including the characteristic.
The units agree and Kummer now gives the assertion.

Here is also the cone argument of \v{C}esnavi\v{c}ius and
Scholze \cite[Theorem 7.2.1 and Corollary 7.2.3]{ib:cs-purity}.
It explains why the singular surface case is included.
The homogeneous ring \(A\) is the full section ring, by
the same resolution. At the vertex \(\mathfrak m\) the
local ring is a complete intersection of dimension at
least three. For every \(r>0\), purity for flat cohomology
\cite[Theorem 6.2.3]{ib:cs-purity} gives
\(H^i_{\mathfrak m}(A_{\mathfrak m},\mu_r)=0\) for \(i=1,2\).
Localization therefore identifies \(H^1(-,\mu_r)\) there
with its value on the punctured local spectrum. Since the local ring
has trivial Picard group, Kummer kills the torsion in
the Picard group of the puncture.

In applying the injection into this last group one can
use the full graded module
\[
          M(L)=\bigoplus_{j\in\ZZ} H^0(Z,L(j)).
\]
To work with a sum starting at zero as on p.~89 of
\cite{ib:cs-purity}, first twist the representative of
the class modulo \(\OO_Z(1)\). Indeed an embedding
\(L\hookrightarrow \OO_Z(a)^{\oplus h}\) comes from
generators of the twisted dual. The resolution shows that
\(H^0(\OO_Z(m))=0\) for \(m<0\), so there are only finitely
many negative degrees to retain. Replacing \(L\) by
\(L(-a)\) for \(a\) sufficiently large removes all of them.
Without a shift even \(L=\OO_Z(1)\) has a section in
degree \(-1\).

The module is finite by Serre's theorem and is the module
of sections of the pullback of \(L\) on the punctured
affine cone. Indeed the projection to \(Z\) is affine
with direct image of the structure sheaf
\(\bigoplus_{j\in\ZZ}\OO_Z(j)\). This description respects
tensor products on the puncture. If the pullback is
trivial on the local puncture, \(M(L)_{\mathfrak m}\)
is free of rank one. To see this, localization commutes
with taking sections on the finite principal cover of
the punctured cone, and the local ring has depth at least
two. A homogeneous generator modulo \(\mathfrak m\)
therefore gives an isomorphism from a shift of \(A\)
to \(M(L)\). In fact it does so after localization and
the graded kernel and cokernel vanish, since any nonempty
closed homogeneous support includes the vertex.
Sheafification gives \(L\simeq\OO_Z(b)\). Conversely
the twisting sheaf pulls back to a trivial line. This
proves the injection of \(\Pic(Z)/\ZZ[\OO_Z(1)]\) into
the Picard group of the local puncture. The hyperplane
class has infinite order by degree on a curve, so
\(\Pic(Z)\) itself has no torsion.

For the relative assertion take a line representing a
numerically trivial class after an fppf base change
\(T\to S\). It is trivial on every geometric fibre.
The same Koszul calculation gives \(h^0=1,\ h^1=0\)
there. Cohomology and base change give an invertible
direct image and an evaluation isomorphism. Explicitly,
locally use a finite free complex for cohomology in
nonnegative degrees. Split off the unit entries of the
differentials at the point. In the remaining complex
the term of degree zero has rank one and that of degree
one vanishes. The evaluation map is an isomorphism on
every fibre and hence everywhere. Thus the original
class vanishes even on nonreduced tests, as in
\cite[\S3]{ib:variation-paper}.
\end{proof}

\subsection{The four fixed points}

\begin{proof}[Proof of Theorem~\ref{ib:missing-sign}]
Use coordinates \(x_0,\ldots,x_5\) in \(\mathbf P^5_R\).
Let \(Y\) be cut out by
\[
  M(t)(x_0^2,\ldots,x_5^2)^{\mathrm t}=0,\qquad
  M(t)=
  \begin{pmatrix}
  1&1&1&1&1&1\\
  0&1&2&3&5&7\\
  0&1&2+t&9&25&49
  \end{pmatrix}.
\]
The three equations in the squared coordinates cut out a
relative plane by the last three columns. Squaring on
projective space is finite locally free, as is seen on
each coordinate chart by using the square-free monomials
as basis. Hence \(Y\) is finite flat over the plane,
flat over \(R\), and a complete intersection in each
geometric fibre.

For clarity, the following verifies the minor test in
\cite[Part E, E4.N]{ib:picard-study} and
\cite[\S6]{ib:variation-paper} without listing twenty
determinants. Compare the secant computation in
\cite[N, \S1]{ib:sign-comparison}. In the affine plane with
coordinates the
second and third entries of a column, the five fixed points
are on \(y=x^2\), with parameters \(0,1,3,5,7\). No three
are collinear, and all six first coordinates are distinct.
The moving point is \((2,2+t)\). For fixed parameters
\(a,b\), the ordinate of the secant at \(2\) is
\(4-(2-a)(2-b)\). Thus a special collinearity requires
\((2-a)(2-b)=2\). Among distinct numbers of
\(\{2,1,-1,-3,-5\}\) only \(2,1\) give this product.
The ordered minor on \(0,1,2\) is \(t\), and every other
three-column minor is a unit.

The Jacobian has columns \(2x_i M_i\). A point on \(Y\)
needs at least three nonzero coordinates since each pair
of columns is independent. A singular point of a fibre
therefore occurs only in the special fibre, with support
exactly \(0,1,2\). Its squared coordinates are proportional
to \((1,-2,1,0,0,0)\), giving four projective points.
At any of them set \(x_2=1\). The first two equations
eliminate \(x_0,x_1\) \'etale locally, since their Jacobian
determinant in those variables is \(4x_0x_1\). Subtracting
the second equation from the third leaves
\[
                  t+6x_3^2+20x_4^2+42x_5^2=0.
\]
Thus the four singularities of the special fibre are
ordinary double points and \(Y\) is regular. The geometric
fibres are Cohen--Macaulay and regular in codimension one,
hence normal. The Koszul resolution gives connectedness,
so they are integral.

Let \(g\) negate the last three coordinates and fix the
first three. Its fixed locus in projective space consists
of the two coordinate planes. The plane of the last three
coordinates misses \(Y\) since the last three columns are
independent. The other plane meets \(Y\) exactly at the
four points above. In particular the involution acts
freely on the generic fibre.

\medskip
\noindent\emph{The quotient.}
Take \(q:Y\to X=Y/\langle g\rangle\). One may take
\(\operatorname{Proj}\) of the invariant graded ring.
Indeed the six squares give invariant charts covering the
source, the homogeneous ring is finite over the subring of
squares, and invariants commute with localization at a
square. Thus the charts are affine quotients by a finite
group and the resulting morphism is finite surjective.
The invariant ring is finite over the homogeneous coordinate
ring of the plane in the squared coordinates. Consequently
\(X\) is projective over \(R\). On each chart averaging
by \((1+g)/2\) splits off the invariants and commutes
with every base change. This proves flatness over \(R\)
and identifies the geometric fibres as quotients. Invariants
of a normal domain are normal, by testing integral elements
in the larger fraction field. The geometric fibres of \(X\)
are therefore normal integral surfaces. A smooth point
of the special fibre of \(Y\) away from the four points
lifts over \(R\) by henselian lifting. Its image supplies
the promised section. The Picard scheme of \(X\) exists
by \cite[Theorem 3.1]{ib:fga232}.

\medskip
\noindent\emph{Failure of extension.}
Over \(\eta\) the free involution gives a finite \'etale
torsor, and descent of the trivial line with sign
linearization gives a line \(L_-\) of order two. It stays
nontrivial geometrically. Otherwise a trivialization would
give an anti-invariant global unit on the cover, whose only
global functions are constants. If the class extended
over \(S\), it would be represented by an actual line
\(L\), by the section and universal functions. The pullback
\(q^*L\) would be trivial on the generic fibre. On the regular
scheme \(Y\) a rational trivialization would have divisor
supported on \(Y_0\), hence a multiple of
\(Y_0=\operatorname{div}(t)\). Thus \(q^*L\) would be trivial.
Its canonical linearization in a trivialization would be
given by a unit of \(R\) restricting to \(-1\), hence
equal to \(-1\). At every fixed point the natural action
on a pulled-back fibre is the identity. This is the
contradiction in the first argument of E4.N.

\medskip
\noindent\emph{The group on arbitrary tests.}
By Lemma~\ref{ib:ci-trivial} one has \(P^\tau_{Y/S}=0\).
For this particular surface one can see the fibre
calculation without a purity theorem. We use the Euler
characteristic argument of \cite[N, \S2]{ib:sign-comparison}. On either
geometric fibre \(V\) adjunction gives
\(\omega_V=\OO_V\). Thus \(\chi(\OO_V)=2\), by the
Koszul calculation and duality. A numerically trivial
line \(M\) has \(\chi(M)=2\) by
Proposition~\ref{ib:num-criteria}. If nontrivial, neither
\(M\) nor \(M^{-1}\) has a nonzero section. A nonempty
effective Cartier divisor would have positive intersection
with the hyperplane. Duality would now give
\(\chi(M)=-h^1(M)\leq0\). This argument applies on the
nodal fibre itself, which is Gorenstein.

For any \(S\)-scheme \(T\), take a class of \(P^\tau_{X/S}(T)\).
Locally for the fppf topology represent it by a line and
trivialize the pullback to \(Y_T\), as one may since pullback
preserves numerical triviality. Its linearization is a
unit \(c\) on \(T\) satisfying \(c^2=1\), by universal
functions on \(Y\). The unit is independent of the
trivialization, since a change is also a base unit.
Tensoring the line by a base line makes no change either.
Consequently \(c\) descends to \(T\) and depends
multiplicatively on the given class.

The idempotents \((1\pm c)/2\) decompose \(T=T_+\amalg T_-\).
No geometric point of \(T_-\) can lie over the special
point, by the fixed-point argument. Thus \(T_-\) factors
through \(\eta\). On \(T_+\) an equivariant trivialization
of the pullback gives a trivialization downstairs, by
\[
 (q_*q^*L)^{\langle g\rangle}
     =L\otimes(q_*\OO_Y)^{\langle g\rangle}=L
\]
after the indicated base changes. The projection formula
and the averaging projector suffice here, even at the
branch points. On \(T_-\) tensor with \(L_-^{-1}\) to
reduce to the same trivial character. Conversely, use
the trivial class on \(T_+\) and the sign class on
\(T_-\). These constructions are inverse and commute
with base change, giving the asserted group scheme.
The nonidentity summand is open and closed and its image
in \(S\) is exactly \(\eta\). This proves the claimed
failure of properness.
\end{proof}

The distinction from the local factoriality hypothesis
in \cite[Proposition 2.3(ii)]{picard:LaurentSchroer} is
visible at each of the four images. On the punctured
local scheme of the special fibre at such a point the
free involution defines a sign line. It cannot be trivial.
An anti-invariant unit upstairs on the puncture would
extend with its inverse across the missing point by
normality in dimension two. Its value at the fixed point
would be its own negative, impossible for a unit.
Here the finite cover of the local scheme is local since
there is just one point above its closed point. A factorial
normal local domain has trivial Picard group on this
puncture, by closure of Weil divisors. Thus the geometric
special fibre fails local factoriality precisely where the
character encounters a stabilizer. Elsewhere the quotient
is smooth.

In particular universal openness does not yield properness
in the proposed implication on scan~310. The same example
distinguishes closedness inside the Picard scheme from
existence of a specialization. A class defined over \(S\)
and numerically trivial at \(\eta\) stays numerically
trivial by Proposition~\ref{ib:normal-neutral}. The missing
sign class is defined only over \(\eta\).

\section{A torsion component only on the closed fibre}
\label{ib:variation-vertical}

In the preceding surface a character exists generically and
encounters a stabilizer at specialization. In Raynaud's
surface the action stays free. What changes is the condition
for a character to kill the commutator. This time a component
appears over the closed point. It gives simultaneous tests for
the openness questions on \cite[scan 309, (c), and scan 310,
(3)--(4)]{ib:montpellier57} and for the implication about
flatness at the top of scan~311.

Let \(k\) be an algebraically closed field of characteristic
two, \(R=W(k)\), \(S=\Spec R\) and \(s=\Spec k\).
Write \(G\) for the group of Chapter~\ref{degree:chapter},
with the same formulas over \(R\). Recall that
\[
  (z,a,b)(z',a',b')=(zz'(-1)^{ba'},a+a',b+b'),
  \qquad z^2=1,\quad a,b\in\ZZ/2\ZZ .
\]
This is the case \(e=p-1=1\) with symplectic plane
\((\ZZ/2\ZZ)^2\) in \cite[Lemma 4.2.1]{degree:Raynaud}.
The two standard lifts \(A,B\) are involutions and
\(BA=(-1)AB\), where the sign is in the central \(\mu_2\).
They generate the dihedral group of order eight on the
geometric generic fibre. On the closed fibre they commute,
but the central subgroup still has length two.

\begin{theorem}[Raynaud's surface on arbitrary test schemes]
\label{ib:vertical-two}
Let \(Y\to X\) be a \(G\)-torsor over \(S\) with \(Y\) a
relative global complete intersection of surfaces in projective
space and \(X/S\) smooth and projective. Then
\[
 P^\tau_{X/S}\ \simeq\
 \mu_{2,R}^{\,2}\times_S (S\amalg s).
\]
The second factor in this formula is the subgroup of \((\ZZ/2\ZZ)_S\) with
the whole zero section and just the closed point on section
one. The formula applies both to the quadrics of
Theorem~\ref{thm:degree-two-minimum} and to twenty-one
individually invariant equations of degree \(768\) in the
same representation. Such equations exist for every \(k\)
as above.
\end{theorem}

Raynaud proves nonflatness and specifies the largest flat
subgroup and the special fibre
\cite[Proposition 4.2.4, Lemma 4.2.5 and Remark 4.2.6(i),
pp.~138--139]{degree:Raynaud}. The relative formula and the
invariant equations are from \cite[Part E, E4.H]{ib:picard-study}
and \cite[\S\S1 and 5]{ib:variation-paper}. For the choice of
the residue field, the thickening and the vanishing upstairs
see \cite[324, no.~4, 385, no.~5 and 396, no.~13]{ib:integration-h}.
We first compute the functor without choosing equations.

\begin{lemma}[Descent of the trivial line]\label{ib:trivial-character}
Suppose \(Y\to X\) is a torsor under a finite locally free
group \(D/S\) and the structure map of \(Y\) has direct image
of the structure sheaf \(\OO_S\), universally. Then the kernel
of pullback on the relative fppf Picard sheaves is canonically
the character sheaf
\(\underline{\operatorname{Hom}}_S(D,\mathbf G_m)\).
\end{lemma}

\begin{proof}
Use the descent in \cite[Lemma 4.2.5]{degree:Raynaud} in
the relative form of \cite[\S5]{ib:variation-paper} and
\cite[396, nos.~17--18]{ib:integration-h}. On a test scheme
\(T\), work fppf locally to choose a line bundle representing
the class and to trivialize its pullback. This is possible
also when pullback first gives a line from \(T\). The descent
isomorphism on \(Y_T\times_T D_T\) is multiplication by a unit.
By the hypothesis applied over \(D_T\), that unit comes
uniquely from \(D_T\). Over \(D_T\times_T D_T\) the cocycle
identity now says exactly that the unit is multiplicative.
A change of trivialization comes from the base, so its
coboundary is trivial. A line from the base contributes the
trivial character as well. The locally defined characters
therefore agree. Conversely the character gives a descent
datum on the trivial line, effective by faithfully flat
descent. The two operations are inverse on sheaves. In
particular, commutativity of \(D\) is unnecessary.
\end{proof}

\begin{proof}[Proof of the formula in Theorem~\ref{ib:vertical-two}]
The Koszul calculation in Lemma~\ref{ib:ci-trivial} gives
universal equality of functions on \(Y\) and the base.
It gives geometric connectedness as well, hence geometric
connectedness of \(X\). The smooth fibres of \(X\) are thus
geometrically integral. Corollary~\ref{ib:projective-pieces}
gives representability. By Lemma~\ref{ib:ci-trivial} every
numerically trivial class pulls back to zero. Conversely the
characters computed below are killed by two, so all their
descents belong to \(P^\tau\).

Indeed the restriction of a character to \(\mu_{2,T}\) has
a locally constant exponent \(d\) modulo two. In the basis
\(1,z\), the coefficients of a group-like element are
orthogonal idempotents with sum one, by comparing the
coproduct and the counit. On each of the two resulting open
and closed parts the only possible formula is
\[
        (z,a,b)\longmapsto z^d u^a v^b,\qquad
             u^2=v^2=1 .
\]
The commutator forces \((-1)^d=1\) and substitution in the
product shows that this suffices. For \(d=1\) the condition
is \(2\OO_T=0\) on that part. In particular a test on which
\(2\) is nonzero and nilpotent can have all its points in
residue characteristic two without admitting this character.
This proves the displayed formula with its group law.
\end{proof}

\subsection{Which groups specialize}

The coordinate module is \(R^4\oplus k^4\). Thus the group
is finite, hence proper, and the second summand corresponds
to a nonempty open and closed subscheme mapping to \(s\).
The projection is neither flat nor open. The schematic
closure of the generic group is \(\mu_{2,R}^{\,2}\) in
the first summand. It is the largest flat subgroup, since
the generic fibre of any flat scheme over the trait is
schematically dense.

Every even power map on \(P^\tau\) has image the unit
section. This image contains no neighbourhood of the
special identity. Indeed each of the four sections with
\(u,v=\pm1\), \(d=0\), passes through that point and has
its generic point in every such neighbourhood. The same
argument applied to the open source \(P^\tau\subset P\)
rules out openness of the even power map on \(P\).
This gives a model for the intersecting branches drawn
by (5) on scan~310. For odd powers the
map on \(P^\tau\) is the identity. Compare
\cite[\S5, remark on multiplication]{ib:variation-paper}
and Theorem~\ref{ib:etale-power}.

The two questions in \cite[Remark 3.10]{picard:FGA} can
now be compared directly. On both fibres the reduced
neutral abelian variety, here again denoted by \(A\), is
zero. In the notation of
Section~\ref{ib:variation-ns} one finds
\[
\begin{array}{lcc}
 &\text{geometric generic fibre}&\text{closed fibre}\\
 \hline
 \NS_{\mathrm{tors}}&(\ZZ/2\ZZ)^2&\ZZ/2\ZZ\\
 \operatorname{length}(P^0)&1&4\\
 \operatorname{length}(P^\tau/A)&4&8 .
\end{array}
\]
In fact the four generic characters all specialize to
the identity. The other special point has no lift even
to \(R/(4)\). The last two lengths and the number of
geometric components all change. The tangent dimensions
of \(P\) at zero, hence the dimensions of \(H^1(X,\OO_X)\)
on the respective geometric fibres, are zero and two.
There is no change in the dimension of the Picard scheme.

The last lines of \cite[scan 310]{ib:montpellier57} read
as \emph{multiplicativity} and compatibility with
specializations, under the name Howard. They give no
operation or comparison map. The tests of multiplicity
in \cite[Part E, E4.H]{ib:picard-study} and
\cite[item 257]{ib:second-picard}, also discussed in
\cite[S33]{ib:57-pinch}, have the numerical answers in the table. They address a possible reading
of the problem. The identity
\(\operatorname{length}(P^\tau/A)=
 |C|\operatorname{length}(P^0/A)\) on each fibre
survives all these changes.

\begin{corollary}[Flatness on the first Witt thickening]
\label{ib:witt-neutral}
Over \(R/(4)\) the fibrewise neutral subfunctor is represented
by \(\mu_2^2\), finite flat of rank four. The full \(P^\tau\)
is nonflat. Over \(R\) the fibrewise neutral subfunctor is
not representable by an algebraic space.
\end{corollary}

\begin{proof}
Over the Artinian base there is just one geometric fibre
up to field extension. Its neutral part is exactly the
summand \(d=0\). The other summand has nonzero coordinate
module \(k^4\), annihilated by \(2\), hence not free over
the local ring \(R/(4)\). This proves the first assertion,
as in \cite[H]{ib:sign-audit}.

Over the trait we use the colliding sections argument of
Laurent and Schr\"oer \cite[Proposition 2.2]{picard:LaurentSchroer},
in its formal neighbourhood. If an algebraic space \(J\)
represented the subfunctor, the section \((-1,1,0)\), in
coordinates \((u,v,d)\), would give compatible points of
\(J(R/(2^n))\) for every \(n\geq1\). Choose an affine
\'etale chart at a lift of the common closed point. Such
a lift exists over \(k\) since \(k\) is algebraically
closed. Formal \'etaleness lifts the points uniquely to
compatible points of this chart once the closed lift has
been fixed. As \(R\) is complete, the compatible maps from the
coordinate ring of the chart give an \(R\)-point of it. Its
image in the affine \(P^\tau\) agrees with \((-1,1,0)\)
modulo every \(2^n\), hence equals that section. Its
generic point is outside the identity component, a
contradiction.
\end{proof}

Thus the flatness implication on \cite[scan 311]{ib:montpellier57}
already fails over a base on which the neutral subgroup
exists. Over the trait it is important to specify the
functor. The maximal flat subgroup has disconnected generic
fibre. The simultaneous reduced neutral abelian subgroup
exists here and is zero. In the marked Igusa problem of
Chapter~\ref{igusa:chapter} the reduced neutral group of the
special fibre is elliptic. Theorem~\ref{igusa:flat-picard}
concerns deformations of that particular surface.

\subsection{Invariant equations and a stable space of equations}

We finish the existence assertion of Theorem~\ref{ib:vertical-two}.
In the Godeaux construction as used by Serre
\cite[\S20, Proposition 15, pp.~50--51]{degree:Serre}, one
embeds the projective quotient and cuts by a linear space
missing the image of the nonfree locus. If the desired
dimension is \(r\), Serre's inequality (49) requires
codimension \emph{strictly} greater than \(r\). For the
general choice of representation in (a) on p.~51 one can
always take \(r+1\) copies of the regular representation of
a finite constant group. Each nonidentity element has every
eigenspace of codimension at least one per copy, and a
projective fixed point lies in an eigenspace. The \(r\)
copies suggested there give equality in (49) for a group of
order two, since the fixed vectors have dimension \(r\) in
dimension \(2r\). The extra copy suffices without changing
the rest of the proof. In Raynaud's construction with finite
flat groups one must also exclude infinitesimal stabilizers
\cite[Lemma 4.2.2 and Proposition 4.2.3]{degree:Raynaud}.

For our action take \(P'=\mathbf P_R^{23}\), and use
\(C,L,C^\circ\) and \(H=G/\mu_2\) of
Chapter~\ref{degree:chapter}. Thus \(C\) is the central
quotient, \(L\) gives the embedding by weight-zero quadrics
and pulls back to \(\OO_{P'}(2)\). The central map is a
torsor over the smooth open \(C^\circ\) where both parity
blocks occur. Let \(C_*\) be the complement in \(C^\circ\)
of the fixed schemes of the three nonidentity elements
of \(H\). On the special fibre the central map is a
universal homeomorphism. The missing points downstairs
therefore come from the two projective weight spaces or
from fixed points of nonidentity translations on the
coordinate indices. Each weight space has projective
dimension eleven. Each translation exchanges twelve pairs
and in characteristic two has just the eigenvalue one.
Thus \(\dim(C_k\setminus C_{*,k})\leq 11\).

The map \(C_*\to V=C_*/H\) is a finite \'etale torsor.
Indeed each orbit in the quasi-projective scheme lies
in an affine open and the action is free. Apply Gabriel's
quotient theorem \cite[Theorem 4.1(iv) and \S5]{ib:gabriel-v}.
In Gabriel's affine argument the
coordinate ring of the quotient is the equalizer of the two structure maps. Freeness makes
the map from the tensor square over this ring onto the
algebra of arrows surjective. A basis of that algebra over
the object ring can locally be chosen among the pullbacks
by the other projection, after faithfully flat extension
to an infinite residue field. The groupoid identities
then show by taking equalizers that the same elements
form a basis over the invariant ring. This gives the
torsor isomorphism. The passage to invariant affine opens
uses a norm to shrink an affine neighbourhood of the
\emph{whole} orbit. In particular \(V/S\) is smooth of
relative dimension \(23\), and the \(H\)-linearized
\(L|_{C_*}\) descends to an invertible sheaf on \(V\).

There is a useful precaution about norms in this argument.
For a section \(f\) and its norm, nonvanishing downstairs
means nonvanishing at \emph{every} point of the orbit.
In the notation of the addition \cite[Remark 5.1, p.~269]{ib:gabriel-v}
the open \(Y_{N(f)}\) is the complement of the image of
the zero locus, and can be smaller than \(p((X_0)_f)\).
For two exchanged points a section with values zero and
one illustrates the distinction. To obtain the neighbourhood
in \((*)\), choose the section to avoid the whole finite
fibre and to vanish outside the given saturated open. Over
an affine noetherian base, twist the ideal of the complement
by a large power of the ample bundle and use generation
together with prime avoidance for the finite set of points.
More explicitly, a finite set on a quasi-projective scheme
over an affine base has an affine neighbourhood. On it
choose a section of the ideal nonzero at all the points
by prime avoidance. To make this argument with homogeneous
sections, take the embedding given by a very ample power.
In the homogeneous ideal of the boundary, choose a form
outside each of the finitely many point primes. Discard
primes contained in others. For each remaining prime
multiply the corresponding form by homogeneous elements
from every other prime outside this one and raise the
products to a common positive degree. Their sum avoids
all the primes and vanishes on the boundary. One may
take a power to impose a prescribed closed structure.
This supplies the required simultaneous choice.

\paragraph{The norm system.}
Order the coordinates as in Chapter~\ref{degree:chapter}.
Give every monomial of degree \(192\) and central weight
zero a coefficient \(u_\alpha\), and put
\[
  F=\sum_\alpha u_\alpha x^\alpha,\qquad
  F\,A(F)\,B(F)\,AB(F)
            =\sum_{|\beta|=4} u^\beta p_\beta .
\]
This is the system of \cite[Part E, (E4.H.4)--(E4.H.7)]{ib:picard-study}
and \cite[\S5]{ib:variation-paper}. The two lifts commute
on the weight-zero forms. The coefficients \(p_\beta\)
are invariant integral forms on \(P'\) of degree \(768\)
and invariant sections of \(L^{384}\) on \(C\).
The number of variables and the number of coefficients,
including repetitions and zero coefficients, are
\[
  h=\tfrac12\left(\binom{215}{23}+\binom{107}{11}\right),
      \qquad b=\binom{h+3}{4}.
\]
Indeed the parity projection averages the degree-\(192\)
coefficients of \((1-z)^{-24}\) and
\((1-z)^{-12}(1+z)^{-12}\) over the integers.
Over \(k\) the \(p_\beta\) have no base point on \(C_k\).
One can choose \(F\) avoiding all points in a given orbit
since the degree-\(192\) coordinate powers have no common
zero and \(k\) is infinite. Its norm is a linear combination
of the \(p_\beta\).

The descended sections on \(V_k\) span first jets at each
closed point \(v\). The first neighbourhood of \(v\) has
length \(24\). Its preimage in \(P'_k\) has length
\(8\cdot24=192\). A finite subscheme of length \(m\) in
projective space over \(k\) imposes independent conditions
in degree \(m-1\) and above. To see this, choose a hyperplane
missing its support and filter its affine algebra by total
degree in the affine coordinates. Starting from dimension
one, the filtration increases strictly until it fills the
algebra, since equality at any step gives stability under
all the coordinates. Homogenize using the chosen hyperplane.

We may thus prescribe every section of \(\OO(192)\) on
the preimage. Projection onto weight zero is exact by the
central grading. Descent along the central torsor now gives
all sections of \(L^{96}\) on the four sheets over the
first neighbourhood. The sheets split because the local
Artin ring has algebraically closed residue field. In a
trivialization from downstairs prescribe the desired jet
on one sheet and the value one with zero derivative on
the other three. Its norm gives the prescribed jet.
This proves the assertion using only sections that lift
over \(R\).

\paragraph{The incidence and the lift.}
In the space of \(21\)-tuples of linear combinations, a
fixed point of the excluded locus costs \(21\) independent
value conditions. On \(V_k\) a singular common zero costs
the same \(21\) values and failure of full row rank in
a \(21\times23\) derivative matrix. The latter costs
three more conditions. Indeed the rank-\(j\) stratum has
dimension \(j(21+23-j)\), by choosing the image and a
surjection onto it. Thus the two bad incidences project
into subsets whose closures have codimension at least
\(21-11\) and \(24-23\), respectively.
The complement has a \(k\)-point, also for
\(k=\overline{\mathbf F}_2\).

Lift its \(21b\) coefficients to Witt representatives.
For a completely specified generic choice one can instead
start with the algebraic closure of
\(\mathbf F_2(c_{i\beta})\) in independent variables
and take \(\sum_\beta[c_{i\beta}]p_\beta\) for the \(i\)-th
equation. The good open in the special fibre is defined
over \(\mathbf F_2\). This explains both the existential
choice of field in \cite[\S1]{ib:variation-paper} and the
prescribed-field version in \cite[324, no.~4]{ib:integration-h}.

Let \(Z\) be the common zero scheme in \(C\). It meets the
special fibre since the \(21\) homogeneous pullbacks in
\(24\) variables cannot have just the vertex as their common
zero. The intersection with \(C\setminus C_*\) is proper over
the local base and misses its closed point, so is empty.
The failure locus for independence of the differentials
on \(Z\) is empty for the same reason. Here we use that
\(C_*\to V\) is \'etale. As in the lifting argument in
Chapter~\ref{degree:chapter}, \(Z/S\) is therefore smooth of
relative dimension two. The inverse image \(Y\) in \(P'\)
is a flat relative complete intersection by flat pullback
of the regular sequence. The quotient \(X=Z/H\) is smooth
and projective, by \'etale descent and descent of the
linearized ample bundle along this free action. The two
torsor isomorphisms compose to give the \(G\)-torsor
\(Y\to X\) as in Chapter~\ref{degree:chapter}. This proves
the remaining assertion of Theorem~\ref{ib:vertical-two}.
At no point did we need formation of the full invariant
ring of \(H\) to commute with reduction modulo two.

\paragraph{Two other choices of sections.}
In \cite[H, \S3]{ib:sign-comparison} one uses instead
transfers on the central quotient. On the embedded \(C_k\),
at one of four distinct translates take a product \(h_0\)
of the squares of three linear forms, one through each
other translate and none through the chosen point. The
first jet of \(h_0\) vanishes at those three points.
For \(f\) of degree \(378\) the sum of the translates of
\(h_0 f\) therefore realizes arbitrary first jets at the
chosen point. Indeed \(h_0\) is a unit there in a local
frame and the very ample embedding supplies all first
jets. The factors lift as ambient forms. For base point
freeness add the \(96\)-th powers of norms of linear forms.
One can also interpolate directly on the length-\(192\)
preimage in degree \(768\), using zero jets on the other
three sheets, then project to weight zero and sum over
\(H\) as in \cite[396, no.~4]{ib:integration-h}.
There is no division by four in either transfer.

The jet conditions also allow a normal covering
surface on the special fibre \cite[H, \S3]{ib:sign-comparison}.
Indeed the differential of the central map has rank
\(22\) in the charts \(w=t^2\) of Chapter~\ref{degree:chapter}.
The same jet argument gives codimension \(21+(22-21+1)=23\)
for a singular zero at a specified point upstairs. For
a general tuple the singular set has dimension at most
zero. The complete intersection is Cohen--Macaulay and
regular in codimension one, hence normal by Serre's
criterion. This extra choice is unnecessary for
Lemma~\ref{ib:ci-trivial}.

Finally the degree question in \cite[\S10]{ib:variation-paper}
asks for a free complete intersection in this representation
over \(W(\overline{\mathbf F}_2)\). Its answer is two by
Theorem~\ref{thm:degree-two-minimum}. Indeed the common-degree
equations of a stable complete intersection generate its
ideal in that degree, by the Koszul resolution, so their
span is stable. This answer allows the equations to be
permuted or combined linearly. The norm calculation gives
a sufficient degree when each equation must be invariant.
Indeed the liftable invariant quadrics alone have the nonempty
base locus \(\mathcal B\) of Chapter~\ref{degree:chapter}
on the special fibre. The lift \(AB\) fixes its points,
since their even coordinates are fixed by all of \(H\)
and their odd coordinates by the image of \(AB\).

\subsection{The primary part in equal characteristic}

The remaining distinction in Corollary~\ref{ib:pic-sigma} can
also be made on surfaces. The ingredients are Raynaud's
Heisenberg construction and his observation about equal
characteristic \cite[Lemma 4.2.1 and Remark 4.2.6(iii)]{degree:Raynaud}.
We spell out a choice of pairing for the Picard question.
The observation in (iii) concerns de Rham cohomology. The
calculation below uses only characters.

\begin{proposition}[A vertical primary component]
\label{ib:vertical-primary}
Take \(S=\Spec k[[t]]\) with \(k\) algebraically closed of
characteristic two, and write \(s=\Spec k\).
There is a smooth projective family of geometrically
connected surfaces over \(S\) with
\[
 P^\rho=P^\tau\simeq \alpha_{2,S}^{\,2}\times_S(S\amalg s),
 \qquad
 P^\sigma=P^0=\alpha_{2,S}^{\,2}
\]
where the second equality is on the summand of index zero.
In particular \(P^\rho\) is open and closed in \(P\), and
\(P^\sigma\) is flat. The projection \(P^\rho\to S\) is
not open.
\end{proposition}

\begin{proof}
Use the evaluation pairing of \(\alpha_2\) with its Cartier
dual, after multiplication of one argument by \(t\).
Explicitly, \(\alpha_2\) is the additive group with equation
\(x^2=0\). A character over any algebra has the form
\(1+u x\), and comparison on two arguments gives exactly
\(u^2=0\). Thus the pairing is \(1+t y x'\) with values in
\(\mu_2\). It is multiplicative separately in the two
additive arguments because \(y^2=(x')^2=0\).
Use the same central extension as above with this pairing,
\[
 (z,x,y)(z',x',y')
   =\bigl(zz'(1+t y x'),\, x+x',\,y+y'\bigr)
   \quad\text{on }\mu_2\times_S\alpha_2\times_S\alpha_2 .
\]
Separate multiplicativity gives the cocycle identity. The identity is
\((1,0,0)\), and the inverse of \((z,x,y)\) is
\((z(1+t y x),x,y)\). The resulting group \(D\) is finite
locally free of rank eight. The two axes in the additive
coordinates split separately. In particular the commutator
on them with the second axis first has central coordinate
\(1+t y x'\).

Apply \cite[Proposition 4.2.3]{degree:Raynaud} to this
finite flat group over the local base. We recall why the
construction applies to an infinitesimal special fibre.
See also Kothari \cite[Propositions 3.4--3.5 and
Corollary 3.7]{ib:kothari}. Take lines in three copies of
the regular representation. On the special fibre the group
is the product \(\mu_2\times\alpha_2^2\). A nontrivial
stabilizer is local and has nonzero Lie algebra by Nakayama's
lemma. Hence some nonzero infinitesimal translation preserves
the line. On the eight-dimensional algebra of functions
such a translation acts by
\[
       a z\partial_z+b\partial_x+c\partial_y .
\]
For \(a\ne0\) the two central weights give different
eigenvalues with generalized eigenspaces of dimension four
each, since the additive part squares to zero. For \(a=0\)
a linear change of \(x,y\) reduces the operator to
\(\partial_x\) with kernel of dimension four. In three
copies the eigenlines for a fixed direction therefore
have dimension at most eleven. The directions range in
\(\mathbf P^2\), so the bad locus has dimension at most
thirteen in \(\mathbf P^{23}\).

To complete the construction, take the projective quotient,
using the norm of the hyperplane bundle
\cite[Theorem 4.1 and \S5]{ib:gabriel-v}. The image of the
bad locus has the same dimension bound since the quotient
map is finite. On the complement the map is a torsor.
The quotient there is smooth, since flatness and geometric
regularity descend by this faithfully flat map. In a very
ample power on the quotient take \(21\) general hyperplanes
on the special fibre. They avoid the bad locus and meet
transversally on the smooth open by the same incidence
count as above. Lift their coefficients. Properness and
the relative Jacobian criterion put their whole intersection
in the free quotient and give a smooth projective surface
family \(X\). Its inverse image \(Y\) is a relative complete
intersection since the equations pull back to forms of
positive degree and the map is flat around their common
zeros. Koszul again gives geometrically connected fibres
and universal equality of functions.

To apply Lemma~\ref{ib:trivial-character}, write a character
on each central exponent part in the only possible form
\[
       z^d(1+u x)(1+v y),\qquad u^2=v^2=0 .
\]
For \(d=0\) these conditions suffice. For \(d=1\) the commutator
condition on a test algebra \(B\) is
\[
             t y x'=0\quad\text{in } B[y,x']/(y^2,(x')^2).
\]
Since \(yx'\) is a basis monomial, this says \(t=0\) in
\(B\). It is also sufficient. Lemma~\ref{ib:ci-trivial}
and the fact that the characters square to one now give
the asserted \(P^\tau\). All component indices have
two-power order, and the zero summand has geometrically
connected fibres. The other summand is open with image
\(s\), proving the last assertion.
\end{proof}

All geometric identity components in this example are
finite. Thus even with the hypothesis excluding additive
subgroups in \cite[corollary after Lemma 2.6, p.~233]{picard:FGA},
openness of the primary locus \emph{in} \(P\) must be
distinguished from universal openness \emph{over} \(S\).
The assertions there on the prime-to-characteristic part
hold as proved in Section~\ref{ib:variation-components}.
In equal characteristic zero the primary locus is the
neutral locus, and is covered by the same openness result.

\paragraph{Variation even with a flat torsion group.}
For a comparison in any positive characteristic \(p\),
use the commutative group of Kothari
\cite[Lemma 2.1, pp.~343--344]{ib:kothari}. Its dual has
algebra over \(k[[t]]\)
\[
       B=k[[t]][x,y]/(x^p,y^p-tx),\qquad
       \Delta(y)=y\otimes1+1\otimes y+t y\otimes y .
\]
Here \(k\) is algebraically closed of characteristic \(p\).
The \(p^2\) monomials \(x^i y^j\) with \(0\le i,j<p\)
are a basis, by the two successive monic equations. The
relation and flatness force the corresponding expression
for \(\Delta(x)\). Since the mixed tensor term in
\(\Delta(y)^p\) is \(t^p y^p\otimes y^p=t^{p+2}x\otimes x\),
division by \(t\) gives
\[
  \Delta(x)= x\otimes1+1\otimes x+t^{p+1}x\otimes x .
\]

Over the generic field \(1+t y\) is group-like and
identifies \(\Spec B\) with \(\mu_{p^2}\). The antipode is
already defined over the base, sending \(y\) to
\(-y/(1+t y)\) and \(x\) to \(-x/(1+t^{p+1}x)\).
These denominators are units by nilpotence. The Hopf
identities can now be checked on the generic fibre by
freeness. The special fibre is \(\alpha_p^2\).

Use \(D=\Spec B\) itself for the torsor in
\cite[Proposition 4.2.3]{degree:Raynaud}. The dimension-two
case also follows from \cite[Corollary 3.7]{ib:kothari}.
The same two lemmas give \(P^\tau=D^\vee\) since
multiplication by \(p^2\) kills \(D\), as one sees first
generically and then by flatness. This is finite flat of
rank \(p^2\), with fibres
\[
  (\ZZ/p^2\ZZ)_{\bar\eta}
     \qquad\text{and}\qquad
  \alpha_{p,k}^{\,2}.
\]
For the latter duality a character of \(\alpha_p\) has
constant term one. Comparing the coefficient of
\(X^{j-1}Y\) in the character identity gives
\(j a_j=a_1a_{j-1}\) for \(1\le j<p\), and
\(0=a_1a_{p-1}\). Thus the character is the truncated
exponential in \(a_1 X\) with \(a_1^p=0\). Conversely
those formulas suffice by the binomial theorem and
the parameter adds under multiplication of characters.

Hence the geometric torsion in \(\NS\) goes from cyclic
of order \(p^2\) to zero even with a finite flat \(P^\tau\).
Here the quotient by the reduced neutral abelian variety
keeps constant length. Every generic character extends
by properness and specializes to the identity, so the
argument of Corollary~\ref{ib:witt-neutral} again rules
out representability of the fibrewise neutral functor.
Using the dual group instead for the torsor gives
\(P^\tau=D\), with trivial geometric component group on
both fibres and tangent dimension rising from one to two.
The two choices separate the jump in the tangent space
from the loss of components.

\section{Fixed line bundles on a quotient}
\label{ib:quot-product}

Grothendieck begins with a product and divides by a finite group
\cite[scans 284--288, folios 283--287]{ib:montpellier57}.
There are two reasons for doing this. The quotient can have a
Picard scheme of constant dimension whose tangent space grows.
Moreover, one can calculate the change from the action on a
single factor. We first explain what survives of this last
assertion if one asks for the \emph{whole} Picard scheme.
The distinction occurs twice on the first sheet, in an insertion
of the dual abelian scheme and in the marginal sequence for
the N\'eron--Severi group. See also
\cite[F03, P09--10 and R02]{ib:57-pinch} and
\cite[items 212--215]{ib:second-picard}.

\subsection{Equivariant maps and the two projections}

Let \(A\) and \(B\) be projective, flat and finitely presented
over a scheme \(S\), each with only base functions universally.
Let a finite constant group \(\Gamma\) act on both over \(S\).
Assume that \(A\) has a \(\Gamma\)-fixed section \(e\) and
that the action on \(B\) is free. The first example has \(A\)
an abelian scheme with its zero section. We take freeness to
mean that every nonidentity element acts without fixed geometric
points. Having no point fixed by the \emph{entire} group would
allow stabilizers.
Write
\[
\begin{array}{ccc}
 A\times_S B&\xrightarrow{\ q\ }& X=(A\times_S B)/\Gamma\\
 \big\downarrow{\scriptstyle\operatorname{pr}_B}&&
                     \big\downarrow{\scriptstyle f}\\
 B&\xrightarrow{\ u\ }&Y=B/\Gamma .
\end{array}
\]
The action above is diagonal. The right vertical arrow has
the section \(j\) induced by \(e\). It is the projection to
\(B\) that appears on the covering side of the square in the
margin of scan~284.

The horizontal arrows are finite \'etale torsors, including
in characteristics dividing \(|\Gamma|\)
\cite[Tag 07S7]{picard:Stacks}. The square is cartesian,
as is seen by trivializing \(u\). In particular when \(A\)
is abelian and the automorphisms preserve zero, \(X\) is
an abelian scheme over \(Y\). The quotients are flat and
finitely presented over \(S\) by \'etale descent, and proper.
For the latter assertion, universal closedness follows by
surjectivity from upstairs, and the inverse image of the
diagonal under the product covering is a finite union of
closed graphs. They have only base functions universally
by descent. They are also projective in the sense of
admitting a relatively ample line. Tensor the translates
of such a line upstairs. The permutation of the factors
linearizes the tensor product. The descended line is ample
on every fibre by finite surjectivity
\cite[Lemma 30.17.2]{picard:Stacks}, hence relatively ample
by the argument of \S\ref{ib:ample-classes}.

Abbreviate \(P_{Z/S}\) to \(P_Z\). On \(P_A\) let
\(\gamma\) act by \((\gamma_A^{-1})^*\). Write
\(\underline{\operatorname{Hom}}_\Gamma(B,P_A)\) for
the sheaf of equivariant maps, with no condition at an
origin of \(B\). Even if both factors have origins, the
constant maps will be essential.

\Needspace{8\baselineskip}
\begin{proposition}[The whole Picard sheaf of the quotient]
\label{ib:quot-whole}
Restriction along \(j\) and the family of restrictions to
\(A\) over \(B\) give an isomorphism
\[
 P_X \ \xrightarrow{\ \sim\ }\ P_Y\times_S
                \underline{\operatorname{Hom}}_\Gamma(B,P_A).
\]
If \(A\) is an abelian scheme and the action preserves zero,
there are exact sequences
\begin{align*}
 0&\longrightarrow\underline{\operatorname{Hom}}_\Gamma(B,A^\vee)
 \longrightarrow\underline{\operatorname{Hom}}_\Gamma(B,P_A)
 \longrightarrow(\NS_{A/S})^\Gamma,\\
 0&\longrightarrow P_A^\Gamma
 \longrightarrow\underline{\operatorname{Hom}}_\Gamma(B,P_A)
 \longrightarrow
 \underline{\operatorname{Hom}}_{\mathrm{gr}}(A,P_B^\tau)^\Gamma .
\end{align*}
Neither sequence asserts surjectivity at the right.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{ib:pic-tower} to \(X\to Y\to S\).
After base change by \(u\), the sheaf \(P_{X/Y}\)
is \(P_A\times_S B\). Thus a section over \(Y_T\)
is a map \(h:B_T\to P_{A_T/T}\) for which
\[
                 \gamma_A^* h(\gamma_B b)=h(b).
\]
This explains the inverse in the action. The analogous
convention for the universal line underlies the contragredient
action in \cite[cote 47, scans 3 and 11(5)]{ib:archive-en-ii}.
The section \(j\) gives the splitting. Concretely a line
with zero restriction class along \(j\) can be normalized
there. On \(A\times B\) the isomorphisms expressing
equivariance are then unique if required to respect the
normalization. This gives descent even on nonreduced tests.

For the first sequence use \(A^\vee=P_A^\tau\), since the
N\'eron--Severi group of an abelian variety has no torsion
\cite[Corollaries 7.23 and 7.25]{picard:AbelianVarieties}.
The quotient by this open flat subgroup is unramified
by Proposition~\ref{ib:num-quotient}. Here we use the
Picard space of the projective smooth family with
geometrically integral fibres. A map from \(B_T\) to
the quotient descends to \(T\). Indeed, its two pullbacks
to \(B_T\times_T B_T\) agree on geometric points by
connectedness and their equalizer is open. Descent along
\(B_T\to T\) gives the assertion. Taking equivariant
maps now gives the first sequence. In particular
\((A^\vee\times B)/\Gamma\) in the insertion on scan~284
accounts for the dual part of \(P_{X/Y}\). Even over a
point an ample line on a positive-dimensional abelian
variety supplies a class outside this part.

For the second sequence, first forget equivariance.
Modulo the constant maps the middle sheaf is
\(\operatorname{Corr}_S(A,B)\) by the tower lemma and
Theorem~\ref{ib:corr-product}. The identification sends
a line \(L\) to the map
\[
            a\longmapsto [L|_{\{a\}\times B}]\,
                             [L|_{\{0\}\times B}]^{-1}.
\]
It is additive by the cube argument of
\S\ref{ib:corr-pairs} and lands in \(P_B^\tau\) by
connectedness on geometric fibres. Conversely any such
homomorphism is a pointed family. Locally choose a
section of \(B\) to realize it by a normalized line.
Changing this auxiliary section changes the lift by
a constant map to \(P_A\). Thus before taking fixed
points the correspondence arrow is surjective as a
map of sheaves. It is equivariant for the action
\(v\mapsto(\gamma_B^{-1})^*v\gamma_A^{-1}\).
Taking fixed points preserves its kernel.
\end{proof}

\paragraph{The hypothesis on coinvariants.}
Here is a sufficient geometric reading of the condition
on \(A_\Gamma\) on scan~286. On each geometric fibre
assume that
\[
   \prod_{\gamma\in\Gamma} A\longrightarrow A,\qquad
   (a_\gamma)\longmapsto\sum_\gamma(\gamma a_\gamma-a_\gamma)
\]
is surjective on points. Suppose also that \(\Gamma\)
acts trivially on \(P_B^\tau\). An equivariant
homomorphism \(v\) annihilates this sum. On a geometric
fibre its kernel contains every closed point of the
reduced variety \(A\), hence is all of \(A\). Here the
target Picard scheme over the field is separated.
Over any test the equality of \(v\) with zero is now
automatic by the open diagonal of the correspondence
sheaf (Theorem~\ref{ib:corr-sep}). Thus one obtains
the first formula marked by a circled star,
\[
                         P_X\simeq P_Y\times_S P_A^\Gamma .
\]
In particular translations of an abelian \(B\) act
trivially on \(B^\vee\) by the square formula. Inversion
on \(A\) gives the surjective summand \([-2]\).

The last line of scan~286 changes the letter \(A\) to
\(M\) in a condition on an Albanese variety. For example,
over an algebraically closed field, let \(M\) be a smooth
projective connected pointed variety with fixed origin
and let \(B\) be abelian with a translation action.
Every correspondence gives a pointed map \(M\to B^\vee\).
It factors through the Albanese by its universal property.
Uniqueness makes the resulting homomorphism equivariant.
The same surjectivity condition on the Albanese therefore
suffices, again using unramifiedness on test schemes. This
argument uses both the fixed origin and an abelian target
for the universal property.

Omitting the conditions on scan~286 would even lose the
Poincar\'e bundle when \(\Gamma=1\) and \(A=B\) is an
elliptic curve. Identify the curve with its dual. The
restriction class varies as the identity of the curve,
whereas an exterior product has constant restriction class.
See \cite[Part D, D0]{ib:picard-study} and
\cite[\emph{Shearing actions and simultaneous Picard varieties},
remark on the full product]{ib:variation-paper}.

This also gives the scope of the two product formulas
in Grothendieck's letter to Tate of 5 February 1962
\cite[p.~24]{picard:Letters}. For his \(\widehat A\)
take our first factor \(A\). With the natural splitting,
his first display on the whole Picard functor requires
that the equivariant families be constant. The example
with the Poincar\'e bundle tests it already for the trivial
group. Even a faithful nontrivial action need not suffice.
Take an elliptic curve \(D\) in characteristic different
from two, let \(A=D^2\) with the involution
\((1,[-1])\), and translate \(B=D\) by a nonzero
point of order two. A map \(B\to P_A\) obtained from
\[
             B\longrightarrow B/\Gamma
                 \xrightarrow{\ \widehat u\ } B^\vee
                 \hookrightarrow A^\vee
\]
is equivariant and nonconstant, using the first factor
for the last inclusion. Here \(\widehat u\) means the
dual isogeny after the principal polarization of
\(B/\Gamma\). The second display of the letter, for
torsion components, suffices for the questions that
follow it. We prove it next under the hypotheses
specified above.

\subsection{The torsion components}

A class in \(P_X^\tau\) already has zero correspondence
upstairs. This observation removes the two conditions
on the group action just used. The formulation with a
fixed section will also apply when the first factor is
a singular curve.

\Needspace{8\baselineskip}
\begin{theorem}[Torsion components of the quotient]
\label{ib:quot-tau}
Under the hypotheses at the beginning of
\S\ref{ib:quot-product}, one has, compatibly with
arbitrary base change,
\[
           P_X^\tau\simeq P_Y^\tau\times_S(P_A^\tau)^\Gamma .
\]
If \(A,B\) are abelian schemes, the action on \(A\)
preserves zero and the action on \(B\) is by translations
through an embedding \(\Gamma_S\hookrightarrow B\), this reads
\begin{equation}\label{ib:quot-dual}
             P_X^\tau\simeq Y^\vee\times_S(A^\vee)^\Gamma .
\end{equation}
The fixed points are taken scheme-theoretically.
\end{theorem}

\begin{proof}
We use the rigidifications of
\cite[\emph{Shearing actions and simultaneous Picard varieties},
quotient lemma]{ib:variation-paper} and the observation on the
base in \cite[study 396, no.~2]{ib:integration-h}.
On each geometric fibre pullback by \(q\) detects membership
in \(P^\tau\). Indeed, if a power of \(q^*L\) is
algebraically trivial, its norm is algebraically trivial.
Taking norms by the determinant of finite locally free
direct image, divided by the determinant for the trivial
line, carries a connected family of lines to a connected
family and commutes with the parameter change. Since
\(\operatorname{Nm}_q(q^*L)=L^{|\Gamma|}\), this suffices.
Compare Lemma~\ref{igusa:picard-descent}.

One can equivalently test degrees on curves by
Proposition~\ref{ib:num-criteria}. For a proper
surjection between proper schemes over a field, take an
integral curve downstairs. In the inverse image of its
generic point take a closed point. Its closure is an
integral curve mapping onto the original one with finite
positive degree. Pullback multiplies the degree of a line
by this integer. In the other direction a contracted curve
gives degree zero automatically, and the same degree formula
applies to the rest. This is the argument of
\cite[lemma on detection under a proper cover]{ib:variation-paper}
and \cite[study 396, no.~12]{ib:integration-h}.

Take a class in \(P_X^\tau(T)\) for any \(T\to S\).
Its first coordinate in Proposition~\ref{ib:quot-whole}
is \(m=j^*L\in P_Y^\tau(T)\), where we may take a line
\(L\) fppf locally. By Theorem~\ref{ib:corr-product}
the pullback to \(A_T\times_T B_T\) is the exterior
product of uniquely determined classes in \(P_A^\tau(T)\)
and \(P_B^\tau(T)\). The second is \(u^*m\), by restriction
at \(e\). Hence the map \(h\) of the proposition is
constant with value the first class \(a\), and equivariance
says \(\gamma_A^*a=a\).

Conversely, rigidify the line of \(a\) at \(e\).
Isomorphisms \(\gamma_A^*L_a\simeq L_a\) preserving the
rigidification exist and are unique. Existence can be
checked locally because an isomorphism between the classes
can be normalized using \(e\). Uniqueness follows since
every unit comes from the base. It forces the cocycle
identity. Pull back to the product and descend to \(X_T\).
The resulting line \(N_a\) is trivialized along \(j\) and
passes the norm test above. The inverse sends \((m,a)\)
to \(f^*m\,[N_a]\). The two restrictions prove this on
the nose as a formula of sheaves. In particular there is
no need to select a section of \(B\). For translations the
group law of \(B\) induces one on \(Y\), smooth proper
with geometrically connected fibres, which gives
\eqref{ib:quot-dual}.
\end{proof}

\paragraph{Where the characters went.}
For translations, pullback by \(q\) in
\eqref{ib:quot-dual} has coordinates
\((m,a)\mapsto(a,u^\vee m)\). The kernel of
\(u^\vee:Y^\vee\to B^\vee\) is the Cartier dual
\(\Gamma^D\), by Oda's description of the kernel of a
dual isogeny \cite[Theorem 1.1 and Corollary 1.3,
pp.~67--71]{ib:oda69}. Trivialize a pulled back line
fppf locally. Its descent datum is a character since
every unit on the covering abelian scheme comes from
the base. A change of trivialization leaves the character
unchanged. Conversely the character linearizes the
trivial line, and the norm test puts its descent in
\(Y^\vee\). Thus the first factor in \eqref{ib:quot-dual}
already includes the character group. This also explains
the difference between the product formula and the
extension by characters for an affine action without a
chosen splitting in Chapter~\ref{igusa:chapter}.

The discreteness assumption on \((A^\vee)^\Gamma\)
at the foot of scan~284 has a stronger use. If its
geometric fibres are discrete and \(B\) is abelian with
the translation action, \emph{every} equivariant map
\(B\to A^\vee\) is constant. Indeed write it as
\(b\mapsto c+v(b)\), with \(v\) a homomorphism by
\S\ref{ib:corr-pairs}. Subtracting the equivariance
identity at zero from that at \(b\) shows that the image
of \(v\) lies in the fixed group. On a geometric fibre a
reduced connected abelian variety admits only the zero
homomorphism into such a group. Unramifiedness of
correspondences gives the conclusion on every test,
even when the fixed group is nonreduced. Thus in this
case the whole first term after zero in the first
sequence of Proposition~\ref{ib:quot-whole} consists
of fixed constants.

\subsection{Forms descend and the tangent map can have a kernel}
\label{ib:quot-hodge}

Continue with the abelian schemes and translations of
\eqref{ib:quot-dual}. Put \(p:X\to S\) and denote by
\(\omega_A,\omega_B\) the bundles of invariant differentials.
Translation identifies the sheaf of differentials on an
abelian scheme with the pullback of its fibre at zero.
Since \(q\) is \'etale, pulling back \(\Omega^1_{X/S}\)
gives the sheaf of differentials of the product. Its
sections are pairs of invariant forms, by the condition
on functions. Descent, with translations acting trivially
on the second summand, gives the formula on scan~287
\[
           p_*\Omega^1_{X/S}=\omega_B\oplus(\omega_A)^\Gamma .
\]
This is an equalizer. After a change of base one must take
the equalizer there. For instance over a mixed-characteristic
trait with residue characteristic two the fixed part for
inversion on a free module is zero, whereas on the closed
fibre the whole module is fixed.

Let \(S=\Spec k\), with \(k\) a field. Combining the
calculation on forms with the tangent space of
\eqref{ib:quot-dual} gives
\[
 \begin{aligned}
 H^0(X,\Omega^1_{X/k})
    &\simeq H^0(B,\Omega^1_{B/k})\oplus H^0(A,\Omega^1_{A/k})^\Gamma,\\
 H^1(X,\OO_X)
    &\simeq H^1(Y,\OO_Y)\oplus H^1(A,\OO_A)^\Gamma .
 \end{aligned}
\]
Indeed \(P^\tau\) is open at the identity, the tangent
functor commutes with the fixed point equalizer and the
first cohomology identification comes from the units
\(1+\epsilon\OO\) over the dual numbers. Writing \(t_A=\Lie A\)
and using \(\dim Y=\dim B\), we obtain
\begin{equation}\label{ib:quot-diff}
 h^1(X,\OO_X)-h^0(X,\Omega^1_{X/k})
        =\dim(t_{A^\vee})^\Gamma-\dim(t_A)_\Gamma.
\end{equation}
Indeed, an invariant linear form is precisely a form
annihilating the span of the differences \(\gamma v-v\).
There is no step here identifying \(t_{A^\vee}\) with
the vector-space dual of \(t_A\).

In the second line the first summand refers to \(Y\).
To see why this matters, compare the invariants calculation
in \cite[\S4.3]{ib:claude57}. On forms, pullback itself
identifies the space downstairs with the invariants
upstairs. On \(H^1(\OO)\) the first summand maps by
\(d u^\vee\) to \(H^1(B,\OO_B)\). Its kernel is
\(\Lie(\Gamma^D)\), even though \(u\) is \'etale.
For a translation of order two on an elliptic curve in
characteristic two, \(\Gamma^D=\mu_2\). The map on this
one-dimensional summand is zero. Its source and target
have equal dimension. Freeness alone therefore cannot
justify computing the second line by invariant pullback.

\Needspace{8\baselineskip}
\begin{example}[Inversion and an order-two translation]
\label{ib:quot-igusa}
Take \(\Gamma=\ZZ/2\ZZ\), acting by inversion on \(A\)
and translation by \(P\) on \(B\). The order condition
on scan~285 means \(2P=0\) and \(P\ne0\) on every
geometric fibre. The map \(\Gamma_S\to B\) identifies
its source with the subgroup formed by the two disjoint
sections. The resulting formula is
\[
                      P_X^\tau=Y^\vee\times_S A^\vee[2] .
\]
For \(A\) of relative dimension \(a\), the second factor
is finite locally free of rank \(2^{2a}\). Indeed
multiplication by two on an abelian variety is a finite
flat surjection of that degree \cite[Tag 0BFG]{picard:Stacks}.
On the abelian scheme the map is proper and quasi-finite,
hence finite, and flat by the fibre criterion applied
to the smooth source and target. For an arbitrary base,
one may also use that an affine finite morphism between
these schemes is locally given by a finite module.
Near a target point choose lifts of a basis on the
fibre over the base point, localized at that target
point. They yield a surjection from a free module by
Nakayama's lemma. The kernel is finitely generated
since the finite morphism is of finite presentation,
and reduces to zero on the fibre by flatness of the
source over the base. Nakayama's lemma kills the kernel. It is of finite
presentation, giving the asserted rank. Thus \(P_X^\tau\)
is flat. Where two is invertible the kernel is \'etale.
In characteristic two its tangent space is \(t_{A^\vee}\),
so smoothness fails if \(a>0\). For \(b=\dim B\) on
a geometric fibre one gets
\[
 \begin{array}{c|ccc}
 &\dim P_X & h^1(X,\OO_X)& h^0(X,\Omega^1_X)\\ \hline
 \operatorname{char} k\ne2 & b & b & b\\
 \operatorname{char} k=2   & b & b+a & b+a
 \end{array}
\]
In particular the two Hodge numbers agree. In characteristic
two the differentials themselves descend from an invariant
frame upstairs. Compare the higher-dimensional construction
in Joshi \cite[proof of Theorem 3.6, up to (3.7)]{ib:joshi}.

For two elliptic curves in characteristic two this is
Igusa's surface in the form described by Jensen
\cite[Example 2.2, p.~205]{picard:Jensen} and by Fong,
Maccan and Modin \cite[Introduction and proof of
Proposition 5.13]{picard:FMM}. For the comparison with
Serre's example see \cite[Remark 5.15]{ib:kleiman}.
The translation forces \(B\) to be ordinary. Over an
algebraically closed field the ordinary \(A\) gives
\(\mu_2\times\ZZ/2\ZZ\) for the second factor. Indeed
the nonzero point splits off the \'etale group and
duality identifies its connected counterpart. For a
supersingular \(A\) all of \(A^\vee[2]\) is connected,
of length four. In Jensen's coordinate it has algebra
\(k[z]/(z^4)\) with
\[
              \Delta z=z\otimes1+1\otimes z+z^2\otimes z^2.
\]
Thus the torsion in the geometric N\'eron--Severi group
has order two in the first case and one in the second.
The neutral component modulo its reduction is respectively
\(\mu_2\) and \(A^\vee[2]\). These are different uses of
the same group of length four.
\end{example}

The factor \(Y^\vee\) works over the base and induces
the reduced neutral Picard scheme of every geometric
fibre. See \cite[Part D, D4]{ib:picard-study} and
\cite[\emph{The Igusa surface and its deformations}]{ib:booki}.
For the surface the projection to \(Y^\vee\) has degree
four, and composition with \(u^\vee\) has degree eight.
This identifies the degree in
Theorem~\ref{igusa:flat-picard} on the product family,
with \(A,B\) here playing the roles of \(E,F\) there.
For arbitrary marked deformations over the Artinian
local rings of Chapter~\ref{igusa:chapter} the degree
eight persists. The existence of the abelian subscheme
is equivalent to vanishing of the graph parameter \(Q\)
of Theorem~\ref{igusa:criterion}. The infinitesimal
example of Theorem~\ref{igusa:infinitesimal-obstruction}
has flat \(P^\tau\) without this subscheme. Thus even
in the deformation problem the two questions at the
end of scan~288 must be distinguished. For the
tangent maps on scan~297 and the two different tests
on scan~294 see \S\ref{igusa:chai}.

There remain the two signs in \eqref{ib:quot-diff},
changes of each of the two dimensions in equal
characteristic, and failure of flatness. The inversion
example cannot give any of these. In the next calculation
a homomorphism in the action and its dual contribute
different differentials.

\section{Frobenius and its dual in a family of quotients}
\label{ib:shear}

The last two lines of \cite[scan 287]{ib:montpellier57}
ask for both signs of \(h^1(\OO)-h^0(\Omega^1)\) and for
variation under specialization. The two signs already
occur on surfaces. What the formula on this sheet gives
is a way to pass from one sign to the other by replacing
one isogeny by its dual. A second application of Frobenius
in the same family will address the two questions about
the Picard scheme on scan~288.

\subsection{The signs on surfaces}
\label{ib:shear-classical}

We give the comparisons in
\cite[\S1, before the theorem on the two Hodge numbers]{ib:variation-paper}
with the differentials made explicit. Write the pair in
the order \(h^1(\OO),h^0(\Omega^1)\).

In Serre's construction
\cite[\S20, Proposition 15 and the examples following it]{degree:Serre}
take a smooth projective complete intersection surface
\(Z\) with free action of \(\ZZ/p\ZZ\) over an algebraically
closed field of characteristic \(p\). Such complete
intersections are obtained by the cuts described in
\S\ref{ib:variation-vertical}. The quotient has pair \((1,0)\)
\cite[Remark 5.15]{ib:kleiman}. Indeed Lemmas~\ref{ib:ci-trivial}
and~\ref{ib:trivial-character} give \(\mu_p\) for the
torsion components of its Picard scheme. See
Example~\ref{ib:serre-v} for the action of Verschiebung
on this subgroup and the power on its Lie algebra.
The vanishing
of \(H^0(Z,\Omega^1_Z)\) follows from the Euler sequence
and the conormal sequence. In the first,
\(H^0(Z,\OO_Z(-1))=0\). In the second the conormal
summands \(\OO_Z(-d_i)\), with \(d_i\) the degrees of
the equations, have zero \(H^1\) by the same Koszul
resolution as in Lemma~\ref{ib:ci-trivial}. A form on
the quotient pulls back injectively since the cover is
faithfully flat and \'etale.

For the other sign consider Mumford's Enriques example
\cite[\S II, pp.~341--342]{ib:mumford61}. It also
illustrates a difference between two formulas that use
the same rational functions. In characteristic two
Mumford takes \(xy/z,xz/y,yz/x\) as coordinates of three
maps to the line. In these coordinates the first
pullback of \(dt\) is \(z^{-2}d(xyz)\), with multipliers
\(y^{-2}\) and \(x^{-2}\) for the other two. Thus the
last display on p.~342, with \(dt\), needs these factors.
The three pullbacks of \(dt/t\) are equal. We show
directly why their common value is regular and nonzero.
The argument uses the conductor as in Cossec, Dolgachev
and Liedtke \cite[Example 1.6.2 and Proposition 1.6.3,
pp.~244--246]{degree:CDL}.

\Needspace{8\baselineskip}
\begin{example}[The form on the normalized sextic]
\label{ib:sextic-form}
Over an algebraically closed field \(k\) of characteristic
two, use homogeneous coordinates \(x,y,z,s\) and a general
quadratic form \(Q\). Let \(T\) have equation
\[
           (xyz+xys+xzs+yzs)^2+xyzs\,Q=0
           \qquad\text{in }\mathbf P^3 .
\]
On the normalization \(\nu:Z\to T\) one has
\(H^1(Z,\OO_Z)=0\), whereas
\[
              \frac{d(xyz/s^3)}{xyz/s^3}
\]
is a nonzero global one-form.
\end{example}

\begin{proof}
We record the local checks since the double lines are
exactly where denominators in the displayed formulas
matter. The general member is integral. For instance
\(Q=xy\) gives on the torus \(s=1\)
\[
                 (1+x^{-1}+y^{-1}+z^{-1})^2+z^{-1}=0 .
\]
In the three reciprocal coordinates one can replace
the first coordinate by the sum in parentheses. Eliminating
the last gives an integral ring after localization. No
coordinate plane is a component, and the locus of forms with a nontrivial
factorization is
closed by projectivity of the multiplication maps. On
the torus variation of \(Q\) prescribes the value and
all three first derivatives at any point, because \(xyz\)
is a unit there. The incidence of singular points thus
has codimension four over each point of a threefold.
The general member is smooth there. Require also that
\(Q\) be nonzero at the vertices and have simple zeros
on each edge. These are simultaneous open conditions on
the coefficients, each nonempty.

On \(s=1\) adjoin in the function field the three functions
\[
               u=yz/x,\qquad v=xz/y,\qquad w=xy/z .
\]
They satisfy
\[
 \begin{gathered}
 u+v+w=xyz+Q,\qquad uv=z^2,\quad uw=y^2,\quad vw=x^2,\\
                 u^2+(xyz+Q)u+y^2+z^2=0
 \end{gathered}
\]
and its permutations, with \(Q=Q(x,y,z,1)\). This is
a finite extension of rings. Off the torus at least
two of \(x,y,z\) vanish. Along \(x=y=0\), \(z\ne0\),
both \(u,v\) are units. Over the vertex one of \(u,v,w\)
is a unit by the sum formula. Where \(u\) is invertible
put \(x=yz/u\). The equation in \(u,y,z\) becomes
\[
       u^2+uQ(yz/u,y,z,1)+y^2z^2+y^2+z^2=0 .
\]
This gives the whole chart. It agrees on the torus,
and the Laurent polynomial has no factor \(y\) or \(z\)
which could give an extra component there. On \(y=0\)
the derivative in \(u\) is \(Q(0,0,z,1)\).
When that vanishes the derivative in \(z\) is
\(u\,\partial_z Q(0,0,z,1)\ne0\). The case \(z=0\)
is symmetric. These charts and their permutations are
smooth and so give the normalization, also on the other
affine coordinate opens.

Let \(\Gamma\) be the reduced union of the six edges.
The conductor on \(T\) is its ideal. Indeed \(1,u,v,w\)
generate the finite algebra as a module by the displayed
equations, and each of \(xy,xz,yz\) multiplies the algebra
into the original ring. For example
\(yz\,u=xu^2=(xyz+Q)yz+x(y^2+z^2)\).
Conversely at a generic point of an edge the quadratic
for the unit has two distinct geometric roots. Thus the
normalization is not an isomorphism there and every
element of the conductor vanishes on that edge. Upstairs
this ideal cuts out a Cartier divisor \(\Delta\).
On the \(u\)-chart it is generated by \(yz\). In
particular \(xyz=y^2z^2/u\), so the divisor of the
section \(xyzs\) of \(\nu^*\OO_T(4)\) is \(2\Delta\).

Adjunction gives \(\omega_T=\OO_T(2)\). Finite duality
\cite[Tag 0AX4]{picard:Stacks} identifies
\(\nu_*\omega_Z\) with
\(\mathcal{H}\!om_T(\nu_*\OO_Z,\omega_T)\).
A homomorphism to \(\OO_T\) is multiplication by a
rational function, necessarily in the conductor by
evaluation at \(1\). This gives both formulas
\[
       \nu_*\omega_Z=\mathcal I_{\Gamma/T}(2),\qquad
       \omega_Z=\nu^*\OO_T(2)(-\Delta).
\]
On the six lines, a section of degree two is determined
by its four vertex values and one mixed coefficient per
edge. The quadratic monomials restrict to a basis. For
this description at a vertex, the ring of the three axes
is the subring of the product of their rings with common
constant term. Thus restriction of quadrics to \(\Gamma\)
is an isomorphism on sections. The hypersurface sequence
with kernel \(\OO_{\mathbf P^3}(-4)\) gives the same
sections on \(T\) and \(H^1(T,\OO_T(2))=0\).
Consequently \(H^0(\omega_Z)=H^1(\omega_Z)=0\), proving
the first assertion by Serre duality.

Write \(H_s\) for the pullback of \(s=0\). The rational
function \(r=xyz/s^3\) has divisor \(2(\Delta-2H_s)\).
Locally it is a square times a unit, so \(dr/r\) is
regular. If it vanished, \(r\) would be a square in
\(k(Z)\), since \(k\) is perfect. Indeed the kernel of
the differential on a function field over a perfect
field is its subfield of \(p\)-th powers, as seen by
expansion in a \(p\)-basis. Taking divisors of the square
root would make \(\Delta-2H_s\) principal. The second
formula for \(\omega_Z\) would then give a nowhere
vanishing section, contradicting \(H^0(\omega_Z)=0\).
This proves the asserted sign. For the precise dimension
\(h^0(\Omega_Z^1)=1\) see
\cite[Corollary 1.4.9 and Proposition 1.6.3]{degree:CDL}.
\end{proof}

\paragraph{What the two dimensions leave undetermined.}
Return to the first sign. The pair \((1,0)\) puts no
upper bound on the order at which a nonzero Picard
tangent first fails to lift. This contrasts with the
two orders in the \hyperref[igusa:cup-jets]{Igusa calculation}.
We keep the surface fixed and use order \(m\) for jets over
\(k[z]/(z^{m+1})\), as in Kass
\cite[Proposition~5.1 and Corollary~5.6, pp.~9--12]{comp:kass}.

In fact let \(k\) be algebraically closed of characteristic
\(p>0\). In Serre's construction replace the group of
order \(p\) by the constant group \(G=\ZZ/p^r\ZZ\),
\(r\ge1\). See \cite[\S20, Proposition~15 and remarks
on p.~52]{degree:Serre} and compare Jensen
\cite[Theorem~2.1(a) and Example~2.3, pp.~205--206]{picard:Jensen}.
Three copies of the regular representation suffice by
the strict codimension estimate in
\S\ref{ib:variation-vertical}. Write \(Z\to X\)
for the resulting finite \'etale cover of smooth projective
surfaces, with \(Z\) a complete intersection.
Again \(H^0(\Omega^1_X)=0\), by pullback.
The Koszul resolution gives \(H^1(\OO_Z)=0\),
so \(\Pic^0_{Z/k}\) is trivial. On every base the
kernel of pullback on Picard sheaves consists of the
descents of the trivial line, locally for the fppf
topology. Its linearizations are exactly characters,
since all global units upstairs come from the base.
This kernel is connected and contains the neutral
component, so
\[
             \Pic^0_{X/k}=G^\vee=\mu_{p^r}.
\]
In particular \(h^1(\OO_X)=1\) for every \(r\).
The tangent \(\lambda\ne0\) lifts as \(1+\lambda z\)
for \(m<p^r\). At order \(p^r\) every possible lift
has \(p^r\)-th power \(1+\lambda^{p^r}z^{p^r}\).
For \(r=3\) the tangent map from jets of order \(p^2\)
is thus surjective although the group is nonreduced.

The finite test in the proof of Kass's Proposition~5.1
depends on the group. Choose \(m\ge1\) such that \(f^m=0\)
for every nilpotent in the local ring at the identity.
Such an \(m\) exists by noetherianity. If a derivation
\(D\) comes from an \(m\)-jet, the coefficient of \(z^m\)
in the image of \(f^m\) is \(D(f)^m\). Thus \(D\) kills
the nilradical. Conversely every tangent to the reduction
lifts to all orders since the reduction is smooth over
\(k\). Surjectivity for this \(m\) implies smoothness of
the group by equality of the tangent and local dimensions
at the identity and translation. In particular the order
\(p^2\) of Corollary~5.6 suffices under the additional
hypothesis \(f^{p^2}=0\) for every such \(f\).

One can see the dependence on \(r\) in the Bockstein
calculation between Corollaries~5.5 and~5.6 there.
The term of bidegree \((r,2-r)\) still has total degree
two when \(r>2\). For the cover above, descent gives
\[
 H^1(X,W_j\OO_X)
    \simeq H^1(G,W_j(k))
    =\operatorname{Hom}(G,W_j(k)^+)
\]
for the length \(j\) Witt vectors. Indeed truncation has
successive additive kernels \(\OO_Z\), so
\(H^1(Z,W_j\OO_Z)=0\) by induction. The same filtration
compares Zariski and \'etale cohomology. Global Witt
sections upstairs are \(W_j(k)\) with trivial action,
giving the displayed edge isomorphism compatibly with
truncation. For \(j\le r\) the generator can map to any
Witt vector, so all classes of \(H^1(\OO_X)\) lift.
At length \(r+1\), the subgroup killed by \(p^r\)
is \(V W_r(k)\), since \(k\) is perfect. Its first
coordinate is zero. Hence the boundary for
\[
 0\longrightarrow\OO_X\xrightarrow{V^r}
 W_{r+1}\OO_X\longrightarrow W_r\OO_X\longrightarrow0
\]
is nonzero on any lift of a nonzero tangent class.
Two such lifts of the same class differ on the generator
by an element of \(V W_{r-1}(k)\), with \(W_0(k)=0\).
It lifts in \(V W_r(k)\), so the two boundaries agree. Compare the
intersection of Bockstein kernels in
\cite[p.~133]{ib:oda69}.

\subsection{The two differentials of an isogeny}

Return to the quotients of \S\ref{ib:quot-product}.
On \cite[cote 54, scans 3, 5 and 7]{ib:archive-en-ii}
the two spaces in \eqref{ib:quot-diff} enter the Hodge
sequence, before taking invariants or coinvariants,
\[
  0\longrightarrow t_A^\vee\longrightarrow
     H^1_{\mathrm{dR}}(A/k)\longrightarrow t_{A^\vee}
                  \longrightarrow0 .
\]
Compare \cite[D04]{ib:57-pinch}. For an abelian variety
over a perfect field of characteristic \(p>0\), Oda
identifies this filtered object with the contravariant
Dieudonn\'e module of \(A[p]\), the subspace on the left
corresponding to \(\ker F=\operatorname{im} V\)
\cite[Theorem 5.10 and Corollary 5.11]{ib:oda69}.
For the scalar convention and the exchange of \(A\)
and \(A^\vee\) in the universal vector extension see
Book~II, Tome~A, Chapter~4
\cite[\emph{Finite torsion and the Hodge extension}]{ib:degree-one-IIA}.
This comparison uses the full finite group scheme over the
field. In the family below the geometric generic and special
fibres alone would miss the coefficient determining the
fixed subgroup over the base.

Let \(k\) be algebraically closed of characteristic two,
\(R=k[[t]]\). Use the projective Weierstrass curves
\begin{equation}\label{ib:shear-curves}
     E/R:\quad y^2+txy+y=x^3,\qquad
     Q/k:\quad y^2+xy=x^3+1 .
\end{equation}
The origin is the point at infinity. Their discriminants
are \(1+t^3\) and \(1\), respectively. For instance the
first equation has invariants
\(b_2=t^2,b_4=t,b_6=1,b_8=0\) in \(R\).
The inverse on \(Q\) sends \(y\) to \(y+x\), so
\(P=(0,1)\) generates a constant \'etale subgroup of
order two. Put \(Y=Q_R/\langle P\rangle\).

Write \(F:E\to E^{(2)}\) for relative Frobenius and
\(V:E^{(2)}\to E\) for Verschiebung. The exponent in
parentheses denotes base change by Frobenius. The dual
of \(F\) under the canonical polarizations is \(V\)
and \(VF=[2]\). In fact pulling the Frobenius twist
of a rigidified line back by relative Frobenius squares
each transition function and the rigidification. Thus the
dual of relative Frobenius composed with relative Frobenius
on the dual gives multiplication by two. Relative Frobenius
is faithfully flat here, as one sees in smooth local
coordinates where the map has basis \(1,z\). This
determines Verschiebung. For the comparison without
cancellation see Theorem~\ref{ib:pic-v}. Here we use
\cite[Proposition 2.1, Corollary 2.2 and Proposition 2.3,
pp.~79--80]{ib:oda69} and for the field calculation
\cite[Proposition 7.34]{picard:AbelianVarieties}.
In particular the map from \(E[2]\) to \(E^{(2)}[V]\)
is surjective as a sheaf with kernel \(E[F]\).
Duality identifies the last quotient with the Cartier
dual of \(E^\vee[F]\). This is the orthogonality on
scan~7. Its last question about the restricted Lie
algebra of the extension contains additional structure.

\Needspace{8\baselineskip}
\begin{lemma}[The intersection in the second Frobenius kernel]
\label{ib:shear-kernel}
Use \(z=x/y\) at infinity on \(E\) and the corresponding
parameters on the twists. Then \(dV=t\) in these coordinates,
and for the composite \(F^2:E\to E^{(4)}\) one has
\[
 \begin{aligned}
                 H&=\ker F^2\cap E[2]=\Spec R[z]/(z^4,tz^2),\\
       \Gamma(H,\OO_H)&=R\{1,z\}\oplus (R/(t))\{z^2,z^3\}
                               \qquad\text{as an }R\text{-module}.
 \end{aligned}
\]
The two geometric lengths are \(2\) and \(4\), in order
of specialization.
\end{lemma}

\begin{proof}
These are the computations in
\cite[Part D, D1--D2]{ib:picard-study},
\cite[\emph{Shearing actions and simultaneous Picard varieties},
lemma on the finite subgroup]{ib:variation-paper}
and \cite[study 396, no.~5]{ib:integration-h}.
Near the origin put \(w=1/y\). Then
\(w+tzw+w^2=z^3\), with \(w\in z^3R[[z]]\).
Negation sends \(y\) to \(y+tx+1\), whence
\[
                [-1]^*z=\frac z{1+tz+w}
                        =z+tz^2+O(z^3).
\]
Up to degree three the commutative formal law has the
form \(U+W+cUW+d(U^2W+UW^2)\). The inverse identity gives
\(c=t\). The cubic terms cancel on the diagonal, so
\([2]^*z\equiv tz^2\bmod z^4\).
The parameter pulls back under \(F\) to \(z^2\), giving
\(dV=t\). On the geometric generic fibre \(V\) is
therefore \'etale and on the special fibre its differential
is zero. Since \(V\) has degree two and \(F\) is radicial,
the geometric fibres of \(E\) are respectively ordinary
and supersingular.

The kernel of \(F^2\) is supported on the zero section.
Its equation there is \(z^4=0\), so completion loses
nothing. Indeed a power of the ideal of the section
vanishes on this finite scheme. Imposing the further
equation \([2]^*z=0\) now gives the stated algebra.
Division by \(z^4\) and then imposition of \(tz^2=0\)
gives the decomposition. With \(F\) in place of \(F^2\)
one would have just \(z^2=0\), of constant length two.
\end{proof}

\paragraph{A check by the tangent line.}
One can obtain the coefficient without using the
formal inverse. In the tangent calculation of
\cite[Part D, computation for D2]{ib:picard-study} and
\cite[calculation accompanying the shearing lemma]{ib:variation-paper}
the slope and intercept are
\[
 \lambda=\frac{x^2+ty}{tx+1},\qquad
 \nu=\frac{x^3+y}{tx+1}.
\]
Indeed implicit differentiation gives the slope and
\(y+\lambda x\) gives the intercept. Substitution of
the tangent line in the cubic and reflection of its
third point of intersection give
\(x_2=\lambda^2+t\lambda\),
\(y_2=(\lambda+t)x_2+\nu+1\).
To check the division in \(R[[z]]\), put \(d=tz+w\),
\(l=z^2+tw\), \(N=l(l+twd)\). Then
\[
 [2]^*z=\frac{Nwd}{(l+twd)N+(z^3+w^2)wd^2+w^3d^3}.
\]
Both terms of the fraction are divisible by \(z^6\).
The denominator divided by \(z^6\) has constant term one.
Starting at \(w=0\), fourteen iterations of
\(w\mapsto z^3+tzw+w^2\) suffice modulo \(z^{14}\),
since each increases the precision by at least one.
Substitution and division give
\[
                  [2]^*z\equiv tz^2+z^4+t^2z^6
                                      \pmod {z^8}.
\]
In particular at \(t=0\) the first nonzero term has degree
four. It would be inappropriate to test the ordinary
fibre by putting \(t=1\) in this cubic. Its discriminant
then vanishes and \((1,1)\) is singular.

\Needspace{8\baselineskip}
\begin{theorem}[The two first Hodge numbers]
\label{ib:shear-hodge}
Let \(u:D\to C\) be an isogeny of elliptic curves over
an algebraically closed field \(k\) of characteristic
two. Set \(A=C\times D\) and
\[
       g(x,y)=(-x+u(y),y),\qquad
       X_u=(A\times Q)/\langle(g,t_P)\rangle .
\]
Then \(X_u\) is a smooth projective threefold with
\[
 \big(h^1(X_u,\OO_{X_u}),h^0(X_u,\Omega^1_{X_u/k})\big)
     =\big(3-\operatorname{rank}(du^\vee),
            3-\operatorname{rank}(du)\big).
\]
The same construction over \(R\) with the curves in
\eqref{ib:shear-curves} gives the following changes in
smooth projective families.
\[
 \begin{array}{c|c|c}
 u&\text{geometric generic fibre}&\text{closed fibre}\\ \hline
 F:E\to E^{(2)}&(2,3)&(3,3)\\
 V:E^{(2)}\to E&(3,2)&(3,3)
 \end{array}
\]
\end{theorem}

\begin{proof}
We follow \cite[Part D, D1]{ib:picard-study},
\cite[theorem on the two Hodge asymmetries]{ib:variation-paper}
and \cite[study 396, no.~9]{ib:integration-h}.
The two off-diagonal terms cancel on squaring \(g\).
The translation on \(Q\) makes the action free. Apply
\S\ref{ib:quot-product} with this translation. Smoothness
descends along the \'etale cover. On the dual the
involution is
\[
          (\alpha,\beta)\longmapsto
                     (-\alpha,u^\vee\alpha+\beta).
\]
Consequently the differences from the identity on the
two tangent spaces have matrices
\[
 \begin{pmatrix}0&du\\0&0\end{pmatrix}
          \quad\text{and}\quad
 \begin{pmatrix}0&0\\du^\vee&0\end{pmatrix}.
\]
The cokernel of the first gives the dimension contributed
by \(A\) to the space of forms. The kernel of the second
gives its contribution to \(H^1(\OO)\). Each receives
one further dimension from the elliptic factor by
\S\ref{ib:quot-hodge}. Relative Frobenius has differential
zero on both fibres. Lemma~\ref{ib:shear-kernel} gives
the two ranks for its dual.
\end{proof}

Each family changes one of the numbers while the other
stays constant. The same change from ordinary to
supersingular has a different effect in
Example~\ref{ib:quot-igusa}. Using \(A=E\), \(B=Q_R\)
there makes the torsion in the geometric N\'eron--Severi
group disappear, even though both Hodge numbers of that
surface stay equal to two. This tests the question on
the continuity of the torsion subgroup on
\cite[scan 311, folio 310]{ib:montpellier57}. It uses
a product cover throughout. For the larger modular
deformation problem suggested in the margin see
\S\ref{igusa:grothendieck-remarks}.

\subsection{Two involutions and one involution}

Put \(C=E^{(4)}\), \(A_0=C\times_R E\). We now want
to prescribe the action on the \emph{dual} of the
abelian scheme used in the quotient. Use \(A=A_0^\vee\)
and let it carry the duals of the following commuting
involutions on \(A_0\),
\[
             g(x,y)=(-x+F^2y,y),\qquad h(x,y)=(-x,-y).
\]
They generate a group of order four on every geometric
fibre. In fact inversion cannot be the identity on an
elliptic curve, since \([2]\) is surjective, and
\(F^2\ne0\). The commutation also follows from centrality
of \([-1]\). The change from the preceding example is
that we impose equations on \(A_0\) itself, using
biduality.

\Needspace{8\baselineskip}
\begin{theorem}[Nonflat torsion components on a smooth fourfold family]
\label{ib:shear-four}
Take \(B=Q_R^2\) and translate by \((P,0)\), \((0,P)\)
respectively for the two generators of
\(\Gamma=\langle g,h\rangle\). Then \(X=(A\times B)/\Gamma\)
is smooth projective of relative dimension four and
\[
             P_X^\tau\simeq (B/\Gamma)^\vee\times_R C[2]
                                  \times_R H .
\]
The finite factor \(C[2]\times_R H\) has geometric lengths
eight and sixteen. The sheaf \(P_X^\tau\) is represented
by a nonflat group scheme.
\end{theorem}

\begin{proof}
This is the use of the intersection in
\cite[Part D, D2]{ib:picard-study},
\cite[theorem on a nonflat tau-part]{ib:variation-paper}
and \cite[study 396, no.~10]{ib:integration-h}.
The translation subgroup is constant of order four.
By \eqref{ib:quot-dual} it suffices to calculate the
fixed points on \(A_0\). Over any test,
\(h\) imposes \([2]x=[2]y=0\) and \(g\) imposes
\([2]x=F^2y\). Together they give exactly
\(C[2]\times H\). The first group is finite locally
free of rank four. The lengths now follow from
Lemma~\ref{ib:shear-kernel}. Projection from the
whole product to \(H\) is faithfully flat. Flatness of
the product over \(R\) would force that of \(H\), whereas
\(z^2\ne0\) in its ring and \(tz^2=0\).
\end{proof}

Even modulo \(t^2\) the last relation detects
nonflatness at the identity although every geometric
point of the special Picard group of torsion classes
lifts. See the discussion of scan~294 in
\S\ref{igusa:chai} for the first-order argument.

The remaining question differs even when all reduced
neutral Picard varieties have the same dimension. For the
reduced-base question on scan~311, as in
\cite[Remarques 3.4, pp.~238--239]{picard:FGA}, we
ask for an abelian subscheme of the relative Picard scheme
whose geometric fibres \emph{are} those reduced neutral
subgroups. A map that becomes an isogeny on the closed
fibre does not by itself answer this question.

\Needspace{8\baselineskip}
\begin{theorem}[A flat tau-part without a simultaneous abelian subscheme]
\label{ib:shear-three}
Keep \(g\) alone. For the smooth projective threefold
family
\[
          X=(A_0^\vee\times_R Q_R)/
                       \langle(g^\vee,t_P)\rangle
\]
put \(D=(Q_R/\langle P\rangle)^\vee\). Then
\[
 \begin{split}
 P_X^\tau&\simeq D\times_R G,\\
 G&=\ker\big(C\times_R E\longrightarrow C,\quad
                       (x,y)\longmapsto[2]x-F^2 y\big).
 \end{split}
\]
This group scheme is proper and flat. The geometric
reduced neutral Picard varieties have dimension two.
No closed abelian subscheme of \(P_X^\tau\) has these
subgroups as its geometric fibres.
\end{theorem}

\begin{proof}
The formula follows from \eqref{ib:quot-dual}. This time
\(G\to E\) is the pullback of \([2]:C\to C\) by
\(F^2:E\to C\), hence finite locally free of rank four.
In particular \(G\) is proper and flat over \(R\).
The obstruction is the degree in
\cite[Part D, D3]{ib:picard-study},
\cite[theorem on simultaneous abelian subschemes]{ib:variation-paper}
and \cite[study 396, no.~11]{ib:integration-h}.

Consider
\[
         n:E\longrightarrow G,\qquad
                   y\longmapsto(F^2y,[2]y).
\]
These coordinates satisfy the defining equation since
\(F^2\) commutes with multiplication by two. The kernel
is \(H\). On each geometric fibre the image is an
elliptic subvariety, since the kernel is finite.
Indeed one can take the quotient elliptic curve by this
kernel and the resulting proper monomorphism is a closed
immersion. The reduced neutral subgroup of \(G\) on
that fibre is smooth connected of dimension one, since
the field is perfect and \(G\) is finite flat over the
elliptic curve. Thus it is exactly this image.

Suppose a closed abelian subscheme \(J\subset D\times_R G\)
with the stated fibres exists. Use the entire map
\[
                1_D\times n:D\times_R E\longrightarrow
                                          D\times_R G .
\]
It factors through \(J\) on the geometric generic fibre,
hence on the generic fibre by faithful flatness. The
pullback of the ideal of \(J\) then vanishes everywhere
because the source is \(R\)-flat. The resulting map
\(D\times_R E\to J\) is proper and quasi-finite, hence
finite. It is an isogeny on each geometric fibre. In
particular those maps are flat, as is also seen there
by taking the product with the elliptic quotient map.
The fibre criterion \cite[Tag 039B]{picard:Stacks}
makes the map flat over \(J\), hence finite locally free.
Its kernel, obtained by pulling back along the identity
of \(J\), has constant rank over the connected base.
But that kernel is \(\{0\}\times H\), of lengths two
and four. This also excludes a candidate which mixes
the two product factors. Omitting \(D\) gives the same
nonexistence for \(G\) itself.
\end{proof}

The contrast between the last two constructions is visible
in the equation \([2]x=F^2y\). With the second involution
one sets both sides to zero and the varying intersection
becomes a direct factor of the Picard scheme. With only
the first involution the intersection is a kernel of
a map \emph{into} a flat group scheme. This is how the
two uses of the same four basis monomials separate the
last two questions on scan~288.

\section{Specialization of the Picard variety}
\label{ib:variation-picvar}

Consider the two arrows
\[
     A_\eta \lhook\joinrel\longrightarrow P_\eta,\qquad
     A_s \lhook\joinrel\longrightarrow P_s
\]
from the Picard varieties at the generic and closed points of
a trait. Even if the source of the first arrow has good
reduction, the extension of that arrow can acquire a kernel.
Grothendieck singles out this map in
\cite[Remarques 3.4, pp.~238--239]{picard:FGA}.
For the construction of the extended morphism over a trait
under the properness hypothesis on the neutral components
see Theorem~\ref{ib:trait-map}. The two charts of a pencil
of abelian surfaces give particularly
simple tests. In one chart there is a simultaneous Picard
variety, but the Picard scheme fails to be flat at the identity.
In the other the Picard scheme is flat there and the obstruction
to a simultaneous Picard variety occurs already over the dual
numbers. We shall also compute the order asked for in
\cite[Remark 3.10, p.~241]{picard:FGA}.

\subsection{Which homomorphisms have to factor}

For a proper commutative group scheme \(G\) over a field \(k\)
there is a unique abelian subvariety whose geometric fibre is
\((G^0_{\bar k})_{\mathrm{red}}\), even if \(k\) is imperfect.
Here is the schematic image argument of
\cite[Proposition 3.1 and Corollary 3.2]{picard:FGA}
in this case. Over \(\bar k\) the indicated reduction \(A\)
is a smooth connected proper group, hence an abelian variety.
The quotient \(G_{\bar k}/A\) is finite. Indeed it is a
proper group of dimension zero, since there are finitely many
components and each is a translate of the neutral one. One
can form the quotient first as an algebraic space
\cite[Tag 06PH]{picard:Stacks}, and use that a proper
quasi-finite space over a field is finite.
Choose a positive integer \(m\) killing this finite group
scheme. For example, kill its component group and then its
local part, on which a sufficiently high power of multiplication
by the characteristic vanishes in positive characteristic.
Indeed the differential of that multiplication is zero, so
on the finite local algebra it carries the maximal ideal
into its square. Iteration kills the ideal. In characteristic zero the local part
is trivial. Thus \([m]\) on \(G_{\bar k}\) factors through \(A\)
and is surjective there even on restriction to \(A\), as a
map of fppf sheaves. Its schematic image is \(A\).
Formation of the schematic image here commutes with field
extension, by flat base change on the kernel of the map on
structure sheaves. The image of \([m]\) over \(k\) therefore
does what is required. Equality after the field extension
implies uniqueness.

Over a scheme \(S\) let \(P\) be a commutative group scheme
locally of finite presentation. We consider a closed abelian
subscheme \(J\subset P\) with
\[
             J_{\bar u}=(P_{\bar u}^0)_{\mathrm{red}}
             \quad(\bar u\to S).
\]
In the Picard case this is Grothendieck's
\(P^{\circ\circ}\). The condition specifies the embedded
group on every geometric fibre. In particular it survives
base change. Existence over a field by the preceding argument
requires only that the neutral group there be proper, since
one can apply the argument to that group.

\Needspace{8\baselineskip}
\begin{lemma}[Factorization through the abelian subscheme]
\label{ib:picvar-factor}
If \(J\) exists, every homomorphism \(h:H\to P\) from
an abelian scheme over \(S\) factors uniquely through \(J\).
Consequently \(J\) is unique and its formation commutes
with arbitrary base change.
\end{lemma}

\begin{proof}
We give two ways of seeing the infinitesimal step in
\cite[Theorem 3.3(i), proof of (iii)]{picard:FGA}
and \cite[Moduli Stacks, entries 76--77 and 81]{ib:agpic}.
On geometric fibres a connected group maps into the
identity component. Thus \(h^{-1}J\) is a closed subscheme
of \(H\) with all its points. In particular it contains
\(H_{\mathrm{red}}\).

Take the quotient \(Z=P/J\) as an fppf sheaf. It is an
algebraic space by \cite[Tag 06PH]{picard:Stacks} applied
to translation by \(J\). The composite \(b:H\to Z\) is zero
on \(H_{\mathrm{red}}\). Choose an \'etale scheme cover
\(W\to Z\). After \'etale localization on the base, the
zero section of \(Z\) lifts to a section \(w:S\to W\).
Indeed the pullback of the cover along zero supplies this
localization. The lift \(w\) gives a section of the \'etale
scheme \(H\times_Z W\to H\) over \(H_{\mathrm{red}}\).
By topological invariance of the \'etale site
\cite[Tag 04DZ]{picard:Stacks} the section extends uniquely
over \(H\). Thus \(b\) lifts to \(W\).

Locally on \(S\) we may arrange that \(w\) lands in an
affine open \(V\subset W\). The whole lift lands in \(V\),
since one can test that on the reduction. Every map from
\(H\) to an affine scheme factors through the base, by
\(\Gamma(H,\OO_H)=\Gamma(S,\OO_S)\) for abelian schemes.
It follows that \(b\) factors through \(S\), and its value
at zero makes it zero everywhere. Hence \(h\) factors
through the kernel \(J\). Uniqueness follows from the
inclusion, and also descends the local factorizations.
Applying this twice to the inclusions of two candidates
proves equality. The geometric fibre condition now gives
the assertion about base change.
\end{proof}

For the infinitesimal application below, one can instead
follow Grothendieck's suggestion to use points of finite
order. Take \(S=\Spec k[t]/(t^2)\), with \(k\) algebraically
closed. Fix a prime \(\ell\) invertible in \(k\).
Each point of \(H_k[\ell^n]\) lifts uniquely to a section
of \(H[\ell^n]\), and its image in \(J_k[\ell^n]\) likewise
lifts to \(J[\ell^n]\), since these kernels are \'etale.
The two resulting lifts to \(P\) agree. Their difference
lies in the tangent space at zero tensored with \((t)\)
and is killed by \(\ell^n\), a unit. Thus any local
function from the ideal of \(h^{-1}J\) vanishes on all
these lifted sections. It vanishes on the closed fibre and
so has the form \(ta\). On each lifted section through
its domain this gives \(a\bmod t=0\). By
Lemma~\ref{ib:torsion-dense} and reducedness of \(H_k\),
\(a\bmod t\) vanishes throughout the domain. Hence \(ta=0\).
The second use of reduction is essential. Density on the
closed fibre alone only puts the ideal in \(t\OO_H\).

\Needspace{11\baselineskip}
\subsection{The map on the special fibre}

\begin{proposition}[The specialization isogeny]
\label{ib:picvar-trait}
Let \(S=\Spec V\) for a discrete valuation ring with
uniformizer \(\pi\), generic point \(\eta\), closed point
\(s\) and residue characteristic exponent \(p\). Suppose
\(X\to S\) is proper and flat with separated Picard scheme \(P\)
and \(P^\tau\) proper over \(S\). Let \(A_\eta,A_s\)
denote the abelian subvarieties just described.
Suppose given an abelian scheme \(H/S\) and a homomorphism
\(h:H\to P\) inducing the inclusion of \(A_\eta\) under
an identification \(H_\eta\simeq A_\eta\). Then
\(H_s\to A_s\) is an isogeny with kernel of \(p\)-power
order. The following conditions are equivalent.
\begin{enumerate}
\item The special isogeny is an isomorphism.
\item \(P^{\circ\circ}\) exists over \(S\).
\item It exists over every \(S_n=\Spec V/(\pi^{n+1})\).
\end{enumerate}
In residue characteristic zero all three hold.
\end{proposition}

\begin{proof}
In \cite[Remarques 3.4]{picard:FGA} Grothendieck invokes
Koizumi for the model and uses smoothness of the family
for extension of the map. We take both as data, as in
the last argument of
\cite[Moduli Stacks, entry 84]{ib:agpic}. We can compare
finite kernels directly under the properness hypothesis
on \(P^\tau\). This gives a second argument which does
not require a projective embedding of \(X\).

The map lands in the open \(P^\tau\) by connectedness of
the geometric fibres of \(H\), and on each fibre factors
through the corresponding abelian variety. Take a prime
\(\ell\) invertible in \(V\). For every \(m>0\) the map
\[
            H[\ell^m]\longrightarrow P^\tau[\ell^m]
\]
is a map of finite \'etale schemes by the proof of
Theorem~\ref{ib:ns-invertible}. Its kernel is therefore
finite \'etale and has rank one on the generic fibre,
hence everywhere. That proof also gives
\(\dim A_s=\dim A_\eta\). A positive-dimensional kernel
on the special fibre would contain an abelian subvariety
of positive dimension over the algebraic closure, hence
nonzero \(\ell\)-torsion. Thus the special map is finite
and surjective by equality of dimensions. No prime
different from the residue characteristic divides the
order of its kernel. Indeed the primary part for such
a prime would be \'etale and would have a nontrivial
point of prime order. This also proves the last assertion
once the equivalences are established.

The kernel \(N=\ker h\) is proper, since \(P^\tau\)
is separated, and quasi-finite by the fibre calculations.
It is finite over \(V\). Under (1) the augmentation ideal
of its algebra vanishes modulo \(\pi\), so vanishes by
Nakayama. Thus \(h\) is a proper monomorphism into
\(P^\tau\), hence a closed immersion there. Its image is
also closed in \(P\) by properness of \(H\) and
separatedness of \(P\).

Its geometric fibres give exactly (2), and base change
gives (3).

Under (3) the restriction of \(h\) to \(S_n\) factors
through the indicated abelian scheme by
Lemma~\ref{ib:picvar-factor}. This factor is proper and
quasi-finite, and flat by the fibre criterion
\cite[Tag 039B]{picard:Stacks}, since its special fibre
is an isogeny of abelian varieties. It is finite locally
free of degree \(d\), the order of the special kernel.
Consequently \(N_{S_n}\) is free of rank \(d\) over
\(S_n\) for every \(n\), in the sense that its coordinate
algebra is free. But the finite \(V\)-module of functions
on \(N\) has generic rank one. Its reduction modulo
\(\pi^{n+1}\) has length \(n+1\) plus the length of its
torsion submodule for all sufficiently large \(n\).
Comparison with \(d(n+1)\) gives \(d=1\), proving (1).
No compatibility between choices on different
thickenings was required.
\end{proof}

\subsection{Two charts of the Moret--Bailly pencil}

Work over \(R=k[[t]]\) with \(k\) algebraically closed
of characteristic two. In this subsection \(E\) is the
\emph{constant} curve given by the closed fibre of
\eqref{ib:shear-curves}, so \(y^2+y=x^3\). Keep \(Q,P\)
and \(Y=Q_R/\langle P\rangle\) from that display and
put \(U=Y^\vee\). On \(E\), inversion sends \(y\) to
\(y+1\). Hence \(E[2]\) is supported at the origin.
Fix an isomorphism \(j:\alpha_2\to E[F]\). Indeed
the Frobenius kernel has rank two and is connected,
as is its dual, the kernel of Verschiebung, by
\([2]=VF\) and surjectivity of \(F\). Of the three
group schemes of order two over \(k\), only
\(\alpha_2\) has these properties.

Use two copies \(E_x,E_y\) of \(E_R\) and form the
following subgroups of their product, with parameter
\(c\in\alpha_2\).
\[
   \Gamma_1:\ c\longmapsto(j(tc),j(c)),\qquad
   \Gamma_2:\ c\longmapsto(j(c),j(tc)).
\]
Each is isomorphic to \(\alpha_{2,R}\) by one projection.
Let
\[
 q_r:E_x\times_R E_y\longrightarrow
              D_r=(E_x\times_R E_y)/\Gamma_r,\qquad r=1,2 .
\]
These are the two local expressions of the tautological
line in the height-one construction of Moret-Bailly.
His principally polarized pencil in
\cite[\S1.4, p.~128]{ib:moret81} uses \(p>2\).
For the quotient used here see R\"ossler and Schr\"oer
\cite[\S3, construction after Lemma 3.1]{ib:moret22},
with base \(\mathbf P^1\), degree one and arbitrary
positive characteristic. We only need the underlying
abelian scheme. The quotient exists as a scheme by
\cite[Tag 07S7]{picard:Stacks} and \(q_r\) is a finite
locally free torsor of rank two. Properness and geometric
connectedness follow by surjectivity, and flatness descends.
The geometric fibres are reduced by faithful flatness of
the cover, hence smooth as group schemes over perfect
fields. This gives smoothness over \(R\).
Relative Frobenius factors through \(D_r\), giving a
finite map to the Frobenius twist of the product, since
the induced map is proper with finite fibres. Thus \(D_r\)
is projective, as is \(D_r^\vee\) by the dual isogeny
to \((E_x\times_R E_y)^\vee\).

The involution \(i(x,y)=(x,-y)\) fixes both subgroups
pointwise as group schemes, since \([2]j=0\).
Use the same letter for the induced involution on \(D_r\).
As in the translation and inversion construction of
Joshi \cite[Theorem 3.6, (3.7)]{ib:joshi}, the translation
ensures freeness. Now the two families of smooth projective
threefolds
\[
             X_r=(D_r^\vee\times_R Q_R)/
                         \langle(i^\vee,t_P)\rangle
\]
have, by \eqref{ib:quot-dual}, proper torsion loci
\[
            P_{X_r}^{\tau}\simeq U\times_R D_r^i .
\]
We follow the two choices of graph in
\cite[Moduli Stacks, entries 69 and 84]{ib:agpic}.
The choice matters because the involution singles out
the second coordinate.

\Needspace{8\baselineskip}
\begin{theorem}[The graph and its transpose]
\label{ib:picvar-graphs}
Both torsion loci have connected geometric fibres and
are universally open over \(R\).
For \(X_1\) the canonical abelian subscheme exists and
the Picard scheme is not flat at the closed identity.
For \(X_2\) the torsion locus is flat and the canonical
abelian subscheme does not exist. Both distinctions
persist over \(R/(t^2)\).
\end{theorem}

\begin{proof}
Put
\[
     K=\ker(t:\alpha_{2,R}\to\alpha_{2,R})
       =\Spec R[c]/(c^2,tc),\qquad
     W=[-2]^{-1}j(K)\subset E_y .
\]
The length of \(K\) on the generic fibre is one
and on the special fibre two. Pulling back \(D_r^i\)
along \(q_r\) means imposing
\[
                        (0,[-2]y)\in\Gamma_r .
\]
In the first graph the first coordinate imposes \(tc=0\).
In the second it imposes \(c=0\). Thus the two inverse images
are respectively
\[
                 E_x\times_R W,\qquad
                 E_x\times_R E_y[2].
\]
The maps to the fixed groups are still finite locally
free torsors of rank two, by base change. Each second
factor is finite over \(R\) and supported on its zero
section, since this is true fibrewise. Consequently the
product with \(E_x\) has the topology of \(E_x\), by the
zero section and projection, even after any base change.
In particular its geometric fibres are connected and
its projection to the base is universally open. These
properties pass to the fixed groups by surjectivity, and
then to their products with \(U\).

For the first graph the image of \(E_x\times 0\) is a
copy of \(E_x\), by trivial intersection with \(\Gamma_1\)
and properness. The support calculation shows that on
each geometric fibre this is the whole reduced fixed
group. Thus \(U\times_R E_x\) gives the required
abelian subscheme. Here and for the second
graph we use separatedness of the Picard scheme for
a projective flat family with geometrically integral
fibres \cite[Section 4, Main Theorem]{ib:kleiman}. Yet \(W\to K\) is finite
locally free of rank four, by base change from \([-2]\).
The element \(c\) of the ring of \(K\) is nonzero
and killed by \(t\), and remains nonzero modulo \(t^2\).
Over \(R/(t^2)\) the algebra has length three over \(k\),
whereas a free module lifting the special algebra would
have length four. In either base \(K\) is nonflat at
the unique closed point, and hence so is \(W\), by
faithfully flat descent and uniqueness of the point
above it. One can see both lengths directly. For a
parameter \(z\) at zero of the constant \(E_y\),
the pullback of a parameter under \([-2]\) is \(z^4\)
times a unit, since the kernel is supported at zero
and has length four. In the target the ideal of
\(j(K)\) is generated by the square of a parameter
and its product with \(t\), since \(E[F]\) is cut out
by the square. Consequently the algebra of \(W\) is
\[
          R[[z]]/(z^8,tz^4).
\]
Its length modulo \(t^n\) is \(4n+4\) for \(n\ge1\),
from the four free powers and the four killed by \(t\).
Projection to \(W\) is faithfully flat locally
at the identity of \(E_x\times_R W\), so this product
is nonflat there. Since the map to \(D_1^i\) is flat,
the latter must be nonflat there too. The same holds
after product with \(U\), hence for the open
\(P_{X_1}^{\tau}\) at zero.

For the second graph \(E_x\times_R E_y[2]\) is flat,
hence so is \(D_2^i\). Now the homomorphism
\[
                U\times_R E_x\longrightarrow U\times_R D_2^i
\]
has kernel \(0\times j(K)\) by intersection with
\(\Gamma_2\). It maps on geometric fibres onto the
reduced neutral subgroup, again by the support
calculation. Thus it realizes exactly the map in
Proposition~\ref{ib:picvar-trait}, with special degree
two. Even over \(R/(t^2)\), a candidate for the abelian
subscheme would force factorization by
Lemma~\ref{ib:picvar-factor}. As in the proof of the
proposition the resulting map would be finite locally
free of degree two. Its kernel would have length four
over \(k\). The computed length three rules this out.
For the parameter scheme on arbitrary tests over \(R\)
see Example~\ref{ib:two-strata}. Proposition~\ref{ib:image-thick}
computes the images over \(R/(t^m)\).
\end{proof}

In particular the first graph puts the failure of flatness
inside \(P^0\), hence also inside \(P^\sigma\), over a
reduced trait as well as over an infinitesimal base.
The two tests of \cite[Remark 2.9]{picard:FGA} and
\cite[scans 288 and 311]{ib:montpellier57} can therefore
be made on the same pair of elliptic factors. The maps
onto the fixed groups explain how universal openness can
persist. The infinitesimal thickness is invisible in
the topology of the covering schemes.

\subsection{The geometric points and the order}

Write \(T=P^\tau_{\bar u}/(P_{\bar u}^0)_{\mathrm{red}}\)
on a geometric fibre, as in Section~\ref{ib:variation-ns}.
The following calculation uses the quotient in
\cite[Moduli Stacks, entry 94]{ib:agpic}. First divide
out \(U\), then the image of \(E_x\). In the first graph
the second projection sends \(\Gamma_1\) isomorphically
onto \(j(\alpha_2)\). In the second it sends \(\Gamma_2\)
to \(j(t\alpha_2)\), where the image must be taken on the
given fibre. This image has order two when \(t\) is a
unit and order one when \(t=0\). Thus
\[
\begin{array}{c|c|cc}
 &T&\multicolumn{2}{c}{\operatorname{length} T}\\
 & &\bar\eta&\bar s\\ \hline
 X_1 & W_{\bar u}/j(\alpha_2) &4/2=2&8/2=4\\
 X_2 & E_y[2]_{\bar u}/j(t\alpha_2) &4/2=2&4/1=4 .
\end{array}
\]
Indeed the projection to the second factor has kernel
\(E_x\) upstairs, so that one is simply dividing the
second factor by the projected subgroup. All the
geometric groups of points of \(T\) are trivial.
The orders of the two quotient schemes jump. In the first row the numerator
accounts for the jump. In the second the fixed group
upstairs is constant, and it is the image of the
subgroup in the denominator that shrinks. Forming a
single quotient by the reduced neutral abelian scheme
over \(R\) in the second row would assume precisely
what Theorem~\ref{ib:picvar-graphs} excludes.

\Needspace{8\baselineskip}
\begin{example}[An Enriques surface specializing to the supersingular locus]
\label{ib:picvar-enriques}
There is also a smooth projective family in characteristic
two for which the order of \(T\) stays two and the group
of geometric points drops from order two to order one.
Here the abelian varieties in the denominator are zero.

Indeed, in Liedtke's moduli of amply Cossec--Verra
polarized Enriques surfaces, choose a smooth supersingular
surface over an algebraically closed field \(k\) of
characteristic two. Such points exist by
\cite[Theorem 4.12(2), last assertion for
\(\alpha_2\)]{degree:Liedtke}. We need the open of
smooth surfaces in that theorem, since the ambient
moduli problem also allows Du Val singularities. The
classical locus specializes to these points
\cite[Theorems 5.8 and 5.9]{degree:Liedtke}.
More explicitly, use the deformation in the proof of
Theorem~4.12 with the Tate--Oort group
\[
       G_{t,0}=\Spec k[[t]][z]/(z^2-tz),\qquad
       \Delta z=z\otimes1+1\otimes z .
\]
This is the group prescribed for \(P^\tau\), so its
\emph{dual} acts on the canonical cover. See
\cite[\S3.3, Lemma 3.6 and Proposition 3.7]{degree:Liedtke}
for the invariant quadrics, also used for comparison
in Chapter~\ref{degree:chapter}.

Here is why one can prescribe this group along a trait.
Theorem~4.7 of \cite{degree:Liedtke} gives formal
smoothness of the map from deformations of the amply
polarized pair to deformations of its torsion Picard
scheme. The proof lifts the action on projective
five-space and the three invariant quadrics of the
canonical cover, then descends the polarization.
Starting with \(G_{0,0}=\alpha_2\), use successively
the reductions of \(G_{t,0}\) modulo \(t^{n+1}\).
The polarized deformation is effective and projective
by the result of Ekedahl and Shepherd-Barron in
\cite[Proposition 4.4]{degree:Liedtke}.
For the resulting family the nonsmooth locus has
closed image by properness and misses the closed point.
It is empty. In fact one can identify \(P^\tau\) over
the trait without choosing compatible isomorphisms on the
thickenings. It is finite flat of rank two by the same
Proposition~4.4. In the coordinates of \S3.3 of
\cite{degree:Liedtke} it has the form
\(z^2=az\), with coproduct
\(z\otimes1+1\otimes z-bz\otimes z\) and \(ab=0\).
The augmentation ideal is free on \(z\). Changing its
basis multiplies \(a\) by a unit and \(b\) by the inverse
unit. The specified reduction modulo \(t^2\) therefore
forces \(a\) to have valuation one. Then \(b=0\) in
the domain \(k[[t]]\), and rescaling gives \(G_{t,0}\).

Geometrically the generic group has two distinct points,
\(0\) and \(t\), and the special one has just \(0\).
The former is \(\ZZ/2\ZZ\), the latter \(\alpha_2\),
as in \cite[discussion after Definition 1.2]{degree:Liedtke}.
The basis \(1,z\) keeps the length equal to two.
Thus a change of abstract N\'eron--Severi torsion
by itself says nothing about a loss of flatness.
\end{example}

The two questions on counting in
\cite[Remark 3.10]{picard:FGA} therefore separate even
within smooth projective families over reduced traits of
equal characteristic. In particular a constant number
of geometric points in the finite quotient does not
imply constant order, and constant order does not imply
a constant number of geometric points.

\section{The dimension can jump on reduced fibres}
\label{ib:variation-double}

The margin of \cite[scan 313, folio 312]{ib:montpellier57}
asks how far one gets with \emph{separable} fibres.
Here this means geometrically reduced fibres. The
constancy question (i) also occurs on scan~309(f)
and in \cite[Remark 2.8, pp.~234--235]{picard:FGA}.
The two examples below have the same increase of
Picard dimension, from one to two. In the first,
every Picard fibre is smooth. In the second, the
tangent dimension stays constant and the Picard
fibre becomes smooth only at the closed point.
In both examples the new direction is additive.

Grothendieck's word \emph{demi-continuit\'e} (semicontinuity) survives
on scan~309 in the question renumbered (b$'$).
The following abbreviation and superscript are uncertain.
The reading of \cite[S23]{ib:57-pinch} leaves the first
word open. The paired texts also allow a reading about
N\'eron--Severi torsion. We keep the tests separate.
For dimension see Proposition~\ref{ib:dimension-test},
for the distinct torsion counts see
Section~\ref{ib:variation-picvar}, and for smoothness
of the fibres see Theorem~\ref{ib:cusp-smooth} below.
None of these choices determines the missing letters.

\subsection{Two surfaces joined along a doubled section}

Let \(E\) be an elliptic curve over \(\mathbf C\)
with origin \(o\). On \(C=E\times S\), \(S=E\), with
projections \(p,q\) and diagonal \(\Delta\), take
\[
           \mathcal P=\OO_C(\Delta-o\times S-E\times o).
\]
Our identification of \(E\) with its dual sends
\(s\) to \(\OO_E(s-o)\). Compactify the total space
of \(\mathcal P^\vee\) by its section at infinity to
obtain a projective line bundle \(V\to C\). Denote
the zero section again by \(C\), and set \(D=2C\) in
\(V\). The conormal bundle of \(C\) is \(\mathcal P\).
The projection splits the first infinitesimal neighbourhood,
so that
\[
      \OO_D=\OO_C\oplus\mathcal P,\qquad
      (a,v)(b,w)=(ab,aw+bv).
\]
The product of two elements of the ideal is zero. Its
tensor square as an invertible module on \(C\) is of
course still an invertible module.

\Needspace{8\baselineskip}
\begin{theorem}[The Picard scheme of the double]
\label{ib:double-pic}
Form the scheme
\[
             X=\underline{\Spec}_V
                  (\OO_V\times_{\OO_D}\OO_V).
\]
It is projective and flat over \(S\), with geometrically
reduced connected surface fibres and only base functions
universally. Its torsion locus is its fibrewise neutral
part. Over \(R=\widehat{\OO}_{S,o}\simeq\mathbf C[[u]]\)
this group scheme is
\[
               E_R\times_R\Spec R[z]/(uz),
\]
with \(z\) an additive coordinate. Over \(S-\{o\}\)
it is the constant elliptic curve.
\end{theorem}

\begin{proof}
The construction is that of
\cite[Part E, E4.R]{ib:picard-study}. We give the
relative calculation of
\cite[\S7]{ib:variation-paper} and
\cite[study 396, nos.~7 and 20--22]{ib:integration-h}.
As a module the defining algebra is
\(\OO_V\oplus\OO_V(-D)\) by taking the first component
and the difference. For an equation \(d\) of \(D\),
the element \((0,d)\) identifies it locally with
\(\OO_V[w]/(w(w-d))\). In particular \(X\to V\)
is finite locally free of rank two. This gives
projectivity and flatness over \(S\). Since \(D\)
is flat over \(S\), the difference sequence
\[
    0\longrightarrow\OO_X\longrightarrow
        \OO_V\oplus\OO_V\longrightarrow\OO_D
        \longrightarrow0
\]
on \(V\), with direct images understood, stays exact
after every base change. On each geometric fibre
the first term embeds in a product of reduced rings.
The two copies of \(V\) meet in the nonempty \(D\),
so their union is connected on the fibre. Global
functions on \(V_T\) and on \(C_T\) are the functions
on \(T\). The difference of two of them on \(D_T\)
lands in the first summand of the split algebra. Its
kernel is the diagonal, giving the assertion on functions.

For any \(T\to S\), a line on \(X_T\) consists of lines
on the two copies of \(V_T\) with an identification on
\(D_T\). Indeed the fibre product of the two modules
over their common restriction gives the glued module.
Near a point of \(D_T\), choose generators on the two
sides. Lift the unit relating them to a unit in the
local ring of one side and change that generator. The
two generators now glue to a free generator. Off \(D_T\)
the two copies are disjoint. This proves the description
including automorphisms, as in the conductor argument
of Proposition~\ref{ib:curve-units}.

For two trivial lines the possible identifications,
modulo the two changes of trivialization, form
\[
 \frac{\Gamma(D_T,\OO_{D_T}^\times)}
      {\operatorname{im}\bigl(\Gamma(V_T,\OO_{V_T}^\times)^2\bigr)}
        \simeq H^0(C_T,\mathcal P_T).
\]
Indeed scalar units account for the first summand and
\(v\mapsto1+v\) identifies the rest with the additive
group. Call the resulting sheaf \(\mathcal H\).
To compute the other factor, the proper surjection
\(V\amalg V\to X\) detects numerical triviality by the
degree argument in Theorem~\ref{ib:quot-tau}.
On \(V\) a numerically trivial line has degree zero
on every projective line fibre. It is pulled back from
\(C\), by the projective bundle formula, and its source
has degree zero on the elliptic fibres. For two such
classes, equality after restriction to \(D\) is equivalent
to equality on \(C\) because \(D\to C\) has a section.
The possible pairs are therefore the diagonal in
\(E_S\times_S E_S\). Pullback from \(C\) through
\(X\to V\) realizes and splits this diagonal. Since
representatives and trivializations can be chosen
fppf locally, we have obtained
\[
                P^\tau_{X/S}=E_S\times_S\mathcal H
\]
as sheaves on all \(S\)-schemes.

It remains to determine the order of vanishing in the
equation of \(\mathcal H\). For this use
\[
  0\longrightarrow p^*\OO_E(-o)\otimes q^*\OO_S(-o)
   \longrightarrow\mathcal P\longrightarrow
   \mathcal P|_\Delta\longrightarrow0 .
\]
This stays exact over every \(T\to S\). The first term
has zero direct image and first higher direct image
\(H^1(E,\OO_E(-o))\otimes\OO_S(-o)\), a line bundle.
These formulas commute with arbitrary base change by
cohomology over the ground field. The last term has
direct image isomorphic to \(\OO_S(-2o)\), since the
normal bundle of the diagonal is the trivial tangent
line of \(E\). Trivializing the constant one-dimensional
spaces gives a connecting map
\[
               \delta:\OO_S(-2o)\longrightarrow\OO_S(-o).
\]
For every \(T\) the sheaf \(q_{T*}\mathcal P_T\)
is the kernel of the \emph{pulled back map} \(\delta_T\).
Indeed the naturality square for the connecting maps
has both vertical base change maps isomorphisms by the
preceding calculations. Pulling back the kernel over
\(S\) would give zero everywhere.

For \(s\ne o\) the degree-zero line \(\OO_E(s-o)\)
has no section, hence \(\delta_s\) is an isomorphism.
At \(o\) the constant section of the trivial line
has nonzero value at \(o\), so \(\delta_o=0\).
The map is a nonzero section of \(\OO_S(o)\), of
degree one. Its zero at \(o\) therefore has multiplicity
one. In particular \(\mathcal H\) is representable,
as the kernel between the two additive line bundles.
Over \(R\) the map becomes multiplication by \(u\)
up to a unit and
\[
      \mathcal H(T)=\{a\in\Gamma(T,\OO_T)\mid ua=0\}.
\]
This gives the asserted equation. Both factors have
connected geometric fibres, proving the neutral component
assertion.
\end{proof}

There is also a first-order explanation of the exponent
one, from \cite[Part R, \S2]{ib:sign-comparison}.
The class of the Poincar\'e line over \(R/(u^2)\)
is the image of a nonzero tangent vector under
\(E\simeq\Pic^0_{E/\mathbf C}\), hence is nonzero
in \(H^1(E,\OO_E)\). A lift of the constant section
\(1\) would trivialize this deformation, since a
generator modulo a nilpotent ideal is a generator.
If \(\delta\) vanished modulo \(u^2\), the kernel
description would supply such a lift by lifting its
nonzero value on the diagonal. Thus a higher power
of \(u\) is excluded already on the first thickening.

All geometric fibres of the Picard group in
Theorem~\ref{ib:double-pic} are smooth. Their dimensions rise
from one to two. The additive coordinate \(z\) is
nonzero but killed by \(u\), so flatness fails even at
the closed identity. The open \(D(z)\) maps only to
the closed point. Every neighbourhood of the unit
in that fibre contains points of \(D(z)\).
At the unit point itself the section always ensures
pointwise universal openness. This is the precise
distinction in \cite[VI B, Proposition 4.2, note 28]{ib:bertin-vib},
as applied in \cite[Part R]{ib:sign-audit}. The model
in Proposition~\ref{ib:dimension-test} thus occurs as
an actual factor of a Picard scheme.

\paragraph{The same factor from a square-zero extension.}
Before doubling the surface, one can see the additive
factor in the earlier example of
\cite[Part E, universal openness and constant dimension]{ib:picard-study}.
For this variant take \(E\) with equation \(y^2=x^3-x\).
On \(V'=C\times\mathbf P^1\) set
\[
  M=\mathcal P\boxtimes\OO_{\mathbf P^1}(-2),\qquad
  X'=\underline{\Spec}_{V'}(\OO_{V'}\oplus M)
\]
with zero multiplication on the ideal \(M\).
The projection is finite locally free of rank two.
This time all geometric fibres of \(X'\to S\) are
nonreduced. For the projection \(V'_T\to C_T\)
the direct image of \(M_T\) is zero and its first
higher direct image is \(\mathcal P_T\), by the
cohomology of \(\OO(-2)\) on the projective line.
Thus \(X'\) still has only base functions universally
and \(H^1(V'_T,M_T)=H^0(C_T,\mathcal P_T)\).
The splitting of units into ordinary units and \(1+M_T\)
gives the additional factor \(\mathcal H\) directly
in the Picard group. On a geometric fibre the three
cohomology dimensions of \(M\) are \((0,0,0)\) away
from \(o\) and \((0,1,1)\) at \(o\). The folding
construction of Theorem~\ref{ib:double-pic} realizes
the same Picard phenomenon with the nilpotent ideal
confined to the intersection of two reduced components.

\Needspace{11\baselineskip}
\subsection{Inversion becomes the identity}

\begin{theorem}[Smoothness on the special fibre alone]
\label{ib:cusp-smooth}
There is a flat projective family of geometrically
integral surfaces over a trait of characteristic two
for which the geometric generic Picard scheme is
nonsmooth of dimension one, while the special Picard
scheme is smooth of dimension two. Both tangent spaces
at zero have dimension two. The relative Picard scheme
is nowhere smooth over the special point.
\end{theorem}

\begin{proof}
Use the specialization of
\cite[Part E, E4.S]{ib:picard-study},
\cite[\S8]{ib:variation-paper} and
\cite[study 396, nos.~8 and 23]{ib:integration-h}.
Over \(R=k[[t]]\) with \(k\) algebraically closed
of characteristic two, take the plane cubic
\[
           C\colon\quad y^2z+txyz+tyz^2=x^3,\qquad
           o=[0:1:0].
\]
The term \(tyz^2\) now has a coefficient vanishing
at the closed point, in contrast with the first
equation of \eqref{ib:shear-curves}.
The equation is monic in \(x\) up to sign, giving
flatness of the graded ring and hence of \(C\).
At \(o\) the derivative in \(z\) is one. The
Weierstrass coefficients \(a_1=a_3=t\) and
\(a_2=a_4=a_6=0\) give
\[
   b_2=b_4=b_6=t^2,\qquad b_8=0,\qquad
   c_4=t^4,\qquad \Delta=t^4(1+t^2).
\]
Thus the generic cubic is smooth. The inverse there
extends to the involution
\[
            \sigma[x:y:z]=[x:y+tx+tz:z].
\]
Indeed the \(y\)-dependent terms have the form
\(zy(y+t(x+z))\), and the involution interchanges
the two factors after \(z\). The extra \(tz\) in
the formula matters. The point \((1,1)\) on the
generic affine cubic is fixed, distinct from \(o\);
this exhibits a nonzero point of order two and
proves ordinarity. On the special cubic
\(y^2z=x^3\), integral with a cusp, \(\sigma\)
is the identity.

Use again the constant \(Q_R\), translation by
\(P=(0,1)\), and \(Y=Q_R/\langle P\rangle\) of
\eqref{ib:shear-curves}. Form the quotient
\[
                X=(C\times_R Q_R)/
                         \langle(\sigma,t_P)\rangle .
\]
Translation by \(P\) makes the action free even
on the special fibre. As in
Section~\ref{ib:quot-product} the covering is finite
\'etale and the quotient projective and flat. Its
geometric fibres are integral by surjectivity and
faithful flatness of the covering on each fibre.
In particular \(X_s=C_s\times_k Y_s\) is integral
but not normal.

Let \(J=P^0_{C/R}\). The Picard scheme exists
and is separated by \cite[Section 4, Main Theorem]{ib:kleiman}.
The degree-zero part is the neutral part and also
the torsion locus, by degree on the two geometric
curves and Example~\ref{ib:power-cusp}. The degree
is locally constant by flatness and projectivity.
The group \(J\) is smooth. In fact to lift a line
over a small extension of local Artin rings the
obstruction belongs to \(H^2\) of a coherent sheaf
on a curve and is zero. Rigidification at \(o\)
represents the Picard classes by actual lines and
can also be lifted. This gives smoothness by the
infinitesimal criterion. On the generic elliptic
fibre the induced map \(\sigma^*\) on \(J\) is
\([-1]\). Its equalizer with \([-1]\) is closed
by separatedness and contains the schematically
dense generic fibre by flatness. Thus the maps
agree over \(R\).

Theorem~\ref{ib:quot-tau} applies with \(A=C\), since \(o\)
is fixed and the two factors have only base functions
universally. For \(C\) this follows also from the
exact sequence of the plane cubic, using the vanishing
of \(H^0,H^1\) of \(\OO(-3)\) on the projective plane.
Hence
\[
                     P_X^\tau=Y^\vee\times_R J[2].
\]
It is the fixed subgroup of the \emph{Picard scheme}
of the curve that occurs here. On any test base a
degree-zero line fixed as a class has a unique
isomorphism with its pullback preserving its
trivialization at \(o\). This gives descent even at the
cusp. The tangent calculation would not follow from
invariance of geometric points.

On the geometric generic fibre \(J[2]\) is
\(\mu_2\times\ZZ/2\ZZ\) as in
Example~\ref{ib:quot-igusa}. On the special fibre
Example~\ref{ib:power-cusp} gives
\(J_s=\mathbf G_a\), so \(J_s[2]=\mathbf G_a\).
Multiplication by two has zero differential on
both fibres. Adding the dimension and tangent
dimension of the elliptic factor gives
\[
\begin{array}{c|ccc}
       &\dim P^\tau_X&\dim\operatorname{Lie}P^\tau_X&
                  \dim\operatorname{Lie}P^\tau_X-\dim P^\tau_X\\ \hline
 \bar\eta&1&2&1\\
 \bar s&2&2&0 .
\end{array}
\]
The same dimensions and smoothness hold for the
full geometric Picard groups by translation.
A relatively smooth point above \(s\) would have
a smooth neighbourhood of relative dimension two.
Its open image would meet the generic point, where
all components have dimension one. This is impossible.
\end{proof}

Thus the set of base points with smooth Picard fibre
need not be open. Nor need the difference of tangent
dimension and dimension be upper semicontinuous,
even with geometrically integral fibres of the original
family. The smooth locus of the relative morphism
is of course open in its source. In the example
no point of the smooth special Picard fibre lies in
that locus.

\section{Specialization of the three ranks}
\label{ib:variation-parts}

We return to the second of the variation questions on
\cite[scan 313, folio 312]{ib:montpellier57}.
The placement of the primes matters. Compare
\cite[E09 and S37]{ib:57-pinch}. In
\cite[Remark 2.8, pp.~234--235]{picard:FGA},
\(s\) is a specialization of \(s'\), and the
\emph{unprimed} numbers belong to \(s\). Work over
an algebraically closed field at each point. Apply
Barsotti--Chevalley \cite[Theorem 5.1]{ib:milne-bc}
to the smooth connected group \(B=(P^0)_{\mathrm{red}}\)
on the fibre. Write \(L\) for its largest smooth
connected affine subgroup and \(U\) for the unipotent
radical of \(L\). The three numbers are
\[
           \alpha=\dim(B/L),\qquad
           \mu=\dim(L/U),\qquad
           \lambda=\dim U .
\]
Thus \(B/L\) is abelian and \(L/U\) is a torus.
The word \emph{additive} in this question measures the
whole unipotent group. It does not assert that this group
is a vector group. Compare the principal units in
Example~\ref{ib:curve-witt}.

\Needspace{8\baselineskip}
\begin{theorem}[Ranks of the geometric Picard groups]
\label{ib:parts-special}
Let \(X\to S\) be proper and flat with \(S\) locally
noetherian and with fppf Picard scheme \(P\). Then
for \(s'\) specializing to \(s\) one has
\[
\begin{aligned}
 \alpha+\mu+\lambda&\ \geq\ \alpha'+\mu'+\lambda',\\
 2\alpha+\mu&\ \leq\ 2\alpha'+\mu',\\
 \alpha&\ \leq\ \alpha',\qquad
 \lambda\ \geq\ \lambda'.
\end{aligned}
\]
If the special group has no unipotent part, equality
holds in the first line. There is no assumption of
flatness of the Picard scheme.
\end{theorem}

On the manuscript page only the second inequality
is marked as known. Grothendieck credits Serre for the
argument by specialization of the fundamental group
and the Kummer sequence. He discusses geometrically
reduced fibres, and also the case of separated torsion
of invertible order. The first line is the dimension
inequality of Proposition~\ref{ib:dimension-test}.
See \cite[Moduli Stacks, entries 66--67]{ib:agpic}
for the distinction between that result and the questions
on the individual ranks. We prove the assertions in
the represented case by the method of
\cite[Part E, inequalities following E4.R]{ib:picard-study}
and \cite[item 263]{ib:second-picard}, using
\'etale multiplication on a separated quotient.
In particular the argument here for the second
line assumes representability even when the fibres
are geometrically reduced.

\subsection{The affine and unipotent subgroups}

For a group of finite type over a field, Gille and
Guralnick consider the maximal dimensions \(d_u\) of
a unipotent subgroup and \(d_c\) of an affine commutative
subgroup after extension to an algebraic closure
\cite[\S\S2.1--2.2]{ib:gille-guralnick}. In our
commutative case
\[
              d_u=\lambda,\qquad d_c=\mu+\lambda .
\]
Indeed one can take the smooth connected reduction of
each such subgroup without changing dimension. The
image of an affine group in an abelian variety is
affine by the affine quotient theorem
\cite[Proposition 5.29 and Theorem 5.39]{ib:milne-groups}.
A smooth connected such image is trivial, hence the
subgroup lies in \(L\). For a unipotent subgroup
the projection to the torus is also trivial. Both
bounds are attained. Allowing all commutative subgroups
in \(d_c\) would give the full dimension and lose the
information on the abelian part.

The two functions are unchanged by extension of the
ground field and are upper semicontinuous for separated
group schemes of finite presentation
\cite[Lemma 2.2 and Theorems 1.1 and 4.1(2)]{ib:gille-guralnick}.
We recall the specialization argument we need. Pass
to a trait and after a finite extension of the fraction
field to a valuation ring over it on which the chosen
geometric generic subgroup is defined generically.
One can make this extension since the subgroup and a
faithful triangular representation of a unipotent
subgroup over the algebraic closure require finitely
many coefficients. The new valuation is still discrete.
Take the schematic closure of the subgroup. Its affine
rings inject into their generic localizations, so
the closure is flat. It is a subgroup because the
generic fibres of the closure and of its square are
schematically dense. Its dimension on the special
fibre is the generic dimension, by flatness and
Proposition~\ref{ib:dimension-test}.

The closure of a generic affine subgroup here is
affine by Raynaud's theorem in Prasad and Yu
\cite[Proposition 3.1, with Conrad's Corollary A.4]{ib:prasad-yu}.
This is where separation enters. The proof passes
after extension of traits to the finite smooth
normalization of the reduction. In the smooth case
the canonical map to the spectrum of global functions
is an open immersion, first on one open meeting the
special fibre and then by translation over a strictly
henselian base. The special fibre is then a quasi-affine
algebraic group, hence affine. Reduction of the ring
of global functions injects into the ring of the special
fibre, by the exact sequence of multiplication by the
uniformizer. Faithful flatness for the resulting inclusion
of Hopf algebras gives surjectivity on this fibre as
well. Affineness descends through the finite surjection
and the extension of traits.

For the unipotent assertion use
\cite[Lemma 3.1 and Proposition 3.4(3)]{ib:gille-guralnick}.
Embed the flat affine group over the discrete valuation
ring into a general linear group, as in that lemma.
Intersect a stable full flag in the generic representation
with the free lattice. The intersections are saturated
and hence give a flag of direct summands. Its stabilizer
is closed, so contains the whole group by flatness.
In the unipotent case the action on each successive
line is trivial generically, hence everywhere. Thus
the special group is unipotent as well. This proves
the required inequalities for \(d_c,d_u\) over a trait.
The proof only takes products of \emph{flat closures}
in the density argument, even when the ambient group
is nonflat.

\subsection{Separating the group over a trait}

\begin{proof}[Proof of Theorem~\ref{ib:parts-special}]
Realize the given specialization by a discrete valuation
ring \cite[Tag 054F]{picard:Stacks}, and pass to its
strict henselization. Denote the two points of the trait
by \(\eta,s\), keeping primes for the generic ranks.
By Corollary~\ref{ib:bound-tau}, \(P^\tau\) is an
open subgroup of finite type over this trait.

Let \(E\) be the schematic closure of the generic
identity in \(P\). Raynaud
\cite[Theorem 4.1.1, Corollary 4.1.2 and Proposition 5.2]{ib:raynaud}
gives a separated group scheme \(Q=P/E\), locally
of finite type, and \(E\) is \'etale. Recall the proof
of \'etaleness in Theorem~\ref{ib:corr-sep}. In
particular \(P\to Q\) is \'etale, being an \(E\)-torsor.
For the scheme assertion one uses precisely the
one-dimensional normal base in
\cite[Theorem 3.3.1]{ib:raynaud}.
The image \(D\) of \(P^\tau\) in \(Q\) is thus an
open subgroup. It is quasi-compact and separated,
hence of finite presentation here.

On either geometric fibre \(P^\tau\to D\) is
surjective with finite kernel. Indeed its kernel is
closed in a finite type group and \'etale. On reduced
neutral groups the induced map is an isogeny. It has
finite kernel, and its image is the whole reduced neutral
group since the image has full dimension and is a
constructible subgroup. Indeed the map on reductions
is still surjective on points. There are finitely many
components and the image of the neutral one has finite
index. It contains an open of the target identity
component and hence that component. A surjective
homomorphism of these smooth groups is flat by generic
flatness and translation. Being a torsor under its
finite kernel, it is finite. Such an isogeny preserves the
three ranks. To check this for \(d_c\), the image
of a connected affine subgroup is affine, and the
inverse image of the maximal connected affine subgroup
is affine by finiteness. Dimensions are preserved on
taking the image or inverse image, and one can again
take the reduced identity component. For \(d_u\)
a unipotent subgroup has unipotent image. Conversely
the smooth connected reduction of the inverse image
of a unipotent group contains no nontrivial torus,
since such a torus would have to map to zero with
finite kernel. Thus it too is unipotent
\cite[Lemma 7.1]{ib:gille-guralnick}. The abelian
dimension is what remains. In particular we may use
the ranks of \(D\) throughout, and the result for
\(d_u\) gives \(\lambda\geq\lambda'\).

\paragraph{Counting invertible torsion.}
For every prime \(\ell\) invertible in the valuation
ring, \([\ell]\) on \(D\) is \'etale. Indeed its
composite with the \'etale surjection \(P^\tau\to D\)
is \'etale by Theorem~\ref{ib:etale-power} and the
commuting square, and \'etaleness is local on the
source for the \'etale topology. Hence \(D[\ell]\)
is \'etale over the trait. Each geometric special
point lifts to a section, since its residue extension
is separable and the base is strictly henselian.
Distinct sections cannot have the same generic value,
since \(D\) is separated. No properness of the kernel
is required for this direction.

Choose \(\ell\) also prime to both geometric component
group orders. Then the special count of points is
\(\ell^{2\alpha+\mu}\), the generic count
\(\ell^{2\alpha'+\mu'}\). In fact multiplication
by \(\ell\) is invertible on a smooth connected
unipotent group by a filtration with additive factors,
and surjective on points of a torus or abelian variety.
The point counts multiply through the extensions, by
adjusting lifts as in Lemma~\ref{ib:torsion-dense}.
Comparing the counts proves the second line.

\paragraph{The part missed by flat closure.}
Let \(M\subset D\) be the schematic closure of
\(D_\eta\). It is a flat subgroup by the argument
above. On the geometric special fibre put
\[
              H=(M^0_{\bar s})_{\mathrm{red}},\qquad
              B=(D^0_{\bar s})_{\mathrm{red}}.
\]
We show that \(B/H\) is unipotent. Compare Raynaud
\cite[Proposition 6.3.1, p.~52]{ib:raynaud}, who uses
lifting of finite subgroups of multiplicative type
for the Picard functor. Here it suffices to lift points
of one suitably chosen prime order in \(D\).

Choose \(\ell\) as above, also avoiding the order
of the component group of \(M_{\bar s}\).
Every point of \(B[\ell]\) lifts to a section of
\(D[\ell]\), and the section lies in \(M\) by schematic
density of the generic point in the trait. Thus the
given point belongs to \(H\), by the choice of
\(\ell\). Since multiplication by \(\ell\) on \(H\)
is surjective on geometric points, every geometric
\(\ell\)-torsion point of \(B/H\) lifts to one of \(B\).
So \(B/H\) has none except zero. The same point-count
formula forces both its abelian and its toric dimensions
to be zero. This proves the assertion.

To see the effect on abelian dimensions, write \(L_B,L_H\)
for the smooth connected affine parts. The image of
\(L_B\) in \(B/H\) is all of \(B/H\). Indeed the
remaining quotient is affine as a quotient of the
unipotent group and receives a surjection from the
proper connected \(B/L_B\), so is trivial. The reduced
identity component of \(H\cap L_B\) is \(L_H\) by
maximality on both sides. Consequently
\[
          \dim B-\dim H=\dim L_B-\dim L_H,
          \qquad \alpha(B)=\alpha(H).
\]
Since \(M\) has constant dimension, the result for
\(d_c\) gives
\[
     \alpha=\dim M_{\bar s}-d_c(M_{\bar s})
          \leq\dim D_{\bar\eta}-d_c(D_{\bar\eta})=\alpha'.
\]
Finally if \(\lambda=0\) then \(L_B\) is a torus.
Its image in the unipotent group \(B/H\) is trivial,
so \(B=H\) and the first line is an equality.
\end{proof}

\subsection{Which number changes}

Here are the three comparisons on geometric reduced
neutral groups, writing \(d\) for the dimension and
\(r=2\alpha+\mu\) for the rank measured by torsion
of invertible order.
\[
\begin{array}{l|cc|cc}
     &(\alpha',\mu',\lambda')&(\alpha,\mu,\lambda)
             & d'\ \to\ d & r'\ \to\ r\\ \hline
 \text{Nodal cubic}       &(1,0,0)&(0,1,0)&1\to1&2\to1\\
 \text{Double}            &(1,0,0)&(1,0,1)&1\to2&2\to2\\
 \text{Cuspidal quotient} &(1,0,0)&(1,0,1)&1\to2&2\to2
\end{array}
\]
For the first line take
\(y^2z=x^2(x+z)+tz^3\) over \(\mathbf C[[t]]\).
The equation is monic in \(x\) up to sign, and infinity
is smooth. A singular affine point would have \(y=0\)
and \(x=0\) or \(-2/3\), giving respectively \(t=0\)
or \(t=-4/27\). Only the first occurs on the trait.
The special tangent cone has two distinct lines.
The normalization is rational by the parameter \(y/x\).
Thus the special Jacobian is a torus by
Theorem~\ref{ib:curve-jacobian}. This is the example
for the rank distinction in \cite[questions 218--219]{ib:second-picard}.
In the last line the ranks refer to the \emph{surface}.
For the cubic \(C\) itself in Theorem~\ref{ib:cusp-smooth}
the special group is additive and \(r\) drops from two
to zero. After taking the translation quotient it is
\(J[2]\) that contributes the changing dimension, while
the abelian factor \(Y^\vee\) persists.

The table explains why the fundamental-group comparison
in the margin of scan~309(f) needs its hypothesis.
If the reduced neutral groups are abelian varieties,
\(r=2d\), so the first two inequalities force equality
in both. With a torus or a unipotent part, knowledge
of one of the numbers no longer determines the other.

\section{Separatedness and the multiplicity of a fibre}
\label{ib:variation-separation}

On \cite[scan 313, folio 312]{ib:montpellier57} there are
three separatedness questions before the inequalities.
The first concerns the whole group, the second the union
of the torsion components, the third the kernel of an
integer. The two examples that follow concern the whole
group and the neutral component. There is a further
question about \emph{representability} in the margin of
scan~309(e). See the distinctions in
\cite[S22 and S36]{ib:57-pinch} and
\cite[items 246, 261--262 and question 217]{ib:second-picard}.
We give the answers for proper flat families, taking
\emph{separable} in the sense of geometrically reduced.
The examples will also explain the qualification in
the margin beside Mumford's name.

\Needspace{11\baselineskip}
\subsection{The torsion components}

\begin{theorem}[Separatedness for reduced geometric fibres]
\label{ib:separation-reduced}
Let \(f:X\to S\) be proper and flat with \(S\) locally
noetherian. If the geometric fibres are reduced,
the fppf Picard sheaf \(P\) is an algebraic space and
\(P^\tau\) is a separated open subgroup. Thus \(P[n]\)
is separated for every \(n>0\), including integers
divisible by a residue characteristic. If the geometric
fibres are locally integral, \(P\) itself is separated.
\end{theorem}

\begin{proof}
We use the reduction of \cite[Part E, E4]{ib:picard-study}.
The Stein factor \(S'\to S\) is finite \'etale and its
formation commutes with arbitrary base change
\cite[Tags 0BUN and 0G7Y]{picard:Stacks}. Indeed locally
\(Rf_*\OO_X\) splits as its degree-zero algebra and a
perfect complex of Tor amplitude in degrees at least one. On geometric
fibres the algebra is a product of copies of the field,
one for each connected component. \'Etale locally split
\(S'\) into copies of \(S\). Then \(X\) is a disjoint
union of proper flat families with geometrically connected
reduced fibres. Its Picard sheaf is the product of theirs,
since one sheafifies the groups of lines, and the same
product formula holds for \(P^\tau\). An empty family
contributes the trivial group. It therefore suffices to
treat the geometrically connected case.

Now Lemma~\ref{ib:corr-functions} gives universal base
functions. Hence \(P\) is an algebraic space locally of
finite presentation with diagonal a quasi-compact
immersion \cite[Tags 0D2C, 0DNI and 0DMF]{picard:Stacks}.
We detail why openness in Proposition~\ref{ib:component-order}
applies here. The geometric fibres are group schemes.
In the first step of that proof take the quasi-compact
open about the generic identity component in the space.
One can take images of finitely many affine opens of an
\'etale chart, since the prescribed part of the generic
fibre is open there. The failures of stability under
product and inverse again have constructible images,
as is seen on finite type charts. Geometric connectedness
on shrinking can also be seen on charts. Over a finite
extension of the generic field take the finitely many
geometric connected components of a quasi-compact
\'etale presentation. Spread these open and closed
pieces out over a finite surjective cover of an open of
the integral base, and shrink so that they have
geometrically connected fibres as in that proof. The
graph joining two pieces if their images meet is
connected generically, since the images are open. Each
of the finitely many required intersections persists on
shrinking, by constructibility applied to the fibre
products over the group. Remove the images of the
discarded closed sets under the finite map. This gives
the same stratification for the neutral component.
Apply the multiples argument of that proposition to
sections on \'etale charts. This proves openness.
Alternatively, the trait calculation below for the
separation test only needs the condition on geometric
fibres.

Since the diagonal is an immersion, it suffices to check
specializations from its image on locally noetherian
scheme charts of the product. Realize one by a trait
\cite[Tag 054F]{picard:Stacks}, subtract the two sections
and pass to the strict henselization, which is faithfully
flat. Write \(V\) for the resulting discrete valuation
ring, \(\pi\) for a uniformizer and \(K\) for its
fraction field. The difference comes from a line \(L\)
on \(X_V\), since the smooth Picard gerbe admits sections
\'etale locally, as in Section~\ref{ib:variation-powers}.
The line is trivial on \(X_K\) by
\cite[Tag 0D27]{picard:Stacks}.

Here is a direct section argument, extending the test
with \(L\) and its inverse in \cite[Tag 0DNJ]{picard:Stacks}.
The finite \(V\)-module \(H^0(X_V,L)\) is torsion-free
of rank one by flatness and localization. A generator
\(v\) has nonzero reduction, by the exact sequence for
multiplication by \(\pi\). If the geometric fibres
are locally integral they are now integral. A generator
for \(L^{-1}\) also has nonzero reduction. The two
reductions have nonzero product on the integral closed
fibre, necessarily a nonzero constant. Thus \(v\)
generates \(L\) there.

For \(P^\tau\), suppose only that the geometric fibres
are reduced. On some component of the geometric closed
fibre \(v\) is nonzero, by reducedness. On each
component a nonzero restriction is nowhere zero.
Indeed the powers of the restricted line are bounded,
by the argument of Corollary~\ref{ib:bound-tau}.
Pull back to a projective integral modification of
the component by Chow's lemma. There the powers have
a common Hilbert polynomial by
\eqref{ib:tau-all-polynomials}. Thus the injection from
the structure sheaf defined by the pulled-back section
has cokernel of zero Hilbert polynomial. This cokernel
vanishes, and surjectivity gives the assertion downstairs.
At an intersection a section generating the line on one
component is nonzero on the next. Connectedness thus
gives generation everywhere. In both tests the closed
locus where \(v\) fails to generate has closed image
missing the closed point of the trait, so is empty.
This proves uniqueness. Finally \([n]^{-1}(0)\)
factors through \(P^\tau\) on every test and is the
kernel of multiplication there, hence closed in it.
\end{proof}

\paragraph{The divisor calculation.}
Raynaud's proof explains which multiplicity is at issue
\cite[6.1.3, 6.1.6, 6.1.9, 6.1.11, 6.4.1 and 6.4.5]{ib:raynaud}.
Keep the strictly henselian trait and the connected
fibres. As in the preceding section let \(E\) be the
closure of the generic identity. The group \(E(V)\)
consists of vertical Cartier divisors modulo vertical
principal divisors. Indeed a generic trivialization of
\(L\) gives the divisor, and the ratio of two such
trivializations belongs to \(K^\times\). Thus the
principal subgroup is generated by \(\operatorname{div}(\pi)\).

In the reduced case, at each generic point of the
closed fibre the local ring of \(X_V\) is a discrete
valuation ring with parameter \(\pi\). Its maximal
ideal is generated by this nonzerodivisor. At every
other point of that fibre the local ring has depth at
least two, since the quotient by \(\pi\) is reduced
of positive local dimension. A vertical Cartier divisor
is therefore determined by its orders at the \(r\)
generic points. If they vanish, the defining meromorphic
section and its inverse both extend across the remaining
closed set by depth, and their product is one by
schematic density. Hence
\[
           E(V)\ \hookrightarrow\
               \ZZ^r/\ZZ(1,\ldots,1).
\]
In particular \(E(V)\) is torsion-free, and is zero for
\(r=1\). On the other hand \(E(V)\cap P^\tau(V)\)
is finite. The closed fibre of \(E\) is \'etale, and
its intersection with the group of torsion components
is closed in that finite type group. Reduction is
injective on \(E(V)\), since the diagonal of an
\'etale space is open. This proves the assertion of
Theorem~\ref{ib:separation-reduced} over the trait
once more. It is the case \(d'=1\) of Raynaud's
criterion. The two components of the conic in
Proposition~\ref{ib:split-conic} give the quotient
\(\ZZ^2/\ZZ(1,1)\). A component divisor there has
multidegree \((-1,1)\), so its nonuniqueness occurs
outside the torsion components.

\subsection{Two double fibres}

Grothendieck credits Mumford with the example of the
double elliptic curve in \cite[Remark 3.2]{ib:fga232}.
There, as in \cite[Moduli Stacks, entry 115]{ib:agpic},
the comparison is with the conic, and both phenomena
are asserted in every characteristic. The remark gives
no equation for the double fibre. We give a realization
that also works in characteristic two. We then compare it
with the surface of \cite[Part E, E4, scan 309(e)]{ib:picard-study}.
The difference lies in which component contains the
specialization of a vertical class.

Let \(k\) be algebraically closed, \(V=k[[t]]\),
\(S=\Spec V\), and let \(Y\to Z\) be a \(\mu_2\)-torsor
over \(k\) with \(Y,Z\) smooth connected projective.
Its algebra is
\[
           \OO_Z\oplus T,\qquad
           b:T^{\otimes2}\xrightarrow{\ \sim\ }\OO_Z .
\]
Indeed the coaction gives a \(\ZZ/2\ZZ\)-grading,
and the assertion on multiplication follows by flat
local triviality. This uses the two characters of
\(\mu_2\), even when it has only one geometric point.
We have \(H^0(Z,T)=0\) since \(H^0(Y,\OO_Y)=k\).
On \(Z_V\) keep the same two summands and replace \(b\)
by \(tb\). The resulting relative spectrum \(X\) is
finite locally free over \(Z_V\), hence projective and
flat over \(S\). Equivalently
\[
 X=\bigl(Y\times_k\Spec k[[u]]\bigr)/\mu_2,\qquad
 t=u^2 ,
\]
where the action on \(u\) has weight one. Taking the
degree-zero part pairs \(T\) with \(u\), giving exactly
this algebra. Pullback to the torsor trivializes the
construction. On the geometric generic fibre rescaling
the odd summand by a square root of \(t\) identifies
the scheme with \(Y\).

In a local generator of \(T\) the equation is \(w^2=ta\)
with \(a\) a unit. Thus \(w\) cuts out \(Z\) as a Cartier
divisor, since its square is a nonzerodivisor. The closed
fibre is \(2Z\) with split square-zero ideal \(T\).
In particular its only global functions are constants,
and Lemma~\ref{ib:corr-functions} and
\cite[Tag 0D2C]{picard:Stacks} give a Picard algebraic
space. Now
\begin{equation}\label{ib:vertical-sign}
 \mathcal L=\OO_X(Z),\qquad \mathcal L^{\otimes2}\simeq\OO_X,
 \qquad\mathcal L_\eta\simeq\OO_{X_\eta},\qquad
 \mathcal L|_Z\simeq T^{-1}\simeq T\ne\OO_Z .
\end{equation}
The restriction follows from the conormal line.
The sections \(0,[\mathcal L]\) of \(P[2]\) agree
generically and differ at the closed point. They are
still distinct in the fppf sheaf, since their restrictions
to \(Z\) differ over the algebraically closed field.
At the generic point of \(Z\), the order of the
uniformizer is now two.

\Needspace{8\baselineskip}
\begin{example}[A double elliptic fibre]\label{ib:elliptic-double}
Choose an elliptic curve \(Z\) with a constant subgroup
of order two and let \(q:Z\to Z'\) be the quotient.
In characteristic two use \(Q\) and \((0,1)\) of
\eqref{ib:shear-curves}. In other characteristics
any elliptic curve over \(k\) will do. Via the principal
polarization on \(Z\), the dual isogeny
\[
               Y=(Z')^\vee\longrightarrow Z
\]
is the required \(\mu_2\)-torsor by
\cite[Theorem 1.1 and Corollary 1.3]{ib:oda69}.
Thus \(X_\eta\) is a genus-one curve, geometrically
isomorphic to \(Y\). The construction supplies no
choice of origin over \(K=k((t))\).

The line \(T\) has degree zero. On \(Z\) both \(H^0(T)\)
and \(H^1(T)\) vanish by Riemann--Roch. For the split
extension \(2Z\) the sequence of units has kernel
\(1+T\simeq T\). This gives
\[
                \Pic_{2Z/k}\ \xrightarrow{\ \sim\ }\ \Pic_{Z/k}
\]
even on arbitrary tests. Indeed on a product with any
affine test the first and second cohomology of the
pulled-back ideal vanish by flat base change over \(k\).
Consequently \([\mathcal L]\) lies in \(P^0(S)\).
Nonseparatedness occurs already in \(P^0\).
\end{example}

Here \(P^0\) is an open subspace. Indeed the degree
is locally constant on charts carrying a line, by
constancy of Euler characteristic. On \(2Z\) the
degree computed by the Euler characteristic difference
is twice the degree on \(Z\), by the two summands
in the structure sheaf. Its vanishing thus selects
the neutral component on both fibres. This identifies
\(P^\tau=P^0\). The whole \(P\) is smooth over the
trait. To apply the infinitesimal criterion to this
locally finitely presented space, take a small extension
of local Artin rings with algebraically closed residue
field. A Picard class is represented by a line, by the
smooth gerbe argument used above. Its obstruction is in
\(H^2\) of the fibre with coefficients in the kernel
tensored with the structure sheaf, by the sequence of
units. The fibre is a curve, so this group vanishes.

The margin on scan~313 says that in this case one
loses representability. In the terminology of the
sheet this means by a scheme. In fact no open subgroup
of \(P\) is a scheme. Every such subgroup contains
the geometric identity components. Were it a scheme,
Raynaud's Proposition~3.3.6(2)
\cite[p.~43]{ib:raynaud} would give separatedness
on the subgroup obtained by deleting the nonidentity
components of the special fibre. Both sections in
\eqref{ib:vertical-sign} belong to this subgroup.
For a direct proof, choose an affine open about the
closed identity in the supposed scheme. Its intersection
with the special identity component is dense in that
elliptic curve. It therefore contains both a point
\(x\) and its translate by \([\mathcal L_s]\). Lift
\(x\) to a section by smoothness and henselianity.
This section and its translate by \([\mathcal L]\)
both land in the affine open and agree generically,
so agree everywhere, a contradiction.

\Needspace{8\baselineskip}
\begin{example}[A represented group with two origins]
\label{ib:represented-double}
There is a regular projective flat family over
\(\Spec\mathbf C[[t]]\) with represented Picard
scheme and with
\[
            P^\tau=P[2]\ \simeq\ S\amalg_{\eta}S
\]
as schemes, the two copies being glued by the identity
on the generic open. The nonzero special point has
order two. Thus the union of the torsion components
can be \'etale and nonseparated even when the whole
group is represented by a scheme.
\end{example}

\begin{proof}
Use the free involution of \cite[Part E, E4]{ib:picard-study}.
In \(\mathbf P^5_{\mathbf C}\) take
\[
             Y:\quad\sum_{i=0}^5 i^j X_i^2=0
                         \quad (j=0,1,2),
\]
with first row all ones. The determinant on three
columns \(a<b<c\) is \((b-a)(c-a)(c-b)\).
Thus no point has support of size at most three,
while the Jacobian has rank three on every larger
support. There are points, since the matrix has a
nonzero kernel vector and each entry has a square
root. Thus \(Y\) is a smooth complete intersection
surface. The Koszul resolution gives
\(H^0(\OO_Y)=\mathbf C\) and \(H^1(\OO_Y)=0\),
as in Lemma~\ref{ib:ci-trivial}. Adjunction gives
\(\omega_Y=\OO_Y\). The involution changing the last
three signs is free. On its two fixed planes the
relevant determinants are both two. Hence the quotient
\(Y\to Z\) is a finite \'etale double cover of a smooth
projective surface \cite[Tag 07S7]{picard:Stacks}.

Apply the preceding construction. The total scheme
\(X\) is regular because the product over
\(\mathbf C[[u]]\) is regular and covers it
\'etale locally. The splitting on \(Z\) gives
\[
       H^1(Z,\OO_Z)=H^1(Z,T)=0,\qquad
       H^1(2Z,\OO_{2Z})=0 .
\]
On the geometric generic fibre the same vanishing
holds by the calculation on \(Y\). Hence \(P/S\)
is unramified. Indeed the relative tangent spaces
vanish at the geometric identities by the dual-number
calculation with units, and translation and the fibre
criterion suffice. Its unit section is therefore an
open subgroup isomorphic to \(S\). Raynaud
\cite[Proposition 5.3, p.~47]{ib:raynaud} gives
representability of all of \(P\) since the residue
field is separably closed. In this example one can
see the scheme charts directly. In the separated
quotient by the \'etale closure of the generic identity,
the map from \(P\) is \'etale and generically an
isomorphism. Remove all closed-fibre points of \(P\)
except one. This is open since that fibre is discrete.
On this open the map is universally injective, since
the retained point is rational and the generic map
is an isomorphism. It is therefore an open immersion. The target
is a scheme by \cite[Proposition 3.3.5]{ib:raynaud}.
Such opens cover \(P\).

It remains to identify the two origins. Geometrically
the generic \(P^\tau\) is trivial by
Lemma~\ref{ib:ci-trivial}. On the closed fibre
\(\Pic(2Z)\to\Pic(Z)\) is injective by \(H^1(Z,T)=0\).
A line on a torsion component pulls back trivially to
\(Y\), by the same lemma. The kernel of
\(\Pic(Z)\to\Pic(Y)\) consists of the two characters
of the cover. Indeed a trivialization upstairs has a
descent datum given by units on the two copies of \(Y\)
in \(Y\times_ZY\). These are constants, and the cocycle
condition gives a character, unchanged on rescaling
the trivialization. The two characters give \(\OO_Z\)
and \(T\). Both occur by \eqref{ib:vertical-sign}.
Thus the two open sections of \(P\) exhaust \(P^\tau\),
and intersect precisely on \(\eta\). As multiplication
by two kills both, they also exhaust \(P[2]\)
scheme-theoretically.
\end{proof}

Compare Theorem~\ref{ib:missing-sign}. There a
nontrivial generic character has no specialization.
Here the trivial generic class has two. In the elliptic
example the two specializations lie on one connected
component. In Example~\ref{ib:represented-double} they
are on distinct components. This is why the latter
answers the additional question on scan~309(e).

\section{Closedness of the numerical locus without projectivity}
\label{ib:variation-closed}

On \cite[scan 314, folio 313]{ib:montpellier57} Grothendieck
inserts \emph{projective} in the second assertion of a
proposition and in its corollary. He asks twice whether
one can omit it. In the corollary he has changed the
equivalence relation to \(\tau\)-equivalence. The
difference matters, as Example~\ref{ib:picvar-enriques}
already suggests. See \cite[S39]{ib:57-pinch} and
\cite[items 265--267 and question 227]{ib:second-picard}.

For an invertible sheaf \(L\) on \(X\) put
\[
            U(L)=\{s\in S\mid L_{\bar s}
                          \text{ is numerically trivial}\}.
\]
The problem concerns a line bundle already on the
\emph{whole} family. Theorem~\ref{ib:missing-sign}
concerns the prior question of extending a bundle
from the generic fibre.

\Needspace{8\baselineskip}
\begin{theorem}[The numerical locus]\label{ib:tau-closed}
Let \(f:X\to S\) be a proper flat morphism of finite
presentation of schemes.
\begin{enumerate}
\item \(U(L)\) is open and retrocompact for every \(L\).
Equivalently, \(P^\tau\to P\) is representable by
quasi-compact open immersions.
\item If the geometric fibres are integral, \(U(L)\)
is also closed. In this case \(P^\tau\) is an open
and closed subgroup of the Picard algebraic space \(P\),
of finite presentation over \(S\).
\end{enumerate}
\end{theorem}

The openness assertion is Kleiman's
\cite[XIII, Theorem 4.7(i)]{ib:sga6}, with passage
to limits. In (1) finite presentation of the
\emph{inclusion} makes sense without assuming that
\(P\) is a scheme. In (2) we also have finite
presentation of the \emph{structure morphism} of
\(P^\tau\), by Laurent and Schr\"oer
\cite[Theorem 2.1]{picard:LaurentSchroer}. Indeed
Lemma~\ref{ib:corr-functions} gives cohomological
flatness in degree zero. Their proof of stability
under generalization closes a curve of nonzero degree
from the generic fibre across a trait. We explain below
why the converse takes more work.

The projective case of (2) is
\cite[(ix), p.~306]{ib:fga236err} and
\cite[XIII, Theorem 4.7(ii)]{ib:sga6}. The convention
in \cite[XII, after Corollary 1.2]{ib:sga6xii} is that
integral over the base includes flatness and geometric
integrality of the fibres. For a normal morphism with
represented \(P\), see \cite[Corollary 2.3]{picard:FGA}.
Kleiman records the remaining question in
\cite[XIII, Remark 4.8, p.~650]{ib:sga6}.
The proof without either projectivity or normality is
that of \cite[Part E, Theorem E4.T]{ib:picard-study}
and \cite[\S4]{ib:variation-paper}. Compare
\cite[study 396, nos.~3, 15 and 16]{ib:integration-h}.
We include the argument that removes the vertical
correction, since its existence on a projective
alteration leaves open precisely the specialization
needed on \(X\).

There are two related comparisons. For a proper family
with integral geometric fibres over an irreducible
locally noetherian base, Liu
\cite[Lemma 2.1(b)--(c)]{ib:liu-ns}
proves universal spreading of numerical equivalence
in the flat locally projective case, and over a nonempty
open in the proper case. In the latter proof one shrinks
to make a projective cover flat with integral geometric
fibres. Over a trait this could discard the closed point.
In characteristic zero, Xie
\cite[Corollary 3.10(2)]{ib:xie}
treats a projective locally stable family of normal
varieties over a reduced base, using a multiple of the
class and the neutral Picard group. Part (1) of that
corollary concerns extension as a rational Cartier
divisor with possible base change. Here we retain the
given line on \(X\), including at the closed point.

\subsection{The two tests on the sheet}

For (1) and the projective case these are the two
references \( (\mathrm{viii}\,b') \) and
\( (\mathrm{viii}\,e) \) on the manuscript page.
They are the curve and Hilbert polynomial tests in
Proposition~\ref{ib:num-criteria}, in the lettering
of \cite[(viii), pp.~305--306]{ib:fga236err}.
Work first over a noetherian base.

\paragraph{Generalization.}
By \cite[Tag 054F]{picard:Stacks} it suffices to
consider a trait. Suppose \(L\) is numerically trivial
on the special fibre. Close any integral curve of the
generic fibre in \(X\), with its reduced structure.
This gives a proper flat scheme over the trait, since
it is integral and dominates the base. Its special
fibre has dimension one by the dimension formula.
The difference
\[
                     \chi(L|_C)-\chi(\OO_C)
\]
is constant on its fibres \(C\), by flatness and
properness. It is zero on the closed fibre, even with
its scheme structure, by condition (2) of
Proposition~\ref{ib:num-criteria} applied on the
ambient special fibre to the structure sheaf of this
closed subscheme. Hence the degree on the original
curve is zero. This proves generalization stability.

\paragraph{Spreading over an open.}
Restrict to an integral closed subscheme of the base
whose generic point belongs to \(U(L)\). We need a
dense open contained in \(U(L)\) there. Take a proper
surjective projective cover in the sense of Chow's
lemma, with source projective over the base.
After shrinking and taking a finite surjective change
of integral base, we may suppose that the reduced
components upstairs are flat with geometrically
integral fibres. Here are the details of the reduction
of \cite[XIII, 3.6 and 4.7]{ib:sga6}.
Over an algebraic closure of the function field take
the finitely many reduced irreducible components of
the cover. They and their closed immersions descend
to a single finite extension. Realize it by an integral
finite cover of an affine open, clearing denominators
in the monic equations of generators. Take the reduced
closures of the components. After shrinking they are
flat by generic flatness and have geometrically integral
fibres by constructibility
\cite[Tags 0579 and 055B]{picard:Stacks}. The complement
of their union in the projective cover has constructible
image missing the generic point, so can be discarded
by further shrinking. The images of all the removed
closed sets in the finite change of base are closed
and miss the original generic point.

On each of these projective families the Hilbert
polynomial test applies. For every \(j,t\in\ZZ\)
and a relatively very ample \(H\), the difference
\[
          \chi(L^j\otimes H^t)-\chi(H^t)
\]
on fibres, using the pulled-back line, is locally
constant. Hence it vanishes everywhere since it
vanishes generically. On an arbitrary base in the
projective flat geometrically integral case one needs
only a finite grid locally. With common fibre dimension
\(d\), take \(0\leq j,t\leq d\). The polynomial has
degree at most \(d\) in each variable, and interpolation
first in one variable and then in the other suffices
\cite[Moduli Stacks, entry 111]{ib:agpic}. The dimension
is locally constant by the Hilbert polynomial of
\(\OO\). This proves both openness and closedness in
the projective case.

Descent by the degree test under proper surjections
now gives the desired dense open downstairs. Indeed
an integral curve downstairs is dominated by the
closure of a closed point of its inverse image over
its generic point. Degrees multiply by the positive
degree of this map of curves. A curve contracted to a
point gives zero against any pullback. This is the
argument of \cite[XIII, 4.5]{ib:sga6} and
\cite[\S3]{ib:variation-paper}.

Thus on every irreducible closed subset \(U(L)\)
is empty or contains a relatively dense open. For
if the generic point is missing, generalization
stability excludes the other points. Noetherian
induction proves constructibility. Together with
generalization stability it gives openness. Over a
noetherian base this open is retrocompact, that is,
its intersection with each quasi-compact open is
quasi-compact.

\subsection{A correction on the projective model}

The obstruction to using the preceding argument for
specialization is visible already on the blowup of
\(\mathbf P^1_V\) at a rational point of the closed
fibre over a discrete valuation ring \(V\). In the
two charts of the blowup of \((x,\pi)\) the full
fibre consists of the strict transform and the
exceptional line \(E\), both with multiplicity one,
meeting transversely once. Since their sum is
principal, \(\OO(E)\) has degrees \(-1,1\) on \(E\)
and the strict transform respectively, and is trivial
generically \cite[\S4, after the trait proposition]{ib:variation-paper}.
The same degrees occurred in Section~\ref{ib:variation-conic}.
A projective modification can introduce just such
components. Only the sum of the degrees is immediately
controlled.

\Needspace{8\baselineskip}
\begin{lemma}[The vertical correction]\label{ib:vertical-correction}
Let \(Y\) be regular and integral, projective and flat
of relative dimension \(d\geq1\) over a henselian discrete
valuation ring. Suppose that \(M\) is an invertible sheaf
numerically trivial on the generic fibre. There is a
vertical rational divisor \(D\) such that \(M+D\)
is numerically trivial on every component of the
closed fibre. The correction is unique up to rational
multiples of the full fibre.
\end{lemma}

\begin{proof}
Use additive notation for rational line bundle classes.
Write the full fibre as
\[
                F=\sum_{i=1}^r m_iY_i,\qquad m_i>0 .
\]
It is connected. The Stein algebra of \(Y\) is a domain
finite over a henselian local ring, hence is local, and
the map to its spectrum has connected fibres.
This is the only use of henselianity here. In
\cite[\S4, Vertical correction]{ib:variation-paper}
the ring is complete, as it will be when we use
alterations below. We have taken the form in
\cite[study 396, no.~15]{ib:integration-h}.
Regularity makes each \(Y_i\) Cartier. Choose a relatively
ample \(H\) and set
\[
            A_{ij}= (Y_iY_j H^{d-1}),\qquad
            b_i= (M Y_i H^{d-1}).
\]
Here one restricts the other factors to \(Y_i\) and
computes degrees over the residue field. For \(i\ne j\)
the common intersection is cut by a nonzerodivisor on
either component if nonempty, and has the same scheme
structure in both calculations. Its degree with
\(H^{d-1}\) is positive if nonempty, zero otherwise.
Thus \(A\) is symmetric with connected graph of positive
off-diagonal entries. The principal fibre gives \(Am=0\).
Consequently
\begin{equation}\label{ib:weighted-square}
 v^{\mathsf t} A v=
 -\sum_{i<j} A_{ij}m_i m_j
         \left(\frac{v_i}{m_i}-\frac{v_j}{m_j}\right)^2 .
\end{equation}
Indeed the coefficient of \(v_i^2\) on the right is
\(-\sum_{j\ne i}A_{ij}m_j/m_i=A_{ii}\) and the mixed
coefficients are \(2A_{ij}\). Hence \(\ker A=\QQ m\).

The numbers are constant in the family when taken
against the full fibre. For integral line bundles
this follows by expanding the top-degree part of the
Euler characteristic polynomial in their exponents,
as in Theorem~\ref{ib:two-coefficients}. In the top
degree the structure sheaf of \(F\) counts the \(Y_i\)
with lengths \(m_i\), by d\'evissage modulo sheaves
of smaller dimension
\cite[XIII, 2.1--2.3]{ib:sga6}. In particular
\[
              m^{\mathsf t}b=(M_\eta H_\eta^{d-1})=0 .
\]
Solve \(Aa=-b\) over \(\QQ\), which is possible by
symmetry and the kernel calculation. Set
\[
           D=\sum_i a_iY_i,\qquad N=M+D .
\]
Then \((N_iH_i^{d-1})=0\) on each component, where
subscripts mean restriction. Conversely any correction
as in the assertion must solve this same system, which
proves uniqueness modulo \(F\). When \(d=1\) we are done.

For a surface, one mixed degree would give too little
information. For example, on
\(\mathbf P^1\times\mathbf P^1\), put \(H=\OO(1,1)\)
and \(B=\OO(r,-r)\). Then
\[
  \chi(B^j\otimes H^t)=(t+1)^2-r^2j^2,\qquad
  BH=0,\qquad B^2=-2r^2.
\]
The second intersection detects the two nonzero
degrees when \(r\ne0\).

For \(d\geq2\) we use the Hodge index inequality with
its equality case
\cite[Theorems 6.3(h) and B.27]{ib:kleiman},
as in \cite[Part E, E4.T.6]{ib:picard-study}. In the
present notation
\[
                 (N_i^2H_i^{d-2})\leq0
\]
and equality implies numerical triviality. We recall
two ways to see the precise form needed here. First
pass to an algebraic closure of the residue field.
The reduced geometric components of an integral scheme
are conjugate, with equal generic lengths, since the
purely inseparable step is a universal homeomorphism
and the separable step permutes the components
transitively. Thus the intersections of the descended
classes on the reduced components are equal. Their
weighted sum computes the original number. It suffices
to work on an integral projective variety over the
algebraic closure, clearing denominators.

For the inequality cut down to a surface by general
very ample sections and use the surface index theorem.
For equality, Kleiman cuts through any prescribed
integral curve. In dimension at least three, high
degree hypersurfaces through the curve give a system
very ample off it, by generation of the ideal in one
degree less. The general member has irreducible support
by Bertini irreducibility, since the image has dimension
at least two and the base locus has codimension at least
two. Restrict to the reduction. Both zero intersections
remain zero by the projection formula, accounting for
the positive multiplicity of the support. Induct down
to a surface containing the curve. This proves degree
zero on it without a smoothness hypothesis on the cuts.

Equivalently, apply Theorem~\ref{ib:two-coefficients}
to all powers of the cleared line on a geometric
component. If its second intersection is nonnegative,
the first intersections of all powers vanish and the
second ones are bounded below by zero. The powers
are bounded. Corollary~\ref{ib:bound-tau} and
Proposition~\ref{ib:num-criteria} give numerical
triviality. In particular a strictly positive second
intersection is impossible.

Finally clear denominators of \(N\) on \(Y\) itself
and use the constancy calculation a second time.
Dividing by the square of the multiplier gives
\[
       \sum_i m_i (N_i^2 H_i^{d-2})
                    =(M_\eta^2 H_\eta^{d-2})=0 .
\]
Every summand is nonpositive, so each vanishes. The
equality case finishes the proof.
\end{proof}

\Needspace{11\baselineskip}
\subsection{Descending numerical triviality}

\begin{proposition}[Specialization across a trait]
\label{ib:tau-trait}
Let \(V\) be a discrete valuation ring and \(X/V\)
proper and flat with geometrically integral fibres.
If \(L\) on \(X\) is invertible and \(L_\eta\) is
numerically trivial, so is \(L_s\) on the closed fibre.
\end{proposition}

\begin{proof}
Complete \(V\). The closed fibre is unchanged, and
numerical triviality persists under field extension
by Proposition~\ref{ib:num-criteria}, since a power
on the geometric fibre belongs to the identity
component and formation of that component commutes
with field extension. Conversely the degree test
descends under field extension, by invariance of Euler
characteristic and condition (2) of the proposition.
We now have an excellent trait \(S\). Flatness makes
the generic fibre schematically dense, hence \(X\)
integral. At the generic point \(\xi\) of the closed
fibre the maximal ideal is generated by the uniformizer
\(\pi\) of \(V\), since that fibre is reduced. Thus
\(\OO_{X,\xi}\) is a discrete valuation ring. These
are two uses of integrality downstairs. The dimension
formula gives the same dimension \(d\) on the two
fibres. We may suppose \(d\geq1\).

\paragraph{The equivariant alteration.}
Use Zheng \cite[Lemma 3.8 and the preceding definitions,
pp.~313--314]{ib:zheng-alter}, giving Gabber's refinement
of de Jong's equivariant alterations
\cite[5.3, 5.9--5.15]{ib:dejong97}. Take the input group
trivial and the dense open \(X_\eta\). The generic
fibre is geometrically irreducible. The additional
base condition of that lemma holds over an excellent
trait. Indeed an integral alteration of this trait
has dimension one and finite fibres, so is finite
by properness. Normalizing gives a regular base with
the group action and the reduced boundary is a disjoint
union of closed points. The resulting diagram has
the form
\[
 \begin{array}{ccc}
  Y&\xrightarrow{\ h\ }& Z\\
  \downarrow &&\downarrow\\
  S'&&X\\
  \downarrow&&\downarrow\\
  S&=&S .
 \end{array}
\]
Here \(S'=\Spec V'\) is a finite extension of traits,
\(Y\) is regular integral, projective and flat over
\(S'\), and for the composite \(p:Y\to X\)
there is a finite group \(G\) acting over \(X\)
with \(k(Y)^G/k(X)\) purely inseparable. The map
\(p\) is proper, dominant and generically finite.
The intermediate \(Z\), introduced below, is the
finite normalization in this extension of function
fields.

For clarity, the conclusion on projectivity concerns
the actual source of \(p\). In Zheng's lemma that
source embeds as a dense open in the last member of
a tower of projective flat nodal curves over \(S'\).
It is proper over \(S\), hence proper over \(S'\) by
the closed graph and separatedness of \(S'/S\).
Thus the open immersion into the separated last
member is proper and surjective. No assumption of
resolution by a birational regular model in the
residue characteristic enters this step.

Put \(M=p^*L\). Apply Lemma~\ref{ib:vertical-correction}
over \(V'\), which is complete. Retain the notation
\(F=\sum m_iY_i\) for the full fibre over \(S'\).
Average the correction
\[
                 D\ \longleftarrow\
                     \frac{1}{|G|}\sum_{g\in G} g^*D .
\]
This is an average of rational divisors. No division in
the residue field is required. Each translate still
works, since \(M\) comes from \(X\) and numerical
triviality is invariant even under the semilinear
action on the fibre. No equivariance
of the ample line used to form the matrix is needed.
In fact uniqueness modulo \(F\) gives the same conclusion
about invariance directly. The multiples of \(F\) in
\(g^*D-D\) define a homomorphism \(G\to(\QQ,+)\),
which vanishes since \(G\) is finite.

\paragraph{One orbit.}
Let \(Z\) be the normalization of \(X\) in \(k(Y)\).
It is finite over \(X\) by excellence. Normality of
\(Y\) gives the factorization through \(Z\). In fact
each element integral over a ring of functions on an
open of \(X\) belongs to the local rings of \(Y\)
above it. The birational map \(h:Y\to Z\) is projective
by its closed graph, since \(Y\) is projective over
\(S\) and \(Z/S\) separated. The action on \(k(Y)\)
preserves the integral closure, making \(h\) equivariant.

All vertical prime divisors of \(Z\) map onto \(X_s\).
Indeed they have dimension \(d\) by the dimension
formula, and a finite map preserves their dimension.
They correspond to the extensions to \(k(Y)\) of the
valuation at \(\xi\), by localizing the finite integral
closure over \(\OO_{X,\xi}\). There is just one
extension to the purely inseparable fixed field, as
the value of any element is fixed by that of a
suitable power. From there the extension is finite
Galois with group the faithful quotient of \(G\).
Its primes over this valuation form one orbit.
For instance, were there two orbits, choose an
element in the semilocal integral closure reducing
to zero on the first orbit and one on all others.
The product of its conjugates belongs to the
valuation ring of the fixed field, and would have
both residues zero and one above its maximal ideal.

A proper birational map to a normal scheme is an
isomorphism around its codimension-one points.
Here this can be seen by extending the rational
inverse over the local discrete valuation ring by
properness, then spreading the map to a neighbourhood
by finite presentation. The composites agree with the
identities by separatedness and density. Thus the
\(Y_i\) dominating \(X_s\) are the strict transforms
of these prime divisors, and form one orbit. All
other \(Y_i\) are exceptional for \(h\).

The averaged coefficients \(a_i\) are constant on the
orbit. So are the multiplicities \(m_i\). Indeed
\(\operatorname{div}_Y(\pi)=eF\) with \(e\) the
ramification index of \(V'/V\), and \(\pi\) is fixed
by \(G\). This avoids requiring a \(G\)-invariant
uniformizer of \(V'\). Subtract \(cF\) from \(D\),
where \(c\) is the common value of \(a_i/m_i\) on the
orbit. The divisor \(F\) is principal. Now \(D\) is
exceptional and \(N=M+D\) is still numerically trivial
on the closed fibre.

\paragraph{Vanishing of the exceptional divisor.}
On every curve in a fibre of \(h\) over the special
fibre, \(N\) has degree zero by the preceding calculation,
also after any residue field extension. So does \(M\)
since it comes from \(X\). On the generic side \(D\)
vanishes identically. Thus \(D\) and \(-D\) are both
nef over \(Z\), with pushforward zero. The negativity
lemma of Bhatt, Ma, Patakfalvi, Schwede, Tucker,
Waldron and Witaszek
\cite[Lemma 2.16, pp.~86--87]{ib:bmps}
applies to the projective birational morphism \(h\)
of normal excellent integral schemes. Compare
Koll\'ar \cite[Lemma 11.60(1), p.~436]{ib:kollar-book}.
Applied to the two signs it gives \(D=0\).

Here is the argument in the present case. If \(D\)
has a positive coefficient, work over an affine open
of \(Z\) containing the generic point of its image.
Choose an effective Cartier divisor \(B\) with \(-B\)
relatively ample whose support contains all exceptional
components occurring in \(D\) over that open. To do so,
take a relatively ample invertible sheaf and a nonzero
section of its inverse over the generic point of \(Z\),
where \(h\) is an isomorphism. Clear denominators in
the direct image over the affine base. This works since
formation of sections commutes with localization. Multiply the
resulting section by a nonzero base function vanishing
on the finitely many proper images in question. Its
divisor has the required properties. Choose the largest
ratio of a positive coefficient of \(D\) to the
corresponding coefficient of \(B\), say \(c'>0\).
Then \(c'B-D\) is effective and omits at least one of
these exceptional components, say \(T\).

Over the generic point of \(h(T)\) the fibre of \(T\)
has positive dimension since the image has codimension
at least two. This projective fibre contains a curve
not contained in the support of \(c'B-D\), after
extending the residue field if needed. Indeed take
a component meeting the complement and cut by
hyperplanes through a closed point of that complement.
The fibre is pure of positive dimension after extending
the field, since before extension it is integral.
On this curve \(c'B-D\) has negative degree, from the
ampleness of \(-B\) and numerical triviality of \(D\)
over \(Z\). An effective multiple restricts to a
divisor of nonnegative degree, a contradiction.
Applying the argument also to \(-D\) proves the claim.

Thus \(M\) itself is numerically trivial on the closed
fibre upstairs. The map \(Y_{s'}\to X_s\) is proper
and surjective, since \(p\) is and the closed fibre
over \(S\) has the same support upstairs as \(F\).
The curve argument above gives numerical triviality
of \(L_s\). In comparing degrees one uses the original
residue field on both sides, multiplying degree over
\(k(s')\) by \([k(s'):k(s)]\). This finishes the
trait argument.
\end{proof}

\subsection{From one line on a trait to the whole sheaf}

\begin{proof}[Conclusion of the proof of Theorem~\ref{ib:tau-closed}]
On a locally noetherian base, use
\cite[Tag 054F]{picard:Stacks} once more.
Proposition~\ref{ib:tau-trait} makes the open set in
(2) stable under specialization. Locally it is
constructible and therefore closed.

For an arbitrary base we work on an affine open
\(\Spec A\) and write \(A\) as the filtered union
of its finitely generated \(\ZZ\)-subalgebras.
Descend \(X\) and the invertible sheaf to a finite
stage, using \cite[Tags 01ZM and 0B8W]{picard:Stacks},
the latter on the inverse system of the models of \(X\).
Take the stage sufficiently late to ensure properness
and flatness \cite[Tags 081F and 04AI]{picard:Stacks}.
For (1) this suffices. The resulting open pulls back
to \(U(L)\) by the field extension test. The inclusion
of that open on the noetherian model is quasi-compact
and remains so after base change.

For (2) let \(C_i\) be the locus in the model base
where the geometric fibre is reduced with exactly one
irreducible component. This is constructible by
\cite[Tags 0579 and 055B]{picard:Stacks}. The image
of the limit lies in \(C_i\), and hence so does the
entire image of a sufficiently late stage
\cite[Tag 05F4]{picard:Stacks}. Indeed the complement
is the image of an affine scheme of finite presentation,
whose pullback to the limit is empty. The equality
\(1=0\) in its base-changed ring holds at a finite
stage. Thus we can apply the noetherian conclusion on
a model with \emph{all} geometric fibres integral.
The resulting open and closed locus pulls back to
\(U(L)\).

Finally take a scheme \(T\to P\). On an fppf cover
of \(T\) the class is given by a line on the pulled-back
family. The open loci just constructed agree on overlaps,
since membership on each geometric fibre depends only
on the class. They descend to an open in \(T\), closed
as well in (2). The inclusion is quasi-compact by
descent, or by covering an affine test by the images
of finitely many affine opens of the fppf cover.
An open immersion is locally of finite presentation
and separated, so the inclusion is of finite
presentation. In (2) representability and finite
presentation over \(S\) follow as explained after
the statement.
\end{proof}

This proves closedness of the numerical part in the
ambient Picard space. Its structure morphism need not
be proper, by Theorem~\ref{ib:missing-sign}, or flat,
by Theorem~\ref{ib:vertical-two}. The conic shows why
geometrically reduced connected fibres alone suffice
for separatedness but do not suffice for closedness.
In the notation of \eqref{ib:weighted-square}, the
problem for several components downstairs is that
there can be several orbits of dominating components
upstairs. One principal full fibre can remove only
one common ratio.

\Needspace{8\baselineskip}
\begin{question}[Several components downstairs]\label{ib:tau-many}
For proper flat finitely presented families with
geometrically reduced connected fibres, which conditions
on the components and their specializations ensure
closedness of \(P^\tau\) in \(P\)? Can one characterize
it using the vertical intersection lattices on regular
alterations after all changes of base to traits?
\end{question}

This is the question of \cite[\S10]{ib:variation-paper}.
The calculation on a regular model gives a correction
for each given line. To use it as a criterion on the
family, one also has to control which classes on the
model come from downstairs.

\section{Extending an algebraically trivial line}
\label{ib:variation-extension}

The last sentence of \cite[scan 314, folio 313]{ib:montpellier57}
continues on scan~315. Grothendieck first asks for
closedness, in quotation marks, of \(P^0\) in \(P\),
then for properness over the base. In the formulation
over a trait he inserts a second condition. The given
bundle must extend and the extension must still be
algebraically trivial on the closed fibre. The reference
to Raynaud in the sentence on projectivity is crossed
out. The assertion of representability remains, followed
by a question about dropping projectivity. See
\cite[P11, E10, I05 and S39--40]{ib:57-pinch} and
\cite[items 242 and 267--269, questions 228--229]{ib:second-picard}.

Here are three objects which occur in these questions.
\begin{enumerate}
\item In the underlying space of \(P\) take the union
of the identity components of its fibres. This is the
subset in \cite[pp.~223--225, Theorem 1.1(i)]{picard:FGA}.
\item When that subset is closed, give it the reduced
induced structure. Every morphism from a reduced scheme
into \(P\) with image in the subset factors through
this closed subspace.
\item On \emph{all} test schemes take the subsheaf of
\(P\) defined by membership in the identity component at
every geometric point. In particular a class on a local
Artin test belongs to this subsheaf as soon as its
closed point belongs.
\end{enumerate}
We write \(P^0\) for the subset or the sheaf, specifying
which is meant. The last condition preserves every
infinitesimal direction in the ambient space at
the selected points.

\Needspace{11\baselineskip}
\subsection{The relative normality hypothesis}

\begin{theorem}[The neutral locus for geometrically normal fibres]
\label{ib:neutral-space}
Let \(f:X\to S\) be proper and flat with geometrically
normal fibres, over a locally noetherian scheme.
\begin{enumerate}
\item The fppf Picard sheaf \(P\) is a separated
algebraic space locally of finite presentation. It is
a scheme if \(\dim S\leq1\).
\item The subset \(P^0\) is closed in \(P\) and its
reduced induced subspace is proper over \(S\).
\item Over a trait, every point of \(P\) over the
fraction field in the identity component extends
uniquely to a section, and its closed value belongs
to the identity component.
\end{enumerate}
\end{theorem}

\begin{proof}
For (1) apply Theorem~\ref{ib:separation-reduced}.
Geometrically the connected components of a normal
fibre are integral and disjoint. In dimension one
with normal base the scheme assertion is Raynaud's
\cite[Theorem 3.3.1, pp.~40--42]{ib:raynaud}. The
proof sketched there treats the smooth case.
We need the theorem also for groups that need not
be flat. Anantharaman \cite[Chapter IV, Theorem 4.B,
p.~53]{ib:anantharaman} proves it over a locally
noetherian base of dimension at most one, including
a nonnormal base. On a Dedekind base the reduction
to flat groups uses the schematic closure of the
generic fibre and gluing along the special fibres.
For the flat group, representability after a faithfully
flat cover is combined with the descent theorem 4.A.
The general base is treated by integral descent from
its normalization. The separatedness in this theorem
is supplied here by the assertion on geometrically
integral components in Theorem~\ref{ib:separation-reduced}.

Over a trait we can now apply
Proposition~\ref{ib:normal-neutral} to the resulting
scheme. The field assertion used there was proved
in Corollary~\ref{ib:proper-pic}, using the punctured
line as in \cite[p.~303]{ib:fga236err}. On the
trait it gives properness of the reduced closed locus
by Lemma~\ref{ib:proper-section}. A fraction field
point in the indicated component factors through
this proper locus. Apply the valuative criterion to
it, and separatedness of \(P\) for uniqueness in
the entire group. This proves (3). This is the
argument of \cite[Part E, E1]{ib:picard-study} with
\cite[Corollary 2.3]{picard:FGA} interpreted as
on p.~224 of that expos\'e.

For (2), the argument on \'etale charts in the proof
of Theorem~\ref{ib:separation-reduced} gives local
constructibility of the subset and quasi-compactness
over the base. To check closedness pull it back to
a scheme chart. A specialization out of this locally
constructible subset would be witnessed over a
discrete valuation ring \cite[Tag 054F]{picard:Stacks}.
Formation of the fppf Picard sheaf and formation of
the identity components of the fibres commute with
the base changes in this test. By (3) the given trait
in the chart and the extension through the neutral
locus agree as maps to the Picard space. This excludes
such a specialization.

Give the closed subset its reduced structure. We
have a separated algebraic space of finite type
over \(S\). In its valuative test a generic point
extends in \(P\) by (3), and that extension factors
through the reduced closed subspace since the test
trait is reduced and the image is in the subset.
The noetherian valuative criterion for spaces
\cite[Tag 0ARI, Lemma 69.19.2]{picard:Stacks}
proves properness.
\end{proof}

\Needspace{11\baselineskip}
\subsection{Returning to actual lines}

\begin{corollary}[Extension over a trait]\label{ib:neutral-line}
Let \(S=\Spec V\) for a discrete valuation ring with
fraction field \(K\), generic point \(\eta\) and closed
point \(s\). Let \(X/S\) be proper and flat with
geometrically normal and geometrically connected fibres.
Every algebraically trivial line bundle \(L_\eta\)
on \(X_\eta\) extends to a line bundle on \(X\).
The extension is unique up to isomorphism and is
algebraically trivial on \(X_s\).
\end{corollary}

\begin{proof}
First suppose, as on scan~315, that \(g:S\to X\)
is a section. Universal base functions follow from
Lemma~\ref{ib:corr-functions}. Thus a relative class
has a unique representative up to unique isomorphism
when rigidified along \(g\). Indeed twist a local
representative by the pullback of the inverse of
its restriction along \(g\). Isomorphisms of two such
representatives respecting the trivializations exist
fppf locally and are unique there since each unit
comes from the base. They descend and give effective
descent of the line. Apply this to the section
of Theorem~\ref{ib:neutral-space}(3). A line over
\(K\) is trivial, so the resulting generic restriction
is isomorphic to \(L_\eta\). The special class has
the required equivalence by the same theorem.
The same reasoning gives uniqueness of the underlying
line since \(\Pic V=0\).

Here the section can also be dispensed with. We give
the descent detail, since lifting a section of the
Picard sheaf to an actual line can otherwise have a
Brauer obstruction. In this argument and after \'etale
base change the total space over any trait in question
is normal. Indeed the fibres satisfy Serre's conditions
\(R_1\) and \(S_2\). At points of the closed fibre
the uniformizer is regular, so lifts of regular
sequences on that fibre give the required depth after
prefixing the uniformizer. At its generic point the
uniformizer generates the maximal ideal.

The smooth locus meets the special fibre, since that
fibre is geometrically reduced. Take an \'etale
neighbourhood \(T\to S\) with a section of \(X_T\)
\cite[Tag 055U]{picard:Stacks}. Take \(T\) affine
and connected and discard all but one point over \(s\).
This is possible since the special fibre of the
neighbourhood is finite \'etale. Shrinking by a
principal open if necessary, \(T\) is itself a trait,
as it is regular of dimension one with a single
closed point and with finite generic fibre. It is
faithfully flat over \(S\). Write \(k'/k\) for
its finite separable residue extension.

Apply the pointed assertion over \(T\), choosing an
identification with the given line on the generic
fibre. The generic descent isomorphism between the
two pullbacks of this extension to \(X_{T\times_S T}\)
is a rational isomorphism on this scheme. Its divisor is vertical. Each closed point
of the base above \(s\) contributes a single prime
divisor, since the special fibre is geometrically
integral. There are no contributions over the generic
point. After splitting the special points over a
separable closure of \(k\), index these orders by
pairs of embeddings \(i,j:k'\hookrightarrow k^{\rm sep}\),
and denote them by \(a_{ij}\). \'Etale pullback
preserves the orders, as the original uniformizer
still has order one.

The cocycle identity on the triple product gives
\[
                 a_{ij}+a_{j\ell}=a_{i\ell}.
\]
The array is invariant under simultaneous Galois
permutation of the two indices. Therefore the sums
\(\sum_\ell a_{i\ell}\) are independent of \(i\),
by transitivity. Summing the identity over \(\ell\)
gives \([k':k]a_{ij}=0\) in \(\ZZ\).
All orders are zero. By normality the rational
isomorphism and its inverse extend, and the cocycle
continues to hold by flatness and generic density.
Effective descent gives a line on \(X\) extending
the prescribed one. Its special class can be tested
after field extension. Finally two extensions differ
by a vertical Cartier divisor. The only possible
Weil divisor is a multiple of \(X_s\), which is
principal, and normality gives the same conclusion
for the Cartier divisor.
\end{proof}

\Needspace{11\baselineskip}
\subsection{Two limits of the extension statement}

\begin{example}[Normal total space and a non-Cartier section]
\label{ib:trait-node}
The phrase \emph{normal and proper over the trait}
on scan~315 follows a condition on the morphism on
scan~314. Here is what would happen if one imposed
normality only on the total space. We use the cubic
of \cite[Part E, E1]{ib:picard-study}. In the nodal
example of Section~\ref{ib:variation-parts} replace the
parameter by its square. Over \(V=\CC[[t]]\) take
\[
  Y^2 Z=X^3+X^2 Z+t^2 Z^3,\qquad
  O=[0:1:0],\qquad Q=[0:t:1].
\]
Write \(C\) for the resulting projective curve over
\(V\). The equation is primitive modulo \(t\), hence
the family is flat. The exact sequence of the plane
cubic gives universal base functions by vanishing of
\(H^0\) and \(H^1\) for \(\OO_{\mathbf P^2}(-3)\).
At infinity the derivative in \(Z\) is nonzero.
The discriminant of \(x^3+x^2+t^2\) is
\(-t^2(4+27t^2)\), so the generic curve is smooth.
The closed fibre is integral, since \(x+1\) is
not a square in \(\CC(x)\). Its unique singularity
is the ordinary node at the origin. The total space
is regular away from this closed point by smoothness
over the regular base. At the point itself the local
equation has order two in the regular parameters
\(x,y,t\). Thus the surface has an isolated singularity.
It is normal by the hypersurface depth condition and
regularity in codimension one.

Although \(L_\eta=\OO(Q_\eta-O_\eta)\) is algebraically
trivial by degree, it has no extension as a line bundle.
Indeed the closure \(Q\) has ideal
\[
                            (x,y-t)
\]
at the node. Its two generators are independent
modulo the maximal ideal times this ideal, since
they are already independent in the cotangent space.
Hence \(Q\) is not Cartier. The section \(O\) is
Cartier, being in the smooth locus. An extension,
with the rational section given by the generic
divisor, would have Weil divisor \(Q-O+aC_s\)
for an integer \(a\). As \(C_s=\operatorname{div}(t)\),
this would make \(Q\) Cartier.

Here \(P\) \emph{is} a scheme by
\cite[Theorem 3.1]{ib:fga232}. Its special identity
component is a torus by the normalization computation
of Theorem~\ref{ib:curve-jacobian}. In this example we
lose the proper fibre in the argument with the
neutral locus. In Theorem~\ref{ib:missing-sign}
all fibres are geometrically normal, but the
missing class is outside the identity component.
\end{example}

\Needspace{8\baselineskip}
\begin{example}[A proper neutral subset and a nonrepresentable sheaf]
\label{ib:neutral-nonscheme}
Use the smooth projective family of
Example~\ref{ib:picvar-enriques}. Over \(V=k[[t]]\)
we have
\[
                P^\tau=\Spec V[z]/(z(z-t)).
\]
The neutral subset is the zero section. Its
reduction is proper. Yet the sheaf \(P^0\) defined
by testing geometric points is not an algebraic
space. This is the obstruction of Laurent and
Schr\"oer \cite[Proposition 2.2]{picard:LaurentSchroer}.
We give the argument using an \'etale chart to
make the role of infinitesimal tests explicit.

Let \(V_n=V/(t^{n+1})\) for \(n\geq0\). The section
\(z=t\) belongs to this sheaf on every \(\Spec V_n\),
since its only geometric value is the origin of
\(\alpha_2\). On \(\Spec V\) the same section has
nonidentity generic value. Suppose an algebraic
space \(H\) represents the subsheaf. Choose an
affine \'etale chart \(U\to H\) through the special
point, with a lift of that point over \(k\), possible
since \(k\) is algebraically closed. By formal
\'etaleness all the compatible \(V_n\)-points in
question lift compatibly to \(U\). Their ring maps
give a point of \(U(V)\) by completeness. The image
in \(P^\tau(V)\) has \(z=t\) modulo every
\(t^{n+1}\), hence \(z=t\). This contradicts
membership in the generic identity component.
This argument imposes no finiteness hypothesis on
the supposed representing space.
\end{example}

The two sections of the finite scheme in this last
example have contact at the closed point. Over
\(V_1\) they are already distinct and both allowed.
Thus replacing the neutral subfunctor by the
reduced closed locus would lose an actual
infinitesimal family of classes. The closedness
result for \(P^\tau\) in Theorem~\ref{ib:tau-closed}
concerns an open and closed immersion on every test
and has no such ambiguity.

\section{When the full Picard space is a scheme}
\label{ib:variation-scheme}

At the end of \cite[scan 315, folio 314]{ib:montpellier57}
the question has changed again. Let \(X\to S\) be
proper, flat and finitely presented. Suppose first that
the geometric fibres are normal, then ask what happens
under the sole fibre condition of integrality. Is
\(P=\Pic_{X/S}\) a scheme? See
\cite[question 229]{ib:second-picard} and
\cite[Part E, E1 and E4.Curve]{ib:picard-study}.
The point is that \(X\) is itself a scheme. An example
which begins with a nonschematic family in the category
of algebraic spaces would leave the question untouched.

We have seen three reasons to insist on the precise
object and the hypotheses.
\begin{itemize}
\item Example~\ref{ib:neutral-nonscheme} has a Picard
scheme. The failure of representability concerns
the neutral subfunctor.
\item In Example~\ref{ib:nonsplit-conic} the Picard
space itself fails to be a scheme. Its geometric special
fibre on the curve side consists of two lines meeting
at a point. It is neither integral nor normal.
\item For the elliptic double fibre in
Example~\ref{ib:elliptic-double}, the obstruction
persists on the neutral part. The double structure
again puts it outside both fibre hypotheses.
\end{itemize}
Over a locally noetherian base of dimension at most one
both questions have affirmative answers. In the normal
case this was Theorem~\ref{ib:neutral-space}. In the
integral case Theorem~\ref{ib:separation-reduced}
again gives precisely the separated algebraic space
in groups required by \cite[Theorem 4.B]{ib:anantharaman}.
There is no need to assume normality of the base.

Here are two other positive cases. With geometrically
integral fibres, a relatively ample invertible sheaf
Zariski locally on \(S\) gives the Picard scheme by
\cite[Theorem 3.1]{ib:fga232} and approximation. In
particular Proposition~\ref{ib:pinch-finite} applies
when a locally projective family is pinched along
a conductor finite over the base, with the hypotheses
of that proposition. Also, if all geometric fibres
have \(H^1(\OO)=0\), the separated Picard algebraic
space is a scheme. Indeed its geometric fibres have
zero tangent spaces, by the calculation with
\(1+\epsilon\OO\) and translation. It is locally
quasi-finite and separated, so apply
\cite[Tag 0418]{picard:Stacks}. This argument also
works under the normal fibre hypothesis.

\subsection{Base change and approximation}

A scheme representing the \emph{whole} fppf sheaf
on a model gives one over the original base by
pullback. Work over an affine open of the base. As in the proof of Theorem~\ref{ib:tau-closed},
properness, flatness and geometric integrality of all
fibres can be arranged on a model over a finitely
generated \(\ZZ\)-algebra. An embedding into projective
space descends as a closed immersion by
\cite[8.10.5(iv)]{ib:egaiv3}. Formation of the
associated sheaf commutes with restricting the
base since all fppf covers of any subsequent test
are still the same covers.

For geometrically normal fibres over a general base
we can use the decomposition by the finite \'etale
Stein factor locally for the \'etale topology.
In detail, for proper flat finitely presented
families with geometrically reduced fibres this factor
is finite \'etale with formation commuting with base
change \cite[Tags 0E0D and 0G7Y]{picard:Stacks}. One can also
apply the model argument with geometric reducedness
in place of integrality. Splitting the finite \'etale
factor gives the geometrically connected families.
For a normal fibre the resulting pieces are geometrically
integral, so the Picard sheaf is \'etale locally a
product of separated Picard spaces
\cite[Tags 0D2C and 0DNJ]{picard:Stacks}. This gives
separatedness and representability by an algebraic
space locally of finite presentation by descent
\cite[Tag 0ADV(1)]{picard:Stacks}.
One may take the splitting cover finite \'etale
locally on the base, by ordering the sheets. These
arguments justify the use of algebraic spaces in
the preceding criteria on arbitrary bases.

For smooth proper families one can moreover arrange
smoothness of the model by \cite[17.7.8(ii)]{ib:egaiv4}.
The number of geometric connected components is
locally constant by \cite[15.5.9(ii)]{ib:egaiv3}.
The relative dimension is locally constant on
the smooth source. In the case of curves, discard
the proper image of the locus of other dimensions
and the open and closed base locus with a different
number of components. The original base maps into
the remaining open. Constancy of Euler characteristic
on a connected base gives constancy of genus there.
In all these reductions the existence of the model
uses only finite presentation. None is a descent
of schematicity along an arbitrary faithfully flat
morphism.

\Needspace{11\baselineskip}
\subsection{Smooth curves, including genus one}

\begin{theorem}[The full Picard scheme of a smooth curve]
\label{ib:schematic-curve}
Let \(C\to S\) be smooth, proper and finitely presented
with geometrically connected one-dimensional fibres.
Then \(\Pic_{C/S}\) is a smooth separated scheme over
\(S\). Its open and closed degree components are
torsors under the Jacobian. When the genus is one,
write \(E=\Pic^0_{C/S}\). Then
\[
  \Pic^1_{C/S}=C,\qquad
  \Pic^n_{C/S}=C/E[n]\quad(n\ne 0)
\]
canonically by the maps \(x\mapsto[\OO_C(nx)]\).
\end{theorem}

This is the answer of K\k{e}stutis \v{C}esnavi\v{c}ius
\cite{ib:ces-curve} to Bjorn Poonen
\cite{ib:poonen-curve}. The reduction to finite
orbits is in the comment signed user27920 there.
For the application to scan~315 see
\cite[Part E, E4.Curve]{ib:picard-study}.
A geometrically normal curve over a field is smooth,
since its extension to an algebraic closure is regular.
The theorem thus includes the geometrically connected
curve case of the normal fibre question.

\begin{proof}
By the reduction above take \(S\) noetherian, affine,
with constant genus \(g\). If \(g=0\) the inverse
of the relative canonical line is relatively ample.
For \(g\geq2\) the line itself is relatively ample.
These assertions follow by the fibre criterion for
ampleness and the degree \(2g-2\). Apply Bosch,
L\"utkebohmert and Raynaud
\cite[\S9.3, Theorem 1 and Remark 2, p.~252]{picard:BLR}.
In every genus the same conclusions hold \'etale
locally. Indeed \'etale locally we have a section,
whose image gives an effective relative Cartier
divisor of degree one, hence a relatively ample line.
In particular degree decomposes the Picard algebraic
space into open and closed pieces. The degree-zero group acts
simply transitively on each piece, since differences have degree zero and a
pointed family has lines of every degree. Smoothness
and separatedness hold by descent.

Suppose \(g=1\). The neutral group \(E\) is an elliptic
scheme by \cite[\S9.4, Proposition 4, pp.~260--261]{picard:BLR}.
Here the descent can also be seen from the zero section
alone. On the pointed covers the line of three times
the zero section embeds the elliptic scheme by its
complete linear system. The line and its direct image
of rank three have canonical descent data, since
the section is intrinsic. Cohomology and base change
apply by degree. Descend the direct image and then
the ideal of the closed immersion into the corresponding
projective bundle. This gives a scheme for \(E\)
without any chosen section of \(C\) downstairs.

The diagonal defines \(C\to\Pic^1_{C/S}\).
To see its inverse on all tests, represent a degree-one
class locally by a line \(L\) on the pulled-back curve
\(p:C_T\to T\). Its \(H^1\) vanishes on all fibres
and \(p_*L\) is invertible with arbitrary base change
by Riemann--Roch and the cohomology and base change
theorem. The evaluation \(p^*p_*L\to L\) cuts out
a relative effective Cartier divisor, finite locally
free of degree one. Indeed its section is regular on
each fibre, so the cokernel is flat over \(T\), and
the divisor is proper and quasi-finite. Such a divisor
is a section, since the unit generates its rank-one
algebra. Twisting \(L\) from \(T\) does not change it.
It descends to give the inverse, since starting with
a section gives back its graph and starting with
\(L\) gives back its relative class.

For \(n\ne0\) the map to degree \(n\) becomes
\([n]:E\to E\) after choosing a local origin on \(C\)
and its corresponding degree-\(n\) origin. Hence it
is a torsor under the finite locally free group
\(E[n]\), of rank \(n^2\), including in characteristics
dividing \(n\). It remains to realize the quotient
as a scheme.

Fix \(s\in S\) and choose an affine open \(Y\subset C\)
meeting \(C_s\). Since \(C/S\) is smooth, the image of
\(Y\) is open. Shrink \(S\) to a principal affine
neighbourhood of \(s\) in that image, retaining an
affine \(Y\) meeting every fibre. The translates of
\(Y\) by \(E\) cover \(C\), as one sees on geometric
fibres using the torsor action. The theorem on affine
neighbourhoods \cite[\S6.6, Theorem 2(c),
pp.~164--166]{picard:BLR} now puts any finite set
of points of \(C\) in an affine open. Its hypotheses
are that the noetherian base is affine, the acting
group is smooth with connected fibres, the space
acted on is smooth, and a quasi-affine open has
translates covering it. The argument over normal
bases obtains an ample divisor from the boundary
of an affine open. For general bases one uses
approximation, normalization and Raynaud's descent
of the affine neighbourhood property
\cite[Corollary 3.8, p.~5-15]{ib:raynaud-descent}.

In particular each orbit of \(E[n]\) has an affine
neighbourhood. Apply the finite locally free quotient
theorem \cite[Tag 07S6]{picard:Stacks} to the
relation \(E[n]\times_S C\rightrightarrows C\).
Freeness makes this an equivalence relation, and
the second projection and the action are both finite
locally free. In the proof one takes invariant affine
neighbourhoods and glues their affine quotients.
This gives a scheme for every nonzero degree and
finishes the proof.
\end{proof}

The finite orbit argument explains the smoothness
hypothesis in genus one. For example take
\(y^2z=x^3+tz^3\) over \(\CC[[t]]\).
The closed fibre is a cuspidal cubic. Its degree-zero
group is \(\mathbf G_a\), by the conductor calculation
of Theorem~\ref{ib:curve-jacobian}, while the generic
one is elliptic. For \(n>1\) the degrees of the
kernels of \([n]\) on these two fibres are \(1\)
and \(n^2\), respectively. This kernel cannot be finite
locally free. The family itself is projective, so it
still has a Picard scheme. The computation delimits
the method of \cite{ib:ces-curve}. It gives no
counterexample to the question about integral fibres.

\section{Changing the group of an abelian torsor}
\label{ib:change-group}

In genus one the map from the curve to the degree \(n\)
piece is equivariant for multiplication by \(n\).
In higher dimension the analogous map will involve
a homomorphism to the dual abelian scheme. Its
kernel may have positive dimension. There is a way
to use a finite equivalence relation even then.
One changes the base on which the torsor is being
considered.

Here and below abelian schemes are smooth proper
group schemes of finite presentation with geometrically
connected fibres. We shall use no global embedding
in projective space in the hypotheses. A torsor is
taken for the fppf topology. For a homomorphism
\(h\colon A\to B\), write \(h_*T\) for the change
of group of an \(A\)-torsor \(T\). Thus
\[
  h_*T=(T\times_S B)/A,\qquad
  a\cdot(t,b)=(t+a,b-h(a)).
\]
The action of \(B\) is by addition in the second
factor. Locally where \(T\) has a section this is
the trivial \(B\)-torsor. In particular it is an
algebraic space, smooth and proper over \(S\)
by descent \cite[Tag 04SK]{picard:Stacks}.

\begin{theorem}[Change of structure group]
\label{ib:schematic-change}
Let \(A\) and \(B\) be abelian schemes over any scheme
\(S\). If the \(A\)-torsor \(T\) is a scheme, the
\(B\)-torsor \(h_*T\) is a scheme for every
homomorphism \(h\colon A\to B\).
\end{theorem}

We follow the proof of change of group by GPT-6 Astra
\cite[\S\S1 and 3]{ib:polar-polish} and \cite[\S3]{ib:torsors5}
and its account in \cite[Groupoids in Algebraic Spaces,
supplement, no.~2]{ib:agpic}. The target group is given.
If one wants the scheme-theoretic image of \(h\) itself
to be an abelian subscheme, the condition over a locally
noetherian base is precisely flatness of the kernel,
by Achter, Casalaina-Martin and Wise
\cite[Theorem A]{ib:acw}. See also the criterion preceding
Proposition~\ref{ib:kernel-add}. Here we work directly with
the given group \(B\).

\paragraph{The two covers in descent.}
In Raynaud's Theorem 4.2
\cite[pp.~5-16--5-18]{ib:raynaud-descent} one has
an fpqc sheaf \(F\) on schemes over \(S\), an fpqc
cover \(V\to S\) on which \(F_V\) is a locally
noetherian scheme, and a finite surjection \(D\to S\)
on which \(Y=F_D\) is a scheme. For the projections
\[
   v_1,v_2\colon F_{D\times_S D}\rightrightarrows Y
\]
the criterion is that for every \(y\in Y\) the
finite set \(v_2(v_1^{-1}(y))\) be contained in an
affine open of \(Y\). It is necessary and sufficient
for \(F\) to be a scheme. In particular it suffices
that every finite set of points of \(Y\) have a
common affine neighbourhood. This holds for a
projective scheme over an affine base. In the
application \(V=T\). The task is to find \(D\).

\begin{lemma}[A multisection over a semilocal base]
\label{ib:semilocal-multi}
Suppose \(R\) is noetherian and semilocal, and
\(Y\to\Spec R\) is smooth, surjective and projective
of pure relative dimension \(d\). There is a closed
subscheme \(Z\subset Y\) finite locally free and
surjective over \(\Spec R\).
\end{lemma}

\begin{proof}
For \(d=0\) take \(Y\) itself. Otherwise embed \(Y\)
in projective space. On each closed fibre cut successively
by \(d\) homogeneous polynomials of positive degree.
At each step choose the polynomial so that it vanishes
identically on no irreducible component. This works over
a finite field too. For each component choose a form
vanishing on all the others, but nonzero at its generic
point. One can multiply forms separating it from each
of the other components, and in the single component
case use a coordinate nonzero there. Raise the resulting
forms to a common degree and add. On each component
just one summand survives. Each cut on a positive
dimensional projective component is nonempty and has
pure codimension one, by ampleness and the principal
ideal theorem. The final intersection on each closed
fibre is therefore finite and nonempty.

Use powers once more to equalize the degrees over
the finitely many closed fibres. Lift the coefficients
simultaneously by the Chinese remainder theorem and
let \(Z\) be the common zero scheme in \(Y\). By
Chevalley's theorem \cite[13.1.3]{ib:egaiv3} the
locus of positive local fibre dimension is closed
in \(Z\). Its image is closed by properness and misses
all closed points. Thus \(Z\) is quasi-finite and
proper, hence finite.

At a point above a maximal ideal the fibre equations
are a system of parameters in a regular local ring of
dimension \(d\), hence a regular sequence. Apply the
fibre criterion \cite[11.3.8, (c) and (a)]{ib:egaiv3}
to \(\mathcal O_Y\) after trivializing the twists.
Flatness of \(Y\) gives flatness of the final quotient
at every such point. The nonflat locus again has closed
image missing all closed points. Hence \(Z\) is finite
locally free, and its locally constant rank is positive
because all closed fibres are nonempty.
\end{proof}

One can also work over the whole affine base at
once. For this comparison see \cite[More on Morphisms,
supplement, no.~11]{ib:agpic}. Gabber, Liu and Lorenzini
\cite[Corollary 5.5(a) and Theorem 6.3(2)--(3)]{ib:gll}
allow a flat finitely presented projective morphism
over any affine scheme with Cohen--Macaulay fibres
of the same dimension \(d\geq0\). The finite locally
free surjective subscheme can be made to contain a
prescribed closed subscheme of finite presentation
finite over the base. It can be taken to be a local
complete intersection over the base when the original
morphism is one. In their proof the union of the
isolated points of the fibres is an open and closed
part, already finite and flat. One retains it and
cuts the rest by a relative effective Cartier divisor
containing the prescribed part and missing the generic
points of all fibre components. Their hypersurface
theorem makes this possible simultaneously on all
fibres. Each step on this remaining part drops the
maximum dimension by one, retains flatness and
Cohen--Macaulay fibres, and preserves the local complete
intersection condition when present. This yields
the assertion by induction. We gave the semilocal
argument because here one only needs simultaneous
avoidance over finitely many residue fields.

\begin{proof}[Proof of Theorem~\ref{ib:schematic-change}]
Work on an affine base. The schemes \(A,B,T\) are
of finite presentation. Descend them as schemes,
together with the group structures, \(h\), the action,
and the inverse to
\[
   A\times_S T\longrightarrow T\times_S T,\qquad
   (a,t)\longmapsto (t,t+a),
\]
to a finitely generated \(\ZZ\)-algebra. The finitely
many identities hold at a common stage, as do
properness, smoothness and surjectivity
\cite[8.8.2 and 8.10.5]{ib:egaiv3}
\cite[17.7.8(ii)]{ib:egaiv4}.
The number of geometric connected components of a
smooth proper fibre is locally constant
\cite[15.5.9(ii)]{ib:egaiv3}. Restrict to the open
and closed locus where the groups have connected
geometric fibres. The original base maps there.
Since change of group commutes with base change, we
can work over this noetherian model.

Fix \(s\in S\). Take affine opens of \(T\) and \(B\)
meeting the fibres over \(s\), using here the hypothesis
that \(T\) is a scheme. Their images are open by
smoothness. Restrict \(S\) to a principal neighbourhood
of \(s\) in the intersection of these images. The
restricted opens are still affine. Let \(W\to S\)
be the normalization of \(S_{\mathrm{red}}\), a
finite surjection since the rings in question are
Nagata \cite[Tags 0335 and 035S]{picard:Stacks}.
Each of the two opens stays affine over \(W\) and
meets every geometric fibre. Its translates cover the
entire space by transitivity. Thus over the normal
affine base \(W\) the theorem of Bosch, L\"utkebohmert
and Raynaud \cite[\S6.6, Theorem 2(d)]{picard:BLR}
applies to the action of \(A_W\) on \(T_W\) and to
that of \(B_W\) on itself. Both spaces are smooth,
the acting groups are smooth with connected fibres,
and in each case one affine open suffices. The theorem
gives quasi-projectivity, hence projectivity by properness.
This use of the same open over all branches follows
the separate argument in \cite{ib:torsors5}.

Shrink further so that the relative dimension of
\(A\) is constant. Apply
Lemma~\ref{ib:semilocal-multi} to \(T\) over
\(W\times_S\Spec\mathcal O_{S,s}\). This base is
semilocal since \(W\to S\) is finite. We may shrink
the principal neighbourhood of \(s\) so as to obtain
\[
          Z\ \hookrightarrow\ T_W,
       \qquad Z\longrightarrow W
       \quad\text{finite locally free and surjective}.
\]
Indeed the homogeneous equations above use just
finitely many coefficients, which extend over such
a neighbourhood. The positive fibre dimension locus
has closed image in \(S\) missing \(s\). Remove it.
Flatness now spreads out by
\cite[11.2.6(ii)]{ib:egaiv3}, or by removing the
image of the closed nonflat locus. The rank-zero
locus in \(W\) has closed image in \(S\) missing
\(s\) as well.

Write \(Q=h_*T\). As an algebraic space \(Q\)
is an fpqc sheaf. The diagonal section of \(T_T\)
identifies \(Q_T\) with the locally noetherian scheme
\(B_T\). For the finite surjection in Raynaud's
criterion take the composite
\(Z\to W\to S\). The inclusion in \(T_W\)
trivializes \(T_Z\), so that \(Q_Z\simeq B_Z\)
is projective over the affine scheme \(Z\).
This proves schematicity near \(s\), hence everywhere.
Only the cover \(T\to S\) has to supply faithful
flatness over \(S\).
\end{proof}

\paragraph{What descends over the normalization.}
The two successive applications of Raynaud's
criterion in \cite[\S3]{ib:torsors5} give more
information. Over \(W\) take \(Z\to W\) for
both covers. Once \(Q_W\) is a scheme, write
\(q\colon Q_Z\to Q_W\). For an ample line \(L\)
on \(Q_Z\) the line
\[
       \det(q_*L)\otimes
       \det(q_*\mathcal O_{Q_Z})^{-1}
\]
is ample on \(Q_W\). Indeed \(q\) is finite
locally free and surjective. A section of a power
of \(L\) nonvanishing along a given finite fibre
and vanishing off the preimage of an affine
neighbourhood has norm nonvanishing at the given
point and vanishing off that neighbourhood.
This locus is affine, being the nonvanishing
locus of a section of a line bundle on an affine
scheme. See \cite[6.6.1 and 6.6.4]{ib:ega2}
and \cite[Tags 0BD2 and 0BD0]{picard:Stacks}.
Thus \(Q_W\), which is proper, is projective
over \(W\). Raynaud's criterion now also applies
with the finite cover \(W\to S\). The projectivity
conclusion is over \(W\) on the neighbourhood
chosen in the proof.

\section{The full Picard scheme of an abelian torsor}
\label{ib:torsor-full}

The last question on scan~315 has a positive
answer for another class of smooth families. Here
one can exhibit the entire Picard space as a torsor
over a scheme of discrete invariants. Even for a
single invariant, two torsors enter the answer.
Over a regular integral noetherian base
Proposition~\ref{ib:translation-projective} supplies
the projectivity of the torsor. Here we retain the
hypothesis that it is a scheme and allow a general base.

\begin{corollary}[Picard scheme of a torsor]
\label{ib:torsor-picard}
Let \(A\) be an abelian scheme over a scheme \(S\).
Let \(T\) be an \(A\)-torsor represented by a scheme.
Then the full fppf sheaf \(P_T=\Pic_{T/S}\) is a
separated scheme locally of finite presentation over
\(S\). Its identity component is canonically
\(B=A^\vee\). Its quotient by \(B\) is canonically
\[
           N=\Pic_{A/S}/B ,
\]
a separated locally quasi-finite scheme over \(S\).
\end{corollary}

For the \'etale Picard functor over a connected
locally noetherian base see the first paragraph of
Achter and Casalaina-Martin
\cite[\S1.7.2, p.~13]{picard:ACM}. The two
sheafifications agree here. Locally for the \'etale
topology one has a section of the smooth surjection
\(T\to S\), and then rigidification identifies both
with line classes modulo lines from the base. We
give the arbitrary-base proof of GPT-6 Astra
\cite[\S3]{ib:polar-polish} and \cite[\S3]{ib:torsors5},
also given in \cite[Picard supplement, no.~33]{ib:agpic}.
The formula for the Picard sheaf under twisting is
Raynaud's \cite[XIII, Proposition 1.1]{ib:ray-torsors},
as given in \cite[Theorem 3.0.3, p.~664]{ib:alexeev}
and \cite[(2) and Proposition 5.5, p.~18]{picard:LaurentSchroer}.
We compute the action to specify the sign.

\begin{proof}
Put \(P_A=\Pic_{A/S}\). As in
\S\ref{ib:variation-scheme} both Picard sheaves
are separated algebraic spaces locally of finite
presentation. Indeed the fibres are smooth and
geometrically integral, and formation of the
degree-zero direct image of the structure sheaf
commutes with base change. We may work over a
noetherian model as in Theorem~\ref{ib:schematic-change}.
All Picard sheaves and the quotients used here
restrict to the corresponding sheaves over any
new base. This reduces the assertions about
schemes to the model.

\paragraph{The parameter.}
Use the duality theorem for an abelian scheme,
including the case in which no polarization over
\(S\) has been chosen
\cite[Definition 4.2 and Corollaries 4.6--4.7]{picard:LaurentSchroer}.
The open subgroup \(P_A^\tau=P_A^0=B\) is an
abelian scheme. Here numerical triviality coincides
with algebraic triviality on the geometric fibres
since their N\'eron--Severi groups are torsion free.
For the properness of this subgroup in the smooth case one
can also use Theorem~\ref{ib:neutral-space}(2).
The reduced neutral locus is proper, and on the
locally noetherian model the same follows for the
open neutral subspace since the open subgroup is separated and locally
of finite presentation, with the same underlying
topological space as its reduction even after
base change. Since \(P_A\) is separated, the
proper open subgroup \(B\) is closed as well.

The action of \(B\) on \(P_A\) by addition is free
and \(B\) is smooth. Thus \(N=P_A/B\) is an algebraic
space and \(P_A\to N\) a \(B_N\)-torsor
\cite[Tag 06PH]{picard:Stacks}. This smooth
surjection gives local finite presentation of
\(N/S\) by descent. Pull the diagonal of \(N/S\)
back to \(P_A\times_S P_A\). It becomes the inverse
image of \(B\) by subtraction, hence is closed.
In fact it is also open. Each geometric fibre of
\(N\) is discrete, as the translates of the open
subgroup are open. Consequently \(N\) is locally
quasi-finite and separated, hence a scheme
\cite[Tags 03XX and 0418]{picard:Stacks}.
We need no flatness of \(N/S\).

\paragraph{The torsor of classes on the group.}
Write \(Q_A\) for \(P_A\) viewed over \(N\), so
it is the torsor of lifts of the universal class
\(\delta\in N(N)\). With the convention of
\S\ref{ib:theta-pair} a lift \(L\) gives the homomorphism
\[
     \lambda_\delta\colon A_N\longrightarrow B_N,
     \qquad a\longmapsto [\tau_a^*L\otimes L^{-1}],
     \qquad \tau_a(z)=z+a .
\]
Indeed the difference lies in \(B_N\) by connectedness,
translation acts trivially on \(B_N\), and thus the
difference is additive in \(a\) and independent of
the lift. This also proves that translation fixes
\(N\). For the action on \(B\) one can restrict
to each \(B[n]\), which is affine. Over an affine
base the action map \(A\times_S B[n]\to B[n]\)
factors through the second projection by universal
constancy of functions on \(A\).
Evaluate at the identity and use schematic density
of the torsion, as in
\cite[Corollary 4.7]{picard:LaurentSchroer}.

Inversion \(\iota=[-1]^*\) acts by \(-1\) on
\(B\) and trivially on \(N\). For the latter assertion
the homomorphism associated to \(\iota L\) is
\((-1)^\vee\lambda_\delta(-1)=\lambda_\delta\).
The kernel of the homomorphism from line classes
to translation differences is \(B\), by the theorem
of the square and the description of the dual
\cite[\S\S3.1--3.2, pp.~1311--1312]{ib:pr}.
Equivalently, one can test that kernel on geometric
fibres since \(B\) is open. It follows that
\(R=Q_A^\iota\) is a \(B_N[2]\)-torsor. In fact for
a local lift \(x\) and \(b\in B\) we have
\[
       \iota(x+b)-(x+b)=(\iota x-x)-2b .
\]
Multiplication by two is finite locally free and
surjective, so the equation has solutions fppf
locally, also in characteristic two. Their differences
lie in \(B[2]\). In particular \(R\to N\) is finite
locally free and surjective by descent, and \(R\)
is a scheme.

Over \(R\) the tautological lift identifies
\((Q_A)_R\) with \(B_R\). On any affine open
\(V\subset N\) the base \(R_V\) is affine
noetherian. Every finite set of points of an
abelian scheme over such a base lies in an
affine open \cite[application after Corollary 3.8,
p.~5-15]{ib:raynaud-descent}. Use \(R_V\to V\)
for both covers in \S\ref{ib:change-group}.
It follows that \(Q_A\) is a scheme. There has
been no choice of a global lift of \(\delta\).

\paragraph{The torsor of classes on the torsor.}
For a local point \(t\) of \(T\) put \(j_t(a)=t+a\).
The identifications by \(j_t^*\) change by translation
on \(A\), so they agree on \(B\) and on \(N\).
Thus \(P_T\) too is a \(B_N\)-torsor over \(N\).
For \(U=T_N\times_N Q_A\) define
\[
               m\colon U\longrightarrow P_T,\qquad
               (t,L)\longmapsto(j_t^{-1})^*L .
\]
Here \(L\) is a relative class. Since
\(j_{t+a}^{-1}=\tau_{-a}\circ j_t^{-1}\), we have
\begin{equation}\label{ib:torsor-twist}
        m(t+a,L+b)=m(t,L)+b-\lambda_\delta(a).
\end{equation}
In particular the simultaneous change \(t\mapsto t+a\),
\(L\mapsto\tau_a^*L\) leaves the result unchanged.
For the homomorphism
\[
       h\colon A_N\times_N B_N\longrightarrow B_N,
       \qquad h(a,b)=b-\lambda_\delta(a)
\]
we obtain \(h_*U\simeq P_T\), since the induced
equivariant map of \(B_N\)-torsors becomes the identity
after choosing compatible origins. Now \(U\) is a
scheme, so Theorem~\ref{ib:schematic-change} over
\(N\) proves the assertion.
\end{proof}

For a section \(\delta\) of \(N\), the formula in
\(H^1_{\mathrm{fppf}}(S,B)\) reads
\[
   [\Pic^\delta_{T/S}]
      = [\Pic^\delta_{A/S}] - (\lambda_\delta)_*[T].
\]
Both terms matter. For \(\delta=0\) they vanish.
For an elliptic scheme and the class of its origin
the first term vanishes and \(\lambda_\delta\)
is minus the identification \(a\mapsto[a-0]\).
Indeed \(\tau_a^{-1}(0)=-a\). This recovers
\(\Pic^1_{T/S}\simeq T\) with its usual action,
a check on the inverse in \eqref{ib:torsor-twist}.

\begin{example}[A torsor and the components of the dual]
\label{ib:real-torsor}
Over \(\mathbf R\) consider the two quadrics from
\cite[\S7]{ib:torsors5}
in \(\mathbf P^3\)
\[
      \sum_{j=0}^3 x_j^2=0,\qquad
      \sum_{j=0}^3 j x_j^2=0 .
\]
The intersection \(C\) has no real point. Over
\(\CC\) it contains \((1:i\sqrt2:1:0)\). The
gradients are independent at every common zero
in projective space, since dependence would force
all nonzero coordinates to have the same index.
Thus \(C\) is a smooth complete intersection.
The resolution
\[
  0\longrightarrow\OO(-4)\longrightarrow
     \OO(-2)^{\oplus2}\longrightarrow\OO
     \longrightarrow\OO_C\longrightarrow0
\]
gives \(H^0(C_{\CC},\OO)=\CC\) by vanishing of the
two intermediate cohomology groups of the twists.
It is geometrically integral, and adjunction gives
\(\omega_C\simeq\OO_C\). Thus \(C\) has genus one.

Put \(E=\Pic^0_{C/\mathbf R}\). By
Theorem~\ref{ib:schematic-curve}, \(C\) is a nontrivial
\(E\)-torsor. Each geometric component of the Picard
scheme of \(E^\vee\) is defined over \(\mathbf R\)
and contains a real point, namely the class of
\(\OO(n[0])\) in degree \(n\). This accounts for
all components by degree. Hence \(C\) is isomorphic
to none of them, even as a scheme over \(\mathbf R\).
The genus-one curve in Example~\ref{ib:real-degree}
gives the same distinction.
\end{example}

\paragraph{Descent of the Albanese map.}
In the last paragraph of \cite[\S1.7.2, p.~13]{picard:ACM}
the construction with a Poincar\'e line does identify
a torsor with a component of the Picard scheme of
the dual when that line exists on \(B\times_S T\).
In fact the line gives a class on \(B\) for every
point of \(T\). Locally upon choosing an origin of
\(T\) and normalizing the line there, the resulting
map is evaluation into \(B^\vee=A\), by biduality.
Before normalization it differs by a translation.
Thus its composite with \(\Pic_{B/S}\to\NS_{B/S}\)
descends to a section, and the map is an isomorphism
onto the torsor above it, as can be checked locally.

For local Poincar\'e lines alone the translations
on overlaps must be retained. Two lines representing
the same family on \(T\) differ by a line from \(B\).
Their evaluations in \(\Pic_{B/S}\) can therefore
differ by its class. The differences of evaluations
at two points of \(T\) agree. This explains both
Example~\ref{ib:real-torsor} and the use of pairs
on cote~59, scan~21.

More precisely, for the correspondence invoked in
\cite[\S1.7.3]{picard:ACM}, take a homomorphism
\(X^\vee\to\Pic_{C/S}\) and on the other side a
map \(C\to T\) to an \(X\)-torsor, up to equivariant
isomorphism of the pair. Proposition~\ref{ib:alb-pair}
proves this correspondence by descending the
differences \eqref{ib:eval-difference}. The torsor
itself is allowed to be an algebraic space.
When \(\Pic^0_{C/S}\) is an abelian scheme, its
inclusion gives the initial pair. For a smooth
proper family of geometrically connected curves
the map into \(\Pic^1_{C/S}\) is such a pair, since
its pointed pullback on dual abelian schemes is an
isomorphism by Corollary~\ref{ib:det-abel}.
This proves the factorization used in
\cite[\S1.7.4 and (3.2)]{picard:ACM}. The canonical
identification (1.6) used there in Lemma 3.1 and
Theorem 5.3(a)(i) follows already by translation
invariance on the neutral part. Neither use requires
a realization of every torsor as a component of the
Picard scheme of the dual.

\section{Projective bundles over abelian torsors}
\label{ib:bundle-space}

Suppose an abelian torsor \(Q\) is an algebraic space
which is not a scheme. Could one nevertheless obtain
a scheme \(X\) by taking a projective bundle over \(Q\)?
This would give a smooth proper family with geometrically
integral fibres, whose Picard sheaf one could study by
the projective bundle formula. This proposal for
scan~315 \cite[\S1]{ib:bundle-notes} leads to a converse to the usual construction
of a projective bundle.

\begin{theorem}[Projective bundles over abelian torsors]
\label{ib:bundle-torsor}
Let \(A\) be an abelian scheme over any scheme \(S\)
and \(Q\) an fppf \(A\)-torsor in algebraic spaces.
For a finite locally free sheaf \(E\) of everywhere
positive rank on \(Q\), the algebraic space
\(\pi\colon X=\mathbf P_Q(E)\to Q\) is a scheme
if and only if \(Q\) is a scheme.
\end{theorem}

We use the convention of invertible quotients. The
argument is that of GPT-6 Astra
\cite[\S5]{ib:polar-polish} and \cite[\S4]{ib:torsors5}.
See also \cite[More on Morphisms of Spaces, supplement,
nos.~2 and 4--6]{ib:agpic} for the local and relative arguments.
Brion \cite[pp.~2475--2479]{ib:brion-bundle}
studies projective bundles invariant under all translations
over an abelian variety over an algebraically closed
field. His notion of projective bundle includes
Brauer--Severi varieties. Here \(E\) is given, but
there is no invariance assumption. In particular
the action on \(Q\) need not lift to \(X\).

\subsection{Which torsors are projective?}

We first spell out what is gained by fixing a class.
Let \(B=A^\vee\). Over a noetherian affine base
on which \(B\) is projective, each torsor
\(P_\delta=\Pic^\delta_{A/S}\) for
\(\delta\in\NS_{A/S}(S)\) is a projective scheme
\cite[Picard supplement, no.~34]{ib:agpic}.
Indeed the symmetric lifts of \(\delta\) form a
finite locally free cover of rank \(2^{2g}\)
in relative dimension \(g\), by the proof of
Corollary~\ref{ib:torsor-picard}. Over it the torsor
is isomorphic to the pullback of \(B\). Since the
torsor is already a scheme, the norm argument of
\S\ref{ib:change-group} gives the assertion.

For comparison, a relatively ample line \(M\) on
a torsor \(Q\) over a connected noetherian base
forces \([Q]\) to have finite order. Here is the
second argument for the finite cover in
\cite{ib:torsors5}. Each local point \(q\) gives
\(j_q\colon A\to Q\), \(a\mapsto q+a\), and
\[
           q\longmapsto[j_q^*M]\in P_\delta
\]
for a single section \(\delta\) of \(\NS_{A/S}\),
because the class modulo \(B\) is independent of
\(q\). This map is equivariant for
\(\lambda_\delta\), with a plus sign since we
pull back by \(j_q\). Hence
\[
       (\lambda_\delta)_*[Q]=[P_\delta],
       \qquad 2[P_\delta]=0
\]
by Proposition~\ref{ib:theta-double}. Relative
ampleness makes \(\lambda_\delta\) a polarization
and hence an isogeny \cite[\S1.1]{picard:ACM}.
Its kernel is killed by its rank \(n\), by Deligne's
theorem in Tate and Oort \cite[\S1, pp.~4--5]{ib:tate-oort}.
To see this, work over an arbitrary test scheme,
take a point \(u\) of the kernel and a character
\(\chi\) of it. Translation by \(u\) preserves the
norm of the unit \(\chi\) on the finite locally free
group. But it multiplies the unit by \(\chi(u)\),
so \(\chi(u)^n=1\). This works over further tests,
and Cartier biduality gives \(nu=0\).
Thus \([n]\) factors through \(\lambda_\delta\)
by the fppf quotient property
\cite[Corollary 1.7]{picard:ACM}. We have
\(2n[Q]=0\), and the Kummer sequence lifts
\([Q]\) to a torsor under \(A[2n]\). It gives a
finite locally free splitting cover even when
\(2n\) is not invertible.

\begin{example}[A semilocal base and its local quotient]
\label{ib:cone-torsor}
There are Zariski locally trivial abelian torsors
of infinite order on a normal semilocal base.
See Raynaud \cite[XIII, 3.2]{ib:ray-torsors} as
described by Bhatt \cite[Example 6.1 and Corollary
6.3]{ib:bhatt-group}. In that example even a finite
surjection cannot split the class, by the transfer
argument there. We give the cone construction of
Zomervrucht \cite[\S\S2--3]{ib:zomervrucht} over
an algebraically closed field \(k\) of characteristic
different from two, writing down the descent maps.

Take a smooth plane cubic \(F(x,y,z)=0\) with an
origin and call the resulting elliptic curve \(J\).
Let \(S\) be the spectrum of the local ring of
the affine cone at its vertex \(s\). This is a
normal surface since the hypersurface is regular
away from the vertex and Cohen--Macaulay. Write \(S=\Spec R\). The cover
\[
             S'=\Spec\bigl(R[t]/(t^2-1-x)\bigr)
\]
is finite \'etale with two points
\(s_0,s_1\) over \(s\). It is connected, since
\(1+x\) is not a square in \(k(J)(x)\), the
function field of the cone. Write \(U_i\) for the
complement in \(S'\) of the other closed point,
and \(U_{01}=U_0\cap U_1\).

Every map \(U_i\to J\) is constant. Indeed for
each direction \((a:b:c)\) on the cubic with
\(a\ne0\) the inverse image of the corresponding
ray has function field \(k(t)\), since the ray
parameter is \((t^2-1)/a\). Its generic point
specializes to \(s_i\). A rational map from a
projective line to an elliptic curve is constant,
so on this generic point the given map has the
value at \(s_i\). These points are dense, since
the inverse images of the rays are integral and
their directions are dense on \(J\). The assertion
follows by reducedness and separatedness.

On \(U_{01}\), projection along the rays gives
a map \(p\colon U_{01}\to J\). Glue the two
trivial \(J\)-torsors on \(U_i\) by the coordinate
change \(b_1=b_0+p\). The resulting scheme \(Q'\)
has infinite order as a torsor. Otherwise a nonzero
multiple of \(p\) would be the difference of two
constant maps. This is impossible by dominance of
\(p\) and finiteness of multiplication by a nonzero
integer on \(J\). Thus the projective schemes on
these two opens glue to a scheme which is not
projective over \(S'\).

Denote by \(\sigma\) the involution of the cover.
It exchanges the two opens and fixes \(p\) under
pullback. Map the chart with coordinate \(b_i\)
to the other chart over \(\sigma\) with coordinate
\(-b_i\). Since \(-b_0=-b_1+p\), this respects
the gluing and its square is the identity. It
descends \(Q'\) as an algebraic space \(Q\) under
the twist of \(J_S\) by inversion, which is an
elliptic scheme. Indeed the plane cubic embedding by
three times the origin descends as in
Theorem~\ref{ib:schematic-curve}. This gives a
direct descent of the class used in
\cite[(3.3) and Lemma 3.4]{ib:zomervrucht}, where
the map from anti-invariants via Weil restriction
uses the difference \(1-\sigma\).

If \(Q\) were a scheme, an affine open through a
point of the closed fibre would meet every fibre.
By \cite[\S6.6, Theorem 2(d)]{picard:BLR} it would
follow that \(Q\) is projective over the normal
local base \(S\), contrary to the conclusion over
\(S'\). This also explains why in the proof below
the choice of an affine open must precede passage
to a semilocal cover.
\end{example}

\subsection{Maps given by line bundles}

\begin{lemma}[Finite common translation kernel]
\label{ib:finite-joint}
Let \(W\) be a noetherian semilocal affine scheme
and \(Q\) an \(A\)-torsor over \(W\). For each
line bundle \(M\) on \(Q\) let
\(\phi_M\colon A\to B\) be the translation
homomorphism of \(j_q^*M\), independent of the
choice of local point \(q\). Suppose that at each
closed geometric fibre the common kernel of the
\(\phi_M\) for all these global \(M\) is finite.
Then \(Q\) is a scheme. If \(B\) is projective
over \(W\), then \(Q\) is projective over \(W\).
\end{lemma}

\begin{proof}
This combines the two uses of the class maps in
\cite[Lemma 5.3 and Proposition 5.7]{ib:polar-polish}.
On a fixed closed geometric fibre the sum of the
ideals of all the kernels is generated by finitely
many of these ideals. This follows by noetherianity
on a finite affine cover of the fibre. There are
only finitely many closed points of \(W\), so a
single list \(M_1,\ldots,M_n\) works at all of them.

For each of these bundles \(q\mapsto[j_q^*M_i]\)
has image in one class torsor \(P_{\delta_i}\),
as above, without any ampleness assumption on \(M_i\).
Consider the product map
\[
            Q\longrightarrow\prod_{i=1}^{n}P_{\delta_i}
\]
over \(W\). The target is a separated scheme
by Corollary~\ref{ib:torsor-picard}. The map is
proper by its graph. After choosing points on the
closed geometric fibres it is there a translate of
the product homomorphism, so that its nonempty
fibres there are translates of the finite common
kernel. Its non-quasi-finite locus is closed and
has closed image in \(W\) missing the closed
points. It follows that the map is finite
\cite[Tag 0A4X]{picard:Stacks}. Thus its source is
a scheme and, when \(B\) is projective, is projective
by finite pullback of an ample line on the product.
An empty list has product \(W\), covering also the
case of a group of relative dimension zero.
\end{proof}

We will also use the projective bundle formula for
line bundles over an algebraic space. On a connected
base \(Q\) and for \(r=\operatorname{rk}E\geq2\)
it reads
\begin{equation}\label{ib:bundle-decomposition}
     H\simeq \OO_X(m)\otimes\pi^*M,\qquad
     m\in\ZZ,\quad M\in\Pic(Q).
\end{equation}
On affine \'etale charts one reads the fibre degree
from the Hilbert polynomial
\(\binom{n+m+r-1}{r-1}\) of \(H\).
It is locally constant and agrees on overlaps,
so \(m\) is constant. Now \(H(-m)\) is trivial
on the geometric fibres, with higher cohomology zero.
Thus \(M=\pi_*H(-m)\) is invertible, compatible
with base change, and evaluation is an isomorphism
on fibres and hence everywhere. This proves existence
and uniqueness, including descent on the charts.
For the cohomology statements over a locally
noetherian base see \cite[7.7.5, 7.9.8--9 and
7.9.11]{ib:ega32}. Over arbitrary affine charts
descend the bundle and the line to finitely generated
rings by finite presentation and pull the formula
back. Uniqueness follows from \(\pi_*\OO_X=\OO_Q\).
If \(H=\OO_X(D)\) for an effective Cartier divisor
missing a point of some projective-space fibre, its
section is nonzero on that fibre. Hence \(m\geq0\).

\subsection{Boundaries over all branches at once}

\begin{proposition}[Projectivity over the normalization]
\label{ib:bundle-normal}
In Theorem~\ref{ib:bundle-torsor} suppose \(S\) is
noetherian local, the normalization \(W\) of
\(S_{\rm red}\) is finite over \(S\), and \(X\) is
a scheme. Then \(Q_W\) is projective over \(W\).
\end{proposition}

\begin{proof}
Write \(s\) for the closed point. The base \(W\)
is normal, affine and semilocal. The dual
\(B_W\) is projective over \(W\), since a single
affine open in \(B\) meeting the closed fibre
pulls back to an affine open meeting all fibres
over \(W\). Apply \cite[\S6.6, Theorem 2(d)]{picard:BLR}
as in Theorem~\ref{ib:schematic-change}. This
argument works for every finite normal cover here
\cite[Groupoid Schemes, supplement, no.~36]{ib:agpic}.
The rank of \(E\) is constant on \(Q\), since
\(Q\to S\) is open and surjective with connected
fibres and \(S\) is connected. In rank one
\(Q=X\) and exactly the same open argument applies
to \(Q_W\). Assume \(r\geq2\).

Let \(U\subset X\) be any affine open meeting
\(X_s\). Since \(X\to S\) is smooth, \(U\) maps
onto \(S\). Its pullback \(U_W\) is affine and
dense on each geometric fibre by integrality.
The scheme \(X_W\) is normal by smoothness over
\(W\). Over each of the disjoint integral components
of \(W\) it is integral, since every nonempty open
has open image and two such opens must meet on
the integral generic fibre.

The immersion of \(U_W\) is affine by separatedness
of \(X_W\) over affine \(W\). Thus the complement
has pure codimension one if nonempty
\cite[21.12.7]{ib:egaiv4}. Give its components
multiplicity one. This Weil divisor contains no
component of a fibre. By the Ramanujam--Samuel
theorem \cite[21.14.3(i)]{ib:egaiv4} it is locally
principal. Normality makes local equations with
these valuations regular and their ratios units
where both are defined. Thus we obtain an effective
Cartier divisor \(D_U\). It remains Cartier on each
geometric fibre since it misses the generic point
of that integral fibre. In particular it is flat
over \(W\) by the fibre criterion applied to its
local equations \cite[11.3.8]{ib:egaiv3}.
See also \cite[Divisors, supplement, no.~17]{ib:agpic}.

On each of the disjoint components above, apply
\eqref{ib:bundle-decomposition} to write
\[
              \OO(D_U)=\OO(m_U)\otimes\pi_W^*M_U ,
              \qquad m_U\geq0.
\]
We have a single line bundle \(M_U\) on \(Q_W\)
and a locally constant integer \(m_U\) on \(W\).
This is the use of the original affine open, as in
\cite[Propositions 5.4 and 5.7]{ib:polar-polish}.

Suppose the common kernel in Lemma~\ref{ib:finite-joint}
has positive dimension at a geometric point over
a closed point \(w\) of \(W\). Work over the
algebraic closure \(k\) of its residue field.
The reduced identity component of the kernel is
then a positive-dimensional abelian subvariety
\(i\colon H\hookrightarrow A_k\). Indeed reduction
preserves the group law over a perfect field and
the connected reduced subgroup is smooth and proper.
For each global \(M\) on \(Q_W\), use an origin
\(q\in Q(k)\) on this fibre and put \(L=j_q^*M\).
Then
\[
                  \phi_{i^*L}=i^\vee\phi_L i=0 .
\]
Thus \(i^*L\) is algebraically trivial by
\cite[Propositions 9.2, 10.1 and Remark 9.3]{ib:milne-storrs}.
Take an integral projective curve in \(H\), by
successive hyperplane cuts if necessary, and denote
its translate in \(Q_k\) by \(C\). Every such
\(M\) has degree zero on \(C\), including \(\det E_W\).

Put \(Y=\mathbf P_C(E_W|_C)\), with projection \(p\)
and \(\xi=c_1(\OO_Y(1))\). It is integral projective
of dimension \(r\). The projective bundle relation
in the quotient convention gives
\[
            \deg(\xi^r\cap[Y])
               =\deg((\det E_W)|_C)=0 ,
\]
since only the first Chern class contributes on
the curve and \(p_*(\xi^{r-1}\cap[Y])=[C]\)
\cite[Tags 02TX and 02TZ]{picard:Stacks}.

On the other hand, let \(Z\subset Y\) be any
integral closed subvariety of dimension \(d>0\).
Choose an affine open \(U\) in the original scheme
\(X\) through the image of a point of \(Z\).
It meets \(X_s\). The intersection \(Z\cap U_k\)
is affine since \(Z\) is closed in \(X_k\). It is
nonempty and cannot equal the positive-dimensional
proper \(Z\). Consequently \(D_U\) cuts out a
nonempty effective Cartier divisor \(D_Z\) on \(Z\).
With \(m=m_U(w)\), we obtain
\begin{equation}\label{ib:bundle-boundary}
       m\deg(\xi^d\cap[Z])
           =\deg(\xi^{d-1}\cap[D_Z]).
\end{equation}
Indeed, by the projection formula the other term is
\[
  \deg\bigl(c_1(M_U|_C)\cap
                 p_*(\xi^{d-1}\cap[Z])\bigr)=0 ,
\]
as the pushforward is a one-cycle class on the
integral curve \(C\).

For \(d=1\) the right hand side of
\eqref{ib:bundle-boundary} is positive. For \(d>1\)
it is a positive integral combination of the
corresponding degrees of \(\xi^{d-1}\) on the
components of \(D_Z\). By induction, choosing a
new affine open when needed on each component,
it is again positive. Since \(m\geq0\) this gives
\(\deg(\xi^d\cap[Z])>0\) in every case. Taking
\(Z=Y\) contradicts the preceding zero. Thus
Lemma~\ref{ib:finite-joint} applies and proves
projectivity of \(Q_W\).
\end{proof}

\paragraph{Why all boundaries enter.}
Bigness of \(\OO(1)\) alone would give no such
conclusion about the determinant. On an elliptic
curve take \(E=M\oplus M^{-1}\) with \(\deg M=e>0\),
as in the second discussion of projective bundles
in \cite{ib:torsors5}. The determinant is trivial.
Nevertheless
\[
  h^0(\mathbf P(E),\OO(n))=
    \sum_{j=0}^n h^0(M^{\,2j-n})
     =e\sum_{2j>n}(2j-n)+\mathbf 1_{2\mid n}.
\]
It grows quadratically by Riemann--Roch. The quotient
onto \(M^{-1}\) gives a curve of negative tautological
degree, precluding the induction in
\eqref{ib:bundle-boundary}.

\subsection{Returning to the original base}

\begin{proof}[Proof of Theorem~\ref{ib:bundle-torsor}]
If \(Q\) is a scheme, the relative Proj is a scheme.
Assume conversely that \(X\) is a scheme. Work
first on an affine base of finite type over \(\ZZ\).
Fix \(s\) and localize at \(s\). The normalization \(W\)
of the reduced local scheme is finite. We just proved
that \(Q_W\) is projective over affine \(W\).
An affine open in \(X\) meeting the closed fibre of
the local base gives a smooth surjective cover. On
it \(Q\) has a section by \(\pi\), so becomes a
locally noetherian scheme. Apply Raynaud's criterion
of \S\ref{ib:change-group} with this cover and \(W\).
This gives a scheme over the local base. One could
also apply Gross \cite[Proposition 3.5]{ib:gross-tensor}
to the finite surjection \(Q_W\to Q\), since \(Q_W\)
is quasi-compact and has an ample line bundle.

To return from the localization to an open
neighbourhood, spread out a finite affine open cover
of the localized torsor. The charts are of finite
presentation over the local ring and their open
immersions are quasi-compact. Descend the charts as
affine schemes and their maps to the torsor by
\cite[8.8.2]{ib:egaiv3} and
\cite[Tag 07SK]{picard:Stacks}. For the open immersion
condition, pull back to a finite family of affine
\'etale charts on \(Q\). Apply \cite[8.10.5(iii)]{ib:egaiv3}
to these maps of schemes and descend the open
immersion property. The complement of the union
has closed image in the base by properness of the
torsor. Removing that image gives an open neighbourhood
of \(s\) on which \(Q\) is a scheme.

For an arbitrary affine \(S\) descend \(A\) and
\(X\) as schemes over a finitely generated
\(\ZZ\)-subalgebra, as in Theorem~\ref{ib:schematic-change}.
Descend \(Q\) as an algebraic space of finite
presentation, using \cite[Tag 07SK]{picard:Stacks}.
Recall that this limit theorem applies to a filtered
inverse system of quasi-compact quasi-separated
algebraic spaces with affine transition maps. Objects
of finite presentation, their maps and finitely many
identities descend to a common stage. One uses an
affine \'etale presentation and spreads out the
relation and its structure maps. Here choose finitely many affine
\'etale charts covering \(Q\) and trivializing \(E\). Descend also the transition matrices, their
inverses and the cocycle. This gives a vector bundle
of the prescribed positive ranks on the model.
Spread out the isomorphism \(X\simeq\mathbf P_Q(E)\)
and its inverse, the action, the simple transitivity
isomorphism \(A\times Q\simeq Q\times Q\) over \(S\)
and its inverse. The descended presentation can be
taken \'etale and surjective and its composite to the
base smooth and surjective
\cite[8.10.5]{ib:egaiv3} and \cite[17.7.8(ii)]{ib:egaiv4}.
It gives local points for the action, hence a torsor.
This verifies that the hypothesis holds over the
model, in particular that the projective bundle is a
scheme there. The result over the model pulls back to
\(S\), and affine opens suffice for a general base.
\end{proof}

For the normal local argument one can alternatively
keep normality throughout approximation, as in the
proof of \cite[21.14.3(ii)]{ib:egaiv4}. Every finite
subset of a normal local domain lies in a finitely
generated normal \(\ZZ\)-subalgebra. Take the algebra
it generates and then its normalization in its own
fraction field. This is finite over the algebra and
lies in the original domain by integral closedness.
Localize at the inverse image of the maximal ideal.
The resulting local rings form a filtered system
with the original ring as colimit.

\paragraph{Sections, frames and quotients.}
An invertible quotient of \(E\) would have given
a closed section \(Q\hookrightarrow\mathbf P_Q(E)\),
settling this case immediately. Such a quotient
on an \'etale chart gives only the same conclusion
on the chart. The following comparisons are from
\cite[projective bundle discussion]{ib:bundle-notes}.

For two bundles \(E,F\) with schematic projective
bundles, \(\mathbf P_Q(E\oplus F)\) is a scheme as
well. On the open where \(E\) generates the quotient
it is the vector bundle of maps from \(F\) to the
tautological quotient on \(\mathbf P_Q(E)\). The
other open is obtained by interchanging \(E,F\).
This also handles tensoring by a bundle from \(S\),
locally on \(S\). It does not supply an arbitrary
tensor product. For instance \(\operatorname{End}(E)\)
has the trace quotient, but the incidence of nonzero
endomorphisms up to scalar and invariant quotient lines
does not give a finite cover of
\(\mathbf P_Q(\operatorname{End}(E))\).
Use the perfect trace pairing to identify endomorphisms
up to scalar with points of this projective bundle.
For \(r\geq2\) a scalar has every quotient line
invariant, whereas an endomorphism with \(r\) distinct
geometric eigenvalues has just \(r\) such lines.

One can also construct the frame space as a scheme.
The \(r\)-fold product over \(Q\) of \(\mathbf P_Q(E)\)
is a closed subspace of the product over \(S\) by
separatedness of \(Q/S\). Take the open of independent
quotients and trivialize the individual quotient lines.
But even a quasi-affine frame space need not have
a schematic quotient. In the example of Hironaka
described by Totaro \cite[after Theorem 2.1, p.~5]{ib:totaro-res},
a smooth proper three-dimensional algebraic space
which is not a scheme is the free quotient of a
smooth separated scheme by a group of order two.
It has the resolution property and hence a quasi-affine
frame torsor by \cite[Theorem 1.1]{ib:totaro-res}.
See also Gross \cite[Theorem 1.1]{ib:gross-tensor}.
The integral surjection in his Corollary 3.8 can
transport affine neighbourhoods of finite sets.
The projection of a projective bundle of rank
at least two has positive-dimensional fibres.

Finally, in Grothendieck's construction
\cite[\S5, pp.~154--155]{ib:fga232} the presenting
divisor spaces with fixed Hilbert polynomial are
quasi-projective when he applies the result on
projective flat equivalence relations. In our
problem \(\OO_X(1)\) is relatively ample for
\(X\to Q\). Ampleness over \(S\) is a different
condition, and applying a multisection argument
to \(X/S\) on that basis would miss precisely
the difficulty addressed by the boundaries.

\section{Modifications of an abelian torsor}
\label{ib:modif}

Another way of looking for a family as in
\S\ref{ib:variation-scheme} is to start with a
nonschematic torsor \(Q\) and to modify it until
the source is a scheme. Chow's lemma makes this
idea quite different from the projective bundle
construction. It gives the scheme one wants. What
becomes of its fibres over the original base?
This is one of the proposals in
\cite[projective bundles and modifications]{ib:scheme-notes}
for the question on \cite[scan 315]{ib:montpellier57}.

\begin{theorem}[Modifications in families]
\label{ib:torsor-modification}
Let \(A\) be an abelian scheme over a scheme \(S\)
and \(Q\) an fppf \(A\)-torsor in algebraic spaces.
Let \(X\) be a scheme proper, flat and finitely
presented over \(S\), with geometrically integral
fibres. For an \(S\)-morphism \(f\colon X\to Q\)
either of the following conditions implies that
\(Q\) is a scheme.
\begin{enumerate}
\item Every geometric fibre map \(f_{\bar s}\)
is birational.
\item There is a dense open subspace \(V\subset Q\)
over which \(f\) is an isomorphism.
\end{enumerate}
In fact the second condition implies the first.
\end{theorem}

The map \(f\) is proper since \(X\) is proper over
\(S\) and \(Q\) separated over \(S\). Its graph is
a section of the separated finitely presented map
\(X\times_S Q\to X\), hence is a finitely presented
closed immersion. Projection to \(Q\) shows that
\(f\) is finitely presented. We require no action on
\(X\) and allow singular source fibres.

For projective \(f\) and abelian surfaces this is
\cite[Theorem 4.1]{ib:polar-polish}. GPT-6 Astra
\cite[\S5]{ib:torsors5} gives the first assertion
for proper \(f\) in all dimensions and the second
for projective \(f\) in all dimensions. The distinction
is explicit in \cite[\S8]{ib:torsors5}. To dispense
with projectivity in the second assertion as well,
we combine the first with the specialization argument
of the separate proof for surfaces
\cite[\S\S4.4--4.5]{ib:modif-trait}.
The argument uses a codimension-one point of a
family over a trait. The dimension of a fibre never
enters it. We give both this proof and the direct
image calculation, since the latter also determines a
finite splitting scheme in the surface case.

\subsection{An open meeting every fibre}

\begin{lemma}
\label{ib:lift-iso-open}
Let \(X\) be flat and finitely presented over \(S\),
and \(Y\) smooth, separated and finitely presented
over \(S\). Let \(f\colon X\to Y\) be a proper
\(S\)-morphism.
Algebraic spaces are allowed. The largest open
\(U\subset Y\) over which \(f\) is an isomorphism
meets every geometric fibre on which the fibre map
is an isomorphism above a nonempty open of the target.
\end{lemma}

\begin{proof}
Use the graph argument above for finite presentation.
Let \(q\) be a geometric point in such a fibre open.
The whole inverse image of \(q\) is a single point
with unchanged field and reduced structure. At this
point the fibre map is flat. By the fibre criterion
\cite[11.3.10]{ib:egaiv3} and \cite[Tag 05X0]{picard:Stacks}
applied to \(\OO_X\), \(f\) is flat there. In this
application one can first check flatness of the
ordinary fibre map after extension of the residue
field. Relative differentials vanish after restriction
to the fibre and hence vanish at the point by Nakayama.
Thus \(f\) is \'etale there.

Write \(E\subset X\) for the \'etale locus. The open
\[
             W=Y\setminus f(X\setminus E)
\]
contains the image of \(q\), by properness and the
assertion about the \emph{whole} inverse image. Over
\(W\) the map is proper and \'etale, hence finite
\'etale \cite[Tag 0A4X]{picard:Stacks}. Its rank-one
locus is open and closed in \(W\) and contains \(q\).
The unit generates a finite locally free algebra of
rank one, as one sees over each residue field and
then by Nakayama. This gives the required open.
See also \cite[Tag 02LC, second proof]{picard:Stacks}
and \cite[\S5]{ib:torsors5}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ib:torsor-modification}, part 1]
A proper birational map of integral varieties is
an isomorphism over a nonempty target open. Indeed
one can shrink an open on which the rational inverse
is defined by removing the proper image of the
complement of the corresponding dense source open.
Here each geometric target fibre is an abelian variety
after choosing an origin. Lemma~\ref{ib:lift-iso-open}
therefore gives an open \(U\) of \(Q\) meeting every
fibre. It is a scheme since \(U\simeq f^{-1}U\).

For a locally noetherian base, use Bosch, L\"utkebohmert
and Raynaud \cite[\S6.6, Theorem 2(b), pp.~164--166]{picard:BLR}.
The acting group is smooth with connected fibres,
\(Q\) is smooth, and the image of \(A\times_S U\to Q\)
is \(Q\) by transitivity on geometric fibres. This is
exactly their criterion with a schematic open.
Locally on the base one can even choose an affine open
inside \(U\) meeting the specified fibre and then
restrict to a principal neighbourhood in its smooth
image. This gives the quasi-affine open required for
part (c) of the same theorem.

For an arbitrary affine \(S\), take a finite union of
affine opens of \(U\) whose images cover \(S\), possible
by smoothness. Use this union in place of \(U\).
Its immersion in \(Q\) is quasi-compact and of finite
presentation. As in \S\ref{ib:bundle-space}, descend
\(A\) and \(U\) as schemes, \(Q\) as an algebraic space,
and the action with the simple transitivity isomorphism,
to a finitely generated \(\ZZ\)-subalgebra of \(\OO(S)\).
Keep \(U\hookrightarrow Q\) an open immersion by
checking on affine \'etale charts, and \(U\to S\)
smooth and surjective. The open itself thus
supplies the local points required for a torsor. The noetherian
argument applies and the resulting scheme pulls
back to \(Q\). Affine opens cover any base. This
last argument requires only a schematic open in
the torsor meeting every fibre.
\end{proof}

\subsection{Birationality under specialization}

\begin{lemma}
\label{ib:birational-locus}
Suppose \(S\) is locally noetherian, \(X/S\) is proper
and flat and \(Y/S\) is smooth and proper. Assume
geometrically integral fibres for both. For an
\(S\)-map \(f\colon X\to Y\) the set
\[
 B=\{s\in S\mid f_{\bar s}\text{ is birational}\}
\]
is open and closed. Here \(X\) is a scheme and \(Y\)
may be an algebraic space.
\end{lemma}

\begin{proof}
For integral geometric fibres, birationality is
equivalent to being an isomorphism over a nonempty
open of the target. For algebraic spaces one works
on dense open schemes, removing the closed image
of the complement on the source \cite[Tag 0BBF]{picard:Stacks}. It follows from
Lemma~\ref{ib:lift-iso-open} that \(B\) is the
image of the isomorphism open in \(Y\). It is open
since \(Y\to S\) is smooth. The test is unchanged
by field extension. Indeed the generic point of
the extended integral target maps to the original
generic point. Having generic fibre the spectrum
of the target function field is detected after the
resulting faithfully flat field extension.

For a specialization \(b\leadsto s\) with \(b\in B\),
choose a discrete valuation ring realizing it
\cite[Tag 054F]{picard:Stacks}. Write \(T\) for its
spectrum and \(\pi\) for a uniformizer. The total
source \(X_T\) is integral. Flatness makes the
generic fibre schematically dense, since on an
affine open the ring injects into its localization
at \(\pi\). This fibre is integral, so the total
space is reduced and irreducible. The same density
argument on \'etale charts gives reducedness of
\(Y_T\), and its integral generic fibre is dense.
In fact \(Y_T\) is regular by smoothness over \(T\).

Now \(f_T\) is proper birational. The generic point
of the special fibre of \(Y_T\) has codimension one,
since the integral special fibre is cut out by the
nonzerodivisor \(\pi\). A proper birational map
with reduced source to a noetherian algebraic space
is an isomorphism near each codimension-one point
where the target is normal
\cite[Tag 0BBQ]{picard:Stacks}. Indeed the fibre
there is finite by \cite[Tag 0AD2]{picard:Stacks}
since the map is quasi-finite on a dense open.
After shrinking to obtain a finite map one uses
integral closedness on \'etale charts. We get a nonempty isomorphism open on the
special fibre. Its inverse image is dense in that
integral source fibre. Hence \(s\in B\).

Locally on a noetherian open of \(S\), \(B\) therefore
contains every irreducible component it meets, since
it contains its generic point. There are finitely many
components. This proves closedness and completes the
argument of \cite[\S4.4]{ib:modif-trait}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ib:torsor-modification}, part 2]
Work over an affine base \(\Spec R\). As in
\S\ref{ib:bundle-space}, descend the torsor, including
a smooth surjective trivializing scheme, to a finitely
generated \(\ZZ\)-subalgebra \(R_i\) of \(R\).
For example a finite disjoint union of affine
\'etale charts covering \(Q\) maps smoothly and
surjectively to \(S\) and gives the required point.
Descend \(X\) as a scheme and \(f\) as a map
\cite[8.8.2, 8.10.5 and 11.2.6(ii)]{ib:egaiv3},
\cite[17.7.8(ii)]{ib:egaiv4} and \cite[Tag 07SK]{picard:Stacks}.
We can retain properness and flatness of \(X_i\).
The locus of geometrically integral fibres is now
open \cite[12.2.4(viii)]{ib:egaiv3}. Its closed
complement has defining ideal generating the unit
ideal in \(R\). A finite expression for \(1\) thus
eliminates this complement after increasing \(i\).

Apply Lemma~\ref{ib:birational-locus} to \(f_i\).
Every fibre met by \(V\) has a nonempty isomorphism
open and the source fibre is geometrically integral.
Hence \(V\) is contained in the inverse image in
\(Q\) of the open and closed set \(B_i\subset\Spec R_i\).
That inverse image is closed and \(V\) dense, so it
equals \(Q\). Since \(Q\to S\) is surjective, the
map \(S\to\Spec R_i\) factors through \(B_i\).
Consequently every geometric fibre map over \(S\)
is birational. Part~1 applies. Notice that the
dense open itself need never be spread out.
\end{proof}

\paragraph{What a Chow modification supplies.}
Return to the elliptic torsor over the normal local
surface of Example~\ref{ib:cone-torsor}. The torsor
is proper over this affine noetherian base. By
Chow's lemma \cite[Tag 088U]{picard:Stacks} a blow-up
which is an isomorphism over a dense open immerses
in a projective space over the base. The immersion
is closed by properness. In particular its source
is a scheme, and its map to the torsor is projective
by the graph construction. Since the torsor is not a
scheme, Theorem~\ref{ib:torsor-modification} forces
failure of flatness over the base or of geometric
integrality of the fibres, possibly both. This example
in \cite[end of \S5]{ib:torsors5} does not distinguish
which condition fails for a given blow-up.

\subsection{The direct image of a relatively ample line}

A second proof of the specialization step for a
projective modification produces a sheaf on the
target. Its rank and its failure to be a line
bundle carry different information.

\begin{lemma}
\label{ib:large-direct}
Over a noetherian affine scheme \(S\), let \(Y\)
be a separated algebraic space of finite type.
Let \(X\) be a flat scheme of finite type over \(S\),
\(f\colon X\to Y\) proper over \(Y\), and \(L\)
an \(f\)-ample invertible sheaf. For all sufficiently
large \(n\),
\[
     F=f_*L^n,\qquad f^*F\twoheadrightarrow L^n
\]
give a coherent \(S\)-flat sheaf with surjective
evaluation. Formation of \(F\) commutes with arbitrary
base change on \(S\). If \(Y/S\) is smooth of relative
dimension \(g\), then \(F\) has locally a resolution
of length at most \(g\) by finite free modules.
\end{lemma}

\begin{proof}
We follow \cite[Lemmas 4.2 and 4.4]{ib:polar-polish}
and \cite[\S5]{ib:torsors5}. See also the supplements
to Cohomology of Spaces and Perfect Complexes on
Spaces \cite[no.~2 in each]{ib:agpic}.
On finitely many affine \'etale charts covering \(Y\),
apply Serre's theorem \cite[2.2.1]{ib:ega31} to get
coherence, generation and vanishing of the positive
higher direct images with a common lower bound on
\(n\). The direct images agree on overlaps by flat
base change. Over such a chart \(V\), \(X_V\) is
a quasi-compact separated scheme and is flat over
\(S\), since \(X_V\to X\) is \'etale.

Use the ordered \v Cech complex \(C^\bullet\) of
\(L^n\) for a finite affine cover of \(X_V\). The
finite intersections are affine and the terms flat
over \(\OO(S)\), since the sheaf on each intersection
corresponds to a projective module over a flat
algebra. As \(V\) is affine, the complex is exact
in positive degrees. Write \(Z^j=\ker(C^j\to C^{j+1})\).
Starting at the last term, the exact sequences
\[
           0\longrightarrow Z^j\longrightarrow C^j
            \longrightarrow Z^{j+1}\longrightarrow0
            \qquad (j\geq0)
\]
make every \(Z^j\) flat over \(\OO(S)\) by descending
induction. They remain exact after any tensor product.
Thus \(Z^0=H^0(X_V,L^n)\) is flat over \(\OO(S)\)
and the tensor product computes the sections for
the pulled-back cover after any affine base change.
These identifications glue. Here \(f\) itself need
not be flat.

For the last assertion the same bound holds for
\emph{any} coherent \(S\)-flat module \(M\) on a
smooth \(Y/S\) over a locally noetherian base.
At a point of a chart write \(R\to B\) for the map
of local rings from the base. Begin a free resolution
over \(B\) with finite free terms. Its syzygies are
\(R\)-flat and reduction modulo \(\mathfrak m_R\)
preserves exactness. The fibre ring is regular local
of dimension at most \(g\). Its global dimension
bound \cite[Tag 00O7]{picard:Stacks} makes the
\(g\)-th syzygy free on the fibre. Hence this syzygy
is \(B\)-flat by \cite[11.3.10]{ib:egaiv3}, and so
free over the local ring. A zero syzygy needs no
criterion. For \(g=0\) apply the criterion to \(M\)
itself. The finite resolution spreads out around the
point. Compare \cite[Tags 00MP and 09PC]{picard:Stacks}
for the local and derived versions.

For a general module the length two on a surface
is attained. On \(\mathbf A^2_k\) take the structure
sheaf of the origin. Both differentials in the
Koszul resolution vanish after tensoring with its
residue field, so \(\operatorname{Tor}_2(k,k)=k\)
over the local ring \cite[Perfect Complexes on Spaces,
supplement, no.~2]{ib:agpic}.
\end{proof}

\paragraph{The virtual rank.}
Assume the hypotheses of part~2 of
Theorem~\ref{ib:torsor-modification} and suppose
that \(L\) is \(f\)-ample. First work over a
noetherian affine base and separate the open and
closed loci of fixed relative dimension of \(A\).
With \(Y=Q\), Lemma~\ref{ib:large-direct} gives \(F\)
of locally constant virtual rank, the alternating
sum of the ranks of the terms in a finite locally
free resolution. This sum is intrinsic since it is
the Euler characteristic after derived tensor product
with the residue field. It is one over the dense
isomorphism open and therefore one everywhere.

Let \(\eta\) be the generic point of \(Q_{\bar s}\).
In forming the fibre over \(\bar s\), the resolution
stays exact since \(F\) and all the syzygies are
flat over the base. After localization at \(\eta\)
its Euler rank is therefore the dimension of its
degree-zero cohomology. The base change just proved,
followed by flat localization, gives
\[
   \dim_{\kappa(\eta)}
   H^0(X_\eta,L^n|_{X_\eta})=1.
\]
We have used base change on \(S\) and then localization
on \(Q_{\bar s}\), without assuming arbitrary base
change on \(Q\). A nonzero section generates by
surjectivity of evaluation, so \(L^n|_{X_\eta}\) is
trivial. It is also ample. Thus \(X_\eta\) is
quasi-affine and proper over a field, hence finite
over that field. Its algebra of functions has dimension
one, so \(X_\eta=\Spec\kappa(\eta)\). Since \(X_{\bar s}\)
is integral, \(f_{\bar s}\) is birational.

For arbitrary affine \(S\) use the noetherian model in
the proof of part~2. Descend \(L\) too. One retains
relative ampleness by applying
\cite[8.10.5.2]{ib:egaiv3} and \cite[Tag 09MT]{picard:Stacks}
on the inverse images of finitely many affine \'etale
charts of \(Q_i\). These inverse images are schemes.
Choose \(n\) on this model. By Lemma~\ref{ib:large-direct}
the sheaf \(F_i\) pulls back to \(f_*L^n\), with
its local resolutions still exact. The virtual rank
on \(Q_i\) is constant on each connected fibre.
It descends to a locally constant function on the
base of the model, since \(Q_i\to S_i\) is open and
surjective and the rank loci have disjoint images.
The dense isomorphism open over \(S\) shows that the
function pulls back to one. Restrict \(S_i\) to its
open and closed rank-one locus. The preceding
calculation now gives fibrewise birationality already
on that model. When we start with part~1 and an
\(f\)-ample \(L\), the same restriction is available,
since the virtual rank over \(S\) can be read at the
generic points of the geometric fibres
\cite[\S6.1]{ib:modif-surface} and \cite[\S5]{ib:torsors5}.

\subsection{The finite subscheme on a surface}

The sheaf on a surface records more than its generic
rank. For smooth spectral surfaces, Su and Wang
\cite[Lemmas 3.22--3.23 and Remark 3.24, pp.~19--21]{ib:su-wang}
describe the moduli of torsion-free sheaves of rank
one by the Picard and Hilbert functors. They credit
Koll\'ar \cite[Lemma 6.13]{ib:kollar-complete} for
local freeness of the double dual. Their determinant
calculation separates the summands according to the
length \(d\) of the finite subscheme. For a fixed
Hilbert polynomial \(P\) of the sheaf, its determinant
has polynomial \(P+d\), since a line bundle restricted
to a scheme of length \(d\) has Euler characteristic
\(d\). See also Tome~I.A, Chapter~4, the proposition on the
ideal of maximal minors and its corollary on finite flat
splitting. We give the relative argument needed here
directly, including over a nonreduced base.

\begin{lemma}
\label{ib:surface-defect}
Let \(Y/S\) be a smooth algebraic space of relative
dimension two with geometrically integral fibres,
over a locally noetherian scheme \(S\). Let \(F\)
be coherent and flat over \(S\), with torsion-free
geometric fibres of rank one. There is a line bundle
\(D\) and a closed subspace \(Z\subset Y\), flat
over \(S\) with fibres of dimension at most zero,
such that
\[
  0\longrightarrow F\longrightarrow D
     \longrightarrow D\otimes\OO_Z\longrightarrow0.
\]
This sequence remains exact on every fibre. When
\(Y/S\) is proper, \(Z\) is finite locally free over
\(S\).
\end{lemma}

\begin{proof}
Use \cite[Lemma 4.3]{ib:polar-polish} and
\cite[Divisors on Spaces, supplement, no.~2]{ib:agpic}.
Write \(j\colon U\hookrightarrow Y\) for the locus
where \(F\) is a line bundle. Freeness on a fibre
lifts by the fibre criterion for flatness, since
\(F\) is \(S\)-flat. Thus \(U\) contains the points
of codimension at most one on each fibre. Indeed
the local rings there are fields or discrete valuation
rings. These assertions may be checked after field
extension and on \'etale charts.

Use the local resolutions of Lemma~\ref{ib:large-direct}
to form the alternating products of their determinant
lines. On \(U\) they identify canonically with \(F\)
by the determinant isomorphisms for short exact
sequences of bundles. At a point off \(U\), the
fibre local ring on a chart is regular of dimension
two. Lift two regular parameters. They form a regular
sequence on the chart by
\cite[11.3.8]{ib:egaiv3}. Thus every line bundle has
depth at least two there. Likewise one parameter,
regular on the torsion-free fibre of \(F\), lifts to
a nonzerodivisor on \(F\) by its \(S\)-flatness.
This gives depth at least one for \(F\).

On overlaps, apply extension across a complement of
depth at least two \cite[Tag 0E9I]{picard:Stacks}
to the Hom line between the local determinants.
The identifications on \(U\) and their inverses extend
uniquely. Their composites and the cocycle identity
hold by the same uniqueness. We obtain a line bundle
\(D\) on \(Y\). The depth-one assertion excludes any
associated point of \(F\) in the complement. Hence
\[
  F\hookrightarrow j_*(F|_U)=j_*(D|_U)=D.
\]
It also follows that \(D=F^{\vee\vee}\). Indeed
\(\mathcal{H}om(F,\OO_Y)=j_*\mathcal{H}om(F|_U,\OO_U)\)
by adjunction since \(\OO_Y=j_*\OO_U\). This last
direct image is \(D^\vee\). We have used no general
base change assertion for double duals.

On each geometric fibre the displayed map from
\(F\) is generically an isomorphism. Its kernel is
torsion and therefore zero. By
\cite[11.3.7]{ib:egaiv3} the cokernel is flat over
\(S\). Equivalently, on local rings its first Tor
over the base against the residue field vanishes by
fibrewise injectivity and flatness of \(D\), so use
\cite[Tag 00MK]{picard:Stacks}. Tensor with \(D^{-1}\)
to get the ideal of \(Z\). This gives flatness and
the dimension bound. For proper \(Y/S\), \(Z\)
is proper and quasi-finite, hence finite
\cite[Tag 0A4X]{picard:Stacks} and consequently finite
locally free.
\end{proof}

\paragraph{Equations by maximal minors.}
Here is another way to see the map to \(D\), following
\cite[\S4.1]{ib:modif-trait}. On a chart take a presentation
\[
  0\longrightarrow K\xrightarrow{\,u\,}E
     \longrightarrow F\longrightarrow0
\]
with \(E\) finite free. The first kernel is \(S\)-flat
and the presentation restricts to a presentation on
every fibre. Over the regular fibre local ring,
torsion-freeness gives depth at least one in positive
dimension. Thus the fibre module has projective
dimension at most one \cite[Tag 00O7]{picard:Stacks}.
Its first syzygy is free, so \(K\) is locally free by
\cite[11.3.10]{ib:egaiv3}.

Write \(r=\rk K\), so \(\rk E=r+1\). With a local
basis \(e_1,\ldots,e_r\) of \(K\), send \(v\in E\) to
\[
 \bigl(u(e_1)\wedge\cdots\wedge u(e_r)\wedge v\bigr)
       \otimes(e_1\wedge\cdots\wedge e_r)^{-1}
            \ \in\ \det E\otimes(\det K)^{-1}.
\]
It kills \(u(K)\). The change of basis factors
cancel. On the locus where \(F\) is a line, this
is the determinant identification for the sequence,
with the kernel factors first. Hence the map agrees
everywhere with the preceding inclusion by uniqueness
of extension into the line. In particular the ideal
of \(Z\) is locally generated by the maximal minors
of \(u\). This argument also explains why the bound
two for general coherent modules can be shortened
here.

One can check independence of the presentation
directly. Over a local ring, cancelling a unit entry
splits off an identity summand. Inserting that summand
first in the kernel and middle term leaves the formula
unchanged. The remaining minimal resolutions are
isomorphic by a comparison lifting the identity on
\(F\). Indeed comparisons in both directions are inverse
up to homotopy, hence inverse modulo the maximal
ideal, and Nakayama applies. An automorphism lifting
the identity is \(1+uh\) on \(E\) and \(1+hu\) on
\(K\), for \(h\colon E\to K\). The determinants
coincide by eliminating either off-diagonal block
of
\[
       \begin{pmatrix}1&u\\-h&1\end{pmatrix}.
\]
Thus the comparison on the determinant line is
independent of this choice.

\paragraph{The exceptional fibres.}
Return to an abelian surface torsor \(Q\) and a
projective \(f\) as in Theorem~\ref{ib:torsor-modification}.
We give the original splitting argument
\cite[Theorem 4.1]{ib:polar-polish}
\cite[More on Morphisms of Spaces, supplement, no.~3]{ib:agpic}.
Use the noetherian affine model just constructed,
where \(f_{\bar s}\) is birational for every \(\bar s\).
Take \(F=f_*L^n\) as above. It has torsion-free
geometric fibres of rank one. On such a fibre a
section killed by a nonzero function on an affine
open of the target vanishes over the locus where
the function is invertible. Its inverse image is
dense in the integral source fibre. A section of a
line bundle vanishing there is zero.

By Lemma~\ref{ib:surface-defect} we obtain a closed
subscheme \(Z\subset Q\) finite locally free over \(S\), with
\(F=D\otimes\mathcal I_Z\). For each geometric point
we have
\[
    Z_{\bar s}=\varnothing
       \quad\Longleftrightarrow\quad
    f_{\bar s}\text{ is an isomorphism}.
\]
Indeed an isomorphism makes \(F_{\bar s}\) invertible
and hence \(F\) invertible along the fibre, which
lies in \(U\) of the lemma. Conversely if \(Z_{\bar s}\)
is empty, evaluation gives a surjection
\(f_{\bar s}^*D_{\bar s}\to L_{\bar s}^n\)
of line bundles and thus an isomorphism. The
relatively ample line is trivial on every fibre
of \(f_{\bar s}\), so these proper fibres are finite.
A finite birational map with integral source onto
a smooth integral surface is an isomorphism.

Separate the open and closed loci where \(Z\) has
degree zero and where it has positive degree. On
the first, \(f\) is finite since all its geometric
fibres are finite. The map \(\OO_Q\to f_*\OO_X\)
is surjective by Nakayama applied on the base fibres.
Its target is \(S\)-flat because \(f\) is finite and
\(X\) is \(S\)-flat. The kernel thus has zero fibres
as well, and vanishes by Nakayama. Hence \(Q=X\)
up to isomorphism. In particular, over a local base
an isomorphism on the closed fibre suffices here.

On the positive-degree locus, \(Z\to S\) is finite
locally free surjective. The inclusion \(Z\to Q\)
gives \(Q_Z\simeq A_Z\). Over the affine base every
finite subset of \(A\) lies in an affine open
\cite[application of Corollary 3.8, p.~5-15]{ib:raynaud-descent}.
The same holds for \(A_Z\) by finiteness over \(A\).
Raynaud's Theorem 4.2 applies with \(Z\) for both
covers. Equivalently, every fibre of \(Q_Z\to Q\)
lies in an affine open of \(Q_Z\). In such an open
one takes the complement of the saturation of its
closed complement. This gives an invariant quasi-affine
neighbourhood of the fibre and the finite locally free
equivalence relation there has a scheme quotient
\cite[Lemma 68.10.3 and Tag 07S6]{picard:Stacks}.
Thus \(Q\) is a scheme also in this case. All these
conclusions pull back from the model. The splitting
scheme need not be \'etale.

For a concrete measure of the length, blow up an
ordinary point of a smooth surface over an algebraically
closed field and take \(L=\OO(-E)\) for the exceptional
divisor \(E\). In regular parameters \(x,y\), vanishing
to order \(n\) along \(E\) means membership in
\((x,y)^n\). Indeed the order in the maximal ideal is
the degree of the first nonzero homogeneous part.
In the chart \(y=xt\) this part, divided by the
corresponding power of \(x\), is a nonzero polynomial
in \(t\) at the generic point of \(E\). Regularity
off the centre suffices for regularity downstairs
by depth two. Thus the quotient at the centre has
length \(\sum_{i=0}^{n-1}(i+1)=n(n+1)/2\).
Already on a smooth threefold the ideal of a smooth
curve is torsion-free of rank one with double dual
\(\OO\) and quotient the structure sheaf of the curve,
by the same depth argument. In this dimension the
finite splitting construction can therefore fail.

Finally, the modification theorem concerns the
\emph{target} of the modification. To prove
schematicity of \(\Pic_{X/S}\) by a map from a
projective family \(Z\to X\), one would still have
to obtain a schematic \(\Pic_{Z/S}\) and, for example,
an affine pullback morphism of Picard spaces. These
are precisely the two steps distinguished in
\cite[relative Chow modification]{ib:scheme-notes}.
A change of base used to flatten \(Z\) leaves a
descent question over the original \(S\). Neither
the theorem nor the surface calculation settles
the general question of \S\ref{ib:variation-scheme}.

\section{Algebraization on formal curves}
\label{ib:formal-curves}

Let \(R\) be a complete noetherian local ring, with
maximal ideal \(\mathfrak m\) and residue field \(k\).
Write \(S=\Spec R\), \(R_n=R/\mathfrak m^{n+1}\) and
\(S_n=\Spec R_n\). Suppose we have an abelian scheme
\(A_n/S_n\) for each \(n\), with compatible identifications
under reduction. Can we recover a single abelian scheme
over \(S\)? A relatively ample invertible sheaf on each
\(A_n\) will do if the sheaves themselves are compatible.
There is no ample invertible sheaf in the data.

Grothendieck formulates a criterion in terms of normalized
curves in \cite[scan 31, folio 30]{ib:montpellier100}.
In (iii) the letter for the ring changes to \(A\). We read
\(R\), the base ring in the first line of the theorem.
The correction from finite algebras to integral quotients
is material. One takes a prime \(\mathfrak q\subset R\)
with \(\dim(R/\mathfrak q)=1\) and then normalizes
\(R/\mathfrak q\). Denote the resulting ring by
\(V_{\mathfrak q}\). It is finite over \(R/\mathfrak q\)
by excellence, local by henselianity and integrality of
the normalization, and complete by finiteness. Thus it is
a complete discrete valuation ring.

Throughout these two sections, algebraization of a proper
formal scheme means a proper scheme with an identification
of its completion with the given formal scheme. For an
abelian scheme the identification respects the group law.
Over a scheme proper over \(S\), completion is along the
inverse image of the closed point of \(S\).

\Needspace{8\baselineskip}
\begin{theorem}[Grothendieck's test on curves]
\label{ib:formal-curve-test}
For the formal abelian scheme \(\mathfrak A=(A_n)\) the
following conditions are equivalent.
\begin{enumerate}
\item There is an abelian scheme over \(S\) algebraizing
\(\mathfrak A\).
\item There is a proper surjection \(Y\to S\) and an abelian
scheme over \(Y\) algebraizing the formal pullback.
\item The pullback to \(\Spf V_{\mathfrak q}\) is
algebraizable for every prime \(\mathfrak q\) as above.
\item There is a finite unramified surjection \(P\to S\)
over which the pullback has a projective algebraization.
\end{enumerate}
In the third condition one may omit the primes in any
prescribed countable union of nowhere dense closed subsets
of \(S\).
\end{theorem}

The fourth condition is the intermediate assertion
\((\mathrm{ii}')\) on scan~33. The word \emph{net} there
means unramified. The last qualification in the theorem
comes from \emph{rares} in the corollary on scan~39. We
shall see its force in Example~\ref{ib:omit-component}.

We follow the argument on scans 31--39, worked out by
GPT-6 Astra in \cite[nos.~32--38]{ib:cote100-study}
and \cite[\S4]{ib:formal5}. The latter proof uses a
general theorem on algebraization after a proper surjection,
\cite[Proposition 7.1 and Remark 11.1]{ib:proper-descent}.
The proof below stays with schemes. It explains how the
closed immersions on scan~35 enter and why the nilpotent
part of the argument on scan~37 is needed even after one
has dealt with every curve.

\Needspace{10\baselineskip}
\subsection{Which closed sets can the curves miss?}

\begin{lemma}[The countable family on folio 36]
\label{ib:curve-avoid}
Let \(Z_i\) be a countable family of closed subsets of
\(S\). If their union contains every point whose closure
has dimension at most one, a finite subfamily covers \(S\).
\end{lemma}

\begin{proof}
It suffices to cover each of the finitely many generic
points. Suppose one is missed and replace \(R\) by the
quotient by its prime. We have a domain, and each
\(Z_i\) is now proper. In dimension zero this already
contradicts the assumption.

In positive dimension use Cohen's theorem
\cite[\(0_{\mathrm{IV}}\), 19.8.8(ii), pp.~111--113]{ib:egaiv1}.
There is a finite local injection
\[
  C=V[[x_1,\ldots,x_r]]\longrightarrow R
\]
with the same residue field, where \(V\) is a complete
discrete valuation ring with uniformizer \(\pi\).
Indeed in equal characteristic take a coefficient field
and a system of parameters, reserving one parameter
\(x_0\) to form \(V=k[[x_0]]\). In mixed characteristic
use a Cohen ring and extend \(p\) to a system of
parameters. In either case the parameter ideal is
\(\mathfrak m\)-primary. A basis modulo this ideal lifts to
generators by successive approximation and completeness.
Equality of dimensions gives injectivity.

The image of \(Z_i\) in \(\Spec C\) is closed and lies in
\(V(f_i)\) for some \(0\ne f_i\in C\). In fact a nonzero
element of a defining ideal in \(R\) satisfies a monic
equation over \(C\) of least degree. Its constant term
is nonzero, by cancellation, and belongs to the ideal.

For \(f\ne0\) in \(C\) consider the zeros of \(f\) on
\((\pi V)^r\). They form a closed set by uniform convergence.
They have empty interior. Here is the valuation argument of
\cite[\S1]{ib:curve-alternative}. On a proposed open ball
substitute
\[
 x_i=a_i+\pi^N y_i,\qquad a_i\in\pi V,\quad N\geq1.
\]
Translation is an automorphism of the complete local ring
of series, and scaling is injective. The resulting series
is nonzero. A nonzero series in one variable takes a
nonzero value at some \(\pi^b\). If \(c_j\) is its first
nonzero coefficient, any positive \(b>v_\pi(c_j)\) makes
the term \(c_j\pi^{bj}\) the unique term of least valuation.
In several variables first keep a nonzero coefficient of
the last variable nonzero by induction, then apply the same
argument in that variable. When \(r=0\) there is no zero.

For comparison, the division argument in
\cite[\S4]{ib:formal5} gives a bound as well. After the
substitution the coefficients tend to zero. For
\(g(z)=\sum b_jz^j\ne0\) with this property let \(m\)
be the last index of a coefficient of least valuation.
If \(m=0\), \(g\) has no zero in \(V\). For a zero
\(\alpha\in V\) write \(g=(z-\alpha)h\), with
\[
 h_j=\sum_{i>j}b_i\alpha^{i-j-1}.
\]
These coefficients tend to zero. The term \(b_m\)
determines the valuation of \(h_{m-1}\), and all later
coefficients have strictly greater valuation. Thus
division lowers the last index by one. This proves
Strassmann's bound of \(m\) zeros counted with multiplicity.

Baire's theorem on the complete metric space
\((\pi V)^r\) now gives \(a\) at which no \(f_i\) vanishes.
Equivalently, choose successively closed balls of decreasing
radii tending to zero, each inside the preceding ball and
missing the next zero set. Evaluation at \(a\) surjects
onto \(V\). A prime of \(R\) over its kernel has
one-dimensional closure by integrality and belongs to
none of the \(Z_i\). This contradicts the hypothesis.
\end{proof}

The countability is used in the choice of a whole series of
successive coefficients. Even a finite residue field causes
no difficulty. The point obtained is the generic point of
a curve. The closed point of \(S\) itself belongs to every
nonempty \(Z_i\).

\subsection{Reassembling the components}

We recall two comparisons from Grothendieck and Dieudonn\'e
\cite[III, 5.4.1 and 5.4.5]{ib:ega31}. Over a complete
noetherian local base, completion gives a bijection on maps
from a proper scheme to a separated scheme of finite type.
Also, a proper formal scheme with a formal invertible sheaf
ample on the closed fibre has a projective algebraization,
including the sheaf. In the first assertion the formal graph
is algebraized by coherent existence with proper support
(III, 5.1.4). Its projection to the source is an isomorphism,
as is seen on completing and using properness. If the formal
graph is \(j w\), with \(j\) its inclusion and \(w\) the
isomorphism onto the graph, it is the \emph{inverse} of this
projection that completes to \(w\). In the notation of
p.~157, line~4 of the proof on that page, read
\(\widehat{p\circ i}=w^{-1}\), since
\(\widehat p\circ j\) is the inverse on p.~156.
Then \(\widehat g=w\), as required by the concluding
graph identity. See also the comparison of III, 5.4.1
in \cite[supplement]{ib:curve-alternative}.
In the second assertion,
lift generators of a sufficiently high very ample power from
the closed fibre by III, 5.2.3. They give a formal closed
immersion into projective space, where the defining ideal
algebraizes. See also \cite[Tag 089A]{picard:Stacks}.

\Needspace{8\baselineskip}
\begin{lemma}[Algebraization from the reduced components]
\label{ib:formal-components}
Let \(\mathfrak X\) be a proper adic formal scheme over
\(\Spf R\). If its restriction to each reduced irreducible
component of \(S\) is algebraizable, then \(\mathfrak X\)
is algebraizable.
\end{lemma}

The first lemma on \cite[scan 35]{ib:montpellier100} has
reduced base and allows a nonflat family. The second lemma,
continued on scan~37, takes a smooth family across a
nilpotent thickening. We give both arguments. The correction
for a nonflat family is in \cite[no.~35]{ib:cote100-study}.
For the square-zero step we use the extension sheaves of
McQuillan \cite[Setup 6.1, Lemma 6.5 and Claim 6.6]{ib:mcq25},
in the case of schemes. This step also occurs in the proof
of \cite[Proposition 7.1]{ib:proper-descent}.

\begin{proof}
First suppose that a closed formal subscheme cut out by
a coherent square-zero ideal is the completion of a proper
\(R\)-scheme \(X\). The ideal is a coherent module on
\(\widehat X\). Write it as \(\widehat M\) by
\cite[III, 5.1.4]{ib:ega31}. We need to recover a square-zero
extension as an \(R\)-algebra. An extension of modules alone
would require an action of the quotient on the middle term.

Here are the local data, following
\cite[(6.5)--(6.15)]{ib:mcq25}. On an affine open with
ring \(B=P/I\), \(P=R[t_1,\ldots,t_s]\), write \(M\)
also for the corresponding \(B\)-module. Lift the images
of the variables to any proposed extension. Evaluation
on \(I\) then defines \(e:I/I^2\to M\). Conversely use
the algebra \(P\oplus M\) with square-zero second summand
and quotient by the pairs \((a,-e(a))\), \(a\in I\).
Changing the lifts changes \(e\) by the restriction of
a derivation of \(P\). Thus the sheaf of local isomorphism
classes of extensions inducing the identity on the kernel
and quotient is locally
\[
 \mathcal E=
 \operatorname{coker}\bigl(
 \operatorname{Hom}_B(\Omega_{P/R}\otimes_P B,M)
 \longrightarrow \operatorname{Hom}_B(I/I^2,M)\bigr)^\sim .
\]
The automorphism sheaf is the kernel, namely
\(\mathcal D=\mathcal{H}om_X(\Omega_{X/R},M)\).
The descriptions agree on changing the presentation
because they classify the same extensions and automorphisms.
Addition takes the fibre product over the quotient and
adds the two kernels. Multiplication by a local scalar
pushes out the kernel by that scalar.

Both sheaves are coherent. The same calculation after
completion uses the restricted series ring \(\widehat P\).
Evaluation there is continuous because the lifted variables
are in an adically complete \(R\)-algebra and the coefficients
of a restricted series tend to zero. On a formal affine the
extension is surjective on sections by vanishing of the first
cohomology of its coherent kernel. The conormal module and
the free module of continuous differentials are obtained by
completion from the displayed presentation. Flatness of
noetherian completion and finite presentation of the modules
therefore identify the formal sheaves with
\(\widehat{\mathcal E},\widehat{\mathcal D}\).

By coherent comparison the section of
\(\widehat{\mathcal E}\) prescribed by \(\mathfrak X\)
comes from a section of \(\mathcal E\).
On an affine cover choose representing extensions.
On the double intersections they are locally isomorphic
and the sheaf of isomorphisms is a \(\mathcal D\)-torsor.
These intersections are affine by separatedness, so choose
isomorphisms, taking the inverse in the opposite order.
On triples the discrepancy is a \(2\)-cocycle in
\(\mathcal D\). Indeed conjugation by an isomorphism of
extensions acts trivially on the derivations, and the two
ways of composing three isomorphisms give the cocycle
identity. Changing the choices adds a coboundary.

After completion this class vanishes, since we have
the global formal extension. By proper coherent comparison
\cite[III, 4.1.5]{ib:ega31}
\[
 H^i(X,\mathcal D)\ \xrightarrow{\ \sim\ }\
 H^i(\widehat X,\widehat{\mathcal D}).
\]
Here the groups on the left are finite modules over the
complete ring. Thus the obstruction vanishes already on
\(X\). A \(1\)-cochain corrects the gluing maps. The
difference between the completed gluing and the prescribed
one is now a class in \(H^1(\widehat X,\widehat{\mathcal D})\),
obtained by comparing on the formal affines. Correct by a
lift of this class with the appropriate sign. The residual
coboundary gives an isomorphism of extensions. Each affine
algebra constructed above is of finite type over \(R\), and
the glued scheme is proper since its nilpotent reduction
\(X\) is proper. This proves the square-zero assertion and
by iteration the assertion for a coherent nilpotent ideal.

Apply this first reduction to the ideal generated by the
nilradical of \(R\). It now suffices to treat reduced \(R\).
Separate one component from the others. If the defining
ideals of the two parts are \(I,J\), then \(I\cap J=0\).
The restrictions have proper algebraizations \(X',X''\)
by induction on the number of components. Over
\(R/(I+J)\) their specified formal identification
algebraizes by III, 5.4.1. Glue them along this closed
intersection. The pushout exists as a scheme and has
structure sheaf the fibre product of the two structure
sheaves over the intersection
\cite[Tags 0E25 and 0B7M]{picard:Stacks}.
The two maps into it are closed immersions. It is of
finite type by the affine fibre product description
(lift generators from both factors and add ideal
generators of the kernel of one projection). It is universally closed by
the finite closed cover. Its diagonal is closed too,
as is seen on the four closed products of the pieces.
On a mixed product it is the common intersection,
closed by separatedness and the closed immersions.
Thus the pushout is proper.

Completion is exact on the coherent modules in the
fibre product sequence. Consequently the completion has
structure sheaf
\[
 \OO_{\mathfrak X}/\mathcal K,\qquad
 \mathcal K=I\OO_{\mathfrak X}\cap J\OO_{\mathfrak X}.
\]
For a flat family \(\mathcal K=0\) by tensoring the
intersection sequence with a flat module. In general
\(\mathcal K^2=0\) since \(IJ=0\). The first part of the
proof restores precisely this missing ideal.
\end{proof}

For example put \(R=k[[x,y]]/(xy)\) and take the finite
scheme with ring \(R/(x-y)\). Each branch sees just \(k\)
and their common restriction is \(k\). The pushout
of the restrictions has ring \(k\). The actual ring
is \(k[x]/(x^2)\), and \(\mathcal K=(x)\). This is the
complete local form of the module example preceding
\cite[Tag 0D2I]{picard:Stacks}. Even in the flat argument
one must tensor the intersection sequence with the flat
formal coordinate rings \emph{before} reducing modulo
\(\mathfrak m^{n+1}\). See \cite[\S5 and its supplement]{ib:curve-alternative}.

\paragraph{The smooth lifting problem on folio 36.}
There is a shorter argument for the second lemma of scan~35
\cite[no.~36]{ib:cote100-study}. Write \(R_0'=R/J\)
with \(J^2=0\), and let \(X'\) be the smooth proper
algebraization over \(R_0'\). The problem now fixes the
extension of the base and requires flatness. Smoothness of \(X'\) follows from the
smooth system along the closed fibre, the local criterion
of flatness and properness. The sheaf
governing differences is
\[
 \mathcal T_{X'/R_0'}\otimes_{R_0'}J .
\]
Indeed smooth affine charts lift, on taking charts \'etale
over affine space and lifting that \'etale morphism. An isomorphism on an
overlap lifts by smoothness and affineness, and the
difference of two lifts is a derivation into the kernel
\(\OO_{X'}\otimes_{R_0'}J\). This formula for the
kernel uses flatness. The same triple and double
intersection calculation gives the obstruction in
\(H^2\), the action simply transitive on isomorphism
classes of lifts by \(H^1\), and automorphisms inducing
the identity by \(H^0\). Compare
\cite[Tag 08UZ]{picard:Stacks}. Proper comparison
identifies all three groups with their formal versions.
For the kernel use \(J/(J\cap\mathfrak m^{n+1})\).
Artin--Rees gives cofinality with the \(J\)-module's
adic filtration. Equality at each index need not hold.
Thus the formal lift kills the obstruction and specifies
which algebraic lift to take. No polarization has been
lifted in this argument.

\subsection{The polarizations on folio 32}

There are two reasons for passing from invertible sheaves
to homomorphisms. The geometric classes of polarizations
are countable, and a lift of a homomorphism, when it exists,
is unique over a nilpotent thickening. We need the ideal of
the lifting locus, even if ultimately we use only its image
as a closed set.

\Needspace{7\baselineskip}
\begin{lemma}[Lifting a polarization]
\label{ib:polar-lift}
There is a countable family of finite unramified schemes
\(P_\alpha\) over \(S\) parametrizing formal lifts of
geometric closed-fibre polarizations of \(\mathfrak A\).
Each carries a projective algebraization of the pullback.
\end{lemma}

\begin{proof}
Use \cite[scan 33]{ib:montpellier100},
\cite[no.~34]{ib:cote100-study} and
\cite[\S\S2--3]{ib:curve-alternative}. The map
\(L\mapsto\varphi_L\), where
\(\varphi_L(a)=[t_a^*L\otimes L^{-1}]\), identifies
geometric N\'eron--Severi classes with a subgroup of
\(\operatorname{Hom}(A_{\bar k},A_{\bar k}^{\vee})\).
The former group has finite rank and is free by
Milne \cite[Corollary 12.8]{ib:milne-storrs}.

At level \(n\) the homomorphisms \(A_n\to A_n^\vee\)
are represented by an unramified algebraic space locally
of finite presentation. Indeed the functor of morphisms
has a representation by \cite[Tag 0D1C]{picard:Stacks}
using the open of the Hilbert space consisting of graphs.
Preservation of zero and addition are closed conditions.
For equality of two morphisms here, the equalizer on the
source is closed and the source is proper flat of finite
presentation. Equivalently compare their graphs in the
separated Hilbert space of the proper product.
To see the infinitesimal assertion, the difference of two
lifts over a square-zero test takes values in the Lie
algebra of the target tensored with the ideal. On the
source this is pulled back from the base. Its global
sections over an affine test are constant along the fibres
by cohomological flatness in degree zero and base change.
Evaluation at zero kills the difference. This includes
nonreduced tests.

Choose one representative \(\lambda_0\) of each Galois
orbit of geometric polarizations. Its residue field
\(k_\alpha/k\) in the Hom space is finite separable by
unramifiedness. Take the finite \'etale local lift
\(R_\alpha/R\). Over \(R_\alpha/\mathfrak m^{n+1}R_\alpha\)
the open local part at this rational point is a closed
subscheme of the base. To see this, the geometric fibre
is discrete and reduced. The chosen rational point
is open in it over \(k_\alpha\), and open subspaces
lift uniquely through a nilpotent thickening. This
one is a scheme since it is a nilpotent thickening
of an affine scheme \cite[Tag 05ZR]{picard:Stacks}.
Its local algebra is finite over the Artinian base,
with residue field \(k_\alpha\), and hence generated
as a module by \(1\), by Nakayama.

The resulting ideals are compatible under reduction.
Their inverse limit \(I_\alpha\subset R_\alpha\)
has exactly these images, since the maps of ideals
are surjective and \(R_\alpha\) is complete. Put
\[
 P_\alpha=\Spec(R_\alpha/I_\alpha).
\]
For a complete noetherian local test with the indicated
residue map, lifting at every level amounts to killing
this ideal. Indeed the residue map first lifts uniquely
on the finite \'etale ring. At each Artinian quotient
one uses the local part just constructed, going far
enough in the system on \(R\) to define the test. Passing
to the limit gives the claim.

On \(P_\alpha\) there is therefore a compatible
homomorphism \(\lambda\) to the formal dual. Pull
the normalized Poincar\'e sheaf back by \((1,\lambda)\).
On the geometric closed fibre write \(\lambda_0=\varphi_L\)
with \(L\) ample. The pullback there, up to a constant
factor, is
\[
 [2]^*L\otimes L^{-2}\simeq L\otimes[-1]^*L.
\]
Indeed the bundle on the square before diagonal
restriction is \(m^*L\otimes p_1^*L^{-1}\otimes
p_2^*L^{-1}\), with \(m\) addition, and the last
identity is the theorem of the cube. This gives
twice the ample class, even in characteristic two.
The class itself need not have a representative
over its field of definition
\cite[Remark 13.2]{ib:milne-storrs}.
By III, 5.4.5 of \cite{ib:ega31} the pullback
algebraizes projectively.
\end{proof}

We use the following observations in passing between
formal and algebraic families.

\paragraph{The group structure.}
On any proper algebraization of a formal abelian
scheme the zero, inverse and addition algebraize by
\cite[III, 5.4.1]{ib:ega31}, applied also to products.
The identities follow by injectivity of the comparison.
Flatness at the closed fibre follows from flatness
on all Artinian levels by the local criterion, and
smoothness there from smoothness of that fibre.
The complement of the smooth locus has closed image
missing the closed point and is therefore empty.
By semicontinuity the dimension of \(H^0(\OO)\) on
the fibres is everywhere at most its value \(1\) on
the closed fibre. It is at least one by the section,
and unchanged under extension of the residue field.
Thus all geometric fibres are connected. This gives an
abelian scheme.

\paragraph{Norms on the closed fibre.}
If \(B/R\) is finite free of positive rank and \(L\)
is an invertible sheaf on \(\mathfrak X_B\) ample on
the closed fibre, take its norm along the projection \(p\),
level by level. Locally it is given by the determinant
of multiplication by transition units, or globally by
\[
  \det(p_*L)\otimes\det(p_*\OO)^{-1}.
\]
It commutes with base change. To see ampleness after
taking the norm, split the closed fibre algebra over
\(\bar k\) into Artin local factors. In a composition
series of one factor, multiplication by a unit acts on
each graded piece by the residue unit. Thus the norm
is the tensor product of the residue bundles to powers
the lengths of the factors. All these bundles are ample.
This is the norm calculation in
\cite[nos.~32 and 114]{ib:cote100-study} and
\cite[\S6]{ib:curve-alternative}. It allows ramification
and inseparable residue extensions.

\begin{proof}[Proof of Theorem~\ref{ib:formal-curve-test}]
Condition 1 gives 2 with \(Y=S\). Assume 2, put
\(V=V_{\mathfrak q}\) and take a closed point of the
generic fibre of \(Y_V\). Its residue field is finite
over \(\operatorname{Frac}V\). The normalization \(V'\)
in this extension is a finite free local extension of
\(V\), again a complete discrete valuation ring.
Properness gives a morphism \(\Spec V'\to Y_V\).
The algebraic abelian scheme obtained there is
projective. Indeed an affine neighbourhood of zero
over the closed point meets every fibre, and on this
normal local base Bosch, L\"utkebohmert and Raynaud
\cite[\S6.6, Theorem 2(d)]{picard:BLR} give
quasi-projectivity. Use properness. Norm an ample
line bundle on the completion down to the formal
family over \(V\). Existence and the group argument
above give 3.

Now assume 3 with the stated omissions. The projective
algebraization on each tested trait supplies a polarization.
Choose an embedding of the residue field into \(\bar k\).
The special polarization corresponds to a point of the
closed Hom space, with residue field contained in the
residue field of the trait. Lemma~\ref{ib:polar-lift}
therefore gives a map of this trait to a \(P_\alpha\).
Equivalently one can first make a finite residue extension
to agree with a chosen geometric representative. In either
case \(\mathfrak q\) is in the image of \(P_\alpha\).
The closed point is in one of the images too, since an
abelian variety over a field admits a polarization.

Apply Lemma~\ref{ib:curve-avoid} to these closed images
together with the exceptional sets. In the finite
subcover each generic point of a component must occur
in an image of a \(P_\alpha\), since a nowhere dense
closed set contains no such point. Hence the selected
images alone cover \(S\). Their sources in disjoint union
give 4. In dimension zero the same argument needs just the
closed point.

Finally assume 4. Lift a finite Galois extension of \(k\)
splitting the residue fields of the finite unramified cover
to a finite \'etale local extension \(R'/R\). Each local
factor of the resulting cover is a closed immersion into
\(\Spec R'\), by Nakayama as above. Each reduced component
of \(\Spec R'\) lies in one of them, first at its generic
point and then scheme-theoretically by reducedness. Thus
\(\mathfrak A_{R'}\) is projectively algebraizable on each
reduced component. Lemma~\ref{ib:formal-components} and
the group argument give an abelian scheme \(A'/R'\).

The formal descent isomorphisms and their cocycle
algebraize by proper comparison. The double and triple
tensor products of \(R'\) over \(R\) are finite over \(R\)
and complete. By Raynaud
\cite[application of Corollary 3.8, p.~5-15,
and Theorem 4.1]{ib:raynaud-descent} the descent is
effective in schemes. Indeed each orbit is finite, and
every finite subset of \(A'\) is contained in an affine
open since \(\Spec R'\) is affine. The descended group
has the prescribed completion by faithfully flat descent
at every level. This proves 1.
\end{proof}

\subsection{The conductor and the descent datum}

There is a second way to finish the curve argument.
It is useful when the normalization is already known.
Here we give the proof of \cite[\S\S3--5 and
supplement]{ib:curve-alternative}, keeping the comparison
over the conductor before reduction to Artin rings.

Over a normal complete local domain the finite collection
of lifting loci above gives a projective algebraization
directly. In fact one locus contains the generic point
in its image. Its coefficient ring \(R_\alpha\)
is a normal local domain, finite \'etale over \(R\).
An ideal cutting out a closed subset dominating \(\Spec R\)
in this finite integral extension must vanish, by the
contraction argument of Lemma~\ref{ib:curve-avoid}.
Take the norm of the resulting ample formal bundle.
In terms of polarizations this amounts to taking the sum
of all the conjugates after a Galois extension. It is
important that these conjugates now lift.

Pass to a reduced complete local ring \(R\) using the
nilpotent argument. The finite normalization \(B\) is a
product of normal complete local domains. The curve test
passes to them. Indeed a one-dimensional integral quotient
of a factor is finite over the quotient by its contracted
prime, also of dimension one. On normalizing, the map
between the resulting traits is finite. Thus an
algebraization on the trait from \(R\) pulls back to
one on the trait from \(B\). We can use the full curve test here since
Lemma~\ref{ib:curve-avoid} already removes the exceptional
sets at the stage of the finite cover.

Let \(I\) be the conductor. The ring square is
\[
 R=B\times_{B/I} R/I.
\]
If \(B\ne R\), then \(\dim(R/I)<\dim R\), by clearing
denominators on a finite set of generators of \(B\).
Use induction on dimension over \(R/I\), including the
nilpotent step there. The projective algebraization over
\(B\) and the proper one over \(R/I\) agree over \(B/I\)
by III, 5.4.1. Pinch the first along its closed restriction
to \(B/I\), mapping that restriction finitely to the second.
The pinching is a scheme by Ferrand's construction
\cite[Theorem 5.4]{ib:ferrand} and
\cite[Tag 0E25]{picard:Stacks}. The relevant finite sets
lie in affine opens by projectivity over the affine
normalization.

More explicitly, on matching affine opens take the fibre
product of the two flat algebras over their common restriction.
The result is flat and recovers the algebras by base change
\cite[Tag 0D2I]{picard:Stacks}. These identifications glue
and commute with products by Temkin and Tyomkin
\cite[Theorem 6.3.2]{ib:tt16}. The same theorem gives
smoothness and finite presentation, and their Theorems
6.3.5 and 6.4.1 give finiteness of the map from the
normalization side and separatedness of the result.
That finite map is surjective, so properness follows by
universal closedness. On the formal side tensor
\[
 0\longrightarrow R\longrightarrow B\oplus R/I
   \longrightarrow B/I\longrightarrow0
\]
with each flat coordinate ring of a formal affine open.
The tensors with these finite modules are complete.
The resulting exact sequence identifies its ring with
the same fibre product of the completed pieces. These
identifications agree on overlaps by the universal
property. This compares the two formal schemes before
passing to any Artinian quotient.

The conductor retains data one can lose by trying to
descend just from the normalization. For instance, for
\(R=\CC[[t^3,t^4]]\subset B=\CC[[t]]\), let
\(x=t\otimes1,\ y=1\otimes t\) in \(B\otimes_R B\).
Then \(x^3=y^3,\ x^4=y^4\), so
\[
 y^3(x-y)=0,\qquad x^5-y^5=y^3(x-y)(x+y)=0 .
\]
But \(t^5\notin R\), since \(5\) is absent from the
semigroup generated by \(3,4\). Modulo \(t^6\) the image
of \(R\) has basis \(1,t^3,t^4\). The conductor square
therefore detects the extra term. In
\cite[no.~71]{ib:cote100-study} the Legendre curve
\[
  v^2=u(u-1)(u-\lambda),\qquad \lambda=3+t^5
\]
has equal pullbacks and hence the identity descent datum
over the double product. The function
\(j(\lambda)=256(1-\lambda+\lambda^2)^3/
(\lambda^2(1-\lambda)^2)\) has
\(j'(3)/j(3)=15/7-2/3-1\ne0\).
Thus its value has a nonzero term of order five, and
the elliptic curve with this datum cannot descend.
See also \cite[Example 1.4 and Remark 11.1]{ib:proper-descent}.
The datum in Theorem~\ref{ib:formal-curve-test} already
includes the formal object on the base.

This distinction also separates two questions on
scans~25 and~27. For homomorphisms between two given
abelian schemes, or between two given Barsotti--Tate
groups, a proper map over a noetherian base with
injective structure map suffices for the equalizer.
See Tome~II.A, \S\S5.13.5--6. For effectivity of
arbitrary descent data on abelian schemes, on every
open of the base, one needs the equalizer on functions
itself \cite[Corollary 1.3]{ib:proper-descent}.
The marked local families in Tome~II.A, \S5.13.6, come
with compatible identifications under generization.
There the base is reduced and locally noetherian and
locally admits a finite surjection from a geometrically
unibranch scheme. The extension problem on scans~3--4
starts with still different data, an abelian scheme on
an open and a Barsotti--Tate group on the base, matched
over the open. See Tome~II.A, \S6.1.

\Needspace{11\baselineskip}
\subsection{The exceptional sets on folio 30}

\begin{example}[Omitting a whole component]
\label{ib:omit-component}
The word \emph{rares} on scan~39 cannot simply be dropped
from the qualification to Theorem~\ref{ib:formal-curve-test}.
Even over a trait there are formal abelian schemes that
are not algebraizable.
\end{example}

\begin{proof}
Take the example in \cite[no.~33]{ib:cote100-study}.
We recall precisely the Serre--Tate calculation it uses.
For an ordinary abelian variety \(A_0\) over an
algebraically closed field \(k\) of characteristic \(p>0\),
put \(T=T_p A_0(k)\), \(T'=T_p A_0^\vee(k)\).
On a local Artin base \(C\) with residue field \(k\),
a deformation with fixed special fibre corresponds to
a bilinear pairing
\[
 q:T\times T'\longrightarrow 1+\mathfrak m_C
\]
in multiplicative notation. In Katz
\cite[Theorem 2.1, pp.~148--158]{picard:Katz} the
connected term of the deformed divisible group is the
formal torus \(\Hom_{\ZZ_p}(T',\widehat{\mathbf G}_m)\).
At level \(p^a\) it is \(\Hom(T'/p^aT',\mu_{p^a})\).
The quotient is the constant \'etale part
\(T\otimes_{\ZZ_p}(\QQ_p/\ZZ_p)\). The extension
is the pushout of the sequence with kernel \(T\) and
middle term \(T\otimes_{\ZZ_p}\QQ_p\) along the map
\(u\mapsto q(u,-)\) into the formal torus
\cite[pp.~150--152]{picard:Katz}.
For a map to lift, pushing the first extension forward
must give the same class as pulling the second back.
Duality transposes \(q\), by the Weil pairing calculation
of Katz, Lemma 2.2 and formula 2.3. Thus for a polarization
\(F:T\to T'\) of the closed fibre the condition is
\[
 q(u,Fv)=q(v,Fu).
\]
Here \(F\) denotes the induced map on the \'etale modules.
These formulas pass to the inverse limit over \(R_n\).

Take \(p=5\), \(k=\overline{\mathbf F}_5\),
\(R=k[[t]]\), and \(A_0=E^2\) for an ordinary elliptic
curve. Use the product principal polarization to choose
bases, and prescribe
\[
 (q_{ij})=\begin{pmatrix}1+t&1+t^2\\1+t^3&1+t^4\end{pmatrix}.
\]
The four entries are multiplicatively independent over
\(\ZZ_5\). For a relation with exponents \(a_i\),
logarithmic differentiation gives
\[
 \sum_{i=1}^{4}\bar a_i\,\frac{i t^{i-1}}{1+t^i}=0.
\]
This follows already from reducing the exponents modulo
five, since the remaining fifth powers have derivative zero.
The simple poles at primitive eighth, sixth and fourth
roots of unity successively give
\(\bar a_4=\bar a_3=\bar a_2=0\). Then \(\bar a_1=0\).
Divide the exponents by five using injectivity of Frobenius
in \(k[[t]]\) and repeat.

For \(F=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\)
the lifting relation would give
\[
 q_{11}^{b}q_{12}^{d}=q_{21}^{a}q_{22}^{c}.
\]
Independence forces \(F=0\), whereas an isogeny induces an
isomorphism after tensoring with \(\QQ_5\). An algebraization
over this normal trait would be projective and give a
lifting polarization. Excluding the closed set \(S\) would
leave this family with no curves to test.
\end{proof}

\Needspace{11\baselineskip}
\subsection{Forgetting the origin}

\begin{corollary}[The para-abelian case]
\label{ib:formal-no-origin}
Let \(\mathfrak X/\Spf R\) be proper and flat with
geometric closed fibre isomorphic to an abelian variety.
The following are equivalent.
\begin{enumerate}
\item \(\mathfrak X\) is algebraizable as a scheme.
\item It is algebraizable after a proper surjection onto \(S\).
\item It is algebraizable over all \(\Spf V_{\mathfrak q}\)
of Theorem~\ref{ib:formal-curve-test}.
\item It is algebraizable after a finite unramified
surjection onto \(S\).
\item After a finite \'etale surjection onto \(S\)
it is algebraizable over each reduced irreducible
component of the covering scheme.
\end{enumerate}
\end{corollary}

\begin{proof}
These are the conditions of
\cite[scans 41 and 43, first note]{ib:montpellier100},
with projectivity omitted as proposed on scan~43.
See \cite[nos.~41 and 73]{ib:cote100-study}
and \cite[\S4]{ib:formal5}. Condition~1 implies the
others, 4 implies 2, and 5 implies 2 by
Lemma~\ref{ib:formal-components} on the complete local
factors. It remains to deduce 1 from either 2 or 3.

Each Artin level is smooth by flatness and geometric
smoothness of the closed fibre. A nonempty smooth variety
has a point over a finite separable extension of the
ground field, as is seen on an \'etale chart over affine
space after extension to a separable closure. Lift the
extension to a finite \'etale local \(R'/R\). Smoothness
lifts this point compatibly over all the Artin quotients.
Each level becomes an abelian scheme with the chosen
origin by Laurent and Schr\"oer
\cite[Proposition 4.3]{picard:LaurentSchroer}. The
uniqueness in their proposition gives compatibility.

Under 3 the same curve test holds over \(R'\) by the
finite extension argument above. Over each normalized
trait the origin and operations algebraize on the
given proper model by the group argument. Under 2
one can likewise algebraize the operations over the
pulled-back proper cover. Indeed the cover, the model
and its products over the cover are proper over
\(\Spec R'\), so III, 5.4.1 applies over \(R'\).
Equality of the two structure maps after completion
ensures that each resulting morphism is over the cover.
Flatness and smoothness hold along the inverse image of
the closed point by the local criterion applied to the
successive base thickenings. The bad locus has proper
image over \(\Spec R'\) missing the closed point.
Semicontinuity gives geometric connectedness as before.

In either case Theorem~\ref{ib:formal-curve-test}
algebraizes \(\mathfrak X_{R'}\) to an abelian scheme.
Use the finite \'etale descent argument at the end of
that proof on the \emph{underlying scheme}. The
isomorphisms are the ones coming from \(\mathfrak X\).
They need not preserve the temporary origin. This gives
the required algebraization over \(R\).
\end{proof}

\section{Where a projective algebraization exists}
\label{ib:proj-where}

On \cite[scan~41, folio~40]{ib:montpellier100} the
homomorphism to a dual abelian scheme disappears. What
can replace it for an arbitrary proper flat formal scheme
\(\mathfrak X\) over \(\Spf R\)? Grothendieck takes the
ample part of the N\'eron--Severi group. In the margin he
points out the difficulty. Even a polarization need not
give an invertible sheaf over its field of definition.
He considers changing the covers in (iii) and (iv) to
finite flat covers when the special Picard group is
nonsmooth. The words immediately before the reference
to (iii) and (iv) are uncertain.

There are two bases over which one can take a cover.
Fix a class on the closed fibre. It may lift only over
a proper closed subscheme of a finite \'etale extension
of the base. It is over this \emph{closed subscheme}
that a finite flat cover will supply the line bundle.
Taking its norm there preserves ampleness. Asking for
a single finite flat cover of the original base in (iii)
would force projectivity on that base itself.

Write \(S=\Spec R\) for the spectrum of a complete
noetherian local ring, with maximal ideal \(\mathfrak m\)
and residue field \(k\). Write \(S_n=\Spec R_n\),
\(R_n=R/\mathfrak m^{n+1}\) and \(X_n=\mathfrak X_{S_n}\).
We retain the two hypotheses in the body of the remark,
\[
 H^0(X_0,\OO_{X_0})=k,\qquad
 G_n=\Pic^0_{X_n/S_n}\ \text{flat over }S_n
                       \quad(n\geq0).
\]
Here \(G_n\) is the open and closed part of the Picard
scheme above the neutral component of its special fibre,
with its full scheme structure. In particular these groups
are compatible under reduction.

\Needspace{8\baselineskip}
\begin{theorem}[Projectivity over the components]
\label{ib:projective-tests}
Under these hypotheses on the proper flat formal scheme
\(\mathfrak X\), the following conditions are equivalent.
\begin{enumerate}
\item Some proper surjection \(Y\to S\) gives a projective
algebraization of the formal pullback over \(Y\).
\item There is a projective algebraization on the
normalization of every reduced integral closed subscheme
of \(S\) of dimension at most one.
\item Some finite unramified surjection \(P\to S\) gives
a projective algebraization of the formal pullback.
\item There is a finite \'etale surjection \(S'\to S\)
over each of whose reduced irreducible components the
formal pullback has a projective algebraization.
\end{enumerate}
For any \(S'\) as in 4 the whole formal pullback to \(S'\)
has a proper algebraization by a scheme.
\end{theorem}

We give the proof of \cite[nos.~39 and 114]{ib:cote100-study}
with the finite flat construction made at each Artin
level. Compare Corollary~8.2 of \cite{ib:proper-descent}
for the application to a family obtained by descent.
Condition~2 includes the closed point. For a closed
subscheme as in (ii) on the manuscript page the
normalization of its reduction is the disjoint union
of the normalizations just used.

\subsection{Which identity component?}

For \(f_n:X_n\to S_n\), the map
\(\OO_{S_n}\to f_{n*}\OO_{X_n}\) is an isomorphism
universally. Indeed \(k\to H^0(X_0,\OO_{X_0})\)
is an isomorphism also after extending \(k\).
In a finite free complex computing cohomology and
base change over \(R_n\), cancel all unit entries in the
differentials. The terms of negative degree are now
zero and the term of degree zero has rank one. The
cocycle \(1\) generates it by Nakayama's lemma. Hence the
outgoing differential vanishes. See also
\cite[Tag 0E6B]{picard:Stacks}. Thus the fppf Picard
functor \(D_n=\Pic_{X_n/S_n}\) is an algebraic space
locally of finite presentation
\cite[Tags 0D2C and 0DNI]{picard:Stacks}. Its reduction
modulo \(\mathfrak m\) is the Picard scheme of \(X_0/k\)
by Theorem~\ref{ib:raynaud-pullback} with the identity
surjection. A nilpotent thickening of a scheme in
algebraic spaces is a scheme
\cite[Tag 05ZR]{picard:Stacks}. The same underlying
open and closed set therefore defines \(G_n\) at all
levels. It is a subgroup, since multiplication and
inversion preserve it on the special fibre.

The parenthesis on scan~41 suggests smoothness of
\(G_0\) as an example giving flatness. This works
when \(G_0\) is proper, and more generally when the
smooth geometric identity group has no additive
subgroup \(\mathbf G_a\), by
Theorem~\ref{ib:smooth-density} applied to each \(X_n\).
Smoothness alone leaves room for the family of
Theorem~\ref{ib:double-pic}. Complete it at \(o\).
Here \(H^0(X_0,\OO)=\mathbf C\) and
\[
  G_0=E\times\mathbf G_a,\qquad
  G_1=E_{\mathbf C[u]/u^2}\times_{\mathbf C[u]/u^2}
                   \Spec\mathbf C[u,z]/(u^2,uz).
\]
On a flat module over \(\mathbf C[u]/u^2\) the
annihilator of \(u\) equals the image of multiplication
by \(u\), by tensoring the inclusion of \((u)\).
The class of \(z\) violates this equality already on
the second factor, hence also on the product, by
restriction to the zero section of \(E\). This family
is projective. It is the proposed test for the
\emph{hypothesis} that needs the qualification.

\subsection{From a class to a line}

By Proposition~\ref{ib:num-quotient} the sheaf
\(N_n=D_n/G_n\) is a separated unramified scheme
locally of finite presentation over \(S_n\), and
\(D_n\to N_n\) is a torsor under \(G_n\). Its formation
commutes with reduction, by the sheaf quotient.
The geometric points of \(N_0\) give the full group
\(\NS(X_{\bar k})\), including torsion. We keep the
quotient by algebraic equivalence here. As in
\S\ref{ib:ample-classes} one can pass further to
numerical equivalence. By the geometric argument in
Proposition~\ref{ib:ample-locus}, ampleness is constant
even on these larger classes. Indeed if one representative
is ample, the geometric fibre is projective, which is
the projectivity needed for that argument.
Thus one can take the open and closed part \(N_n^+\)
over the ample points of \(N_0\).

\Needspace{8\baselineskip}
\begin{lemma}[An ample multiple]
\label{ib:ample-multiple}
Suppose \(\alpha_n\in N_n^+(S_n)\) are compatible.
There is an invertible sheaf \(L\) on \(\mathfrak X\)
and a single integer \(r>0\) such that at every level
\(L_n\) has class \(r\alpha_n\). In particular \(L_0\)
is ample.
\end{lemma}

\begin{proof}
The first step in \cite[no.~114]{ib:cote100-study}
is to find Picard classes, still without requiring
a representing invertible sheaf. Form the pullbacks
\[
          T_n=S_n\times_{\alpha_n,N_n}D_n .
\]
They are compatible flat \(G_n\)-torsors. They are
of finite type, since the special torsor is of finite
type and the thickenings have the same topology.
In particular \(T_0\) has a closed point \(t\) with
residue field finite over \(k\).

The local ring of \(T_0\) at \(t\) is Cohen--Macaulay.
Indeed after extension to \(\bar k\) the torsor has a
point, so becomes a group scheme. Its Cohen--Macaulay
locus is dense open
\cite[\S10.130, Lemma 10.130.3]{picard:Stacks}.
It contains a closed point and hence, by translation,
all closed points. The complement must be empty.
One can descend this argument at \(t\) directly.
Any system of parameters at \(t\) stays a system of
parameters at a point above \(t\). The field extension
is algebraic. The map on local rings is flat, giving
going down. Incomparability for the integral extension
before localization gives the reverse dimension bound.
Regularity of the sequence descends by faithful
flatness.

Write \(C_n=\OO_{T_n,t}\). Lift a system of parameters
\(c_{1,0},\ldots,c_{d,0}\) successively to compatible
elements \(c_{i,n}\in C_n\). These lifts exist by the
surjections on local rings. Put
\[
             B_n=C_n/(c_{1,n},\ldots,c_{d,n}).
\]
Each \(B_n\) is flat over \(R_n\). Indeed the sequence
is regular modulo \(\mathfrak m\). For one element,
multiplication is injective on the graded pieces for
the \(\mathfrak m\)-adic filtration by flatness of
\(C_n\) and regularity on \(C_0\). The same proof after
tensoring with any finite length \(R_n\)-module, using
a composition series, gives flatness of the quotient
by the Tor sequence. Iterate this argument, as in
\cite[Tag 00MG]{picard:Stacks}.

The ring \(B_0\) has finite positive dimension over
\(k\), since it is Artinian local with finite residue
field extension. A basis lifts to generators of \(B_n\)
by nilpotence, and these give a basis by flatness.
Moreover \(B_{n+1}\otimes R_n=B_n\), with tensor product
over \(R_{n+1}\). Lifting bases compatibly shows that
\(B=\varprojlim B_n\) is a finite free local \(R\)-algebra
of positive rank with these reductions. The morphisms
\(\Spec B_n\to T_n\) provide compatible Picard classes
\(\beta_n\) over \(B_n\) lifting \(\alpha_n\). No
smoothness of the torsor has entered.

We next represent the classes by lines. Put
\(V_n=\Spec B_n\), \(W_n=X_n\times_{S_n}V_n\). The
obstruction sequence is the one in Kleiman
\cite[Remark 2.11]{ib:kleiman},
\[
 0\longrightarrow\Pic(V_n)\longrightarrow\Pic(W_n)
 \longrightarrow D_n(V_n)
 \xrightarrow{\ \partial\ }H^2_{\mathrm{\acute et}}(V_n,\mathbf G_m).
\]
Indeed the Picard gerbe is smooth, so its sections
exist \'etale locally, as in
Section~\ref{ib:variation-powers}. Two representatives
of a class differ by a line from the base, by descent
of their sheaf of isomorphisms, a torsor under base
units. Thus the fppf sheaf on these tests gives the
\'etale sheaf \(R^1 f_*\mathbf G_m\) for \(f:W_n\to V_n\).
The low degree terms of Leray give the sequence since
\(f_*\mathbf G_m=\mathbf G_m\).

All the groups at the right identify by restriction
with \(H^2_{\mathrm{\acute et}}(\kappa(t),\mathbf G_m)\).
In fact a square-zero ideal \(J\) leaves the small
\'etale site unchanged and has kernel \(1+J\simeq J\)
on units. This quasi-coherent sheaf has no higher
cohomology on an affine scheme. Filter the nilradical
by its powers \cite[\S59.45]{picard:Stacks}. The
\(\partial\beta_n\) therefore give one class. It
vanishes over a finite separable extension of
\(\kappa(t)\), for instance by taking an \'etale
neighbourhood representing the residue Picard class.
Lift this extension to a finite \'etale local
\(B'/B\) \cite[Tag 04GK]{picard:Stacks}. Over
\(B'_n=B'\otimes_R R_n\) we obtain lines \(M_n\).
They admit successive identifications under reduction,
since the Picard groups of the local rings \(B'_n\)
vanish. Choose these identifications. They give a
formal invertible sheaf.

Finally take the norm from \(B'\) to \(R\), as in
Section~\ref{ib:formal-curves}, and set
\(r=\operatorname{rank}_R B'\). The norm commutes with
reduction, giving \(L\). At each geometric point over
the closed point all the residue lines have class
\(\alpha_0\) after scalar extension. The lengths of
the Artin factors add up to \(r\), so the norm has
geometric class \(r\alpha_0\). This equality holds over
\(k\) by descent. At every level the two sections of
\(N_n\), the class of \(L_n\) and \(r\alpha_n\), now
agree by formal unramifiedness. This proves the claimed
equality on all thickenings. The closed-fibre norm is
ample by the same calculation.
\end{proof}

\subsection{The four tests}

\begin{proof}[Proof of Theorem~\ref{ib:projective-tests}]
First assume 1. For a one-dimensional integral quotient
normalize it to a complete discrete valuation ring \(V\).
As in Theorem~\ref{ib:formal-curve-test}, a closed point
of the generic fibre of \(Y_V\) and the valuative
criterion give a finite free extension \(V'/V\) and a
map \(\Spec V'\to Y_V\). A relatively ample line from
the projective model gives by completion and norm a line
ample on the closed fibre over \(V\). Apply
\cite[III, 5.4.5]{ib:ega31}. For the closed point take
a closed point of \(Y_k\) and use the same norm argument
over a finite field extension. This gives 2.

Assume 2. The set \(N_0^+(\bar k)\) is countable by
Theorem~\ref{ib:ns-rank}. For each closed point
\(\alpha\) of \(N_0^+\) let \(k_\alpha\) be its residue
field. It is finite separable over \(k\) since
\(N_0^+\) is \'etale. Lift it to a finite \'etale local
\(R_\alpha/R\). The whole local part of \(N_n^+\)
at \(\alpha\) has the form
\[
           \Spec(R_\alpha/I_{\alpha,n}),
      \qquad I_{\alpha,n}\supseteq
                     \mathfrak m^{n+1}R_\alpha .
\]
Indeed the point is open and closed, with an Artinian
local ring having residue field \(k_\alpha\). The given
residue map from \(R_\alpha\) into this field lifts
uniquely to that ring by formal \'etaleness. Modulo
\(\mathfrak m\) the resulting map is surjective, since
the special fibre is reduced at \(\alpha\). Nakayama
gives surjectivity. Compare the local factorization
\cite[IV, 18.4.7]{ib:egaiv4}.

The ideals reduce one to another. As in
Lemma~\ref{ib:polar-lift}, take their inverse limit
\(I_\alpha\) and put
\[
             P_\alpha=\Spec(R_\alpha/I_\alpha).
\]
It is finite unramified over \(S\). Its completion
carries the tautological compatible ample classes
by the construction at the Artin levels. The
hypotheses on functions and on \(G_n\) hold after
this change of base. Indeed the special fibre is
obtained by extending the field, and formation of
the open neutral part commutes with that extension
and with subsequent thickenings by its fibre description.
Lemma~\ref{ib:ample-multiple} and III, 5.4.5 therefore
give a projective algebraization over \(P_\alpha\).

Now let \(\mathfrak q\) be a prime of \(R\) with
\(\dim R/\mathfrak q\leq1\). On its normalization
take an ample line given by~2. Its class at the
closed point belongs to one of the local parts
indexed by \(\alpha\). The compatible maps of the
thickenings factor through that same part, since
their source is local Artinian. Here the thickenings
may be taken with respect to \(\mathfrak m\), since
the normalization is local and finite over the
quotient. Passing to the limit gives a morphism to
\(P_\alpha\), so \(\mathfrak q\) lies in its closed
image in \(S\). By Lemma~\ref{ib:curve-avoid} finitely
many of these images cover \(S\). The disjoint union
of the corresponding \(P_\alpha\) gives 3.

For 3 implies 4, every finite unramified \(P\) over
\(S\) splits after a finite \'etale surjection \(S'\to S\)
into a finite disjoint union of closed subschemes of
\(S'\). Indeed split the separable residue extensions
simultaneously, lift the idempotents of the special fibre
by henselianity, and apply Nakayama to each factor with
generator \(1\). Each reduced irreducible component
of \(S'\) lies in one of these closed subschemes,
scheme-theoretically by reducedness. Restrict its
projective model. Conversely 4 gives 1 by taking as
\(Y\) the disjoint union of the reduced components of
\(S'\). This last implication does not require the
polarizations on their intersections to agree.

Finally, apply Lemma~\ref{ib:formal-components} on the
complete local factors of \(S'\). The specified formal
identifications suffice to glue and thicken the models.
This proves the last assertion of the theorem.
\end{proof}

\Needspace{11\baselineskip}
\subsection{A finite flat cover of the base would ask too much}

\begin{example}[A projective reduction and a nonprojective thickening]
\label{ib:flat-cover-limit}
There is a smooth proper \(X/S\) with the hypotheses of
Theorem~\ref{ib:projective-tests}, with nonsmooth \(G_0\),
such that \(X_{S_{\mathrm{red}}}\) is projective, but no
finite faithfully flat extension of \(S\) makes the
completion projectively algebraizable.
\end{example}

\begin{proof}
Use \cite[no.~40]{ib:cote100-study}. Set
\[
 k=\overline{\mathbf F}_2,\qquad W=W(k),\qquad
 R=W[\epsilon]/(\epsilon^2).
\]
Let \(E_0/k\) be ordinary elliptic. In
\(W(\mathbf F_{16})\subset W\) take the Teichm\"uller
lift \(\zeta\) of a generator of
\(\mathbf F_{16}^{\times}\). The order of \(2\)
modulo \(15\) is four. Thus \(1,\zeta,\zeta^2,\zeta^3\)
are independent over \(\QQ_2\). Indeed their residues
are independent over \(\mathbf F_2\), and any relation
could first be scaled to have integral coefficients
with at least one unit.

Prescribe for \(E_0^2\) over the quotients of \(R\)
the Serre--Tate pairings with matrix
\[
          \begin{pmatrix}
          1+\epsilon&1+\epsilon\zeta\\
          1+\epsilon\zeta^2&1+\epsilon\zeta^3
          \end{pmatrix}.
\]
Use the bases and the convention of
Example~\ref{ib:omit-component}, with \(p=2\).
Katz's correspondence \cite[Theorem~2.1]{picard:Katz}
gives a formal abelian scheme. Modulo \(\epsilon\)
the pairing is identically one. This is the square of
the canonical deformation of the elliptic curve over
\(W\). It is projectively algebraizable, since the
identity divisor on the elliptic factor gives a
compatible ample line. By Lemma~\ref{ib:formal-components}
and the group argument in Section~\ref{ib:formal-curves}
the formal abelian scheme over \(R\) algebraizes to an
abelian scheme \(A\).

An ample formal line on \(A\) would give compatible
lifts of a polarization of the special fibre. On the
\'etale Tate modules let the latter have matrix
\(F=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\)
over \(\ZZ_2\). Its determinant is nonzero, since an
isogeny becomes invertible on rational Tate modules.
The condition \(q(e_1,Fe_2)=q(e_2,Fe_1)\) reads
\[
                b+\zeta d-\zeta^2 a-\zeta^3 c=0 .
\]
Indeed \((1+\epsilon x)^z=1+\epsilon zx\) first for
integers and then for \(z\in\ZZ_2\) by continuity.
All four coefficients must be zero, a contradiction.

To arrange the nonsmoothness in the margin, take
a smooth Enriques surface \(Y_0/k\) of \emph{singular
type} in the terminology of Bombieri and Mumford.
For existence see their construction as used by
Liedtke \cite[proof of Theorem~4.12, p.~26]{degree:Liedtke}.
In the construction it is the constant group of order
two acting on the cover. Its Cartier dual
\(\mu_2\) is \(\Pic^\tau_{Y_0/k}\).
Choose a smooth projective lift \(Y/W\) by
\cite[Theorem~4.10(2), pp.~23--24]{degree:Liedtke}.
Here \(H^2(Y_0,\mathcal T_{Y_0/k})=0\) gives the
formal lift. Projectivity and effectivity, and the
following facts about \(\Pic^\tau\), are due to
Ekedahl and Shepherd-Barron, with proof in
\cite[Proposition~4.4]{degree:Liedtke}.
The relative torsion part is finite flat of rank two
and the quotient is locally constant and torsion free.
At every Artin level of \(R\) this torsion part is the
identity component, since its geometric special fibre
\(\mu_2\) is connected. A \(k\)-point of \(Y_0\)
lifts to a section of \(Y/W\) by smoothness and
completeness.

Put \(X=A\times_R Y_R\). Its special fibre has only
constant functions. At the Artin levels we have
\[
        \Pic^0_{X_n/S_n}
         \simeq A_n^\vee\times_{S_n}\Pic^\tau_{Y_n/S_n}.
\]
Here is a verification on arbitrary tests over \(S_n\).
Both projections split by the chosen sections.
Restrict a line to the two axes and divide out the two
pullbacks, adjusting by its value at the intersection.
The residual line is trivial on the axes. Over a test
\(T\) it induces a pointed map \(A_T\to\Pic_{Y_n/S_n}\).
It takes values in the open neutral component, since
the geometric fibres of \(A_T/T\) are connected.
That component is affine, so the map factors through
\(T\) by \(\OO_T\simeq(f_T)_*\OO_{A_T}\) for the
structure map \(f_T\). Its pointed value is zero.
Thus the line comes from \(A_T\), and restriction to
the other axis makes it trivial. The argument works
locally for classes, so gives the claimed equality
of sheaves, including on nonreduced tests. In particular
the groups are flat, with nonsmooth special fibre.

The closed immersion \(S_{\mathrm{red}}\to S\) is
finite unramified and surjective. It gives the
projective model in~3. The identity of \(S\) suffices
in~4, even if a finite flat cover is requested there.
If a finite faithfully flat cover gave the projective
model in~3, the norm would yield a formal line on \(X\)
ample on the special fibre. Pullback by the closed
immersion \(A\hookrightarrow X\) given by the section
of \(Y\) gives the excluded line on \(A\).
\end{proof}

\subsection{Projectivity after descending a family}

The first remark on \cite[scan~43]{ib:montpellier100}
concerns an object already given over the formal base.
In the next remark Grothendieck starts again, now
with a proper effective epimorphism \(S'\to S\) and a
proper flat scheme upstairs with a descent datum.
Part (c) proposes constructing the formal object by
formal moduli. Part (d) on scan~45 adds a projective
surjection \(S''\to S'\). The displayed projectivity
condition there still has subscript \(S'\). Both
projectivity already on \(S'\) and projectivity after
the further cover suffice for the following step.

\Needspace{8\baselineskip}
\begin{corollary}
\label{ib:proj-descended}
Let \(X\) be a proper flat algebraic space over the
complete local base \(S\). Suppose \(H^0(X_0,\OO)=k\)
and the full neutral components of \(\Pic_{X_n/S_n}\)
are flat and compatible. If over a proper surjection
\(Y\to S\) the formal pullback has a projective
algebraization, then after a finite \'etale surjection
\(S'\to S\) the space \(X_{S'}\) is a scheme. Its
restriction to each reduced irreducible component of
\(S'\) is projective.
\end{corollary}

\begin{proof}
This is the argument of
\cite[Corollary~8.2, p.~12]{ib:proper-descent}.
A closed point of \(Y_k\) gives a finite extension
\(l/k\) over which \(X_0\) is projective. Norm an
ample line down to \(X_0\). The determinant construction
makes sense on an algebraic space by \'etale descent,
and after extension to \(\bar k\) gives an ample line
by the calculation in Section~\ref{ib:formal-curves}.
For a high power the complete linear system gives a
closed immersion already over \(k\). Indeed global
sections commute with the field extension by flat
base change. Generation and the closed immersion can
both be checked after this faithfully flat extension.
In particular \(X_0\) is a scheme and so is \(X_n\)
by \cite[Tag 05ZR]{picard:Stacks}. These schemes give
a proper adic formal scheme. On affine opens this
follows by taking the inverse limit of the coordinate
rings, which are successive reductions of one
another. Lifts of finitely many generators modulo
\(\mathfrak m\) give a continuous surjection from a
restricted power series ring by successive approximation.
Its closed ideal of relations reduces to the ideals of
relations at the finite levels, since those ideals map
onto one another.

Theorem~\ref{ib:projective-tests} now supplies \(S'\)
and a proper scheme over it. Formal full faithfulness
for proper algebraic spaces
\cite[Tag 0A4Z]{picard:Stacks} identifies that scheme
with \(X_{S'}\) and identifies its component restrictions
with the projective models there.
\end{proof}

This proves the projectivity step of (d) once the
object exists with the stated Picard hypotheses.
Apply it to the base \(\Spec\widehat{\OO}_{S,s}\)
in the question. One can take as \(Y\) the pullback
of \(S''\) to this base, since the composite is proper
and surjective. The distinction between hypotheses is
important. Part (d) tests Picard flatness over the
quotients of \(\OO_{S',s'}\) at points upstairs.
Corollary~\ref{ib:proj-descended} assumes it on
the Artin levels of the descended family and assumes
constant special-fibre functions. Proper surjectivity
alone gives no faithfully flat descent argument for
these hypotheses.

The last remark on \cite[scan~45]{ib:montpellier100}
asks about a pair involving a line bundle, without
assuming ampleness. If isomorphisms include a chosen
map of invertible sheaves, the scalar automorphism
\(1+\delta\) over \(k[\delta]/\delta^2\) must be
accounted for. In \cite[Remark~8.1]{ib:proper-descent}
the second entry is a section of the relative Picard
sheaf. Isomorphisms preserve that section. Even after
this convention, descending the section and producing
a line over the base are separate questions, as the
obstruction sequence in Lemma~\ref{ib:ample-multiple}
shows. Compare the questions in
\cite[nos.~43--45 and 118--120]{ib:cote100-study}.

\section{Two algebraization questions in SGA~7}
\label{ib:two-sga}

When a torus occurs in a special fibre, its quotient in each
infinitesimal neighbourhood can exist even though there is
no torus of that rank on the generic fibre. Grothendieck
asks for an algebraic family giving these \emph{quotients}
\cite[IX, 7.1, pp.~399--402]{ib:sga7ix}. Later he starts
with a complex analytic family and an algebraization over
a completed local ring. He wants an algebraic model over
the analytic local ring itself
\cite[IX, 13.5.2--3, pp.~501--503]{ib:sga7ix}.

Remark~11.1 of \cite{ib:proper-descent} points out that in
both applications there is already an object downstairs
in the formal category. This is just what allows one to
compare the two restrictions over a conductor. Proposition~7.1
there gives an algebraization criterion over a complete
noetherian \emph{local} ring. Two more steps are needed
for the passages as printed. The ideal in IX, 7.1 can
be arbitrary, and the conclusion in IX, 13.5.3(a) concerns
a neighbourhood. We give the arguments separately.

\Needspace{16\baselineskip}
\Needspace{13\baselineskip}
\subsection{The abelian part along a closed subscheme}

\begin{proposition}[The quotient in IX, 7.1.6]
\label{ib:adic-quotient}
Let \(V\) be noetherian and separated and complete for
the topology of an ideal \(J\). Put \(S=\Spec V\),
\(S_n=\Spec(V/J^{n+1})\). Let \(G\) be a smooth group
scheme over \(S\) with connected fibres. Suppose that
there is an exact sequence over \(S_0\)
\[
  1\longrightarrow T_0\longrightarrow G_0
    \longrightarrow B_0\longrightarrow 1
\]
with \(T_0\) a torus and \(B_0\) an abelian scheme.
Then \(T_0\) lifts uniquely as a subtorus \(T_n\) of
\(G_n\) for each \(n\), and the quotients \(G_n/T_n\)
are the restrictions of an abelian scheme over \(S\).
With the identifications on all the \(S_n\), this
scheme is unique up to unique isomorphism. If \(S\)
is normal it is projective over \(S\).
\end{proposition}

In IX, 7.1 take \(G=A^0\). The finiteness hypothesis
on \(A_0/A_0^0\) there is unnecessary for this assertion
on the identity component. The component is open and
smooth and its formation commutes with base change.
Moreover \(G\) is separated and of finite presentation,
by Bertin \cite[VI B, 3.3, 3.10 and 5.5]{ib:sga3-en}.
Smooth morphisms are universally open, as required in
5.5. A connected smooth group over a field is geometrically
connected, since the geometric identity component descends.
Its geometric fibre is even irreducible, by regularity.

\begin{proof}
\emph{The group and the quotients.}
In the application to a N\'eron model commutativity is
given. Here it also follows from the hypotheses on \(G_0\).
First \(T_0\) is central. After splitting it \'etale
locally, conjugation acts on its characters by a locally
constant integral matrix. On each connected geometric
fibre the matrix is the identity. The commutator thus
factors through \(B_0\times B_0\) with values in \(T_0\).
It is constant along this proper product over the base
since the product has universally constant functions and
the torus is affine. Evaluation at the origin gives one.

Induct on \(n\). If the commutator is one modulo \(J^n\),
its value at the next level is a section on
\(G_0\times G_0\) of the pullback of
\[
  M=\operatorname{Lie}(G_0/S_0)
       \otimes_{V/J} J^n/J^{n+1}.
\]
This follows by taking the difference from the unit into
the square-zero ideal, using flatness of the source.
Conjugation on that kernel is through the adjoint
action of \(G_0\), hence trivial. The commutator identities
make the section additive in each variable. There is
no nonzero additive map from \(G_0\) to the additive sheaf
of \(M\), also after flat base change of finite type. On a split torus
the equation \(f(xy)=f(x)+f(y)\) kills every coefficient
of a Laurent polynomial with module coefficients.
The map then factors through \(B_0\), where it is
constant. For this last assertion with module coefficients,
work over noetherian affine opens of the base. Subtract
the value at the origin. For a module given by the
quotient by a prime, the resulting section vanishes
on the generic fibre of this integral base and hence
everywhere by flatness. A prime filtration gives the
same assertion for any finite module, since flat
pullback preserves the filtration. Apply this argument
over affine opens of the second factor.

So the two orders of multiplication agree on every
thickening. The ideal of their equalizer vanishes at all
points above \(S_0\) by Krull intersection in the local
rings. Its vanishing on stalks is an open condition.
This open contains the pair of units over all of \(S\),
since \(J\) is in the Jacobson radical. It therefore
meets every fibre of \(G\times_S G\) in a dense open.
It is schematically dense too. Indeed an associated
point of this flat product is associated in its fibre,
as is seen by lifting a fibre nonzerodivisor to the
flat local ring. The fibres are integral. This proves
commutativity on \(S\).

Apply Grothendieck \cite[IX, 3.6 bis]{ib:sga3-en}
on each affine nilpotent thickening. This lifts a
subgroup of multiplicative type in a smooth group,
uniquely up to conjugation by an element reducing to
the identity. The lifted subgroup is a torus since
its character groups are locally free lattices, and
conjugation here does nothing. The lifts consequently
agree under restriction. The theorem uses vanishing
of the second group cohomology with quasi-coherent
module coefficients in IX, 3.1 to lift the subgroup,
and vanishing of the first for conjugacy.

Gabriel's theorem \cite[VI A, 3.2]{ib:sga3-en},
cited at (7.1.1), treats an Artinian local base.
For the present \(S_n\), let \(T_n\) act on \(G_n\)
by translation. This is a free action of a flat group
of finite presentation. Its fppf quotient \(B_n\)
is an algebraic space and \(G_n\to B_n\) a torsor
\cite[Tag 06PH]{picard:Stacks}. The torsor is smooth
and surjective, so \(B_n\) is smooth and of finite
type over \(S_n\). Its restriction to \(S_0\) is the
scheme \(B_0\), hence \(B_n\) is a scheme by
\cite[Tag 05ZR]{picard:Stacks}. Properness follows
from properness on this nilpotent reduction. The
quotient group law and compatibility under base
change give a formal abelian scheme \(\mathfrak B\).

\emph{The line bundle in the normal case.}
We recall Grothendieck's proof
\cite[IX, 7.1.3--5]{ib:sga7ix}, read in the French text
\cite{ib:sga7fr} and in English \cite{ib:sga7en}, including the reason
why one passes to the square of the group. Work on
one connected component of the normal base. Raynaud's
quasi-projectivity theorem gives a relatively ample
line bundle \(L\) on \(G\)
\cite[XI, 1.13, as used in IX, 7.1.5]{ib:ray-ample}.
Make it trivialized at the origin by tensoring with a
pullback from \(S\). Form the bundle on \(G\times_S G\)
\[
 W=m^*L\otimes p_1^*L^{-1}\otimes p_2^*L^{-1},
\]
with its trivializations on the two axes. We need the
two compatible addition laws on \(W\) which make it a
biextension by \(\mathbb G_m\).

Here is the specialization argument behind the appeal
to IX, 3.1 on p.~402. If the geometric generic fibre
had positive unipotent rank, Chevalley's theorem
\cite{ib:chevalley} and the decomposition of a
commutative affine group over an algebraically closed
field \cite[XVII, 7.2.1]{ib:sga3} would give a
positive-dimensional smooth connected unipotent
subgroup there. It and its inclusion are defined
over a finite extension of the function field.
Take a discrete valuation ring with this fraction field
specializing the generic point to a closed point of \(S\)
\cite[Tag 054F]{picard:Stacks}. The assertion is immediate
if the generic point is already closed. Every closed
point lies on \(S_0\).

The schematic closure of the subgroup over this trait
is flat, since its affine rings are torsion-free. It
is a subgroup because the generic fibre remains
schematically dense on taking products of flat schemes
over the trait. It is separated and of finite presentation.
By \cite[IX, 3.1(c)]{ib:sga7ix}, applied to this closure
with target the trivial group, the reduced identity
component of its geometric special fibre is unipotent.
Indeed, for each prime \(\ell\) invertible on the trait,
the \(\ell\)-torsion is \'etale and separated, and a
geometric special point of this torsion lifts uniquely
over the strict henselization. The generic unipotent
group has no nontrivial such torsion. This excludes
any torus or positive-dimensional abelian quotient
in the reduced connected special group, by the
prime-to-characteristic torsion calculation in IX, 3.1(b).
The fibre dimension at the identity cannot fall under
specialization. We would thus have a positive-dimensional
unipotent subgroup of an extension of an abelian variety
by a torus, which is impossible by the structure theorem.

It follows that the generic fibre itself is an extension
of an abelian variety by a torus. Indeed the largest
geometric torus descends by centrality
\cite[XII, 1.13]{ib:sga3-en}. The quotient over the field
exists by VI A, 3.2, and is an abelian variety after
extension to the algebraic closure, hence already over
the field. Grothendieck's equivalence
\cite[VIII, 7.4(b) and 7.5]{picard:SGA7}
now gives the biextension structure on \(W\).
Over the generic point the criterion is the cube
theorem with the torus factor removed. Over the normal
base, the addition isomorphisms extend first in
codimension one by VIII, 7.1 and then over the remaining
closed set by normality of the smooth products. Their
identities hold by density of the generic fibre. Uniqueness gives symmetry.

On \(S_n\), apply \cite[VIII, 3.4--5]{picard:SGA7}
in each variable. A biextension with one torus
argument and the other argument smooth of finite
presentation with connected fibres has a unique
trivialization. This gives exactly the data for
descending \(W_n\) to a biextension \(D_n\) on
\(B_n\times B_n\). The descents are compatible.
On each geometric fibre over \(S_0\), VIII, 4.12--13
gives \(D_0=\delta(N)\) for an ample line \(N\)
on the abelian quotient. This is where Raynaud's
ampleness result \cite[XI, 1.11]{ib:ray-ample}
enters. On the diagonal the resulting line is
\(N\otimes[-1]^*N\), by the calculation in
Lemma~\ref{ib:polar-lift}. Thus the diagonal restrictions
of the \(D_n\) give a compatible line bundle ample
on the closed family, and III, 5.4.5 of \cite{ib:ega31}
gives the projective algebraization. No descent of the
original \(L_n\) to \(B_n\) has been used.

\emph{Reduction to a finite type base.}
For a general \(V\), it would require justification to
use a finite normalization of \(V_{\mathrm{red}}\).
Instead we descend the data \emph{before} normalizing.
Write \(V\) as the filtered union of its finitely
generated \(\mathbb Z\)-subalgebras \(C\) containing
a fixed finite set of generators of \(J\). Write \(I\)
for the ideal they generate in \(C\). Then \(V/J\)
is the direct limit of the \(C/I\).

At a sufficiently large stage we have a smooth
commutative separated group of finite presentation
over \(C\) and the displayed extension over \(C/I\)
with all the stated properties. Here are details of
the finite presentation argument, which we will also
use for the analytic question. Descend the schemes,
structure morphisms, group laws and identities by
\cite[IV, 8.8.2 and 8.10.5]{ib:egaiv3}, preserving
separatedness and properness where specified. Smoothness
descends to some stage by \cite[IV, 17.7.8]{ib:egaiv4}.
Geometric connectedness of the fibres is constructible
by \cite[IV, 9.7.9]{ib:egaiv3}. Each locally closed
piece of the bad set has empty inverse image at the
limit and thus at some stage. Indeed on a basic affine
piece the assertion is the equality \(1=0\) in a
filtered limit. Descend a finite covering family of
affine \'etale charts splitting \(T_0\), with the
splittings, retaining joint surjectivity by IV, 8.10.5.
For the extension descend smooth surjectivity of
\(G_0\to B_0\) and the isomorphism
\[
  T_0\times G_0 \longrightarrow G_0\times_{B_0}G_0,
       \qquad (t,x)\longmapsto(tx,x).
\]
Here and below the same letters denote objects over
the smaller base when indicated by the base ring.

Complete \(C\) along \(I\). It suffices to algebraize
over this completion, since \(C\to V\) extends to
\(\widehat C\to V\). On every \(S_n\) the pulled back
torus is the unique lift, and fppf quotients commute
with this base change.

\emph{Gluing over the conductor.}
Use noetherian induction on closed subsets of
\(\Spec C\), with the assertion for all their closed
subscheme structures and the restricted data.
At any stage we can pass to the reduction. Indeed
the completed nilradical generates a nilpotent ideal,
and the square-zero part of the proof of
Lemma~\ref{ib:formal-components} applies over any
noetherian adically complete base. In that proof the
completed conormal presentation, the comparison of
coherent modules, and the isomorphisms on \(H^i\)
for the derivation sheaf use only noetherian completion
and properness. The finite cohomology modules are
complete for \(I\). The algebraization over the
reduction is proper also over the thickened base, so
we can take the extensions as algebras over that base.

We may therefore suppose \(C\) reduced. Let \(D\)
be its normalization and \(F\) the conductor,
the annihilator in \(C\) of \(D/C\). The normalization
is finite, since \(C\) is of finite type over
\(\mathbb Z\) and excellent. Moreover \(\widehat D\),
the completion along \(ID\), is normal. Indeed
\(D\to\widehat D\) is regular, so normality ascends
by the flat criterion with geometrically regular
fibres \cite[Tags 07QW and 0AH2]{picard:Stacks}.
We have the projective model over \(\widehat D\).
If \(D=C\) this suffices. Otherwise \(V(F)\) is a
proper closed subset, as \(D/C\) vanishes at all
minimal primes. The induction hypothesis supplies
a proper model over \(\widehat{C/F}\), including
its possible nilpotents.

The exact sequence of finite \(C\)-modules
\[
 0\longrightarrow C\longrightarrow D\oplus C/F
   \xrightarrow{\ (d,c)\,\mapsto\,\bar d-c\ }
   D/F\longrightarrow 0
\]
remains exact on completion. Over \(\widehat{D/F}\)
the two algebraizations have the same identified
completion, so III, 5.4.1 of \cite{ib:ega31} identifies
their restrictions. Pinch along this identification
as in the conductor argument of
Section~\ref{ib:formal-curves}. More explicitly the
common restriction is closed on the \(\widehat D\)
side and finite over the \(\widehat{C/F}\) side.
Projectivity over the affine \(\Spec\widehat D\)
puts every required finite set in an affine open.
Thus the pushout exists as a scheme by
\cite[Theorem 5.4]{ib:ferrand}. The flat gluing
theorem \cite[Theorems 6.3.2, 6.3.5 and 6.4.1]{ib:tt16}
gives a separated smooth scheme of finite presentation
recovering both pieces. It is proper since the map
from the projective piece is finite and surjective.

For clarity, the comparison with \(\mathfrak B\)
uses the completed exact sequence itself. On a
formal affine of \(\mathfrak B\) the ring is flat
over \(\widehat C\) by the adic flatness criterion,
since all reductions are flat. Tensor the sequence with
this ring. All tensors are already complete, since the
three other base rings are finite over \(\widehat C\).
This identifies the formal affine with the gluing
of its two restrictions by the same ring fibre product.
Conversely the affine fibre products in the pinching
complete to these fibre products by exactness of
completion on finite modules over the pinched ring.
The descriptions agree on intersections. Equivalently,
the maps from the two formal pieces to the completed
pushout glue to a map from \(\mathfrak B\), and the
same construction with the inverse identifications
gives its inverse. Reducing the conductor sequence
modulo \(I^{n+1}\) at the outset could lose injectivity
at the first term.

\emph{Recovering the group.}
In each use of a proper algebraization above,
III, 5.4.1 algebraizes the operations and their
identities, including the zero section. Flatness
at the points of the closed family follows from the
local flatness criterion applied to all the reductions.
Smoothness there follows from the fibre criterion.
The nonsmooth locus has closed image by properness,
and every nonempty closed subset of the base meets
the closed family, since the ideal of completion is
in the Jacobson radical. Thus the whole scheme is
smooth. The geometric number of connected components
is locally constant for a smooth proper morphism, so
all the fibres are geometrically connected. This
justifies the use of flat models in the induction.
Full faithfulness also gives the asserted uniqueness.
\end{proof}

The resulting abelian scheme in the nonnormal case
comes with its entire formal identification. The
argument supplies no common ample bundle on the two
sides of the pinching. It uses no claim of effective
descent of arbitrary data on the normalization.

\subsection{From the completed ring to the analytic germ}

In \cite[IX, 13.5]{ib:sga7ix}, Grothendieck uses the
relative schemes of Hakim \cite[Chs.~V--VIII]{ib:hakim}.
Here the algebraic object we construct over the analytic
local ring is quite explicit. It is pulled back from a
scheme of finite type over a complex variety or, more
generally, a complex scheme of finite type. We construct the map to that base on a neighbourhood.

Let \(s\) be a point of a complex analytic space \(S\).
Write \(R=\OO_{S,s}\), with maximal ideal \(\mathfrak m\).
An abeloid group in the sense of IX, 13.1.5 is a smooth
proper separated commutative analytic group \(B/S\)
with connected fibres. The extra hypothesis in IX, 13.5.2
is projectivity of the algebraic model over \(\widehat R\).
We follow the reading of the corrected French text
and the English note to IX, 13.5.3(a)
\cite{ib:sga7fr,ib:sga7en}. The printed p.~502 reads
\emph{sur \(S\)} at this point. Both the preceding lemma
and the argument for a normal base concern projectivity
over the completed local ring.

\Needspace{10\baselineskip}
\begin{proposition}[The neighbourhood in IX, 13.5.3(a)]
\label{ib:analytic-abeloid}
Suppose the restrictions of \(B\) to the analytic spaces
of \(R/\mathfrak m^{n+1}\) are compatibly identified
with the analytifications of the reductions of an
abelian scheme \(\mathcal A/\widehat R\). Then near
\(s\) the analytic group \(B\) comes from an abelian
scheme over \(R\). Its extension to \(\widehat R\)
is isomorphic to \(\mathcal A\), compatibly with the
given identifications.
\end{proposition}

Grothendieck's projective argument takes a formal section
of the unramified space of polarizations and obtains a
local analytic section. Without projectivity he proposes
a reduction to the normal case, citing independent
unpublished work of M.~Artin and P.~Deligne on
nilpotents, followed by descent. We use instead the
periods of IX, 13.1 and Artin's approximation theorem.
The point is that one can prescribe the periods by a
\emph{finite} system of analytic equations without choosing
any polarization.

\begin{proof}
\emph{A parameter space.}
Express \(\widehat R\) as the filtered union of its
finite type \(\CC\)-subalgebras. The argument in the
proof of Proposition~\ref{ib:adic-quotient} supplies
an abelian scheme \(A\to T\), with \(T\) affine of
finite type over \(\CC\), and a morphism
\(\Spec\widehat R\to T\) inducing \(\mathcal A\).
Let \(t\) be the image of the closed point.
In local coordinates this morphism gives a formal
map \(f\) of the germ \((S,s)\) to \((T^{\rm an},t)\).
Indeed coordinates centred at \(t\) take values in
\(\mathfrak m\widehat R\), so convergent series can
be evaluated formally. We keep the equations of the
possibly nonreduced base \(T\).

\emph{The marking.}
For either analytic family \(C/U\), Grothendieck's
relative exponential sequence
\cite[IX, (13.1.1)--(13.1.5), pp.~485--486]{ib:sga7ix}
has the form
\[
  0\longrightarrow\Lambda_C\longrightarrow
        \operatorname{Lie}(C/U)
        \xrightarrow{\exp} C\longrightarrow 0.
\]
It commutes with analytic base change. The exponential
is locally invertible at zero and extends by the group
law, so its kernel is \'etale. Properness and connectedness
give a lattice of rank \(2g\) for relative dimension \(g\).
Restrict to neighbourhoods where these lattices are
constant. Choose an ordered basis for \(B\) and use the
given central isomorphism to mark \(A^{\rm an}\) by the
same basis. Reorder the basis so that its first \(g\)
vectors are complex linearly independent on the central
fibre. This is possible since the lattice spans the Lie
algebra over \(\mathbb R\). Those holomorphic sections
trivialize the two Lie bundles after shrinking, since
their determinants are units. In these frames the
inclusions of the lattices have matrices
\[
    \bigl(\mathbf 1_g\ \ W(x)\bigr),\qquad
    \bigl(\mathbf 1_g\ \ Z(y)\bigr)
\]
on \(S\) and \(T^{\rm an}\), respectively. No Riemann
form or symmetry condition on these matrices is imposed.

An isomorphism on a thickened point inducing the
given central isomorphism sends the marked periods to
the marked periods. Indeed a section of the \'etale
lattice over the thickening is determined by its
reduction. Its first \(g\) periods then force the
differential of the isomorphism to be the identity
in our frames. The last \(g\) periods give
\[
                 Z(f)=W\quad\text{in }M_g(\widehat R)
\]
by taking all the reductions. Equality on geometric
points alone would only compare the reduced period maps.

\emph{The convergent equations.}
Present the germs by convergent series
\[
 R=\CC\{x\}/(h_1,\ldots,h_r),\qquad
 \OO_{T^{\rm an},t}=\CC\{y\}/(q_1,\ldots,q_d).
\]
Choose convergent representatives of the entries of
\(Z,W\) and lift \(f\) to a tuple \(\bar y(x)\) of
formal series vanishing at zero. The equations
\[
 \begin{aligned}
 q_a(y)&=\sum_{i=1}^{r}u_{ai}h_i(x),\\
 Z_{jk}(y)-W_{jk}(x)&=\sum_{i=1}^{r}v_{jki}h_i(x)
 \end{aligned}
\]
have a formal solution in \(y,u,v\), since the completion
has the same presentation with formal series. Translating
the auxiliary unknowns by their constant terms puts us
in the hypotheses of Artin
\cite[Theorem 1.2, pp.~277--278]{ib:artin68}.
Over \(\CC\) a finite convergent system with a formal
solution through the origin has a convergent solution
congruent to it to any specified finite order. No
nonsingularity of this system is required. Artin's
proof reduces to equations with a Jacobian minor
nonzero on the formal solution, uses Weierstrass
division and induction in one fewer variable to secure
divisibility by the square of the minor times a prescribed
power of the maximal ideal, and corrects
the approximate solution by the implicit function
theorem with the adjugate matrix
\cite[Lemmas 2.2, 2.5, 2.8 and 2.9]{ib:artin68}.

Congruence modulo the maximal ideal suffices. The
convergent solution defines a holomorphic map of germs
\(a:(S,s)\to(T^{\rm an},t)\) satisfying \(Z(a)=W\)
\emph{exactly}. All the equations hold on a common
neighbourhood after shrinking. The identity on the
Lie bundles in the chosen frames carries one lattice
onto the other, so descends to an analytic group
isomorphism \(B\simeq a^*A^{\rm an}\). The algebraic
scheme is the pullback of \(A\) along the map
\(\Spec R\to T\) given by the coordinate germs of
\(a\). Artin's theorem does not require the original
formal parameters to converge.

\emph{The identification on completion.}
On each thickened point the preceding analytic
isomorphism and the given one induce an analytic
isomorphism between the two algebraic reductions.
Here is why it is algebraic, even if neither total
family is known to be projective. On the central fibre
use Serre \cite[Proposition 15]{ib:gaga}. For a step
with square-zero kernel
\(K=\mathfrak m^n/\mathfrak m^{n+1}\), \(n\geq1\),
write \(u_0:X_0\to Y_0\) for the central map.
Smoothness of the target over the thickened point
gives local algebraic lifts of the preceding map.
The differences form a cocycle with coefficients in
\[
       u_0^*\mathcal T_{Y_0/\CC}\otimes_{\CC} K,
\]
by the derivation rule and flatness of the source.
The class in \(H^1\) vanishes analytically by the
given map. Serre's comparison on the projective
central fibre \cite[Theorem 1, \S\S12--13]{ib:gaga}
kills the algebraic class too. Correct the resulting
global lift by the element of \(H^0\) comparing it
with the specified analytic lift, using the same
comparison. This lift is unique with its prescribed
analytification. Applying the argument also to the
inverse and to products proves that the maps are
group isomorphisms compatible under restriction.
Now use \cite[III, 5.4.1]{ib:ega31} over \(\widehat R\).
\end{proof}

The finite system came from recovering the group as
a quotient by its period lattice. It gives no such
construction for the arbitrary proper analytic space
in IX, 13.5.3(b). Neither proof above uses the final
descent assertion on p.~503 for arbitrary descent
data. We return to that distinction in the setting of
the manuscript.

\section{Descent of homomorphisms and of formal parameters}
\label{ib:proper-parameters}

Can one read a family on the normalization of a cusp
and its double product? In Section~\ref{ib:formal-curves}
the answer for the Legendre curve with
\(\lambda=3+t^5\) depended on a single coefficient.
On the other hand a homomorphism between abelian schemes
already given on the cusp descends as soon as its two
pullbacks agree. The two questions occur in this order
in Grothendieck's manuscript
\cite[scans 23--29, folios 22--28]{ib:montpellier100,ib:en100}.
At the top of folio~26 he inserts the stronger hypothesis
of an \emph{effective} epimorphism just as he passes to
objects. We shall see exactly where he needs it.

Write \(f:Y\to S\) for a proper surjection of schemes,
\(Y^r\) for the \(r\)-fold product over \(S\), and
\(g:Y^2\to S\) for the structure map. Consider the
quasi-coherent algebra and its spectrum
\[
  \mathcal B=\operatorname{Eq}
  \bigl(f_*\OO_Y\rightrightarrows g_*\OO_{Y^2}\bigr),
  \qquad
  Y\xrightarrow{p} S^\flat=\Spec_S\mathcal B
       \xrightarrow{q} S .
\]
This is the factorization on scan~23. In the line
following the factorization through \(S'_1\) the
transcription gives \(S'_1\to S'\). The inclusion
of algebras in the next line gives \(S'_1\to S\),
which is \(q\) here. We use \emph{radicial} for
universally injective.

\Needspace{10\baselineskip}
\begin{lemma}[Functions on the double product]
\label{ib:proper-equalizer}
The map \(p\) is proper and surjective and \(q\) is
integral, surjective and radicial. The products \(Y^r\)
are unchanged if taken over \(S^\flat\). Both the
factorization and its equalizer commute with flat
base change. The following two criteria hold in schemes.
\begin{enumerate}
\item \(f\) is an epimorphism if and only if
\(\OO_S\to f_*\OO_Y\) is injective.
\item \(f\) is an effective epimorphism if and only
if \(\OO_S\to\mathcal B\) is an isomorphism.
In particular \(p\) is an effective epimorphism.
\end{enumerate}
\end{lemma}

\begin{proof}
We give the proper case of the criteria of Romagny,
Rydh and Zalamansky
\cite[Propositions 2.0.2--3, Corollary 2.2.6]{ib:rrz}
with the intermediate algebra of
\cite[Lemma 2.1]{ib:proper-descent}.
On \(S=\Spec R\) put \(C=\Gamma(Y,\OO)\).
For any \(R\)-subalgebra \(B\subset C\), the map
\(Y\to\Spec B\) is proper by its graph, since
\(\Spec B\) is separated over \(R\). It is dominant
by the inclusion \(B\subset C\), hence surjective.
The same surjectivity holds after base change.
Consequently \(\Spec B\to S\) is universally closed
and, being affine, integral
\cite[Tag 01WM]{picard:Stacks}. Two lifts of the same
geometric point of \(S\) to \(\Spec B\) with
values in an algebraically closed field lift further
to \(Y\) over that field, by finite type. If the elements of
\(B\) equalize on \(Y^2\), their values at the two
lifts agree. Thus \(\Spec B\to S\) is then radicial.
Apply this to \(B=\Gamma(S,\mathcal B)\).
Since every pair of projections \(Y^r\to Y\) has
the same composite with \(p\), the assertion on
products follows by their universal property.
Flat base change follows by taking sections on a
finite affine cover and its intersections and using
exactness of flat tensor product on the equalizers.

If the structure map is injective, two maps from
\(S\) agreeing on \(Y\) agree on points, then on
functions by working in affine opens. Conversely an
epimorphism has schematically dense image, since the
two maps to the double of \(S\) along the schematic
image agree on \(Y\). Here the double along the
closed subscheme defined by
\(\mathcal J=\ker(\OO_S\to f_*\OO_Y)\) is simply the
relative spectrum of
\(\OO_S\times_{\OO_S/\mathcal J}\OO_S\).
Equality of the two projections forces
\(\mathcal J=0\).

For the second assertion, a map \(Y\to H\) agreeing
on \(Y^2\) sends each fibre to one point. Indeed any
two of its points have a common field extension over
the base point. An affine open of \(H\) containing
their image contains the image of the whole inverse
image of some neighbourhood in \(S\), by closedness
of \(f\). If \(\OO_S=\mathcal B\), the map on rings
therefore descends on each such neighbourhood,
uniquely, and these maps glue. Conversely if \(f\)
is an effective epimorphism, apply this descent
property to \(p\). We get a section of \(q\)
whose composite with \(q\) in the other order is
the identity after pullback by \(p\), hence on
\(S^\flat\) by the first assertion. Indeed \(p\)
is schematically dominant by construction. Finally
the equalizer for \(p\) is \(\OO_{S^\flat}\), as
one sees over the affine opens of \(S\) by the
product assertion and localization on \(S^\flat\).
\end{proof}

In particular if \(f\) is an effective epimorphism, maps from a flat
\(S\)-scheme \(V\) into an \(S\)-scheme \(W\) descend
uniquely from compatible maps over \(Y\). Apply the
lemma to \(Y\times_S V\to V\). The algebraic space
version for a proper surjection with exact sequence
of functions is \cite[Corollary 2.2.6]{ib:rrz}.
This gives the assertion about arrows that is needed
on scan~43. We return below to the question there
about objects.

\subsection{The margin of folio 22}

Grothendieck inserts \emph{formally} before
\emph{unramified}, brackets the noetherian hypothesis
and asks whether local finite type on the target will
do instead. The use of a schematic image in the
revised proof on scan~25 gives both versions.
Compare \cite[nos.~24--26]{ib:cote100-study}
and \cite[Proposition 2.2]{ib:proper-descent}.

\Needspace{10\baselineskip}
\begin{lemma}[Sections of a formally unramified scheme]
\label{ib:proper-sections}
Suppose \(\OO_S\to f_*\OO_Y\) is injective and
\(H\) is formally unramified over \(S\). Suppose
either \(S\) locally noetherian or \(H\) locally
of finite type over \(S\). Then
\[
       H(S)\longrightarrow H(Y)
              \rightrightarrows H(Y^2)
\]
is exact. If \(f\) is integral and radicial, the
first arrow is bijective. This last assertion also
holds for an integral radicial schematically dominant
map without properness, provided \(H\to S\) is
locally of finite type.
\end{lemma}

\begin{proof}
For a section over \(Y\) in the equalizer, shrink
as in Lemma~\ref{ib:proper-equalizer}, with
\(S=\Spec R\) and the image in \(\Spec D\subset H\).
Let \(B\) be the image of \(D\to C\). We have
\(R\subset B\subset C\). If \(R\) is noetherian,
\(C\) is a finite \(R\)-module by the proper mapping
theorem \cite[III, 3.2.1]{ib:ega31}, so \(B\)
is finite too. In the other case \(B\) is integral
and of finite type over \(R\), again finite.
Its spectrum is radicial and surjective over \(S\)
by the same proof as for \(\mathcal B\).
As a closed subscheme of \(\Spec D\) it is formally
unramified. Thus its fibres are finite unramified
schemes, with one geometric point. Each is the
spectrum of the residue field of the base point,
since a finite separable purely inseparable extension
is trivial. Nakayama applied to the cokernel gives
\(R=B\). Uniqueness and gluing follow from schematic
dominance.

For an integral radicial map as in the statement
the diagonal meets every point of the double product.
In the finite noetherian case its ideal is locally
nilpotent, so formal unramifiedness gives agreement of
the two pullbacks. In the locally finite type case
the equalizer is open since \(H\) is unramified.
It contains every point, hence equals the double product. In the last assertion
\(f\) is still closed and surjective. Every intermediate
algebra is integral, and its spectrum is covered by
\(\Spec C\) by lying over. Thus it is radicial over
\(\Spec R\) as well, and the same finite image argument
applies.
\end{proof}

\subsection{The zero section}

Let \(A,B\) be abelian schemes on \(S\). We explain
the representability used for the second corollary
on scan~25. For the pointed functor over a
locally noetherian base see also Murre's account of
Grothendieck's result \cite[pp.~258--259, final
variant]{ib:murre}. The sheaf of
maps \(A\to B\) is an algebraic space locally of finite
presentation by \cite[Tag 0D1C]{picard:Stacks}.
The condition \(u(0)=0\) cuts out a closed subspace
locally of finite presentation, by evaluation at zero.
It is separated. Indeed the agreement of two maps
is the vanishing of the image in \(\OO_A\) of the
ideal of their coincidence subspace. This condition
is closed on the base, also after arbitrary base
change, by representability of the functor of
module maps into \(\OO_A\) by a scheme
affine over the base
\cite[Tag 08K6]{picard:Stacks}. The ideal need only
be quasi-coherent.

Over an algebraically closed field the tangent
vectors at \(u\) are the sections of
\(u^*\mathcal T_B\) vanishing at zero. Translation
identifies this bundle with
\(\operatorname{Lie}(B)\otimes\OO_A\). All its
sections are constant, so the pointed space is
unramified. Being separated and locally quasi-finite
over a scheme it is a scheme
\cite[Tag 03XX]{picard:Stacks}. Apply
Lemma~\ref{ib:proper-sections} to it. For homomorphisms
the equality \(u(a+b)=u(a)+u(b)\) descends too,
by schematic dominance after flat base change to
\(A\times_S A\). This proves full faithfulness for
abelian schemes with descent datum under the sole
hypothesis of injectivity on functions. In particular
one can use it over the possibly nonnoetherian double
base in step (b) on scan~27. The margin there also
asks for descent of equalities. This is precisely the
injectivity part of the argument.

The third corollary on scan~25 concerns homomorphisms
of \(p\)-divisible groups. The manuscript breaks off
at formal unramifiedness. There is no locally finite
type Hom scheme supplied by the preceding calculation
in that case. For the argument with the finite
levels see Tome~II.A, \S5.13.5, and
\cite[\S9]{ib:proper-descent}.

Here the qualification on the test rings is essential.
The two arguments below are from the study of the
\emph{Cristaux} dossier
\cite[Part C, Propositions C-RD1--2]{ib:cristaux-c},
taken up in \cite[nos.~27--28]{ib:cote100-study}.
For the alternative factorization proof compare
\cite[\S9, last paragraph]{ib:proper-descent}.

\Needspace{10\baselineskip}
\begin{proposition}[The third corollary on folio 24]
\label{ib:bt-hom-proper}
Let \(S\) be locally noetherian and let the proper
surjection \(f\) be schematically dominant. For
\(p\)-divisible groups \(G,H\) over \(S\) every
homomorphism over \(Y\) with equal pullbacks on
\(Y^2\) comes from a unique homomorphism over \(S\).
The Hom functor need not be formally unramified on
all \(S\)-schemes.
\end{proposition}

\begin{proof}
Over the split square-zero extension
\[
  L=\ZZ_p\oplus I,\qquad I=\QQ_p/\ZZ_p,
  \qquad z_n=1+(p^{-n}+\ZZ_p)
\]
we have \(z_n^{p^n}=1\) and \(z_{n+1}^p=z_n\).
At level \(n\), send the generator \(1/p^n\) modulo
\(\ZZ_p\) to \(z_n\). The second relation makes
the maps compatible, giving a nonzero homomorphism
from the constant \(\QQ_p/\ZZ_p\) to
\(\mu_{p^\infty}\) which reduces to zero modulo
\(I\). The test algebra \(L\) is nonnoetherian.

For a nilpotent ideal in a noetherian test ring
there is injectivity on reduction. Localize at a
maximal ideal \(\mathfrak n\). If \(p\) is a unit
this is the rigidity of the finite \'etale levels.
Otherwise work modulo each \(\mathfrak n^r\). Now
\(p^r=0\) and the difference of two lifts vanishes
by Katz \cite[Lemma 1.1.3(2) and the proof of
Theorem 1.2.1]{picard:Katz}. Indeed across a
square-zero step the kernel of reduction at the
identity in the formal group is additive and killed
by \(p^r\). A map to it from the \(p\)-divisible
source is zero. Use successive powers of the ideal.
At any fixed finite level the differences of the
two coordinate maps then lie in every power of
\(\mathfrak n\) times a finite module and vanish
by Krull intersection.

Work now over \(S=\Spec R\). The sheaf of
homomorphisms is an affine scheme. At each finite
level use the linear maps between the finite locally
free coordinate algebras and impose the equations
for Hopf algebra maps. Restrict a map at the next
level to the kernel of \(p^n\), and take the inverse
limit. A compatible map over \(Y\) therefore gives
a homomorphism of coordinate rings with image
\(B\subset\Gamma(S,\mathcal B)\). As in
Lemma~\ref{ib:proper-sections}, \(B\) is finite
over \(R\), contains \(R\), and is radicial over it.
It suffices to test differentials on the two maps
\[
 B\longrightarrow B\oplus\Omega^1_{B/R},
 \qquad b\longmapsto(b,0),\quad b\longmapsto(b,db).
\]
Their target is noetherian. Their composites from
the coordinate ring of the Hom scheme agree by
the rigidity just proved, so these two maps agree.
Thus \(\Omega^1_{B/R}=0\) and the finite fibre
argument gives \(B=R\). Uniqueness follows already
from injectivity into \(\Gamma(Y,\OO)\).
\end{proof}

\subsection{Which objects descend?}

At the foot of scan~27 a reduction by finite stages
and the construction based on it are cancelled.
Step (d) begins again on scan~29 with a diagram
over the formal moduli space of the closed fibre.
Its last line continues on scan~31 and leads directly
to Theorem~\ref{ib:formal-curve-test}. This explains
the order of the argument here. We have already seen
what algebraicity requires when we are given the
formal family. We now have to produce that family.

On scan~43, part (c), Grothendieck gives two
possibilities, joined by \emph{ou que}. The fibres
have no infinitesimal automorphisms, or there are
enough sections with \(X'/S'\) smooth along them.
Smoothness everywhere has been struck out. The
wording about the sections is \emph{plates par
descente}. For the precise assertion below we take
sections respected individually by the datum and
take ``enough'' to mean that the only vector field
vanishing on them all is zero. This also explains
the role of the origin on scan~29. For comparison,
the short account preceding \S2 in
\cite{ib:proper-descent} groups the two requirements
together. Its theorem allows an empty list as well
as arbitrary flat marked subspaces.

\Needspace{11\baselineskip}
\begin{theorem}[Proper descent with a marking]
\label{ib:proper-rigid}
Let \(f:Y\to S\) be proper, surjective and of finite
presentation. Pullback by \(p:Y\to S^\flat\) gives
an equivalence with objects on \(Y\) endowed with
descent datum relative to \(f\), in the following
three categories.
\begin{enumerate}
\item Proper flat algebraic spaces \(X\) of finite
presentation with a fixed finite list of closed
subspaces \(Z_i\) flat and of finite presentation
over the base. On every geometric fibre the only
vector field preserving all the ideals of the
\(Z_i\) must be zero. Arrows are isomorphisms
preserving the list in order.
\item Pairs \((X,\lambda)\) with the same conditions
on \(X\to S^\flat\) of properness, flatness and
finite presentation, and \(\lambda\) a section
of the relative fppf Picard sheaf. Require on
each geometric fibre that the global functions
are the ground field and that the automorphism
group of the pair is unramified. Arrows are
isomorphisms preserving the class.
\item Abelian schemes with all homomorphisms.
\end{enumerate}
In each case the conditions on objects upstairs
are taken over \(Y\), and the isomorphism between
the two pullbacks on \(Y^2\) must satisfy the
cocycle condition on \(Y^3\).
\end{theorem}

This is \cite[Theorem 1.1, Corollary 1.2 and
Remark 8.1]{ib:proper-descent}. We give the proof
of Claude Opus 5.5 and GPT-6 Astra in
\S\S4--8 there, including the passage from
Artinian test rings to arbitrary schemes over
them. The finite and proper complete local cases
for abelian schemes with algebraically closed
residue field are treated by GPT-6 Astra in
\cite[nos.~68 and 72]{ib:cote100-study}. The
former uses positive residue characteristic. In
the latter the comparison on affine thickenings
uses the calculation for abelian varieties of
Grothendieck, as developed by Oort
\cite[Theorem 2.2.1, Lemma 2.2.4 and Propositions
2.2.5--6, pp.~273--280]{ib:oort71}. There the
complete ring for the marked abelian variety of
dimension \(g\) has \(g^2\) formal variables over
the coefficient ring. For a perfect residue field
of characteristic \(p>0\), compare Chai and Oort
\cite[2.4--2.9, pp.~14--16]{ib:chai-oort07}.
Serre--Tate gives the deformation problem of
\(A_0[p^\infty]\), and lifting the Hodge filtration
across a square-zero extension with trivial divided
powers amounts to lifting a direct summand of rank
\(g\) in rank \(2g\). Its complement has rank \(g\),
which gives the same \(g^2\) parameters. Here there
is no prescribed polarization. Across a small extension
with kernel \(I\) the possible differences of lifts
are measured by
\(H^1(A_0,\mathcal T_{A_0})\otimes_k I\).
One compares local liftings on affines, takes
the differences on double intersections, and
uses translation to match the origins. The
argument below works also when the local moduli
ring has relations.

\subsection{Infinitesimal properties of the families}

We give the details for the first two groupoids,
denoted in turn by \(\mathcal X\). The third
will follow from the first. They are fppf stacks.
We need the following four properties from
\cite[\S4, (R1)--(R4)]{ib:proper-descent}.
\begin{enumerate}
\item Objects, identifications and equalities
commute with filtered direct limits of rings.
\item Each isomorphism sheaf is a separated
unramified scheme locally of finite presentation
over its base.
\item If \(A\to A'\) is surjective with square-zero
kernel and \(C\to A'\) any map, the functor
\[
 \mathcal X(A\times_{A'}C)\longrightarrow
 \mathcal X(A)\times_{\mathcal X(A')}\mathcal X(C)
\]
is an equivalence. An identification over \(A'\)
is part of an object on the right.
\item At a field-valued object the space of
first-order deformations with the special fibre
identified is finite dimensional.
\end{enumerate}

For proper flat spaces of finite presentation
the stack property, the first, third and fourth
assertions and representability of isomorphisms
by algebraic spaces follow from
\cite[Tags 0D1G, 0D1I, 0D1J, 0D1K(2) and
0D1F]{picard:Stacks}. Isomorphisms form an open
in the mapping space in this case, locally of
finite presentation. Separatedness follows by
the coincidence argument above. Over the stack
of these spaces the choices of \(Z_i\) are
represented by relative Hilbert spaces, locally
of finite presentation
\cite[Tag 0D01]{picard:Stacks}. For the second
groupoid, the condition on geometric functions is
open by semicontinuity near a nonempty fibre with
one-dimensional space of functions, using openness
of the flat map to keep the fibres nonempty. On
this open the direct image of the structure sheaf
is universally the structure sheaf of the base.
The relative Picard sheaf is then an algebraic space
locally of finite presentation
\cite[Tags 0E6B, 0D2C and 0DNI]{picard:Stacks}.

These descriptions give descent of the extra data
and the first property. After gluing the underlying
family the third follows from the same assertion
for algebraic spaces
\cite[Tag 0CXP]{picard:Stacks}. For the fourth,
forget the extra data. The kernel on tangent spaces
is a quotient of the tangent space for choices on
the constant deformation, since a trivialization
of the underlying deformation need not be unique.
The latter tangent space is finite dimensional by
local finite presentation of the Hilbert or Picard
space. This argument makes no assertion that every
deformation of the family admits a lift of the
extra data.

For isomorphisms impose both inclusions of the
matched subspaces using the same closed vanishing
criterion as above, now with target \(\OO_{Z_i}\).
The resulting locus is locally of finite presentation
also by the Hilbert space description. For two
classes take the equalizer of the two sections of
the relative Picard space over the isomorphism
space. Its map to the isomorphism space is a
monomorphism locally of finite presentation, hence
separated. We need no separatedness of the Picard
space. In either case pull back the unramified
locus of the automorphism space along the identity.
This gives an open of the base. In the first case
the tangent condition is exactly preservation of
each ideal by a derivation. Restriction to this
open preserves the other three properties, since
it is tested on points and the limiting base in
the first property is affine. Over a geometric
point any isomorphism identifies the whole fibre
of isomorphisms with the automorphism group by
translation. Thus these isomorphism spaces are
unramified and again schemes by
\cite[Tag 03XX]{picard:Stacks}.

\subsection{Reduction to a complete local ring}

The isomorphism sheaves and
Lemma~\ref{ib:proper-sections} applied to \(p\)
give full faithfulness, even after flat base change
on \(S\). If effectivity holds on an \'etale covering
of \(S\), the local answers over the induced covering
of \(S^\flat\) therefore have unique comparison
isomorphisms compatible with the datum, and these
satisfy the cocycle condition. They glue.
We follow \cite[\S5]{ib:proper-descent}.

Take \(S=\Spec A\). Spread out \(f\), the object,
the isomorphism on the double product and the
identity on the triple product to a finitely
generated \(\ZZ\)-subalgebra \(A_0\subset A\).
Here one uses \cite[IV, 8.8.2 and 8.10.5]{ib:egaiv3}
for the proper surjection and the first property
on finite affine covers and their overlaps for
the object and the datum. The equalizer \(B_0\)
for \(Y_0'\to\Spec A_0\), the resulting model of
\(f\), maps to \(\Gamma(S,\mathcal B)\) by pullback.
No base change isomorphism for this map is needed.
An answer over \(B_0\) thus suffices.
Since \(A_0\) is noetherian, \(B_0\) is finite
over it. Replace the model by
\(Y_0'\to\Spec B_0\). By
Lemma~\ref{ib:proper-equalizer} the products and
datum are unchanged. We have reduced to a base
of finite type over \(\ZZ\) and an effective
epimorphism.

Let \(R\) be the completion of a local ring
\(L\) of this base. The map \(L\to R\) is regular
by excellence, so \(R\) is a filtered direct limit
of smooth \(L\)-algebras by Popescu's theorem
\cite[Tag 07GC]{picard:Stacks}. The equalizer
condition holds after this flat completion.
If there is a solution over \(R\), spread the
object and its identifying isomorphism with the
required equality over the double product to one
of the smooth algebras, then to a smooth algebra
over an open neighbourhood. Its image contains
the original point since the map to \(R\) exists.
A smooth morphism has sections \'etale locally
over its image \cite[IV, 17.16.3]{ib:egaiv4}.
This proves the reduction.

\subsection{The diagram on scan 29}

Now \(S=\Spec R\) for \(R\) complete noetherian
local with residue field \(k\) and maximal ideal
\(\mathfrak m\). Write \(R_n=R/\mathfrak m^{n+1}\)
and \(V_n=V\times_S\Spec R_n\).
Write \(x'\) for the object on \(Y\).
Since \(Y_0\to\Spec k\) is an fppf cover,
the given datum yields \(x_0\) over \(k\) and
an identification of \(x'|_{Y_0}\) with its
pullback, carrying the datum to the identity.
This replaces the use of a section on scan~29,
where the residue field had been made algebraically
closed.

In the notation of that scan \(T\) is the
formal spectrum of the coefficient ring. Take a
Cohen ring \(\Lambda\) in positive residue
characteristic and \(\Lambda=k\) in characteristic
zero, with a local map to \(R\) inducing the identity
of \(k\) \cite[0$_{\rm IV}$, 19.8.6]{ib:egaiv1}.
For perfect \(k\) of characteristic \(p\) one can
take \(W(k)\) as on the sheet.

Consider deformations of \(x_0\) to Artinian
local \(\Lambda\)-algebras with residue field \(k\).
Here a marking means the specified identification
of the closed fibre with \(x_0\), including all
its structure. No nonidentity automorphism
respects this marking, by unramifiedness.
The third property above therefore gives bijections
on isomorphism classes for the fibre products in
Schlessinger's criterion. A surjection of Artinian
local rings factors into small extensions, so this
gives (H1), (H2) and (H4) there. The fourth property
gives (H3). By Schlessinger
\cite[Theorem 2.11, pp.~212--215]{ib:schlessinger}
we have a complete noetherian local
\(\Lambda\)-algebra \(D\) with residue field \(k\)
and a universal system \(\xi_N\) over
\(D_N=D/\mathfrak m_D^N\), \(N\geq1\). This
gives \(M=\operatorname{Spf}D\) in the diagram.

\Needspace{10\baselineskip}
\begin{lemma}[Parameters on a thickened scheme]
\label{ib:parameters}
Let \(V\) be any \(R_n\)-scheme and \(x\) an object
over \(V\) identified over \(V_0\) with the pullback
of \(x_0\). There is a unique \(\Lambda\)-algebra map
\[
  h:D\longrightarrow\Gamma(V,\OO_V),\qquad
  h(\mathfrak m_D)\subset
             \Gamma(V,\mathfrak m\OO_V)
\]
for which \(x\) is isomorphic to \(h^*\xi\)
respecting the identification. The isomorphism
itself is unique.
\end{lemma}

\begin{proof}
This is the argument of
\cite[Lemma 6.1, p.~9]{ib:proper-descent}.
The condition on the ideal makes pullback meaningful
at a finite level. Uniqueness allows gluing, so
let \(V=\Spec A\). At \(n=0\) use the residue
map to \(k\). For \(n>0\) put \(I=\mathfrak m^n A\)
and \(A'=A/I\). By induction we have a map to
\(A'\) through \(D_N\), say \(N=n\), and the marked
identification over \(A'\). Form the ring
\[
                 E=A\times_{A'}D_N .
\]
It surjects onto \(D_N\) with kernel \(I\).
The action of \(E\) on \(I\) factors through \(k\),
since \(\mathfrak m I=0\) and the map from \(D_N\)
to \(A/\mathfrak m A\) factors through \(k\).
Thus \(E\) is local with residue field \(k\),
\(\mathfrak m_E^N\subset I\) and
\(\mathfrak m_E I=0\).

Choose lifts in \(\mathfrak m_E\) of a finite
set of generators of the maximal ideal of \(D_N\).
The \(\Lambda\)-algebra \(E_0\) that they generate
surjects onto \(D_N\) by successive approximation.
It is Artinian, being generated by finitely many
nilpotents over an Artinian quotient of \(\Lambda\).
Thus \(E=E_0+I\) is the filtered union of Artinian
local rings \(E_\alpha=E_0+I_\alpha\) as
\(I_\alpha\) runs through the finite dimensional
\(k\)-subspaces of \(I\). They all have residue
field \(k\).

Glue \(x\) on \(A\) and \(\xi_N\) on \(D_N\)
over their specified identification on \(A'\),
using the third property. The object on \(E\)
comes from some \(E_\alpha\) by the first
property. Mark its closed fibre via \(D_N\).
Prorepresentability gives a map \(D\to E_\alpha\)
and a marked isomorphism. Its composite to \(D_N\)
is the canonical projection and its isomorphism
there is the prescribed one by uniqueness on
Artinian rings. Projection to \(A\) gives the
required lifting.

Two such maps to \(A\) lift the same map to
\(A'\) and therefore give two maps to \(E\),
using the projection to \(D_N\) as second
coordinate. Both factor through one \(E_\alpha\),
since they kill \(\mathfrak m_D^{n+1}\) and this
quotient of \(D\) is finitely generated over
\(\Lambda\). The comparison of their pullbacks
over \(A\) and the identity over \(D_N\) agree
over \(A'\) by induction. Hence they give an
isomorphism over \(E\). It is defined over some
larger \(E_\beta\) and preserves the marking.
Prorepresentability there gives equality of the
two maps. The isomorphism over \(V\) is unique
by unramifiedness across the nilpotent ideal
\(\mathfrak m\OO_V\).
\end{proof}

Apply the lemma on \(Y_n\) and \((Y^2)_n\).
The datum respects the closed marking, so the two
classifying maps on the double product coincide.
By formal functions \cite[III, 4.1.5]{ib:ega31}
we obtain
\[
 D\longrightarrow\varprojlim_n\Gamma(Y_n,\OO)
      =\Gamma(Y,\OO)
    \rightrightarrows \Gamma(Y^2,\OO)
      =\varprojlim_n\Gamma((Y^2)_n,\OO).
\]
The two composites agree. The equalizer here is
\(R\) by the effective epimorphism condition.
Every element of \(\mathfrak m_D\) maps into
\(\mathfrak m\), since it vanishes on the
nonempty closed fibre. Hence there is a continuous
map \(D\to R\) and a compatible family \(x_n\)
on the \(R_n\), whose identifying isomorphisms
on \(Y_n\) carry the datum to the identity by
uniqueness. This is the formal descent at the
turn from scan~29 to scan~31. The equalizer on
functions entered \emph{after} taking the inverse
limit. Reduction modulo \(\mathfrak m^{n+1}\)
is in general nonflat, and no exactness of the
reduced equalizer was used.

\section{From a formal family to a proper algebraic space}
\label{ib:proper-contraction}

It remains to recover an algebraic object from the
\(x_n\) in the proof of Theorem~\ref{ib:proper-rigid}.
The original family on \(Y\) supplies more than a
test on curves. It algebraizes the pullback of the
entire formal family. We use this first on a finite
flat cover of a modification, then contract the
modification using the family on all the
neighbourhoods of its centre.

\Needspace{10\baselineskip}
\begin{proposition}[Algebraization after a proper surjection]
\label{ib:proper-space}
Let \(R\) be complete noetherian local, \(S=\Spec R\),
and \(R_n=R/\mathfrak m^{n+1}\) as above. Let \(X_n\)
be a compatible system of proper algebraic spaces
over the \(R_n\). Suppose there are a proper surjection
of schemes \(Y\to S\), a proper algebraic space \(P\)
over \(Y\) and compatible isomorphisms
\[
 P\times_S\Spec R_n \simeq X_n\times_{\Spec R_n}Y_n .
\]
Then the \(X_n\) come from a proper algebraic space
\(X\) over \(S\), unique up to unique isomorphism
respecting the identifications. If the \(X_n\) are
flat over the \(R_n\), then \(X\) is flat over \(R\).
\end{proposition}

\begin{proof}
This is Proposition 7.1 of \cite{ib:proper-descent}.
There is no equalizer hypothesis here. We give the
argument, distinguishing completion at the closed
point from completion along the centre.

The formal comparison for morphisms
\cite[Tag 0A4Z]{picard:Stacks} says that from a
proper space to a separated space of finite type
over \(S\), maps are the same as compatible maps
on the reductions modulo \(\mathfrak m^{n+1}\).
This gives uniqueness, and will also give the
compatibility of every comparison below. Work by
noetherian induction on closed subschemes of \(S\).
The hypotheses persist over each quotient \(R/J\).
We may assume that the family has been algebraized
there whenever \(J\ne0\).

If \(R\) is nonreduced, choose a nonzero square-zero
ideal \(J\). The restriction over \(R/J\) has the
same reduction as the original formal space in
the sense of McQuillan
\cite[Setup 6.1, Lemma 6.5 and Fact A.24]{ib:mcq25}.
His lemma says that algebraizability of a proper
formal algebraic space is equivalent to that of
this reduction. Its consistency hypothesis holds
over the excellent ring \(R\). In this use it is
the nilradical on formal affine charts that matters.
Even over a reduced complete local ring, taking
only the closed fibre would lose the deformation.
The square-zero argument of
Lemma~\ref{ib:formal-components} describes the
extension calculation for schemes. McQuillan uses
the sheaf of local ring extensions, its obstruction
in degree two and the comparisons for coherent
modules also on the \'etale site of the space.
Applying the lemma to both formal spaces proves
this step.

Suppose then that \(R\) is reduced. Over the generic
point of each irreducible component of \(S\) choose
a closed point of the fibre of \(Y\), with finite
residue extension. Take the disjoint union \(Z\)
of their reduced closures. This is proper over
\(S\) and maps onto \(S\). On some dense open \(U\)
the map is finite locally free of positive rank.
Indeed remove the intersections of the components,
shrink about each generic point to get a proper
quasi-finite map, then use generic freeness.
By flattening \cite[Tag 0B49]{picard:Stacks}
there is a blow-up \(S_1\to S\) with centre
outside \(U\) for which the strict transform
\(Z_1\to S_1\) is finite locally free. The inverse
image of \(U\) is dense in the blow-up, so the rank
is everywhere positive. We have the diagram
\[
 \begin{array}{ccccc}
 Z_1&\longrightarrow&Z&\longrightarrow&Y\\
 \downarrow&&\downarrow&&\downarrow\\
 S_1&\longrightarrow&S&=&S .
 \end{array}
\]

Pull \(P\) back to \(Z_1\). On the double product
over \(S_1\) its two pullbacks are proper over \(R\).
Their completions at \(\mathfrak m\) are identified
by the specified isomorphisms with the pullbacks
of \(X_n\). Formal comparison gives an isomorphism
of the algebraic spaces. It is over the double
product by uniqueness applied to the two structure
maps. On the triple product the cocycle holds by
the same argument. Descent along the single finite
locally free cover is effective for algebraic spaces
\cite[Tag 0ADV(1)]{picard:Stacks}. Thus there is
a proper space \(X_1'\) over \(S_1\). Its reductions
modulo \(\mathfrak m^{n+1}\) are the pullbacks of
\(X_n\), since the comparison on \(Z_1\) respects
the datum at every level.

Let \(I\) be the ideal of the centre. If \(I=R\)
we are done. Otherwise \(I\subset\mathfrak m\)
and \(I^a\ne0\) for every \(a\geq1\), since \(V(I)\)
misses all generic points. Induction supplies a
proper algebraization \(X^{(a)}\) over \(R/I^a\).
These algebraizations are compatible by formal
comparison over the complete local quotients.
They form a locally noetherian formal algebraic
space \(W\) adic over the completion \(S_{/I}\).
Indeed an affine \'etale covering at level one
lifts compatibly along the nilpotent thickenings.
On its lifted charts the ideals \(I^a\) give the
successive quotients of the inverse limit ring,
as in the proof of Corollary~\ref{ib:proj-descended}.
The diagonal is closed at each level, giving
separatedness over \(S\), and the underlying
reduced space is of finite type over \(S\).

On \(S_1\times_S\Spec(R/I^a)\) the two spaces
\[
   X_1'\times_S\Spec(R/I^a),\qquad
   X^{(a)}\times_S S_1
\]
are proper over \(R\) and their completions at
\(\mathfrak m\) are identified. The isomorphisms
given by formal comparison are compatible as \(a\)
varies. We conclude that
\[
       (X_1')_{/I}\simeq
       W\times_{S_{/I}}(S_1)_{/I}.
\]
It is here that the two completions meet.
The map \((S_1)_{/I}\to S_{/I}\) is a formal
modification since the blow-up is proper and an
isomorphism away from \(V(I)\). Its adic base
change to \(W\) is again a formal modification
\cite[Tags 0GDM, 0GDN]{picard:Stacks}.

Apply Artin's contraction theorem
\cite[Theorem 3.1]{ib:artin70} in the form
\cite[Tags 0GIB, 0GHF]{picard:Stacks}. The local
rings of \(S\) are excellent, \(X_1'\) is separated
of finite type over \(S\), and \(W\) has the
separatedness and finiteness just checked.
We obtain a separated algebraic space \(X\)
locally of finite type over \(S\), a proper map
\(X_1'\to X\), and a closed set \(T\) of \(X\).
The completion along \(T\) is \(W\), the inverse
image of \(T\) is the inverse image of \(V(I)\),
and off these sets the map is an isomorphism.
Thus \(T\) is precisely the underlying inverse
image of \(V(I)\). On it the map is onto, since
\(S_1\to S\) is onto and we have the displayed
fibre product of completions. It follows that
\(X_1'\to X\) is surjective. The properness of
\(X_1'\) over \(S\) implies quasi-compactness and
universal closedness of \(X\) over \(S\), hence
properness.

Completion along \(T\) may now be taken in the
\(I\)-adic topology, giving
\(X\times_S\Spec(R/I^a)\simeq X^{(a)}\).
For \(a\geq n+1\) we have
\(I^a\subset\mathfrak m^{n+1}\), which gives the
required \(X_n\). Finally flatness at points of
the closed fibre follows from flatness at all
levels by the local criterion, applied on \'etale
charts. The nonflat locus is closed and its
proper image misses the closed point of the
local base. It is empty.
\end{proof}

\subsection{The markings and the group law}

\begin{proof}[Conclusion of the proof of Theorem~\ref{ib:proper-rigid}]
Apply Proposition~\ref{ib:proper-space} to the
underlying family of spaces. Each closed marking
is algebraized by \cite[Tag 08BG]{picard:Stacks},
since its first level is closed in the proper
special fibre. The same flatness argument applies
to it. For pairs, the open on which the universal
condition on global functions holds contains the
closed point and hence is all of \(S\). In the
relative Picard space the compatible sections over
the \(R_n\) give a section over \(R\)
\cite[Tag 07X8, case II]{picard:Stacks}, applied
with base \(\Spec R\). In both cases unramifiedness
of the automorphism space at the identity holds
on an open containing the closed point. This gives
the algebraization property (R5) of
\cite[\S4]{ib:proper-descent}.

For two such objects on a proper \(R\)-scheme
\(V\), compatible isomorphisms on the \(V_n\)
give a unique isomorphism on \(V\). Apply
\cite[III, 5.4.1]{ib:ega31} to sections of the
separated, locally finitely presented isomorphism
scheme over \(V\). A quasi-compact open containing
the image of \(V_0\) contains the images of all
the formal levels, and any resulting section must
land there by properness of \(V\). Use this first
on \(Y\) for the identifying isomorphism and then
on \(Y^2\) for its compatibility with the datum.
This completes the proof for spaces with markings
and for pairs.

For an abelian scheme on \(Y\) mark its origin.
The tangent bundle on each geometric fibre
has only constant global sections in the
translation trivialization, so fixing the
origin kills all infinitesimal automorphisms.
We obtain a proper flat space \(X\) over
\(S^\flat\) with one closed marking \(Z\).
Its geometric fibres with their markings are
abelian varieties with origin, as one sees after
lifting geometric points to \(Y\). Hence \(X\)
is smooth and \(Z\) is a section. Indeed \(Z\)
is proper and quasi-finite, hence finite, and
flat of finite presentation with rank one, so
the unit gives an isomorphism on its algebra.

For \(r=1,2,3\) the pointed maps \(X^r\to X\)
form a separated unramified scheme locally of
finite presentation, by exactly the argument
with pointed maps in Section~\ref{ib:proper-parameters}.
It used the group structure only on geometric
fibres for this assertion. The law and the inverse
upstairs are compatible sections for \(r=2,1\).
They descend along \(p\) by
Lemma~\ref{ib:proper-sections}, and the identities
in at most three variables follow by uniqueness.
Thus \(X\) is a proper smooth commutative group
algebraic space with geometrically connected fibres.
By Raynaud's theorem it is a scheme. See Brochard
\cite[Proposition 2.14 and the proof of Proposition
2.16]{ib:brochard} for the application to a group
with trivial inertia. The full faithfulness for
homomorphisms was proved above.
\end{proof}

There is also a scheme conclusion for the
\emph{formal} family asked for on scan~43(c).
Suppose the given family upstairs is a scheme, and work after completion at the point
of \(S\), with \(f\) an effective epimorphism.
Take a closed point of \(Y_0\) with residue field
\(l\) finite over \(k\). Then \(X_0\) becomes a
scheme over \(l\). Write \(k'\) for the maximal
separable subextension. The map
\(\Spec l\to\Spec k'\) is finite faithfully flat
and radicial. Every affine open upstairs is stable
under the descent datum, because the two projections
of the double product identify the same underlying
points. It descends as an affine by faithfully flat
descent. Hence \(X_0\times_k k'\) is a scheme. Lift \(k'/k\) to a finite
\'etale extension of \(R\) by henselianity.
All the higher levels are then schemes by
\cite[Tag 05ZR]{picard:Stacks}. They yield a
formal scheme as in
Corollary~\ref{ib:proj-descended}. This uses the
latitude for a finite \'etale extension in part (b).
It does not prove that the algebraic space over the
whole local base is a scheme.

For scan~45(d) the edited auxiliary morphism is
projective surjective. The flatness condition on
the neutral Picard components there is imposed
over the infinitesimal local bases at points
\emph{upstairs}. Corollary~\ref{ib:proj-descended}
gives the componentwise projectivity conclusion
with constant global functions on the closed
fibre and flat compatible neutral components
\emph{downstairs}. We leave the passage from the
listed hypotheses on the sheet alone to this
projectivity conclusion open. The final remark
on that scan imposes no ampleness on the line.
Theorem~\ref{ib:proper-rigid} treats its class
under the geometric functions hypothesis. An
actual line with its isomorphisms has scalar
automorphisms, and descent of a section of the
Picard sheaf does not give a specified line with
a specified datum. See
\cite[nos.~43--45 and 118--120]{ib:cote100-study}
for the three questions separately.

\Needspace{13\baselineskip}
\subsection{A test by elliptic curves}

\begin{corollary}[Effective descent on every open]
\label{ib:ell-test}
For a proper surjection of finite presentation
\(f:Y\to S\) the following conditions are
equivalent.
\begin{enumerate}
\item On every open of \(S\), pullback gives
an equivalence from abelian schemes to abelian
schemes with descent datum.
\item The same holds for elliptic curves.
\item The map \(\OO_S\to\mathcal B\) is an
isomorphism.
\item The map \(f\) is an effective epimorphism
of schemes.
\end{enumerate}
\end{corollary}

\begin{proof}
By Lemma~\ref{ib:proper-equalizer} and
Theorem~\ref{ib:proper-rigid} only necessity for
elliptic curves remains. Here we use
\cite[Corollary 1.3 and \S3]{ib:proper-descent}.
For \(j\) and \(d=j-1728\) invertible use
\[
 E_j:\qquad y^2+xy=x^3-\frac{36}{d}x-\frac1d .
\]
The integral Weierstrass formulas give
\(c_4=j/d,\ c_6=-j/d,\ \Delta=j^2/d^3\)
and \(c_4^3/\Delta=j\). For the discriminant
the identity can be checked over the universal
ring \(\ZZ[j,1/(jd)]\) before specialization,
so it holds also in characteristics two and three.

Over an affine open \(\Spec R\) write
\(C=\Gamma(Y,\OO)\), \(B=\Gamma(S,\mathcal B)\),
restricting \(Y,S\) throughout. Suppose first
\(0\ne a\in\ker(R\to C)\). It is nilpotent by
surjectivity. Localize at a maximal ideal where
it stays nonzero. Choose \(r\) whose residue is
different from \(0,1728\), possible even over
\(\mathbf F_2\) since the two exclusions coincide
there. On a principal neighbourhood \(E_r\)
and \(E_{r+a}\) have identical pullbacks with
the same datum, yet their \(j\)-invariants differ.
Full faithfulness excludes this.

Now suppose \(R\subset B\) and \(b\in B\) has
nonzero class in \(B/R\) at some maximal ideal
of \(R\). Over the local ring, the integral
radicial surjection makes the corresponding
algebra local. If the residue of \(b\) lies in
the ground residue field, add an element of
the local ring to avoid \(0,1728\). Otherwise
neither value occurs. Shrink to a principal
neighbourhood on which \(b\) so adjusted and
\(b-1728\) are units in the intermediate algebra.
Its class is still nonzero at the chosen point.
The equation \(E_b\) pulls back to \(Y\) with
identical equations on the double product, so
has the identity datum. Effectivity would descend
its invariant to the base, a contradiction.
\end{proof}

Thus injectivity on functions, the hypothesis
in the last sentence of
\cite[IX, 13.5.3(a), pp.~502--503]{ib:sga7ix},
suffices for homomorphisms. For arbitrary objects
with datum one must require the equalizer, as in
the insertion on scan~27. On the cusp of
Section~\ref{ib:formal-curves} the intermediate
ring is \(\CC[[t^3,t^4,t^5]]\). Indeed in the
completed tensor presentation the relations
\(x^3-y^3,\ x^4-y^4\) have order at least three,
so no linear combination of \(t,t^2\) can be added.
The tensor product is already complete since the
normalization is finite. Compare the polynomial
calculation of Romagny, Rydh and Zalamansky
\cite[Example 2.3.3]{ib:rrz}. The two applications
in Section~\ref{ib:two-sga} retain their conclusions.

\Needspace{13\baselineskip}
\subsection{Constant families on the fibres}

\begin{corollary}
\label{ib:proper-constant}
Let \(S\) be locally noetherian, \(f\) proper and
\(f_*\OO_Y=\OO_S\) via the structure map.
For each category of Theorem~\ref{ib:proper-rigid}
pullback is fully faithful even on forgetting the
datum. Its essential image consists of objects
whose restriction to every \(Y_s\) comes from an
object over \(\kappa(s)\).
\end{corollary}

\begin{proof}
We give the argument of
\cite[Corollary 1.5 and \S8]{ib:proper-descent}.
By Stein factorization the fibres are nonempty
and geometrically connected. In particular
\(Y^2\) and \(Y^3\) also have geometrically
connected fibres. Two sections of a separated
unramified scheme over either product which agree
on the small diagonal agree everywhere. Their
equalizer is open and closed and meets each fibre.
The same reasoning applies after any base change.
This proves compatibility of every arrow between
pullbacks, using the pointed mapping scheme for
abelian homomorphisms. The theorem then gives
full faithfulness.

For an object \(x'\) over \(Y\) in the first two
categories let \(H\) be the isomorphism scheme
of its two pullbacks over \(Y^2\). We need a
section restricting to the identity on the diagonal.
There is one on each fibre by assumption. Over
the completion \(R\) of \(\OO_{S,s}\) choose
the given identification over \(Y_s\). Without
any datum, Lemma~\ref{ib:parameters} on \(Y_n\)
still gives a map
\[
       D\longrightarrow\Gamma(Y_R,\OO)=R
\]
by formal functions and flat base change. As
above, Proposition~\ref{ib:proper-space} and the
argument with markings give a realization over
\(R\) with the specified isomorphism on \(Y_R\).
It induces the required section of \(H\) over the
completed base. Its two pullbacks to the double
base of the faithfully flat map
\(\OO_{S,s}\to R\) agree by the diagonal argument.
It therefore descends over \(\OO_{S,s}\), and
extends over a neighbourhood by finite presentation
locally on the target and quasi-compactness and
quasi-separatedness of the product. The identity
on the diagonal spreads out as well. Uniqueness
glues these sections and gives the cocycle on
\(Y^3\). Apply the theorem, since \(\mathcal B=\OO_S\).
For abelian schemes mark the origin. The isomorphisms
obtained preserve the law, by rigidity of pointed
maps between abelian schemes, and the result follows.
\end{proof}

The condition is on \(Y_s\) as a scheme over
\(\kappa(s)\). A list of isomorphic geometric
fibres of \(x'\) at its points gives neither the
identification on a nonreduced \(Y_s\) nor the
object over \(\kappa(s)\) required here.

\subsection{Forgetting the origin}

On scan~43 the first sentence of the remark
says \emph{effective} descent for flat relative
schemes and the next asks whether a given proper
flat datum is effective. We have proved the
assertion about maps after
Lemma~\ref{ib:proper-equalizer}. The distinction
for objects can already be seen in relative
dimension one. This application of the example
of Zomervrucht is from
\cite[no.~42]{ib:cote100-study} and
\cite[Remark 11.5]{ib:proper-descent}.

Take the elliptic torsor \(Q\) over the excellent
normal local surface \(S\) of
Example~\ref{ib:cone-torsor}. It is a proper
smooth algebraic space which is not a scheme.
Choose a proper birational map \(Y\to Q\) with
\(Y\) a normal scheme, by Chow's lemma
\cite[Tag 088U]{picard:Stacks} and finite
normalization. Since \(Q\) is normal the direct
image of \(\OO_Y\) is \(\OO_Q\), as one may
check on normal \'etale charts. The torsor has
direct image \(\OO_S\), as is seen on a trivializing
\'etale cover. Thus \(Y\to S\) satisfies the
hypothesis of Corollary~\ref{ib:proper-constant}.
Over \(Y\) the pullback of \(Q\) has a section
and is a scheme. It has its canonical descent
datum as a family of curves. A flat scheme \(V\)
over \(S\) inducing this datum would become
isomorphic to \(Q\) on the trivializing cover.
Indeed there both are flat schemes and the
isomorphism and its inverse descend uniquely
by the assertion about maps. By uniqueness on
the overlaps they glue to \(V\simeq Q\), which
is impossible. The section used to trivialize
the torsor over \(Y\) cannot be kept as a marking
for this datum.

\backmatter
\phantomsection
\addcontentsline{toc}{chapter}{Bibliography}
\bibliographystyle{plainnat}
\bibliography{TOME_references}

\chapter*{Index of results}
\addcontentsline{toc}{chapter}{Index of results}
\markboth{Index of results}{Index of results}
\Needspace{4\baselineskip}
\section*{Chapter 1}
\par\noindent Theorem~\ref{thm-der-a}\quad Sharp one-dimensional bounds\dotfill\pageref{thm-der-a}\par
\par\noindent Theorem~\ref{thm-der-b}\quad The height-two comparison\dotfill\pageref{thm-der-b}\par
\par\noindent Example~\ref{ex-der-two}\quad The first binary values\dotfill\pageref{ex-der-two}\par
\par\noindent Lemma~\ref{lem-der-log}\quad Logarithmic flow over the coefficient algebra\dotfill\pageref{lem-der-log}\par
\par\noindent Lemma~\ref{lem-der-katz}\quad Katz's translation identity\dotfill\pageref{lem-der-katz}\par
\par\noindent Lemma~\ref{lem-der-coeff}\quad From the origin to every coefficient\dotfill\pageref{lem-der-coeff}\par
\par\noindent Lemma~\ref{lem-der-intlog}\quad The logarithm denominator recursion\dotfill\pageref{lem-der-intlog}\par
\par\noindent Proposition~\ref{prop-der-affine}\quad The sharp affine loss\dotfill\pageref{prop-der-affine}\par
\par\noindent Lemma~\ref{lem-der-rescale}\quad Integral contraction\dotfill\pageref{lem-der-rescale}\par
\par\noindent Proposition~\ref{prop-der-floor}\quad The floor-sum exponent\dotfill\pageref{prop-der-floor}\par
\par\noindent Proposition~\ref{prop-der-power-residues}\quad Normalized leading residues\dotfill\pageref{prop-der-power-residues}\par
\par\noindent Proposition~\ref{prop-der-distribution-cycle}\quad The distribution-algebra cycle\dotfill\pageref{prop-der-distribution-cycle}\par
\par\noindent Remark~\ref{rem-der-endpoints}\quad Height one and infinite height\dotfill\pageref{rem-der-endpoints}\par
\par\noindent Remark~\ref{rem-der-normalization}\quad Changes of normalization\dotfill\pageref{rem-der-normalization}\par
\par\noindent Remark~\ref{rem-der-divided-powers}\quad The integral lattice and divided powers\dotfill\pageref{rem-der-divided-powers}\par
\par\noindent Proposition~\ref{prop-der-teich}\quad A coordinate from finite character averaging\dotfill\pageref{prop-der-teich}\par
\par\noindent Proposition~\ref{prop-der-ramified}\quad The ramified height obstruction\dotfill\pageref{prop-der-ramified}\par
\Needspace{4\baselineskip}
\section*{Chapter 2}
\par\noindent Theorem~\ref{thm-der-c}\quad The Honda Cartier dual\dotfill\pageref{thm-der-c}\par
\par\noindent Theorem~\ref{thm-der-cyclic}\quad Every cyclic display type\dotfill\pageref{thm-der-cyclic}\par
\par\noindent Theorem~\ref{thm-der-total}\quad The total-slope inequality\dotfill\pageref{thm-der-total}\par
\par\noindent Proposition~\ref{prop-der-cyclic-group}\quad The integral cyclic group and its logarithm\dotfill\pageref{prop-der-cyclic-group}\par
\par\noindent Lemma~\ref{lem-der-cyclic-contraction}\quad Weighted logarithmic contraction\dotfill\pageref{lem-der-cyclic-contraction}\par
\par\noindent Proposition~\ref{prop-der-cyclic-propagation}\quad Propagation across selected gaps\dotfill\pageref{prop-der-cyclic-propagation}\par
\par\noindent Lemma~\ref{lem-der-terminal-loss}\quad The terminal rectangle\dotfill\pageref{lem-der-terminal-loss}\par
\par\noindent Lemma~\ref{lem-der-mixed-transfer}\quad Mixed transfer at one selected gap\dotfill\pageref{lem-der-mixed-transfer}\par
\par\noindent Proposition~\ref{prop-der-mixed-codimension}\quad One loss for all directions\dotfill\pageref{prop-der-mixed-codimension}\par
\par\noindent Example~\ref{ex-der-mixed-terminal}\quad A sharp mixed witness\dotfill\pageref{ex-der-mixed-terminal}\par
\par\noindent Example~\ref{ex-der-cyclic-six}\quad A nonalternating six-cycle\dotfill\pageref{ex-der-cyclic-six}\par
\par\noindent Lemma~\ref{lem-der-honda-dp}\quad The Honda mixed affine estimate\dotfill\pageref{lem-der-honda-dp}\par
\par\noindent Corollary~\ref{cor-der-dual-cross}\quad Exact off-diagonal derivatives\dotfill\pageref{cor-der-dual-cross}\par
\par\noindent Proposition~\ref{prop-der-dual-restricted}\quad The restricted operation on the strict-module dual\dotfill\pageref{prop-der-dual-restricted}\par
\par\noindent Corollary~\ref{cor-der-pullback}\quad Integral maps and products\dotfill\pageref{cor-der-pullback}\par
\Needspace{4\baselineskip}
\section*{Chapter 3}
\par\noindent Theorem~\ref{igusa:flat-picard}\quad Flat torsion Picard schemes\dotfill\pageref{igusa:flat-picard}\par
\par\noindent Theorem~\ref{igusa:hulls}\quad Explicit unpointed hulls\dotfill\pageref{igusa:hulls}\par
\par\noindent Theorem~\ref{igusa:infinitesimal-obstruction}\quad An infinitesimal Albanese obstruction\dotfill\pageref{igusa:infinitesimal-obstruction}\par
\par\noindent Theorem~\ref{igusa:trait-obstruction}\quad Failure to assemble reduced Picard varieties\dotfill\pageref{igusa:trait-obstruction}\par
\par\noindent Lemma~\ref{igusa:cover}\quad Lifting the affine involution\dotfill\pageref{igusa:cover}\par
\par\noindent Remark~\ref{igusa:canonical-multiples}\quad Canonical multiples of the cover\dotfill\pageref{igusa:canonical-multiples}\par
\par\noindent Proposition~\ref{igusa:fixed-elliptic}\quad The distinguished fixed elliptic subgroup\dotfill\pageref{igusa:fixed-elliptic}\par
\par\noindent Lemma~\ref{igusa:dual-fixed}\quad The entire dual fixed group\dotfill\pageref{igusa:dual-fixed}\par
\par\noindent Lemma~\ref{igusa:picard-descent}\quad Picard descent over an arbitrary base\dotfill\pageref{igusa:picard-descent}\par
\par\noindent Proposition~\ref{igusa:graph}\quad Classification by a graph of two-torsion\dotfill\pageref{igusa:graph}\par
\par\noindent Lemma~\ref{igusa:two-torsion}\quad The formal two-torsion equations\dotfill\pageref{igusa:two-torsion}\par
\par\noindent Proposition~\ref{igusa:affine-hull}\quad The affine parameter and the unpointed problem\dotfill\pageref{igusa:affine-hull}\par
\par\noindent Proposition~\ref{igusa:effectivity}\quad Projective families over the full base\dotfill\pageref{igusa:effectivity}\par
\par\noindent Proposition~\ref{igusa:off-diagonal}\quad An off-diagonal ordinary deformation\dotfill\pageref{igusa:off-diagonal}\par
\par\noindent Example~\ref{igusa:finite-group-rigidity}\quad A finite-level failure of rigidity\dotfill\pageref{igusa:finite-group-rigidity}\par
\par\noindent Example~\ref{igusa:flat-torsor}\quad A flat torsor with a smaller tangent image\dotfill\pageref{igusa:flat-torsor}\par
\par\noindent Example~\ref{igusa:elliptic-tangent}\quad An ordinary torsion component without a section\dotfill\pageref{igusa:elliptic-tangent}\par
\par\noindent Theorem~\ref{igusa:criterion}\quad When the Albanese fibration lifts\dotfill\pageref{igusa:criterion}\par
\par\noindent Remark~\ref{igusa:partsch-count}\quad The count of tangent directions\dotfill\pageref{igusa:partsch-count}\par
\par\noindent Corollary~\ref{igusa:every-trait}\quad Every complete discrete valuation ring\dotfill\pageref{igusa:every-trait}\par
\par\noindent Proposition~\ref{igusa:hodge-de-rham}\quad Hodge numbers and de Rham cohomology\dotfill\pageref{igusa:hodge-de-rham}\par
\par\noindent Theorem~\ref{igusa:obstructed}\quad Obstructed deformations\dotfill\pageref{igusa:obstructed}\par
\par\noindent Proposition~\ref{igusa:closure}\quad The closure for \(e\le p-1\)\dotfill\pageref{igusa:closure}\par
\Needspace{4\baselineskip}
\section*{Chapter 4}
\par\noindent Theorem~\ref{thm:degree-two-minimum}\quad The minimum degree is two\dotfill\pageref{thm:degree-two-minimum}\par
\Needspace{4\baselineskip}
\section*{Chapter 6}
\par\noindent Proposition~\ref{ib:pair-descent}\quad The descent datum on the trivial torsor\dotfill\pageref{ib:pair-descent}\par
\par\noindent Lemma~\ref{ib:pair-effective}\quad A finite locally free multisection\dotfill\pageref{ib:pair-effective}\par
\par\noindent Proposition~\ref{ib:pair-pro}\quad The pro-object for projective groups\dotfill\pageref{ib:pair-pro}\par
\par\noindent Theorem~\ref{ib:alb-maximal}\quad The Albanese torsor of a family\dotfill\pageref{ib:alb-maximal}\par
\par\noindent Proposition~\ref{ib:alb-commutative}\quad Torsors under commutative groups over a field\dotfill\pageref{ib:alb-commutative}\par
\par\noindent Proposition~\ref{ib:conormal-group}\quad The conormal module at the identity\dotfill\pageref{ib:conormal-group}\par
\par\noindent Theorem~\ref{ib:conormal-pic}\quad The neutral Picard scheme in characteristic zero\dotfill\pageref{ib:conormal-pic}\par
\par\noindent Example~\ref{ib:quartic-line}\quad A line that disappears to first order\dotfill\pageref{ib:quartic-line}\par
\par\noindent Proposition~\ref{ib:affine-cover}\quad The affine quotient and the cover\dotfill\pageref{ib:affine-cover}\par
\par\noindent Proposition~\ref{ib:affine-end}\quad The endomorphism test for a torsor\dotfill\pageref{ib:affine-end}\par
\par\noindent Theorem~\ref{ib:one-derivation}\quad Recovering a coordinate from the action\dotfill\pageref{ib:one-derivation}\par
\par\noindent Proposition~\ref{ib:torsor-exponent}\quad The exponent in the local ring\dotfill\pageref{ib:torsor-exponent}\par
\par\noindent Example~\ref{ib:torsor-sum}\quad Two regular torsors whose sum is singular\dotfill\pageref{ib:torsor-sum}\par
\par\noindent Proposition~\ref{ib:acting-line}\quad Which operator algebras act on a given cover?\dotfill\pageref{ib:acting-line}\par
\par\noindent Example~\ref{ib:cusp-line}\quad A free algebra with a nonfree line of primitives\dotfill\pageref{ib:cusp-line}\par
\par\noindent Theorem~\ref{ib:cotangent-height}\quad The height-one correspondence in cotangent form\dotfill\pageref{ib:cotangent-height}\par
\par\noindent Example~\ref{ib:height-kernel}\quad A relation invisible on every fibre\dotfill\pageref{ib:height-kernel}\par
\par\noindent Lemma~\ref{ib:symmetric-morphism}\quad Restriction of a symmetric morphism\dotfill\pageref{ib:symmetric-morphism}\par
\par\noindent Example~\ref{ib:nonflat-v}\quad A finite group without the factorization\dotfill\pageref{ib:nonflat-v}\par
\par\noindent Theorem~\ref{ib:pic-v}\quad Frobenius pullback on a represented Picard sheaf\dotfill\pageref{ib:pic-v}\par
\par\noindent Proposition~\ref{ib:diff-v}\quad The differential and the restricted power\dotfill\pageref{ib:diff-v}\par
\par\noindent Corollary~\ref{ib:pic-power}\quad The operation in degree one\dotfill\pageref{ib:pic-power}\par
\par\noindent Example~\ref{ib:serre-v}\quad A Picard group on which the two products vanish\dotfill\pageref{ib:serre-v}\par
\par\noindent Proposition~\ref{ib:cartier-eval}\quad Evaluation on derivations\dotfill\pageref{ib:cartier-eval}\par
\par\noindent Proposition~\ref{ib:local-log}\quad The local divisor class obstruction\dotfill\pageref{ib:local-log}\par
\par\noindent Corollary~\ref{ib:global-log}\quad The two groups of classes\dotfill\pageref{ib:global-log}\par
\par\noindent Example~\ref{ib:seven-log}\quad A class of order seven\dotfill\pageref{ib:seven-log}\par
\par\noindent Lemma~\ref{ib:root-cover}\quad A root cover \'etale over prescribed points\dotfill\pageref{ib:root-cover}\par
\par\noindent Theorem~\ref{ib:projective-log}\quad A projective surface with a closed logarithm\dotfill\pageref{ib:projective-log}\par
\par\noindent Theorem~\ref{ib:v-lift}\quad The two universal extensions\dotfill\pageref{ib:v-lift}\par
\par\noindent Theorem~\ref{ib:v-envelope}\quad The vector envelope of the kernel\dotfill\pageref{ib:v-envelope}\par
\par\noindent Proposition~\ref{ib:v-connection}\quad The character and the connection\dotfill\pageref{ib:v-connection}\par
\par\noindent Theorem~\ref{ib:v-zero}\quad The equation of the zero locus\dotfill\pageref{ib:v-zero}\par
\par\noindent Proposition~\ref{ib:v-albanese}\quad Pullback from the Albanese torsor\dotfill\pageref{ib:v-albanese}\par
\par\noindent Proposition~\ref{ib:v-formal}\quad The two kernels on scan 212\dotfill\pageref{ib:v-formal}\par
\par\noindent Proposition~\ref{ib:v-mixed}\quad Completion over a nilpotent base\dotfill\pageref{ib:v-mixed}\par
\par\noindent Proposition~\ref{ib:lang-gerbe}\quad The marked object and its frames\dotfill\pageref{ib:lang-gerbe}\par
\par\noindent Lemma~\ref{ib:lang-relative}\quad Twisted orbits\dotfill\pageref{ib:lang-relative}\par
\par\noindent Corollary~\ref{ib:lang-finite}\quad Frobenius over a finite field\dotfill\pageref{ib:lang-finite}\par
\par\noindent Theorem~\ref{ib:lang-frames}\quad Fixed frames\dotfill\pageref{ib:lang-frames}\par
\par\noindent Proposition~\ref{ib:lang-flat}\quad Fixed generators and relations\dotfill\pageref{ib:lang-flat}\par
\par\noindent Example~\ref{ib:lang-cyclic}\quad Two failures for a cyclic module\dotfill\pageref{ib:lang-cyclic}\par
\par\noindent Proposition~\ref{ib:lang-orbit}\quad Finite spans of forward orbits\dotfill\pageref{ib:lang-orbit}\par
\par\noindent Proposition~\ref{ib:twist-test}\quad A single test for equivalence\dotfill\pageref{ib:twist-test}\par
\par\noindent Lemma~\ref{ib:twist-level}\quad The level of a conjugating element\dotfill\pageref{ib:twist-level}\par
\par\noindent Proposition~\ref{ib:twist-norm}\quad The two quotient tests\dotfill\pageref{ib:twist-norm}\par
\par\noindent Proposition~\ref{ib:twist-finite}\quad A twisted Frobenius\dotfill\pageref{ib:twist-finite}\par
\par\noindent Theorem~\ref{ib:twist-units}\quad Units of a finite-dimensional algebra\dotfill\pageref{ib:twist-units}\par
\par\noindent Theorem~\ref{ib:inertia}\quad Restriction to inertia\dotfill\pageref{ib:inertia}\par
\par\noindent Proposition~\ref{ib:inertia-approx}\quad Approximate isomorphisms\dotfill\pageref{ib:inertia-approx}\par
\par\noindent Proposition~\ref{ib:sylow-match}\quad Matching the reductions\dotfill\pageref{ib:sylow-match}\par
\par\noindent Example~\ref{ib:sylow-example}\quad Two incompatible changes of basis\dotfill\pageref{ib:sylow-example}\par
\par\noindent Proposition~\ref{ib:closed-graph}\quad The graph obstruction\dotfill\pageref{ib:closed-graph}\par
\par\noindent Example~\ref{ib:free-matrices}\quad Two simultaneous conjugations\dotfill\pageref{ib:free-matrices}\par
\par\noindent Proposition~\ref{ib:frame-fixed}\quad The two equivalences with a fixed line bundle\dotfill\pageref{ib:frame-fixed}\par
\par\noindent Example~\ref{ib:matrix-line}\quad A projective frame without a global matrix\dotfill\pageref{ib:matrix-line}\par
\par\noindent Theorem~\ref{ib:frame-class}\quad Projective frames and the relative class\dotfill\pageref{ib:frame-class}\par
\par\noindent Proposition~\ref{ib:frame-lift}\quad The hyperplane class on the descended space\dotfill\pageref{ib:frame-lift}\par
\par\noindent Proposition~\ref{ib:frame-stabilizer}\quad The marked and unmarked problems\dotfill\pageref{ib:frame-stabilizer}\par
\par\noindent Proposition~\ref{ib:generic-split}\quad The generic splitting test\dotfill\pageref{ib:generic-split}\par
\par\noindent Proposition~\ref{ib:sub-lift}\quad The parameter of a subsystem\dotfill\pageref{ib:sub-lift}\par
\par\noindent Proposition~\ref{ib:linear-parameter}\quad Linearity of the parameter map\dotfill\pageref{ib:linear-parameter}\par
\par\noindent Theorem~\ref{ib:grassmann}\quad Descent of the Grassmannian of systems\dotfill\pageref{ib:grassmann}\par
\par\noindent Proposition~\ref{ib:system-weight}\quad Multiples represented by line bundles\dotfill\pageref{ib:system-weight}\par
\par\noindent Example~\ref{ib:nonflat-system}\quad The parameter over a nonflat projective family\dotfill\pageref{ib:nonflat-system}\par
\par\noindent Example~\ref{ib:infinitesimal-system}\quad A pencil present only on the closed fibre\dotfill\pageref{ib:infinitesimal-system}\par
\par\noindent Proposition~\ref{ib:rational-line}\quad Extension of the hyperplane line\dotfill\pageref{ib:rational-line}\par
\par\noindent Proposition~\ref{ib:abel-differential}\quad Tangents and obstructions for the Abel map\dotfill\pageref{ib:abel-differential}\par
\par\noindent Theorem~\ref{ib:div-smooth}\quad Two smoothness criteria and semiregularity\dotfill\pageref{ib:div-smooth}\par
\par\noindent Example~\ref{ib:elliptic-ruled}\quad A moving extension on an elliptic curve\dotfill\pageref{ib:elliptic-ruled}\par
\par\noindent Proposition~\ref{ib:zappa-chart}\quad A double line and a node on the divisor scheme\dotfill\pageref{ib:zappa-chart}\par
\par\noindent Lemma~\ref{ib:flat-one}\quad One flat point and one free symmetric power\dotfill\pageref{ib:flat-one}\par
\par\noindent Theorem~\ref{ib:flat-seven}\quad Seven tests for a linear system\dotfill\pageref{ib:flat-seven}\par
\par\noindent Example~\ref{ib:primary-open}\quad The excluded nilpotent section\dotfill\pageref{ib:primary-open}\par
\par\noindent Example~\ref{ib:primary-empty}\quad When the whole linear system is empty\dotfill\pageref{ib:primary-empty}\par
\par\noindent Theorem~\ref{ib:projective-fibre}\quad Projective space on one geometric fibre\dotfill\pageref{ib:projective-fibre}\par
\par\noindent Proposition~\ref{ib:divisor-transverse}\quad The local test for a transverse divisor\dotfill\pageref{ib:divisor-transverse}\par
\par\noindent Theorem~\ref{ib:forms-parameter}\quad Divisors of degree \(n\) and the Veronese map\dotfill\pageref{ib:forms-parameter}\par
\par\noindent Proposition~\ref{ib:dual-powers}\quad Symmetric and divided powers under projective changes of frame\dotfill\pageref{ib:dual-powers}\par
\par\noindent Proposition~\ref{ib:matrix-descent}\quad Matrix bundles and the two coefficient maps\dotfill\pageref{ib:matrix-descent}\par
\par\noindent Theorem~\ref{ib:skeleton-degree}\quad The least degree on the universal skeleton\dotfill\pageref{ib:skeleton-degree}\par
\par\noindent Corollary~\ref{ib:stein-sharp}\quad Sharp degrees over Stein algebras\dotfill\pageref{ib:stein-sharp}\par
\par\noindent Corollary~\ref{ib:weight-ranks}\quad All character multiplicities on the universal gerbe\dotfill\pageref{ib:weight-ranks}\par
\par\noindent Theorem~\ref{ib:dense-rank}\quad Regular ranks with dense free locus\dotfill\pageref{ib:dense-rank}\par
\par\noindent Proposition~\ref{ib:analytic-multipliers}\quad Holomorphic bundles from finite quotients\dotfill\pageref{ib:analytic-multipliers}\par
\par\noindent Proposition~\ref{ib:pauli-multiplier}\quad A multiplier of order two and unbounded degree\dotfill\pageref{ib:pauli-multiplier}\par
\par\noindent Proposition~\ref{ib:restriction-image}\quad Which torsors come by restriction of scalars\dotfill\pageref{ib:restriction-image}\par
\par\noindent Proposition~\ref{ib:shapiro-powers}\quad The image for additive and multiplicative roots\dotfill\pageref{ib:shapiro-powers}\par
\par\noindent Proposition~\ref{ib:units-brauer}\quad The Brauer kernel of a purely inseparable extension\dotfill\pageref{ib:units-brauer}\par
\par\noindent Example~\ref{ib:units-conic}\quad A form of the additive group and its nontrivial torsor\dotfill\pageref{ib:units-conic}\par
\par\noindent Proposition~\ref{ib:norm-kernel}\quad The two reductions of the norm kernel\dotfill\pageref{ib:norm-kernel}\par
\Needspace{4\baselineskip}
\section*{Chapter 7}
\par\noindent Proposition~\ref{ib:linear-bidual}\quad Duality of linear functors\dotfill\pageref{ib:linear-bidual}\par
\par\noindent Theorem~\ref{ib:tensor-representable}\quad When the functor of elements is an algebraic space\dotfill\pageref{ib:tensor-representable}\par
\par\noindent Example~\ref{ib:linear-torsion}\quad The elements killed by a prime\dotfill\pageref{ib:linear-torsion}\par
\par\noindent Proposition~\ref{ib:aut-pushout}\quad Automorphisms and a relation on two thickenings\dotfill\pageref{ib:aut-pushout}\par
\par\noindent Example~\ref{ib:linear-polynomial}\quad Exponential actions on a cyclic module\dotfill\pageref{ib:linear-polynomial}\par
\par\noindent Proposition~\ref{ib:weights}\quad Characters of a diagonalizable group\dotfill\pageref{ib:weights}\par
\par\noindent Proposition~\ref{ib:finite-source}\quad Homomorphisms from a finite locally free group\dotfill\pageref{ib:finite-source}\par
\par\noindent Theorem~\ref{ib:finite-characters}\quad Finite Cartier duality\dotfill\pageref{ib:finite-characters}\par
\par\noindent Example~\ref{ib:alpha-p-pairing}\quad The pairing on \(\alpha_p\)\dotfill\pageref{ib:alpha-p-pairing}\par
\par\noindent Proposition~\ref{ib:additive-bidual}\quad The additive group and its bidual\dotfill\pageref{ib:additive-bidual}\par
\par\noindent Proposition~\ref{ib:character-digits}\quad Polynomial and formal characters\dotfill\pageref{ib:character-digits}\par
\par\noindent Proposition~\ref{ib:split-dual}\quad Extensions of the dual of the additive group\dotfill\pageref{ib:split-dual}\par
\par\noindent Proposition~\ref{ib:primitive-rigid}\quad Giving a primitive torsor a group law\dotfill\pageref{ib:primitive-rigid}\par
\par\noindent Proposition~\ref{ib:primitive-additive}\quad Primitive lines on the additive group\dotfill\pageref{ib:primitive-additive}\par
\par\noindent Corollary~\ref{ib:char-fpqc}\quad Faithfully flat splitting over the rationals\dotfill\pageref{ib:char-fpqc}\par
\par\noindent Proposition~\ref{ib:primitive-sheaf}\quad Primitive lines and the sheaf of extension classes\dotfill\pageref{ib:primitive-sheaf}\par
\par\noindent Example~\ref{ib:primitive-double}\quad An extension on a doubled projective line\dotfill\pageref{ib:primitive-double}\par
\par\noindent Proposition~\ref{ib:primitive-conductor}\quad Seminormality and primitive lines\dotfill\pageref{ib:primitive-conductor}\par
\par\noindent Proposition~\ref{ib:conductor-kernel}\quad Splitting on the first Frobenius kernel\dotfill\pageref{ib:conductor-kernel}\par
\par\noindent Proposition~\ref{ib:cusp-character-test}\quad Which base changes split the cusp extension\dotfill\pageref{ib:cusp-character-test}\par
\par\noindent Proposition~\ref{ib:ext-invariance}\quad Descent of extensions with an \'etale kernel\dotfill\pageref{ib:ext-invariance}\par
\par\noindent Example~\ref{ib:ext-radicial}\quad A finite flat kernel under a purely inseparable base change\dotfill\pageref{ib:ext-radicial}\par
\par\noindent Theorem~\ref{ib:as-perfection}\quad Artin--Schreier extensions of the additive group\dotfill\pageref{ib:as-perfection}\par
\par\noindent Corollary~\ref{ib:as-space}\quad Representability on perfect schemes\dotfill\pageref{ib:as-space}\par
\par\noindent Lemma~\ref{ib:fv-split}\quad The two operators on a crystalline test\dotfill\pageref{ib:fv-split}\par
\par\noindent Lemma~\ref{ib:scalar-degree}\quad A restriction on the value of a crystalline section\dotfill\pageref{ib:scalar-degree}\par
\par\noindent Proposition~\ref{ib:filtered-lines}\quad Nonisomorphic filtrations with the same pullback\dotfill\pageref{ib:filtered-lines}\par
\par\noindent Theorem~\ref{ib:three-lifts}\quad Three cases of the deformation theorem\dotfill\pageref{ib:three-lifts}\par
\par\noindent Lemma~\ref{ib:ordinary-parameter}\quad Marked lifts of the split ordinary group\dotfill\pageref{ib:ordinary-parameter}\par
\par\noindent Lemma~\ref{ib:crys-shear}\quad The logarithm in the crystal\dotfill\pageref{ib:crys-shear}\par
\par\noindent Theorem~\ref{ib:ordinary-log}\quad When the Hodge line determines the lift\dotfill\pageref{ib:ordinary-log}\par
\par\noindent Example~\ref{ib:all-split}\quad A prescribed identity can fail to lift even when all objects split\dotfill\pageref{ib:all-split}\par
\par\noindent Lemma~\ref{ib:height-defect}\quad Extensions from the first Frobenius kernel\dotfill\pageref{ib:height-defect}\par
\par\noindent Proposition~\ref{ib:mixed-restriction}\quad The additive pairing and restriction\dotfill\pageref{ib:mixed-restriction}\par
\par\noindent Proposition~\ref{ib:torus-two}\quad Two-extensions with multiplicative kernel\dotfill\pageref{ib:torus-two}\par
\par\noindent Theorem~\ref{ib:abelian-two}\quad The theorem of Oort and Oda\dotfill\pageref{ib:abelian-two}\par
\par\noindent Theorem~\ref{ib:support-limit}\quad Ext with support as a direct limit on thickenings\dotfill\pageref{ib:support-limit}\par
\par\noindent Lemma~\ref{ib:socle-hulls}\quad Injectivity and the socles at the points\dotfill\pageref{ib:socle-hulls}\par
\par\noindent Proposition~\ref{ib:hom-bounds}\quad The interval needed to compute derived sheaf Hom\dotfill\pageref{ib:hom-bounds}\par
\par\noindent Proposition~\ref{ib:formal-swapped}\quad The inverse limit and the two arguments of Ext\dotfill\pageref{ib:formal-swapped}\par
\par\noindent Proposition~\ref{ib:bichar-formula}\quad Bicharacters of two additive groups\dotfill\pageref{ib:bichar-formula}\par
\par\noindent Proposition~\ref{ib:finite-coefficients}\quad Approximation over a field or a Dedekind domain\dotfill\pageref{ib:finite-coefficients}\par
\par\noindent Proposition~\ref{ib:finite-diagrams}\quad Reconstruction by finite diagrams\dotfill\pageref{ib:finite-diagrams}\par
\par\noindent Theorem~\ref{ib:escaping-coefficients}\quad An affine group with no presentation by groups of finite type\dotfill\pageref{ib:escaping-coefficients}\par
\par\noindent Proposition~\ref{ib:open-dual}\quad Open ideals and Cartier duality\dotfill\pageref{ib:open-dual}\par
\par\noindent Proposition~\ref{ib:dual-nonflat}\quad Characters with no flat covering family\dotfill\pageref{ib:dual-nonflat}\par
\par\noindent Proposition~\ref{ib:affine-pro}\quad Affine schemes as limits\dotfill\pageref{ib:affine-pro}\par
\par\noindent Example~\ref{ib:three-pro-tests}\quad The base and the finiteness of the equations\dotfill\pageref{ib:three-pro-tests}\par
\par\noindent Proposition~\ref{ib:pro-groups}\quad Which group objects come from systems of groups?\dotfill\pageref{ib:pro-groups}\par
\par\noindent Proposition~\ref{ib:shift-character}\quad The shift on the dual of the additive group\dotfill\pageref{ib:shift-character}\par
\par\noindent Theorem~\ref{ib:four-finite}\quad Four factors of a finite commutative group\dotfill\pageref{ib:four-finite}\par
\par\noindent Proposition~\ref{ib:finite-type-operators}\quad Operator tests for affine algebraic groups\dotfill\pageref{ib:finite-type-operators}\par
\par\noindent Example~\ref{ib:limit-operators}\quad Opposite limits\dotfill\pageref{ib:limit-operators}\par
\par\noindent Example~\ref{ib:reduction-pair}\quad Reduction over an imperfect field\dotfill\pageref{ib:reduction-pair}\par
\par\noindent Proposition~\ref{ib:galois-components}\quad Geometric points of the finite unipotent quotient\dotfill\pageref{ib:galois-components}\par
\par\noindent Theorem~\ref{ib:length-ind}\quad Reconstruction from a length category\dotfill\pageref{ib:length-ind}\par
\par\noindent Proposition~\ref{ib:finite-socles}\quad Socle stages and localization\dotfill\pageref{ib:finite-socles}\par
\par\noindent Example~\ref{ib:loewy-two}\quad Finite socle depth and infinite length\dotfill\pageref{ib:loewy-two}\par
\par\noindent Example~\ref{ib:loewy-limit}\quad A simple quotient after all finite stages\dotfill\pageref{ib:loewy-limit}\par
\par\noindent Proposition~\ref{ib:pair-cokernel}\quad Failure of a cokernel in the gluing square\dotfill\pageref{ib:pair-cokernel}\par
\par\noindent Proposition~\ref{ib:dense-integer}\quad The integers in a limit of finite groups\dotfill\pageref{ib:dense-integer}\par
\par\noindent Example~\ref{ib:dense-completion}\quad The formal completion in the additive group\dotfill\pageref{ib:dense-completion}\par
\par\noindent Proposition~\ref{ib:extensions-dense}\quad The obstruction under successive extensions\dotfill\pageref{ib:extensions-dense}\par
\Needspace{4\baselineskip}
\section*{Chapter 9}
\par\noindent Proposition~\ref{ib:curve-units}\quad Gluing along the conductor\dotfill\pageref{ib:curve-units}\par
\par\noindent Lemma~\ref{ib:curve-principal}\quad Principal units at a singularity\dotfill\pageref{ib:curve-principal}\par
\par\noindent Theorem~\ref{ib:curve-jacobian}\quad The affine part of the Jacobian\dotfill\pageref{ib:curve-jacobian}\par
\par\noindent Example~\ref{ib:curve-witt}\quad Principal units of higher exponent\dotfill\pageref{ib:curve-witt}\par
\par\noindent Example~\ref{ib:curve-elliptic}\quad A gluing torsor on an elliptic curve\dotfill\pageref{ib:curve-elliptic}\par
\par\noindent Corollary~\ref{ib:curve-tree}\quad Multicross singularities and trees\dotfill\pageref{ib:curve-tree}\par
\par\noindent Example~\ref{ib:curve-lines}\quad Three lines\dotfill\pageref{ib:curve-lines}\par
\par\noindent Proposition~\ref{ib:curve-pi}\quad Covers of the branch graph\dotfill\pageref{ib:curve-pi}\par
\par\noindent Corollary~\ref{ib:curve-l}\quad Torsion and seminormality\dotfill\pageref{ib:curve-l}\par
\par\noindent Proposition~\ref{ib:curve-moduli}\quad The dimension at fixed nodes\dotfill\pageref{ib:curve-moduli}\par
\par\noindent Proposition~\ref{ib:pinch-quotient}\quad The involution on two punctured planes\dotfill\pageref{ib:pinch-quotient}\par
\par\noindent Proposition~\ref{ib:pinch-polarization}\quad Gluing projective spaces\dotfill\pageref{ib:pinch-polarization}\par
\par\noindent Proposition~\ref{ib:pinch-finite}\quad Conductors finite over the base\dotfill\pageref{ib:pinch-finite}\par
\par\noindent Example~\ref{ib:pinch-iterate}\quad Unbounded iterated pullback\dotfill\pageref{ib:pinch-iterate}\par
\par\noindent Proposition~\ref{ib:pinch-action}\quad A bounded system for a linearized action\dotfill\pageref{ib:pinch-action}\par
\par\noindent Proposition~\ref{ib:marked-scheme}\quad The Picard scheme with a finite étale marking\dotfill\pageref{ib:marked-scheme}\par
\par\noindent Theorem~\ref{ib:marked-sign}\quad The compact-support transgression\dotfill\pageref{ib:marked-sign}\par
\par\noindent Example~\ref{ib:marked-test}\quad Two disjoint sections of a ruled surface\dotfill\pageref{ib:marked-test}\par
\par\noindent Example~\ref{ib:marked-empty}\quad Vanishing without a section\dotfill\pageref{ib:marked-empty}\par
\par\noindent Proposition~\ref{ib:marked-survivor}\quad The third differential from a marking\dotfill\pageref{ib:marked-survivor}\par
\par\noindent Example~\ref{ib:real-mark}\quad The real conic and the two differentials\dotfill\pageref{ib:real-mark}\par
\par\noindent Example~\ref{ib:marked-357}\quad A degree-one line without a local point\dotfill\pageref{ib:marked-357}\par
\par\noindent Theorem~\ref{ib:all-markings}\quad Prescribing the orders at all levels\dotfill\pageref{ib:all-markings}\par
\par\noindent Lemma~\ref{ib:finite-image}\quad Finite image on a fibre\dotfill\pageref{ib:finite-image}\par
\par\noindent Proposition~\ref{ib:two-maps}\quad The order of the two factors\dotfill\pageref{ib:two-maps}\par
\par\noindent Lemma~\ref{ib:pic-tower}\quad The Picard sequence of a tower\dotfill\pageref{ib:pic-tower}\par
\par\noindent Lemma~\ref{ib:corr-functions}\quad The condition on functions\dotfill\pageref{ib:corr-functions}\par
\par\noindent Theorem~\ref{ib:corr-sep}\quad Separatedness of correspondences\dotfill\pageref{ib:corr-sep}\par
\par\noindent Theorem~\ref{ib:corr-product}\quad The product sequence\dotfill\pageref{ib:corr-product}\par
\par\noindent Corollary~\ref{ib:corr-integer}\quad The integer multiplication formula\dotfill\pageref{ib:corr-integer}\par
\par\noindent Proposition~\ref{ib:alb-pair}\quad An abelian scheme mapping to the Picard functor\dotfill\pageref{ib:alb-pair}\par
\par\noindent Theorem~\ref{ib:det-section}\quad Descent of the determinant section\dotfill\pageref{ib:det-section}\par
\par\noindent Lemma~\ref{ib:det-diagonal}\quad Pullback of the determinant along the Abel map\dotfill\pageref{ib:det-diagonal}\par
\par\noindent Corollary~\ref{ib:det-abel}\quad The evaluation map and the principal polarization\dotfill\pageref{ib:det-abel}\par
\par\noindent Theorem~\ref{ib:det-omega}\quad The canonical class from the determinant in every degree\dotfill\pageref{ib:det-omega}\par
\par\noindent Proposition~\ref{ib:det-k}\quad Additivity of the determinant in a relatively perfect coefficient\dotfill\pageref{ib:det-k}\par
\par\noindent Theorem~\ref{ib:det-rank}\quad Recovering the determinant of the coefficient on a curve\dotfill\pageref{ib:det-rank}\par
\par\noindent Lemma~\ref{ib:theta-one}\quad Ampleness and the line of sections\dotfill\pageref{ib:theta-one}\par
\par\noindent Theorem~\ref{ib:theta-descent}\quad The principal pair\dotfill\pageref{ib:theta-descent}\par
\par\noindent Proposition~\ref{ib:theta-double}\quad The doubled class\dotfill\pageref{ib:theta-double}\par
\par\noindent Proposition~\ref{ib:theta-image}\quad The relative divisor of effective lines\dotfill\pageref{ib:theta-image}\par
\par\noindent Theorem~\ref{ib:theta-curve}\quad Symmetry on the Jacobian torsor\dotfill\pageref{ib:theta-curve}\par
\par\noindent Lemma~\ref{ib:quadratic-torsor}\quad Symmetric lines and quadratic refinements\dotfill\pageref{ib:quadratic-torsor}\par
\par\noindent Theorem~\ref{ib:polar-parity}\quad Existence of a universal class of a given polarization type\dotfill\pageref{ib:polar-parity}\par
\par\noindent Lemma~\ref{ib:polar-vanishing}\quad Comparison of natural choices on the full degree locus\dotfill\pageref{ib:polar-vanishing}\par
\par\noindent Proposition~\ref{ib:adj-signed}\quad The two compositions with the dual homomorphism\dotfill\pageref{ib:adj-signed}\par
\par\noindent Corollary~\ref{ib:adj-iteration}\quad Iteration of the two determinants\dotfill\pageref{ib:adj-iteration}\par
\par\noindent Theorem~\ref{ib:adj-gen}\quad Universal N\'eron--Severi classes on the dual\dotfill\pageref{ib:adj-gen}\par
\par\noindent Proposition~\ref{ib:adj-square}\quad Symmetric classes after changing the acting group\dotfill\pageref{ib:adj-square}\par
\par\noindent Lemma~\ref{ib:adj-minus}\quad The canonical square under inversion\dotfill\pageref{ib:adj-minus}\par
\par\noindent Theorem~\ref{ib:adj-even}\quad The even Euler characteristic construction\dotfill\pageref{ib:adj-even}\par
\par\noindent Proposition~\ref{ib:adj-norm}\quad Identification with the norm and with a quadratic refinement\dotfill\pageref{ib:adj-norm}\par
\par\noindent Corollary~\ref{ib:adj-rm}\quad Real multiplication and a degree-one class\dotfill\pageref{ib:adj-rm}\par
\par\noindent Theorem~\ref{ib:franchetta-site}\quad Sections of the universal Picard sheaf of curves\dotfill\pageref{ib:franchetta-site}\par
\par\noindent Lemma~\ref{ib:franchetta-sat}\quad Saturation by specialization to an integral nodal curve\dotfill\pageref{ib:franchetta-sat}\par
\par\noindent Lemma~\ref{ib:franchetta-tor}\quad Torsion and specialization to a curve of compact type\dotfill\pageref{ib:franchetta-tor}\par
\par\noindent Example~\ref{ib:chow-point}\quad An elliptic point and its two classes\dotfill\pageref{ib:chow-point}\par
\par\noindent Proposition~\ref{ib:chow-products}\quad Inversion and the two products\dotfill\pageref{ib:chow-products}\par
\par\noindent Proposition~\ref{ib:chow-weight}\quad The second grading on rational cycles\dotfill\pageref{ib:chow-weight}\par
\par\noindent Proposition~\ref{ib:chow-det}\quad The two terms in the determinant\dotfill\pageref{ib:chow-det}\par
\par\noindent Example~\ref{ib:chow-three}\quad The convolution square in dimension three\dotfill\pageref{ib:chow-three}\par
\Needspace{4\baselineskip}
\section*{Chapter 10}
\par\noindent Example~\ref{ib:two-sections}\quad Two surface sections\dotfill\pageref{ib:two-sections}\par
\par\noindent Theorem~\ref{ib:finite}\quad The obstruction on a finite thickening\dotfill\pageref{ib:finite}\par
\par\noindent Corollary~\ref{ib:exponent}\quad A power of the characteristic\dotfill\pageref{ib:exponent}\par
\par\noindent Corollary~\ref{ib:vanish}\quad Vanishing on the section\dotfill\pageref{ib:vanish}\par
\par\noindent Proposition~\ref{ib:split-section}\quad Quasi-\(F\)-split sections\dotfill\pageref{ib:split-section}\par
\par\noindent Proposition~\ref{ib:fourfold}\quad Reduction to dimension four\dotfill\pageref{ib:fourfold}\par
\par\noindent Question~\ref{ib:integral}\quad The integral question in dimension four\dotfill\pageref{ib:integral}\par
\par\noindent Proposition~\ref{ib:oort}\quad Oort's argument for a divisor\dotfill\pageref{ib:oort}\par
\par\noindent Lemma~\ref{ib:kummer-thick}\quad The flat Kummer class on a thickening\dotfill\pageref{ib:kummer-thick}\par
\par\noindent Corollary~\ref{ib:kummer-tests}\quad Kummer tests on an ample section\dotfill\pageref{ib:kummer-tests}\par
\par\noindent Proposition~\ref{ib:tangent}\quad Restriction on tangent spaces\dotfill\pageref{ib:tangent}\par
\par\noindent Lemma~\ref{ib:open}\quad Open immersion for large thickenings\dotfill\pageref{ib:open}\par
\par\noindent Theorem~\ref{ib:thick-scheme}\quad Picard schemes of thick sections\dotfill\pageref{ib:thick-scheme}\par
\par\noindent Theorem~\ref{ib:kweon}\quad The kernel on torsion components\dotfill\pageref{ib:kweon}\par
\par\noindent Corollary~\ref{ib:immersion-test}\quad When restriction is a closed immersion\dotfill\pageref{ib:immersion-test}\par
\par\noindent Proposition~\ref{ib:section-kernel}\quad A test on the divisor for the scheme kernel\dotfill\pageref{ib:section-kernel}\par
\par\noindent Proposition~\ref{ib:abelian-embedding}\quad A closed immersion into a Jacobian\dotfill\pageref{ib:abelian-embedding}\par
\par\noindent Proposition~\ref{ib:ns}\quad Restriction on N\'eron--Severi groups\dotfill\pageref{ib:ns}\par
\par\noindent Corollary~\ref{ib:numerical-cut}\quad Numerical divisors on the section\dotfill\pageref{ib:numerical-cut}\par
\par\noindent Lemma~\ref{ib:incidence}\quad The incidence argument\dotfill\pageref{ib:incidence}\par
\par\noindent Proposition~\ref{ib:ground}\quad Classes over the ground field\dotfill\pageref{ib:ground}\par
\par\noindent Example~\ref{ib:sl2}\quad The oriented frame torsor on the plane\dotfill\pageref{ib:sl2}\par
\par\noindent Theorem~\ref{ib:generic}\quad The geometric generic kernel\dotfill\pageref{ib:generic}\par
\par\noindent Lemma~\ref{ib:depth-square}\quad Descent across an open subset\dotfill\pageref{ib:depth-square}\par
\par\noindent Proposition~\ref{ib:laurent}\quad Laurent invariance\dotfill\pageref{ib:laurent}\par
\par\noindent Corollary~\ref{ib:proper-pic}\quad Properness of the identity component\dotfill\pageref{ib:proper-pic}\par
\par\noindent Proposition~\ref{ib:curves}\quad A finite collection of curves\dotfill\pageref{ib:curves}\par
\par\noindent Lemma~\ref{ib:uniform-cut}\quad One cut for all modifications\dotfill\pageref{ib:uniform-cut}\par
\par\noindent Proposition~\ref{ib:all-h1}\quad Restriction of first cohomology\dotfill\pageref{ib:all-h1}\par
\par\noindent Corollary~\ref{ib:all-bound}\quad A bound in terms of the function field\dotfill\pageref{ib:all-bound}\par
\par\noindent Theorem~\ref{ib:common-jacobian}\quad A common Jacobian\dotfill\pageref{ib:common-jacobian}\par
\par\noindent Proposition~\ref{ib:alpha}\quad An infinitesimal subgroup in the kernel\dotfill\pageref{ib:alpha}\par
\par\noindent Proposition~\ref{ib:nil-bound}\quad A bound on the nilpotent part of Frobenius\dotfill\pageref{ib:nil-bound}\par
\par\noindent Proposition~\ref{ib:general-type}\quad Restrictions on the minimal model\dotfill\pageref{ib:general-type}\par
\par\noindent Proposition~\ref{ib:target-loss}\quad A lower bound for the kernel of Frobenius\dotfill\pageref{ib:target-loss}\par
\par\noindent Example~\ref{ib:fixed-cubic}\quad A degree drop with trivial restriction kernel\dotfill\pageref{ib:fixed-cubic}\par
\par\noindent Theorem~\ref{ib:roots-basis}\quad Independent roots of a basis\dotfill\pageref{ib:roots-basis}\par
\par\noindent Corollary~\ref{ib:roots-numbers}\quad Cohomology on the finite cover\dotfill\pageref{ib:roots-numbers}\par
\par\noindent Lemma~\ref{ib:ruled-embedding}\quad Embedding a ruled surface\dotfill\pageref{ib:ruled-embedding}\par
\par\noindent Lemma~\ref{ib:finite-embedding}\quad Embedding a finite cover\dotfill\pageref{ib:finite-embedding}\par
\par\noindent Lemma~\ref{ib:connection}\quad A bound from the Frobenius connection\dotfill\pageref{ib:connection}\par
\par\noindent Lemma~\ref{ib:eigen}\quad Eigensheaves along the ramification section\dotfill\pageref{ib:eigen}\par
\par\noindent Proposition~\ref{ib:exact-range}\quad The exact range of nonvanishing\dotfill\pageref{ib:exact-range}\par
\par\noindent Corollary~\ref{ib:no-embedding}\quad The cuspidal fibre excludes an embedding\dotfill\pageref{ib:no-embedding}\par
\par\noindent Example~\ref{ib:zheng-boundary}\quad The boundary in characteristic three\dotfill\pageref{ib:zheng-boundary}\par
\par\noindent Proposition~\ref{ib:generated}\quad A generated polarization\dotfill\pageref{ib:generated}\par
\par\noindent Theorem~\ref{ib:raynaud-all}\quad An infinitesimal kernel in every characteristic\dotfill\pageref{ib:raynaud-all}\par
\par\noindent Lemma~\ref{ib:branch-hom}\quad Restriction to the inseparable branch\dotfill\pageref{ib:branch-hom}\par
\par\noindent Proposition~\ref{ib:cubic-invariants}\quad The cubic cover and its ninth roots\dotfill\pageref{ib:cubic-invariants}\par
\par\noindent Example~\ref{ib:symmetric-dual}\quad Two duals in characteristic two\dotfill\pageref{ib:symmetric-dual}\par
\par\noindent Proposition~\ref{ib:least-exponent}\quad The least exponent and the integral cover\dotfill\pageref{ib:least-exponent}\par
\par\noindent Example~\ref{ib:five}\quad An ample divisor in characteristic five\dotfill\pageref{ib:five}\par
\par\noindent Theorem~\ref{ib:zhang-power}\quad Nonvanishing at prescribed powers\dotfill\pageref{ib:zhang-power}\par
\par\noindent Lemma~\ref{ib:asymptotic}\quad Vanishing for high powers of a nef and big bundle\dotfill\pageref{ib:asymptotic}\par
\par\noindent Proposition~\ref{ib:blowup}\quad Negative first cohomology under blow-up\dotfill\pageref{ib:blowup}\par
\par\noindent Lemma~\ref{ib:first-comparison}\quad The first cohomology comparison\dotfill\pageref{ib:first-comparison}\par
\par\noindent Proposition~\ref{ib:lef-depth}\quad Depth away from the closed subset\dotfill\pageref{ib:lef-depth}\par
\par\noindent Lemma~\ref{ib:test-family}\quad Testing on a family\dotfill\pageref{ib:test-family}\par
\par\noindent Proposition~\ref{ib:weak-near}\quad Weak comparison and shrinking\dotfill\pageref{ib:weak-near}\par
\par\noindent Proposition~\ref{ib:next-degree}\quad The next degree\dotfill\pageref{ib:next-degree}\par
\par\noindent Proposition~\ref{ib:formal-etale}\quad Components and fundamental groups\dotfill\pageref{ib:formal-etale}\par
\par\noindent Proposition~\ref{ib:formal-pic}\quad Restriction in two stages\dotfill\pageref{ib:formal-pic}\par
\par\noindent Example~\ref{ib:formal-maps}\quad Isomorphisms and arbitrary homomorphisms\dotfill\pageref{ib:formal-maps}\par
\par\noindent Theorem~\ref{ib:relative-range}\quad Cohomology in a flat family\dotfill\pageref{ib:relative-range}\par
\par\noindent Corollary~\ref{ib:relative-Hom}\quad Maps into a flat sheaf\dotfill\pageref{ib:relative-Hom}\par
\par\noindent Theorem~\ref{ib:relative-existence}\quad Existence with proper support\dotfill\pageref{ib:relative-existence}\par
\par\noindent Corollary~\ref{ib:relative-permanence}\quad Permanence under flat projective morphisms\dotfill\pageref{ib:relative-permanence}\par
\par\noindent Example~\ref{ib:projection}\quad Projection away from a point\dotfill\pageref{ib:projection}\par
\par\noindent Proposition~\ref{ib:formal-graph}\quad Formal graphs and shrinking\dotfill\pageref{ib:formal-graph}\par
\par\noindent Example~\ref{ib:flat-needed}\quad A sheaf away from the hyperplane\dotfill\pageref{ib:flat-needed}\par
\par\noindent Example~\ref{ib:nonproper-graph}\quad A graph with nonproper support\dotfill\pageref{ib:nonproper-graph}\par
\par\noindent Theorem~\ref{ib:local-Hom}\quad Comparison of maps on a punctured spectrum\dotfill\pageref{ib:local-Hom}\par
\par\noindent Lemma~\ref{ib:punct-bad}\quad Modification at finitely many closed points\dotfill\pageref{ib:punct-bad}\par
\par\noindent Example~\ref{ib:pole-series}\quad A formal endomorphism with unbounded pole growth\dotfill\pageref{ib:pole-series}\par
\par\noindent Theorem~\ref{ib:local-equivalence}\quad The quotient category and the formal image\dotfill\pageref{ib:local-equivalence}\par
\par\noindent Proposition~\ref{ib:projective-depth}\quad Stabilization at each finite level\dotfill\pageref{ib:projective-depth}\par
\par\noindent Theorem~\ref{ib:lift-generators}\quad Generation on the completion\dotfill\pageref{ib:lift-generators}\par
\par\noindent Corollary~\ref{ib:effective-projective}\quad Effective Lefschetz for an ample divisor\dotfill\pageref{ib:effective-projective}\par
\par\noindent Example~\ref{ib:one-base-point}\quad A single base point\dotfill\pageref{ib:one-base-point}\par
\par\noindent Example~\ref{ib:no-twist}\quad No sections after any twist\dotfill\pageref{ib:no-twist}\par
\par\noindent Lemma~\ref{ib:dual-arrows}\quad The two dual arrows\dotfill\pageref{ib:dual-arrows}\par
\par\noindent Proposition~\ref{ib:one-degree}\quad One cohomological degree\dotfill\pageref{ib:one-degree}\par
\par\noindent Corollary~\ref{ib:two-regions}\quad Depth in the two regions\dotfill\pageref{ib:two-regions}\par
\par\noindent Proposition~\ref{ib:omitted-points}\quad The conditions on the omitted points\dotfill\pageref{ib:omitted-points}\par
\par\noindent Theorem~\ref{ib:two-complements}\quad A test using both complements\dotfill\pageref{ib:two-complements}\par
\par\noindent Example~\ref{ib:one-twist}\quad One twist and all twists\dotfill\pageref{ib:one-twist}\par
\par\noindent Example~\ref{ib:sum-product}\quad First-order line bundles on the punctured plane\dotfill\pageref{ib:sum-product}\par
\par\noindent Proposition~\ref{ib:projective-cone}\quad The projective cone\dotfill\pageref{ib:projective-cone}\par
\par\noindent Lemma~\ref{ib:polynomial-line}\quad Polynomial invariance\dotfill\pageref{ib:polynomial-line}\par
\par\noindent Proposition~\ref{ib:cone-sem}\quad Seminormality of the affine cone\dotfill\pageref{ib:cone-sem}\par
\par\noindent Example~\ref{ib:cone-cusp}\quad A cuspidal cubic and its cone\dotfill\pageref{ib:cone-cusp}\par
\par\noindent Example~\ref{ib:cone-quartic}\quad A missing section of a rational quartic\dotfill\pageref{ib:cone-quartic}\par
\par\noindent Example~\ref{ib:affine-cusp}\quad A class which survives fppf localization\dotfill\pageref{ib:affine-cusp}\par
\par\noindent Theorem~\ref{ib:affine-fpqc}\quad Faithfully flat polynomial trivialization\dotfill\pageref{ib:affine-fpqc}\par
\par\noindent Corollary~\ref{ib:affine-sheaf}\quad The relative Picard sheaf of the affine line\dotfill\pageref{ib:affine-sheaf}\par
\par\noindent Lemma~\ref{ib:cone-proper}\quad A divisor finite over the base\dotfill\pageref{ib:cone-proper}\par
\par\noindent Proposition~\ref{ib:ordinary-vertex}\quad The ordinary local comparison\dotfill\pageref{ib:ordinary-vertex}\par
\par\noindent Proposition~\ref{ib:base-vertex}\quad The relative cone\dotfill\pageref{ib:base-vertex}\par
\par\noindent Example~\ref{ib:cone-rulings}\quad A degenerating quadric surface\dotfill\pageref{ib:cone-rulings}\par
\par\noindent Proposition~\ref{ib:vertex-system}\quad The exceptional divisor and its neighbourhoods\dotfill\pageref{ib:vertex-system}\par
\par\noindent Theorem~\ref{ib:vertex-classes}\quad The correction on completion\dotfill\pageref{ib:vertex-classes}\par
\par\noindent Corollary~\ref{ib:plane-degree}\quad Cones over curves\dotfill\pageref{ib:plane-degree}\par
\par\noindent Theorem~\ref{ib:elkik-open}\quad Henselization and the puncture\dotfill\pageref{ib:elkik-open}\par
\par\noindent Example~\ref{ib:node-hensel}\quad A new divisor class after henselization\dotfill\pageref{ib:node-hensel}\par
\par\noindent Proposition~\ref{ib:parameter-completion}\quad Completion in families\dotfill\pageref{ib:parameter-completion}\par
\par\noindent Proposition~\ref{ib:tangent-cone}\quad The two tangent spaces\dotfill\pageref{ib:tangent-cone}\par
\par\noindent Proposition~\ref{ib:ordinary-cone-family}\quad Ordinary families on a cone\dotfill\pageref{ib:ordinary-cone-family}\par
\par\noindent Example~\ref{ib:product-vertex}\quad The first positive degree\dotfill\pageref{ib:product-vertex}\par
\par\noindent Lemma~\ref{ib:effective-pic}\quad The effective part of the scheme of identifications\dotfill\pageref{ib:effective-pic}\par
\par\noindent Lemma~\ref{ib:equalizer-chain}\quad Finite factorization\dotfill\pageref{ib:equalizer-chain}\par
\par\noindent Lemma~\ref{ib:union-affine}\quad Two closed pieces\dotfill\pageref{ib:union-affine}\par
\par\noindent Lemma~\ref{ib:nil-affine}\quad The contribution of the units\dotfill\pageref{ib:nil-affine}\par
\par\noindent Lemma~\ref{ib:bound-qc}\quad Bounds and quasi-compactness\dotfill\pageref{ib:bound-qc}\par
\par\noindent Proposition~\ref{ib:bound-fixed}\quad A finite set of Hilbert polynomials\dotfill\pageref{ib:bound-fixed}\par
\par\noindent Theorem~\ref{ib:raynaud-pullback}\quad Generic representability and pullback\dotfill\pageref{ib:raynaud-pullback}\par
\par\noindent Corollary~\ref{ib:proper-bound}\quad Detection of bounds\dotfill\pageref{ib:proper-bound}\par
\par\noindent Theorem~\ref{ib:bound-power}\quad The nonzero powers\dotfill\pageref{ib:bound-power}\par
\par\noindent Corollary~\ref{ib:bound-tau}\quad Bounded torsion components\dotfill\pageref{ib:bound-tau}\par
\par\noindent Theorem~\ref{ib:affine-curve}\quad Affine pullback over an open of a curve\dotfill\pageref{ib:affine-curve}\par
\par\noindent Proposition~\ref{ib:matsusaka-surface}\quad A single Hilbert scheme on the surface\dotfill\pageref{ib:matsusaka-surface}\par
\par\noindent Theorem~\ref{ib:two-coefficients}\quad Two coefficients and ample restriction\dotfill\pageref{ib:two-coefficients}\par
\par\noindent Example~\ref{ib:direction}\quad The direction of the inequality\dotfill\pageref{ib:direction}\par
\par\noindent Lemma~\ref{ib:normal-any}\quad A normal component and any ample divisor\dotfill\pageref{ib:normal-any}\par
\par\noindent Theorem~\ref{ib:ample-maps}\quad The two maps on scan 72\dotfill\pageref{ib:ample-maps}\par
\par\noindent Example~\ref{ib:degrees-missing}\quad A monomorphism on discrete fibres\dotfill\pageref{ib:degrees-missing}\par
\par\noindent Lemma~\ref{ib:red-descent}\quad Descent of the reduced neutral group\dotfill\pageref{ib:red-descent}\par
\par\noindent Lemma~\ref{ib:proper-section}\quad A proper component through a section\dotfill\pageref{ib:proper-section}\par
\par\noindent Proposition~\ref{ib:normal-neutral}\quad Normal fibres and the neutral locus\dotfill\pageref{ib:normal-neutral}\par
\par\noindent Theorem~\ref{ib:proper-pieces}\quad Proper closed parts\dotfill\pageref{ib:proper-pieces}\par
\par\noindent Corollary~\ref{ib:projective-pieces}\quad Projective pieces\dotfill\pageref{ib:projective-pieces}\par
\Needspace{4\baselineskip}
\section*{Chapter 11}
\par\noindent Theorem~\ref{ib:good-semi}\quad Good reduction of a semiabelian variety\dotfill\pageref{ib:good-semi}\par
\par\noindent Lemma~\ref{ib:trait-closure}\quad Flat quotients and schematic closure\dotfill\pageref{ib:trait-closure}\par
\par\noindent Example~\ref{ib:zm-kernel}\quad A special kernel with a finite summand\dotfill\pageref{ib:zm-kernel}\par
\par\noindent Example~\ref{ib:torus-points}\quad Two tori with the same geometric torsion points\dotfill\pageref{ib:torus-points}\par
\par\noindent Lemma~\ref{ib:neron-level}\quad Extension from the connected part\dotfill\pageref{ib:neron-level}\par
\par\noindent Proposition~\ref{ib:neron-ss}\quad Raynaud's extension theorem in the semistable case\dotfill\pageref{ib:neron-ss}\par
\par\noindent Corollary~\ref{ib:good-abelian}\quad Good reduction of an abelian variety\dotfill\pageref{ib:good-abelian}\par
\par\noindent Theorem~\ref{ib:neron-general}\quad Maps to an arbitrary N\'eron model\dotfill\pageref{ib:neron-general}\par
\par\noindent Theorem~\ref{ib:ks}\quad Good reduction of quotients and subvarieties\dotfill\pageref{ib:ks}\par
\par\noindent Proposition~\ref{ib:ks-cycle}\quad The multiplicity of the special image\dotfill\pageref{ib:ks-cycle}\par
\par\noindent Example~\ref{ib:ks-pair}\quad The diagonal of Koizumi and Shimura\dotfill\pageref{ib:ks-pair}\par
\par\noindent Proposition~\ref{ib:subgroup-hilb}\quad Closed conditions on a Hilbert family\dotfill\pageref{ib:subgroup-hilb}\par
\par\noindent Proposition~\ref{ib:subgroup-tangent}\quad Tangent space at a smooth subgroup\dotfill\pageref{ib:subgroup-tangent}\par
\par\noindent Example~\ref{ib:subgroup-moves}\quad An infinitesimal family of finite \'etale subgroups\dotfill\pageref{ib:subgroup-moves}\par
\par\noindent Lemma~\ref{ib:branch-section}\quad Rational sections over a geometrically unibranch base\dotfill\pageref{ib:branch-section}\par
\par\noindent Theorem~\ref{ib:subgroup-extension}\quad Extension of subgroups in characteristic zero\dotfill\pageref{ib:subgroup-extension}\par
\par\noindent Example~\ref{ib:two-branches}\quad Two obstructions to extension\dotfill\pageref{ib:two-branches}\par
\par\noindent Corollary~\ref{ib:hom-extends}\quad Extension of homomorphisms in arbitrary characteristic\dotfill\pageref{ib:hom-extends}\par
\par\noindent Lemma~\ref{ib:trait-cut}\quad A smooth curve avoiding the indeterminacy locus\dotfill\pageref{ib:trait-cut}\par
\par\noindent Proposition~\ref{ib:generating-map}\quad Good reduction from a generating rational map\dotfill\pageref{ib:generating-map}\par
\par\noindent Theorem~\ref{ib:alb-good}\quad Good reduction of the Albanese and its dual\dotfill\pageref{ib:alb-good}\par
\par\noindent Example~\ref{ib:prime-pic}\quad The prime on the Picard group\dotfill\pageref{ib:prime-pic}\par
\par\noindent Example~\ref{ib:constant-generator}\quad Flatness and generation by differences\dotfill\pageref{ib:constant-generator}\par
\par\noindent Theorem~\ref{ib:parameter-pic}\quad A parameter scheme for the Picard variety\dotfill\pageref{ib:parameter-pic}\par
\par\noindent Theorem~\ref{ib:trait-map}\quad Good reduction and the special isogeny\dotfill\pageref{ib:trait-map}\par
\par\noindent Proposition~\ref{ib:kernel-add}\quad Additive homomorphisms and flatness of a kernel\dotfill\pageref{ib:kernel-add}\par
\par\noindent Example~\ref{ib:moving-component}\quad A moving component over the dual numbers\dotfill\pageref{ib:moving-component}\par
\par\noindent Example~\ref{ib:two-strata}\quad Two field points without a section over the trait\dotfill\pageref{ib:two-strata}\par
\par\noindent Proposition~\ref{ib:image-thick}\quad Schematic images over all thickenings\dotfill\pageref{ib:image-thick}\par
\par\noindent Proposition~\ref{ib:translation-projective}\quad A relatively ample line bundle on the torsor\dotfill\pageref{ib:translation-projective}\par
\par\noindent Corollary~\ref{ib:local-trivial}\quad Local triviality by finite \'etale covers\dotfill\pageref{ib:local-trivial}\par
\par\noindent Example~\ref{ib:graph-torsor}\quad A torsor split by Frobenius\dotfill\pageref{ib:graph-torsor}\par
\par\noindent Theorem~\ref{ib:fixed-purity}\quad Extension under a fixed abelian scheme\dotfill\pageref{ib:fixed-purity}\par
\par\noindent Proposition~\ref{ib:completed-classes}\quad Passage to the completed quotient\dotfill\pageref{ib:completed-classes}\par
\par\noindent Lemma~\ref{ib:bad-inclusion}\quad Extension of a quotient by a finite subgroup\dotfill\pageref{ib:bad-inclusion}\par
\par\noindent Example~\ref{ib:punctured-pencil}\quad An abelian surface over a punctured regular surface\dotfill\pageref{ib:punctured-pencil}\par
\Needspace{4\baselineskip}
\section*{Chapter 12}
\par\noindent Proposition~\ref{ib:root-defect}\quad The ambiguity of a root class\dotfill\pageref{ib:root-defect}\par
\par\noindent Example~\ref{ib:root-unit}\quad A unit whose boundary generates a lattice\dotfill\pageref{ib:root-unit}\par
\par\noindent Lemma~\ref{ib:root-pair}\quad Lifting a specified root\dotfill\pageref{ib:root-pair}\par
\par\noindent Corollary~\ref{ib:root-insep}\quad Purely inseparable extension\dotfill\pageref{ib:root-insep}\par
\par\noindent Corollary~\ref{ib:root-model}\quad Restriction to a reduced special fibre\dotfill\pageref{ib:root-model}\par
\par\noindent Theorem~\ref{ib:etale-power}\quad Grothendieck's power map\dotfill\pageref{ib:etale-power}\par
\par\noindent Example~\ref{ib:power-vertical}\quad A vertical component\dotfill\pageref{ib:power-vertical}\par
\par\noindent Example~\ref{ib:power-cusp}\quad The power divisible by the characteristic\dotfill\pageref{ib:power-cusp}\par
\par\noindent Proposition~\ref{ib:component-order}\quad Orders of components\dotfill\pageref{ib:component-order}\par
\par\noindent Corollary~\ref{ib:primary-inside}\quad The primary locus inside the group\dotfill\pageref{ib:primary-inside}\par
\par\noindent Example~\ref{ib:three-jumps}\quad Three changes of components\dotfill\pageref{ib:three-jumps}\par
\par\noindent Lemma~\ref{ib:torsion-dense}\quad Density in a component\dotfill\pageref{ib:torsion-dense}\par
\par\noindent Theorem~\ref{ib:open-powers}\quad Openness from power maps\dotfill\pageref{ib:open-powers}\par
\par\noindent Corollary~\ref{ib:pic-sigma}\quad Picard components\dotfill\pageref{ib:pic-sigma}\par
\par\noindent Proposition~\ref{ib:dimension-test}\quad The dimension test of Bertin\dotfill\pageref{ib:dimension-test}\par
\par\noindent Proposition~\ref{ib:sigma-restriction}\quad Restriction of the projection\dotfill\pageref{ib:sigma-restriction}\par
\par\noindent Proposition~\ref{ib:smooth-translate}\quad Translation and division\dotfill\pageref{ib:smooth-translate}\par
\par\noindent Proposition~\ref{ib:smooth-reduced}\quad The reduced-base criterion\dotfill\pageref{ib:smooth-reduced}\par
\par\noindent Theorem~\ref{ib:relative-smooth}\quad Vanishing of the relative obstruction\dotfill\pageref{ib:relative-smooth}\par
\par\noindent Corollary~\ref{ib:h1-smooth}\quad The fibre criterion\dotfill\pageref{ib:h1-smooth}\par
\par\noindent Lemma~\ref{ib:dense-flat}\quad Flatness detected on a reduced fibre\dotfill\pageref{ib:dense-flat}\par
\par\noindent Theorem~\ref{ib:smooth-density}\quad Torsion and smoothness\dotfill\pageref{ib:smooth-density}\par
\par\noindent Corollary~\ref{ib:smooth-thick}\quad Two consequences for the neutral group\dotfill\pageref{ib:smooth-thick}\par
\par\noindent Proposition~\ref{ib:lie-base}\quad Cohomology along the unit\dotfill\pageref{ib:lie-base}\par
\par\noindent Theorem~\ref{ib:ns-invertible}\quad Torsion of invertible order\dotfill\pageref{ib:ns-invertible}\par
\par\noindent Proposition~\ref{ib:split-conic}\quad The split conic\dotfill\pageref{ib:split-conic}\par
\par\noindent Proposition~\ref{ib:conic-closure}\quad The implications on scan 309\dotfill\pageref{ib:conic-closure}\par
\par\noindent Example~\ref{ib:conic-orbit}\quad An infinite orbit on a product of elliptic curves\dotfill\pageref{ib:conic-orbit}\par
\par\noindent Proposition~\ref{ib:num-quotient}\quad The quotient under flatness\dotfill\pageref{ib:num-quotient}\par
\par\noindent Example~\ref{ib:nonsplit-conic}\quad Mumford's conic and the quotient\dotfill\pageref{ib:nonsplit-conic}\par
\par\noindent Proposition~\ref{ib:ample-locus}\quad The ample locus\dotfill\pageref{ib:ample-locus}\par
\par\noindent Example~\ref{ib:real-degree}\quad Two obstructions in degree one\dotfill\pageref{ib:real-degree}\par
\par\noindent Proposition~\ref{ib:ample-rays}\quad Powers and positive rays\dotfill\pageref{ib:ample-rays}\par
\par\noindent Example~\ref{ib:ample-family}\quad No uniform very ample multiple\dotfill\pageref{ib:ample-family}\par
\par\noindent Example~\ref{ib:many-origins}\quad One extra origin at each of infinitely many points\dotfill\pageref{ib:many-origins}\par
\par\noindent Proposition~\ref{ib:num-criteria}\quad The tests for numerical equivalence\dotfill\pageref{ib:num-criteria}\par
\par\noindent Theorem~\ref{ib:ns-rank}\quad Uniform N\'eron--Severi bounds\dotfill\pageref{ib:ns-rank}\par
\par\noindent Corollary~\ref{ib:ns-tests}\quad Exactly as many curves as the rank\dotfill\pageref{ib:ns-tests}\par
\par\noindent Proposition~\ref{ib:igusa-betti}\quad Picard and Betti numbers\dotfill\pageref{ib:igusa-betti}\par
\par\noindent Example~\ref{ib:surface-count}\quad Two checks on the factor of two\dotfill\pageref{ib:surface-count}\par
\par\noindent Proposition~\ref{ib:ns-special}\quad Specialization of divisor classes\dotfill\pageref{ib:ns-special}\par
\par\noindent Example~\ref{ib:ns-branches}\quad The two branches give different maps\dotfill\pageref{ib:ns-branches}\par
\par\noindent Proposition~\ref{ib:ns-divisible}\quad Where a class is divisible\dotfill\pageref{ib:ns-divisible}\par
\par\noindent Lemma~\ref{ib:ns-criterion}\quad Division on the product\dotfill\pageref{ib:ns-criterion}\par
\par\noindent Example~\ref{ib:ns-wild}\quad The two elliptic quotients\dotfill\pageref{ib:ns-wild}\par
\par\noindent Proposition~\ref{ib:ns-modules}\quad The two modules on folio 290\dotfill\pageref{ib:ns-modules}\par
\par\noindent Corollary~\ref{ib:ns-factor}\quad Testing a direct factor\dotfill\pageref{ib:ns-factor}\par
\par\noindent Theorem~\ref{ib:missing-sign}\quad The missing sign character\dotfill\pageref{ib:missing-sign}\par
\par\noindent Lemma~\ref{ib:ci-trivial}\quad The numerical group of a complete intersection\dotfill\pageref{ib:ci-trivial}\par
\par\noindent Theorem~\ref{ib:vertical-two}\quad Raynaud's surface on arbitrary test schemes\dotfill\pageref{ib:vertical-two}\par
\par\noindent Lemma~\ref{ib:trivial-character}\quad Descent of the trivial line\dotfill\pageref{ib:trivial-character}\par
\par\noindent Corollary~\ref{ib:witt-neutral}\quad Flatness on the first Witt thickening\dotfill\pageref{ib:witt-neutral}\par
\par\noindent Proposition~\ref{ib:vertical-primary}\quad A vertical primary component\dotfill\pageref{ib:vertical-primary}\par
\par\noindent Proposition~\ref{ib:quot-whole}\quad The whole Picard sheaf of the quotient\dotfill\pageref{ib:quot-whole}\par
\par\noindent Theorem~\ref{ib:quot-tau}\quad Torsion components of the quotient\dotfill\pageref{ib:quot-tau}\par
\par\noindent Example~\ref{ib:quot-igusa}\quad Inversion and an order-two translation\dotfill\pageref{ib:quot-igusa}\par
\par\noindent Example~\ref{ib:sextic-form}\quad The form on the normalized sextic\dotfill\pageref{ib:sextic-form}\par
\par\noindent Lemma~\ref{ib:shear-kernel}\quad The intersection in the second Frobenius kernel\dotfill\pageref{ib:shear-kernel}\par
\par\noindent Theorem~\ref{ib:shear-hodge}\quad The two first Hodge numbers\dotfill\pageref{ib:shear-hodge}\par
\par\noindent Theorem~\ref{ib:shear-four}\quad Nonflat torsion components on a smooth fourfold family\dotfill\pageref{ib:shear-four}\par
\par\noindent Theorem~\ref{ib:shear-three}\quad A flat tau-part without a simultaneous abelian subscheme\dotfill\pageref{ib:shear-three}\par
\par\noindent Lemma~\ref{ib:picvar-factor}\quad Factorization through the abelian subscheme\dotfill\pageref{ib:picvar-factor}\par
\par\noindent Proposition~\ref{ib:picvar-trait}\quad The specialization isogeny\dotfill\pageref{ib:picvar-trait}\par
\par\noindent Theorem~\ref{ib:picvar-graphs}\quad The graph and its transpose\dotfill\pageref{ib:picvar-graphs}\par
\par\noindent Example~\ref{ib:picvar-enriques}\quad An Enriques surface specializing to the supersingular locus\dotfill\pageref{ib:picvar-enriques}\par
\par\noindent Theorem~\ref{ib:double-pic}\quad The Picard scheme of the double\dotfill\pageref{ib:double-pic}\par
\par\noindent Theorem~\ref{ib:cusp-smooth}\quad Smoothness on the special fibre alone\dotfill\pageref{ib:cusp-smooth}\par
\par\noindent Theorem~\ref{ib:parts-special}\quad Ranks of the geometric Picard groups\dotfill\pageref{ib:parts-special}\par
\par\noindent Theorem~\ref{ib:separation-reduced}\quad Separatedness for reduced geometric fibres\dotfill\pageref{ib:separation-reduced}\par
\par\noindent Example~\ref{ib:elliptic-double}\quad A double elliptic fibre\dotfill\pageref{ib:elliptic-double}\par
\par\noindent Example~\ref{ib:represented-double}\quad A represented group with two origins\dotfill\pageref{ib:represented-double}\par
\par\noindent Theorem~\ref{ib:tau-closed}\quad The numerical locus\dotfill\pageref{ib:tau-closed}\par
\par\noindent Lemma~\ref{ib:vertical-correction}\quad The vertical correction\dotfill\pageref{ib:vertical-correction}\par
\par\noindent Proposition~\ref{ib:tau-trait}\quad Specialization across a trait\dotfill\pageref{ib:tau-trait}\par
\par\noindent Question~\ref{ib:tau-many}\quad Several components downstairs\dotfill\pageref{ib:tau-many}\par
\par\noindent Theorem~\ref{ib:neutral-space}\quad The neutral locus for geometrically normal fibres\dotfill\pageref{ib:neutral-space}\par
\par\noindent Corollary~\ref{ib:neutral-line}\quad Extension over a trait\dotfill\pageref{ib:neutral-line}\par
\par\noindent Example~\ref{ib:trait-node}\quad Normal total space and a non-Cartier section\dotfill\pageref{ib:trait-node}\par
\par\noindent Example~\ref{ib:neutral-nonscheme}\quad A proper neutral subset and a nonrepresentable sheaf\dotfill\pageref{ib:neutral-nonscheme}\par
\par\noindent Theorem~\ref{ib:schematic-curve}\quad The full Picard scheme of a smooth curve\dotfill\pageref{ib:schematic-curve}\par
\par\noindent Theorem~\ref{ib:schematic-change}\quad Change of structure group\dotfill\pageref{ib:schematic-change}\par
\par\noindent Lemma~\ref{ib:semilocal-multi}\quad A multisection over a semilocal base\dotfill\pageref{ib:semilocal-multi}\par
\par\noindent Corollary~\ref{ib:torsor-picard}\quad Picard scheme of a torsor\dotfill\pageref{ib:torsor-picard}\par
\par\noindent Example~\ref{ib:real-torsor}\quad A torsor and the components of the dual\dotfill\pageref{ib:real-torsor}\par
\par\noindent Theorem~\ref{ib:bundle-torsor}\quad Projective bundles over abelian torsors\dotfill\pageref{ib:bundle-torsor}\par
\par\noindent Example~\ref{ib:cone-torsor}\quad A semilocal base and its local quotient\dotfill\pageref{ib:cone-torsor}\par
\par\noindent Lemma~\ref{ib:finite-joint}\quad Finite common translation kernel\dotfill\pageref{ib:finite-joint}\par
\par\noindent Proposition~\ref{ib:bundle-normal}\quad Projectivity over the normalization\dotfill\pageref{ib:bundle-normal}\par
\par\noindent Theorem~\ref{ib:torsor-modification}\quad Modifications of abelian torsors\dotfill\pageref{ib:torsor-modification}\par
\par\noindent Lemma~\ref{ib:lift-iso-open}\quad Lifting an isomorphism open from a fibre\dotfill\pageref{ib:lift-iso-open}\par
\par\noindent Lemma~\ref{ib:birational-locus}\quad Specialization of birationality\dotfill\pageref{ib:birational-locus}\par
\par\noindent Lemma~\ref{ib:large-direct}\quad Base change for a high power of a relatively ample line\dotfill\pageref{ib:large-direct}\par
\par\noindent Lemma~\ref{ib:surface-defect}\quad The finite subscheme of a rank-one sheaf\dotfill\pageref{ib:surface-defect}\par
\par\noindent Theorem~\ref{ib:formal-curve-test}\quad Algebraization on normalized curves\dotfill\pageref{ib:formal-curve-test}\par
\par\noindent Lemma~\ref{ib:curve-avoid}\quad Avoiding countably many closed sets\dotfill\pageref{ib:curve-avoid}\par
\par\noindent Lemma~\ref{ib:formal-components}\quad Algebraization from the reduced components\dotfill\pageref{ib:formal-components}\par
\par\noindent Lemma~\ref{ib:polar-lift}\quad Lifting a polarization\dotfill\pageref{ib:polar-lift}\par
\par\noindent Example~\ref{ib:omit-component}\quad Excluding a component loses a curve\dotfill\pageref{ib:omit-component}\par
\par\noindent Corollary~\ref{ib:formal-no-origin}\quad Algebraization without an origin\dotfill\pageref{ib:formal-no-origin}\par
\par\noindent Theorem~\ref{ib:projective-tests}\quad Four projectivity tests\dotfill\pageref{ib:projective-tests}\par
\par\noindent Lemma~\ref{ib:ample-multiple}\quad A multiple represented by an ample line\dotfill\pageref{ib:ample-multiple}\par
\par\noindent Example~\ref{ib:flat-cover-limit}\quad A nonprojective thickening\dotfill\pageref{ib:flat-cover-limit}\par
\par\noindent Corollary~\ref{ib:proj-descended}\quad Projectivity after descent\dotfill\pageref{ib:proj-descended}\par
\par\noindent Proposition~\ref{ib:adic-quotient}\quad The abelian part along a closed subscheme\dotfill\pageref{ib:adic-quotient}\par
\par\noindent Proposition~\ref{ib:analytic-abeloid}\quad Algebraization near an analytic point\dotfill\pageref{ib:analytic-abeloid}\par
\par\noindent Lemma~\ref{ib:proper-equalizer}\quad The intermediate universal homeomorphism\dotfill\pageref{ib:proper-equalizer}\par
\par\noindent Lemma~\ref{ib:proper-sections}\quad Sections of a formally unramified scheme\dotfill\pageref{ib:proper-sections}\par
\par\noindent Proposition~\ref{ib:bt-hom-proper}\quad Descent of homomorphisms of Barsotti--Tate groups\dotfill\pageref{ib:bt-hom-proper}\par
\par\noindent Theorem~\ref{ib:proper-rigid}\quad Proper descent of marked families\dotfill\pageref{ib:proper-rigid}\par
\par\noindent Lemma~\ref{ib:parameters}\quad Parameters over a thickening\dotfill\pageref{ib:parameters}\par
\par\noindent Proposition~\ref{ib:proper-space}\quad Algebraization after a proper surjection\dotfill\pageref{ib:proper-space}\par
\par\noindent Corollary~\ref{ib:ell-test}\quad Effective descent tested by elliptic curves\dotfill\pageref{ib:ell-test}\par
\par\noindent Corollary~\ref{ib:proper-constant}\quad Objects constant on the fibres\dotfill\pageref{ib:proper-constant}\par

\end{document}